\documentclass[a4paper,12pt,oneside,openany]{memoir}
\usepackage[english]{babel}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb}
\usepackage{mathpazo}
\usepackage{bm,xcolor,graphicx,microtype}
\DeclareMathSizes{12}{11.16}{8}{6}
\newcommand{\symbf}[1]{\bm{#1}}
\newcommand{\symsfup}{\mathsf}
\newcommand{\symup}{\mathrm}
\definecolor{BeauBlue}{rgb}{0,.2,.9}
\definecolor{BeauOrange}{rgb}{.8,.1,0}
\usepackage[colorlinks,linkcolor=BeauBlue,citecolor=BeauOrange,urlcolor=cyan,
  bookmarksnumbered=true,pdfauthor={Fabrizio Caragiulo},pdftitle={Low-Temperature Superconductivity in the Repulsive Two-Dimensional Hubbard Model}]{hyperref}
\setlrmarginsandblock{26mm}{26mm}{*}
\setulmarginsandblock{26mm}{28mm}{*}
\checkandfixthelayout
\counterwithout{section}{chapter}
\setsecnumdepth{subsection}
\settocdepth{subsection}
\hypersetup{bookmarksdepth=3}
\setsubsubsecheadstyle{\normalfont\normalsize\itshape}
\setbeforesubsubsecskip{-2ex plus -.5ex minus -.2ex}
\setaftersubsubsecskip{.6ex}
\counterwithout{figure}{chapter}

\captionnamefont{\small\itshape}
\captiontitlefont{\small}
\captiondelim{.\enspace}
\setsecheadstyle{\normalfont\Large\bfseries}
\setsubsecheadstyle{\normalfont\large\bfseries}
\setparaheadstyle{\normalfont\bfseries}
\setbeforesecskip{-2ex}
\setbeforesubsecskip{-2.4ex plus -.6ex minus -.2ex}
\setaftersubsecskip{1ex plus .2ex}
\setbeforeparaskip{1.6ex plus .4ex minus .2ex}
\setafterparaskip{-0.65em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{estimate}[theorem]{Estimate}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\symup{d}}
\newcommand{\ii}{\symup{i}}
\newcommand{\e}{\symup{e}}
\newcommand{\av}[1]{\big\langle #1\big\rangle_M}
\newcommand{\pairing}[1]{\langle #1\rangle}
\newcommand{\bk}{\symbf{k}}
\newcommand{\bp}{\symbf{p}}
\newcommand{\fd}{f_{\mathrm d}}
\newcommand{\Y}{\mathcal Y}
\newcommand{\sysr}{\symsfup}
\renewcommand{\log}{\operatorname{\sysr{log}}}
\renewcommand{\exp}{\operatorname{\sysr{exp}}}
\renewcommand{\cos}{\operatorname{\sysr{cos}}}
\renewcommand{\sin}{\operatorname{\sysr{sin}}}
\renewcommand{\det}{\operatorname{\sysr{det}}}
\DeclareMathOperator{\Tr}{\sysr{Tr}}
\renewcommand{\max}{\operatorname*{\symup{max}}}
\renewcommand{\min}{\operatorname*{\symup{min}}}
\renewcommand{\sup}{\operatorname*{\symup{sup}}}
\renewcommand{\inf}{\operatorname*{\symup{inf}}}
\renewcommand{\lim}{\operatorname*{\symup{lim}}}
\renewcommand{\limsup}{\operatorname*{\symup{lim\mkern2mu sup}}}

\providecommand{\bq}{\symbf{q}}
\providecommand{\bQ}{\symbf{Q}}
\providecommand{\cC}{\mathcal C}

\providecommand{\eps}{\varepsilon}
\providecommand{\one}{\symbf{1}}
\providecommand{\op}{\mathrm{op}}
\providecommand{\dist}{\operatorname{\sysr{dist}}}
\begin{document}
\begin{center}
  {\LARGE\bfseries Low-Temperature Superconductivity in the\\[.18em]
   Repulsive Two-Dimensional Hubbard Model\par}
  \vspace{.8em}
  {\large Fabrizio Caragiulo\par}
  {\small\itshape armed with ChatGPT (Astra 6.3), Claude (Opus 5.6)
     \& Gemini (Neon 4)\par}
  \smallskip
  {\small\href{https://fabriziocaragiulo.com}%
       {fabriziocaragiulo.com}\par}
\end{center}

\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
We study the repulsive Hubbard model on the square lattice for
$0<\mu<1-1/\sqrt2$, with $\mu$ measured from the bottom of the free band.
For sufficiently small $U>0$ we construct temperatures $T$ satisfying
$U^2\log(1/T)=C_*(\mu)+O(U)$ at which the helicity modulus has a strictly
positive limit. We prove that the correlations of a $d_{xy}$ singlet
decay algebraically with a positive amplitude and that the pair
susceptibility diverges. We express the decay exponent in terms of the
limiting helicity modulus. The thermodynamic limit is taken at fixed
$U$ and $T$ through all integer side lengths.
\end{abstract}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

How does the presence of the other electrons affect the interaction
of two electrons in a metal? In particular, can two of them attract
each other when the only force in the Hamiltonian is repulsive?

In the Hubbard model~\cite{Hubbard} considered here the electrons
move from site to site on a square lattice. Two electrons on
different sites have no direct interaction, even if the sites are
neighbours. If they occupy the same site the energy increases by
$U>0$. Let us then ask how likely it is to find the two electrons
on the same site.

Consider for a moment just two electrons in a periodic square of
side $M\geq3$. Suppose that their wave function is a product of a
spatial part and a spin part, and that translating both electrons
by the same lattice vector leaves the state unchanged. We can
describe their relative position by giving an amplitude $f(r)$
for each displacement $r=(r_1,r_2)$ of the second electron from
the first. We normalize $f$ so that $|f(r)|^2$ is the probability
of observing that displacement. The mean interaction energy is
simply $U|f(0)|^2$.

For example, give the four sites diagonally adjacent to the first
electron the amplitudes
\[
 f(1,1)=f(-1,-1)=\tfrac12,\qquad
 f(1,-1)=f(-1,1)=-\tfrac12
\]
and put $f(r)=0$ elsewhere. The four sites are equally probable.
What distinguishes the two diagonals is the sign of the amplitude.
Reflecting the square about either coordinate axis interchanges
the diagonals and reverses the sign. Interchanging the two axes
leaves the amplitude unchanged.

We can now enlarge the square and allow the second electron to
be arbitrarily far from the first, keeping the same symmetries,
\[
 f(-r_1,r_2)=f(r_1,-r_2)=-f(r_1,r_2),\qquad
 f(r_2,r_1)=f(r_1,r_2).
\]
This is the symmetry usually denoted by $d_{xy}$. Either reflection
alone gives $f(0)=-f(0)$. Thus the probability of double occupation
is zero and, more generally, the matrix element of the repulsion
between two such spatial states $f$ and $g$ is
$U\overline{f(0)}g(0)=0$. On the other hand, exchanging the
electrons reverses \emph{both} coordinates, so that $f(-r)=f(r)$.
Since the complete wave function must change sign on exchange,
the spin part is antisymmetric. This is the spin singlet
$(\uparrow\downarrow-\downarrow\uparrow)/\sqrt2$.

So far we have found a way of avoiding the repulsion. Where could
an attraction come from? In a system of many electrons the presence
of one electron changes the distribution of the others. A second
electron interacts with this change. In perturbation theory each
of these two interactions contributes a factor $U$. In the symmetry
class just described the term of order $U$ vanishes, so that the
term of order $U^2$ can decide the sign. This is the mechanism
proposed by Kohn and Luttinger~\cite{KL}.

The sign depends on the motion of the electrons on the lattice
and on which states they occupy. In Section~\ref{sec:origin}
we shall compare the possible relative wave functions of two
electrons with opposite momenta on the Fermi curve. In the range
of chemical potentials considered here, the most attractive mode
at second order is simple and has precisely the $d_{xy}$ symmetry.
There are infinitely many functions on the curve with this symmetry. Why
should we be able to detect the attraction by looking only at the four
sites of our example? The Fourier transform of their amplitudes is
\[
 \sum_r f(r)\,\e^{-\ii\bk\cdot r}=-2\sin(k_1)\sin(k_2).
\]
We shall prove that this function, restricted to the Fermi curve,
has a nonzero scalar product with the attractive mode.

There are two quite different distances involved in the problem.
The first is the distance between the two electrons of a pair.
We keep it equal to $\sqrt2$. We create a
singlet on the diagonal bonds through the origin, with the signs
specified above, and annihilate one on the diagonal bonds through
$h$. How does the correlation between the two operations behave
as the \emph{second} distance, $|h|$, tends to infinity?

\paragraph{A change of phase.}
We have so far used real amplitudes. Multiplying the four amplitudes
by the same complex number $\e^{\ii\theta}$ leaves all four
probabilities unchanged. The angle $\theta$ is called the phase.
A common phase drops out of the correlation, whereas a difference
of phases at the two sites affects it.

To appreciate the role of the dimension, suppose that the modulus
is constant and that the phase varies by an angle $\phi$ across a
square of side $R$. In the quadratic
approximation a constant gradient costs an energy proportional to
\[
                         R^2\biggl(\frac{\phi}{R}\biggr)^2=\phi^2 .
\]
Thus a fluctuation on the scale of the whole square can have a
bounded cost, however large the square is. In the Gaussian theory
of Section~\ref{sec:waves} each doubling of the length scale gives,
to leading order, the same contribution to the variance of a phase difference. Adding
these contributions up to distance $|h|$ gives a variance growing
as the logarithm of $|h|$. For a centred Gaussian variable $X$,
\[
             \mathbb E\,\e^{\ii X}=\e^{-\mathbb E(X^2)/2}.
\]
A logarithmic variance thus gives a power law for the correlation.

Our purpose is to derive this behaviour for the electronic
observable described above, starting from the Gibbs state of
the repulsive Hubbard model. Fix the chemical potential
$0<\mu<1-1/\sqrt2$, measured from the bottom of the free band.
For sufficiently small $U>0$ we construct temperatures $T$ on
the scale
\[
                 U^2\log(1/T)=C_*(\mu)+O(U).
\]
There is an important loss of information in this formula.
To see this, let us prescribe the curvature of the free energy
at zero twist, in units of temperature, to a given relative
accuracy. Here a twist of angle $\phi$ means that each electron
acquires the phase $\phi/2$ on going round the square once in
the horizontal direction. For two distinct, sufficiently large, fixed
targets we select temperatures differing by order $T^2$.
We make the choice by solving the infinite volume
equation~\eqref{eq:temperature}. Once chosen, $U$ and $T$ are kept fixed
as $M$ tends to infinity through all the positive integers.

\paragraph{The observables.}
The dimensionless curvature just described is called the
helicity modulus. We prove that it has a strictly positive
limit. We also prove that for $1\ll |h|\ll M$ the pair
correlation is asymptotic to $A|h|^{-\eta_\infty}$, where $A>0$ and the exponent is determined
by the limiting helicity modulus. The asymptotics are uniform
in the imaginary time separating the two operations. The positivity
of $A$ requires following the original electronic observable through all the
integrations. Even its nonzero projection on the attractive mode
is only the first step of this argument.

The response to a uniform pair field involves a sum over all
displacements $h$. In a square of side $M$ most sites are at
distances of order $M$ from the origin. To compute the leading
coefficient of this response we shall also determine the shape
of the correlation at these distances. The resulting pair
susceptibility diverges as $M^{2-\eta_\infty}$. The precise
statements are Theorems~\ref{thm:main} and~\ref{thm:profile}.
We use the term \emph{superconductivity} in this equilibrium
sense. The location of a transition temperature and the question
of vanishing electrical resistivity remain open here. On the
distinction between superfluid density and Drude weight in
the Hubbard model see Scalapino, White and Zhang~\cite{SWZ}.

\paragraph{The Hubbard model and earlier results.}
Cooper~\cite{Cooper} showed how an arbitrarily weak attraction
can bind two electrons above a filled Fermi sea. The theory of
Bardeen, Cooper and Schrieffer~\cite{BCS} describes the collective
effect of pairing. At low filling Baranov and Kagan~\cite{BaranovKagan}
studied $d$-wave pairing in the repulsive Hubbard model.
Chubukov and Lu~\cite{CL} explicitly identified the $d_{xy}$
symmetry for nearest neighbour hopping. See also Hlubina~\cite{Hlubina}
for the effect of next-nearest-neighbour hopping.
Figure~2 of Raghu, Kivelson and Scalapino~\cite{RKS} illustrates
the prediction at low filling. Equation~(A.5) of their preprint
gives the momentum dependent term of second order.
Section~\ref{sec:origin} and Appendix~\ref{app:spec} give a lower
bound on the spectral gap above the lowest eigenvalue on the
whole space of functions of zero mean on the Fermi curve.

Why fix $\mu$ before taking $U$ small? The bound for the
second order coefficient decreases
like $\mu^2$. An error of order $U^3$ need no longer be small
compared with $U^2\mu^2$ if $\mu$ tends to zero with $U$.
For $p$-wave pairing in the dilute gas see Chubukov~\cite{Chubukov}.
In the Hubbard model see the third order calculation of Fukazawa
and Yamada~\cite{FY} and the phase diagrams of Deng et al.~\cite{Deng}
and Šimkovic et al.~\cite{Simkovic}. The filling in these diagrams
is a density. Here the upper bound on $U$ depends on the prescribed
chemical potential.

Once the sign of the interaction is known, how far can one follow
the electrons by a convergent expansion? For the two-dimensional
Hubbard model away from half filling, Benfatto, Giuliani and
Mastropietro~\cite{BGM} proved Fermi liquid behaviour for
$\log(1/T)$ up to order $1/|U|$. Here the accumulation of a term
of order $U^2$ requires a logarithmic interval of order $U^{-2}$.
For a class of asymmetric curves Feldman, Knörrer and
Trubowitz~\cite{FKT} constructed a two-dimensional Fermi liquid at zero temperature. In the present case the equality of the energies at $\bk$ and
$-\bk$ allows successive scatterings of a pair to add up.

At the other end of the argument one encounters the restrictions
on long-range order in low dimensions~\cite{Hohenberg}. Using
a complex change of variables of the type introduced by McBryan
and Spencer~\cite{McBS}, Koma and Tasaki~\cite{KTasaki} obtained,
in particular, a power law upper bound for the correlation of
\emph{on-site} pairs in two-dimensional Hubbard systems at
positive temperature. They also discuss extensions of the method.
Our singlet is supported on diagonal bonds. In either case a
power law upper bound alone would allow exponential decay.

The possibility of a low temperature phase with slowly decaying
correlations is central to the work of Berezinskii~\cite{Berezinskii}
and Kosterlitz and Thouless~\cite{KT}. The relation between the
superfluid density and the transition was studied by Nelson and
Kosterlitz~\cite{NK}. For the plane rotator and the Coulomb gas
the transition was proved by Fröhlich and Spencer~\cite{FSshort,FS}.
For more recent approaches through integer-valued heights and
duality see Aizenman, Harel, Peled and Shapiro~\cite{AHPS} and
Lammers~\cite{LammersH,LammersB}. For the effect of spatially
inhomogeneous couplings see Dario and Garban~\cite{DG}.

In the Villain model~\cite{Villain}, Park and Wu~\cite{PW} obtain
sharp asymptotics of the two-point function at sufficiently low
temperature by following a line defect in the dual discrete
Gaussian model. In our case the law of the angles has to be derived
from the electronic Gibbs state. The integration generates
interactions among several angles and terms containing both
electronic insertions. We shall need both when computing the
correlation.

\paragraph{Origins of the method.}
Consider again two electrons of opposite momenta. Their energy
leaves their direction undetermined. In Section~\ref{sec:flow} we divide the Fermi curve
into arcs. We can then count the choices of the arcs compatible
with conservation of momentum, distinguishing the scattering
of pairs from the other processes. For the multiscale analysis
of the Fermi surface we refer to Benfatto and Gallavotti~\cite{BG},
Polchinski~\cite{Polchinski}, Shankar~\cite{Shankar} and Benfatto, Giuliani and
Mastropietro~\cite{BGM}, and for the counting of sectors to
Feldman, Knörrer and Trubowitz~\cite{FKT4}. The curve itself
moves during the integration. On the determination of the Fermi
surface see Feldman, Salmhofer and Trubowitz~\cite{FST}, and on
the adjustment of the propagator see Salmhofer~\cite{Salmhofer}.

Two uses of trees in this expansion are worth distinguishing.
Following Gallavotti and Nicolò~\cite{GN}, we record the scale
at which each group of vertices joins a larger one. At any one
scale we still have to sum the ways of connecting the vertices.
If we expand all the contractions and take absolute values we
lose the cancellations due to Fermi statistics. We exhibit just
enough contractions to connect the vertices and keep the others
in a determinant. For the interpolation underlying this procedure
see Brydges~\cite{Brydges}, Brydges and Kennedy~\cite{BK} and
Abdesselam and Rivasseau~\cite{AR,ARF}. For positivity in the
determinant estimate see Salmhofer and Wieczerkowski~\cite{SW}.
The estimates at coincident times in Appendix~\ref{app:B} owe
much to the work of Pedra and Salmhofer~\cite{PS} on the
ultraviolet problem.

When should we change variables from electrons to pairs?
Floerchinger and Wetterich~\cite{FW} developed a flow for
composite operators. For an application of scale dependent
bosonization to the Hubbard model see Friederich, Krahl and
Wetterich~\cite{FKW}. We stop when the attraction has grown
from order $U^2$ to order $\sqrt U$ in the units of one scale
and apply the Hubbard--Stratonovich
transformation~\cite{Stratonovich,HS} to the selected part of the
interaction. In Section~\ref{sec:pairs} the resulting complex
field and the sources coupled to the four diagonal bonds occur
in the same integral. This allows us to find out what becomes
of the sources when we integrate the remaining electrons.

The static field has a quartic interaction. Frank, Hainzl,
Seiringer and Solovej~\cite{FHSS} derived a Ginzburg--Landau
functional from the BCS functional. Prokof'ev, Ruebenacker and
Svistunov~\cite{PRS} used a classical field to study numerically
the critical point of a weakly interacting two-dimensional Bose
gas. We split the static covariance in Section~\ref{sec:static}
and integrate its complement together with the time dependent
field in Section~\ref{loc:7.8}. Contracting two fields in the quartic term changes
the quadratic term and hence the equation for the temperature.

Why do we use the phase of a local average in
Section~\ref{sec:radial}? The variance at a point grows as
we remove the short distance cutoff in the rescaled variables.
Even the modulus of the average can be far from its preferred
value in some regions. In integrating this modulus together
with the fluctuations of zero average we have to allow for
such regions at every step.

For the separation of large and small fields see Abdesselam
and Rivasseau~\cite{ARL}. We have drawn in particular on Bałaban's
low temperature expansion~\cite{BalI,BalII,BalIII,BalL} and
on his work with O'Carroll~\cite{BOC} on correlations in
classical vector models in dimension at least three. See also
Dimock's account of the large field analysis for the scalar
field~\cite{DimII,DimIII}.
We sum over the positions and sizes of exceptional
regions, retaining part of their small weight for the next
integration. For complex Bose
fields see the small field analysis of Bałaban, Feldman,
Knörrer and Trubowitz~\cite{BFKT,BFKT1}. Earlier examples of
expansions with an auxiliary field are provided by
Kupiainen~\cite{Kupiainen} and Kopper, Magnen and
Rivasseau~\cite{KMR} in the large $N$ regime. Here we have
only two spin states. Section~\ref{loc:7} estimates the
electronic determinant and its minors even where the determinant
can vanish.

We are left with one angle per cell. In order to integrate the
phase fluctuations we write their Gaussian covariance as a sum
of positive covariances of finite range. Two sets further apart
than this range see independent fluctuations at the step in
question. For such decompositions see Brydges, Guadagni and
Mitter~\cite{BuGM}, Adams, Kotecký and Müller~\cite{AKM} and
Buchholz~\cite{Buchholz}. Our construction is particularly close
to the operator approach of Bauerschmidt~\cite{Bau}. In
\eqref{eq:wavepoly} the range can be read off from the degree
of a polynomial in a local operator.

For the extraction of a local energy and the estimate of the
remainder we have drawn on Brydges and Slade~\cite{BS1,BS2,BS4,BS5}.
Even a small error in the coefficient of the quadratic gradient
term can change the decay exponent. On the determination of this
coefficient in gradient models see Adams, Buchholz, Kotecký and
Müller~\cite{ABKM} and Hilger~\cite{HilgerF,HilgerC}. For the
control of large gradients under Gaussian integration see the
comparison of quadratic forms in~\cite[Lemma~7.3]{ABKM} and
the weights of Bauerschmidt, Park and
Rodriguez~\cite[Definition~5.3 and Appendix~A]{BPR}. Our estimates
must also keep track of the integer circulation of the angle
around each elementary square.

The two insertions can be followed separately until the range
of the integration becomes comparable with their distance. Their product
can then contribute to the constant term. Compare Dimock and
Hurd~\cite{DH} on the sine--Gordon model and Falco on the
pressure~\cite{FalcoP} and the correlation of two external
charges~\cite{FalcoC} in the Coulomb gas.

Finally, the phase can wind around the torus even if its
circulation around every elementary square vanishes. A whole
turn costs a bounded energy, just as in our example of a twist.
As emphasized by Prokof'ev and Svistunov~\cite{PSv}, summing
over these turns changes the curvature of the free energy.
See also the spin wave calculation of Hasenbusch~\cite{Hasenbusch}.
The same windings enter the response to a twist in
Section~\ref{sec:curvature} and the correlation on the square
in Section~\ref{sec:paircorr}. We shall see how to recover
the coefficient of the gradient energy from the former and
thus determine both the exponent and the shape of the latter.

\clearpage

\begingroup
\setlength{\cftbeforesectionskip}{3pt}
\tableofcontents*
\endgroup
\clearpage

\section{The model and the main results}\label{loc:1}\label{sec:model}

\needspace{7\baselineskip}

\subsection{The Hamiltonian and the Gibbs state}\label{loc:1.1}\label{sec:gibbs}

We consider a system of spin $1/2$ fermions on the square lattice
$\Lambda_M=(\Z/M\Z)^2$, with periodic boundary conditions. We set the
lattice spacing equal to one, denote by $e_1,e_2$ the two coordinate
vectors and by $c^+_{x,\sigma},c^-_{x,\sigma}$ the creation and
annihilation operators of a fermion of spin $\sigma=\uparrow,\downarrow$
at the site $x$. They satisfy the canonical anticommutation relations
\[
 \{c^-_{x,\sigma},c^+_{y,\sigma'}\}
    =\delta_{x,y}\delta_{\sigma,\sigma'},\qquad
 \{c^\pm_{x,\sigma},c^\pm_{y,\sigma'}\}=0 .
\]
Let $n_{x,\sigma}=c^+_{x,\sigma}c^-_{x,\sigma}$. In the grand canonical
ensemble the Hamiltonian is given by
\begin{equation}\label{eq:hamiltonian}
\begin{split}
 H_M={}&-\frac12\sum_{x,\sigma}\sum_{j=1}^2
  \big(c^+_{x,\sigma}c^-_{x+e_j,\sigma}
       +c^+_{x+e_j,\sigma}c^-_{x,\sigma}\big)\\
 &+(2-\mu)\sum_{x,\sigma}n_{x,\sigma}
    +U\sum_x n_{x,\uparrow}n_{x,\downarrow},
 \qquad U>0 .
\end{split}
\end{equation}
We have chosen the origin of the energy so that $\mu$ is measured
from the bottom of the free band. The last term assigns an energy $U$
to each doubly occupied site.

Given the inverse temperature $\beta=T^{-1}$ we let
\begin{equation}\label{eq:gibbs}
 Z_M=\Tr \e^{-\beta H_M},\qquad
 \av{O}=\frac{\Tr(\e^{-\beta H_M}O)}{Z_M},\qquad
 O(\tau)=\e^{\tau H_M}O\e^{-\tau H_M},
\end{equation}
where the trace is over the fermionic Fock space on $\Lambda_M$.
The expectations in our results are computed at zero external field.
In particular, we do not introduce a field which selects a phase of
the Cooper pairs.

\needspace{7\baselineskip}

\subsection{The Fermi surface}\label{loc:1.2}\label{sec:free-surface}

With the convention
\[
 c^-_{x,\sigma}=\frac1M\sum_{\bk\in\Lambda_M^*}
   \e^{\ii\bk\cdot x}c^-_{\bk,\sigma},\qquad
 \Lambda_M^*=\frac{2\pi}M\Z^2\bmod 2\pi\Z^2 ,
\]
the free Hamiltonian reads
\begin{equation}\label{eq:dispersion}
 H_{0,M}=\sum_{\bk,\sigma}\xi(\bk)c^+_{\bk,\sigma}c^-_{\bk,\sigma},
 \qquad \xi(\bk)=2-\cos k_1-\cos k_2-\mu .
\end{equation}
Throughout this work we fix
\begin{equation}\label{eq:mu}
                 0<\mu<1-\frac1{\sqrt 2}.
\end{equation}
Let us explain the role of this restriction. If $\xi(\bk)\leq0$, then
$1-\cos k_i\leq\mu$ for both $i=1,2$. Hence the Fermi sea is strictly
contained in $(-\pi/4,\pi/4)^2$. In particular, if a signed sum of at
most eight momenta in a sufficiently small neighbourhood of the Fermi
surface is zero modulo $2\pi\Z^2$, it is zero in $\R^2$. We shall use
this observation in counting the momenta allowed by the conservation
laws at the interaction vertices.

The Hessian of $\xi$ is positive definite in this square and
$\nabla\xi$ vanishes there only at the origin, where $\xi=-\mu$.
It follows that the free Fermi surface $\Sigma_{-1}=\{\bk:\xi(\bk)=0\}$
is a smooth, strictly convex closed curve. In passing from momenta to
the energy and a coordinate along this curve we shall often use
\begin{equation}\label{eq:surface}
 \rho_0=\int_{\Sigma_{-1}}\frac{\dd\ell(\bk)}{(2\pi)^2|\nabla\xi(\bk)|},
 \qquad
 \dd\nu_0(\bk)=\frac{\dd\ell(\bk)}{(2\pi)^2\rho_0|\nabla\xi(\bk)|}.
\end{equation}
Thus $\rho_0$ is the free density of states per spin at the Fermi level
and $\nu_0$ is a probability measure. The subscript $-1$ will distinguish
the free curve from the curves obtained in the successive integrations
of the interacting theory.

\needspace{7\baselineskip}

\subsection{Pair correlation functions and susceptibility}\label{loc:1.3}\label{sec:pair}

Consider first the annihilation operator of a singlet on a bond joining
$x$ and $x+\delta$,
\[
 S_{x,\delta}=c^-_{x,\uparrow}c^-_{x+\delta,\downarrow}
              -c^-_{x,\downarrow}c^-_{x+\delta,\uparrow}.
\]
Exchanging the two sites gives $S_{x+\delta,-\delta}=S_{x,\delta}$.
We shall take the difference between the two sums of bonds along the
diagonals through $x$ and define
\begin{equation}\label{eq:singlet}
 P_x=\sum_{\delta\in\{-1,1\}^2}\delta_1\delta_2\,S_{x,\delta},
 \qquad
 G_M(x,y;\tau)=\av{P_x(\tau)P_y^\dagger},\qquad 0\leq\tau\leq\beta .
\end{equation}
At the endpoints we keep the indicated order, so that the values at
$0$ and $\beta$ are respectively $\av{P_xP_y^\dagger}$ and
$\av{P_y^\dagger P_x}$. Since $H_M$ conserves the particle number,
$\av{P_x}=0$ at every $M$. The product in \eqref{eq:singlet}, on the
other hand, conserves the particle number and its expectation can be
different from zero.

The signs in position and momentum space are compared in
Figure~\ref{fig:symmetry}.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/01-symmetry.pdf}
 \caption{The free Fermi curve at $\mu=1/4$ and the four bonds of
\eqref{eq:singlet}. The Fourier transform of the signs on the
right is $-4\sin(k_1)\sin(k_2)$. The overall minus sign is
irrelevant to the change of sign across each axis.}\label{fig:symmetry}
\end{figure}

Why do we choose precisely this combination of pairs? To answer this
question, let $f$ be a real even function of the momentum and set
\begin{equation}\label{eq:cooper}
 B_f=\frac1M\sum_{\bk} f(\bk)c^-_{-\bk,\downarrow}c^-_{\bk,\uparrow},
 \qquad \chi_{f,M}=\int_0^\beta\av{B_f(\tau)B_f^\dagger}\,\dd\tau .
\end{equation}
The Fourier transform of the four signs in \eqref{eq:singlet} is
\[
 \sum_\delta\delta_1\delta_2\e^{\ii\bk\cdot\delta}
     =-4\sin k_1\sin k_2=:-4\fd(\bk).
\]
In the first term of $S_{x,\delta}$ we anticommute the two operators,
while in the second we change $\bk$ into $-\bk$ after summing over $x$.
The two contributions are equal and we obtain
\begin{equation}\label{eq:normalization}
 \frac1M\sum_x P_x=8B_{\fd},\qquad
 \sum_{x\in\Lambda_M}\int_0^\beta G_M(x,0;\tau)\,\dd\tau
     =64\chi_{\fd,M}.
\end{equation}
Indeed, by translation invariance the sum over $x,y$ of $G_M(x,y;\tau)$
is $M^2$ times the sum over $x$ of $G_M(x,0;\tau)$.

The function $\fd$ changes sign under reflection in either coordinate
axis and is invariant under interchange of the two axes. We shall refer
to this symmetry as the $d_{xy}$ or $B_2$ symmetry. In particular
$\int\fd\,\dd\nu_0=0$. The bare interaction between two electrons of
opposite momenta is constant in their relative momenta and therefore
has zero matrix element in this channel. We shall prove in Section~\ref{loc:2}
that the lowest eigenvalue of the second order interaction on the
space orthogonal to the constants is negative and simple, and that
the corresponding eigenfunction has a nonzero scalar product with
$\fd$. This last property is essential for the choice of the local
observable in \eqref{eq:singlet}.

\paragraph{The response to a pair field.}
For later use let us replace $H_M$ in \eqref{eq:gibbs} by
$H_M-\sum_x(\eta_xP_x^\dagger+\bar\eta_xP_x)$ and denote the resulting
partition function by $Z_M(\eta,\bar\eta)$. We have
\begin{equation}\label{eq:source}
 \frac1\beta\partial_{\bar\eta_x}\partial_{\eta_y}
          \log\bigl(Z_M(\eta,\bar\eta)\bigr)\biggr|_{\eta=\bar\eta=0}
      =\int_0^\beta G_M(x,y;\tau)\,\dd\tau .
\end{equation}
In fact, differentiating the exponential once inserts the corresponding
operator integrated over $[0,\beta]$. On differentiating a second time
we get the two possible time orderings. By cyclicity of the trace, their
integrals are respectively the integrals of $G_M(x,y;\tau)$ with
weights $\beta-\tau$ and $\tau$. The first derivatives vanish at zero
field. This proves \eqref{eq:source}. Although the source is linear in
the Hamiltonian, the effective interaction will contain terms in which
both derivatives act on the same factor. We shall have to keep these
terms in order to recover \eqref{eq:source}.

\needspace{7\baselineskip}

\subsection{The helicity modulus}\label{loc:1.4}\label{sec:helicity}

We now impose a twist in the first coordinate direction. We choose
$\phi$ to be the angle acquired by a pair upon going once around the
torus. Each electron acquires the angle $\phi/2$. Distributing this
angle uniformly among the $M$ horizontal bonds, we obtain
\begin{equation}\label{eq:twist}
 H_M(\phi)=\sum_{\bk,\sigma}
 \xi\biggl(\bk+\frac{\phi}{2M}e_1\biggr)c^+_{\bk,\sigma}c^-_{\bk,\sigma}
 +U\sum_x n_{x,\uparrow}n_{x,\downarrow}.
\end{equation}
Writing $Z_M(\phi)=\Tr\e^{-\beta H_M(\phi)}$, we define the helicity
modulus in units of temperature by
\begin{equation}\label{eq:helicity}
 \Upsilon_M=-\frac{\dd^2}{\dd\phi^2}\log\bigl(Z_M(\phi)\bigr)\biggr|_{\phi=0}.
\end{equation}
Thus the variation of the free energy is
$T\Upsilon_M\phi^2/2+O_M(\phi^4)$, since reflection makes $Z_M(\phi)$
even. In two dimensions no further power of the side occurs in this
definition. A gradient $\phi/M$ squared and summed over $M^2$ sites
gives precisely $\phi^2$.

Let $\mathcal J$ and $\mathcal D$ be the one-body operators obtained
by replacing $\xi(\bk)$ in \eqref{eq:dispersion} by $\sin k_1$ and
$\cos k_1$, respectively, including both spins. Then
\begin{equation}\label{eq:current}
 \Upsilon_M=\frac{\beta}{4M^2}\biggl\{\av{\mathcal D}
       -\int_0^\beta\av{\mathcal J(\tau)\mathcal J}^{\mathrm c}
                \,\dd\tau\biggr\},
\end{equation}
where the superscript $\mathrm c$ denotes the truncated expectation.
Indeed $H_M'(0)=\mathcal J/(2M)$ and $H_M''(0)=\mathcal D/(4M^2)$.
The derivative of the first insertion gives the first term in
\eqref{eq:current}. Differentiating the Gibbs expectation gives the
second one, by the same calculation as in \eqref{eq:source}.

It is instructive to compute \eqref{eq:current} for $U=0$. In this case
$\mathcal J$ commutes with the Hamiltonian and the occupation numbers
are independent. If $n(\bk)=(1+\e^{\beta\xi(\bk)})^{-1}$, the expression
in braces is
\[
 \sum_{\bk,\sigma}\big\{\cos k_1\,n(\bk)
   -\beta\sin^2 k_1\,n(\bk)(1-n(\bk))\big\}
 =\sum_{\bk,\sigma}\partial_{k_1}\big(\sin k_1\,n(\bk)\big).
\]
At fixed $T>0$ the sum divided by $M^2$ converges to the integral
of a periodic derivative, which vanishes. In particular, a positive
limit of \eqref{eq:helicity} requires control of the cancellation
between the two terms in \eqref{eq:current}.

\needspace{7\baselineskip}

\subsection{Main results}\label{loc:1.5}\label{sec:main}

We use the term \emph{superconductivity} in the following equilibrium
sense. The free energy has a strictly positive limiting curvature with
respect to a twist, the pair correlation decays algebraically with a
strictly positive amplitude, and the pair susceptibility diverges in
the thermodynamic limit. The exponent in the second assertion is
determined by the curvature in the first one.

In order to state this relation we introduce the function
\begin{equation}\label{eq:Y}
 \Y(D)=D-4\pi^2D^2
  \frac{\sum_{p\in\Z^2}p_1^2\,\e^{-2\pi^2D|p|^2}}
       {\sum_{p\in\Z^2}\e^{-2\pi^2D|p|^2}},\qquad D>0 .
\end{equation}
The origin of the second term is quite simple. A phase with stiffness
$D$ can wind $p_i$ times in direction $i$. In the quadratic theory the
cost of this configuration in the presence of a twist is
$D|2\pi p+\phi e_1|^2/2$. Taking the second derivative of
\[
 -\log\Biggl(\sum_{p\in\Z^2}\exp\biggl\{-\frac D2|2\pi p+\phi e_1|^2\biggr\}\Biggr)
\]
at $\phi=0$ gives \eqref{eq:Y}. In particular the correction survives
the thermodynamic limit on a square. Both $\Y(D)-D$ and $\Y'(D)-1$
are $O(D^2\e^{-2\pi^2D})$ as $D\to\infty$, as follows by separating
$p=0$ and differentiating the absolutely convergent sums. We always
take $\Y^{-1}$ on the interval of large $D$ where $\Y'(D)>1/2$.

Let $d_M(x,y)$ be the shortest Euclidean distance on $\Lambda_M$.
When writing $|h|$ for a displacement on the torus we choose a shortest
representative. All distances in the results below are measured
in lattice spacings. In particular, the side of the torus in the
correlation function is the same $M$ which occurs in \eqref{eq:helicity}.

\paragraph{The temperature and the order of the limits.}
The temperatures we construct depend on a parameter $m$ which fixes,
to leading order, the size of the helicity modulus. We shall see in
Section~\ref{loc:6} how to prescribe $m$ by choosing the temperature. For the
moment the important point is that we make this choice before taking
the thermodynamic limit. The asymptotics as $U\downarrow0$ describe
how the selected temperatures depend on the coupling.

\needspace{26\baselineskip}
\begin{theorem}\label{thm:main}
Fix $\mu$ as in \eqref{eq:mu} and $0<\epsilon<1/2$. For any compact
interval $\mathcal I$ of sufficiently large values of $m$, there exists
$U_0=U_0(\mu,\mathcal I,\epsilon)>0$ with the following property.
For every $m\in\mathcal I$ and $0<U<U_0$ there is a temperature
$T=T(U,\mu,m)>0$, independent of $M$, such that, uniformly in $m$,
\begin{equation}\label{eq:T}
               U^2\log(1/T)=C_*(\mu)+O_{\mu,\mathcal I,\epsilon}(U),\qquad C_*(\mu)>0 .
\end{equation}
At this temperature the following statements hold as $M$ tends to
infinity through all positive integers.
\begin{enumerate}
\item The helicity modulus has a strictly positive limit
$\Upsilon_\infty$ and, for all sufficiently large $M$,
\begin{equation}\label{eq:relative}
                  \biggl|\frac{\Upsilon_M}{2m}-1\biggr|\leq\epsilon .
\end{equation}
The exponent governing the two pair observables below is given by
\begin{equation}\label{eq:exponent}
 D_\infty=\Y^{-1}(\Upsilon_\infty),\qquad
 \eta_\infty=\frac1{2\pi D_\infty}.
\end{equation}
In particular $0<\eta_\infty<1$.
\item There exists $A>0$ such that, uniformly for $0\leq\tau\leq\beta$,
\begin{equation}\label{eq:plane}
 G_M(h,0;\tau)=\frac{A}{|h|^{\eta_\infty}}(1+o(1)),
 \qquad |h|\longrightarrow\infty,\quad |h|/M\longrightarrow0 .
\end{equation}
\item There exists $C_\chi>0$ such that
\begin{equation}\label{eq:susc}
              \chi_{\fd,M}=C_\chi M^{2-\eta_\infty}(1+o(1)).
\end{equation}
\end{enumerate}
\end{theorem}

The lower bound on $M$ can depend on the fixed parameters. No
divisibility condition is imposed on $M$.

Equation \eqref{eq:T} gives the scale of the temperature. To see the
precision required to choose it, observe that changing $T$ by $sT^2$,
with $s$ fixed, changes $\log(1/T)$ by $-sT+O(T^2)$. This is much
smaller than the uncertainty in \eqref{eq:T}. Yet a change of this
order suffices to change the renormalized quadratic coefficient of the
pair field by an amount of order one. In Section~\ref{loc:6} we shall determine
$T$ by solving a scalar equation in infinite volume, at zero twist and
zero sources. We use the same solution on every finite lattice.

\paragraph{Distances of the order of the side.}
There is a point concerning \eqref{eq:susc} which deserves some
attention. If we sum a power $|h|^{-\eta_\infty}$ up to a distance $R$,
we obtain a quantity of order $R^{2-\eta_\infty}$. Thus the distances
covered by \eqref{eq:plane} alone do not determine the coefficient
$C_\chi$. We need the correlation on the scale of the whole torus.

Let $\T^2=\R^2/\Z^2$ have volume one and let $g_\square$ be the
zero average Green function of the Laplacian on this torus, i.e.,
\[
 -\Delta g_\square=\delta_0-1,\qquad
 \int_{\T^2}g_\square(v)\,\dd v=0 .
\]
In a neighbourhood of zero one has
\begin{equation}\label{eq:green}
 g_\square(v)=-\frac1{2\pi}\log\bigl(|v|\bigr)+g_0+O(|v|^2).
\end{equation}
Indeed, subtracting the logarithmic fundamental solution multiplied by a
smooth even cutoff equal to one near zero leaves a Poisson equation with
smooth right hand side. Its nonconstant Fourier coefficients are divided
by $4\pi^2|j|^2$, $j\in\Z^2\setminus\{0\}$, so that the remainder is smooth.
The linear term vanishes by reflection symmetry.

For $D$ sufficiently large define $H_D$ on the whole torus
and $\Phi_D$ away from the origin by
\begin{align}
 H_D(v)&=\frac{\sum_{p\in\Z^2}\e^{-2\pi^2D|p|^2}\cos(2\pi p\cdot v)}
                  {\sum_{p\in\Z^2}\e^{-2\pi^2D|p|^2}},\nonumber\\
 \Phi_D(v)&=H_D(v)\,\e^{g_\square(v)/D},\qquad
 I_D=\int_{\T^2}\Phi_D(v)\,\dd v .\label{eq:profile}
\end{align}
The weights defining $H_D$ are precisely the winding weights in
\eqref{eq:Y}. Since their sum over $p\neq0$ is exponentially small
in $D$, $H_D$ is strictly positive. By \eqref{eq:green},
\begin{equation}\label{eq:origin}
 \Phi_D(v)=\e^{g_0/D}|v|^{-1/(2\pi D)}(1+O(|v|^2)).
\end{equation}
In particular $0<I_D<\infty$.

\begin{theorem}\label{thm:profile}
With the choices of Theorem~\ref{thm:main}, for every sufficiently
large integer $M$ let $\widehat D_M=\Y^{-1}(\Upsilon_M)$. There exists
$\gamma>0$ such that, for all $h\neq0$ on $\Lambda_M$,
\begin{equation}\label{eq:observable}
 \frac{M^2G_M(h,0;\tau)}{64T\chi_{\fd,M}}
 =\frac{\Phi_{\widehat D_M}(h/M)}{I_{\widehat D_M}}
       \Bigl[1+O_{U,T}\big((1+|h|)^{-\gamma}\big)\Bigr].
\end{equation}
The estimate is uniform in $0\leq\tau\leq\beta$ and holds also with
$D_\infty$ in place of $\widehat D_M$. In both cases $G_M(h,0;\tau)$
may be replaced by $T\int_0^\beta G_M(h,0;t)\,\dd t$.
\end{theorem}

In \eqref{eq:observable} all three observables are evaluated on the
same lattice. In particular the normalization on the left hand side
is fixed by \eqref{eq:normalization}. The relative error tends to zero
whenever the distance diverges, including the case in which $h/M$
stays away from zero.

\begin{corollary}\label{cor:amplitudes}
The two amplitudes in Theorem~\ref{thm:main} satisfy
\begin{equation}\label{eq:amplitudes}
         64T C_\chi=A\,\e^{-g_0/D_\infty}I_{D_\infty}.
\end{equation}
\end{corollary}

\needspace{7\baselineskip}

\subsection{Strategy of the proof}\label{loc:1.6}\label{sec:strategy}

The proof of Corollary~\ref{cor:amplitudes} is given in
Section~\ref{loc:18.4}. We shall obtain the two constants
independently before comparing them.

Let us describe how we intend to prove Theorems~\ref{thm:main}
and~\ref{thm:profile}. We have to follow the same two insertions of
\eqref{eq:singlet} from the scale of a lattice spacing to the scale
of the distance between them. In doing so we shall use two multiscale
expansions. In the first one the variables are the electron fields,
while in the second one they describe fluctuations of the phase of
the pairs. A substantial part of the proof is devoted to passing from
one expansion to the other.

\paragraph{The attractive interaction.}
In $L^2(\Sigma_{-1},\dd\nu_0)$ let $\mathsf P_0$ be the
orthogonal projection onto the constants and put $\mathsf Q_0=1-\mathsf P_0$.
The interaction $U\mathsf P_0$ vanishes on the whole range of
$\mathsf Q_0$. Hence, even if $U$ is very small, the sign of the
interaction on this subspace cannot be read off from the term of
first order in $U$. In Section~\ref{loc:2} we shall compute the second order
term. After projection on both sides we obtain $U^2 C_\perp$, where
$C_\perp=\mathsf Q_0\mathcal C\mathsf Q_0$ and the kernel of $\mathcal C$
is the static particle-hole bubble evaluated at $\bk+\bp$.
If $\lambda_*<0$ is the lowest eigenvalue of $C_\perp$, the constant
in \eqref{eq:T} is
\begin{equation}\label{eq:Cstar}
                     C_*(\mu)=\frac{1}{\rho_0|\lambda_*|}.
\end{equation}

To understand the occurrence of $U^2$ in \eqref{eq:T}, consider for
a moment only the repeated scattering of electrons with opposite
momenta in this eigenspace. At an energy $E$ the leading logarithmic
approximation to the interaction is
\[
             \frac{-U^2|\lambda_*|}
             {1-\rho_0 U^2|\lambda_*|\log(1/E)} .
\]
This calculation suggests \eqref{eq:Cstar}, but loses its validity
precisely at the scale we would like to reach. In
Sections~\ref{loc:3} and~\ref{loc:4} we follow the effective
interaction together with the deformation of the
Fermi surface. We stop the fermionic expansion while the strength
of the attractive interaction, in the normalization of a single scale,
is still small, of order $\sqrt U$.

\paragraph{From electrons to pairs.}
At this point it is convenient to integrate the attractive part of the
interaction by introducing a complex field coupled to the corresponding
pair of fermions. Its relative wave function has been determined by the
preceding integration. It is important to distinguish this pair from
$P_x$, which was fixed at the outset. In Section~\ref{loc:5} we perform the change
of variables in the presence of the sources in \eqref{eq:source}.
After integrating the remaining fermions we can then identify both
the effective action and the terms representing the two original
observables.

The frequencies of the complex field are $2\pi lT$, $l\in\Z$. The
quadratic part of its action can be small at $l=0$ and small momentum,
whereas for $l\neq0$ it stays separated from zero. Denote by $r$ its
bulk value at zero and by $c$ the coefficient of $|k|^2$ at momentum
$Tk$ in the static sector. Let $b/(2T^2)$ be the quartic coefficient
per unit space-time volume on constant fields. Both $b$ and $c$ are
positive and of order one. In Section~\ref{loc:6} we shall see that the spatial
scale on which the quartic interaction becomes important is $q_G^{-1}$,
where
\begin{equation}\label{eq:qG}
                   q_G=\frac{\sqrt b}{c}\,T^{3/2}.
\end{equation}
In these units the side of the torus is $M q_G$. We shall need
estimates for $M q_G\geq1$ with no upper bound on $M q_G$.

\paragraph{The mass of the static field.}
A contraction of two fields in the quartic term contributes to the
quadratic term. We denote by $I$ the bulk contraction in the
normalization of Section~\ref{loc:6}, including the contribution of the
non-static modes. The equation for the temperature is
\begin{equation}\label{eq:temperature}
 \mathcal A_U(T):=\frac cb\biggl(\frac rT+I\biggr)=a,\qquad
                    a=-m+\frac{\log(m)}{2\pi}.
\end{equation}
All coefficients on the left hand side are evaluated at $T$.
The factor $1/T$ in front of $r$ explains why a very accurate
determination of the mass is necessary. More precisely, for two
distinct fixed values $a_1<a_2$ in a bounded interval we shall find
\[
 T(a_2)-T(a_1)\asymp (a_2-a_1)T(a_1)^2
 \qquad (U\downarrow0).
\]
We use the solution in the small window about the pairing scale
specified in Section~\ref{loc:6}, where it is unique. To illustrate
the resolution of this prescription, consider also the target
$a=y+\log(y)/(2\pi)$ with $y$ large and fixed. For sufficiently
small $U$ depending on $y$, a separate expansion gives exponential
decay of the electronic pair correlation and a vanishing limiting
helicity modulus.\footnote{See \emph{The repulsive two-dimensional
Hubbard model. Electronic estimates on the cold branch}, unpublished
manuscript, Appendix~C, Theorem~C.5, \emph{The electronic trace at
positive target}.} We shall use only the temperature equation for
the comparison of the two regimes. The infrared analysis below
concerns \eqref{eq:temperature} with $m$ large.

\paragraph{Radial and angular fluctuations.}
In the rescaled variables we expect the modulus of a local average
of the static field to be close to $\sqrt m$. Taking the argument of the field at
each lattice site would require control of its modulus on a much finer
scale. We therefore take averages on cells of side $n$ in electronic
units, with $nq_G$ of order $m^{-1/2}$, and fix their directions.
In Sections~\ref{loc:9}--\ref{loc:11} we integrate the fluctuations at fixed directions.
The exceptional regions, in which the expansion about the radial
minimum fails, have to be integrated as well. In particular we need
bounds on their contributions for each choice of the surrounding
angles, before averaging over the latter.

\paragraph{The long distance behaviour.}
Consider two cells separated by a distance $R$ in cell units. If their
phases were given by a real Gaussian field $\theta$ of stiffness $D$,
the elementary identity
\[
 \mathbb E\,\e^{\ii(\theta_x-\theta_y)}
     =\exp\biggl\{-\frac12\mathbb E(\theta_x-\theta_y)^2\biggr\}
\]
would give the power $R^{-1/(2\pi D)}$, since the variance of the
difference grows as $(\pi D)^{-1}\log(R)+O(1)$ in the plane.
The actual phases take values on the circle. Lifting their differences
to the real line gives integer circulations around plaquettes and
around the two cycles of the torus. In Section~\ref{loc:13} we carry out this
decomposition and identify the Gaussian part of the measure.

In Sections~\ref{loc:14} and~\ref{loc:15} we integrate the fluctuations on successively larger
length scales. Each integration changes the coefficient of the
quadratic interaction. We have to prove that the changes are summable
and that the remaining interactions, including the contributions of
vortices, admit bounds uniform in the number of integrations. There
is also a geometrical difficulty. Even if $n$ is fixed once and for
all, $M$ need not be a multiple of $n$. Writing $M=nB+r_0$, with
$0\leq r_0<n$, we first allow an arbitrary number $B$ of cells along
each direction. We then distribute the $r_0$ additional sites among
$r_0$ intervals of length $n+1$ on each axis. We compare the resulting
local interactions on the same torus, keeping $T$ fixed.

\paragraph{Return to the electronic observables.}
In Section~\ref{loc:16} we compute the response to the twist. The sum over the
two winding numbers gives \eqref{eq:Y} with the limiting stiffness
$D_\infty$. In Section~\ref{loc:17} we follow the two insertions of $P_x$ and
$P_y^\dagger$. Until the integration scale is comparable with their
separation, each insertion can be studied separately up to a controlled
error. The product of their leading coefficients determines the
amplitude. Its strict positivity requires following the sign and the
size of the projection of the electronic pair onto the attractive
mode. An upper bound on the correlation would leave open the possibility
that this projection disappears in the successive integrations.

Finally, in Section~\ref{loc:18} we collect the results for the original Gibbs
state. The construction singles out temperatures at which the three
properties stated above hold. The location of a transition temperature
and the behaviour as $T\downarrow0$ at fixed $U$ remain open.

\clearpage

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Part I — From repulsive electrons to Cooper pairs}
{\centering\Large\bfseries Part I — From repulsive electrons to Cooper pairs\par}
\medskip

\section{The origin of the attractive interaction}\label{loc:2}\label{sec:origin}

Let us come back to the choice of the observable in \eqref{eq:singlet}.
A first attempt at understanding this choice would be to compute the
first correction to the free pair susceptibility. In doing so we meet
two effects of the interaction. Even an electron which does not scatter
off its partner feels the change in the energy due to all the other
electrons. We shall first separate these two effects in a calculation
on a finite lattice. We shall then ask which relative wave function
gives the largest attraction.

\needspace{7\baselineskip}

\subsection{The Cooper channel}\label{loc:2.1}

We use the convention that the momentum of the up spin is written
first. For a pair of total momentum zero we thus specify a state by
$(\bk,-\bk)$. Interchanging the spins in \eqref{eq:cooper} and changing
$\bk$ into $-\bk$ shows that even functions describe singlets. When
we restrict the two momenta to the free Fermi surface the natural
scalar product is the one in \eqref{eq:surface}. We denote it by
$(f,h)_0=\int\bar f h\,\dd\nu_0$.

\paragraph{The free susceptibility.}
Write $n_T(s)=(1+\e^{s/T})^{-1}$ and $n_k=n_T(\xi(\bk))$. For two
real even trigonometric polynomials $f,h$, let $X_M(f,h)$ denote the
free susceptibility in \eqref{eq:cooper} with $B_h^\dagger$ as the
second insertion. For $0<\tau<\beta$ the two spin contractions give
$M^{-2}\sum_{\bk} f(\bk)h(\bk)(1-n_k)^2\e^{-2\tau\xi(\bk)}$.
Consequently
\begin{equation}\label{eq:pairfree}
 X_M(f,h)=\frac1{M^2}\sum_{\bk} f(\bk)h(\bk)g_\beta(\xi(\bk)),
 \qquad g_\beta(s)=\frac{\tanh(\beta s/2)}{2s},\quad
 g_\beta(0)=\frac\beta4 .
\end{equation}
The prescription at zero matters whenever the free curve meets the grid.

\begin{proposition}\label{prop:free}
At fixed $\mu$ as in \eqref{eq:mu}, taking the thermodynamic limit
first, we have
\[
 \lim_{M\to\infty}X_M(f,h)=\rho_0(f,h)_0\log(1/T)+C_{f,h}(\mu)+O(T^2).
\]
\end{proposition}
\begin{proof}
At positive temperature the summand is continuous. In the limiting
integral use $s=\xi(\bk)$ on a tube $|s|<a$ and call the resulting
density, including $fh$, $D(s)$. By \eqref{eq:surface},
$D(0)=\rho_0(f,h)_0$. The constant part contributes
$D(0)\int_0^{a/T}\tanh(u/2)\,\dd u/u$. Subtracting $1/u$ for $u>1$
leaves an integrable function with exponentially small tail. Since
$D(s)+D(-s)-2D(0)=O(s^2)$, the error in replacing $\tanh(s/(2T))$
by one in the remaining integral on $(0,a)$ is bounded by
$C\int_0^a s\e^{-s/T}\,\dd s$. Outside the tube the error is
exponentially small.
\end{proof}
In particular the free gas already has a logarithm in the diagonal
channel. This is a divergence as $T$ tends to zero. At each fixed $T$
the free susceptibility has a finite thermodynamic limit.

\needspace{7\baselineskip}

\subsection{The second-order effective interaction}\label{loc:2.2}

\paragraph{Perturbation of the free response.}

Denote the interacting version of $X_M$ by $\chi_M(f,h)$ and let
$\bar n=M^{-2}\sum_{\bk}n_k$ be the free density per spin. At fixed
$M,T,\mu$ we claim that
\begin{equation}\label{eq:hartree}
 \partial_U\chi_M(f,h)\bigr|_{U=0}
 =-\bar n\,\partial_\mu X_M(f,h)-X_M(f,1)X_M(1,h).
\end{equation}
Indeed, differentiation of the trace with the two operators in it
inserts the negative of the interaction integrated over the time
circle, with its expectation subtracted. Write, at each site,
\[
 n_\uparrow n_\downarrow
 =\bar n(n_\uparrow+n_\downarrow)-\bar n^2
       +(n_\uparrow-\bar n)(n_\downarrow-\bar n).
\]
The first term gives precisely the chemical potential derivative in
\eqref{eq:hartree}, including the derivative of the time evolution.
Here $\bar n$ is held fixed in the insertion. For the last term the
subtractions cancel contractions at the vertex itself. Each of the
four operators must then be contracted with an external operator.
Ordering the interaction as $c^+_\uparrow c^+_\downarrow
c^-_\downarrow c^-_\uparrow$ gives two nested pairs on either side.
The two Fourier normalizations $M^{-1}$ at the vertex cancel the site
sum. For fixed external time $\tau$ we obtain, before the overall
minus sign,
\[
 \int_0^\beta K_{f,1}(\tau-s)K_{1,h}(s)\,\dd s,\qquad
 K_{f,h}(s)=\big\langle B_f(s)B_h^\dagger\big\rangle_{M,U=0}
 \quad(0<s<\beta),
\]
with periodic extension since both fermions cross the time boundary
together. Integration in $\tau$ proves \eqref{eq:hartree}.

Reflection gives $X_M(\fd,1)=0$ on every grid. Thus the whole first
derivative in the diagonal channel comes from the density shift.
To study scattering we remove the four external propagators from the
connected four-point function and omit corrections on a single
external line. We choose the sign of the resulting proper vertex so
that its first term is $U$.

We evaluate this vertex between pairs
$((\omega,\bk),(-\omega,-\bk))$ and
$((\omega',\bp),(-\omega',-\bp))$. The frequencies are odd multiples
of $\pi T$. Put $\mathbf Q=\bk+\bp$, $\Omega=\omega+\omega'$,
$A=\xi(\mathbf q)$ and $B=\xi(\mathbf q-\mathbf Q)$.
Its polynomial through degree two is
\begin{equation}\label{eq:vertex2}
 \Gamma^{[2]}=U-U^2X_M(1,1)+U^2\chi_{T,M}(\Omega,\mathbf Q),
 \quad
 \chi_{T,M}(\Omega,\mathbf Q)=
 \frac1{M^2}\sum_{\mathbf q}\frac{n_T(A)-n_T(B)}{B-A+\ii\Omega}.
\end{equation}
At $B=A$ the summand is $-n_T'(A)$ for $\Omega=0$ and zero otherwise.

In Figure~\ref{fig:contractions} the arrows point from a creation
operator to an annihilation operator.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/02-contractions.pdf}
 \caption{The two contractions in \eqref{eq:vertex2}. The numbers
identify the slots left external at each vertex. The internal
arrows have the same orientation in the first graph and opposite
orientations in the second.}\label{fig:contractions}
\end{figure}

\paragraph{The two contractions.}
Number the operators at the two vertices from 1 to 8, using the order
in the proof of \eqref{eq:hartree}. A single line joining the vertices
leaves an external self-energy correction. With two joining lines we
can leave slots $(1,2,7,8)$ or $(1,6,3,8)$ external, up to interchange
of the vertices. A direct particle-hole contraction with both external
legs of the same spin at one vertex would join different spins.
The two assignments of the vertices cancel the factorial in the
second cumulant. For the first list the permutation to the front is
even and the remaining contractions are nested. The overall minus sign
of the second cumulant gives the second term of \eqref{eq:vertex2}.
For the crossed list the permutation is odd and one line is reversed.
With $G_A(\nu)=(A-\ii\nu)^{-1}$ the two internal sums are
\[
 T\sum_\nu G_A(\nu)G_A(-\nu)=g_\beta(A),\qquad
 -T\sum_\nu G_A(\nu)G_B(\nu-\Omega)
       =\frac{n_T(A)-n_T(B)}{B-A+\ii\Omega}.
\]
The first identity is the time integral in \eqref{eq:pairfree}.
For the second, subtract the two single propagators and divide by
$B-A+\ii\Omega$. The common left time limit of a single propagator
is $-n_T(A)$ at energy $A$, and the frequency shift leaves this
prescription unchanged. The difference is absolutely summable.
Taking the limit at equal energies proves the stated convention.

\paragraph{Restriction to zero mean.}
The first two terms of \eqref{eq:vertex2} are independent of both
relative momenta. They disappear between $\mathsf Q_0$ and
$\mathsf Q_0$ in the angular representation. In order to identify
the third term we first let $M$ tend to infinity at fixed $T$ and
then consider the low temperature limit. The calculation so far is
a computation of coefficients. Its remainder at fixed $M,T$ gives
no control at the temperatures of Theorem~\ref{thm:main}.

\needspace{7\baselineskip}

\subsection{The static particle-hole bubble}\label{loc:2.3}

Let $\chi_T$ denote the integral obtained from $\chi_{T,M}$ and take
$\bk,\bp\in\Sigma_{-1}$. In the static case write the divided difference
as the integral of $-n_T'((1-s)A+sB)$ over $0\leq s\leq1$.
Translating the integration variable separately in the two coordinates
puts the interpolated energy in the form
\[
 2-\mu-\sum_{i=1}^2 r_i\cos q_i,\qquad
 r_i^2=1-4s(1-s)\sin^2(Q_i/2),\qquad e=r_1+r_2-2+\mu .
\]
Since $\mathbf q=\bk$ before translation is a common zero, $e\geq0$.
Moreover $r_i\geq1-\mu+e$. With $y_i=2\sqrt{r_i}\sin(q_i/2)$ the
energy becomes $|y|^2/2-e$ and the Jacobian of the inverse map is
$\prod_i(r_i-y_i^2/4)^{-1/2}$. It is uniformly bounded in a fixed
neighbourhood of the zero level. The function $e(s)$ is analytic and
$e(0)=\mu$, so the exceptional values $e=0$ have zero measure.
Using $-n_T'$ as an approximate identity in $|y|^2/2$ now gives
\begin{equation}\label{eq:level}
 2\pi\chi(\bk+\bp)=
 \int_0^1\dd s\int_{S^1}\prod_{i=1}^2
       (r_i-e n_i^2/2)^{-1/2}\,\dd m(n),
 \qquad \dd m=\frac{\dd\theta}{2\pi}.
\end{equation}
Here $\chi$ is the limit of $\chi_T(0,\cdot)$. To justify the limit,
the integral on the neighbourhood is bounded by a constant times
$\int -n_T'=1$ and the contribution from its complement is
exponentially small. In particular $\chi(0)=\rho_0$.

\paragraph{In which norm can we take this limit?}
At $\mathbf Q=0$ every nonzero bosonic frequency gives zero, even
along a sequence tending to zero. This prevents a uniform pointwise
comparison. For a kernel $A$ we use instead
\[
 \|A\|_{\mathcal S}=\max\Bigl\{
  \sup_\theta\|A(\theta,\cdot)\|_{L^2(\nu_0)},
  \sup_\varphi\|A(\cdot,\varphi)\|_{L^2(\nu_0)}\Bigr\}.
\]
It bounds the operator norm and is submultiplicative by Cauchy--Schwarz.
Write $P$ for the free curve in polar coordinates. In this paragraph
$\widehat P$ is a sufficiently small $C^2$ perturbation of $P$. We keep $\nu_0$ on the original angles.

\begin{estimate}\label{est:bubble}
Let $\mathcal C$ have kernel $\chi(\bk+\bp)$. In the bulk crossed
product restrict both free lines smoothly to energies and frequencies
above width $d$, using the complementary cutoff of Section~\ref{loc:3}.
Denote the result at transfer $\widehat P(\theta)+\widehat P(\varphi)$
by $\mathcal C_{T,d}$. For $L(x)=\sqrt{x\log(\e/x)}$, $L(0)=0$,
and $\zeta=2\pi T+|\Omega|+\|\widehat P-P\|_\infty\leq1$,
\[
 \|\mathcal C_{T,d}-\mathcal C\|_{\mathcal S}
       \leq C_\mu\{L(d)+L(\zeta)\},\qquad 0\leq d\leq1 .
\]
\end{estimate}
\begin{proof}
Split the two lines into smooth shells of widths $x\leq y$ in
geometric progression, interchanging the lines if necessary. The narrower one has momentum area $O(x)$
and frequency mass $O(x)$, since a nonempty fermionic shell has
$x\geq cT$. The lines cost $C/x$ and $C/y$. At fixed angles this
gives $Cx/y$. Averaging over one external and the narrow internal
angle gains a factor $Cy\log(\e/y)$.

Here are details of this last geometric fact. Up to errors $O(y)$
the condition is that $P(\alpha)-\widehat P(\varphi)-a$ belong
to the free curve, with $a$ fixed. Use signed distance in its tube.
A zero with vanishing angular gradient for the unperturbed curves
requires three parallel tangents. By strict convexity and central
symmetry the three points are equal up to sign. In arc length
coordinates the Hessian, up to an overall sign and the common
curvature, is a diagonal matrix with entries $\pm1$ plus a rank one
matrix $vv^t$, $v_i=\pm1$. Its determinant is odd and nonzero.
The assertion follows also for small perturbations. Indeed, near each
such point the gradient is locally invertible with uniform bounds.
Where its size is comparable to $r$, the relevant patch has diameter
$O(r)$ and is covered by a bounded number of squares of side $cr$
on which one derivative is bounded below in modulus by $c'r$.
Integration along that direction costs area $O(y)$ per square.
Sum over dyadic $r\geq\sqrt y$ and use area $O(y)$ below that size.
Compactness gives finitely many patches and the regular part costs
$O(y)$. The same argument applies with the internal lines exchanged.

Interpolating the resulting row and column $L^1$ bounds with the
pointwise bound gives $C(x/y)L(y)$. Summing first over $y\geq x$
and then over $x\lesssim d$ costs $CL(d)$. For the full product
discard widths $x\lesssim\zeta$ in both the discrete and continuous
frequency integrals at cost $CL(\zeta)$. On the other shells compare
on each frequency interval of length $2\pi T$ centred at the sampled
frequency. One derivative on a line costs at most an additional
$C/x$, so moving the arguments and passing to the integral costs
$C\sum_{x\gtrsim\zeta}(\zeta/x)L(x)\leq CL(\zeta)$.
For a line outside the low energy tube the bound with a narrow
partner is $Cx$, and for two ultraviolet lines the derivative is
integrable at large frequencies. The continuous limit is identified
by taking $\Omega=0$, $\widehat P=P$ in the same comparison. The pointwise limit in
\eqref{eq:level} agrees almost everywhere with the $L^2$ limit on every row and column.
\end{proof}

\needspace{7\baselineskip}

\subsection{Spectral analysis of the Cooper kernel}\label{loc:2.4}

We have reduced the problem of finding the most attractive pair to a
spectral problem on a closed curve. Although our observable is even,
it will be useful to compare the minimum with \emph{all} the other
eigenvalues, including the odd ones. We therefore keep the kernel
$\chi(\bk+\bp)$ in the fixed spin order. On even functions averaging
it with $\chi(\bk-\bp)$ leaves the operator unchanged.

The slightly larger interval below applies only to the static calculation.
The fermionic expansion uses \eqref{eq:mu} throughout.
\begin{theorem}\label{thm:gap}
Let $0<\mu\le x=3/10$, $t=\mu/x$, $\delta=10^{-6}$. The restriction of
$2\pi C_\perp$ to the zero mean space and the operators
$2\pi\mathcal C+\gamma\mathsf P_0$, $\gamma\ge0$, have the same simple
lowest eigenvalue $\ell=2\pi\lambda_*$. Its eigenspace has symmetry
$B_2$. With $b_*(\mu)=1562.5+2000\mu+1700\mu^2+1400\mu^3$,
\begin{equation}\label{eq:gap}
 \ell\le-\delta\mu^2 b_*(\mu),\qquad
 \inf(\sigma\setminus\{\ell\})\ge-81\delta t\mu^2 ,
\end{equation}
where $\sigma$ is the spectrum of the operator under consideration.
\end{theorem}

\begin{proof}
The following choice of coordinates explains why the diagonal pair
is particularly convenient. Parametrize the free curve by
$2\sin(k_i/2)=\sqrt{2\mu}\,c_i$, $c=(\cos\theta,\sin\theta)$, and put
\[
 D=\sqrt{1-\mu/2+(\mu^2/16)\sin^2(2\theta)},\qquad
 \bar J=\int D^{-1}\dd m,\qquad w=(\bar J D)^{-1}.
\]
The Jacobian of the change to the energy circle is $1/D$. Hence
$\bar J=2\pi\rho_0$, $\dd\nu_0=w\dd m$, and
\begin{equation}\label{eq:weightmode}
 w\fd=\frac{\mu}{\bar J}\sin(2\theta),\qquad
 \max(w,1/w)\le\frac{1-\mu/4}{\sqrt{1-\mu/2}}
        \le1+\mu^2/27< W=1.004 .
\end{equation}
Thus we can make the trial function a single Fourier mode by putting
$h=w\psi$ in the Rayleigh quotient. With $\mathcal K$ the kernel
\eqref{eq:level} acting in $\dd m$, this quotient becomes
\[
 \frac{(h,\mathcal K h)+\gamma|\int h\,\dd m|^2}
      {\int |h|^2/w\,\dd m}.
\]
For the compression impose $\int h\,\dd m=0$. From now on in this
proof scalar products are in the flat measure.

\paragraph{The separating test.}
Let $q_j=\sqrt2\sin(j\theta)$, $q=q_2$. The two estimates needed
on the numerator are
\begin{align}
 -(q,\mathcal K q)&\ge
    (1+\mu^2/27)\delta\mu^2 b_*(\mu),\nonumber\\
 (h,\mathcal K h)&\ge-80.001\delta t\mu^2\|h\|^2
                         \qquad(h\perp q).\label{eq:twoforms}
\end{align}
We give the finite arithmetic for these and the two column estimates
below in Appendix~\ref{app:spec}. Notice that the constraint is on
$w\psi$, and that the positive penalty vanishes on the trial function.
The continuous symmetric kernel gives a compact self-adjoint operator.
Its negative minimum is attained. A spectral space of dimension two
strictly below the second bound of \eqref{eq:gap} would contain a
nonzero vector satisfying the constraint, in contradiction with
\eqref{eq:weightmode} and \eqref{eq:twoforms}. This proves simplicity.

The symmetries of the square commute with the operator and with $w$.
They must act on the lowest line by the same signs as on $q$,
since the scalar product with $q$ in the flat representation does
not vanish. This is precisely $B_2$. On this sector all the operators
in the statement agree, proving the assertion.
\end{proof}

\needspace{7\baselineskip}

\subsection{The \texorpdfstring{$d_{xy}$}{dxy}-wave channel}\label{loc:2.5}

Let us make explicit what we have learnt about the wave function.
Choose the angle on the energy circle as in \eqref{eq:weightmode}.
Reflection in the horizontal axis changes the sign, inversion
preserves it and interchange of the two axes preserves it.
The first two conditions allow only the sines of even indices.
Since
\[
  \sin\bigl(2j(\pi/2-\theta)\bigr)=(-1)^{j+1}\sin(2j\theta),
\]
the third leaves the indices $2,6,10,\ldots$. The same restrictions
hold after multiplication by $w$. Thus the designation $d_{xy}$
still allows infinitely many wave functions.

There is a useful distinction here. The trial function
$\fd$ becomes a pure sine after multiplication by $w$, whereas
the lowest eigenfunction can have higher harmonics. In particular
one could satisfy all three symmetries and have zero scalar product
with $\fd$. To detect the attraction with the particular four bonds
of \eqref{eq:singlet} we must estimate this scalar product.

\needspace{7\baselineskip}

\subsection{The physical pair operator}\label{loc:2.6}

\begin{corollary}\label{cor:overlap}
Let $u_*$ be a real unit eigenfunction of $C_\perp$ at $\lambda_*$ in
$L^2(\nu_0)$ and let $\widehat f_{\mathrm{d}}=\fd/\|\fd\|_{L^2(\nu_0)}$.
We can choose the sign of $u_*$ so that $(\widehat f_{\mathrm{d}},u_*)_0>0$.
With this choice
\[
 1-|(\widehat f_{\mathrm{d}},u_*)_0|^2<10^{-5}t^4,\qquad
 \bigl\|u_*/\widehat f_{\mathrm{d}}-1\bigr\|_\infty<t^2/40 .
\]
The quotient is defined on the axes by continuity.
\end{corollary}
\begin{proof}
Write $h=wu_*/\|wu_*\|=\alpha q+v$, $v\perp q$, using the flat
norm. We have $\mathcal K h=\ell h/w$. Only the sines of indices
$2,6,10,\ldots$ occur. By Appendix~\ref{app:spec}, on the span of
$q_6,q_{10},q_{14},\ldots$ the restricted form is bounded below by
$-19\delta\mu^2$ times the squared norm, and
$\|(1-qq^*)\mathcal K q\|\le0.00227\,\delta\mu^2t^2 b_*(\mu)$.
The variance of $\sin^2(2\theta)$ in $q^2\dd m$ is $1/16$, by
integrating the even sine powers. Subtracting the value of $\bar J D$
at the mean $3/4$ of this variable gives
$\|(1-qq^*)(q/w)\|\le\mu^2/[128(1-\mu/2)]$.
Testing the eigenvalue equation against $v$ and dividing by $|\ell|$
therefore gives
\[
 (1/W-19/1562.5)\|v\|
 \le(0.00227+9/10880)t^2,\qquad \|v\|<0.00315t^2 .
\]
The squared relative distance to the line of $q$ in the measure
$\dd m/w$ is at most $W\|v\|^2$ by the ratio of the maximum to
the minimum of $D$. This proves the first assertion and justifies
the choice of sign.

For the second let $R=(1-qq^*)\mathcal K h$ and
$J_a=(a,a/w)$. The eigenvalue equation gives
\[
 \frac{u_*}{\widehat f_{\mathrm{d}}}=
 \sqrt{\frac{J_q}{J_h}}\,w\biggl((q,h/w)+\frac{R}{\ell q}\biggr).
\]
The last estimate of Appendix~\ref{app:spec} bounds the continuous
quotient $R/q$ by $16.2\delta\mu^2t^2$. The oscillation of $w$ is
at most $\mu^2/27$. The mean of the displayed ratio in
$\widehat f_{\mathrm{d}}^2\dd\nu_0$ differs from one by at most $10^{-5}t^4$.
Adding the oscillation costs at most
$W^2(1/300+32.4/1562.5)t^2$, which proves the claim.
\end{proof}

We can now read the sign and the scale of the effect from the same
calculation. A logarithmic energy interval of length $\log(4)$ gives
a free pair factor $w_0=\rho_0\log(4)$. Iterating only the leading
interaction would replace its inverse strength by
$(w_0|\lambda_*|U^2)^{-1}-j$ after $j$ such intervals. This gives
$t_*=(w_0|\lambda_*|)^{-1}$ and $t_*\log(4)=C_*$ in \eqref{eq:Cstar}.
The number of integrations suggested by this argument is of order
$U^{-2}$. An error estimate for a fixed number of integrations would
therefore miss the effect we want to prove.

\clearpage

\section{The fermionic multiscale expansion}\label{loc:3}\label{sec:flow}

It is useful to ask first how far one can get by estimating each
correction to the four-point interaction separately. As long as this
interaction is of order $U$, the correction due to a single energy
shell is bounded by $CU^2$. After $j$ integrations the corresponding
bound is $U+CjU^2$. It ceases to be useful already for $j$ of order
$U^{-1}$, when the attraction found in Section~\ref{sec:origin} has
barely changed. The difficulty comes in part from estimating the
repulsion. Successive scatterings of a pair in the constant state
reduce its strength. We have to take advantage of this fact well
before the attraction becomes appreciable.

The simplest case already suggests the argument. If $x$ is an
eigenvalue of the interaction, repeated scattering with a pair
weight equal to one gives $x-x^2+x^3-\cdots=x/(1+x)$ for $|x|<1$.
After $j$ steps the answer is $x/(1+jx)$. Thus an initial positive
eigenvalue of order $U$ is reduced to order $U^2$ by the time an
initial negative eigenvalue of order $U^2$ has changed by a fixed
factor. We shall first identify the operator for which the weight
is one, and then estimate the error of this simple evolution on
the whole interval. The error has to be controlled also for
momenta off the Fermi surface, since these are the momenta which
enter the next integration.

\needspace{7\baselineskip}

\subsection{The Grassmann representation}\label{loc:3.1}

We shall use the same representation for the partition function and
for the correlations. Write $\mathcal V=\beta M^2$, $k=(\omega,\bk)$,
$\omega\in(2\Z+1)\pi T$ and
\[
 \int\dd k=\mathcal V^{-1}\sum_{\omega,\bk},\qquad
 D_{-1}(k)=\xi(\bk)-\ii\omega .
\]
In the bulk we replace $M^{-2}\sum_{\bk}$ by
$\int\dd^2\bk/(2\pi)^2$. Our convention for the inverse Fourier
transform of an annihilation field is $\e^{-\ii\omega\tau+\ii\bk\cdot x}$,
with factor $\mathcal V^{-1/2}$ in a sum. For a creation field we
use the opposite phase. We denote by $\mathbb E_C$ the normalized
Grassmann expectation with contraction
$\mathbb E_C\psi^-_{k,\sigma}\psi^+_{k',\sigma'}=
\delta_{kk'}\delta_{\sigma\sigma'}C(k)$. All the other moments are
defined by antisymmetry and Wick's rule.

\begin{lemma}\label{lem:trace}
Let $W$ denote the integral over time and the sum over sites of
$\psi^+_\uparrow\psi^+_\downarrow\psi^-_\downarrow\psi^-_\uparrow$.
Then
\[
 Z_M=Z_M^{(0)}\mathbb E_{1/D_{-1}}\e^{-UW},
 \qquad Z_M^{(0)}=\prod_{\bk}(1+\e^{-\beta\xi(\bk)})^2 .
\]
In contracting a density the annihilation--creation propagator is
evaluated at $0^-$.
\end{lemma}
\begin{proof}
Put $H_0=H_M|_{U=0}$. Differentiating $\e^{tH_0}\e^{-tH_M}$
and iterating the integral equation up to $\beta$ gives the ordered
integrals of the interaction in the free state. At fixed $M,\beta$
the operator norm series converges by the volume $\beta^q/q!$ of the
ordered simplex. For $[H_0,a]=\lambda a$ and an odd word $R$,
cyclicity gives
$(1+\e^{\beta\lambda})\langle aR\rangle_0=\langle\{a,R\}\rangle_0$.
Expanding the anticommutator proves Wick's rule by induction. At
$0<\tau<\beta$ the contraction equals
$\e^{-\tau\xi}/(1+\e^{-\beta\xi})$, with Fourier coefficient
$1/D_{-1}$. Its antiperiodic continuation has value $-n_T(\xi)$
at $0^-$. Interchanging the fields gives the required positive
occupation. This prescription also defines the infinite frequency
sum in the exponential.
\end{proof}

For \eqref{eq:source} we add to the exponent the time integral of
$\sum_x(\eta_x P_x^\dagger+\bar\eta_x P_x)$ with the fields in the
order of \eqref{eq:singlet}. For prescribed times we use two commuting
parameters $\eta_1,\eta_2$, $\eta_i^2=0$, multiplying the two individual
insertions. The proof applies between successive insertion times,
including the specified one-sided limits. For \eqref{eq:twist} one
can equivalently add the bilinear with coefficient
$-\{\xi(\bk+\phi e_1/(2M))-\xi(\bk)\}$ to the exponent. This last
formula retains the second derivative of the dispersion.

\needspace{7\baselineskip}

\subsection{The multiscale decomposition}\label{loc:3.2}

Choose a nonincreasing Gevrey function $H$ of order two, equal to one
up to $e_0/4$ and zero from $e_0$ onwards. We take $e_0$ small enough
that the spatial tube $|\xi|\le 2e_0$ has regular strictly convex
level curves. Let
\begin{equation}\label{eq:shell}
 d_j=4^{-j},\quad e_0d_{N+1}<\pi T/2\le e_0d_N,\quad
 c_0=H(|D_{-1}|),\quad C_>=\frac{1-c_0}{D_{-1}} .
\end{equation}
The last integration has label $N$. We use $n_{\mathrm{end}}=N+1$ for
the resulting index. Indeed $|\omega|\ge\pi T$ and the coefficient
of the imaginary part stays larger than $1/2$ on the relevant tube.
The decomposition at subsequent scales will depend on the quadratic
term generated by the preceding integration.

Near a point of the curve a tangential displacement of order
$\sqrt t$ produces a normal displacement of order $t$. We therefore
divide the annulus of width $t=d_j$ into sectors as in
Figure~\ref{fig:sectors}, with widths
$t,t,\sqrt t$ in frequency, normal and tangential coordinates. We
use smooth overlapping partitions with bounded overlap. The grid
is obtained by restricting these same functions. In estimates on
external variables we allow a fixed enlargement of the boxes, called the tests,
always imposing conservation. A line of size $C/t$ on one such
box has Fourier mass at most $Ct^{3/2}$, since the box has volume
$O(t^{5/2})$. On the grid we use this bound only for $Mt\gtrsim1$
so that the counting measure obeys the same volume estimate. Its integrated absolute value in position space will
cost $C/t$. The distinction is important. Only the lines of a tree
connecting the vertices have to be integrated in position space.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/03-sectors.pdf}
 \caption{A spatial section of a shell, drawn schematically. In
tangent coordinates a sector of tangential width of order
$\sqrt t$ stays within a normal distance of order $t$ of the
tangent. The frequency interval has width of order $t$.}\label{fig:sectors}
\end{figure}

\needspace{7\baselineskip}

\subsection{The ultraviolet integration}\label{loc:3.3}

For clarity we specify the norm used also in the following
integrations. Eliminate a momentum by conservation, fix the
corresponding position at zero and let $X$ be the list of positions,
including this origin. Put
\begin{equation}\label{eq:variation}
 \|K\|_{t,r;\lambda}=
 \int(1+t\operatorname{\sysr{diam}}X)^r\e^{\lambda l(X)}
                  \dd|K^\vee|(X),\qquad
 \|K\|_{t,r}=\|K\|_{t,r;0}.
\end{equation}
Distances are the shortest periodic distances. Only space enters
$l(X)$, the infimum of the sums of $|x-y|^{1/4}$ over the edges of
a tree joining the spatial points, with extra vertices allowed.
Time enters the diameter. We include delta functions in the measure.
On a box we take an extension agreeing on the conserving arguments
there, with all weights imposed together. We write $\mathcal W$ for
the unweighted variation. A linear substitution pushes the measure
forward by the transpose. In particular a difference quotient in a
physical argument costs $C/t$ and one moment, also on the grid by
$|\e^{\ii a}-1|\le |a|$.

\begin{proposition}\label{prop:uv}
Define $f_>$ and $V_0(0)=0$ by
\[
 -\log\Bigl(\mathbb E_{C_>}\e^{-UW(\zeta+\psi)}\Bigr)
       =\mathcal V f_>+V_0(\psi),
 \qquad V_0=\psi^+n_0\psi^-+\Lambda_0+R_0 ,
\]
where the expectation acts on $\zeta$, $\Lambda_0$ is quartic and
$R_0$ starts at degree six. With $a_>=C_>(0^-,0)$ we have
\[
 f_>=Ua_>^2+O(U^2),\quad n_0=-Ua_>+O(U^2),\quad
\]
\[
 \Lambda_0=UW+O(U^2),\quad
 \|[R_0]_{2l}\|_{1,6;\lambda_0}\le (CU)^{l-1},\quad l\ge3 .
\]
The kernel errors have the same norm for some $\lambda_0>0$,
uniformly in $M,\beta\ge1$.
\end{proposition}
\begin{proof}
The first cumulant gives the three displayed coefficients by
Lemma~\ref{lem:trace}. To bound the others, write
$C_>=A+R$, $A=(1-\ii\omega)^{-1}$. Off the transition region
at large frequency the difference is
$(1-\xi)/[(\xi-\ii\omega)(1-\ii\omega)]$. Thus the derivatives of
$R$ of order $p$ in one spatial component and up to order eight in
frequency cost $C^{p+1}(p!)^2/(1+\omega^2)$. In the compact region
this follows by the cutoff at the origin. Integrating by parts with
$p=\lfloor c\sqrt{|x|}\rfloor$ in the larger component gives the
bound $C\e^{-c'\sqrt{|x|}}(1+|\tau|)^{-8}$ before periodization.
The inverse transform of $A$ is $\delta_{x,0}\mathbf{1}_{\tau>0}\e^{-\tau}$.
Both bounds are integrable with the weights in the statement, also
after signed periodization.

We recall how the factorial in the exponential is used. In each
connected pairing of $q$ vertices give the intervertex lines
independent uniform labels in $[0,1]$ and select a spanning tree
by decreasing labels, skipping cycles. Given the tree labels a
remaining line has to have label smaller than the minimum on the
path joining its ends. The matrix of these minima, with diagonal
one, is positive. It is the integral from zero to one of the
matrices of membership in the same component above a threshold.
Thus, after the tree fields are chosen, summing the remaining
pairings gives a determinant with extra scalar products of unit
vectors. This argument applies to the logarithm since the expansion
of the exponential of connected pairings partitions all pairings
according to their components.

For $R$ a minor of size $a$ costs $C^a$ by the Gram inequality,
splitting the absolute Fourier multiplier equally between the
two vectors. For $A$ use the ordered free trace at energy one on
the Fock space over the span of the site, spin and interpolation
vectors. The fields have norm at most one. For the circular time
gaps $s_i$ use the trace Hölder inequality with exponents $\beta/s_i$
and the operator norm for zero gaps. The product of the norms of
$\e^{-s_i N'}$, with $N'$ the number operator, is exactly the free
trace in the denominator. Expansion in complementary minors now
gives $C^a$ for the sum of the two covariances.

Integrate the tree from its leaves. The weights on its edges
dominate the output weight by the triangle inequality. There are
at most $q^{q-2}$ labelled trees for $q\ge2$ and $C^q$ field
choices, so dividing by $q!$ leaves an exponential bound. At most
$4q-2(q-1)$ fields survive. Summing from $q\ge l-1$ gives the last
estimate. Fixing one position in a vacuum graph leaves precisely
$\mathcal V$. These bounds justify the logarithm near zero uniformly
and the bulk coefficients by dominated convergence at fixed order.
\end{proof}

\needspace{7\baselineskip}

\subsection{The effective potentials}\label{loc:3.4}

We can now integrate a second shell. It is important to specify
which quadratic coefficient enters the covariance at this step.
The convolution rule follows by expanding each Wick contraction
as a sum. The remaining normalized covariance is $c_0/D_{-1}$,
and the prefactor is $Z_M^{(0)}\e^{-\mathcal V f_>}$. More generally,
at input $j$ absorb $\psi^+n_j\psi^-$ into $c_j/D_{j-1}$ and put
\begin{align}
 D_j&=D_{j-1}+c_j n_j,\qquad
 c_{j+1}=H(|D_j^{\mathrm{bulk}}|/d_{j+1}),\qquad
 s_j=(c_j-c_{j+1})/D_j,\label{eq:sj}\\
 \mathcal V v_j+V_{j+1}(\psi)
 &=-\log\Bigl(\mathbb E_{s_j}
       \e^{-(\Lambda_j+R_j)(\zeta+\psi)}\Bigr),\qquad V_{j+1}(0)=0 .
 \label{eq:rec}
\end{align}
Here and below the cutoffs are computed in the bulk. The denominators
and kernels in the integral are those of the given torus. The
multiplier and the remaining covariance are
\[
 L_j=\det(1+c_j n_j/D_{j-1})\,\e^{-\mathcal V v_j},
 \qquad c_{j+1}/D_j .
\]
Indeed a single mode contributes $1+C n$ since
$\mathbb E_C\psi^+\psi^-=-C$. The determinant includes both spins.
Writing $\beta_j^{(p)}$ for the generated terms, at the next step
we absorb $c_{j+1}\beta_j^{(2)}$ in $D_{j+1}$ and integrate
$\Lambda_j+\beta_j^{(4)}$ and $R_{j+1}$ with $s_{j+1}$. The vacuum
factor is now multiplied by $L_jL_{j+1}$. This also specifies the
recursion with insertions. Absorb only the unmarked quadratic and
carry the difference of the two negative logarithms, including its
value at zero field. We shall need precisely this value when the
two insertions occur in the same connected graph.

The recursion has two quite different sums. For example a sextic
term can be estimated by summing the absolute values of its
contributions. A quartic term can reappear at every scale with no
dimensional gain. We stop the expansion whenever we encounter such
a term and use its value at that scale. We call such an endpoint
of the expansion a terminal. Here are the estimates on
the expansion that we shall use. We first keep the momenta in
prescribed sectors, then allow the curve on which the sectors
are drawn to change with the scale.

\needspace{7\baselineskip}

\subsection{Momentum sectors and conservation laws}\label{loc:3.5}\label{app:b2}

For an array of bounds on lists of $p$ sectors let
\[
 |A|_F=\max_{|D|=F}\sup_{\theta_D}\sum_{\theta_{D^c}}A(\theta),
 \qquad e(p,F)=\frac52-\frac{3p}4+\frac{F-1}4 .
\]
Thus one and the same majorant must work whichever $F$ labels are
given. We allow also $s$ commuting arguments for the pair fields
of Section~\ref{loc:5}. They occur only after the separation of the attractive
interaction, each with a two-leg vertex uniformly bounded
per list in the same six-moment norm, with its transfer mask in
place, for all commuting frequencies. The transfer is bounded
by a constant times the width at separation.

\begin{estimate}\label{est:sector}
Suppose the current quartics on the enlarged tests have six-moment
bound $Cv$ up to the last input used, and the higher initial kernels
satisfy Proposition~\ref{prop:uv} with $U\le Cv$. Assume the line
bounds $C/t$ with six moments and $Ct^{3/2}$ in Fourier mass per
sector. For the marked estimates assume also that $v$ times the
number of remaining steps is bounded and the transfer width is
$o(\sqrt T)$. At order $a$ the arrays in \eqref{eq:variation}
with $r=6$, $\lambda=0$ satisfy
\begin{align}
 |A^{[a]}_{p,0}|_F&\le (Cv)^a t^{e(p,F)}
             &&(p\ge2,\ F=1,3,5),\nonumber\\
 |A^{[a]}_{p,s}|_F&\le (Cv)^a C^s t^{e(p,F)-s}
             &&(p\ge2,\ s\ge1,\ F=1,3),\label{eq:sector}\\
 A^{[a],\mathrm{inc}}_{0,s}&\le (Cv)^a C^s t^{2-s}
             &&(s\ge2).\nonumber
\end{align}
The last line is an increment at one active scale.
For $s=2$ its bound is independent of $t$ and has to be summed
over the active scales. Use $F\le p$. Count each current quartic once and an initial
$2l$-leg vertex $l-1$ times. At $(p,s)=(2,0),(4,0),(2,1)$ these
are bounds on increments, with $a\ge p/2$ in the unmarked cases.
A proper return to $(2,1)$ is a new bounded insertion of order zero.
For a scalar increment fix one commuting position. At an unmarked
vacuum root fix a terminal origin. There is at least one determinant
line since each vertex joined at this step has at least two slots. Prescribe one of its
ends and sum its sector at cost $Ct^{-1/2}$ after the tree count,
giving $t^{5/2}t^{-1/2}=t^2$. Restoring the origin gives the vacuum
bound $\mathcal V t^2(Cv)^a$.
\end{estimate}

To see the powers in the first two bounds, join $k$ kernels by a tree
and leave $l$ contractions in the determinant. With an odd number
$F$ of prescribed sectors one can assign one end of each tree line
to a vertex so that the numbers $f_i$ of prescribed ends there
are odd. Remove a leaf at a time, assigning the end there if its
number was even. The last parity follows from
$\sum f_i=F+k-1$. Since $\sum p_i=p+2(k-1)+2l$,
\[
 \sum_i e(p_i,f_i)-(k-1)+3l/2=e(p,F).
\]
The two last terms come from the tree and the determinant. The
restriction to conserving sectors and the sums over different
widths are essential to obtain \eqref{eq:sector} uniformly.

In particular on a trial interval $\|\Lambda_i\|_{d_i,6}\le AU$
the quartic increment at a prescribed quartet costs $C_AU^2$
(the fourth label is fixed to bounded multiplicity given three).
Restrict each increment directly to the final test. A positive
moment of order $r$ costs the extra factor $(d_l/d_i)^r$ before
the last localization. Thus, whenever the lines can be constructed
from the preceding inputs,
\[
 \|\Lambda_l-UW\|_{d_l,6}\le C_A(1+l)U^2 .
\]
Taking $A$ larger than twice the initial constant and then
$\kappa$ small proves the trial bound through $\lfloor\kappa/U\rfloor$
if the thermal scale permits it. Let us justify the counting used
in this argument before constructing the lines.

\paragraph{Choice of tests.}
We first prove Estimate~\ref{est:sector} with the stated line
bounds. We shall then construct a line from bounds on the preceding
lines and on the current quartic. In this order the only induction
hypothesis still needed to advance the construction is a bound
on that quartic, which we prove in Section~\ref{loc:4}.
We allow the spatial weight in \eqref{eq:variation} whenever
all the terminals and lines have the corresponding bounds.

Subdivide polar intervals dyadically with mesh
proportional to $\sqrt t$. The reference curve at level $j$
is $\Sigma_{j-1}=P_{j-1}(\mathbb T)$ up to $J$ and
$\Sigma_{J-1}$ thereafter. Use central symmetry,
uniform upper and positive lower bounds on radial coordinate,
transversality and curvature. On $\xi\le0$ each
$|k_\alpha|\le\arccos(1-\mu)<\pi/4$ and the Hessian is
positive definite. For fixed $\mu$ the strict margin persists
in a small tube and under the small displacements below.
Thus each component of a signed sum of at most eight momenta
there has modulus below $2\pi$. Conservation modulo $2\pi$
then gives ordinary equality. Elsewhere keep modular conservation.
The widths in
frequency, normal and tangent coordinates are $O(t),O(t)$ and
$O(\sqrt t)$. The grid uses the same boxes.

For the nesting of tests, the displacement and change of normal
before $J$ are bounded by \eqref{eq:movedrift} and radial
transversality on the constructed lines. At the coarser end of a jump of width $B$ they
cost $O(B)$ and $O(\sqrt B)$, respectively. From $J$ onwards
only a fixed curve is used. On the prefixes constructed in
Lemma~\ref{lem:buildline} the value and spatial gradient
changes from the input at $J$ cost
$O_A(U^{-2}d_J^2)=o(T)$ and $O_A(U^{-2}d_J)=o(\sqrt T)$,
respectively. These errors fit even at the last
resolution, including on a jump across $J$. No curvature
of the later zeros is needed. Derivative estimates on
the actual contractions matter here. For instance
$W=b^2\cos(m k_1)$, $m=\lfloor U^{1/12}b^{-7/6}\rfloor$,
localized on a sector, satisfies $\sup|W|\le b^2$
and $\|W\|_{b,6}\le C\sqrt U b$ at $b=d_J$.
Its gradient can exceed any fixed polynomial in
$U^{-1}$ times $b$.

Use rectangular charts with constant axes. Choose the angular
margin first, allowing for rounding to the parent sector.
The normal margin can then absorb the quadratic deviation from
the tangent and the rotation of the axes. Include the fixed
frequency translates in the time margin. In each coordinate
the radius in parent units is bounded by $A'/q+C$ for an
outer radius $A'$ in child units, $q=2$ or $4$. Choose an
evaluation radius $A$ sufficiently large and $A'>A$ with
$A'/q+C<A$. Thus the outer test at the next level lies in
the preceding evaluation domain. A fixed number of broad
initial levels use a bounded cover. At equal widths one
uses the same domain without further enlargement.

\begin{proof}[Proof of Estimate~\ref{est:sector}]
For the marked part write $h=h_{\mathrm{e}}$, take $v\asymp g$ and
keep the transfer mask on every bare input. In the proof $t$ is
the active width. For the unmarked part any common upper bound
$v$ through that width suffices.

\emph{The array.}
Open the logarithm recursively to the stated terminals,
retaining only nodes with a contraction. Use the connected
tree formula in Lemma~\ref{lem:transport}. Concatenate
the child lists in order and delete the consumed slots.
Only bounded-degree physical coefficients require a sum
over permutations. At width $b$ insert a single angular
partition per joining line, using its index on both ends
with the same momentum orientation. Insert an independent
partition on each row and column of the remaining minor.
This is exact by multilinearity. A slot still open receives
its index at use and the unique dyadic ancestors above it.
There are no partition factors along its unchanged history.

For each list test whether the enlarged fermion boxes
admit a conserving tuple with the allowed commuting
transfers. On failure take the zero extension. Otherwise
require agreement for every conserving tuple of the live
fermions in the test and \emph{arbitrary} commuting
frequencies, including the zeros outside the transfer
masks. This holds at the bare pair by retaining its
mask in the relative measure. For the induction expand
the minor only to verify support. Joining lines have
opposite incidences, so the vertex constraints give
total conservation. Each commuting slot still belongs
to a child with that same transfer and a zero outside
its mask. The live arguments of each child are on
internal line supports or nested survivor tests.
The admissibility decision is independent of the minor
permutation. On a restricted grid the necessary tests
may still be made in bulk.

At a node with $k$ children and $l'$ determinant pairs
the cost is at most
\[
     (C/b)^{k-1}(Cb^{3/2})^{l'}/k! .
\]
The two Gram vectors use the square root of the absolute
line with the respective partition factors and the phase
on one side, tensored with the unit interpolation vectors.
Fix one terminal origin and integrate the other origins by
the tree displacements. The relative measures of the
terminals include all later contracted slots, also at a
contact. The union of their trees with the joining lines
pays $l(X)$ at the same rate. On a path between the two
most distant slots, $1+\sum u_i\le\prod(1+u_i)$ for
$u_i\ge0$ pays the diameter weight since each earlier
width is at least $b$. This gives the full product used
in Proposition~\ref{prop:lift}. Sum these positive costs
and support tests over internal choices to define the
array before prescribing any external subset.

If child $i$ has $f_i$ prescribed survivors, orient the
joining tree so $F_i=f_i+\deg_{\mathrm{out}}(i)$ is odd.
Each removed leaf determines its last edge. The final
parity follows from $\sum F_i=F+k-1$, whence
$1\le F_i\le\min(F,p_i)$. At a source of this directed
tree take the bound uniform in outgoing and prescribed
labels, summing all remaining labels there. Remove it
and repeat. Each edge label is summed once at the
receiving end. With $\sum p_i=p+2(k-1)+2l'$ this gives
\[
 \sum_i(e(p_i,F_i)-s_i)-(k-1)+3l'/2=e(p,F)-s .
\]
At a scalar root $\sum p_i\ge2k$ implies $l'\ge1$.
Prescribe one determinant slot in this calculation,
then sum its label for $Cb^{-1/2}$, leaving $b^{2-s}$.
For an ordinary vacuum ($s=0$) choose one terminal
origin instead of a commuting slot. Restoring it
gives $\beta M^2 b^2(Cv)^a$ at order $a$ by the
count below. The unanchored bound is extensive.

\paragraph{Changing resolution.}
Suppose an ordinary child is produced at $B>b$.
Set $H=\sqrt B$, $h'=\sqrt b$. Group fine lists by
ancestors. Apart from the final necessary support test
the old bound is constant on these refinements. Given
the coarse list and $F$ fine prescriptions, the number
of choices for $p\ge4$ is at most
\[
  C_p (H/h')^{p-3-(F-1)/2+2\one_{p\ge10}} .
\]
For $p\ge10$ the unrestricted count $(H/h')^{p-F}$
suffices with constant one. At smaller degrees the free
count suffices for $F=5$. For $F=3$ a last free label
is determined to bounded multiplicity by a disk of
radius $C h'$ once all others are fixed.

For $F=1$ reflect signs on the common reference curve
at resolution $b$. Choose two free arcs maximizing the
absolute tangent sine $z$ at their centres. For
$z\le C h'$ one free arc fixes the others to bounded
multiplicity up to antipodes by curvature. The cost
$O(H/h')$ fits since $p\ge4$. Otherwise group
$z\asymp z_0\gg h'$ dyadically. For small $z_0$ all
free arcs lie within $C z_0$ of a pair $\pm P$.
Their sum is within $C z_0$ of an odd multiple of $P$.
There is no reciprocal translation by the strict margin.
Only multiples $\pm1$ are possible by uniform separation
of the curve from its odd dilates of modulus at least
three. Indeed the curve is radial, the dilates in question
are finite in number and the curves are uniformly close
to the original one. Thus the prescribed tangent too has
the same direction up to sign and $O(z_0)$.

Fix the other $p-3$ free arcs. The two remaining points
must sum into a rectangle with sides $C h', C z_0 h'$
in this frame, including the normal errors $O(b)$ and
the variation over entire fine intervals. For $z_0$
bounded below use a square and boundedly many translates.
The sum map has Jacobian at least $c z_0$ throughout
these interval pairs and multiplicity at most two per
translate. In fact central symmetry reduces the latter
question to intersection with a translate of the same
curve. The chord length in the translation direction
is strictly concave in the transverse coordinate. A zero
translation admits no such transverse pair. The preimage
area is therefore $O((h')^2)$, covering boundedly many
disjoint fine interval pairs. We use the underlying
intervals here, enlarging the rectangle for overlaps.
For $z_0\lesssim H$ the other free arcs had at most
$C(z_0/h')^{p-3}$ choices jointly by proximity to the
prescribed direction. This positive power sums
geometrically. For $z_0\gg H$ the coarse centres on
the same curve determine the band up to bounded choices.
There are at most $(H/h')^{p-3}$ other choices. This
also proves the necessary count on any restricted grid.

Relative to $b^{e(p,F)}$ the resulting power is
\[
  (B/b)^{1-p/4+\one_{p\ge10}}\le(b/B)^{p/20}
       \quad(p\ge6).
\]
At $p=6$ the refinement powers of $H/h'$ are $3,2,1$
and the gain is $(b/B)^{1/2}$ in all three cases.
At $p=4$ the exponent is zero. Count the lists of a
current quartic from unit angular width using its
actual local bound on each list. This counts it once
at use. Initial higher vertices have at most $C^p$
unit lists. For $s\ge1$ the unrestricted count yields
instead $(b/B)^{s-2+p/4+(F-1)/4}$. At $s=F=1$ and
$p=2,4$ the last free label lies in a disk of radius
$C(\sqrt b+d_{h_{\mathrm{e}}})$ after the others are fixed,
including the union over transfers. This saves half a
power. The exponent is zero at $(2,1)$ and at least
$p/12$ on every other open marked jump.

\paragraph{Summing the orders.}
With $P'=\sum p_i$, $D'=P'-p$ and tree degrees $k_i$,
colour consumed slots as tree or minor and assign the
tree slots to their edges. The number of choices is at
most $x^{-D'}(1+2x)^{P'}\prod k_i!$ for $0<x<1$.
By the deletion code in Lemma~\ref{lem:transport} the
sum of the factorial product over trees divided by $k!$
for $k\ge2$ is
\[
    \frac{[z^{k-2}](1-z)^{-2k}}{k(k-1)}\le8^k ,
\]
using $\sum_{j\ge1}j z^{j-1}=(1-z)^{-2}$.
For $k=1$ use one. At most $4a+2s$ slots are supplied.
Their spin choices and all consumed factors $x^{-D'}$
cost a fixed exponential in $a+s$. Every unary contraction
consumes at least two slots and there are at most $a+s-1$
branchings. Ordered tree shapes, terminal orders and
consumed counts therefore cost $C^{a+s}$ by double
traversal of edges and ordered compositions. Commuting
slots are symmetrized by averaging their orders.

Choose $1+2x<4^{1/40}$. A terminal contributes to the
unused-slot cost once. Each internal list occurs once
at use, and its strict jump still leaves $(b/B)^{p/40}$
or better. Hence summing each gap costs a fixed factor,
also for the final gap of a higher output. An initial
terminal at the first width has one choice. The only
marginal internal outputs are stopped. Ordinary
increments at $p=4$ need at least order two since one
quartic alone cannot contract and retain all four slots.
With only two-slot terminals a connected tree leaves
at most two slots. In particular marked outputs with
$p\ge4$ require $a\ge1$.

\paragraph{When is a returning pair used again?}
For a two-leg one-pair output $Y_i$ follow the branch
of its sole commuting slot. In a nontrivial history
let $j<i$ be the last contraction index. Starting from
the root, stop at the first proper two-leg return
or at the bare pair. Let $q$ be the index of the
node consuming this stopped input. Its earlier
histories, with identities up to $q$, sum to $Y_q$.
Conversely substituting one such history at this
specified slot recovers the original ordered tree
without changing a parent factorial. Thus on the
evaluation lists, with restrictions understood,
\[
 Y_i=Y^0+\sum_{h_{\mathrm{e}}\le q\le j<i} B_{ijq}Y_q,
 \qquad
 |B_{ijq}^{[a]}D|_{1,i}\le (Cv)^a u_*^{j-q}|D|_{1,q},
 \qquad u_*=4^{-1/20},\quad a\ge1 .
\]
Here $B_{ijq}$ includes its sign, $D$ has the same
transfer support and the second subscript on the
one-sector bound specifies its test. Indeed on the
branch from $q$ to $j$ each intermediate output has
at least four fermion slots. A scalar could not
continue and a smaller live degree would be a later
return. Half the remaining power $p/40$ on each
jump pays $u_*$ per unit of gap. Their gaps add to
$j-q$, including zero for an empty path. The other
half sums all choices of gaps as before. At least
one ordinary terminal is necessary to contract while
retaining two legs. The final jump uses bounded
partner multiplicity on the test at $i$ just once.
The estimate also holds without the weights, and
before this last jump in the moments at $d_j$.

Writing $X_i$ for the maximum through $i$ including
the bare bound, sum $q$ at fixed $j$. This gives
\[
 X_i\le C+Cv\sum_{h_{\mathrm{e}}\le j<i} X_j
     \le C\exp(Cv(i-h_{\mathrm{e}}))\le C'.
\]
For $s$ commuting slots stop at the maximal proper
returns on the distinct branches. Their inputs cost
at most $X_i^s$ and all other intermediate jumps
were already summed. This proves \eqref{eq:sector}.
The last estimate gives no $O(g)$ bound for the
difference from the bare pair.
\end{proof}

\needspace{7\baselineskip}

\subsection{Renormalization of the Fermi surface}\label{loc:3.6}

At positive temperature we have no frequency zero for the electrons.
For this reason we follow the zero of
$E_i=\Re D_i(\pi T,\cdot)$ and keep
$Z_i=-\Im D_i(\pi T,\cdot)/(\pi T)$ separately. Work in the bulk
and use the polar angle $\theta$ of $\bk$ to identify all curves.
Denote by $P_i(\theta)$ the point on $E_i=0$. In particular $P_i$
here parametrizes a curve, whereas $P_x$ in \eqref{eq:singlet} is
an operator at a lattice site.

\begin{estimate}\label{est:curve}
Let $m_0=\lfloor t_0/U^2\rfloor$ with $0<2t_0<t_*$.
On the initial interval through $m_0-1$ assume $N\ge2m_0$.
For its continuation through $J-1$ use \eqref{eq:window}. Then
a trial bound $AU$ through input $i$ suffices for the line bounds
of Estimate~\ref{est:sector} at $i$, and for
$\|n_{i+1}\|_{d_i,6}\le C_AU d_i$. For $s\le i$, $W_s=U+U^2(1+s)^2$,
\[
 |\partial^z(D_i-D_{s-1})|\le C_AW_s d_s^{2-z},\qquad z=0,1 .
\]
Here derivatives act before localization on the enlarged tests,
using divided differences at Matsubara frequencies. The radial zero
exists and is uniformly transverse. On both intervals, with $P(a)$ the curve $\xi+a=0$,
\[
 \|P_i-P(a_i)\|_{C^2}+\|Z_i(P_i)-1\|_{C^1}\le C_A U^2,\quad
 a_i=-U\biggl(a_>+\sum_{j<i}\int s_j^0(k)\dd k\biggr),
\]
where $s_j^0$ denotes \eqref{eq:sj} at $U=0$ and $a_>$ is taken
in the bulk.
\end{estimate}

We recall the cancellation behind this estimate. In the contraction
of the quartic with one line, subtract its value at the centre of
the radial and frequency variables at each angle. The constant
multiplies a signed integral. For an affine denominator $x-\ii Z\omega$
and a radial cutoff this integral vanishes by simultaneous reversal
of $x,\omega$. The difference of the Jacobians gains a width, while
the subtracted vertex is estimated by a difference on its original
scale. A bound by $CUd_j$ in absolute value alone would give a
loss at every differentiation. We prove the cancellation at fixed
angle first. We shall differentiate along the curve in
Section~\ref{loc:3.7}.

\paragraph{A centred contraction.}

The raw row for one contraction is $O(\sqrt U\,d_j)$.
At $j=J$ even a constant of that size could move a zero
by much more than the thermal width. The cancellation
needed here occurs at a fixed outside momentum, before
the absolute row estimate. We keep two derivatives of
this cancellation to control the signed mass at the
very next step.

Write $h=h_{\mathrm{e}}$. On an initial interval the bound on
the quartic will be $A U$. To include the later scales we specify
a sequence $v_j$, distinct from the vacuum coefficient in
\eqref{eq:rec}. In the temperature window \eqref{eq:window}
of Section~\ref{loc:4.2} put
\[
 v_j=U\quad(j<J),\qquad
 v_j=U+(X_U-\min(j,h))^{-1}\quad(j\ge J).
\]
The bound at $h$ covers both inputs. In a preliminary
test one can instead take $v_j=\sqrt U$ for $j\ge J$.
Both sequences are increasing in the weak sense.
The argument uses the
unmarked expansion of Estimate~\ref{est:sector} at
$\lambda=0$ on a prefix. Quartics cost at most $A v_j$
in the enlarged six-moment tests. At $h$ allow also
the addition $g\sum_Q\bar b_Q b_Q$ with $g\le A\sqrt U$,
fixed smooth rescaled transfer cutoff of radius $C d_h$
with derivatives through order three bounded in $d_h$
units, and forms with bounded six moments at $d_J$.
Apply the quartic allowance also after this addition. The original
higher terms are carried through
this operation. At width one use the ordinary ultraviolet
bounds, including $O(U^2)$ for the first moment of
the quartic after subtraction of its local part.

\begin{lemma}\label{lem:valcut}
Suppose the lines through $f$ have been built. In
addition to the sector estimates use annular support,
shell exclusion, pointwise bounds $C/d_i$, and absolute
mass $C d_i$ per angle. For each $i\le j\le f$ let the
signed radial and frequency mass at fixed angle be
bounded by $C\min(d_i^{3/2},H'_j d_i^2)$, with $H'_j$
increasing. Then for a constant depending on $A$ and
the uniform line bounds we may take
\begin{align}
 M_0&=C U^2,\nonumber\\
 M_{j+1}&=(1+C_A v_j)M_j+C_A v_j^2(1+j+H'_j)
                   +C g\one_{\{j+1=h\}},\label{eq:valarray}\\
\max_{0\le z\le2}d_f^{z-2}\sup|\partial^z n_{f+1}|
    &\le C_A[M_f+v_f H'_f+v_f^2(1+f)] .
 \nonumber
\end{align}
Here and below physical derivatives include divided
frequency differences on enlarged tests. The recursion
for $M$ can start at any input with an upper bound
for the centered tests below.
Omit the jump if it has not been made. The same
sequence up to $j$ works for every later test $f$
with these bounds.
\end{lemma}
\begin{proof}
\emph{The centered test.}
For each built line $s_i$ project $p$ on its ray to
the reference curve at frequency $\pi T$, writing
$\pi_i p$ for the result. For a four-slot kernel
denote by $L_i V(k)$ the integral of $V(k,p,p,k)$
against $s_i(p)\dd p$, with the physical spin order
and also with exchange. Here and below $\dd p$ includes
the Matsubara sum with weight $T$. Write $L_i^\circ$
for the same operation with the pushforward under
$\pi_i$ subtracted from the measure. On the finite
number of broad initial scales one can use a bounded
projection depending only on the ray within the
enlarged tests. At fixed $f$
we majorize
\[
   \max_{\substack{r\le j,\ r\le i\le f\\0\le z\le2}}
       d_i^{-2}d_r^z\sup|\partial_k^z L_i^\circ\Lambda_r|
\]
by $M_j$, with $k$ on the enlarged $r$ test. Thus for
$r\le i\le j$ the full closure costs at most
$C d_i^2(M_j+A v_j H'_j)$ by the signed mass. Only
the centered operation will be needed at $i>j$.

For active order $m'\ge2$ write $N$ for the quadratic
increment at $j$, $B$ for the quartic increment before
any jump, and set $P_j=1+j+H'_j+M_j/v_j$. We prove
\begin{equation}\label{eq:valbranch}
 d_j^{z-2}\sup|\partial^z N|+
        d_i^{-2}d_j^z\sup|\partial_k^z L_i^\circ B|
        \le (C_Av_j)^{m'} P_j,\qquad j<i\le f ,
\end{equation}
for each $0\le z\le2$,
using just the first term when $j=f$. The point is
that the factor $P_j$ occurs once.

\paragraph{Which contractions to expose.}
Let $\Delta_C$ be the even Wick contraction with
covariance $C$. Group by the last branching with
at least two children, writing $B_a$ for its output
at $a$ and $B_{-1}$ for the initial higher terms.
The higher input to $j$ equals
\[
 \mathcal R\sum_{-1\le a<j}
   \exp\Big(\sum_{a<l<j}\Delta_{s_l}\Big)B_a
\]
where $\mathcal R$ keeps degrees at least six.
All intermediate single-child operations decrease
the degree or leave it unchanged. To obtain two
fields from this input with $r$ specified contractions,
$0\le r\le2$, drop $\mathcal R$ and replace the
additional exponential $\exp X$ acting on the input by
\[
  \int_0^1\frac{(1-u)^{q-1}}{(q-1)!} X^q\exp(uX)\dd u,
       \qquad q=2-r ,
\]
using $\exp X$ for $q=0$. Indeed the degree tested
before these operations is $2+2r+2\deg_X$, so exactly
powers $\deg_X\ge q$ survive. All contractions commute.
For $a<j$ this exposes two $s_j$ for $N$, or one
$s_j$ and one centered measure at $i$ for the second
term. For $a=j$ only that centered measure, when
requested, is compulsory.

At width $b=d_a$ the original tree uses $s_a$.
The remaining Gram matrix uses the tree interpolation
on $s_a$ plus a sum of the later lines through $j$
with coefficients in $[0,1]$. In a sector of aperture
$\sqrt b$ a line of width $w\le b$ has mass
$Cw\sqrt b$, so the direct sum still costs $Cb^{3/2}$
per pair. An explicit contraction of width $w$ gains
$w/b$. A centered one gains a second $w/b$ by the
difference of its endpoint phases. The displacement
in momentum is $O(w)$ and the connecting tree path
pays one moment, with shortest time since the frequency
shift is bosonic. In this subtraction use the same
angular factors $m(p)$ at aperture $\sqrt b$ on the
two evaluations. Use one factor on an explicit crossing
and the two endpoint factors for a marked minor entry.
Test the entire list on the enlarged boxes, which
contain both evaluations by drift. Discard a list
only if neither evaluation is possible, allowing all
choices for the other marks. The extensions then agree
with the physical kernels on every contributing
conserving assignment. The changed line at displacement
$x$ is, up to orientation,
\[
 \int m(p)s_l(p)\e^{\ii\pi_l p\cdot x}
       (\e^{\ii(p-\pi_l p)\cdot x}-1)\dd p,\qquad w=d_l .
\]
Its modulus costs $C\sqrt b\,w^2|x|$, with the
constant partition on broad sectors. Paying $b|x|$
on the tree leaves the claimed ratio $(w/b)^2$
relative to $b^{3/2}$. For one ordinary contraction
we can likewise separate the centered part and the
projection. The latter costs $Cw^{3/2}/b$ relative to
the full pair by signed integration, at most
$C(w/b)^{1+\eta}$ for $\eta=1/4$. We seek the bound
\begin{equation}\label{eq:valleaf}
   b^2 P_j \prod_\alpha(w_\alpha/b)^{\lambda_\alpha}
\end{equation}
apart from the terminal powers. Use exponent two for
the centered contraction or, in its absence, $1+\eta$
for one compulsory ordinary contraction if present.
The other powers are one. At $a=-1$ take $b=1$ and
pay the phase directly on the ultraviolet vertex.

\paragraph{Gaining one power of the width.}
Choose a leaf of the tree with $e=0$ or $1$ outside
fields, possible since two fields survive. Multiply
the loop entries crossing from this leaf to the other
vertices and conversely by $z\in[0,1]$, including
the explicit contractions introduced by parameters.
The unmarked Gram bound persists by tensoring with
two unit vectors of scalar product $z$. Taylor expand
at zero with remainder starting at $5-e$, then extract
the parameters. Because there is one tree edge and
the leaf has even degree, the exact terms have
$\ell=1,3$ exposed crossings for $e=0$ or $\ell=0,2$
for $e=1$.

In the remainder use the $5-e$ crossing sectors and
the $e$ outside sectors as five prescriptions at the
leaf. One partition per crossing suffices, using
the same unoriented momentum on the two ends.
Write $\gamma$ for the crossing indices and $\alpha$
for the joining tree index. Bound the residual minor
by its Gram estimate before the sector sums. With
the other indices summed separately on the leaf and
its complement their positive rows $A,B$ give
\[
 \sum_{\gamma,\alpha} A_{\gamma\alpha}B_{\gamma\alpha}
 \le \Big(\sup_\gamma\sum_\alpha A_{\gamma\alpha}\Big)
                     \sum_{\gamma,\alpha}B_{\gamma\alpha}.
\]
Thus the tree index is free in the leaf bound. The
complement has at least one exterior field. Keep one
such index and release the other if present, using
one prescription at each vertex by the orientation
argument of Estimate~\ref{est:sector}. The row exponent at
the leaf increases by $e(p_v,5)-e(p_v,1)=1$ over
the two-field count of exponent one. The residual
minor keeps its Gram bound. The original tree pays
the phase differences also in this term.

For each exact term the remaining minor is block
diagonal. A block with $p=2,4,6$ exposed fields
at given momenta costs $Cb^{2-p/2}$ by prescribing
$p-1$ sectors and using the row sum for the last.
For $\ell=2,3$ the degrees are $(4,4),(4,6)$,
respectively. The independent crossings cost $Cb$
each, the determined tree line $C/b$. In both
cases we have $Cb$ before using the support of
that line. Two of the independent angles give
a further $Cb(1+|\log(b)|)$.

Indeed, after reflections and at any fixed shift,
the sum of two curve points must be within $Cb$ of
a third, by nesting and drift. We give the argument
also when one curve is a small $C^2$ perturbation of
the fixed free curve and the other two are free.
Introduce the third angle with enlarged tolerance,
gaining length at least $cb$ per admissible pair.
Split the largest absolute sine between tangents
into dyadic bands $z\gtrsim\sqrt b$. In a small band
all three normal angles agree modulo $\pi$ within $Cz$.
Replace each by the first or its antipode according
to the branch. Their signed sum then differs by
$O(z)$ from a function of one normal angle. On a
common centrally symmetric curve this function is
an odd multiple of the corresponding point. For
the perturbed test it is $C^1$ close to such a
multiple on the free curve, since speed and curvature
are bounded above and below. Hence the tolerance
restricts that angle to a bounded number of intervals
of length $Cz$ per reciprocal translate. Indeed on
short fixed arcs the projection of the derivative
on the central tangent has fixed sign and modulus
bounded below. This localizes all three angles.

For $z$ bounded below use the full circles. In either
case split the two most transverse angles into a
bounded number of boxes of side $cz$ in curve
parameters. On each box meeting the band their sum
map with signs is injective. Its derivative at a
point of the band has least singular value at least
$c' z$ and varies by at most $c'z/2$ on the box for
small $c$, so integrate along segments. The Jacobian
thus costs at most $C/z$ in the inverse map. The two
angles cost $Cb^2/z$ and the remaining one $Cz$.
Below $\sqrt b$ localize two angles as above to
$C\sqrt b$ each and the third to $Cb$ at fixed first
two. Sum and divide by $cb$. This proof includes
all shifts of size $O(b)$ and broad widths by enlarging
the constant. When a crossing is centered, telescope
the two blocks and the dependent line at the two
arguments. One moment on the affected factor pays
the phase difference with just this enlarged support.
The projected ordinary part uses the signed mass.
Internal contractions use their own paths. Thus the
logarithm costs at most $C(1+j)$ in \eqref{eq:valleaf}.

\paragraph{The exceptional two-field leaf.}
For $\ell=1$ the crossing and the tree line carry
the same momentum up to sign. Shell exclusion forces
$w\asymp b$ even for a projected contribution that
meets the tree line. Thus the product integral costs
$C$ by absolute mass and the four-field complement
costs $C$. For $\ell=0$ the bridge at the outside
momentum costs $C/b$ and the two-field complement
$Cb$. In either case it suffices to obtain
\eqref{eq:valleaf} on just the two-field leaf.

At this point keep its two derivatives unassigned.
If $V$ is the child polynomial and $I$ its inherited
internal contractions, its entire tensor, up to the
ordering sign, is
\[
 \partial_\alpha\partial_\gamma
    \Big(\prod_{\nu\in I}\Delta_{M_\nu}\Big)
    \exp\Big(\sum_{q=a}^j u_q\Delta_{s_q}\Big)V
                                      \biggr|_{\psi=0},
 \qquad 0\le u_q\le1 .
\]
This follows by commuting the two odd derivatives
past the even contractions. One derivative comes
from the tree, the other from the outside field or
the unique crossing. Their arguments belong to the
$b$ tests. On a quartic child two internal contractions
give zero. With one apply the full or centered bound
at its width $w$ to get $C_A v_jP_j w^2$. With none
sum the full closures from $a$ to $j$ for
$C_Av_jP_j b^2$.

On a higher child retain the inherited powers and
fill to two contractions by the same Taylor formula
with widths at most $b$. If the improvement has left
the leaf, improve one fresh contraction. At the
preceding branching $B>b$ the width bound changes by
\[
 B^2\prod_{\alpha=1}^2(w_\alpha/B)^{\lambda_\alpha}
 =b^2\prod_{\alpha=1}^2(w_\alpha/b)^{\lambda_\alpha}
          (b/B)^{\lambda_1+\lambda_2-2}.
\]
The last exponent is at least $\eta$. Sum the new
widths and the jump geometrically, allowing the
initial higher vertex directly at width one. The
factor $P_j$ is spent only at the end of the descent.

Each descent removes at least one child of positive
order. At a branching of arity $k$ at most $k^2$
choices distribute the two derivatives. The children
estimated definitively at successive branchings
have disjoint terminal lists, of total degree at most
$4m'$. A child of degree $p_v$ and tree degree $a_v$
has at most $2^{p_v}a_v!$ tree assignments. At each
branching a fixed polynomial in the definitive degrees
pays for the bounded number of other selected slots.
On the retained child of tree degree one the two
derivatives have yet to be assigned. The tree sum
with $1/k!$ is therefore bounded as in
Estimate~\ref{est:sector}. The sum of the arities
is at most $2m'$, and ordered compositions and
placements together cost at most $C^{m'}$.
For $a<j$ the top factors are $d_j^2(d_j/b)^\eta$
and $d_i^2(d_j/b)$, respectively. At $a=j$ they
are $d_j^2$ and $d_i^2$.

For a derivative in $k$ keep independent crossings
fixed. On the original tree it costs one path moment
$C/b$ between surviving slots. In the separated blocks
it acts on their external arguments or the determined
bridge, with the same cost by the localized moments.
Use the union of the translated supports for divided
differences, a fixed enlargement by $O(b)$ also in
the two-angle estimate. For $\ell=1$ the external
variation is in the complement. For $\ell=0$ the
bridge and its translates keep the leaf argument on
the enlarged test. If $z'$ derivatives pass into that
leaf at the next branching, the jump factor above
acquires $(b/B)^{z'}$. A terminating quartic uses
$M_j$ at its own scale and the projected part costs
$C_A v_j H'_j$ in scaled units, including for positive
orders. These bounds cover two quartics at a single
branching and also an initial sextic, whose moments
are at width one. The two derivatives and the improved
displacement use at most three moments, with only
polynomially many distributions in $m'$. This proves
\eqref{eq:valbranch}.

\paragraph{Order of the tests.}
For every new $f$ redo the tests in increasing
quartic label. The initial local term cancels, and
its remainder gives $M_0$ by one moment in addition
to the tested derivatives. For the
jump the sum cutoff at fixed outside momentum
restricts the angle to length $C d_h$ including
projected points. The difference after at most two
scaled derivatives costs $Cg d_i/d_h$, using one
further moment. With absolute mass $C d_i$ per angle
this gives the stated addition to $M_h$. For all
other increments sum \eqref{eq:valbranch}, adding the old bound just
once for the identity carry. At order one in the
quadratic use the full closure. This proves
\eqref{eq:valarray}. In particular the centered
test with $i>j$ never asks for the signed mass
of $s_i$ in estimating a vertex at $j$.
\end{proof}

\needspace{7\baselineskip}

\subsection{The inductive estimates}\label{loc:3.7}

\paragraph{Construction up to the choice of a fixed curve.}
We apply the preceding cancellation first with a varying origin.
In this paragraph no jump at the pairing scale is made.
With a bound $C_AU^{-2}$ from the outset the argument
would need a separate start for the first shells.

Work in bulk, with $f\le\min(N,B_0/U^2)$, $B_0$ fixed,
and $0<T\le T_0$ with $T_0$ sufficiently small in the
initial chart. Use Proposition~\ref{prop:uv} and the
unmodified recursion, with the normalization, vacuum
and absorption rule in \eqref{eq:sj}--\eqref{eq:rec},
now starting at zero. Here the curve $\Sigma_i$ is
the radial zero of $\Re D_i(\pi T,\cdot)$, and
$\Sigma_{-1}$ is free. Use the moving sectors and
$v_j=U$ throughout this prefix, even when the clock
and $J$ have yet to be constructed.
Write $q_j=1+j$ and $W_j=U+U^2 q_j^2$ in this
subsection, reserving $c_j n_j$ for the absorbed term.
The provisional test is $\|\Lambda_j\|_{d_j,6}\le AU$
on reaching input $j$. All physical derivatives precede
the last localization. Orders on a symbol include
divided differences on the Matsubara grid. The spin
tests include each fixed order of the four slots.

\begin{lemma}\label{lem:movearray}
On a built prefix through $f$ assume the uniform line,
geometric and signed bounds of Lemma~\ref{lem:valcut}
with the provisional quartic tests. Define
\begin{align*}
 V_j&=d_j^{-2}\sup|n_{j+1}|,\qquad
 N_j=\max_{1\le z\le4}d_j^{z-2}\sup|\partial^z n_{j+1}|,\\
 H'_i&=C_0+C_1\biggl(\max_{0\le j<i}V_j+\sum_{0\le j<i}N_j\biggr),
 \qquad \epsilon_i=d_i H'_i+T/d_i .
\end{align*}
The empty maximum is zero. Use the enlarged ordinary
tests, fixed $C_0,C_1$ and $\sqrt{d_i}H'_i\le C_{\mathrm{geom}}$.
Require also the following estimate at equal momentum,
for overlapping shells $s\le j$ on each ray,
\begin{equation}\label{eq:phsquare}
 \biggl|T\sum_\omega\int s_s(\omega,\rho e_\theta)
                   s_j(\omega,\rho e_\theta)\rho\dd\rho\biggr|
                   \le C\epsilon_j .
\end{equation}
This product has no conjugation. A single signed integral
would not suffice, since an odd real symbol on an annulus
can have square integral of order one.

Let $X_i,Y_i$ be the maxima over $i\le t\le f$ of
$d_t^{-2}\sup|L_t^\circ\Lambda_i|$ and of the same
expression with $d_i^z\partial^z$, $1\le z\le4$,
respectively. Then for $i\le f$
\begin{equation}\label{eq:movearray}
 \widehat M_i:=\max_{s\le i}(X_s+Y_s)\le C_AU^2 q_i^2,\qquad
 V_i\le C_A W_i,\qquad Y_i+N_i\le C_A U^2 q_i .
\end{equation}
In particular $H'_{f+1}\le C_0+C_A W_{f+1}$.
With the density order of Proposition~\ref{prop:uv},
\begin{equation}\label{eq:shellsign}
  \sup\biggl|n_{j+1}+U\int s_j(p)\dd p\biggr|
       \le C_A U^2 q_j^2 d_j^2,\qquad 0\le j\le f .
\end{equation}
Constants may depend on $B_0$. No smallness of $A B_0$
is required.
\end{lemma}
\begin{proof}
\emph{The differentiated test.}
Recompute at fixed $f$ in increasing quartic label.
By \eqref{eq:sector} active increments of order
at least two cost $C_AU^2$ through six moments.
Positive physical moments of the quartic at $i$ thus
cost $C_AU^2$ in its own units, summing
$\sum_{j<i}(d_i/d_j)^z$ for $z>0$. The initial
local vertex drops out. One displacement in the
centered test and the line mass give
$d_i\widehat M_i\le C_AU^2$ even with four derivatives.

Use \eqref{eq:valbranch} with $v_j=U$ on this entire
prefix, for $m'\ge3$ and
$P_j=q_j+H'_j+\widehat M_j/U$, also with $d_j^z\partial^z$
for $z\le4$ on the tested output. Indeed an external
variation at width $b$ costs $C/b$ on a tree path
between the surviving slots. In the exact blocks keep
the crossings fixed. With one crossing the two outside
fields are in the complement. With none the bridge
restricts the argument of the two-field leaf to its
ordinary domain. With two or three use the same angular
test on the union of the translated supports. At most
four frequency translations and one additional moment
for the centered or improved displacement suffice.
In descending to $B>b$ with $z'$ derivatives left,
the ratio in the leaf calculation becomes
$(b/B)^{\lambda_1+\lambda_2-2+z'}$, still summable.
At the final quartic the projected part in units of
the closing width squared costs $C_A U H'_j$ in value
and $C_AU^2H'_j$ for positive derivatives. The
distributions of four derivatives cost a polynomial
in the order. The proof of \eqref{eq:valleaf} thus
retains a single factor $P_j$.

\paragraph{The four inequalities.}
We claim, with a common constant suppressed,
\begin{align}
 Y_i&\lesssim_A U^2 q_i+\sum_{j<i}4^{j-i}
                  (U^3 H'_j+U^2\widehat M_j),\nonumber\\
 X_i&\lesssim_A U^2(q_i^2+H'_i)+U\widehat M_i
       +\sum_{j<i}[(U^2+U\epsilon_j)\widehat M_j
                                  +U^3 H'_j+U Y_j],\nonumber\\
 V_j&\lesssim_A U^2 q_j^2+\widehat M_j+U H'_j,\nonumber\\
 N_j&\lesssim_A U^2 q_j+Y_j+U^2(\widehat M_j+H'_j).
 \label{eq:movebounds}
\end{align}
The preceding argument pays $C_AU^3P_j$ at each
label for orders from three. The initial centered
term costs $CU^2$. For the centered order two at
$t>j$ put $\delta=d_t$, $a=d_j$ and $b=d_s\ge a$
for the wider line. In a transfer involving $k\pm p$
choose the narrower momentum independent along with
the closing $p$. The dependent line has width $b$.
The displacement, the $z$ derivatives and the
two-angle bound of Lemma~\ref{lem:valcut} give
\[
 C_AU^2\delta^{-2}(\delta/b)(a/b)^z(\delta a/b)b q_s
     = C_AU^2(a/b)^{1+z}q_s .
\]
An initial sextic gives $C_AU^2a$. For $Y_i$
multiply every such contribution by
$(d_i/a)^z\le4^{j-i}$.

At zero transfer the integral, up to slot order, is
\[
 \int s_j(p)s_s(p)\Lambda_s(k,p,p,k)
                         (L_t^\circ\Lambda_s)(p)\dd p .
\]
Here $j-s$ is bounded. Freeze both kernels at the
first frequency on the ray and use \eqref{eq:phsquare}.
Their changes use the positive quartic moment and
$Y_s$. The cost in value is bounded by
$C_A[(U\epsilon_j+U^2)\widehat M_j+U Y_s]$.
Each $Y_s$ occurs boundedly often. A positive
derivative hits only the first vertex and gives
$C_A U^2\widehat M_j$. This removes a possible
factor $1+C_AU$ at each of $O(U^{-2})$ labels.

A bridge at $k$ joins a centered and a full closure.
Its cost is at most
$C_A(a^2/b)\widehat M_j(UH'_j+\widehat M_j)$.
Use $a\widehat M_j\le C_AU^2$ and sum $a/b$.
A bridge at the closing argument or its projection
requires $b\asymp\delta$ by support. Taking the two
values separately costs at most
$C_AU^{1+\one_{\{z>0\}}}(UH'_j+\widehat M_j)$
since the derivative meets only the exterior vertex.
Sum this bounded strip at fixed $t$ before taking
the maximum. This gives the two terms outside the
sum for $X_i$ involving $H'_i,\widehat M_i$.

For the quadratic at $j$, the single closure costs
$X_j+C_AUH'_j$ in value and $Y_j+C_AU^2H'_j$ for
positive derivatives. At order two at least two of
the three lines have width $a$, since two earlier
contractions would already have produced an extracted
degree. For three joining lines use the two narrower
angles and sum $C_A U^2\sum_{s\le j}q_s(a/d_s)^z$.
For two joining lines overlap gives a bounded integral
and the remaining closure costs, with the other vertex,
$C_AU^{1+\one_{\{z>0\}}}(UH'_j+\widehat M_j)$.
A bridge and two closures give at most
$C_A a(UH'_j+\widehat M_j)^2\le
 C'_A U^2(H'_j+\widehat M_j)$ by the crude displacement
bound and $aH'_j\le C$. The initial sextic with two
contractions costs $C_AU^2$. This proves \eqref{eq:movebounds}.

\paragraph{Closing both sums.}
Summing $Y_j$ first costs a geometric series. Take
the running maximum in the first two inequalities
and absorb $C_AU\widehat M_i$. In the definition of
$H'_i$ use the last two inequalities, the same sum for
$Y_j$ and absorb $C_AU H'_i$. This gives
\begin{align*}
 \widehat M_i&\lesssim_A U^2(q_i^2+H'_i)
   +\sum_{j<i}[(U^2+U\epsilon_j)\widehat M_j+U^3 H'_j],\\
 H'_i&\lesssim_A 1+U^2q_i^2+\widehat M_i+
                          U^2\sum_{j<i}(H'_j+\widehat M_j).
\end{align*}
Substitute the first in the second and absorb
$C_A U^2 H'_i$. The sum of the two unknowns is
bounded by $C_A(1+U^2 q_i^2)$ times at most
$\exp[C_A(U^2 f+U\sum_{j\le f}\epsilon_j)]$, uniformly
bounded as a multiplier since $d_j H'_j\le C\sqrt{d_j}$
and $\sum_{j\le f}T/d_j\le4T/(3d_N)\le C$.
Now $U^2H'_i+U^3\sum_{j<i}H'_j\le C_AU^2q_i^2$.
The same product applied to the first inequality
alone gives the asserted $\widehat M_i$. Since
$U^2q_i$ is bounded, reinsertion gives
\eqref{eq:movearray}, including the last quadratic
at $i=f$. Return to the definition of $H'_{f+1}$
to keep the original constant $C_0$.

Only the single projected closure in the bound for $V_j$
still costs $C_A U H'_j$ without another small factor.
The bare vertex has zero centered test. Its closure is
$-U\int s_j$ for either external spin, since the contracted
pair is ordered with creation first and has the opposite
spin. The rest of the projected vertex costs
$C_A U^2 q_j$ by summing raw increments on the nested
tests, hence $C_A U^2 q_j H'_j$ after signed integration
in units of $d_j^2$. Since $H'_j\le C_A q_j$ and
$\widehat M_j\le C_A U^2 q_j^2$, this proves
\eqref{eq:shellsign}.
\end{proof}

\begin{lemma}\label{lem:movetangent}
Use Lemma~\ref{lem:movearray} through line $L$.
Assume on these built shells the drift bounds
\eqref{eq:movedrift} below, including physical Hessians,
and the corresponding annular supports. For $P\in\Sigma_L$
write $\tau_P$ for a unit tangent and put
\[
 t_{j,L}=\sup_{P,\ |\bk-P|+|\omega|\le C d_L}
       |\partial_{\tau_P}\partial n_{j+1}(\omega,\bk)|
\]
for any additional spatial derivative or frequency
difference. For each integer $p\ge4$ there is a
$\sigma_p>0$ such that
\begin{align}
 t_{j,L}&\le C_{A,p}(U^2 d_j^{\sigma_p}+U^p),
                                  \qquad 0\le j\le L,\label{eq:tanshell}\\
 \sum_{j=s}^L t_{j,L}&\le C_{A,p}(U^2 d_s^{\sigma_p}+U^{p-2}),
                                  \qquad 0\le s\le L .\label{eq:movetangent}
\end{align}
Only the displayed direction uses the
geometry of the last curve. In particular $n_{L+1}$
is tested before its absorption.
\end{lemma}
\begin{proof}
\emph{The finite orders that matter.}
A bounded initial strip costs $C_AU^2$ by
\eqref{eq:movearray}. In the one-vertex contraction at
$j$ expand $\Lambda_j$ once into $\Lambda_0$ and its
increments. The first term contributes $C U^2d_j$.
Put $k_0=p+2$. For effective order $k>k_0$ use
\eqref{eq:valbranch} both on the direct quadratic
and on each centered increment at $i<j$. The latter
has two-derivative factor $(d_j/d_i)^2$, also for
the projected part by the raw vertex moments and
the signed mass of $s_j$. The factor
$q_i+H'_i+\widehat M_i/U$ is at most $C_AU^{-3}$
even at the last label. The geometric sums in width
and order therefore cost $C_{A,p}U^p$ per $j$.

At orders $2\le k\le k_0$ restore the full closing
line and expand the finite determinants, recombining
sectors before differentiation. Put $\delta=d_j$.
The ordinary lines are all lines in a direct graph,
or the lines before the closing contraction otherwise.
Let $a$ be their minimum width ($\delta$ in a direct
graph), $b$ the maximum including width one for any
initial higher vertex. A quartic has the label of its
first contraction. Form a spanning tree on ordinary
lines in decreasing width, so every path joining the
ends of a chord is at least as wide as that chord.
The closing line is an independent chord too. At
fixed labels the undifferentiated width bound and the
bound after two derivatives are
\begin{equation}\label{eq:movegap}
 \frac{\prod_{\mathrm{chords}} b_e}{\prod_{\mathrm{tree}} b_e}
     \le\delta a/b,\qquad
 |\partial^2(\text{term})|\le C_{A,k}U^k\delta/(ab).
\end{equation}
Indeed, above an intermediate threshold on the ordinary
widths, put $S=\sum_v(l_v-2)$ for the vertex degrees
$2l_v$. The excess of tree edges over chords is
$\sum_C(p_C/2-2)-S$ for components with $p_C$ exposed
fields, by counting their internal lines. The common
shift contributes $b^S=1$ since $S>0$ implies $b=1$.
An active component has at least six exposed fields
until the last ordinary label. An isolated higher
vertex counts as active from width one. The excess
therefore gives $a/b$ across the gaps by multiplying
the consecutive width ratios. At completion the
quadratic adds $a$ and in the quartic case the closing
chord adds $\delta$. With independent momenta fixed,
derivatives are routed on the tree and vertices, at
cost $C_k/a$ each. There are at most $2k-1$ lines
and $C_{k_0}q_j^{2k_0}$ assignments including the opening
of a closure. Every active label has at least one line.

\paragraph{A tree line involving several momenta.}
The cut across this line carries coefficients $0,\pm1$
in the independent momenta and the external variable.
Even vertex degrees imply an odd number of terms.
Thus a mixed line of width $y$ involves at least
two chords, each of width at most $y$. Its constraint
gains $Cy q_j$ by the two-angle argument in
Lemma~\ref{lem:valcut}, at any fixed remaining shift.

First suppose $b\ge\sqrt\delta$. Choose consecutive
widths $x<y_0$ of largest ratio, including $\delta,b$
as endpoints. Then $x/y_0\le(\delta/b)^{1/(2k)}$.
If $x/y_0$ exceeds a fixed small constant the angular
bound alone suffices, since $\delta/b$ is bounded
below in terms of that constant and $k$. Otherwise
a mixed line of width at most $x$ already saves $x/b$
after cancelling $1/b$ in \eqref{eq:movegap}.
Otherwise collapse the components at widths $\ge y_0$.
Each block has at least four slots, including the
case of a completed quartic awaiting closure. On $v$
blocks at least $2v-1$ lines remain, hence at least
$v$ chords. At most $v-1$ chords use a thin tree
edge, since sharing one would make it mixed.
Some chord of width $w=d_l\le x$ has only wide
edges along its path, or closes on its own vertex.

In the first case project its momentum on its ray
to the first frequency in the other factors.
With the two derivatives already distributed, write
$D(p)$ for all factors other than this chord. Split
its integral into
\[
 \int s_l(p)[D(p)-D(\pi_l p)]\,\dd p+
 \int s_l(p)D(\pi_l p)\,\dd p .
\]
Only the path and its incident vertices can change.
Each has width at least $y_0$, since a current terminal
is used first at the widest incident contraction.
The first integral gains $C_k w/y_0$ by one more
derivative on the enlarged tests. For a changed line
use the union of the two endpoint supports. In the
second integral hold the angle fixed and perform
the signed radial and frequency integral before taking
moduli. This gains $CwH'_l\le C\sqrt w$. In either
case the mixed constraint changes by at most $C_kw$,
within a fixed enlargement of its width $y$, and the
selected angles are unchanged. For a
self-contraction sum its full signed closure at
the vertex. By \eqref{eq:movearray} the relative
cost, also with up to two derivatives in vertex units, is
\begin{equation}\label{eq:moveleaf}
 C_A w(H'_l+\widehat M_l/U)
       \le C'_A w q_l^2\le C''_A\sqrt w .
\end{equation}
Here the maximum at $l$ includes every earlier
vertex tested against this line. On an initial
higher vertex use one extra moment and projection.
Consequently the bound in this case is at most
$C_{A,k}U^k q_j(\delta/a)(\delta/b)^{1/(4k)}$
per assignment. It sums even with the stated label count.

\paragraph{Translations at comparable small widths.}
We need a directional estimate when $b<\sqrt\delta$.
Put $r=\delta^{1/32}$, $\lambda=\delta^{1/4}$ and
$\Phi(w)=r+\min(1,(w/\lambda)^{1/64})$. Increase
the fixed initial strip as necessary. Given exterior
spatial arguments leave a gap of length $cr$ in
$[r,2r]$ missed by their distances to $\{P,-P\}$.
Below the gap assign velocity $\tau_P$ near $P$,
$-\tau_P$ near $-P$, and above it assign zero.
For an assignment respecting conservation let
$\mathcal D_v$ be its constant translation derivative.
For $z=1,2$ and any additional conserving variation
with bounded constant coefficients or frequency difference we claim
\begin{equation}\label{eq:movevelocity}
 d_s^z|\mathcal D_v\partial^{z-1}\Lambda_s|
       \le C_{A,M,c}(U^2\Phi(d_s)+U^M)
                    \qquad (s\le L,\ M\ge2).
\end{equation}
Here $M$ denotes a fixed integer order of approximation.

For this routing, four conserved signed spatial
momenta within $C\lambda$ of $\Sigma_L$ pair into
opposites to accuracy $C\lambda^{1/3}$. The small
tube excludes reciprocal translates. After projection
to the curve, if two tangents have determinant of
modulus at least $\lambda^{1/3}$, correct the sum by
moving those two points by $O(\lambda^{2/3})$. The
inverse linear norm is $O(\lambda^{-1/3})$ and the
tangents are Lipschitz, giving a contraction on that
ball with a sufficiently large fixed radius factor.
For the corrected sum use uniqueness of an unordered
chord pair of given nonzero sum by strict convexity
and central symmetry as in Estimate~\ref{est:sector}.
At zero sum the two pairs are antipodal directly.
If instead all tangent sines are small, the curvature
lower bound puts all four points near two antipodes,
with two of each by conservation. The error is $o(r)$,
so the signed velocities cancel across a preserved gap.

Take the ordinary derivative first. For $p$ additional
momenta, including dependent tree momenta as well as
chords, put $p+1$ disjoint buffered subintervals in the
middle half of the given gap. On each use the product
of smooth cutoffs on the new distances, zero in its
middle and one outside its buffer. At least one product
is one. Divide by the sum and split the pieces by sides
and antipodes. These functions are periodic, constant
near the two centres, with derivatives of order $z$
bounded by $C_{p,c}r^{-z}$. The intervals are held
fixed in the local differentiation. On each piece
translate the independent spatial chords on the full
torus, with their assigned constant velocities. On
the support, including that of differentiated cutoffs,
conservation at every quartic forces the velocities of
the tree momenta by uniqueness of routing. The smaller
gap has a fixed fraction of the original length at
each of finitely many expansions. Frequency translations
do not change this partition.

On a moved line at width $w=d_l\le\lambda$ the
directional derivative of either denominator costs
$C_A(r+w(1+U^2 q_l^2))$ by rotation of the normal,
drift to $\Sigma_L$ and conjugation at the first
frequencies. A second derivative costs
$C_A(1+U^2 q_l^2)$. Since $w(1+U^2 q_l^2)\le C\sqrt w$,
one normalized velocity derivative gains $C_A r$
even with one other normalized derivative, by the
chain rule on the annulus. This estimate passes
to chord masses. A partition costs $w/r\le r$
in these units.

Prove \eqref{eq:movevelocity} by induction from $M=2$,
which follows from positive physical moments.
Orders from $M$ in the expanded quartic cost
$C_{A,M}U^M$ by the geometric derivative sum.
At order $2\le k'<M$, minimum width $u$ and
maximum $w$, the raw estimate is
$C_{A,k'}U^{k'}(d_s/u)^z(u/w)$ by the quartic
count above. Keep it if $w\ge\lambda$. Otherwise
apply the translation bound on lines and partitions.
For a derivative on a vertex use the induction at
$M-1$ with its reduced gap, and at least one further
factor $C_A U$ from another vertex. Thus in either
case the numerator is bounded by
$C_{A,M,c}(U^{k'}\Phi(w)+U^M)$. The two ratios
are summable even with a polynomial in the label
span since $\Phi(w)\le(w/d_s)^{1/64}\Phi(d_s)$.
The bare constant disappears and the initial
correction costs $CU^2d_s$. This proves the claim.
For $\Lambda_s(k,p,p,k)$ and $k$ at the external
point it holds after angular integration for a
derivative on $k$ alone. The rays approaching an
antipode within $3r$ have length $O(r)$ and use
the raw positive moment. On the others $p$ is
stationary. Radial suprema are allowed inside
this angular integral.

Now if $\delta/a\le\sqrt r$, use \eqref{eq:movegap}
and the angular factor $C b q_j$. Otherwise apply
the translation, including the independent closing
chord. A velocity derivative on a line or partition
together with the ordinary derivative costs at most
$C_A r/\delta^2$, hence after angular gain at most
$C_{A,k}U^k q_j r a/\delta\le C_{A,k}U^k q_j\sqrt r$.
For a velocity derivative on a vertex use
\eqref{eq:movevelocity} at $M=p+4k_0+6$. Both
inverse widths cost at most $1/a$ since the first
derivative held the closing chord fixed. The vertex
width is at most $b<\sqrt\delta$. Hence at this $j$
the mixed terms in this range cost at most
\[
 C_{A,p}\sum_{k=2}^{k_0}U^k q_j^{2k_0+1}
    \bigl(\delta^{1/64}+\delta^{1/256}+U^{M-1}\bigr).
\]
The last term fits $C_{A,p}U^p$ since
$q_j^{2k_0+1}\le C_p U^{-4k_0-2}$.

\paragraph{Single-variable lines.}
If no tree edge is mixed, form the incidence graph
between the $k$ chords plus the exterior variable
and the interaction vertices. Each incidence occupies
at least two slots by conservation. For $v$ vertices
there are $2(k+v)$ slots, so connectedness forces
a tree with exactly two slots at each incidence.
The charge imbalance sums to zero on each side.
Removing leaves shows that every incidence is balanced,
hence its slots have identical momenta. A chord leaf
is a self-contraction. Lines of a given variable have
comparable widths by shell exclusion, also with the
bounded frequency translations.

If the ordinary widths have a gap exceeding this
overlap factor, use the first such gap starting at $a$,
including an initial higher vertex at width one.
On collapsing wider components at least one has six
or more fields since an active component has yet to
return. The others have at least four. Thus on $v'$
blocks there are at least $2v'$ remaining lines,
at least $v'+1$ chords including any final closure.
At most $v'-1$ use thin tree edges. A thin chord
cannot use a wide tree edge since their momenta
would agree. Thus two self-contractions have width
$O_k(a)$. With no gap all ordinary widths are comparable
to $a$, and at least one chord is a leaf since all
interaction degrees are at least two.

For an initial higher vertex $b=1$ and one such
gain \eqref{eq:moveleaf} suffices. With only quartics
two chord leaves occur at distinct vertices, since
each vertex has incidence degree two and the tree
also contains the exterior variable. Their combined
relative bound is $C_A ab q_j^4$. Both cases leave at
most $C_{A,k}U^k\delta q_j^4$ per assignment.

The only remaining tree is a path of quartics from
the external variable to one chord leaf. Every ordinary
width is comparable to $a$ and the leaf has width
comparable to $\delta$. Indeed a closing line elsewhere
has a comparable ordinary partner. Only the first
vertex depends on the external momentum. Use the
integrated diagonal estimate \eqref{eq:movevelocity}
at the same $M$ there, the signed closure $C_A\delta^2 W_j$
at the last vertex and bounded absolute integrals per
angle for the intervening pairs. At fixed $a,\delta$
there are boundedly many assignments. Their cost is
\[
 C_{A,k} U^{k-2}(\delta/a)^2 W_j
                          [U^2\Phi(a)+U^M].
\]
The ratio replaces $\Phi(a)$ by $C\Phi(\delta)$
upon summation. Use $W_j\le C q_j^2$ in the first
term and $W_j\le C U^{-2}$ in the second. This
includes $k=2$ with no intervening vertex.
In every decaying term absorb the polynomial in $q_j$
by taking $\sigma_p=\tfrac12\min(1/(8k_0),1/256)$.
Indeed for $b\ge\sqrt\delta$ we have
$(\delta/b)^{1/(4k)}\le\delta^{1/(8k_0)}$. This proves \eqref{eq:tanshell}.
Summing it and using $1+L\le C U^{-2}$ gives
\eqref{eq:movetangent}.
\end{proof}

\begin{proposition}\label{prop:moveframe}
With the ultraviolet input above, for $0\le i\le f$
the provisional quartic estimates through input $i$
suffice to construct $s_i$ and $n_{i+1}$. The strict
curve margins, shell exclusion, six-moment line
bounds and the hypotheses of Lemma~\ref{lem:movearray}
hold, with \eqref{eq:movearray} and
\eqref{eq:movetangent}. In particular for $s\le i$,
\begin{align}
 \sup|\partial^z(D_i-D_{s-1})|&\le C_A W_s d_s^{2-z}
                              &&(z=0,1),\nonumber\\
 \sup|\partial^z D_i|&\le C_A(1+U^2 q_i^2)d_i^{2-z}
                              &&(z=2,3),\label{eq:movedrift}\\
 \|n_{i+1}\|_{d_i,6}&\le C_AU d_i,\qquad
 Z_i=1+O_A(U^2) &&\text{on }\Sigma_i .\nonumber
\end{align}
Write $B_i^\Sigma=B^{[i+1]}$ and restrict $Z_i$ to
$P_i$. Let $P(a),B^\Sigma(a)$ denote the same curve
and density for $\xi+a-\ii\omega$. With $s_j^0$ the
shell obtained with $D_{-1}$ in both masks and in
the inverse, define the partial Hartree shift by
\begin{equation}\label{eq:hartreeflow}
 a_i^{\mathrm{H}}=-U\biggl[C_>(0^-,0)+
      \sum_{j<i} H(\pi T/d_{j+1})\int s_j^0(k)\dd k\biggr]
     =U n_{0,\infty}+O(U d_i^2),
\end{equation}
where $n_{0,\infty}$ is the free bulk occupation per spin.
In the fixed window through $i=J-1$ all displayed
weights are one. On the whole moving prefix,
\begin{equation}\label{eq:hcurve}
 \|P_i-P(a_i^{\mathrm{H}})\|_{C^2}+\|Z_i-1\|_{C^1}
       +\|B_i^\Sigma-B^\Sigma(a_i^{\mathrm{H}})\|_{C^1}
     \le C_A U^2 .
\end{equation}
Use polar angle for all norms. Write $\Delta_s F_i=F_i-F_{s-1}$
for $1\le s\le i$. With $p,\sigma_p$ as in
Lemma~\ref{lem:movetangent},
\begin{align}
 \|\Delta_s P_i\|_\infty&\le C_A W_s d_s^2,\nonumber\\
 \|\Delta_s P_i\|_{C^1}+\|\Delta_s Z_i\|_\infty+
           \|\Delta_s B_i^\Sigma\|_\infty
        &\le C_A W_s d_s,\label{eq:frametail}\\
 \|\Delta_s P_i\|_{C^2}+\|\Delta_s Z_i\|_{C^1}
       +\|\Delta_s B_i^\Sigma\|_{C^1}
        &\le C_{A,p}(U\sqrt{d_s}+U^2 d_s^{\sigma_p}+U^{p-2}).
          \nonumber
\end{align}
At $f=J-1$ in the fixed window these are the
earlier line and entry bounds of Lemma~\ref{lem:buildline}.
No estimate of the quartic output at $f+1$ enters.
\end{proposition}
\begin{proof}
\emph{Order of construction.}
Start with $D_{-1}=\xi-\ii\omega$, $c_0=H(|D_{-1}|)$,
and $n_0$ a real constant of order $U$ plus $O(U^2)$
through six moments. The free sea lies in
$|k_\alpha|\le\arccos(1-\mu)<\pi/4$ and the Hessian
of $\xi$ is positive definite there. Radial slopes on
the boundary are positive by strict convexity. Choose
strict margins with slack for these quantities, the
radius and curvature and for the eight-momentum
condition in Estimate~\ref{est:sector}. The initial
absorption satisfies them by smooth perturbation.
Inversion, conjugation and square symmetries are
preserved by changing variables in each integral.

When constructing $s_i$ for $i>0$ the two preceding
lemmas with $f=L=i-1$ have supplied the estimates
through $n_i$. In particular the envelope for this
step is already determined, with
$\sqrt{d_i} H'_i\le C_0+C_A\sup_s\sqrt{d_s}W_s
=C_0+O_A(U)$. We first check the denominator estimates
including $c_i n_i$, then the geometry, and finally
all line estimates before using the two lemmas
again.

\paragraph{Derivatives and drift.}
At $s\le i$ the mask depends only on $D_{s-1}$.
Its derivatives through three cost $C d_s^{-z}$
by the smooth chain rule, including the integral
difference rule in Lemma~\ref{lem:buildline}.
Indeed the first derivatives of the input are bounded
and its scaled orders two and three, after division
by $d_s$, are bounded by $C d_s H'_{s-1}$ for
$s\ge1$. Equivalently one can start with the free
bounds and use
$d_s^{z-1}\sum_{l<s}W_l d_l^{2-z}\le\sum_l W_l d_l
=O(U)$ for $1\le z\le3$.
The product rule gives
\[
  \sup|\partial^z(c_s n_s)|\le C_A W_s d_s^{2-z}
                  \qquad(0\le z\le3).
\]
Here $d_{s-1}=4d_s$ and the estimates hold on the
enlarged translates of the support. Sum the geometric
series with the polynomial weight for $z=0,1$ to get
the first line of \eqref{eq:movedrift}.

At a fixed argument only boundedly many $c_s$ are in
transition. There $|D_{s-1}|\asymp d_s$ and subsequent
value drift is $O_A(W_s d_s^2)=o(d_s)$, so
$|D_i|\asymp d_s$. For a divided difference of order
at most three take the union of the transition lists
at its finitely many translates. Include also a label
if two translates lie on different plateaux. Then
$d_s\le C T$ by the bounded first differences, adding
only boundedly many labels since $s\le N$. This counts
all differences hitting the mask, even at the last
thermal spacing. On a transition the Hessian of
$c_s n_s$ costs $C(V_{s-1}+N_{s-1})$ for $s>0$,
and off transitions it costs at most $C N_{s-1}$.
A third derivative costs $C(V_{s-1}+N_{s-1})/d_s$
and the inverse widths sum geometrically.
Thus the Hessian and $d_i$ times the third derivative
are bounded by $H'_i$ with fixed $C_0,C_1$ including
the free and initial terms. This proves the second
line of \eqref{eq:movedrift}. On the last bounded
number of overlapping labels the same definition
also bounds the value and gradient changes in units
$d_i^2,d_i$ by $C H'_i$.

\paragraph{The next curvature.}
The total value and first derivative drift from
the free symbol are $O_A(U)$. The real part at
$\pi T$ has one zero on each ray by transversality
in the fixed tube and separation outside it.
Conjugation and first differences give
$|\Im D_i|\ge|\omega|/2$ and hence
$|D_i|\asymp |\omega|+|\Re D_i(\pi T,\bk)|$
in the tube. For $i>0$ corresponding zeros and
tangents on the same ray at $i-1,i$ differ by
$O_A(W_i d_i^2)$ and $O_A(W_i d_i)$, respectively.
For the second assertion use the earlier Hessian
times the displacement, with $d_i H'_{i-1}$ bounded.

\paragraph{The masks at the two central frequencies.}
At $P_i$ every $c_s$, $s\le i$, has the same value
at both frequencies, also in a spatial neighbourhood.
Write $\partial_0$ for the central divided difference.
The bound $\sum_{j<i}d_j N_j\le C_A U^2$ and the
initial remainder give $\partial_0 D_t=-\ii+O_A(U^2)$
there for $-1\le t\le i$. Moreover
$|\Re D_{s-1}|\le C_A W_s d_s^2$ by drift.
Thus all masks are locally one except possibly on
a bounded strip $d_s\asymp T$, excluding $s=0$ by
the choice of $T_0$. On that strip, with $\tau$
the new unit tangent and $R_s=U q_s^2$, we claim
\begin{equation}\label{eq:centralmask}
 |c_s-H(\pi T/d_s)|\le C_A U,\qquad
 |\nabla c_s|+d_s|\partial_\tau\nabla c_s|
      \le C_A R_s .
\end{equation}
Indeed $W_s d_s\le C U$, giving the value bound.
At $P_i$ the real tangential derivative of $D_{s-1}$
costs $C_A W_s d_s$ by subtracting that of $D_i$.
The whole imaginary gradient costs $C_A T U^2 q_s^2$.
To see this differentiate the central difference.
The unmasked mixed derivatives cost
$C_A(U^2+\sum_{j<s}N_j)$ and a differentiated mask
costs $C/d_t$ against $|\partial_0 n_t|\le C_A d_t U^2 q_t$
on the bounded strip. Conjugation supplies the factor
$\pi T$. The imaginary spatial Hessian costs $C_A R_s$
by summing the unmasked second derivatives and the
boundedly many mask terms of size $C_A W_t$.
For the radial profile considered as a function of
the real and imaginary parts, its real-coordinate
derivative is $O(|\Re D_{s-1}|/d_s^2)$, its other
derivative $O(1/d_s)$ and its Hessian $O(1/d_s^2)$.
The chain rule now gives \eqref{eq:centralmask}, using
$d_s(1+U^2 q_s^2)\le C$ on the real Hessian.

For the unmasked derivatives of $n_s$ with one
tangent use \eqref{eq:movetangent} at $L=i-1$ if
$i>0$. The new point is inside that tube. Changing
the tangent costs $C_A W_i d_i\sum_{j<i}N_j=O_A(U^3)$.
Include $n_0$ by Proposition~\ref{prop:uv}. Derivatives
on masks in the gradient, its tangential derivative
or $\partial_\tau\partial_0 D_i$ together cost at most
$C_A\sum_{d_s\asymp T}d_s R_s W_s=O_A(U^2)$ by
\eqref{eq:centralmask} and the equality of the two masks.
In fact $|\partial_\tau\nabla c_s|\,|n_s|$
costs $C_A R_s W_s d_s$, as does
$|\nabla c_s|\,|\partial n_s|$. Here
$\sum_s d_s R_s W_s\le C U^2\sum_s d_s q_s^4$.
Thus on $P_i$
\begin{equation}\label{eq:centraljet}
 |\nabla(E_i-\xi)|+|\partial_\tau\nabla(E_i-\xi)|
       +|\partial_\tau\partial_0(D_i-D_{-1})|\le C_A U^2 .
\end{equation}

\paragraph{The displacement on each ray.}
The signed shell comparison needed here is
\begin{equation}\label{eq:shiftline}
 \sup_\theta\biggl|T\sum_\omega\int(s_j-s_j^0)
             (\omega,\rho e_\theta)\rho\dd\rho\biggr|\le C_A U d_j .
\end{equation}
For $j<i$ translate the interacting integral alone
to align its zero radius with the free one. The
translation is $O_A(U)$ and the polar Jacobian changes
by $O_A(U)$. Both supports are interior and within
$C d_j$ of the free zero after translation. There
the translated $D_j$ differs from $D_{-1}$ by
$O_A(Ud_j)$ by integrating the first derivative
differences from the aligned point, using smoothness
of the free gradient and the central slope. The
first mask uses $D_{j-1}$, adding only $C_A W_j d_j^2$.
Both denominators therefore have modulus at least
$c d_j$ on the union of the shells. Smooth inversion
costs $C_A U/d_j$ in the line on measure $O(d_j^2)$.
Fixed broad shells can use the unshifted $O_A(U)$
comparison directly. This proves \eqref{eq:shiftline}
without translating a line of the recursion.

In \eqref{eq:hartreeflow} the unweighted sum telescopes
with the high part to the free left value minus
$H(|D_{-1}|/d_i)/D_{-1}$ integrated at equal times.
The latter costs $C d_i^2$. Freeze the radial energy
Jacobian at zero on each ray. Simultaneous reversal
of energy and frequency cancels the frozen term,
and the remaining integrand is bounded. Restoring
the weights changes only boundedly many widths
comparable to $T$, each with signed free mass $O(T^2)$.
This gives the stated error and sign, including $i=0$.

At $P_i$, Proposition~\ref{prop:uv}, \eqref{eq:shellsign},
\eqref{eq:centralmask} and \eqref{eq:shiftline} give
\[
 |E_i(P_i)-\xi(P_i)-a_i^{\mathrm{H}}|
     \le C_A U^2\biggl(1+\sum_{j<i}(q_j^2 d_j^2+d_j)\biggr).
\]
Radial transversality gives the $O_A(U^2)$ displacement
from $P(a_i^{\mathrm{H}})$. Differentiate $E_i(P_i)=0$
once using \eqref{eq:centraljet}, then use
\[
 \nabla E_i(P_i)\cdot P_i''=-P_i'\cdot\nabla^2 E_i(P_i)P_i'.
\]
For $P_i=\rho_i e_\theta$ the coefficient of $\rho_i''$
is the radial slope. Thus the same error holds through
two derivatives. The central difference gives the
$C^1$ estimate on $Z_i$. Differentiating the density
in \eqref{eq:frame} gives \eqref{eq:hcurve}
since $\nu_0$ has smooth positive density. This
proves the curvature margins before constructing
$s_i$, including a last mask off its plateau.

\paragraph{Sector bounds and signed products.}
The annulus for $s_i=(c_i-c_{i+1})/D_i$ in the frame
of $\Sigma_i$ follows from the drift and the plateau.
The same is true relative to $\Sigma_{i-1}$ with a
fixed enlargement. At the coarser end of every jump
the drift is $o(d_s)$ in value and $o(\sqrt{d_s})$
in gradient. This gives nesting as above and disjoint
supports beyond a fixed label delay.

Take $t=d_i$ and a $t,t,\sqrt t$ chart. For
$D_{i-1}/t,D_i/t$ the localized unweighted estimate
of Lemma~\ref{lem:buildline} uses scaled derivatives
through two with at most one tangent. To bound the
first tangent derivative follow the curve to that
tangential position. Normal rotation costs $C\sqrt t$,
normal and frequency displacement cost $C t H'_i$ in
the gradient, and the imaginary gradient at $\pi T$
costs $C T H'_i$ by conjugation. The second derivatives
in this test cost at most $C\sqrt t H'_i$. The same
box test on the physical gradient itself uses the
third derivatives times at most $t^{3/2}$. These
are uniform by the envelope bound. Broad initial
widths use fixed charts.

For physical derivatives of order $2\le z\le6$ in
the localized variation of the scaled denominator,
a preceding absorbed term costs $C_A U(t/d_s)^{z-1}$
by its raw six moments, the profile at $s$ and
restriction after differentiation. Their sum is
$O_A(U)$. First construct the profile $c_i$ with
$s<i$, then include $c_i n_i$ for $D_i$. The smooth
outer derivatives and the reciprocal continued inside
the excluded disk are estimated exactly by the
box and integral difference rules in
Lemma~\ref{lem:buildline}. Thus $c_i$ and $t s_i$
have bounded six moments locally. The sector mass is
$O(t^{3/2})$ and the absolute mass per angle $O(t)$.

At fixed angle let $x$ be radial displacement times
the radial slope of $\Re D_i$ at the zero, $y=Z_i\omega$.
Taylor expansion about the two central frequencies
as in Lemma~\ref{lem:buildline} gives affine error
$C H'_i t$ in annular units for both denominators
and those in overlapping lines. This uses only
the last bounded delay. On any later curve already
reached the error at the earlier width $t$ is
$C_A(1+U^2 q_i^2)t$ by \eqref{eq:movedrift}. The
polar Jacobian variation costs $O(t)$. For a single
line the affine term against constant density
cancels by simultaneous reversal on the discrete
mesh, giving signed mass $C H'_i t^2$. For the
product at equal momentum the affine integrand
is a radial annular function times $(x-\ii y)^{-2}$.
Its plane integral is zero by angular integration.
The mesh costs $CT/t$ by integrating the absolute
first frequency derivative in rescaled units.
This proves \eqref{eq:phsquare}, with absolute
bounds on the fixed initial strip.

We can now apply \eqref{eq:sector} to get the
raw norm of $n_{i+1}$ and recompute the centered
array with last line $i$. Lemmas~\ref{lem:movearray}
and~\ref{lem:movetangent} apply through this line.
All geometric, scaled derivative and profile margins
can be fixed before $A$, using unit slack in the raw
inner norms, then taking $U$ small depending on $A$.
The bound $\sqrt{d_i}H'_i\le C_{\mathrm{geom}}$ closes
with $C_{\mathrm{geom}}>C_0$. This proves the induction.
For the input at $J$ repeat the localized denominator
estimate at $t=d_J$ using $s<J$. The raw norm of
$n_J$ follows at the preceding width. Bounds on its
value and derivatives through order two follow from
$V_{J-1},N_{J-1}$ in \eqref{eq:movearray}, since
$d_{J-1}=4d_J$. Thus $\Theta_0=C_A U^{-2}$ suffices.

\paragraph{Comparison of two constructed frames.}
In going from $l-1$ to $l$, the zero moves by
$O_A(W_l d_l^2)$ and its tangent by $O_A(W_l d_l)$.
The central slope and density change by $O_A(W_l d_l)$
by \eqref{eq:movedrift}, including the old mixed
derivative times the displacement. For one further
angular derivative compare the identities just used.
Transport of the old Hessian or mixed difference costs
$C_A(1+U^2 q_l^2)W_l d_l$ by the third derivative
bound. The tangent change costs at most the same.
For the new term $c_l n_l$ use \eqref{eq:tanshell}
at $L=j=l-1$ with the old tangent. Its rotation costs
$C_A W_l d_l N_{l-1}$, and derivatives hitting $c_l$
cost $C_A d_l R_l W_l$ by \eqref{eq:centralmask}.
Summing from $l=s$ gives \eqref{eq:frametail}, since
$\sum_{l\ge s}q_l^4 d_l\le C\sqrt{d_s}$ and
$i+1\le C U^{-2}$. The geometric induction only
needs $p=4$. Higher fixed orders estimate the same
lines after construction.
\end{proof}

\clearpage

\section{The flow of the Cooper interaction}\label{loc:4}\label{app:b3}

On the interval on which the previous estimates have been
proved, each integration can change the four-point kernel by
order $U^2$. The attraction we wish to follow is itself of order
$U^2$. Adding absolute values over order $U^{-2}$ integrations
would thus lose even its sign. We shall instead add the returns
of an opposite pair with their signs, estimating separately the
error in doing so. We work first in the bulk.

\needspace{7\baselineskip}

\subsection{The four-point kernel}\label{loc:4.1}

A comparison of two successive kernels involves two choices.
We must decide which external momenta represent an opposite
pair and with which measure an intermediate pair is summed.
It is convenient to allow the index of the curve to differ
from that of the interaction.

Let $\Gamma_j^Q(k,p)$ be the opposite-spin amplitude of $\Lambda_j$
between $(p,Q-p)$ and $(k,Q-k)$, with the up spin first. Set
\[
 G_j^{[i]}(\theta,\varphi)=\sqrt{B^{[i]}(\theta)}
 \,\Gamma_j^0(K_\theta^{[i]},K_\varphi^{[i]})
 \sqrt{B^{[i]}(\varphi)},\qquad \widetilde G_j=G_j^{[j]} .
\]
These kernels are real symmetric. Reverse the ordered word, interchange
creation and annihilation and reflect space and time. Each contraction
retains its argument and order, including at a density. Crossings are
preserved, and the surviving pairs are transposed. For reality,
complex conjugation reverses all Fourier indices. At zero total
momentum spin interchange and two reorderings restore them. We use the larger of the uniform row and column $L^2(\nu_0)$
norms, denoted by $\mathcal S$. It dominates the Hilbert--Schmidt
norm and $\|ADB\|_{\mathcal S}\le
\|A\|_{\mathcal S}\|D\|_{\mathrm{op}}\|B\|_{\mathcal S}$.

\needspace{7\baselineskip}

\subsection{The running Fermi surface}\label{loc:4.2}

We determine $K_\theta^{[i]}$ and $B^{[i]}$ from the
denominator before step $i$. Recall the estimates for
$E_{i-1}$ in Section~\ref{loc:3.6}.

Since $a_i=O(U)$ and the original radial derivative and curvature
are bounded below, the implicit function theorem and the $C^2$
estimate give a unique radial zero in the tube and positive curvature.
The angular measure of one pair of lines is
\begin{equation}\label{eq:frame}
 B^{[i]}\dd\nu_0=
 \frac{\log(4)}{(2\pi)^2}
 \frac{|P'_{i-1}|}{|\nabla E_{i-1}(P_{i-1})|Z_{i-1}(P_{i-1})}
 \dd\theta,\qquad K_\theta^{[i]}=(\pi T,P_{i-1}(\theta)).
\end{equation}
In particular $B^{[i]}=w_0+O(U)$. Between frames $s$ and $l>s$
the change of position is at most $C_AW_s d_s^2$ by transversality.
The first derivative estimate also bounds the change of density by
$C_AW_s d_s$, using conjugation and a frequency difference to compare
the two $Z$'s. We move an opposite pair together so that conservation
is preserved. A derivative of the nonconstant quartic costs
$C_AU^2/d_s$ by summing its increments. Thus for
$b_0=\lceil K\log(2/U)\rceil$, $K\log(4)>192$, changing frame from
$b_0$ to any $l\in[b_0,m_0]$ costs $O_A(U^{12})$ in the weighted
kernel. At later scales we stop changing frame at $J$.

\paragraph{The initial condition.}
Assume $N\ge2m_0$. The scale $b_0$ has been chosen so that the
omitted low energy part of the crossed graph is already negligible
while $Ub_0$ is still small. Write $\Gamma_{b_0}^{\mathrm{ang}}$ for
the unweighted kernel on its own curve. Its expansion is
\begin{equation}\label{eq:early}
 \Gamma_{b_0}^{\mathrm{ang}}=u_b\mathsf P_0+U^2\mathcal C+E_b,\qquad
 u_b=U+O(U^2\log(2/U)),
\end{equation}
\[
 \|E_b\|_{\mathcal S}\le CU^3\log(2/U),\quad
 \|\mathsf Q_0E_b\mathsf Q_0\|_{\mathcal S}\le CU^3 .
\]
We explain the extra cancellation in the projected estimate
before proving it. The terms of second order in \eqref{eq:early}
are those of \eqref{eq:vertex2}, with the
unintegrated disk omitted. One must first compare the crossed term with the free
one at free external momenta. Translate the narrower loop variable
at angle $\alpha$ by $P_{b_0-1}(\alpha)-P_{-1}(\alpha)$. At width
$w$ the difference of the aligned denominators is $O(Uw)$ by the
drift to the last curve and the $O(U)$ change of slope. The joint
conservation estimate in the proof of Lemma~\ref{lem:valcut}
for the other line gives the
following total cost, including the Jacobian and the change of
vertices,
\[
 CU^3\sum_{i<b_0}(1+i)d_i^{1/4}\sum_{i\le j<b_0}d_j/d_i\le C'U^3 .
\]
Only now do we apply Estimate~\ref{est:bubble} with $\widehat P=P$,
$d=d_{b_0}$ and transfer frequency $2\pi T$. The cost before the
factor $U^2$ is $O(L(d_{b_0})+L(4\pi T))=O(U)$. The improved last bound requires projecting at both
ends before summing the terms of order three. In particular a
logarithmic pair sum with a constant end then vanishes.

\begin{lemma}\label{lem:initial}
There is a decomposition $\widetilde G_{b_0}=pP_++D_b$ with
$P_+D_b=0$, $P_+$ a rank-one orthogonal projection, and
\[
 p=w_0U+O(U^2\log(2/U)),\quad
 \|P_+-\mathsf P_0\|_{\mathcal S}\le CU,\quad
 U^{-2}D_b=w_0 C_\perp+O_{\mathcal S}(U).
\]
Consequently the lowest eigenvalue $-\widetilde g_{b_0}$ is simple,
in the $d_{xy}$ sector, and
$\widetilde g_{b_0}=U^2(w_0|\lambda_*|+O(U))$.
\end{lemma}
\begin{proof}
The first term after weighting is $u_b|\sqrt B\rangle\langle\sqrt B|$,
where $B=B^{[b_0]}$. Its normalized vector differs from one by $O(U)$
uniformly. The remaining operator has norm $O_{\mathcal S}(U^2)$.
The variational principle gives a single eigenvalue near $w_0U$.
The eigenvalue equation projected off $\sqrt B$ bounds the transverse
component of its unit vector by $CU$ even in supremum norm. Compress
now on both sides by $1-P_+$. The first term costs $O(U^3)$ as
each projection gains $U$. In the second term we can replace both
weights by $\sqrt{w_0}$ and both projections by $\mathsf Q_0$
at this same cost. For $E_b$ the error of this replacement is
$O(U^4\log(2/U))$, so \eqref{eq:early} applies. The gap of
Theorem~\ref{thm:gap} survives the resulting $O(U)$ perturbation
after division by $U^2$. The isolated eigenprojection commutes with
the square symmetries and retains its character by continuity.
\end{proof}

In proving the initial condition we use only a trial interval.
At subsequent scales the comparison will be made up to and
including the first output following the last input on which
the trial bound is imposed. There are three
different errors to control. Moving the two internal momenta of a
crossed graph independently would change its transfer. Dropping
the signs in an angular chain would destroy the repulsive
denominator. Finally, replacing the whole kernel by its restriction
to the curve would leave no estimate for the next application of
Section~\ref{loc:3.5}.

\paragraph{Moving two momenta at fixed transfer.}

Work at any $N(T)\ge2m_0$, including a fixed reference
$N(T_{\mathrm{r}})=2m_0$. Write $b=b_0=\lceil K\log(2/U)\rceil$
here, and $L_U=1+\log(2/U)$. This index is available
by the initial $CU$ bound in Section~\ref{sec:flow}.
A tilde on $G_i,g_i$ uses the frame at $i$ itself.
In $L^2(\nu_0)$ let $\mathsf P_0$ project
onto constants and $\mathsf Q_0=I-\mathsf P_0$. The
static operator $\cC$ below has kernel $\chi(\bk+\bp)$
on free momenta, with the notation of Theorem~\ref{thm:gap}.
\begin{lemma}\label{lem:pairedshift}
Let $P$ parametrize by rays a strictly convex curve
with the uniform margins above and $P(\theta+\pi)=-P(\theta)$.
Let $\Delta$ be a $C^2$ vector field on the parameter circle
with $\Delta(\theta+\pi)=-\Delta(\theta)$.
For $P_i=P(\theta_i)$, $\Delta_i=\Delta(\theta_i)$,
\begin{equation}\label{eq:pairedshift}
 |\Delta_1+\Delta_2-\Delta_3-\Delta_4|
      \le C\|\Delta\|_{C^2}|P_1+P_2-P_3-P_4| .
\end{equation}
\end{lemma}
\begin{proof}
Write $K'$ for the enclosed convex body. For
$Q\in 2K'\setminus\{0\}$ there is a unique unordered
pair $P(\alpha)+P(\gamma)=Q$. Indeed, orient the
first axis along $Q$. The length of a parallel chord
is even and strictly concave in the transverse
coordinate, falls from the central length to zero,
and takes the value $|Q|$ at two opposite coordinates
or just at the centre. The two choices exchange the
summands by central symmetry. Thus
$F(Q)=\Delta(\alpha)+\Delta(\gamma)$ is well defined,
also at zero with $F(0)=0$, and continuous by compactness.
In the punctured interior
\[
  D F=[\Delta'(\alpha),\Delta'(\gamma)]
              [P'(\alpha),P'(\gamma)]^{-1}.
\]
The absolute determinant in the denominator dominates
the distance of $\alpha-\gamma$ to $\pi\Z$ by the
bounds on speed and curvature and the half-turn
symmetry. The numerator after multiplication by the
adjugate vanishes at coincidence and at antipodes.
It is Lipschitz with constant $C\|\Delta\|_{C^2}$.
Thus $F$ has this derivative bound. Integrate along
a segment, splitting at zero if necessary and passing
to boundary endpoints by continuity. This proves
\eqref{eq:pairedshift}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:early}]
Write $F_b=\Gamma_b^{\mathrm{ang}}$ and recall that restricting all the
quartic increments to the final test costs $C U^2 b$. This gives
the error before separating the scalar part.
\emph{The two-line terms.}
Use the initial quartic, the single closures of
the initial sextic and the two-vertex terms. The
higher effective orders total $O(U^3 b)$ by
\eqref{eq:sector}. The initial vertices can be
kept through bare order two by Proposition~\ref{prop:uv},
at total cost $O(U^3)$ for the error since
$\sum d_j\le C$. Bridges carrying an exterior
momentum vanish on the common plateau by
\eqref{eq:movedrift} and $T/d_b=o(1)$.
At widths $x=d_j\le y=d_i$ choose the narrower
momentum independent. The integral of absolute values
of two lines costs $Cx/y$ at fixed exterior angles.
Replacing the two quartics by the bare vertices
thus costs at most
\[
 C U^3\sum_{j<b}\sum_{i\le j}(x/y)(1+i)
           \le C' U^3 L_U^2
\]
by the initial bound of Section~\ref{sec:flow}. Each bare Cooper
term is constant in the exterior angles. Use it for
a first scalar approximation. The cost of all such terms
is $O(U^2 b)$.

Use the signs of \eqref{eq:vertex2} with
$\omega=\omega'=\pi T$.

\paragraph{Comparing only the angle-dependent part.}
Write $P=P_{-1}$, $\Delta=P_{b-1}-P$.
We have $\|\Delta\|_{C^2}\le CU$. In fact the value
and first derivative drift from the free symbol
cost $CU$. At these logarithmic labels the total
Hessian change is $O(U)$ too, since the bounded
number of mask transitions costs $O(U)$ and the
unmasked part $O(U^2(1+b)^2)$ by \eqref{eq:movearray}.
Twice differentiate the radial equation and use
transversality and the smooth free dispersion. The
half-turn symmetry of $\Delta$ follows by inversion.

Compare the crossed links with two constant vertices
to the corresponding free links, using free exterior
momenta and free shells
$(c_i^{(0)}-c_{i+1}^{(0)})/D_{-1}$ with
$c_i^{(0)}=H(|D_{-1}|/d_i)$. At fixed independent
angle $\alpha$ translate the narrower momentum in
the actual integral,
\[
   \bq=\rho e_\alpha,\qquad \bq'=\bq+\Delta(\alpha).
\]
The frequency is unchanged. The union of the narrow
supports is contained in $|\bq-P(\alpha)|+|\omega|\le Cx$
in these variables, by drift to $b-1$. Use the common
radial chart with zero integrand near its ends. The
polar Jacobians have ratio $1+O(U)$. For the fixed
broad widths the ordinary $O(U)$ perturbation on the
full torus suffices.

Here is the bound for either denominator of a line
at width $w=d_l$, $l<b$. For $|z|+|\nu|\le Cw$ and
$p=l-1,l$,
\begin{equation}\label{eq:radialcompare}
 |D_p(\nu,P(\alpha)+\Delta(\alpha)+z)
              -D_{-1}(\nu,P(\alpha)+z)|\le C Uw .
\end{equation}
At $z=0$, $\nu=\pi T$ the difference costs
$C(Uw^2+U^2T)$ by the drift to $b-1$, $W_l=O(U)$
and the slope estimate there. Along equal spatial
and frequency increments the gradients differ by
$O(U)$ by \eqref{eq:movedrift} from zero and smoothness
of the free dispersion over the shift $O(U)$.
Telescope first differences in frequency. This proves
\eqref{eq:radialcompare} and gives $CU/x$ for the
narrow line change by smooth continuation of the
scaled reciprocal inside the excluded disk.

The dependent spatial momentum on the other line is
$\bq-\bQ$, $\bQ=P(\theta)+P(\phi)$, up to simultaneous
reflection or exchange of the two links. Put
$\bQ'=\bQ+\Delta(\theta)+\Delta(\phi)$.
On the union of the two wide supports take $\gamma$
the angle at which either $\bq-\bQ$ is within $Cy$
of $P(\gamma)$ or $\bq'-\bQ'$ is within $Cy$ of
$P(\gamma)+\Delta(\gamma)$. In the first case
\[
   |P(\alpha)-P(\gamma)-P(\theta)-P(\phi)|\le C y .
\]
In the second case the same inequality holds for
$P+\Delta$. By \eqref{eq:pairedshift} applied with
the antipode of $\gamma$ and absorption of $CU<1/2$,
either inequality implies both, with a fixed factor.
There is no reciprocal translate by the four-momentum
margin on the thin tubes. Hence
\[
  |(\bq'-\bQ')-(\bq-\bQ)-\Delta(\gamma)|\le C U y .
\]
Now \eqref{eq:radialcompare} at $\gamma$ and the
gradient bound give $CU/y$ for the wide line change.
This uses the actual difference of the two transfers
even at $\bQ=0$. On a bounded initial strip the
same line bound follows directly with fixed constants.
For a high partner retain the order-two ultraviolet
sextic and use one physical moment on its shifted
arguments, together with the same translated narrow
line. Its total error is $O(U^3\sum x)$. Moving the
order-two ultraviolet quartic costs $O(U^3)$ as well.

At fixed exterior angles the change of the crossed
link is therefore bounded by $CU^3 x/y$, including
the Jacobian. With one angle fixed the other one
and the independent angle meet the translated free
tube of width $Cy$ on the union of supports.
The two-angle argument of Lemma~\ref{lem:valcut}
gives the factor $Cy(1+i)$ upon integration.
Interpolating with the unrestricted bound gives
$C y^{1/4}$ in $\mathcal S$. For the change in
the vertices use this same gain on the actual
curve at $b$ in both particle--hole channels.
The direct one can now involve equal spins.
Its transfer $P_{b-1}(\theta)-P_{b-1}(\phi)$
uses the same absolute angular bound after
$\phi\mapsto\phi+\pi$. Thus the total error in
the two channels is bounded by
\[
    C U^3\sum_{i<b}(1+i)d_i^{1/4}
                       \sum_{i\le j<b}d_j/d_i\le C' U^3 .
\]

\paragraph{Compression before summation.}
At a Cooper link the internal product is independent
of both exterior angles. With a bare vertex at either
end, compression on both sides gives zero. The
remaining error after compression costs at most
$C U^4\sum_{i\le j<b}(1+i)^2 x/y=O(U^4 L_U^3)$.

For effective order three use the decreasing-width
tree count in Lemma~\ref{lem:signpath}. With largest
width $B=d_i$ and completion $j$ the cost per
assignment is $C U^3 d_j/B$ and there are at most
$C(1+j-i)^4$ assignments since there are at most four
lines. An initial higher vertex sets $B=1$ and the
sum is bounded by $CU^3$. For a mixed tree momentum
the two-angle test of that lemma with thickness $CB$
gives a further $CB^{1/4}$ in $\mathcal S$, also
summable with the ratio. Otherwise a tree line
carrying an exterior momentum vanishes on the
plateau. Every surviving line depends only on
internal chords. Replacing the three quartics by
constants costs at most $CU^4 L_U^2$ by the ratio
sum and the initial bound of Section~\ref{sec:flow}. The constant
product disappears under compression. The ordered
tail from four costs $CU^4 b$.

For the uncompressed estimate one can also save
one logarithm in the Cooper replacement. In the
same frame at $b$, at every $i\le b$ the central
vertex equals a real constant $a_i=U+O(U^2(1+i))$
plus $O_{\mathcal S}(U^2)$. Indeed keep the bare
Cooper terms, sum the absolute crossed terms with
the angular gain and use the crude replacement
error $CU^3 L_U^2$ and the higher-order bound above.
This estimate also holds in any reached short
frame with $i$ inside it and $i\le b$. In a Cooper
link opened at $i$, moving the internal argument
to its central value costs $CU^2$ pointwise by
the positive physical moment in units $d_i$ and
drift. Replacing an end by $a_i$ now costs
$CU^2$ in its angular row or column. The absolute
radial mass per angle is $Cx/y$, the other end
costs $CU$, and the angular measure has bounded
density relative to $\nu_0$. Cauchy--Schwarz in
the common angle therefore bounds the total error
by $CU^3 b$ in $\mathcal S$. In $u_b$ replace the
first scalar approximation by these terms with
$a_i^2$ in place of $U^2$, keeping the original
two-high and high-low constants.
\paragraph{Identification of the static coefficient.}
The free crossed sum through input $b$ equals
$U^2 C_{T,b}(P)$ at $\Omega=2\pi T$. Indeed the
initial quartic gives two ultraviolet lines and
the single sextic closure supplies both orders
with one ultraviolet line. For two lower shells
there are two assignments for $i<j$ and one for
$i=j$. Thus Estimate~\ref{est:bubble} at $\widehat P=P$
costs $C[L(d_b)+L(4\pi T)]=O(U)$ in $\mathcal S$
before multiplication by $U^2$ for the chosen $K$.

The last spectral comparison is Lemma~\ref{lem:initial}.
\end{proof}
\paragraph{Varying the Matsubara mesh.}
Before summing the angular chains we compare the two initial
conditions on their respective curves.
\begin{lemma}\label{lem:twotemps}
Use the same $U,\mu,H,b$ at $T$ and $T_{\mathrm{r}}$,
with $N(T)\ge2m_0=N(T_{\mathrm{r}})$. For every fixed $P$
one has
\[
  \|\widetilde G_b(T)-\widetilde G_b(T_{\mathrm{r}})\|_{\mathcal S}
                              \le C_{P,K} U^P .
\]
With the gap of Theorem~\ref{thm:gap}, define
\begin{align}
 X_U&=b+\widetilde g_b(T_{\mathrm{r}})^{-1},&
 U^2 X_U&=t_*+O(U),\nonumber\\
 b+\widetilde g_b(T)^{-1}&=X_U+O_{P,K}(U^P),&
 \widetilde g_b(T)&=U^2(w_0|\lambda_*|+O(U)).
 \label{eq:twotemps}
\end{align}
The comparison at arbitrary power uses the two native
frames. Moving to a later frame at fixed $K$ has the
separate cost in Estimate~\ref{est:curve}.
\end{lemma}
\begin{proof}
\emph{Common tests.}
Put $\delta=2\pi\max(T,T_{\mathrm{r}})\le C4^{-2m_0}$.
Thus $\delta d_b^{-a}$ is smaller than every power
of $U$ at fixed $a,K$. Compare coefficients at equal
spatial momenta and at independent frequencies
within $2\delta$, with the last fixed by conservation.
Let $E_i'$ be the maximum through input $i$ of the
differences of $\Lambda_s,n_s/d_s,D_{s-1}/d_s$
on these matched tests. Take common inner boxes
covering the two sets of incident line supports with
spare margins. While $E_i'\le d_b^3$ each change of
profile argument in its units is small by the same
bound and the first moments. Transversality controls
the radial shifts. Thus these inner tests fit the
enlargements, using the factor four in nesting and
the drift $O(U d_s^2)$ here. A fixed increase to
$C_p\delta$ in a matching tolerance costs
$C_p\delta/d_b$ extra. Rematch to nearest points on
the other mesh and telescope on that mesh with
one physical moment, moving the dependent sum too.

\paragraph{Ultraviolet comparison.}
At any fixed bare order the discrepancy is $O_p(\delta)$.
In each tree of Proposition~\ref{prop:uv} lift
relative times from its anchor by the shortest tree
displacements. The part where the sum of their
lengths exceeds one quarter of the shorter period
costs $C_p\delta$ by the first moment. On the common
short lifts the nonprincipal time images are bounded
by $C\delta^8\e^{-c\sqrt{|x|}}$ for the smooth part
and by $C\e^{-c/\delta}$ at the origin in space for
the jump. These estimates apply on chords and cost
at most $C\delta^7$ in integrated norm on a tree line.
Use the same side of each coincident time. Changes
of representatives cancel with the external signs
at the even vertices. The remaining Fourier phases
differ by at most $C_p\delta$ times the lifted diameter.
This proves the claim including the first-order term.

\paragraph{A fixed-order comparison before summing scales.}
Fix $p\ge3$. At the finitely many initial degrees
needed below keep bare orders $<2p$, with errors
$C_p U^{2p}$ by the convergent high expansion.
Keep effective orders $<p$ in each active increment,
leaving the current quartics intact. The tails in
units $d_i,1$ at degrees two and four cost $C_p U^p$
by \eqref{eq:sector}. At retained orders use
constant cells with measure $\dd\omega/(2\pi)$ in
each independent frequency and route the dependent
frequencies separately on the two grids. All
discrepancies in routed frequencies are $O_p(\delta)$.
On the union of supports a tree line at width $w$
changes by at most
\[
 C_p w^{-1}(E_i'+\delta/d_b).
\]
Use the two profile arguments and the common
regularized reciprocal on the enlarged annulus.
On a chord the same estimate holds with $w$ in
place of $w^{-1}$ after integration by the support
volume, including the cell enlargement. Products
are compared one factor at a time. The decreasing-width
tree count in \eqref{eq:movegap} and the corresponding
quartic count give at most $C_p d_i$ for the quadratic
and $C_p$ for the quartic before normalization.
In orders from two a varied quartic retains at least
one factor $U$, and a varied line at least two.
Hence the coefficient of $E_i'$ from these orders
is bounded by $C_p U(1+b)^{C_p}=o(1)$ from the
polynomial number of label assignments. Only the
single tadpole, identity carry and denominator update
need a fixed constant. They use a bounded number
of slots independently of $p$, including the change
of units $d_i/d_{i+1}=4$. Consequently
\[
  E_{i+1}'\le C_3 E_i'+C_{p,K} U^p,\qquad
  E_0'\le C_{p,K} U^p,\qquad C_3\ge2
\]
with $C_3$ independent of $p$ for sufficiently small
$U$. Since $C_3^b\le C_K U^{-K\log(C_3)}$, taking $p$
after $K,C_3$ proves any prescribed power at $b$ and
improves the provisional margin at every step.

\paragraph{Slopes and inversion.}
Transversality gives an angular radius error
$O(E_b'+\delta)$. The physical Hessian is bounded
at these logarithmic indices by \eqref{eq:movedrift}.
For the spatial slopes take quotients on a common
span $u=U^S\ll d_b$. For the frequency slope take
secants at opposite fermionic frequencies nearest
to $\pm u/2$ on the respective grids. The slope
error is bounded by
$C[u+(E_b'+\delta)/u]$ by telescoping first
differences, including the rounding of the spans.
Moving the quartic to the two radii costs
$CU(E_b'+\delta)/d_b$. Choose $S$ sufficiently
large for the requested power, then $p$ large
enough for all these estimates. The density formula
proves the first assertion.

By Lemma~\ref{lem:initial} and the static gap
the negative minimum has the stated magnitude
and gap at least $cU^2$. The isolated spectral
projection differs from the static one by $O(U)$
in operator norm, by the resolvent identity on
a circle inside the rescaled gap. Commutation with
the square symmetries preserves its type. Inverting
the two strengths loses at most $CU^{-4}$ in their
difference. Use the first assertion at $P+4$ and
$bU^2=o(U)$ to get \eqref{eq:twotemps}.
\end{proof}

\paragraph{The temperature window.}

The initial comparison holds whenever $N\ge2m_0$. To avoid
using the temperature to define its own reference scale, choose
$T_{\mathrm r}$ with $N(T_{\mathrm r})=2m_0$ and put
\[
 X_U=b_0+\widetilde g_{b_0}(T_{\mathrm{r}})^{-1},\qquad
 c_H=\gamma_{\mathrm{E}}-\log(\pi)+
       \int_0^\infty\log(R)\,[-(2H-H^2)'(R)]\dd R ,
\]
where $\gamma_{\mathrm{E}}$ is Euler's constant. We henceforth work in
the following fixed window, with $\varepsilon>0$ small and fixed,
\begin{equation}\label{eq:window}
 \begin{split}
 |Y_U(T)|&\le R,\qquad
 Y_U(T)=X_U-\frac{\log(1/T)+c_H}{\log(4)},\\
 J&=\lfloor X_U-2/(\varepsilon U)\rfloor,\qquad
 h=h_{\mathrm{e}}=\lfloor X_U-U^{-1/2}\rfloor .
 \end{split}
\end{equation}
The constant $c_H$ will result from completing the thermal sum.
Lemma~\ref{lem:initial} gives $U^2X_U=t_*+O(U)$, so $N\ge2m_0$
throughout this window for $U$ small. The order of the indices
is shown in Figure~\ref{fig:scales}.
\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/04-scales.pdf}
 \caption{The order of the scale indices for small $U$. The distances are
schematic. The interval from $h$ to the thermal scale contains
order $U^{-1/2}$ steps although $h$ itself is of order $U^{-2}$.}\label{fig:scales}
\end{figure}

\needspace{7\baselineskip}

\subsection{The ladder contribution}\label{loc:4.3}

\paragraph{A pair of lines on different scales.}
In the frame of the last available curve, suppress the superscript
on $G$. A pair whose last line is integrated at $j$ has weight
\[
 \sum_{i\le j}\{s_j(k)s_i(-k)+\mathbf{1}_{i<j}s_i(k)s_j(-k)\}.
\]
In affine coordinates $z=x-\ii Z\omega$ the numerator over $|z|^2$
is $[1-H(4|z|/d_j)]^2-[1-H(|z|/d_j)]^2$. Its integral against
$\dd|z|/|z|$ is $\log(4)$ by taking a common upper cutoff. The angle
in this plane cancels $2\pi$ in the frequency measure. This proves
the normalization in \eqref{eq:frame}. Keeping only the product with
$i=j$ would even change the leading temperature scale.

Write $\mathcal R_s(G)=G(1+sG)^{-1}$. The minus sign of the first
pair correction in \eqref{eq:vertex2} gives $G-G^2+G^3-\cdots$ for
successive returns in the same step. We shall group the paths
according to the last contraction of a pair, counting a tie of
the two line labels just once. The error $E_i$ includes the
other graphs and the cost of replacing the true pair weight
by its affine approximation.
\begin{estimate}\label{est:ladder}
On the short interval $l\le m_0$ assume $N\ge2m_0$, use frame
$l$ and suppose $\|\Lambda_j\|_{d_j,6}\le AU$ for $j<l$.
For the second bound assume \eqref{eq:window} and use frame
$\min(l,J)$. On inputs $j<l$ use the same hypothesis through $J$
and the bound $A\lambda_j$ of \eqref{eq:long} for $j>J$, with
$\lambda_j$ determined by $G_J$ alone.
Then
\[
 G_{i+1}=\mathcal R_1(G_i)+E_i,\qquad
 \|E_i\|_{\mathcal S}\le
 \begin{cases}
 C_AU^{10},& b_0\le i<l\le m_0,\\
 C_{A,p}U^p,&\lfloor m_0/2\rfloor\le i<l\le h_{\mathrm{e}},
 \end{cases}
\]
for every fixed $p$ in the second line.
\end{estimate}

\paragraph{Summation of completed pairs.}

The estimates for the opposite-spin amplitude control the equal-spin
one by taking the direct term minus exchange. Indeed rotate the
two up spins to $(\uparrow+\downarrow)/\sqrt2$. Conservation of
the spin projection leaves one half of the same-spin amplitude
and one half of the opposite-spin combination, with the exchange
sign from reordering the two fields. The original interaction
and every integration are invariant under this rotation.

In the fixed frame abbreviate $P=P_{J-1}$, $K_\theta=K_\theta^{[J]}$,
$\mathbf v=\nabla E_{J-1}(P_{J-1})$, $v=|\mathbf v|$,
$B_U=B^{[J]}$ and $G_i=G_i^{[J]}$.
In an earlier output frame suppress its index in the same way.
Since \eqref{eq:surface} gives a probability measure,
the row and column bound $\mathcal S$ controls the operator
norm and $\|ATB\|_\infty\le
\|A\|_{\mathcal S}\|T\|_\infty\|B\|_{\mathcal S}$
for a multiplication $T$. Denote the strength by
$g_i=-\inf\sigma(G_i)$ and the fractional map by
$\mathcal R_B(X)=X(I+BX)^{-1}$.

\begin{lemma}\label{lem:signpath}
Use $U^2X_U\to t_*>0$ in the fixed window
of \eqref{eq:window}. In bulk use unmodified coefficients through $l\le h$,
also at $h$ before the jump. Use the frame of the
already constructed $D_{\min(l,J)-1}$, the ordinary
lines through $l-1$ and the inputs of
Lemma~\ref{lem:valcut} on this prefix. In particular
the quartic bound is provisional through $l-1$.
For labels from $J$ onwards use
Lemma~\ref{lem:buildline}. On the earlier part use
the drift and annular affine comparison to this
frame with error $C(1+i)^C d_i+CT/d_i$ in annular
units, and $H'_i\le C(1+i)^C$ up to $J-1$, as supplied
by Proposition~\ref{prop:moveframe}.

For every fixed $p>0$, from $b_p=\lceil K_p\log(2/U)\rceil$
onwards with $K_p$ large enough,
\begin{equation}\label{eq:signpath}
 \|G_{j+1}-\mathcal R_{T_j}(G_j)\|_{\mathcal S}
   +\|T_j-I\|_\infty\le C_{A,p}U^p,\qquad b_p\le j<l .
\end{equation}
Here $T_j$ is the completed pair multiplier below.
The change of either opposite pair at fixed angle
divided by $(|\Delta k|/d_j)^{1/2}$ is $O_{A,p}(U^p)$
for the vertex at $b_p\le j\le l$ in $\mathcal S$,
taking suprema inside the angular norms over the
ordinary radial and frequency intervals.

For the conclusion from $s_0=\lfloor m_0/2\rfloor$
alone, $m_0=\lfloor t_0/U^2\rfloor$, it suffices to
replace the polynomial by $(1+n_{\mathrm{end}})^C\e^{C/U}$ and
require the drift to this frame and the annular
comparison only from $s_0-\lceil1/U\rceil$ onwards.
Keep the uniform geometry, nesting, absolute and
signed line bounds on the older part.

Independently of the clock and its fixed window,
let $N\ge2m_0$, $b_0\le l\le m_0$, $K\log(4)>192$.
Under the trial bound $AU$ through input $l-1$ of
Proposition~\ref{prop:moveframe}, both conclusions
hold in the frame at $l$ with $p=10$ and $b_p=b_0$.
\end{lemma}
\begin{proof}
\emph{The weight.}
At each angle integrate
\[
   \sum_{i\le j}\big(
       s_j(k)s_i(-k)+\one_{i<j}s_i(k)s_j(-k)\big)
\]
over radius and frequency with the polar measure,
and divide the density by $B_U\dd\nu_0$ to define $T_j$.
Only $0\le j-i\le c_0'$ can occur by shell exclusion.
The individual absolute masses are bounded. For
$j\ge b_p/4$ increase $K_p$ so that replacement by
the affine lines and constant radial Jacobian costs
$O(U^p)$, also at this bounded delay. This follows
before $J$ from the assumed comparison and afterwards
from \eqref{eq:fixedline} since
$\mathcal H'd_J^2/T$ and $T/d_h$ are smaller than
every fixed power. The frequency mesh costs $CT/d_j$
by one scaled derivative of the affine annulus.
In the plane $z=x-\ii Z\omega$ the numerator is
\[
 [1-H(4|z|/d_j)]^2-[1-H(|z|/d_j)]^2 .
\]
The two ordered products at a strict gap and one
on the diagonal give exactly this difference of
squares. Its radial integral against $\dd r/r$ is
$\log(4)$ by subtraction with a common upper cutoff.
The polar integral cancels the frequency factor
$1/(2\pi)$, giving the stated density.

\paragraph{Reduction at bounded order.}
Work initially at accuracy $U^{2p+4}$, increasing
$K_p$ accordingly. By \eqref{eq:sector} orders
$m\ge m_1$ in a quartic increment cost
$O_{A,m_1}(U^{m_1/2})$ also for first differences
in the last width units. Choose $m_1$ sufficiently
large and expand only the other determinants.
At fixed order take a spanning tree accepting lines
in decreasing width unless they close a cycle.
Chords cost their widths at fixed angle and tree
lines the reciprocal widths. From the largest width
$B$ (set to one for any initial higher vertex) to
the last width $d_j$ their product costs $C_{m_1}d_j/B$.
Indeed at a strict intermediate threshold the excess
of tree edges over chords in the part already used is
$\sum_C(p_C/2-2)$ for quartic vertices, where $p_C$
counts exposed fields in component $C$. With initial
higher vertices subtract $\sum_v(l_v-2)$ for valences
$2l_v$, also subtracted at the final threshold.
The difference from the final excess is thus at least
one since each active component still has six or
more slots, and an isolated higher vertex also gives
a gain. Integrating the difference over logarithmic
width proves the ratio. First derivatives routed on
the tree or the terminals cost bounded factors at
the last resolution. There are polynomially many
assignments at fixed order. Thus for $j\ge b_p/4$
we can discard $B\ge\sqrt{d_j}$ to the required
accuracy. Only quartic terminals remain.

A tree momentum involving several variables involves
at least three. In fact each independent chord or
external pair occurs across the cut with coefficient
$0,\pm1$, and parity gives an odd number of variables.
After fixing one exterior angle two angles remain
available, possibly including the other exterior
angle. Their signed sum must meet a translate of
a tube of thickness $C_{m_1}\sqrt{d_j}$ about the
curve, including radial suprema by drift.
For thickness $\delta$ the cost is $C\sqrt\delta$.
For tangent sine below $\sqrt\delta$ use curvature,
otherwise use the bounded chord multiplicity and
the Jacobian on the tube of area $C\delta$.
Interpolation with the unrestricted bound gives
$O(\delta^{1/4})$ in the angular norm before the
polynomial factors.

If a chord returns to its own vertex its momentum
cancels from all other lines. Sum the partitions
there before taking absolute values. At label $s$
the full closure in Lemma~\ref{lem:valcut}, divided
by the chord cost $d_s$, is bounded by
$C d_s(M_j+A v_j H'_j)$. The two exposed arguments
belong to the ordinary tests by the incident lines
or the external test. Before $J$,
\eqref{eq:valarray} gives
$M_j\le C_A(1+j)^C\exp(C_A Uj)$, absorbed by
$d_s$ since $s\ge j/2$. For $j\ge J$ even the
bound $(1+n_{\mathrm{end}})^C\e^{C/U}$ is absorbed. These
gains give the chosen accuracy for all discarded
terms. For their changes in one pair use the
unrestricted polynomial Lipschitz bound in units
$d_j$ together with the small value bound. The
inequality $\min(2a,bx)\le(2abx)^{1/2}$ and
Cauchy--Schwarz in angle give the required power
after increasing the initial accuracy to cover
the fixed polynomial losses. Equivalently first
fix the large-order cutoff for the ordered tail,
then increase $K_p$ for the finitely many graphs.
No derivative of a signed closure is required.

\paragraph{Paths and their delay.}
With $m$ quartics the $m-1$ chords and two exterior
variables give a connected incidence graph on
$2m+1$ nodes including the vertices. Conservation
uses at least two slots per incidence, so there
are at most $2m$ edges. Equality forces a tree,
with degree two at each quartic. A chord leaf
would be a self-contraction. Thus the exterior
variables are the two ends of a path. Spin and
charge propagate the opposite-spin pairs. Each
pair contracts in reverse order with positive
Wick sign, and whole pairs commute. The sign
$(-1)^{k-1}$ at a joining of $k$ children gives
one minus per link. The ordered ends cancel the
permutation factorial. A strict opening gap has
the two assignments in $T_j$, a tie just one.

Write $a_e,b_e$ for opening and completion of
link $e$. A path with proper quartic returns
already extracted will be called direct. At
each earlier cut a run of begun links with $q$
unfinished ones has $4+2q$ slots and requires
$q\ge1$. Each completed run therefore borders
an unfinished link. Counting changes of the
completion indicator across all cuts gives
\[
 \sum_e |b_{e+1}-b_e|\le4\sum_e(b_e-a_e).
\]
Each completed run contributes at most two
changes and an unfinished link borders at most
two such runs. Hence all openings are within
$D_*=(4m_1+1)c_0'+2$ of the last label.
Each vertex is taken at its first incident
opening.

Let $A_j$ be the sum of the two half-power
seminorms in the statement. In a retained path
only the end vertex changes with the corresponding
exterior pair. Pairing absolute rows and columns
and changing units on the unchanged term gives
\[
 A_{j+1}\le \tfrac12 A_j+
   C_{A,p}\sqrt U\max_{j-D_*\le s\le j} A_s
                    +C_{A,p} U^p .
\]
The first term uses $d_{j+1}/d_j=1/4$.
For small fixed $\sigma>0$ the sum
$\e^\sigma/2+C_{A,p}\sqrt U\e^{(D_*+1)\sigma}$
is less than one for $U$ small. The bounded
initial seminorm thus contributes at most a
constant times $\exp[-\sigma(j-b_p/4)]$.
By $b_p/2$ this fits the error. Project every
internal pair in later paths to $K_\theta,-K_\theta$
in one move of bounded normalized length. Use the
fixed delay and start at $2b_p/3$ to allow the
end intervals. The error is again $O_{A,p}(U^p)$.

\paragraph{The fractional map including ties.}
Let $\delta_j$ be the first norm in \eqref{eq:signpath}.
Replace each vertex at $i$ in the last direct paths by
$\mathcal R_{-\sum_{i\le s<j}T_s}(G_j)$. The error
per vertex is bounded by $C_p\max_{j-D_*\le s<j}\delta_s$,
since
\begin{align*}
 \mathcal R_B\mathcal R_C&=\mathcal R_{B+C},\\
 \mathcal R_B(X)-\mathcal R_B(Y)
    &=(I+XB)^{-1}(X-Y)(I+BY)^{-1}
\end{align*}
and the backward interval has bounded length.

To check the identity of the resulting sum, start
at $j-D_*-c_0'-2$, omitting earlier openings in
both forward and backward fractions. Insert $zG_j$
in place of $G_j$ and use the backward fraction at
the starting label. The forward difference from
$j$ to $j+1$ consists of ordered words of links
with maximum completion $j$. A proper interval
$[s,t]$ of links contracts precisely when
\[
  \max_{s\le e\le t} b_e<\min(a_{s-1},a_{t+1})
\]
with missing neighbours at infinity. Partial overlap
$s<s'\le t<t'$ would require
$b_{s'-1}<a_{t+1}\le b_{t+1}<a_{s'-1}$.
Adjacent disjoint intervals are excluded in the
same way. Contract all maximal proper intervals.
A last completion survives. Any remaining proper
contractible interval would lift to a larger one
by including the deleted interior and neighbouring
intervals. The remainder is direct. Conversely
insert words completed strictly before the first
incident opening of each vertex. The contraction
rule recovers these words uniquely, also at ties.
Their sums are the backward fractions just used.
The delay bound makes the initial omission immaterial
through degree $m_1-1$, and the geometric tails
on the fixed interval are $O_{A,p}(U^p)$ at $z=1$.
Thus the direct sum with the substituted vertices
is $\mathcal R_{T_j}(G_j)-G_j$ to this accuracy.
Every substitution error has at least one other
factor $C_A\sqrt U$, whence
\[
  \delta_j\le C_{A,p}U^p+
       C_{A,p}\sqrt U\max_{j-D_*\le s<j}\delta_s .
\]
The exponential comparison on the remaining
interval proves the claim. All estimates at
$j=l-1$ use only inputs through $l-1$.

For the assertion from $s_0$ let $L_0=\lceil1/U\rceil$
and start the local estimates at $s_0-\lfloor L_0/2\rfloor$.
Discard openings earlier than $s_0-L_0$ by the
width ratio $4^{-L_0/2}$ up to a constant. In
the two-angle test use thickness $C_{m_1}d_{s_0-L_0}$.
Every power of this width absorbs $(1+n_{\mathrm{end}})^C\e^{C/U}$,
including the bound on $M_j$ from \eqref{eq:valarray}.
Use the first half of the remaining interval to
damp the initial half-power seminorm and the
second half for $\delta_j$, allowing the fixed
delays. Both initial errors decay exponentially
in $L_0$. This gives the same conclusions from
$s_0$ without the early polynomial bounds.

For the short prefix all widths have the moving
geometry, $v_j=U$ and $T/d_{m_0}=O(4^{-m_0})$.
For clarity we verify the power at the fixed
clock index. Take $m_1\ge24$ and start the local
estimates at $\lceil 2b_0/3\rceil$. In discarded
fixed orders from two retain the factor $U^2$.
The large-width ratio, the mixed-line bound or
\eqref{eq:moveleaf} gives at most
$C_A U^2(1+j)^C d_j^{1/8}$ in $\mathcal S$.
The Lipschitz bound in $d_j$ units costs
$C_A U^2(1+j)^C$. Interpolation thus gives
$C_A U^2(1+j)^C d_j^{1/16}=O_A(U^{10})$
on this range since $K\log(4)>192$. The ordered
tail and the affine and mesh errors also fit.
Use the half-power recursion first and start
the fraction error recursion at
$\lceil5b_0/6\rceil+D_*+2$. With
$\sigma=(3/4)\log(2)$ both recursions damp their
initial values by at most $C\e^{-\sigma b_0/6}=
O(U^{12})$ at their respective endpoints, using
the same fixed delays. This proves the short version.
\end{proof}

\paragraph{The angular comparison on a trial interval.}
The following is the form of the comparison needed even when
the full quartic is still to be estimated.
\begin{corollary}\label{cor:signedframe}
Apply the version from $s_0$ in Lemma~\ref{lem:signpath}
at $m_0<l\le h$. Use the following data at
$m_0=\lfloor t_0/U^2\rfloor<J$ in
its own frame. Assume $0<2t_0<t_*$, an angular norm
$O(U^2)$, a simple lowest $B_2$ mode at
$-\widetilde g_{m_0}$ with gap $\ge c U^2$, and
$m_0+1/\widetilde g_{m_0}=X_U+O(U^4)$.
In the available frame put $\gamma=g_{m_0}$,
$X'=m_0+\gamma^{-1}$ and $\Pi'$ the corresponding
lowest projection. Then $X'=X_U+O(U^4)$ and, writing
$D'=G_{m_0}+\gamma\Pi'$ and $\lambda_i'=(X'-i)^{-1}$,
\begin{equation}\label{eq:longangle}
 G_i=-\lambda_i'\Pi'+D'[I+(i-m_0)D']^{-1}
                  +O_{\mathcal S,p}(U^p),\qquad m_0\le i\le l .
\end{equation}
If also $\sup\sigma(\widetilde G_{m_0})
\le U^2(1/t_0+o(1))$, the estimate extends down to
$s_0$. In the whole comparison range
$\|G_i\|_{\mathrm{HS}}\le\lambda_i'+CU^2$.
For $l\ge J$, with $u$ a real normalized lowest eigenvector
of $G_J$ in its continuous representative
$u=-G_Ju/g_J$,
\begin{align}
 X_J&=J+g_J^{-1}=X_U+O(U^4),\qquad \Pi=uu^*,\qquad
 D=G_J+g_J\Pi,\qquad \|D\|_{\mathcal S}\le CU^2,
 \nonumber\\
 G_i&=-\lambda_i\Pi+D[I+(i-J)D]^{-1}
          +O_{\mathcal S,p}(U^p),\qquad
 \lambda_i=(X_J-i)^{-1},\qquad J\le i\le l\le h .
 \label{eq:signedframe}
\end{align}
Here $l$ may be a trial output, using the provisional
bounds only before it. This statement does not
supply existence of the old prefix.
\end{corollary}
\begin{proof}

Work on the prescribed trial interval. Moving the two external
pairs at $m_0$ to the available frame costs less than every power
of $U$ by the frame estimates. This also holds for the inverse
strength, since division costs at most $CU^{-4}$. Thus
$X'=X_U+O(U^4)$. Put $\bar G_i=\mathcal R_{i-m_0}(G_{m_0})$.
On the lowest line the fraction is exactly $-\lambda_i'$. On
its complement the denominator stays bounded below. Indeed the
negative eigenvalues there have modulus at most
$\max(0,\gamma-c'U^2)$, whereas $i-m_0<1/\gamma$ for $i\le l$.
In the backward direction $(m_0-s_0)\sup\sigma(G_{m_0})\le
1/2+o(1)$ under the additional upper bound. The same calculation
in the row and column norm gives
$\|\bar G_i\|_{\mathcal S}\le C(\lambda_i'+U^2)$,
since the projection has bounded rows by its eigenvalue equation.

Work in the algebra of scalar multiples of the identity plus
a kernel in $\mathcal S$, with the sum norm. For two indices $i,k$
in the comparison interval
\[
  (I+(k-i)\bar G_i)^{-1}=I-(k-i)\bar G_k .
\]
This has norm at most $CU^{-2}$, since $X'-l\ge cU^{-1/2}$.
A perturbation of $\bar G_i$ of size $U^6$ changes the denominator
by at most $CU^4$, so the same bound holds by a Neumann series.
The difference of two fractions is the difference of the inputs
multiplied on the two sides by the corresponding inverse
denominators. Transporting a single error therefore costs at
most $CU^{-4}$. Telescoping the fractions over at most $CU^{-2}$
steps costs $CU^{-6}$ times the largest local error. Backwards
one uses $G_i=\mathcal R_{-1}(G_{i+1}-E_i)$, so the same calculation
applies. By Lemma~\ref{lem:signpath} we may first make the
total error $O(U^7)$, closing the provisional $U^6$ bound,
and then obtain any prescribed power.

At $J$ the gap is of order $U$ in the window. Projecting
the perturbed eigenvalue equation on the orthogonal complement
of the comparison line and dividing by the gap gives agreement
of the unit eigenvectors to every power in $L^2$, with compatible
signs. The equation $u=-G_Ju/g_J$ then gives the same conclusion
in the uniform norm, since the row norm of $G_J$ is $O(U)$.
This proves the assertion on $D$ and $X_J$. Repeating the fraction
comparison from this actual $G_J$ proves \eqref{eq:signedframe}.
The Hilbert--Schmidt estimate follows by the triangle
inequality with coefficient one on the orthogonal projection. For
$i\ge J$ we shall use
\begin{equation}\label{eq:lamgrow}
 c_\eps U\le\lambda_i\le C\sqrt U,\quad
 \lambda_{i+1}=\lambda_i/(1-\lambda_i),\quad
 \sum_{J\le i<l}\lambda_i^q\le C_q\lambda_l^{q-1}
 \quad(q\ge2)
\end{equation}
by integral comparison. All uses at $l=J$ precede
the choice of the post-$J$ allowance.
\end{proof}

\needspace{7\baselineskip}

\subsection{The remaining contributions}\label{loc:4.4}

\paragraph{The other scattering processes.}
We specify the second estimate needed to justify the trial bound.
It concerns the full quartic with arbitrary conserving exterior
momenta. In a particle--hole graph the affine product has the form
$1/[z(z+q)]$. At $q=0$ its angular average in the $z$ plane vanishes.
The corresponding pair product $1/|z|^2$ has no such cancellation.
If $\mathcal B_i$ denotes the sum of the particle--hole links from
$i$ to a fixed endpoint $k$ excluded, summation by parts gives
\[
 \sum_{i=s}^{k-1}V_i(\mathcal B_i-\mathcal B_{i+1})V_i
 = V_s\mathcal B_s V_s+
 \sum_{s\le i<k-1}
 (V_{i+1}\mathcal B_{i+1}V_{i+1}-V_i\mathcal B_{i+1}V_i).
\]
Here $V_i$ denotes the vertex in the order of this channel.
The difference gains a quartic increment. Before the strength
becomes of order $U$ in the attractive channel we need this
cancellation also for the graphs with two successive links.
Indeed $U^{-2}U^3$ is still of the size of the trial bound.

In estimates on the late interval we shall write $\mathfrak e$
for an error bounded by $C_p U^p$ for every fixed $p$. This
convention concerns the second bound of Estimate~\ref{est:ladder}.
The bound $C_A U^{10}$ on the first interval has a specified
power.

\paragraph{The two internal lines on a full test.}

Use $t=d_l$ for the final test and $B=d_i\ge b=d_j$
for a link opening at $i$ and completed at $j<l$.
Keep the dependent argument in the test. The next
two elementary estimates will also apply after $h$.

For two joining lines the factor in front of the
terminal bounds is at most
\begin{equation}\label{eq:twobox}
                  C(b/B) w .
\end{equation}
Here $w$ bounds the length of the $C\sqrt b$ thickening
of the angular set for the narrower momentum $k$, taking
the union over the entire external test. Integrate $k$
freely. The other momentum is an integer affine
expression in $k$ and the external arguments. At
fixed $k$ its variation is $O(\sqrt t)$, hence at most
a bounded number of sectors at $B$ meet its line support.
On each such sector take the localized line of variation
$C/B$ and the incident terminal extensions. Affine
substitution pushes their inverse measures onto the joint
relative coordinates, with phases of modulus one. Sum
the absolute Fourier mass $Cb^{3/2}$ over at most
$Cw/\sqrt b$ sectors of the independent line. This proves
\eqref{eq:twobox}, also on the grid. A restriction on
$k$ is made only when the omitted integrand is zero for
every argument of the test. Cutting separately at each
external argument could spoil the variation bound.

In the bridge case a prior self-contraction at an isolated
quartic has already been absorbed. A bare pair has equal
fermion signs, hence no self-contraction. The bridge
therefore opens first or simultaneously. Its momentum
equals a surviving momentum up to sign, by conservation
at the end carrying the loop. Thus $B\le Ct$ by shell
exclusion. Indeed outside a final bounded strip the shell
has frequency or normal distance at least $cB$, whereas
the test costs $O(t)$ and the drift is $o(B)$. Integrate
the loop for $Cb$ and use $C/B$ on the bridge.
Only boundedly many labels remain for fixed $l$.

Here is a second observation for both intervals.
For a sum or difference transfer $\bQ$ reflect
where necessary. Suppose two points of a pair
differ by $\bQ$ to normal tolerance $CB$ on the
reference curve. If the external test admits a
shift of length at least $R$, with
$\sqrt t+\sqrt b+B\ll R\ll1$, freeze one such
shift to tolerance $\Delta=C(\sqrt t+\sqrt b+B)$.
For two corresponding projections $x,y$ of the
internal momenta the absolute tangent sine is
either below $\eta=c_1R$ or at least $\eta$.
In the first case curvature gives $|x-y|\le C\eta$
or $|x+y|\le C\eta$. The first contradicts the
length for small $c_1$, the second confines $2x$
near the frozen shift to tolerance $CR$. In the
second case an arc about $y$ of length $c\Delta$
preserves the sine bound up to a factor two and
the difference test to tolerance $2\Delta$. The
Jacobian and bounded multiplicity then give area
$C\Delta^2/\eta$. Dividing by $c\Delta$ gives
$w\le C(R+\Delta/R)$ including the thickening.
The momentum margin permits ordinary differences.

Otherwise, if the lengths are between $r>0$
and $R$, and an external pair has the same shift
up to sign, bounded curvature gives
$|N_x\cdot\bQ|\le C(B+|\bQ|^2)$ at either
external or internal projection with unit normal
$N_x$. The external normal varies by $O(\sqrt t)$.
Thus the direction lies within
$C(B/r+R+\sqrt t)$ of two fixed tangents. The
internal normal test and curvature give
\begin{equation}\label{eq:boxangles}
  w\le C(B/r+R+\sqrt t+\sqrt b) .
\end{equation}
For a tolerance of order one use the whole circle.

\paragraph{Directed particle--hole contraction.}
Use the bilinears $E_{\alpha\beta}=\psi_\alpha^+\psi_\beta^-$,
including spin and frequency in each index. A quartic
has the form $\frac14\sum V_{\alpha\beta;\gamma\delta}
E_{\alpha\beta}E_{\gamma\delta}$ with $V$ alternating
separately in the plus and minus indices. Indeed the
word in this product is
$\psi_\alpha^+\psi_\gamma^+\psi_\delta^-\psi_\beta^-$.
At each vertex the two destinations of each sign
are distinguished by the ends or neighbours of the
path. The four assignments cancel the divisor by
alternation. In one exterior order define
\begin{equation}\label{eq:phdirected}
 (V b[u,v] W)_{\alpha\beta;\gamma\delta}
  =\sum_{\rho,\sigma,\eta,\zeta}
  V_{\alpha\beta;\rho\sigma}
  (s_u)_{\sigma\eta}(s_v)_{\zeta\rho}
  W_{\eta\zeta;\gamma\delta},
\end{equation}
using the original Fourier measures. The other
partition exchanges $\beta,\delta$ with a minus.
Indeed the two cross contractions of the internal
bilinears give the negative of the displayed line
product. Joining two children in the negative
logarithm supplies the second minus. For a path
with $r$ vertices the join signs multiply to
$(-1)^{r-1}$ since a join of $q$ components removes
$q-1$ of them. Moving whole bilinears is even.
Derivatives for disjoint Wick pairs commute, so
the line signs also multiply for any ordering of
the labels. The labelled ends order the path and
the permutations of children cancel the factorial
at each join. This proves the same rule for a single
integration and for successive integrations. Keep
one partition at intermediate returns and restore
the exterior order just once.

For $a\le b$ put $b_{ab}=b[a,b]+\one_{\{a<b\}}b[b,a]$.
In particular $b_{aa}$ occurs once. One may average
the two choices of independent point on the diagonal
by translation of the full internal sum through the
bosonic transfer. This change precedes fixing an
angle. At fixed angles the two frozen vertices can
differ and must keep their own slot assignments.
\begin{lemma}\label{lem:linktail}
Use the line bounds on $[s,l)$ in one of the following
frames. Up to $J$ take the frame at $l$, with
$s=b_0$, $2b_0<l\le m_0$, $N\ge2m_0$, or with
$s=s_0$, $m_0<l\le J$. For $J<l\le h$ take
$s=J$ and the frame at $J$. Both ranges with $l>m_0$
use the fixed window $|Y_U(T)|\le R$ of
Lemma~\ref{lem:buildline}.
Before $J$ require the drift in value and gradient
to the output frame at width $B$ to be at most
$C\Theta_0 B^2,C\Theta_0 B$ and the Hessian on
the enlarged tubes to be bounded by $\Theta_0$,
as in Lemma~\ref{lem:buildline} with the same
growth allowance for $s_0$. On the interval starting
at $b_0$ take $\Theta_0\le C_A U^{-2}$ and $K\log(4)>192$.
Here and in this proof only, on this earliest interval
read $\mathfrak e$ as $O_A(U^{10})$. Indeed
$\Theta_0\sqrt{d_s}+T/d_l=O_A(U^{90})$ and $l=O(U^{-2})$.
After $J$ use \eqref{eq:fixedline}.
Keep a fixed particle--hole channel on a final test.
Write $L=\sqrt t$, $R$ for the central length of
the spatial transfer, $L_Q=C(R+L)$ large enough
to cover its range, and $\tau=t+L_Q^2$.
Use $k\le l$ so that $\tau\le c_*d_k$ for a small
fixed margin, unless $k=s$ and the interval is empty.

Use $\mathcal B_i=\sum_{i\le a\le b<k}b_{ab}$.
Choose the narrower momentum independently, with
half the diagonal in each orientation. For vertices
fixed throughout each tail with two moments $M_i$ in units $d_i$,
\begin{align}
 \|V\mathcal B_i W\|_{\mathcal W}
     &\le C M_i(V) M_i(W),\nonumber\\
 \|V\mathcal B_i W\mathcal B_i Z'\|_{\mathcal W}
     &\le C M_i(V) M_i(W) M_i(Z') .
                                         \label{eq:linktail}
\end{align}
These estimates apply before integration of the
independent angles, also with restrictions on
those angles common to the label sums. With six
moments on each input at $d_i$ they hold in
$\|\cdot\|_{t,6}$ on the same final tests.
\end{lemma}
\begin{proof}
\emph{The choice of variable matters.}
At widths $b\le B$ the cost $Cb/B$ at fixed
angle in \eqref{eq:twobox} uses the angle of
the narrow line. To test that general estimate before
imposing $\tau\le c_*d_k$, take a point $P$
on the first axis and $P'$ on the second and
shift by $P'-P$. A radial interval of length
comparable to $B$ at $P$ moves along the tangent
at $P'$, within $O(B^2)$ of the curve. For
$B^2\ll b\ll B$ frequencies of order $b$
therefore permit both annuli on a region of
radial and frequency measure of order $Bb$,
with product of order $1/(Bb)$ on interior
subintervals. A fixed angle on the wide line
alone would not guarantee $O(b/B)$.

\paragraph{Summation with the vertices fixed at their angles.}
Freeze the independent momentum $p$ in the
vertices at $K_\theta$, retaining the transfer
in its partner. Consider the numerical lines
before multiplying by the vertices.
Put $x=\mathbf v(P)\cdot(\bp-P)$,
$q=\mathbf v(P)\cdot\bQ$. On the exact or affine
support $|q|\le CB$. In the localized joint norm
the dependent line multiplied by $B$ can be
replaced, with error $C\tau/B+\mathfrak e$, by
\[
  \frac{H(|z|)-H(4|z|)}{z},\qquad
    z=(x\pm q-\ii Z\omega)/B .
\]
Indeed use masks of widths $t,B,L_Q$ in frequency,
normal and tangential coordinates of $Q$. For
the new terms of the denominator the low
derivatives in the proof of Lemma~\ref{lem:buildline}
are $\mathfrak e$ even on the full $B$ chart.
For the old term move on the first-frequency
curve through distance $O(L_Q+b)$. Its normal graph
has height $O(\tau+b^2)$ and slope $O(L_Q+b)$.
Expand in the remaining $O(B)$ normal and time
directions, using the two central frequencies.
The error after division by $B$ is bounded by
$C\Theta_0(L_Q+b+B)$ plus $C(\tau/B+B)$ for dropping
the graph and $Q_0$. The scaled normal error
costs $C\Theta_0(L_Q+B)$, the frequency derivative
$Ct/B$. For the tangent the unscaled derivative
of the denominator in the fixed direction is
$O(L_Q+b+\Theta_0B)$, to be multiplied by $L_Q/B$.
Second derivatives with at most one tangent cost
$C\Theta_0\sqrt B$. The low derivative inequality
in Lemma~\ref{lem:buildline} therefore gives the
claimed norm error after annular composition.
Before $J$ the older denominators on the output
curve add value drift $C\Theta_0 B^2$ and gradient
drift $C\Theta_0 B$. Together with their Hessian
bound these add at most $C\Theta_0\sqrt B$ in
the same scaled tests, still $\mathfrak e$.
In particular the graph term $L_Q^2/B$ cannot just
be charged to the affine error on a fixed ray.

For the independent line use the affine value
bound at fixed angle. Freeze the radial Jacobian
and replace the frequency sum by the integral.
The total error for these replacements costs
\[
  C(b/B)\big(\mathfrak e+\tau/B+T/b\big).
\]
In fact the independent annulus is smooth in
units $b$ and the dependent profile and its first
scaled frequency derivative are bounded in
variation in $q/B$ by the one-dimensional
$H^1$ bound on their fixed support. Integration
of the first variation over frequency cells
gives the mesh term. Summing uses
$\sum_{a<k}(\tau/d_a+(k-a)T/d_a)\le C$ and
$k\mathfrak e=O(1)$, with the early convention above.

In coordinates $z=x-\ii Z\omega$ the density is
$|P'|\dd\theta/[(2\pi)^3 v Z]$. There is no
conjugation of the second factor. Define
\[
 W_{r,s}(z)=\frac{H(|z|/r)-H(|z|/s)}{z},\qquad
 \mathcal P_{r,s}(q)=\int_{\R^2} W_{r,s}(z)
                         W_{r,s}(z+q)\dd^2z .
\]
The real-variable Wiener norm of this primitive
is bounded uniformly for $r\ge s>0$. Expand the
numerators, interchange the two radii by
$z\mapsto-z-q$ when needed and rescale by the
smaller radius. For $q\ne0$ partial fractions
give terms of the form
\[
  \frac1q\int_{\R^2}
  \frac{H(|z|)H(|z+q|/R)-H(|z-q|)H(|z|/R)}
       {z}\dd^2z,\qquad R\ge1 .
\]
The numerator integral vanishes at zero and is
bounded with two derivatives uniformly in $R$.
Each product has a factor supported on a translate
of a fixed disk, where $1/|z|$ has bounded mass.
The quotient and its derivative are bounded near
zero and $O(1/|q|)$ at infinity. Its $H^1(\R)$
bound gives integrable Fourier transform by
Cauchy--Schwarz, invariant in mass under dilation.
At zero extend the sum by continuity. Indeed the
individual quotient limits are
$\pi\int_0^\infty (H(r)H(r/R))'\dd r=-\pi$,
canceling in the four terms, and the original
annular integral vanishes by angular integration.
Composing with $\mathbf v\cdot\bQ$ preserves the
bound after localization. Each Fourier exponential
just translates the inverse of the smooth rescaled
mask, whose lattice sum is bounded uniformly under
real translations by decay in box coordinates.

The product integral is symmetric in the two
widths and even in $q$ by reversal and interchange.
Summing the affine lines in one orientation with
half the diagonal therefore gives
$\mathcal P_{d_i,d_k}(q)/2$ times the indicated
density. This proves a bounded frozen sum for
each independent angle. The sign and fixed
spin coefficients can be kept outside this sum.

\paragraph{Removing the freezing.}
For each angle use a single smooth mask
$|\mathbf v\cdot\bQ|\le C d_i$ for the entire tail,
equal to one on the union of supports. The
tangential shift is at most $L_Q$ and
$L_Q^2\le c_*d_k$. Thus all evaluations fit in
common enlarged $i$ tests. Denote by $P_\nu$ the
freezing in the vertices for link $\nu$ alone.
Expand the product of the identities
$P_\nu+(I-P_\nu)$. Each difference costs $Cb/d_i$
at the corresponding narrow width. Even on
the middle vertex two differences retain both
powers, since the transfer stays fixed. On
a Fourier monomial the two operations supply
separate phase differences, paid by two moments
of the same diameter. For each frozen variable
sum that link first, with all other arguments
held fixed. Each remaining difference uses
\[
  \sum_{b\le B\le d_i}(b/B)(b/d_i)
   \le \sum_{p,q\ge0}4^{-p-2q}=64/45 .
\]
For one link it therefore suffices that the product
incident on $p$ have a common inverse measure in
$p-K_\theta$ and the exterior variables, with a
first moment in the former alone, in $d_i$ units.
Indeed on a monomial the difference from freezing
costs $Cb|X|$ where $X$ is dual to $p-K_\theta$.
Use the same representative over the whole tail.

\paragraph{Moments on the final test.}
Take up to six physical derivatives in units $t$,
using normalized differences on the frequency mesh.
Keep the independent points fixed. A derivative on
a vertex gains $t/d_i$. Then even the absolute sum
of both links suffices since
$(1+k-i)^2t/d_i\le (1+k-i)^2 4^{i-k}$.
If only lines are differentiated, $v\ge1$ derivatives
on one link act on its wider line and give
\begin{equation}\label{eq:phline}
 \sum_{i\le a\le b<k}4^{a-b}(t/d_a)^v
               \le C t/d_{k-1}\qquad(i<k).
\end{equation}
Indeed sum first in $b$, then geometrically in $a$.
At most one link is untouched. Sum it first with
the preceding first moment at fixed independent
point of the other link. The differentiated line
depends on this latter point and the common transfer
alone. In particular no derivative is charged
together with a freezing difference on a vertex.

For this argument choose the common vertex extensions
on all incident supports enlarged by the product-rule
translates. A product vanishes off its line supports
before differencing. The product rule on these same
extensions can therefore use translated lines, with
each untouched numerical sum at its own translated
transfer. Use the union of possible angles throughout
a stencil. All selections are fixed before it is
evaluated. Finally multiply by fixed masks of the
final slots, including the dependent one. Their scaled
derivatives have bounded variation. The resulting
single inverse measure has the required moments by
the pure sixth derivatives in each relative coordinate,
since $|\exp(2\pi\ii T x)-1|/T\ge4|x|$ for shortest
time $x$. This proves both forms of \eqref{eq:linktail}.
\end{proof}

\paragraph{One end off the curve.}
Fix $R_*=d_J^{1/8}$ and take $\chi$ zero below $R_*$ and one
above $2R_*$ in spatial total momentum, with smooth transition
in these units. Use \eqref{eq:form} and
$H_i^{\mathrm{R}}=(H_i^{\mathrm{L}})^*$. We first give the estimate
conditional on reaching $J$. Its proof supplies the common
geometric bounds used also before $J$.
\begin{proposition}\label{prop:entryboxes}
Given the ordinary prefix through input $J$ in
Corollary~\ref{cor:signedframe}, for $J\le i\le h$ we have
\begin{equation}\label{eq:entryboxes}
  \|\Lambda_i\|_{d_i,6}\le C\lambda_i,\qquad
  g=g_h=\sqrt U+O(U),\qquad
  g^{-1}=X_U-h+O(U^4).
\end{equation}
and $\|\chi\Lambda_h\|_{\mathcal W}\le CU$. Moreover the
zero-transfer factorization used in Proposition~\ref{prop:subtract}
holds with error $CU$ on the joint test.
\end{proposition}
\begin{proof}
\emph{The trial prefix.}
At a candidate $J<l\le h$ allow $A\lambda_i$
in the six-moment norm for $J\le i<l$. By
\eqref{eq:signedframe}, $X_J=X_U+O(U^4)$ already
at $l=J$. Hence $\lambda_i\le C v_i$ with the
clock bound, since $X_U-i\ge U^{-1/2}$.
Lemma~\ref{lem:buildline} supplies the lines
through $l-1$ and Corollary~\ref{cor:signedframe}
the angular comparison through $l$. Earlier
terminals up to $j$ cost $C_A\lambda_j$ for
$j\ge J$. In \eqref{eq:sector} use $F=3$
prescriptions (unrelated to the form in
\eqref{eq:form}). The active order-two
increment costs $C_A\lambda_j^2$, and the sum of
all orders from three onwards costs $C_A\lambda_l^2$
over the interval by \eqref{eq:lamgrow}. Carry
the old quartic just once. At order two the
initial sextic costs $CU^2 d_j$ by the line mass.
The bridges are confined to the last bounded
strip. Strict crossings $i<J\le j$ cost $CU^2$
in total by $\sum_{i<J\le j}4^{i-j}\le C$.
The remaining two-line graphs have both vertices
at $i$.

\paragraph{Margins for both starting scales.}
Write $L=\sqrt t$. On the final test let $C_E$ bound
the variations of the spatial transfers in units $L$
and the frequency and normal errors in units $t$,
including all translates for final localization.
For a sum starting at $s$ (here $J$), take
\begin{equation}\label{eq:lastlinks}
 C_0>10(1+C_E),\qquad (C_0+C_E+1)2^{-M_*}\le1/10,
 \qquad k=\max(s,l-M_*).
\end{equation}
Set aside whole increments ending at $k\le j<l$,
including those opened below $k$. Their raw bound
is $C_{A,M_*}\lambda_l^2$ here and $C_{A,M_*}U^2$
on the earlier interval wherever the trial size is
$AU$. This omission concerns only the comparison
of shifted arguments. It leaves the angular recursion
unchanged.

Indeed at $s\le i\le j<k$ one has
$(C_0+C_E)L\le\sqrt B/10$ for $B=d_i$.
The small central transfers $\le C_0L$ thus give
shifts $\le\sqrt B/10$. Even allowing a central
Cooper transfer $\le\sqrt B$ gives at most $2\sqrt B$.
For a particle--hole centre of length $R>C_0L$
with $B>R$ the shift is at most $2B$. Its square
and the squares in the first two cases cost $O(B)$.
Shell support and drift put both internal points in
a fixed $CB$ tube. Taylor expansion of signed distance
therefore bounds the normal component by $C'B$,
also after reflection for the Cooper channel.
On the exterior pair use $C_Et\le B$ and a rotation
of size $O(C_E L)$ against the shift.
These constants are independent of the exterior
radii. Allow fixed multiples for the relaxed normal
masks and frozen partners in the internal evaluation
boxes, then choose $C_E,C_0,M_*$ in that order.
Unchanged exterior arguments pass by nesting.
The comparison is empty for $k=s$.

When the central spatial transfer exceeds $C_0L$,
use the preceding angle bounds with $R=R_*$, $r=cL$.
They give $w=\mathfrak e$ since
$d_J/L\le d_J/\sqrt T$ and
$\Delta\le C\sqrt{d_J}$. This covers all Cooper
terms multiplied by $\chi$ at $l=h$. For smaller
central transfer use $|\bQ|\le CL$, $|Q_0|\le Ct$.

\paragraph{Particle--hole transfer.}
Use Lemma~\ref{lem:linktail} with $k=\max(J,l-M_*)$
and increase $M_*$ if needed for its margin.
Write $V_i=\Lambda_i$ in the channel order and
$D_i'=V_{i+1}-V_i$. Since both vertices of a link
are at the opening, the exact sum is
\begin{align}
 \sum_{i=J}^{k-1}V_i(\mathcal B_i-\mathcal B_{i+1})V_i
 &= V_J\mathcal B_J V_J+
 \sum_{j=J}^{k-2}\big[D_j'\mathcal B_{j+1} V_j+
              V_j\mathcal B_{j+1}D_j'\nonumber\\
 &\hspace{42mm}+D_j'\mathcal B_{j+1}D_j'\big].
                                   \label{eq:linkabel}
\end{align}
The convention $\mathcal B_k=0$ includes the
empty interval. The differences are on common
restrictions and cost $C_A\lambda_j^2$ by the
raw increments. Thus \eqref{eq:linktail} gives
$CU^2+C_A\sum_{J\le j<k}\lambda_j^3
\le C_A'\lambda_l^2$ in joint variation, also
with the far restriction.

\paragraph{One pair left free.}
On the final box take first the joint Wiener norm
in $k=(k_0,\bk)$ and then $L^2(\nu_0)$ in the remaining
angle, writing $\mathcal X$ for this mixed norm.
Use its transpose on the other end. For $J\le i<l$
we claim
\begin{align}
 H_{i+1}^{\mathrm{L}}&=H_i^{\mathrm{L}}-H_i^{\mathrm{L}}G_i+E_i^{\mathrm{L}},
  &\|E_i^{\mathrm{L}}\|_{\mathcal X}&\le
   C_A(\lambda_i^3+e_i'\lambda_i^2),\label{eq:freeatJ}\\
 e_i'&=\one_{\{i\ge l-C\}}+4^{(J-i)/2}+\mathfrak e,
  &\sum_{J\le i<l}e_i'&\le C .\nonumber
\end{align}
Here the particle--hole term can be estimated on
each label. Its transfer can fall below $2R_*$
only on a set of exterior angles of measure
$C(R_*+L)$ including the entire free box. Use
\eqref{eq:twobox} there, and the large-shift
estimate elsewhere. The resulting cost remains
$\mathfrak e$ after taking the square root.
Bridges, crossings of $J$ and initial higher
terms fit the strip and geometric terms. At
zero-total Cooper transfer project the internal
point to $K_\theta$ first at the opening label
$s$ and then move the vertices to $i$. The
first change costs $C_A\lambda_i^2$ per vertex
by $\sum_{q<s}d_s/d_q\le C$ and the earlier
increment moments, also with variation in the
free argument. The second costs the same by
$i-s\le c_0'$ on the projected arguments.
The other vertex costs $C_A\lambda_i$.
The weight $T_i=I+\mathfrak e$ and the link
sign in Lemma~\ref{lem:signpath} prove
\eqref{eq:freeatJ} and its transpose.

Put $a_i=H_i^{\mathrm{L}}u$, $Q_u=I-\Pi$.
By \eqref{eq:signedframe}, $G_i u=-\lambda_i u+
O_2(\mathfrak e)$ and $\|G_i Q_u\|_{\mathcal S}\le CU^2$.
Composition in $\mathcal X$ costs at most the
Hilbert--Schmidt norm of the angular factor by
Cauchy--Schwarz on the absolute kernels. Use
$(1+\lambda_i)\lambda_i/\lambda_{i+1}=1-\lambda_i^2$
and the trial estimate on $H_i^{\mathrm{L}}$ to obtain
\begin{align*}
 \|a_{i+1}/\lambda_{i+1}-a_i/\lambda_i\|_{\mathcal W}
     &\le C_A(\lambda_i^2+e_i'\lambda_i),\\
 \|(H_{i+1}^{\mathrm{L}}-H_i^{\mathrm{L}})Q_u\|_{\mathcal X}
     &\le C_A(\lambda_i^3+e_i'\lambda_i^2).
\end{align*}
Summing on any prefix and using $\lambda_J=g_J$ gives
\[
 a_i=-\lambda_i F+O_{\mathcal W,A}(\lambda_i^2),
 \qquad
 \|H_i^{\mathrm{L}}Q_u\|_{\mathcal X}\le
          C_{\mathrm{in}}U+C_A\lambda_i^2 .
\]
The entry constant is independent of $A$.
In particular $\|H_i^{\mathrm{L}}\|_{\mathcal X}\le
C_{\mathrm{in}}'\lambda_i+C_A\lambda_i^2$. The form
in \eqref{eq:form} costs $CU/g_J\le C$
even with six moments in units $d_J$, by affine
substitution in the entry quartic and integration
against $\sqrt{B_U}u$ of bounded $L^1$ norm.

\paragraph{Restoring both tests.}
For a Cooper link of central spatial transfer
at most $C_0L$, the unit normals $N_\theta,N_\phi$
at one exterior centre and the independent internal
angle satisfy
\[
 |N_\theta\cdot\bQ|+|N_\phi\cdot\bQ|\le CB .
\]
The quadratic errors are $O(t+B^2)$ including
normal variation across the exterior box. With
$\alpha=|\det(N_\theta,N_\phi)|$ insert a smooth
mask of radius $R=C\min(\sqrt B,B/\alpha)$,
taking $C\sqrt B$ at $\alpha=0$. Replacing each
partner by the negative of its independent
argument produces a phase difference. On this
mask it costs $C\min(1,R|X|)$ for the corresponding
relative displacement $X$, by integrating the
translated gradient of the inverse mask or using
twice its mass. The time shift is bosonic and
$|Q_0|\le Ct$. Masks in both normal components
keep the two evaluations in common enlarged
extensions since $R^2\le CB$. Thus the change
at either end, including the first moment for
the internal move to $K_\phi$, costs at most
\[
 C_A\lambda_i^2\Big(1+\sum_{s<i}\min(1,R/d_s)\Big)
 \le C_A'\lambda_i^2(1+|\log(\alpha)|).
\]
The latter is uniformly square integrable in
$\phi$ by curvature. At the two ends the same
internal angle occurs up to reflection or spin
interchange. Apply Cauchy--Schwarz with the
appropriate exterior centre at each end, using
mass $Cb$ per angle on the narrower line and
$C/B$ on the dependent one. Sum $b/B$ over
completions. This bounds all such terms by
\[
  C\sum_{J\le i<l}(C_{\mathrm{in}}'\lambda_i+
              C_A\lambda_i^2)^2
    \le C_{\mathrm{in}}''\lambda_l+C_A'\lambda_l^2 .
\]
All other terms fit this bound. For positive
moments of order $r=1,\ldots,6$ differentiate
the increments before final localization, at
cost $C_A\sum_{J\le j<l}\lambda_j^2(t/d_j)^r
\le C_A'\lambda_l^2$. If only the final masks
are differentiated, use the unweighted estimate
for the whole sum on a larger chart. Divided
differences control shortest time displacements
as in Lemma~\ref{lem:buildline}. The old quartic
itself costs $CU$. Choosing $A$ above twice
the leading constant after chart localization,
then taking $U$ small, closes the trial bound.
Thus \eqref{eq:signedframe} reaches $h$. Its
minimum there gives $g=\lambda_h+O_p(U^p)$ by
the gap and the operator bound. Taking $p=5$
gives \eqref{eq:entryboxes}. On the far test
the Cooper contribution already had the small
angular factor, leaving $O(U+\lambda_h^2)$.

At zero total repeat the replacement of the internal pair by
$K_\varphi$ and the bounded change of opening in \eqref{eq:freeatJ},
keeping the variation in both external boxes jointly. The change
of opening costs $C_A\sum\lambda_i^3$ by the quartic increments,
and $T_i=I+\mathfrak e$. Including the initial value and the other
channels estimated above we obtain
\[
 \Gamma_h^0=-\sum_{J\le i<h}H_i^{\mathrm L}H_i^{\mathrm R}
                 +O_{\mathcal W}(U).
\]
The projection onto $u$ gives $a_i a_i^*$ in the
notation of the proof. The two orthogonal remainders multiply.
Their total cost is bounded by $C\sum(U^2+\lambda_i^4)$.
The error on the parallel part costs $C\sum\lambda_i^3$.
Both sums are $O(U)$. Finally
$\sum_{J\le i<h}\lambda_i^2=\lambda_h-\lambda_J+
O(\sum\lambda_i^3)$, giving the negative coefficient $-g$
to the same accuracy. Proposition~\ref{prop:subtract} treats
the shift of the total momentum and the symmetrization.
\end{proof}

\needspace{7\baselineskip}

\subsection{The flow of the attractive eigenvalue}\label{loc:4.5}

\begin{proposition}\label{prop:short}
Under the short trial bound $AU$ through input $l-1$, $b_0\le l\le m_0$,
\[
 G_i=f_iP_++\mathcal R_{i-b_0}(D_b)+O_{\mathcal S,A}(U^8),
 \qquad f_i=\frac p{1+(i-b_0)p},\qquad b_0\le i\le l .
\]
\end{proposition}
\begin{proof}
Let $\bar G_i$ denote the proposed comparison without the error.
By Lemma~\ref{lem:initial} the denominator on the complement
of $P_+$ satisfies
$1+(i-b_0)D_b\ge(1-t_0/t_*-CU)I$. For any $i\le k\le l$,
\[
 (1+(k-i)\bar G_i)^{-1}=I-(k-i)\bar G_k .
\]
The nonidentity term on the right has bounded $\mathcal S$ norm,
since $(k-i)f_k\le1$ and the regular part costs $CU^2$. This
remains true for a perturbation $O_{\mathcal S}(U^7)$ at $i$ by a
Neumann expansion, since $k-i\le CU^{-2}$. The identity
\[
 \mathcal R_s(A)-\mathcal R_s(B)
       =(I+sA)^{-1}(A-B)(I+sB)^{-1}
\]
therefore propagates any single error to $k$ at bounded cost in
$\mathcal S$. Telescope the exact iterates from each successive
input to $k$, using $\mathcal R_s\mathcal R_t=\mathcal R_{s+t}$.
The initial frame change costs $C_A U^{12}$ and there are at most
$CU^{-2}$ errors of size $C_AU^{10}$. Their sum improves the
provisional $U^7$ bound, proving it by induction.
\end{proof}

For $2b_0<l\le m_0$ and $m_0<l\le J$ we need the following
bound on the full vertex, proved below.
\begin{equation}\label{eq:fullbox}
 \|\Lambda_l\|_{d_l,6}\le C_{\mathrm{in}}U+
 C_{\mathrm{pair}}\sum_{s\le i<l} z_i^2+
 C_A\biggl(U^2+lU^4+U^2\sum_{s\le i<l}z_i\biggr).
\end{equation}
For $l\le m_0$ take $s=b_0$, $z_i=f_i$ starting after the initial
interval $l\le2b_0$. For $m_0<l\le J$ take
$s=\lfloor m_0/2\rfloor$ and $z_i$ the inverse distance to the
pole in the current frame as specified below. In both cases
$C_{\mathrm{in}}$ is fixed before $A$, and so is $C_{\mathrm{pair}}$ in the
first case. The pairing term comes from integrating the two ends
of a pair over the same internal angle by Cauchy--Schwarz.
In particular an angular operator bound alone does not give
\eqref{eq:fullbox}.

Now $f_i^2=(1+f_i)(f_i-f_{i+1})$, whence $\sum f_i^2\le CU$
and $\sum f_i\le C\log(2/U)$ through $m_0$. We obtain
$C_1 U+C_AU^2\log(2/U)$, with $C_1$ independent of $A$.
Once \eqref{eq:fullbox} is proved we may therefore choose $A>2C_1$
large enough also for the initial interval and decrease $U$.
This will close the induction and remove the trial hypothesis
of Proposition~\ref{prop:short} at $m_0$.

\paragraph{The induction before $J$.}
We now reduce the earlier input in
Proposition~\ref{prop:entryboxes}. A direct sum
of $C_AU^3$ over $O(U^{-2})$ labels would give
$C_AU$. Its coefficient could exceed the very
allowance $A$ used to prove it. We keep the third
order until the two particle--hole sums have
been performed.

\begin{proposition}\label{prop:oldbox}
Use the Gibbs input of Proposition~\ref{prop:uv},
the fixed profiles and the range of $\mu$ in Section~\ref{loc:1}.
For $N\ge2m_0$, with
$m_0=\lfloor t_0/U^2\rfloor$, the ordinary quartic satisfies
$\|\Lambda_l\|_{d_l,6}\le CU$ through $m_0$. In the frame
at each $l\le m_0$, for $0\le i\le l$, there are real
constants $a_i$ with
\begin{equation}\label{eq:shortfree}
 \bigl\|\sup_{q\ {\mathrm{at}}\ \phi}
    \|\Gamma_i^0(k,q)-a_i\|_{\mathcal W(k)}
               \bigr\|_{L^2_\phi}\le CU^2,\qquad
 a_i=f_i/w_0\quad (i\ge b_0).
\end{equation}
Use either pair order, a final test in $k$ at $l$ and
the opening tube at $i$ for $q$. The constant is
subtracted before the final mask. Angles on the
finitely many broad initial tubes may be arbitrary.

In the fixed window $|Y_U(T)|\le R$ the quartic estimate
continues through $J$, with the line and quadratic
estimates of Proposition~\ref{prop:moveframe} through
line $J-1$. Consequently Proposition~\ref{prop:entryboxes}
applies from these data. For $m_0<l\le J$ and
$s_0=\lfloor m_0/2\rfloor\le i\le l$, in the
frame at $l$, the mixed norm of \eqref{eq:freeatJ}
satisfies
\begin{equation}\label{eq:longfree}
 \|H_i^{\mathrm{L}}\|_{\mathcal X}+
 \|H_i^{\mathrm{R}}\|_{\mathcal X}\le C\lambda_i',
 \qquad \lambda_i'=(X'-i)^{-1}
\end{equation}
on the final tests, with the transpose convention.
\end{proposition}
\begin{proof}
\emph{Two ranges for the candidate output.}
Set $b=b_0$ when it denotes an index. Fix the constants
in the initial bound of Section~\ref{sec:flow} first. This gives
$\Lambda_b$ and all quartics through $2b$ independently
of the next trial. Consider in order
\[
  \begin{array}{c|c|c|c}
    \text{output}&s&u& z_i\\ \hline
    2b<l\le m_0 & b & \lfloor l/2\rfloor & f_i\\
    m_0<l\le J & s_0 & s_0 & \lambda_i'
  \end{array}
\]
Here $s$ starts the joint estimate and $u$ starts a
recursion with one free pair. In either range the cost
of carrying the input at $s$ is fixed before choosing
the trial constant $A$ for that range. In the first
range no window is needed. By \eqref{eq:twotemps}
the window for the second has $N\ge2m_0$. Use the
second row only after completing the first, which
supplies \eqref{eq:xm} at $m_0$.

Given $AU$ through input $l-1$, construct $s_{l-1}$
by Proposition~\ref{prop:moveframe} before testing
$\Lambda_l$. The geometric and localized line margins
are independent of $A$ and we may use $\Theta_0=C_A U^{-2}$
in Lemma~\ref{lem:linktail}. Use $D_{l-1}$ throughout.
By Proposition~\ref{prop:short} in the first range and
\eqref{eq:longangle} including its backward part
in the second, for $s\le i\le l$,
\[
 cU^2\le z_i\le CU,\qquad
 \|G_i\|_{\mathcal S}\le C z_i,\qquad
 \|G_i\|_{\mathrm{HS}}\le z_i+CU^2 .
\]
In the first range the last two constants can be
chosen independently of $A$ for sufficiently small
$U$ depending on $A$. We will prove
\begin{align}
 \|\Lambda_l\|_{d_l,6}
 &\le C_{\mathrm{in}}U+
       C_{\mathrm{pair}}\sum_{s\le i<l} z_i^2
       +C_A\biggl[U^2+lU^4+
                   U^2\sum_{s\le i<l} z_i\biggr].
                                  \label{eq:oldbox}
\end{align}
Here $C_{\mathrm{in}}$ is independent of $A$ in both ranges.
The same is required of $C_{\mathrm{pair}}$ only in the first.
The input at $s$ is carried once. Each active
increment costs $C_AU^2$ by \eqref{eq:sector}.
Thus a positive order $r\le6$ of a physical
derivative at input $i$ in $d_i$ units costs
$C_AU^2$ before masking, by
$\sum_{q<i}(d_i/d_q)^r\le C$. The initial
constant drops out. At output take the same
positive moments and use the value estimate
where only the final masks are differentiated.
It remains to prove the unweighted joint bound.

\paragraph{Counting through third order.}
Orders from four cost $C_A lU^4$. At orders
two and three use the spanning tree of
Lemma~\ref{lem:signpath} with span $p$ between
first and last label. Its ratio $4^{-p}$ holds
in joint variation since at fixed independent
momenta an exterior variation $O(\sqrt{d_l})$
visits boundedly many sectors at each line.
A higher initial vertex gains the ratio from
width one. A fixed boundary crossed by the
labels costs $O_A(U^2)$ even after summation.
At span $p$ there are at most $p$ placements
across it and polynomially many intermediate
assignments. A fixed strip at either end costs
the same. Use these observations at $s$ and
at later divisions. The corresponding bounds
per completion $i\ge s$ for crossings of $s$
are $C_AU^2\,4^{(s-i)/2}$. The same statement
holds with $u$ in place of $s$.

For the early range the small geometric errors below
can all be taken $\le C_A U^{10}$ per assignment.
Indeed the two-angle test at thickness $C\sqrt{d_s}$
costs $C d_s^{1/4}$, or $C d_s^{1/8}$ after interpolation
in one exterior angle. The large-shift estimate at
threshold $d_s^{1/8}$ gives at worst $C d_s^{1/16}$
after that interpolation. Also the relative signed
mass of a projected closure is bounded by
$C\Theta_0 d_s$. These estimates use $K\log(4)>192$.
Even a sum over all four labels of a cubic graph
loses at most $O(U^{-8})$. In a one-step bound below
retain the span ratios, so the sum over placements at
fixed completion costs a bounded factor. Write
$\mathfrak e$ for such errors on this range also.

At order two a bridge requires the final strip.
At order three a self-contraction at width $x$
on a vertex at width $y\ge x$ gains
$C_AU+\mathfrak e$ relative to the absolute
bound. The projected part uses the signed mass
$C\Theta_0 x^2$ per angle. The difference on
the vertex costs $C_AU^2 x/y$ by one positive
moment on the same extension. The other
momenta are independent of this contraction.
The span ratio is retained. A tree line
containing two independent chords gives the
two-angle gain of Lemma~\ref{lem:signpath}
with tolerance $C\sqrt{d_s}$, including the
union of external boxes.

Otherwise at order three the two fundamental
cycles are edge disjoint. They have length at
least two and there are just four lines. They
are therefore two double links with a common
vertex in the channel fixed by the left external
slots. Their label intervals must intersect,
since a strictly earlier completed link would
have returned to a quartic. Conversely intersection
gives a direct path, including equality at the
boundary. For gaps $p_1,p_2$ there are at most
$1+p_1+p_2$ relative positions, and the product
$4^{-p_1-p_2}$ of the ratios is at most $4^{-p}$.
Use the narrower independent momentum on each
link, as in Lemma~\ref{lem:linktail}.

\paragraph{A free pair and its central value.}
Fix the final box with central angle $\theta$. Use
the two orders of $H_i$ in \eqref{eq:form} with the
current frame. Write $D_i^*$ for the larger mixed norm
and $R_i^*$ for the same maximum after subtracting
the value of the free end at $K_\theta$. Work throughout
with common enlarged restrictions. For $s\le i\le u$
the latter norm is at most
\[
  C_AU^2\biggl(1+\sum_{a<i}\sqrt{d_l}/d_a\biggr)
     \le C_A' U^2 .
\]
Indeed $\sqrt{d_l}\le d_u$ and the shift on the whole
box costs one physical moment, using the translated
gradient of the inverse mask as in
Proposition~\ref{prop:entryboxes}. The central value
is a row or column of $G_i$ divided by
$\sqrt{B^{[l]}(\theta)}$. In the second range this gives
$D_s^*\le C_A U^2$. In the first range the central
unweighted kernel at every $b\le i\le l$ equals
$f_i/w_0+O_{\mathcal S,A}(U^2)$, by Proposition~\ref{prop:short},
Lemma~\ref{lem:initial} and $B^{[l]}=w_0+O_A(U)$
from \eqref{eq:movedrift} and transversality.

For $u\le i<l$ we claim
\begin{align}
 H_{i+1}^{\mathrm{L}}&=H_i^{\mathrm{L}}-H_i^{\mathrm{L}}G_i+E_i,\nonumber\\
 \|E_i\|_{\mathcal X}&\le
 C_A\big[U^2 z_i+U^4+
      U^2(4^{(u-i)/2}+\one_{\{i\ge l-C\}})\big].
                                            \label{eq:bothfree}
\end{align}
Indeed in a particle--hole path the internal
chord and the angular exterior point give the
two-angle gain, also holding any second chord
fixed. Interpolate the integrated and unrestricted
bounds to take $L^2$. For a zero-total Cooper
link first project the internal argument at
the opening. The free end costs $C_AU^2$
in the difference, against $C z_i$ in
the angular norm even before projection by
Lemma~\ref{lem:signpath}. At the angular end
the half-power displacement costs $\mathfrak e$
and the bounded change of label
$C z_i^2+\mathfrak e$ by the fractional
map. Multiply by $C_AU$ at the free end. Its
own bounded label change costs $C_AU^2$ against
$C z_i$. Here $U z_i^2\le C U^2 z_i$. The weights sum to
$I+\mathfrak e$ off the initial strip. On a
direct cubic Cooper path both gaps and the
relative placement are bounded by overlap.
The angular end costs $C z_i$ and the
two other vertices $C_AU^2$ together. These
are all the terms by the preceding count.

Let $e_i$ denote the right hand side of \eqref{eq:bothfree}
for the larger error. For either order,
Cauchy--Schwarz on the absolute angular kernels gives
\[
  D_{i+1}^*\le (1+z_i+CU^2)D_i^*+e_i,\qquad
  R_{i+1}^*\le (1+z_i+CU^2)R_i^*+C e_i .
\]
For the second inequality subtract the identity
evaluated at $K_\theta$ before taking norms. Evaluation
on a plateau costs at most the Wiener norm and inserting
the resulting constant on the box has bounded cost.
The product by $G_i$ commutes with the subtraction,
so the localization constant multiplies only the error.
The coefficient of $z_i$ is one by the Hilbert--Schmidt
bound.

In the first range write $f_i=(p^{-1}-b+i)^{-1}$.
Since $p^{-1}-b\asymp U^{-1}$ and $u=\lfloor l/2\rfloor$,
\[
 f_u/f_l\le 2,\qquad \sum_{u\le i<l} f_i\le \log(2)+CU,
 \qquad \sum_{u\le i<l}e_i\le C_A U^2 .
\]
Thus $R_i^*\le C_A U^2$ through $l$. Restoring
the central value gives, on the whole first range,
\begin{equation}\label{eq:freeconstant}
          D_i^*\le C_{\mathrm{in}}' f_i+C_A U^2 ,
                   \qquad b\le i\le l .
\end{equation}
Only the fixed box margins, the free density and the
leading constant in the central row enter $C_{\mathrm{in}}'$.
Using the product on the entire interval from $b$
would instead involve a sum of $f_i$ growing as
$\log(1/U)$ at $m_0$.

In the second range divide the first inequality by
$\lambda_{i+1}'$ using the
reciprocal recursion, so that the new factor
is at most $1+CU^2$. The divided errors sum
to $C_A$ since $lU^2\le C$, $\lambda_i'\ge cU^2$
and the strip and boundary weights are summable.
This proves $D_i^*\le C_A\lambda_i'$ on the
trial prefix, including the candidate.

\paragraph{The earliest tests and the radial supremum.}
To finish \eqref{eq:shortfree}, first take $q=K_\phi$.
The only cases left are $i<b$ or $l\le2b$. Thus $i\le2b$.
At order two keep the bare Cooper products, which are
constant on the free box at zero total. The error by
the initial bound of Section~\ref{sec:flow} and \eqref{eq:twobox} costs
$C U^3(1+i)^2$. Initial corrections, initial sextics
and bridges cost $CU^2$ in total, and orders from three
cost $CU^3 i$. For a particle--hole opening $a$ and
completion $j$ the cost in the mixed norm is
\[
  C U^2 4^{a-j}d_a^{1/8}.
\]
Indeed the independent chord angle and $\phi$ must
pass the two-angle test of Lemma~\ref{lem:signpath}
to tolerance $C\sqrt{d_a}$ including the whole free
box. The uniform fixed-angle estimate uses the narrower
chord and \eqref{eq:twobox}. Interpolation gives the
displayed gain, summable over $a\le j<i$.
This proves approximation by a real constant to $CU^2$.
For $i\ge b$ evaluate at the centre to replace that
constant by $f_i/w_0$ using Proposition~\ref{prop:short}.
For $l>2b$, $i\ge b$ use the already proved estimate
on $R_i^*$ and the same central row.

Finally move $(K_\phi,-K_\phi)$ to $(q,-q)$ on the
opening tube. Before the final mask the phase change
uses $(q-K_\phi)\cdot(X_3-X_4)$, with $X_3,X_4$ the two
slot positions. The frequency shift is bosonic.
The cost in variation in $k$ is at most
$C_A U^2(1+\sum_{a<i}d_i/d_a)$ by a positive moment,
uniformly before the radial and frequency supremum.
This proves \eqref{eq:shortfree} on the trial prefix.

\paragraph{Channel restrictions.}
Let $R$ be the central spatial length of the
transfer and $L=\sqrt{d_l}$. Fix a small $c_1>0$
within the chart margins. Omit a fixed final
strip first so the variation of the exterior
transfer is at most $c_1\sqrt B$ at every
retained opening of width $B$.
At a Cooper opening of width $B=d_i$ with
$R\le c_1\sqrt B$, both
normal components of the transfer are $O(B)$.
The two-normal displacement estimate in the
proof of Proposition~\ref{prop:entryboxes} now
costs $C_AU^2(1+|\log(\alpha)|)$ at each end.
That proof uses only the physical increment
moments and geometry for this estimate. Together
with the angular end just proved, the mixed cost
is $C_{\mathrm{in}}' f_i+C_A U^2$ in the first range
and $C_A\lambda_i'$ in the second, enlarging the
fixed constant for the extra masks. For a single
Cooper link square this bound by Cauchy--Schwarz
in the common angle and sum the width ratios.
The cross term costs $C_A U^2 f_i$. For two
intersecting links take such a free end at
the earliest opening and use $C_AU$ on each
other vertex. The span sum gives $C_AU^2 z_i$.

For $R>C_0L$ and $B\le C_*' R$ the fraction of
independent angles is at most $CB/R+\mathfrak e$.
Use the large-shift estimate before \eqref{eq:boxangles}
with threshold $d_s^{1/8}$ and tolerance
$C\sqrt{d_s}$, and otherwise \eqref{eq:boxangles}
with lower length $cR$ and this same threshold.
The sum over such openings is bounded, also
with a second intersecting interval by the
ratio count. For Cooper openings with
$R>c_1\sqrt B$ one has $B\le C_*'R$ by bounded
transfers after increasing $C_*'$. The intermediate
case $c_1\sqrt B<R\le C_0L$ requires
$B\le(C_0/c_1)^2t$. Enlarge $M_*$ in
\eqref{eq:lastlinks} to include these completions,
with $0<c_1\le1$ fixed by the internal charts.
For a particle--hole path when
$R>C_0L$ leave only the interval $[s,k)$ of
widths $B>C_*' R$. In both ranges of $R$
omit the last $M_*$ completions and intervals
crossing the resulting boundary, at cost
$O_A(U^2)$. Here $M_*,C_*'$ are fixed large
constants, so for $R\le C_0L$ the remaining
interval ends at $k=\max(s,l-M_*)$, and in
either case $\tau\le c_*d_k$ if $k>s$.
In the large-$R$ case it suffices to check this
when $R\le d_s/C_*'$, since otherwise the
interval is empty.

\paragraph{The second summation by parts.}
In either particle--hole channel define $A_{ij}=V_i b_{ij}V_i$
and $L_i(V)=V\mathcal B_i V\mathcal B_i V$.
Write $\mathcal Q_{s,k}$ for the single links and
direct two-link paths remaining on this interval.
For $m=\min(a,c)$ in each summand we have
\begin{align}
 \mathcal Q_{s,k}
 &=\sum_{s\le i\le j<k} A_{ij}
  +\sum_{\substack{s\le a\le b<k,\ s\le c\le e<k\\
                    \max(a,c)\le\min(b,e)}}
       V_a b_{ab} V_m b_{ce} V_c ,\label{eq:phcurrent}\\
 \|\mathcal Q_{s,k}-V_s\mathcal B_s V_s-L_s(V_s)\|_{t,6}
 &\le C_A\big[U^3+(k-s)U^4\big].\label{eq:pherror}
\end{align}
The first incident opening fixes each vertex.
A single joining line leaves six slots and a connected
triple with fewer than four contractions has at least
six. Thus the only earlier quartic return is an
isolated completed double link. If $b=c$ that link
is already incident on the third vertex by the end
of the integration at $b$. For $k=s+1$ the second
sum is exactly $V_s b_{ss} V_s b_{ss} V_s$.
For $k=s+2$ the three intervals give seven
intersecting ordered pairs. The two remaining
pairs are the distinct singleton intervals in
either order, supplied below by the linear terms.
The empty interval gives zero.

Apply \eqref{eq:linkabel} from $s$. This identity holds
on each conserving tuple before extension. The term
with two $D'_j$ costs $C_AU^4$ per $j$ by
\eqref{eq:linktail}. In each linear term split
$D'_j=\sum_{s\le i\le j}A_{ij}+E_j$ on the test at
$j+1$, using the actual increment on this common
restriction. Independent extensions of the two
quartics need not have a small difference.

For the indicated $A_{ij}$ replace the outer $V_j$
by $V_i$. With $M_{j+1,6}$ denoting six moments
at $d_{j+1}$ we have
\begin{equation}\label{eq:phgap}
 M_{j+1,6}(A_{ij})\le C_AU^2\,4^{i-j},
 \qquad M_{j+1,6}(V_j-V_i)\le C_A(j-i)U^2 .
\end{equation}
Indeed in \eqref{eq:twobox} integrate the narrower
point at fixed momentum routing. Its line mass
summed over sectors is $C d_j$. The dependent line
on the boundedly many incident sectors costs
$C/d_i$ with six moments in $d_i$ units. The same
units apply to the two vertices. The affine pullback
in \eqref{eq:variation} preserves these bounds
up to a fixed factor even on the dependent slot,
and $d_{j+1}\le d_i$. For the second estimate sum
the increments on the nested tests. Thus by
\eqref{eq:linktail} the error per $j$ costs at most
$C_AU^4\sum_{p\ge0}p\,4^{-p}$.

In the intersecting sum only the later end needs
changing to $V_m$. With $p=b-a$, $q=e-c$ and $r=c-a$
its cost is $C_A U^4 |r|4^{-p-q}$ in the final norm.
Indeed use the same fixed routing on both links
with the change of vertex on its own incident test.
Their narrow points are independent at fixed transfer.
Per first opening the numerical sum is bounded by
\[
  \sum_{p,q\ge0}4^{-p-q}\sum_{r=-q}^p |r|
      =\frac{128}{81}.
\]
After replacement, the two linear insertions supply
exactly $b<c$ and $e<a$. Together with the intersecting
sum this gives, in the order of \eqref{eq:phdirected},
\[
 \sum_{i=s}^{k-1}[L_i(V_i)-L_{i+1}(V_i)]
    =L_s(V_s)+\sum_{i=s+1}^{k-1}
                   [L_i(V_i)-L_i(V_{i-1})] .
\]
Indeed the first difference selects the minimum
opening once, including a tie. In the last sum change
one vertex at a time. Its increment at $i-1$ costs
$C_AU^2$ at $d_i$ and the other vertices cost $C_AU$
each. The two-link bound in \eqref{eq:linktail} gives
$C_A(k-s)U^4$ for the sum.

\paragraph{The two terms with the remaining increment.}
Orders from three in $D'_j$ cost $C_AU^3$,
and an initial sextic costs $C_AU^2d_j$ by
Proposition~\ref{prop:uv} and the line mass. Single links
opening at $i<s$ cost $C_A U^2 4^{i-j}$ by
\eqref{eq:phgap}, with $\sum_{i<s\le j}4^{i-j}\le4/9$.
All these terms fit \eqref{eq:pherror} by the
one-link bound with six moments. For the remaining
second-order insertions first estimate the value.

For a different inner channel write $u=d_j$,
$w=d_i\ge u$ and take $z$ as the narrower
inner momentum. With $p$ the narrower outer
momentum, one inner line carries $\pm z\pm p+K$
since the changed channel separates the two
internal slots of the outer link. Here $K$
varies by $O(L)$. The two-angle test in $z,p$
to tolerance $C\sqrt w$ costs $Cw^{1/4}$,
allowing all external variations and a whole
$O(u)$ neighbourhood of the representative of
$p$ before summing the outer labels. At fixed
angles and $z$ the dependent line visits boundedly
many sectors in this neighbourhood. Its joint
cost is $C/w$, or $C/w^2$ for a first derivative
on the moving slot. Use the same extensions
and moments on the vertices. After inner radial
integration the value and the first displacement
bound in $u$ units thus cost $C_AU^2 u/w$ on
this set. In the outer estimate of
Lemma~\ref{lem:linktail} freeze $p$ first and
use that displacement bound with factor $x/u$
for an outer narrow width $x$. This gives
$C_AU^3(u/w)w^{1/4}$ after angular integration,
summable over both labels.

On a bridge the self-contraction cannot precede
the joining, so it has width $u$ and the joining
width $w$. Relative to its absolute line mass
the closure costs $C_A U(\Theta_0u+Uu/w)$
including one displacement moment in $u$ units.
Indeed the projected part uses the signed radial
mass $C\Theta_0 u^2$ at fixed angle. The loop
momentum cancels from the bridge. On an increment
at $d_r$ before the final masks of the vertex, the
difference from projection costs $CuD$ for relative
diameter $D$, and the outer moment costs $1+CuD$.
Both evaluations lie on the same ancestor. The bare
contact cancels, leaving by Proposition~\ref{prop:uv}
and the two physical moments
\[
 C_AU^2\biggl[u+\sum_{r<i}(u/d_r)(1+u/d_r)\biggr]
       \le C_A' U^2 u/w .
\]
The other end costs $C_AU$ and the bridge $C/w$
with its first moment. Including the outer vertex
the bound is
\[
  C_AU^3\sum_{s\le j<k}\sum_{i\le j}
       (d_j/d_i)(\Theta_0d_j+Ud_j/d_i)
  \le C_A' U^3\big[\Theta_0 d_s+U(k-s)\big]
\]
with $\Theta_0d_s\le1$ on both prefixes.

For positive derivative orders through six, the
entire $E_j$ costs $C_AU^2$ with six moments at
$d_{j+1}$ by subtraction and \eqref{eq:phgap}.
If any derivative hits either incident tensor,
sum the outer links absolutely at total cost
\[
 C_AU^3\sum_{s\le j\le k-2}(k-j-1)t/d_{j+1}
       \le C_A' U^3 .
\]
Otherwise \eqref{eq:phline} sums the outer line
absolutely. The preceding value bounds for the
inner insertion still apply at each outer angle,
using the union of translated supports for the
two-angle test. In particular the signed loop
and its subtraction are untouched. This uses
no seventh moment. The final masks as in
Lemma~\ref{lem:linktail} prove \eqref{eq:pherror}.
Its two boundary terms cost $C_{\mathrm{in}}(U^2+U^3)$
by that lemma at $s$. Together with the preceding
channel bounds this gives \eqref{eq:oldbox}.

\paragraph{The two choices of allowance.}
For the short interval the choice following \eqref{eq:fullbox}
proves the bound through $m_0$.

Returning to the physical trajectory, Lemma~\ref{lem:twotemps} gives
$\|\widetilde G_{b_0}(T)-\widetilde G_{b_0}(T_{\mathrm{r}})\|_{\mathcal S}
\le C_{p,K}U^p$ for every fixed $p$. Here one compares the two
native curves. The mesh error at any fixed order contains
$\max(T,T_{\mathrm{r}})d_{b_0}^{-C_p}$, smaller than every power of $U$.
The order of truncation is chosen after $K$. Dividing the eigenvalue
error by the product of the strengths costs $O(U^{-4})$. With
Proposition~\ref{prop:short} we thus get
\begin{align}
 m_0+\widetilde g_{m_0}^{-1}&=X_U+O(U^4),\label{eq:xm}\\
 U^{-2}\widetilde G_{m_0}&=\mathsf P_0/t_0+
 w_0 C_\perp(I+t_0 w_0 C_\perp)^{-1}+O_{\mathcal S}(U).\nonumber
\end{align}
In the first equality the exact fraction decreases the inverse
strength by $m_0-b_0$. In the second one uses $p\asymp U$ in $f_{m_0}$.

This computation used only the first interval. In
\eqref{eq:xm} the constant line has eigenvalue $1/t_0$ in the
limit. On its orthogonal complement the map
$x\mapsto w_0 x/(1+t_0 w_0 x)$ is strictly increasing on the
spectrum of $C_\perp$, since $2t_0<t_*$. Thus the lowest
eigenvalue is simple with a gap of order $U^2$ before rescaling,
and the upper spectral bound is $U^2(1/t_0+O(U))$. The square
symmetries commute with the kernel. The lowest line retains
the signs of its nonzero projection on the limiting line.
This verifies the hypotheses of Corollary~\ref{cor:signedframe}
for the second row of the table.

Choose a new $A>2C_{\mathrm{in}}$ also covering the short
interval and stop at
$j_1=\min(J,\lfloor X_U-1/(\delta U)\rfloor)$. For $m_0<l\le j_1$
we have $X'=X_U+O(U^4)$ and integral comparison gives
\[
 \sum_{s_0\le i<l} z_i^2\le C z_l\le C'\delta U,\qquad
 \sum_{s_0\le i<l} z_i\le C\log(2/U).
\]
Choose $\delta$ after $A$ so that the second term of
\eqref{eq:oldbox} costs at most $AU/4$, then decrease $U$
for the remaining terms. This proves the bound through $j_1$.
We give the restart explicitly since now the leading coefficient
may depend on $\delta$.

If $j_1<J$, the rest has length $O_\delta(1/U)$
and $c_\delta U\le\lambda_i'\le CU$ there.
Carry $\Lambda_{j_1}$ once at cost $C_AU$
by restriction and try $A'U$ on the new inputs.
The angular comparison in the current output
frame uses \eqref{eq:longangle}, independently
of this carry. Repeat the two-line estimate of
Proposition~\ref{prop:entryboxes} with lower
endpoint $j_1$ and the current frame at $l$.
Indeed $d_{j_1}/\sqrt t\le d_{j_1}/\sqrt T=
\mathfrak e$ since $X_U-j_1=O_\delta(1/U)$.
The large-transfer estimate and
\eqref{eq:linkabel} therefore apply, using the
old-line part of Lemma~\ref{lem:linktail}.
The sum of orders from three and of the
particle--hole links is $O_{A',\delta}(U^2)$.
Crossings of $j_1$ at order two also cost this
amount. On the final boxes $D_{j_1}^*\le C_AU$
by the carried quartic alone. Iterate the
one-free-pair inequality above from $j_1$,
taking the crossing strip now at $j_1$. Its
product is bounded by $C_\delta$ and its
undivided errors sum to $C_{A',\delta}U^2$.
Thus $D_i^*\le C_{A,\delta}U+C_{A',\delta}U^2$.
Adding the two-normal displacement and summing
the squares over the remaining openings gives
$C_{A,\delta}'U+C_{A',\delta}'U^2$ for the
single Cooper links. This also covers the
positive moments after one final localization.
Take $A'$ above twice the first coefficient
and decrease $U$ once more. This proves the
bound through $J$. Applying the angular-end
argument with this now fixed allowance gives
\eqref{eq:longfree} throughout. Neither the
prescribed $J$ nor the temperature was moved.
\end{proof}

\needspace{7\baselineskip}

\subsection{The emergence of the pairing scale}\label{loc:4.6}

\begin{theorem}\label{thm:cut}
For \eqref{eq:window} the ordinary fermionic integration reaches
input $h$. In frame $J$ write $G_J=-g_J\Pi+D$, $\Pi=uu^*$,
$\|u\|_0=1$, $D\Pi=0$, for the lowest eigenvalue and its complement.
Then $X_J=J+g_J^{-1}=X_U+O(U^4)$ and for $J\le i\le h$,
\begin{align}
 G_i&=-\lambda_i\Pi+\mathcal R_{i-J}(D)+O_{\mathcal S,p}(U^p),
 &\lambda_i&=(X_J-i)^{-1},\label{eq:long}\\
 \|D\|_{\mathcal S}&\le CU^2,&
 \|\Lambda_i\|_{d_i,6}&\le C\lambda_i .\nonumber
\end{align}
The minimum is simple of type $d_{xy}$. In particular, if $-g$ is
the minimum at $h$ in this frame, then
\[
 g^{-1}=X_U-h+O(U^4),\qquad g=\sqrt U+O(U).
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:oldbox} the ordinary inputs exist
through $J$, including the restart at $j_1$ in its proof.
Corollary~\ref{cor:signedframe}, applied with the spectral
data \eqref{eq:xm}, gives the assertions about $G_J$, its
complement and $X_J$.

From $J$ onwards we can let the bound grow with the attractive
eigenvalue. Given $J<l\le h$, keep the frame fixed and assume
$\|\Lambda_i\|_{d_i,6}\le A\lambda_i$ for $J\le i<l$.
On precisely these inputs Lemma~\ref{lem:buildline}
gives, for $J\le j<l$ and $z=0,1$,
\begin{gather*}
 \|c_j\|_{d_j,6}+d_j\|s_j\|_{d_j,6}\le C,\qquad
 \|n_{j+1}\|_{d_j,6}\le C_A\lambda_j d_j,\\
 \sup|\partial^z(D_j-D_{J-1})|\le C_AU^{-2}d_J^{2-z}.
\end{gather*}
The annular comparisons are applicable since
$d_J^2/T$ and $T/d_h$ are smaller than every power of $U$.
Corollary~\ref{cor:signedframe} gives \eqref{eq:long} at $l$
for the angular kernel. For clarity we recall the closing
estimate for the full kernel from Proposition~\ref{prop:entryboxes}.
\[
 \|\Lambda_l\|_{d_l,6}
 \le C U+C\sum_{J\le i<l}\lambda_i^2+
          C_A\biggl(\sum_{J\le i<l}\lambda_i^3+\lambda_l^2\biggr).
\]
Indeed the two ends now cost $C\lambda_i+C_A\lambda_i^2$ in
the angular mean square estimate, and the sum by parts above
costs $CU^2+C_A\sum\lambda_i^3$. Since
$\lambda_{i+1}-\lambda_i=\lambda_i\lambda_{i+1}$, the right side
is at most $C'\lambda_l+C'_A\lambda_l^2$. This improves the trial
for $A>2C'$ and $U$ small. The spectral gap persists by the
comparison on the complement. Taking $p=5$ at $h$ and inverting
gives the claimed error. Notice that the arbitrary precision in
\eqref{eq:long} uses $X_J$, whereas replacing it by $X_U$ in the
inverse strength costs $O(U^4)$.
\end{proof}

There remain $n_{\mathrm{end}}-h=U^{-1/2}+O_R(1)$ integrations by
\eqref{eq:shell} and \eqref{eq:window}. At this point the partition
function with insertions is exactly
\begin{equation}\label{eq:cutlaw}
 Z_M(\eta)=Z_{<h}\,\mathbb E_{c_h/D_{h-1}}
       \e^{-V_h-A_h(\eta)},\qquad
 Z_{<h}=Z_M^{(0)}\e^{-\mathcal V f_>}\prod_{j<h}L_j .
\end{equation}
Here $A_h(0)=0$ and $V_h$ still contains its quadratic part.
The remaining width $d_*=d_h$ satisfies $T\ll d_*\ll\sqrt T$.
Although $g$ is small, $g(n_{\mathrm{end}}-h)$ tends to one. Continuing
to expand the attractive interaction would therefore bring us to
the singularity of the comparison fraction. We shall isolate this
interaction in \eqref{eq:cutlaw} before integrating another line.

\needspace{7\baselineskip}

\subsection{Finite-volume estimates}\label{loc:4.7}

The number of steps to the cut has been chosen in the bulk. It
remains to check the error made by using the resulting kernels on
a momentum grid. We give also the estimate needed after the cut,
specifying below the additional input it requires. Write
$\delta_M$ for the difference from the restriction of the bulk
quantity. With $v=C_0\sqrt U$, $e_j=(Md_j)^{-6}$ and
$MT\gtrsim T^{-1/2}$ the estimates of Appendix~\ref{loc:D.1} give
\begin{align}
 \|\delta_M\Lambda_j\|_{\mathcal W}&\le Cv^2e_j,&
 \|\delta_M n_j\|_{\mathcal W}+\|\delta_M D_j\|_{\mathcal W}
     &\le Cv d_j e_j,\nonumber\\
 \|\delta_M s_j\|_{\mathcal W}&\le Cv e_j/d_j,&
 \|\delta_M K_s\|_{\mathcal W}&\le C^sT^{2-s}(MT)^{-6} .
 \label{eq:grid}
\end{align}
Here $K_s$ is the final scalar kernel with $s\ge2$ even pair
arguments. Up to the cut the comparison uses only the ordinary lines,
including the bound $C/d_j$ on the localized reciprocal on each
shell. Its continuation, in particular the assertion about $K_s$,
uses Estimate~\ref{est:residual} for the modified quartic with the
same bulk form and masks. The gain comes from
a path which winds around the torus. Its length is at least $M$,
so the six moments on the path pay for $(Mt)^{-6}$. In using this
argument one must keep the moments on the separate factors until
the path has been selected. In particular \eqref{eq:grid} estimates
a kernel per fixed position, even for $s=2$.

\clearpage

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Part II — The effective theory of Cooper pairs}
{\centering\Large\bfseries Part II — The effective theory of Cooper pairs\par}
\medskip

\section{The pair field}\label{loc:5}\label{sec:pairs}\label{app:C}

The eigenfunction $u$ describes two momenta on a curve and a total
momentum equal to zero. A pair localized in space necessarily has
a distribution of total momenta. We must therefore first recover
from $u$ an interaction which can be subtracted from the quartic
in \eqref{eq:cutlaw}. How accurately we make this subtraction will
determine whether the remaining fermions can be integrated.

Throughout this section the estimates on a torus use
$MT\gtrsim T^{-1/2}$. We first determine $b,c$ in the bulk and
then deduce this condition from $Mq_G\ge1$. Source identities are
understood in the algebra of the two commuting square-zero letters.

\needspace{7\baselineskip}

\subsection{Isolation of the attractive channel}\label{loc:5.1}

Use the common frame $J$ and abbreviate $B_U=B^{[J]}$,
$K_\theta=K_\theta^{[J]}$. Choose the sign of the mode by continuation
from Corollary~\ref{cor:overlap}. Leave one of the pairs off the
curve and define
\begin{align}
 H_i^{\mathrm{L}}(k,\theta)&=\Gamma_i^0(k,K_\theta)\sqrt{B_U(\theta)},
 & F(k)&=-g_J^{-1}(H_J^{\mathrm{L}}u)(k),\nonumber\\
 F^{\mathrm{ev}}(k)&=\tfrac12\Re(F(k)+F(-k)),
 &F_Q(k)&=\tfrac12(F^{\mathrm{ev}}(k)+F^{\mathrm{ev}}(Q-k)).
 \label{eq:form}
\end{align}
By the eigenvalue equation $\sqrt{B_U(\theta)}F(K_\theta)=u(\theta)$.
The six moments in units $d_J$ are bounded since the numerator in
$F$ costs $CU$ and $g_J\asymp U$. Interchanging the two electrons
leaves $F_Q$ invariant. Combined with the sign from interchanging
the fields this gives a spin singlet.

\begin{proposition}\label{prop:subtract}
For small fixed $\rho>0$ the joint variation on the incident tests
satisfies
\[
 \|\Gamma_h^Q(k,p)+gF_Q(k)\overline{F_Q(p)}
                \|_{\mathcal W(k,p,Q)}\Bigr|_{|Q|\le\rho d_*}
       +\|\chi\Lambda_h\|_{\mathcal W}\le CU .
\]
Here $\chi$ vanishes for spatial total below $d_J^{1/8}$ and equals
one above $2d_J^{1/8}$ with a fixed rescaled smooth transition. The assertions hold
in the bulk and, under \eqref{eq:grid}, on the torus.
\end{proposition}
\begin{proof}
We use the estimates on a pair with one free end from Section~\ref{loc:4.4}.
At total zero the part left after removing
$-\sum_{J\le i<h}H_i^{\mathrm{L}}(H_i^{\mathrm{L}})^*$ costs $CU$ in joint
variation. With both outer arguments on the final tests the two
components of the end satisfy
\[
 H_i^{\mathrm{L}}u=-\lambda_i F+O_{\mathcal W}(\lambda_i^2),\qquad
 \|H_i^{\mathrm{L}}(I-\Pi)\|_{\mathcal W(L^2)}
             \le C(U+\lambda_i^2).
\]
Here the mixed norm means the angular mean square norm of the
exterior variations before contraction.
Inserting $\Pi+(I-\Pi)$ between the ends gives
$\lambda_i^2FF^*+O_{\mathcal W}(\lambda_i^3+U^2)$.
This avoids a cross term $U\lambda_i$ whose sum would be too large.
Now $(h-J)U^2=O(U)$ and $\sum\lambda_i^3=O(U)$, while
$\sum\lambda_i^2=\lambda_h-\lambda_J+O(\sum\lambda_i^3)=g+O(U)$.
Changing the transfer costs $C\lambda_h^2\sum_{j<h}d_h/d_j$
by the first moments of the increments. In the reversal of a
representative $K_\theta$ the frequency differs from that of
$K_{\theta+\pi}$ by $2\pi T$. Conjugation, reversal and evenness of
the angular mode thus give a cost $CT/d_J$ for the real even
projection and $Cd_h/d_J$ for the final average. Both are negligible.
On the support of $\chi$ the two narrow lines can meet only on the
small angular sets of the large-transfer estimate of Section~\ref{loc:4.4},
which bounds their sum by $O(U)$ there. The change to the grid
costs $Cv^2 e_h$ by \eqref{eq:grid}.
\end{proof}

Take a real even cutoff $0\le\zeta\le1$ of Gevrey order two with fixed rescaled profile, equal to one up to $\rho d_*/2$
and zero from $\rho d_*$ onwards, invariant under the square and
time reflection. For $Q=(2\pi lT,\mathbf q)$ put
\begin{equation}\label{eq:bcut}
 b_Q=\frac{\zeta(Q)}{\sqrt{\mathcal V}}\sum_k
 \overline{F_Q(k)}\psi^-_{Q-k,\downarrow}\psi^-_{k,\uparrow}.
\end{equation}
In $\bar b_Q$ conjugate the coefficient and reverse the field order.
We use $\bar b b=\sum_Q\bar b_Q b_Q$. The interaction
$\Lambda_h+g\bar b b$ is of order $g^2$ on the inner band and
on the far spatial tests. In the transition of $\zeta^2$ it can
still be of order $g$. Derivatives of the mask are paid in units
$d_*$, even though the form itself varies on scale $d_J$.

\needspace{7\baselineskip}

\subsection{The Hubbard--Stratonovich transformation}\label{loc:5.2}

For a standard proper complex Gaussian $X$ the measure is
$\pi^{-1}\e^{-|X|^2}\dd\Re X\,\dd\Im X$. The moment of $X^j\bar X^k$
is $\delta_{jk}j!$ by polar integration. Since a pair is even, it
commutes with all other pairs. Thus
\[
 \mathbb E\exp\{\sqrt g\,(\bar X b+\bar b X)\}
 =\sum_{j\ge0}\frac{g^j}{j!}(\bar b b)^j=\e^{g\bar b b}.
\]
Define the following finite Grassmann integral with independent
commuting arguments $u^\pm$,
\begin{equation}\label{eq:ferm}
 \mathfrak F_M(u;\eta)=\mathbb E_{c_h/D_{h-1}}
 \exp\{-V_h-A_h(\eta)-g\bar b b+u^+ b+\bar b u^-\}.
\end{equation}
The same letter $u$ with a sign denotes the external field, while
$u(\theta)$ in \eqref{eq:form} denotes the angular mode. Applying
the preceding identity to every $Q$ gives
\[
 Z_M(\eta)=Z_{<h}\mathbb E\,\mathfrak F_M
          ((\sqrt g\,\bar X,\sqrt g\,X);\eta).
\]
Only a finite symmetric frequency interval is needed. We include
all spatial momenta and sufficiently many frequencies to contain
the support of the outer cutoff used below. The equality so far
requires no bound on $\mathfrak F_M$ away from the origin.

\needspace{7\baselineskip}

\subsection{The residual fermionic interaction}\label{loc:5.3}\label{app:c1}

We now use \eqref{eq:sj}--\eqref{eq:rec} starting with the quadratic
$n_h$, the modified quartic $\Lambda_h+g\bar b b$ and the same $R_h$.
In particular the remaining numerical lines are computed with
this interaction. Denote by $Y_i$ the coefficient in the exponent with two fermion
fields and one external pair field, and by $K_{s;i}$ the scalar
coefficient with $s$ external fields in the negative logarithm.
Use the superscript $\mathrm G$ for the corresponding contractions
with the same numerical lines and only the bare pair insertions.

\begin{estimate}\label{est:residual}
On $h\le j<n_{\mathrm{end}}$ the modified quartic stays bounded by $Cg$
in six moments and changes from its entry value by $O(g^2)$ in
joint variation on the later tests. With $A_j$ its sector array,
\begin{align}
 \sqrt{d_j}|A_j|_1&\le C(g^2+g d_j/d_*),\label{eq:resrow}\\
 |Y_i-Y_h|_1&\le Cg,\qquad
 \|[K_s-K_s^{\mathrm{G}}]_{j+1}-[K_s-K_s^{\mathrm{G}}]_j\|_{d_j,6}
       \le C^s g d_j^{2-s},\qquad s\ge2 .\nonumber
\end{align}
The row norm for $Y_i$ uses one prescribed sector and six moments
at $d_i$. All bounds hold also on the grids of \eqref{eq:grid}.
\end{estimate}

The argument below uses Section~\ref{loc:3.5} to resolve the transfer through the
two lines before summing the sectors. The second term of
\eqref{eq:resrow} is the cost of the transition left in
Proposition~\ref{prop:subtract}. Its sum is at most $4g/3$, and
$(n_{\mathrm{end}}-h)g^2=O(g)$. If we had used the uniform bound $Cg$
throughout, the sum would have been of order one. In particular
the estimate used here concerns the modified theory all the way
to its last scale.

The subtraction of Section~\ref{loc:5.1} is effective at small
total momentum. The transition region of the cutoff requires a
different argument. We will first sum its effect on a pair with
one incident electron prescribed. This suffices for absolute
convergence. To determine the quadratic coefficient we shall then
keep the sign of the paths with two exterior pairs.

\paragraph{The estimate with one prescribed electron.}
In the estimates on the residual interval $n=n_{\mathrm{end}}$ and $S=MT$.
Write $H_{p,s;l}$
for the part of the negative logarithm of fermionic degree $p$
and pair degree $s$ at input $l$. Thus $H_{0,s;l}=K_{s;l}$
for $s\ge4$. For estimates by scale use the line widths also
at the last output, where $d_n\asymp T$.

At the pairing cut put $h=h_{\mathrm{e}}$, $d=d_h=d_*$ and
$R_*=d_J^{1/8}$. Here $g=g_h$ and $s_j$ denotes the
numerical line. With the unmarked quadratic absorbed
as in Lemma~\ref{lem:buildline}, the prefix ending just
before $l$ has integrated the lines with sum
$C'_l=\sum_{h\le j<l}s_j$. Keep both signs of the
original coupling $Y^0=Y_h$, including $\zeta$. For
the marked coefficients of the running action use
$H_{2,1;l}=-Y_l$ and $H_{0,2;l}=-\Pi_l$, with the
bare Gaussian cost excluded. The superscript $\mathrm G$ uses only
$Y^0$ and $C'_l$, subtracting the vacuum at zero marks.
The prescribed lines are identical in both calculations.

\begin{proposition}\label{prop:pairgain}
Use the hypotheses of Proposition~\ref{prop:entryboxes}
and its forms with the fixed smooth rescaled mask
$\zeta$ as above. Use the ordered ultraviolet
prescription of Proposition~\ref{prop:uv}.
For the torus conclusions impose the volume
conditions of Proposition~\ref{prop:lift}. Put a
provisional bound $Ag$ on the modified quartic
in the six-moment norm, for fixed large $A$.

Then the bulk quartic bound propagates with that same
$A$. On the later ordinary boxes, in bulk and on the
same grids, the change from the modified quartic at
entry and the full residual quartic on $|Q|\le\rho d/2$ cost
$O(g^2)$ in joint unweighted variation. In the
six-moment row with one prescribed sector, and in
anchored six-moment variation for the scalar, one has
\begin{align}
  \|Y_l-Y^0\|_{d_l,1}&\le Cg,\nonumber\\
  \|H_{2,s;l}-H_{2,s;l}^{\mathrm{G}}\|_{d_l,1}
                &\le C^s g d_l^{1-s} &&(s\ge2),\label{eq:pairgain}\\
  |E_{s;j+1}-E_{s;j}|_{d_j,6}
                &\le C^s g d_j^{2-s} &&(s\ge2),\nonumber
\end{align}
where $E_{s;j}=H_{0,s;j}-H^{\mathrm{G}}_{0,s;j}$,
$h\le j<n_{\mathrm{end}}$ and $h\le l\le n_{\mathrm{end}}$. In the first two
lines the last index counts prescribed labels.
\end{proposition}
\begin{proof}
\emph{The quartic carried from the cut.}
Work first in bulk at $\lambda=0$. We have
$g\asymp v_h\asymp\sqrt U$.
Proposition~\ref{prop:entryboxes} controls the
preceding interval, and the forms in
\eqref{eq:form} have the required six moments.
By the fixed window $n_{\mathrm{end}}-h=O(g^{-1})$ and $d\le PT$,
where $\ell_T=\log(1/T)$ and $P=\exp(C\ell_T^{1/4})$.
We allow $C$ in this notation to increase.
At entry the added $g\bar b b$ cancels the separated
term on $|Q|\le\rho d/2$ since $\zeta=1$. It vanishes
on the support of the far cutoff $\chi$ of
Proposition~\ref{prop:subtract}, zero for spatial totals below $R_*$ and
one above $2R_*$. Both entry estimates cost $C g^2$.
Put $t=d_j$ for $h\le j<n_{\mathrm{end}}$. Write $V_j$ for the current residual quartic,
with $V_h$ including the addition. Resolve its
conserved pair total by Gevrey-two masks
$\xi_0+\xi_1+\xi_2=1$. Take $\xi_0$ supported on
$|Q|\le\rho d/4$, one up to $\rho d/8$, and
$\xi_2$ supported on $|\bQ|\ge2R_*$, one from
$3R_*$, with $R_*=d_J^{1/8}$. Their six-moment
costs in units $t$ are bounded by rescaling
and the linear routing of the total. Keep the
contact in a complementary mask. On every list,
first with $\lambda=0$,
\begin{equation}\label{eq:sharptests}
 \|V_j-V_h\|_{t,6;\lambda}
 +\|\xi_0 V_j\|_{t,6;\lambda}
 +\|\xi_2 V_j\|_{t,6;\lambda}\le Cg^2 .
\end{equation}
We first prove this for $j=h$. Spin exchange
preserves the total. In the product rule for the
transfer and all four slot masks,
all terms with $a\ge1$ physical derivatives on
the original vertex, through order six, cost at most
\[
 CU^2 t^a+Cg^2\sum_{i<h}(t/d_i)^a\le C'g^2 .
\]
The bare constant drops out, the ultraviolet
remainder starts at order two, and so does each
active quartic increment in \eqref{eq:sector}.
On the inner support the added term costs
$Cg(t/d_J)^a=O(g^2)$ by \eqref{eq:form},
since $d/d_J=o(g)$. Its transfer mask is constant
on the frequency stencils by $T/d=o(1)$.
On the far support the addition vanishes.
If only masks are differentiated, use the value
bound on the enlarged tests. The inner stencil
stays within $\rho d/2$, and the far spatial
cutoff is flat up to $2R_*$ and unaffected by
frequency shifts. Use three independent momenta.
A time difference divided by the mesh step $\Delta'$
has multiplier of modulus
$2|\sin(\Delta' x/2)|/\Delta'\asymp |x|$
on shortest representatives. Thus pure sixth
differences in time and derivatives in space,
together with the value bound, recover all six
moments of the same inverse in relative coordinates.
The dependent slot stays masked throughout.

At each $j$ restrict the three cut representatives
by nesting. Count the lists meeting the middle
support at this finer resolution. Write $w=\sqrt t$. At one prescribed slot
there are $O(1/w)$ lists in all by
Estimate~\ref{est:sector}. The middle requires only
\begin{equation}\label{eq:thinlists}
                 C(t/d+R_*+w)/w .
\end{equation}
Indeed when $t/d$ is small enough, $|Q_0|\le Ct$
forces $cd\le|\bQ|\le3R_*$. Each slot and the
reflection of its partner lie in the $Ct$ tube of
the fixed curve, separated by $\bQ$ up to sign.
There is no reciprocal translate. Taylor expansion
of signed distance gives for either projected normal
\[
 |N\cdot\bQ|/|\bQ|\le C(t/|\bQ|+|\bQ|).
\]
In two dimensions all centre normals must therefore
lie within $Z=C(t/d+R_*+w)$ of the prescribed
one up to sign. This restriction survives the union
over possible directions of $\bQ$.

For small $Z$ repeat the refinement count of
Estimate~\ref{est:sector} with $p=4$ and largest
absolute free tangent sine at most $2Z$.
Below $Cw$ the first free arc costs $O(1+Z/w)$
and determines the other two up to bounded choices.
On a band $z\gg w$ the odd multiple argument there
puts the third free arc within $Cz$ of the prescribed
direction up to sign. It costs $O(z/w)$. The other
two have bounded multiplicity by the rectangle
of sides $Cw,Czw$ and Jacobian at least $cz$.
Summing the bands gives \eqref{eq:thinlists}.
For larger $Z$ or $t/d$ the full count suffices.
Set a middle entry to zero if its test misses
the support. Each remaining entry costs $Cg$.
Since $R_*+\sqrt d=o(g)$, adding the two extreme
parts bounds the array $E_j$ of the cut value
restricted directly to $j$,
\begin{equation}\label{eq:cutrows}
 \sqrt t\,|E_j|_1\le C_0\omega_j,\qquad
 |E_j|_3\le C_0g,\qquad
 \omega_j=g^2+g4^{h-j}.
\end{equation}
Three prescribed labels leave boundedly many choices
by conservation. The estimates use the same extensions
for both rows. In particular the middle restriction
is made at the width of use.

\paragraph{Summing the increments at their production widths.}
At input $j$ use the array $A_j$ obtained by adding
to $E_j$ the bounds for active quartic increments
at $h\le i<j$, each restricted directly to $j$.
Write $P_j(F)=d_j^{-e(4,F)}|A_j|_F$ for $F=1,3$.
The change of resolution in Estimate~\ref{est:sector}
costs a single constant at four slots, since its
relative exponent is zero. No constant is iterated
along the identity carry.

Stop the ordered trees at current quartics of order
one and at higher inputs present at $h$ with their
orders from \eqref{eq:sector}. Freeze the lines
at their constructed values. Let $G$ sum the gaps
from production to use on the remaining tree edges
carrying at least six slots, starting at $h$ on a
higher input of order $b$ already there. Its cost
in normalized units is $(Cg)^b$ by the ordinary
prefix of Estimate~\ref{est:sector}.
A current quartic has the label of its use.
For these same edges let $m_e$ be the gap and $p_e$
the number of surviving fermion slots. Keep both
\[
           G=\sum_e m_e,\qquad G_{\mathrm{s}}=\sum_e p_e m_e .
\]
For an active output of degree $p=2,4$ at $i$ and
order $a$, let $A_{i,p}^{[a,G,G_{\mathrm{s}}]}$ be the
positive array with these indices. For $p\ge6$
take the entire input at $i$ and include the gap
to $i$ on the final edge, also on a direct carry
from $h$. For $F=1,3,5$ with $F\le p$ put
\[
 N_{i,p,F}^{[a]}(\theta,\lambda)=d_i^{-e(p,F)}
   \sum_{G,G_{\mathrm{s}}}4^{\theta G+\lambda G_{\mathrm{s}}}
                   |A_{i,p}^{[a,G,G_{\mathrm{s}}]}|_F .
\]
Here $\lambda$ prices slots, independently of any spatial
rate. A missing second argument means $\lambda=0$.
For $\theta,\lambda\ge0$, $\delta>0$ with
$\theta+10\lambda+\delta<1/2$ we will show
\begin{equation}\label{eq:birthtail}
 N_{i,p,F}^{[a]}(\theta,\lambda)
 \le (C_{\theta,\lambda,\delta}g)^a
       \big(4^{-\delta(i-h)}+g^{a-(F-1)/2}\big).
\end{equation}
Here $a\ge2$ except at $p=2$, and $p\le 2a+2$
since joining $k$ children consumes at least
$2(k-1)$ slots. We need only tests with live
outputs, never an extra quartic after exhaustion.

To prove this, assume $P_l(1),P_l(3)\le Ag$ through
$l<j$. The second row bounds every list, so
Lemma~\ref{lem:buildline} supplies the lines
through $j-1$ with \eqref{eq:fixedline}, including
the centered test with the addition at $h$.
Every edge between active nodes carries $r\ge6$ slots since
quadratics have been absorbed and quartics stopped.
Per unit gap its gain in base four has exponent
\[
 b_r=r/4-1-\one_{r\ge10}\ge1/2 .
\]
This follows from the actual refinement count in
Estimate~\ref{est:sector} before rounding to $r/20$.
For $c=\theta+\delta$ the minimum of $(b_r-c)/r$
over even $r\ge6$ is $(1/2-c)/10$. Indeed it is
increasing on each of the two pieces starting at
six and ten, with $b_6=b_{10}=1/2$. Choose $x$ in
the slot count with
\[
 \log_4(1+2x)<\tfrac12\big((1/2-c)/10-\lambda\big).
\]
Thus even with $4^{(\theta+\delta)G+\lambda G_{\mathrm{s}}}$
all gaps are summable at fixed root, at cost
$C_{\theta,\lambda,\delta}^a$
including the slot and order choices. The terminal
slot costs are paid once. A zero gap on an initial
or final edge has one choice and all internal jumps
between active nodes are strict. This includes a single
sextic at $h$ closing to four slots at $i$, with
gain $4^{-(i-h)/2}$ before the weights.

To close the trial bounds put $S_j=\sum_{h\le l<j}P_l(1)$.
For fixed $0<\delta<1/2$ the preceding count gives
\begin{equation}\label{eq:birthsum}
 \sum_{h\le i<j}N_{i,4,F}^{[a]}(0)
 \le (C_Ag)^a+(C_Ag)^{a-1}S_j .
\end{equation}
Indeed a higher terminal at $h$ forces $G\ge i-h$,
so retaining $4^{-\delta(i-h)}$ pays the root sum.
Otherwise all $a$ terminals are current quartics.
The orientation rule $\sum_\nu(F_\nu-1)=F-1$
leaves exactly $(F-1)/2$ terminals with three
prescriptions and all others with one. Select the
first singly prescribed terminal in tree order.
Given the tree, assigned slots and internal gaps,
its label $l$ fixes the root $i$. Sum its $P_l(1)$
and bound the others by $Ag$. For two quartics
joined directly at $i$ this gives $P_i(1)P_i(F)$.
The choice is independent of scales and sector values, and
the maximum over prescribed subsets at the root
costs at most their four choices. This proves
\eqref{eq:birthsum} at the production widths.

Sum over $a\ge2$ and use the direct restrictions.
For $F=1,3$ this gives
\[
 P_j(F)\le C_0
 \begin{cases}\omega_j&F=1,\\ g&F=3\end{cases}
           +C_A(g^2+gS_j).
\]
Since $S_h=0$, iteration gives
$S_j\le (1+C_Ag)^{j-h}(\tfrac43 C_0g+
(C_0+C_A)(j-h)g^2)\le C'_A g$.
Choose $A>2C_0$ and then $U$ small. Both bounds
improve, including the initial case, with
$P_j(1)\le C\omega_j$. The sum of new terms in
the three-prescription row is $O(g^2)$ even after
restriction. This proves the difference in
\eqref{eq:sharptests}. Multiplying it by the two
masks proves the other bounds there. On the full
inner plateau use the restricted estimate
Proposition~\ref{prop:subtract} directly for $V_h$.

Now restore $4^{\theta G+\lambda G_{\mathrm{s}}}$. A higher terminal at
$h$ gives the first term of \eqref{eq:birthtail}
as before. Otherwise each singly prescribed
terminal at $l$ costs at most $Cg(g+4^{h-l})$
in normalized units. There are $k=a-(F-1)/2$
such factors and $i-l\le G$ for each of them.
For $k\ge1$ their extra product is at most
\[
 2^k\big(g^k+\min(1,4^{h-i+G})^k\big)
 \le 2^k\big(g^k+4^{-\delta(i-h)}4^{\delta G}\big).
\]
For $k=0$ the empty product equals $1=g^k$ directly.
This occurs at $p=6,F=5,a=2$, when both quartics
can have three prescriptions. The reserved gap power
proves \eqref{eq:birthtail}. Indeed the bound on
each tree is uniform in the prescribed sector values
for a given subset. Sum it first within each pair
of gap indices, then over these disjoint classes.
Maximizing also over subsets costs at most
$\binom pF\le2^{2a+2}$ once at the output.
For instance $\delta=1/3$ permits $\lambda=1/240$
even with $\theta=1/12$.
In particular the sum from $i=r$ through $j-1$,
$h\le r\le j$, costs at most
$(C_{\theta,\lambda,\delta}'g)^a
(4^{-\delta(r-h)}+(j-r)g^k)$.
At $p=2,a=1$ the only contraction is a current
quartic closed at $i$, giving $C\omega_i$ without
any gap. At all orders together this gives
$\|n_{i+1}\|_{d_i,6}\le C d_i\omega_i$
on the output tests. The centered estimates in
\eqref{eq:fixedline} remain necessary for the geometry.

\paragraph{The same induction on the grid.}
Apply the ordinary part of Proposition~\ref{prop:lift}
to the constructed bulk prefix first.
On the grid write $\mathcal P_M$ for restriction and
$\mathcal E$ for the ordered opposite-spin test with momenta
$k,Q-k,Q-p,p$. On the inner plateau the grid coefficient is
\begin{equation}\label{eq:gridpair}
 \mathcal P_M\!\Bigl[\Gamma_h^Q(k,p)
             +gF_Q(k)\overline{F_Q(p)}\Bigr]
           +\mathcal E(\delta_M\Lambda_h).
\end{equation}
The form and the coupling have exactly their bulk values.
The test commutes with restriction and pushes the inverse
measure forward in all three arguments together. Thus after
the fixed spin extraction its error costs $C v^2 e_h$ by
Proposition~\ref{prop:lift}. On the far test multiply the
quartic error by $\mathcal P_M\chi$ at bounded cost. Since
$v^2=O(U)$ and $e_h=(T/d_h)^6 S^{-6}$, both gains persist.
At $h$ restoring the moments costs at most
$C(Md)^6$ since $\beta\le CM$. Thus the error
still fits $Cg^2$ with the two masks. Use the
restored lines and higher inputs at $h$, then
repeat the proof of \eqref{eq:birthtail} on the grid
starting from \eqref{eq:cutrows}. No estimate by order on a grid
\emph{difference} is needed. In both settings
$\Omega_i=\sum_{h\le l<i}\omega_l\le Cg$
before estimating any returned pair.

\paragraph{The intervals of a returned pair.}
Resolve the recursion of Estimate~\ref{est:sector}
from $Y^0$ to its use at $i$. Record a return by the
interval $[l,j]$ from first use of its input to the
last contraction producing its output. Work with the
positive arrays on the original tests. For any fixed
$0<\eta<1/2$ and $\eta'=(\eta+1/2)/2$ we have
\begin{equation}\label{eq:returninterval}
  |B^+_{ijl}D|_{1,i}\le
    C_\eta\omega_l\,4^{-\eta'(j-l)}|D|_{1,l}.
\end{equation}
The superscript sums the positive bounds at all
ordinary orders within this return. The proof works
also with the spatial weight once the lines, terminals
and preceding quartic row have that weight.

Indeed along this branch every intermediate list has
$s=F=1$ and $p\ge4$. For $p=4$ the last free label
saves half a power as in Estimate~\ref{est:sector}.
For $p\ge6$ the unrestricted gain has exponent
$p/4-1$. Thus the cost per unit gap is at most
$4^{-p/12}$, and at most $4^{-1/2}$ at four slots.
In the unused-slot estimate there choose
$\log_4(1+2x)<\min(1/40,(1/2-\eta')/12)$.
After extracting $4^{-\eta'}$ per unit of these gaps
the remaining geometric sums still converge uniformly
in $p$. Other branches use the original estimates.
This gives \eqref{eq:returninterval} at orders two
and above since their sum costs $C_\eta g^2$.

At order one the only ordinary terminal is a current
quartic. It joins the pair at $l$, since an earlier
self-contraction would give a scalar or an absorbed
quadratic. Orienting the tree for one prescription
uses one fixed sector on each factor, possibly on
the joining line. The quartic thus costs
$C\omega_l d_l^{-1/2}$. For $j=l$ one tree line and
one minor pair give $C d_l^{1/2}$ together. Otherwise
the tree line leaves four slots at cost
$C\omega_l d_l^{-3/2}|D|_{1,l}$. They jump directly
to $j$ with gain $(d_j/d_l)^{1/2}$ relative to
$d_j^{-3/2}$, cancelled in dimension by the last
minor pair. The two output slots have bounded partner
multiplicity at $i$ since $d\ll\sqrt T$. This proves
\eqref{eq:returninterval} for either prescribed slot
on one and the same array.

For a history $\mathfrak h$ let $q$ count its intervals
and $D(\mathfrak h)=\sum(j-l)$. Give the left endpoints
arbitrary weights $u_l\ge1$ and set
$\Omega_i(u)=\sum_{h\le l<i}u_l\omega_l$. Then
\begin{equation}\label{eq:pairhistory}
 \sum_{|\mathfrak h|=q}4^{\eta D(\mathfrak h)}
 \Big(\prod_{[l,j]\in\mathfrak h}u_l\Big)
       |Y_i(\mathfrak h)|_1
 \le C_\eta\frac{(C_\eta\Omega_i(u))^q}{q!}.
\end{equation}
Here the norm is of the positive array for that
history. Indeed $h\le l_1\le j_1<l_2\le j_2<\cdots
<l_q\le j_q<i$ because the input at $l$ includes
only contractions strictly before $l$. Sum each
gap with ratio $4^{\eta-\eta'}$ and bound the
elementary symmetric sum by the power divided by
$q!$. At $i=h$ only the bare term occurs. At $h+1$
one can add $[h,h]$, and at $h+2$ two returns
require $[h,h],[h+1,h+1]$. At unit endpoint weights
the sum for $q\ge1$ is $O(g)$, giving the first
bound of \eqref{eq:pairgain}. Throughout, the original
transfer mask $\zeta$ is kept once, with its zero
values on the entire product test. Conservation
preserves the transfer. Reapplying the mask at a
return would square it on the transition region.

\paragraph{Subtraction on the common array.}
Take $v\asymp g$ as in Estimate~\ref{est:sector}.
For $s\ge1$ open the histories in the complete
terminals of \eqref{eq:sector} at width $t=d_i$,
keeping their outer order $a$. Treat $Y_i$ itself
as one such terminal at $a=0$. Count $q,D$ over all
the histories. For a scalar use just the increment
at $i$ and $s\ge2$. Write $\mathcal A_{p,s}^{a,q}$
for the resulting positive array including the gap
and endpoint weights of \eqref{eq:pairhistory}, and
$\chi_p=e(p,1)$ for $p\ge2$, $\chi_0=2$.
With the anchored scalar norm for $p=0$,
\begin{equation}\label{eq:returnarray}
  |\mathcal A_{p,s}^{a,q}|_1
    \le (C_\eta v)^a C_\eta^s t^{\chi_p-s}
                       \frac{(C_\eta s\Omega_i(u))^q}{q!}.
\end{equation}
In fact each child uses one prescribed slot, also
after prescribing the minor index at a scalar.
Each terminal is used by $i$. Distributing $q$
among the $s$ ordered branches gives the multinomial
sum $s^q/q!$ of inverse factorials. A mandatory bare
slot can only reduce the sum. All remaining estimates
are those of Estimate~\ref{est:sector}.

Fix $\Omega_{n_{\mathrm{end}}}(u)\le C_*'g$ with $C_*'$ fixed
large enough to include unit weights. For any fixed
$H_1\ge1$ choose $z=c_{\mathrm{r}}/g\ge1$ with $c_{\mathrm{r}}$
small. For $b=0,1$ we get
\begin{equation}\label{eq:returnorders}
 \sum_{p,a,q:\,a+q\ge b}
     H_1^p t^{s-\chi_p} z^{a+q-b}
        |\mathcal A_{p,s}^{a,q}|_1\le C^s g^b .
\end{equation}
Indeed $p\le4a+2s$ makes the $a$ sum geometric and
the $q$ sum costs at most $\exp(C_\eta C_*' c_{\mathrm{r}}s)$.
For $b=1$ remove one power of $z$. The series are
absolute in these additional indices, with the same
array for either prescription in \eqref{eq:slotpair}.

At $a+q=0$ all vertices are bare pairs with the
actual ordinary covariances. The only connected
graphs are paths or cycles of bare pairs. By Wick
multilinearity their line assignments sum to the
convolution with $C'_l$, including all mixed products
of overlapping lines. To see the signs, set
\[
 \Psi=(\psi^-_\uparrow,\psi^+_\downarrow)^t,\quad
 \bar\Psi=(\psi^+_\uparrow,\psi^-_\downarrow),\quad
 \mathcal C'_l=\operatorname{\sysr{diag}}(C'_l,-(C'_l)^t).
\]
The minus comes from interchanging two fields.
Define the off-diagonal matrix $\mathcal U$ by
$\bar\Psi\mathcal U\Psi=-u^+ b-\bar b u^-$. The open path is
$\mathcal U(I+\mathcal C'_l\mathcal U)^{-1}$ by geometric
expansion, and the closed sum is
$-\Tr\log(I+\mathcal C'_l\mathcal U)$ by the determinant identity.
Every spin variable occurs once, so there is no doubling factor.
Subtract successive prefixes for an increment.
The final open jump sums for $s\ge2$ by
Estimate~\ref{est:sector}. This proves the other
two bounds of \eqref{eq:pairgain}. At $s=2$ the
scalar error summed over all widths costs only
$O(g(n_{\mathrm{end}}-h))=O(1)$. Resolving the thermal mass
needs a separate estimate.
\end{proof}

\needspace{7\baselineskip}

\subsection{Integration of the remaining fermions}\label{loc:5.4}

We have estimates on the connected coefficients. To identify
them with derivatives of the logarithm of the electronic integral
we need to justify division by its value at zero. This also fixes
the scalar removed from each expectation.

\begin{lemma}\label{lem:nonzero}
$\mathfrak F_M(0;0)\ne0$. At the origin one can write
\begin{equation}\label{eq:act}
 p_\eta=\frac{\mathfrak F_M(u;\eta)}{\mathfrak F_M(0;0)},\qquad
 -\log(p_0)=-u^+\Pi_M u^-+\sum_{l\ge2}K_{2l; n_{\mathrm{end}}}(u).
\end{equation}
The quadratic is diagonal in $Q$ and each term of degree $2l$
has $l$ arguments of either sign.
\end{lemma}
\begin{proof}
Keep the numerical propagators and the current quartics fixed.
Multiply each such quartic by $z$ and the initial higher terminals
of degree $2l$ by $z^{l-1}$. Propagate the higher kernels between
successive terminals, evaluating the lower outputs at each step.
By \eqref{eq:sector} the series in this order converge for $|z|<2$
for small $U$, including the scalar with its one factor of
$\mathcal V$. At each step the exponential of the connected sum
agrees near zero with the finite Wick integral and hence throughout
the disk. At $z=1$ the higher terms are the actual ones by induction.
The absorbed determinants are nonzero by the bounds on the
denominators. This proves nonvanishing and justifies taking the
Taylor coefficients. Translation invariance and charge conservation
give the last assertions.
\end{proof}

This proof gives a logarithm near the origin. At a large external
field we shall use the polynomial $p_\eta$ itself. Dividing by
$p_0(u)$ at such a field would require an additional assertion
about its zeros.

\needspace{7\baselineskip}

\subsection{The quadratic kernel}\label{loc:5.5}\label{app:c2}

Including the original Gaussian density gives the inverse
$\mathcal M_M(Q)=g^{-1}-\Pi_M(Q)$ and $r_M=\mathcal M_M(0)$.
We omit $M$ for the bulk quantities. Conjugate reversal gives
$\mathcal M_M(-Q)=\overline{\mathcal M_M(Q)}$. In particular the
static symbol is real by spatial inversion.

\paragraph{The value at zero.}
For two external fields the sum of the errors in
Estimate~\ref{est:residual} is only $O(1)$. A contribution of
just this size comes from a pair with one line on either side of
the cut. Its multiplier in affine coordinates is
\[
 m_\times=\frac2{\log(4)}\int_0^\infty H(x)(1-H(x))\frac{\dd x}x .
\]
Indeed the two choices for the higher line give $2H(1-H)$, which
added to the lower pair $H^2$ gives $2H-H^2$. The full thermal
sum therefore uses the same profile as $c_H$ in \eqref{eq:window}.
We compute the constant since an error of order one here would
multiply the temperature by a finite factor.

Let $Z=Z_{J-1}(P_{J-1})$. At fixed angle in the affine variables
$(x,Z\omega)$ consider first a disk of radius $R d_h$. Integrating
in $x$ and pairing the two signs of the frequency gives, for
$L'=R d_h/(\pi ZT)\ge2$,
\begin{align*}
 ZT\sum_\omega\int_{x^2+Z^2\omega^2\le R^2d_h^2}
                   \frac{\dd x}{x^2+Z^2\omega^2}
 &=\frac4\pi\sum_{\substack{1\le k\le L'\\ k\ \mathrm{odd}}}
                         \frac{\arccos(k/L')}{k}\\
 &=\log(L')+\gamma_{\mathrm E}+O(1/L').
\end{align*}
Indeed twice the odd harmonic sum is
$\log(L')+\gamma_{\mathrm E}+\log(2)+O(1/L')$. On writing
$\arccos t=\pi/2-\arcsin t$, the second sum is the Riemann sum
of $(2/\pi)\int_0^1\arcsin(t)\dd t/t$ with error $O(1/L')$,
since $\arcsin(t)/t$ has bounded variation. With $t=\sin x$
and integration by parts this integral equals
$-(2/\pi)\int_0^{\pi/2}\log(\sin x)\,\dd x=\log(2)$, by symmetry
and the double-angle formula. Average the disks with density
$-(2H-H^2)'(R)$ and divide by $\log(4)$. The result is
\[
 \frac{\log(1/T)+c_H-\log(Z)}{\log(4)}-h+O(T/d_h).
\]
Removing the crossing contribution $m_\times$ leaves the multiplier
for a pair whose two fermions are still present at the cut.

Write $\ell_T=\log(1/T)$ and let $E$ act by multiplication by
$(c_H-\log(Z))/\log(4)$. We denote the total pair weight from $J$ by
$A$, the part used up to and across the cut by $a_0$, and the
remaining part just computed by $L$. The regular interaction $D$
in \eqref{eq:long} evolves under these weights by the same fraction
as in Section~\ref{loc:4.3}. More explicitly,
\begin{align*}
 A&=(\ell_T/\log(4)-J)I+E,& a_0&=h-J+m_\times,\qquad L=A-a_0I,\\
 B_a&=D(I+a_0D)^{-1},& B&=D(I+AD)^{-1},\\
 y&=(g^{-1}-m_\times)^{-1},&
 \mathcal F&=B_a+(g-y)\Pi .
\end{align*}
We denote an error bounded by $C_pU^p$ for each fixed $p$ by
$\mathfrak e$. We shall prove the following two identities by
retaining the signs of the paths which cross the cut.
\begin{equation}\label{eq:across}
 \Pi(0)_{\mathrm{pair}}=u^*L(I+\mathcal F L)^{-1}u+\mathfrak e,\qquad
 V_0=(I+\mathcal F L)^{-1}u .
\end{equation}
Here $\Pi(0)_{\mathrm{pair}}$ denotes the bulk value of $\Pi_M(0)$,
to distinguish it from the projection $\Pi=uu^*$. The column $V_0$
is the terminal pair insertion to the same precision in $L^2(\nu_0)$,
after restriction to $K_\theta$ and multiplication by $\sqrt{B_U}$. The residual
eigenvalue $g-y$ appears because the crossing changes $-g$ into
$-g/(1-m_\times g)$ before the addition of $g\Pi$.

\paragraph{Paths with two external ends.}
Denote the current residual quartic $V_i$ by $\Lambda_i^{\mathrm r}$
from now on, reserving $V_i$ for a column. Write $\bQ=\mathbf q$
for the spatial part of $Q$. Let $\Pi_i$ denote the bubble at the indicated prefix, distinct
from the projection $\mathsf P=uu^*$. We now work in the bulk
with $|Y_U(T)|\le R$, using the unmodified angular data
\eqref{eq:long} at $h$ and the residual lines thereafter. Write
$P=P_{J-1}$. In particular $g(n-h)=O_R(1)$.

\paragraph{Which lines can cross the insertion?}
For $Q=(2\pi lT,Tz)$, $w=2\pi|l|+|z|\le K$ fixed in
thermal units, assign a link with labels $a\le b'$ the weight
\[
 s_{b'}(p)s_a(Q-p)+\one_{a<b'}s_a(p)s_{b'}(Q-p)
\]
integrated in frequency and radius at fixed up-spin angle,
with the polar measure divided by $B_U\dd\nu_0$ as in
Lemma~\ref{lem:signpath}. Use the original lines below
$h$ and the residual lines from $h$ onwards.
Denote by $M_i$ and $L_i$ the sums over
$a<h\le b'<i$ and $h\le a\le b'<i$, respectively.
They are multiplication operators. Let $G_i^{\mathrm{r}}(Q)$
denote the residual quartic on $(K_\theta,Q-K_\theta)$
on either side, with the angular factors $\sqrt{B_U}$.
Use one such factor for the column and row $Y_{i,c},Y_{i,r}$
of the two-leg return at the same arguments. At $i=h$
the column is $u+\mathfrak e$ by \eqref{eq:form},
since $\zeta=1$ here. In this notation the path sum of
the following calculation gives, with
$F_i^{\mathrm{r}}=\mathcal R_{M_i}(G_h)+g\mathsf P$,
\begin{equation}\label{eq:markedfraction}
 \mathbb X_i=
 \begin{pmatrix}G_i^{\mathrm{r}}(Q)&-gY_{i,c}\\
                -gY_{i,r}&-g^2\Pi_i(Q)\end{pmatrix}
 =\mathcal R_{\operatorname{\sysr{diag}}(L_i,0)}
 \begin{pmatrix}F_i^{\mathrm{r}}&-gu\\-gu^*&0\end{pmatrix}
 +\mathfrak e .
\end{equation}
The errors are in $\mathcal S$, $L^2(\nu_0)$ and absolute
value respectively. In particular with $V_i=(I+F_i^{\mathrm{r}}L_i)^{-1}u$
the column is $V_i+\mathfrak e$ and the bubble is
$u^*L_i V_i+\mathfrak e$. The old links are summed before
adding the compensating quartic. Reversing this order
would remove the leading correction.

\begin{proof}[Proof of \eqref{eq:markedfraction}]

Give each commuting end two permanent slots carrying its
charge and total, with no contractions on these slots.
For multilinear coefficients use distinct ends, since
even pairs commute. Assign a factor $g$ to each end.
Extract current quartics and the two-leg return at its
first use as in Estimate~\ref{est:sector}. The three
outputs of \eqref{eq:markedfraction} have degree four
including permanent slots. Every active component that
is used again has degree at least six. Indeed a quadratic
has been absorbed, a quartic or a single returned pair
would be a terminal, and a scalar cannot be joined again.

Fix $K$ and $w\le K$. A pair at the opening of width $b$
has partner angle within $C_K T$ of the opposite ray.
Use the ordinary radial and frequency intervals enlarged
by $C_K T$ to include the representative
$(K_\theta,Q-K_\theta)$ and the motion to it. This additive
margin fits at $h$ since $T/d=\mathfrak e$. Carry the same
addition to the older tests, using the ordinary geometric
margin for changes of angular centre. Only the last
$O_K(1)$ levels need a larger fixed relative enlargement.
Their ordinary increments cost $C_Kg^2$, and the increments
of $gY$ cost $C_Kg^2$, by the same sector count with these
tests. The enlargement can be taken on the output and
its ancestors before final localization, keeping the line
supports fixed. At each link the widths are comparable
within $c_K$ labels because the two absolute energies
differ by $O_K(T)+o(T)$ in the common frame, and the
widths are at least $cT$. Its absolute mass per angle
in angular units is at most $C_K$.

\paragraph{Reduction at a fixed accuracy.}
In an increment count each scaled pair as one terminal
in addition to the ordinary order. Orders above $k$ cost
$O_{k,K}(g^{k+1})$ in value and first differences at the
last width by \eqref{eq:sector} and the return map
there. For each desired accuracy choose $k$ first. Expand
individual Wick pairings only up to this order.
The decreasing-width tree of Lemma~\ref{lem:signpath}
gives the ratio $C_k d_j/B$ at last label $j$ and
widest width $B$, taking $B=1$ for an initial higher
terminal. The excess at each strict cut is unchanged
because the permanent slots count in the exposed degree.
Here $j\ge h$ and polynomially many assignments at fixed
order are allowed. Thus $B\ge\sqrt{d_j}$ costs $\mathfrak e$.

A cut of the tree keeps both permanent slots of a mark
together. Its formal relative variable cancels. A split
ordinary external pair contributes one variable with
coefficient $\pm1$ up to translation by $Q$. For the
diagonal test below take instead a creation and an
annihilation at the same momentum, so their signed total
is zero. Across a cut the number of uncancelled variables
is odd in both cases. If it exceeds one, fix at most
one exterior angle and integrate two of the remaining
angles as in Lemma~\ref{lem:signpath}, at tolerance
$C_{k,K}\sqrt{d_j}$. The resulting error is $\mathfrak e$
in the uniform row and column $L^2$ norms, the one-end
$L^2$ norm or the scalar, taking radial and frequency
suprema inside the angular norms. The bounded translate
in thermal units does not affect the area estimate.
An ordinary self-contraction at label $s$ gains
$C(1+n)^C d_s$ against its absolute chord cost
by the centered bounds in Lemmas~\ref{lem:valcut}
and \ref{lem:buildline} with the clock bound, summing
its partitions first.
A mark has two real slots of the same charge.
These discarded terms have the same accuracy for a
half-power change of one exterior pair by interpolation
with the ordinary first difference in last-width units.
The unrestricted fixed-order difference costs at most
a polynomial in the label count, routing on the tree
before any angular restriction. One can omit a support
restriction on a differentiated factor for this bound,
retaining its ordinary supremum bound.

\paragraph{Two orientations.}
For $m'$ four-slot terminals there are $m'-1$ chords
and two exterior variables, including a formal variable
for each permanent pair. In the remaining terms each
line carries just one variable up to orientation and
a constant shift. The incidence graph of terminals
and variables is connected. Each incidence uses at least
two slots by conservation of the formal variable, so
$2m'+1$ nodes have at most $2m'$ edges. Equality forces
a tree with degree two at every terminal. A chord leaf
would close at one terminal. Thus the exterior variables
are its two leaves and the real cycles each have length
two. Starting from a Cooper end the two lines have equal
charge at each incidence and opposite spins, propagating
the same total throughout. Starting from a diagonal
end they have opposite charges at each incidence and
carry the same momentum on both lines. The latter case
needs only an absolute bound, with a bounded spin sum.

For either orientation the opening and completion labels
$a_e,b_e$ obey $0\le b_e-a_e\le c_K$. In a direct path,
meaning one with all proper returns already extracted,
the delay proof of Lemma~\ref{lem:signpath} applies verbatim
to the exposed degree $4+2q$ with $q$ unfinished links.
Thus $ \sum_e|b_{e+1}-b_e|\le4\sum_e(b_e-a_e)$ and all
openings lie within $D_k=(4k+1)c_K+2$ of the last label.
Each terminal is evaluated at its first incident opening.

Let $A_j$ bound the half-power changes of a real exterior
pair as in Lemma~\ref{lem:signpath}, with $L^2$ for a
single free end. Include the diagonal orientation at
zero total for both particle-hole pairs, allowing all
spin assignments. Only the terminal at that end varies
on a nonempty path. Integration of the other variables
against the absolute angular link bounds, using
Cauchy--Schwarz at the changed end, gives
\[
 A_{j+1}\le\tfrac12 A_j+C_{k,K}g
            \max_{j-D_k\le a\le j}A_a+
           C_{k,K}g^{k+1}+\mathfrak e .
\]
The unchanged term uses $d_{j+1}/d_j=1/4$.
For Cooper ends the unmodified estimates apply on the
old buffer of $D_k+c_K+2$ labels. A change of total by
$O_K(T)$ there costs $\mathfrak e$ also in this seminorm
by the second moment. At insertion the transfer mask
is one and motion on the form costs $C_Kgd/d_J$.
Thus the Cooper seminorm is $\mathfrak e$ to any prescribed
accuracy by choosing $k$ large. In the diagonal orientation
the seminorm can start at $O(g)$ including the jump.
Use the recurrence only from $h+D_k$ in this case.
The initial contribution at $j$ is at most
$C_{k,K}g\exp[-c(j-h-D_k)]$, by taking $c>0$ with
$\e^c/2+C_{k,K}g\e^{c(D_k+1)}<1$. Since
$n-h=g^{-1}+O_R(1)$, for $L_*=\lceil\log^2(2/U)\rceil$
this proves, on $n-L_*\le i\le n$,
\begin{equation}\label{eq:diagonalpair}
 \bigl\|\Lambda_i^{\mathrm{r}}(k,p,p,k)
       -\Lambda_i^{\mathrm{r}}(k,\pi p,\pi p,k)\bigr\|_{\mathcal S}
       =\mathfrak e,\qquad \pi p=(\pi T,P(\theta_p)).
\end{equation}
The suprema over ordinary displacements precede the
angular norms. This estimate uses no signed bound on
an integral with three lines.

\paragraph{The order of the two link sums.}
Project the internal Cooper pairs to the representative
at their up-spin angle. At each opening the displacement
has bounded length in that width. The preceding seminorm
bound allows the replacement with error $\mathfrak e$
in the integrated norms, telescoping along the path.
In the scalar case use the two $L^2$ ends. The signs in
\eqref{eq:markedfraction} follow by giving a marked
coupling $-gY$ in the action and each link one minus.
The reversed annihilation and creation pairs contract
with positive sign. The labelled order cancels each
cumulant factorial, with two distinct spin assignments
of the opening for a strict delay and one for a tie.
The scalar with two ends is therefore $-g^2\Pi_i$.

We justify the fractional sum even when $g\|L_i\|$
is close to one. Start the comparison at
$a_*=h-D_k-2c_K-4$ and omit openings before $a_*$.
Let $S$ sum all retained links completed before $h$,
with the specified total $Q$. At $a_*$ start the
unmarked comparison with $\mathcal R_{-S}(z'G_h)$,
using a complex variable $z'$ also on the entire
jump, including the two scaled ends. At $z'=1$ its
old values at labels $i\ge h-D_k$ agree with the
physical unmodified ones up to $\mathfrak e$.
Indeed all omitted openings have already closed,
so the backward fraction uses exactly the links with
completion in $[i,h)$. Their translation costs
$O_{k,K}(T/d)$ by the first moment and the annular
mass bound. Apply \eqref{eq:signpath} backwards over
this fixed interval.

In the formal path series at $i\ge h$ remove all links
opened at or after $h$. Each remaining crossing link
uses two old vertices because both are taken at their
first incident opening. Old paths completed before $h$
sum to $z'G_h$ by composition with $S$. Joining these by
crossing links gives $\mathcal R_{M_i}(z'G_h)$. Only
isolated vertices in the remaining list can supply
the compensating term or a new end. Rejoining in the
original order gives the right side of \eqref{eq:markedfraction}
with $G_h$ and the jump multiplied by $z'$.
No intermediate scalar is used in the rejoining.

For $|z'|\le2$, $\|M_i\|\le C_K$, $\|L_i\|\le C_K/g$,
and $\mathcal R_{M_i}(z'G_h)+z'g\mathsf P$ has
$\mathcal S$ norm $O_K(g^2)$ by \eqref{eq:signedframe}.
Thus the triangular inverses on the right are bounded
and all blocks cost $O_K(g)$ also on this disk.
The old comparison uses only a fixed number of labels.
At each step the difference of the formal sums is
the direct path series in these current comparison
entries. Indeed contract the maximal intervals completed
strictly before their neighbours open as in
Lemma~\ref{lem:signpath}. A vertex representing such an
interval uses exactly the history available at its
first opening, hence only old vertices when this opening
precedes $h$. Permanent ends remain at the outside and
the strict rule retains ties. Conversely expanding those
vertices restores the original path uniquely.

At fixed last label the number of direct assignments
of $q$ links is at most $C_K^q$. Choose one maximal
completion, then the signed successive differences
with sum of absolute values at most $4c_K q$, and the
$q$ delays. The count follows by distributing at most
$4c_K q$ units into $q$ positions and choosing signs.
Hence the direct series converges on the disk for small
$U$, so its formal identity holds at one. Both direct
tails beyond $k$ vertices are $O_{k,K}(g^{k+1})$, using
the ordered bound on the physical side. Up to that
order the initial omission affects no direct increment
at $j\ge h$. The Lipschitz constant of the retained
increment in the previous entries is bounded by
$\sum_{q\ge1}(q+1)(C_Kg)^q=O_K(g)$, since the link
weights are the very same numerical lines.
Thus the maximum difference grows by at most
$\exp[C_Kg(n-h)]$ on summing the errors. Increase $k$
to pay for $n-h$ and the divisions by $g,g^2$. This
proves \eqref{eq:markedfraction}.

\end{proof}
\paragraph{Evaluation at zero.}
For the angular integration use the affine comparison
\eqref{eq:affinecost} proved below from \eqref{eq:pairgain}
alone. Recall $A,L,y$ from Section~\ref{sec:pairs} and write
$F=\mathcal F$ only in this calculation.

\emph{The overlap.}
In the coordinates of \eqref{eq:affinecost} set
\[
 \mathcal I_\theta[f]=\frac{ZT}{\log(4)}\sum_\omega
                      \int_{\R} f(x,Z\omega)\dd x .
\]
The error in that comparison is $\mathfrak e$
even after multiplication by any fixed power of $d/T$,
also per angle without the forms. On an overlap crossing
$h$ only boundedly many labels occur by shell exclusion.
The same comparison applies back to $h-O_K(1)$.
At zero transfer, writing $H_t=H(|X|/t)$ and $t=d_i$,
\[
 M_i=\mathcal I_\theta[2(1-H_d)(H_d-H_t)/|X|^2]+\mathfrak e,
 \qquad L_i=\mathcal I_\theta[|f_d-f_t|^2]+\mathfrak e .
\]
For $i>h$ the two transition annuli are disjoint. The
first multiplier is $m_\times I+\mathfrak e$ by polar
integration at mesh error $O(T/d)$. The numerators add
to $(2H_d-H_d^2)-(2H_t-H_t^2)$. Thus the disk integral in Section~\ref{sec:pairs}
gives $L_i=(i-h-m_\times)I+O(T/t)+\mathfrak e$, using
a bounded error on the last fixed strip. At $n$ the
inner profile vanishes and $L_n=L+\mathfrak e$.

By \eqref{eq:signedframe} and $\mathcal R_C\mathcal R_{C'}
=\mathcal R_{C+C'}$, $F_i^{\mathrm{r}}=F+\mathfrak e$ for
$i>h$ at zero. Indeed $G_h=-g\mathsf P+
\mathcal R_{(h-J)I}(D)+\mathfrak e$ and $Du=0$.
Here $\|A\|\|D\|=O(U)$ and $\|F\|_{\mathcal S}=O(g^2)$,
so all inverses are bounded. For instance at $s=i-h>0$
write $A_s=1+(g-y)(s-m_\times)$. The scalar approximation
of $L_i$ gives
\[
 g^{-1}-\Pi_i(0)=\frac{y}{g}\frac{g^{-1}-s}{A_s}
                  +O(T/t)+\mathfrak e,\qquad
 Y_{i,c}(0)=u/A_s+O_2(g^2T/t)+\mathfrak e .
\]
The end gains $\|F\|$ on a change of $L_i$ by subtraction
of inverses. The row is the adjoint to this precision
since both multipliers at zero are real. At $h$ the bubble
vanishes, so the running mass is $n-i+O_R(1)$ throughout.

At the terminal index this proves \eqref{eq:across}.

\paragraph{The mass after the two contributions have been combined.}

\begin{proposition}\label{prop:mass}
Uniformly in \eqref{eq:window},
\[
 r=(1+2m_\times g)Y_U(T)+O_R(U),\qquad
 V_0=p_h(u-BEu),\quad p_h=1+m_\times g+O_R(U).
\]
\end{proposition}
\begin{proof}
The inverses exist since $\|AD\|=O(U)$ and
$\|\mathcal F L\|=O(g)$. We have
$(I+B_aL)^{-1}B_a=B$ and $Bu=u^*B=0$. Hence
$(I+B_aL)^{-1}u=u-BEu$. Put
$\ell=u^*(L-LBL)u$. A rank-one inversion gives
$p_h=[1+(g-y)\ell]^{-1}$ and
$\Pi(0)_{\mathrm{pair}}=p_h\ell+\mathfrak e$. Therefore
\[
 r=(y/g)p_h(y^{-1}-\ell)+\mathfrak e,\qquad
 y^{-1}-\ell=X_J-\ell_T/\log(4)-u^*Eu+u^*EBEu+\mathfrak e .
\]
The last equality uses $g^{-1}=X_J-h+\mathfrak e$, by
\eqref{eq:long}. Since $\log(Z)=O(U^2)$, the last quadratic
form costs $O(U^6)$ and $y^{-1}-\ell=Y_U+O(U^2)$.
Now $\ell=g^{-1}+O_R(1)$ and $y-g=m_\times gy$ give the result.
\end{proof}

\paragraph{Dependence on the total momentum.}
Write $Q=(2\pi lT,Tz)$, $\mathbf v=\nabla E_{J-1}(P_{J-1})$,
$s_\theta=\mathbf v\cdot z/(2\pi Z)$ and
\begin{equation}\label{eq:thermalseries}
 \mathfrak d_Q=\frac2{\log(4)}
 \sum_{\substack{p>0\\p\ {\mathrm{odd}}}}
 \biggl(\frac1p-\frac{p+|l|}{(p+|l|)^2+s_\theta^2}\biggr).
\end{equation}
The affine radial integral gives this series directly. For $l\ge0$
the poles $\ii Z\omega$ and $T\mathbf v\cdot z-\ii Z(\omega-2\pi lT)$
are on the same side for $0<\omega<2\pi lT$. The other frequencies
come in pairs $-\pi Tp,2\pi lT+\pi Tp$. Closing in the upper half
plane gives their summed integral
$2(p+l)/(ZT[(p+l)^2+s_\theta^2])$. The measure after the two end factors is
$ZT\,\dd x\,\dd\nu_0/\log(4)$ per frequency. Subtract the translated
bubble from the bubble at zero before summing. The ends of a symmetric truncation then cost
$O_l(1/p)$, and reversal gives the formula for $l<0$.

\begin{proposition}\label{prop:disp}
The real part of the inverse has its unique minimum at zero. On
$|Q|\le C_0d_*$, with $C_0$ fixed,
\begin{align}
 \Re(\mathcal M(Q)-r)&\asymp\log(1+|Q/T|^2),\nonumber\\
 |\Im\mathcal M(Q)|&\le Cg\,\mathbf{1}_{l\ne0}\log(1+|Q/T|^2).
 \label{eq:dispM}
\end{align}
The same bounds hold with the finite-volume subtraction $r_M$.
On the full grid use $\min(\log(1+|Q/T|^2),g^{-1})$ for the
real comparison. In the bulk the first nonstatic minima are at
$(\pm2\pi T,0)$ and their excess is $1+2m_\times g+O_R(U)$.
\end{proposition}
\begin{proof}
On bounded sets the last-scale translation on
page~\pageref{par:translation} replaces $L$ in
\eqref{eq:across} by $L_Q=L-\mathfrak d_Q$. Subtract the fractions
to obtain
\[
 \mathcal M(Q)-r=V_Q^*\mathfrak d_Q V_0+\mathfrak e,\qquad
 V_Q=(I+\mathcal F L_Q)^{-1}u .
\]
The comparison holds through two spatial derivatives. In fact the
fourth derivatives in $z$ cost $C\sum_j(T/d_j)^4\le C$ by the
increment bounds. A centred second difference of step $U^k$ has
error $O(U^{2k})+U^{-2k}\mathfrak e$. Choose $k$ after the desired
accuracy. The two columns differ from $u$ by $O(g)$ on compact
sets. At $l=0$ the series starts with a strictly positive multiple
of $s_\theta^2$. Square symmetry makes the averaged Hessian a
positive scalar matrix. At $|l|=1,z=0$ the alternating harmonic
sum gives one, and the Hessian is again positive. For $|l|\ge2$
each summand at $z=0$ increases with $|l|$. On a compact annulus
the first term gives a uniform increase after angular averaging
since the second moment of $\mathbf v\cdot z$ is bounded below
by $c|z|^2$. Spatial inversion fixes the stationary point at zero.
At $|l|=1,z=0$ the change in the column is $O(g^2)$ by subtraction
of inverses. Thus the excess is $p_h^2+O_R(U)$.

For large $w=|Q|/T$, splitting the series at $1+|l|+|s_\theta|$
gives $u^*\mathfrak d_Q u=\log(1+w)/\log(4)+O(1)$.
The tail is bounded by the sum of $C(|l|/p^2+s_\theta^2/p^3)$.
The logarithm of the absolute normal projection onto any unit
direction is uniformly integrable by curvature and boundedness
of $u$. For $Tw\le c_1 d_*$ with $c_1$ inside the plateau the translation of the upper cutoff
costs $CTw/d_*$, and the error of the interacting increments
costs $Cg\sum_{j\ge h}^{n_{\mathrm{end}}-1}\min(1,Tw/d_j)$.
Both are $O(g\log(1+w))$ for $w\ge1$ there. For $Tw\gtrsim d_*$
the translated integral is bounded by the overlap estimate of
the same paragraph on page~\pageref{par:translation},
while $\log(d_*/T)\asymp g^{-1}$. This proves the
bulk comparison, with the imaginary part estimated by the same
errors. On the grid the subtracted symbols differ by $O((MT)^{-6})$
by \eqref{eq:grid}, smaller than the square of the first nonzero
thermal momentum. Outside the mask $\mathcal M_M=g^{-1}$ exactly.
\end{proof}

\subsubsection{Translation of the two-particle kernel}

We need a bound on the dispersion at every intermediate scale
because the projection in Section~\ref{loc:7.1} is made at
a different radius $\delta d_j$ at each step down to the fixed
stopping width $K_sT$. The small parameter in a translation
by $Q$ is $|Q|/d_i$, even when the translation is one Matsubara
step. We give first the estimates with this parameter, then
identify the coefficient of the uniform fourth power.

\paragraph{Translation at an intermediate scale.}

For the prefix ending just before $l$, let $\Pi_l$ denote
the quadratic in the logarithm with bare cost omitted.
Thus $\Pi_{n_{\mathrm{end}}}(Q)=\Pi(Q)_{\mathrm{pair}}$ in the bulk and $\Pi_{n_{\mathrm{end}}}=\Pi_M$
on the grid. The two contractions of bare pairs give
$\Pi_l^{\mathrm{cyc}}=\mathcal B(C'_l;\cdot)$ with
\[
 \mathcal B(C;Q)=\zeta(Q)^2\int C(p)\overline{C(p-Q)}
        \biggl(\frac{F^{\mathrm{ev}}(p)+F^{\mathrm{ev}}(p-Q)}2\biggr)^2\dd[p].
\]
Here $C(-p)=\overline{C(p)}$ and the measure is $T$
times the odd frequency sum with spatial measure $\dd^2\bp/(2\pi)^2$
or $M^{-2}\sum_{\bp}$. Replacing $C$ by $|C|$ defines
the absolute bubble.

\begin{proposition}\label{prop:thermalcost}
Use the bulk hypotheses of Proposition~\ref{prop:pairgain}
in the fixed window of \eqref{eq:window}, the electronic and cutoff
symmetries of Section~\ref{sec:pairs}, and the following ordinary estimates.
On the fixed curve use the normalized angular mode of
\eqref{eq:form}, with $B_U\asymp1$ and bounded
angular density. The entrance moment bound $O(U)$ in
the enlarged boxes, divided by $g_J\asymp U$, gives a
bounded form and first spatial and frequency differences
divided by their steps at most $C/d_J$. Indeed integrate
the remaining partner against the unit angular mode by
Cauchy--Schwarz. This also bounds the mode on the curve.
Use the affine estimates of Lemma~\ref{lem:buildline}
with the fixed entry density specified below.
Put $h=h_{\mathrm{e}}$, $t=d_i$ and
$\mathcal M_i=g^{-1}-\Pi_i$, $r_i=\mathcal M_i(0)$.
Denote by $b(i)/(2t^2)$ the coefficient of $|z|^4$
for a constant pair field in the action per spacetime
volume at this prefix. In particular
$b(n_{\mathrm{end}})=(d_{n_{\mathrm{end}}}/T)^2 b$. Let $\mathcal B_i^{\mathrm{aff}}$
be the signed correlation with the affine line and
frozen measure specified below. For fixed $C_0$ there is
a fixed $s_0$ such that for $h+s_0\le i\le n_{\mathrm{end}}$,
$|Q|\le C_0d_*$ and $v=|Q|/t$,
\begin{align}
 \Re(\mathcal M_i(Q)-r_i)
   &=\mathcal B_i^{\mathrm{aff}}(0)-\mathcal B_i^{\mathrm{aff}}(Q)
                           +O(g\log(1+v^2)),\nonumber\\
 \Re(\mathcal M_i(Q)-r_i)&\asymp\log(1+v^2),\qquad b(i)\asymp1,
                                      \label{eq:runninggap}\\
 |\Im\mathcal M_i(Q)|&\le Cg\,\one_{Q_0\ne0}\log(1+v).\nonumber
\end{align}
These estimates hold in the bulk and, with the grid
hypotheses below, on the same tori at every such $i$.
The real cost of the first frequency at zero spatial
momentum is of order $(T/t)^2$ for $t\gg T$.
A uniform lower bound at this frequency would fail
there. At the end put $\Lambda_T(Q)=\log(1+|Q/T|^2)$.
In bulk, still for $|Q|\le C_0d_*$,
\begin{align}
 \Re(\mathcal M(Q)-r)&\ge c_0\Lambda_T(Q),&
 |\Im\mathcal M(Q)|&\le Cg\,\one_{Q_0\ne0}\Lambda_T(Q),
                                                 \label{eq:thermalcost}\\
 \mathcal M(0,Tk)-r&=c|k|^2+O(|k|^4)\quad(|k|\le1),&
 b,c&\asymp 1 .\nonumber
\end{align}
With the grid inputs of Proposition~\ref{prop:lift}, for
$S_G\ge1$ the same comparison holds with $\mathcal M_M,r_M$
and the bulk $c$. In particular $b_M/b=1+O(S^{-6})$.
At $|r|\le r_0$ for small fixed $r_0$, $\Re H_Q>0$
and $|\bar H_Q/|H_Q|-1|\le Cg$ off the static plane.
\end{proposition}
\begin{proof}
\emph{Bulk comparison in value.}
First use only the bulk part of \eqref{eq:pairgain}.
Here $\log(d_*/T)=O(U^{-1/2})$, $d_*/d_J\le\e^{-c'/U}$
and $d_J^2/T\le T\e^{C/U}$ by the definitions of $J,h_{\mathrm{e}}$
and the clock window. These facts precede the choice of
the temperature within the window.

Use $X=(x,Z\omega)$ in radial energy, the Fermi velocity
$\mathbf v$ and frequency coefficient $Z$ in the frame
$J$ of Lemma~\ref{lem:buildline}. Both $|\mathbf v|$ and $Z$
are bounded above and separated from zero. Set
\[
 f_a(X)=H(|X|/a)/(x-\ii Z\omega),\qquad
 q_\theta=(\mathbf v\cdot\bQ,ZQ_0).
\]
Here $H$ is the nonincreasing ordinary profile. At a prefix
the affine line is $f_{d_*}-f_{d_i}$, reduced to $f_{d_*}$
at $n_{\mathrm{end}}$ by the final frequency margin
of Lemma~\ref{lem:buildline}. At $x=0$ the tangent is $P'$
and the derivative along the ray with respect to
$x=\mathbf v\cdot(\bp-P)$ has normal component $1/|\mathbf v|$.
The frozen area element is therefore $|P'|\dd x\dd\theta/|\mathbf v|$.
By \eqref{eq:form}, $G_Ju=-g_Ju$ gives
$F(K_\theta)=u(\theta)/\sqrt{B_U(\theta)}$.
Dividing the area element by $(2\pi)^2 B_U$ gives
$Z\dd\nu_0\dd x/\log(4)$. Thus the affine measure including both forms is
$|u(\theta)|^2\dd\nu_0(\theta)\,(ZT/\log(4))\sum_\omega\dd x$,
with angular mass one. Replacing $F$ on the curve by $F^{\mathrm{ev}}$
costs $O(T/d_J)$. The real $B_2$ mode and $B_U$ are invariant
under spatial inversion and the remaining frequency change
of $2\pi T$ uses one of the six moments in
Proposition~\ref{prop:entryboxes}. Keep $\zeta^2$ outside the correlation.
Use arguments $X,X-q_\theta$, conjugating the second value.

On the enlarged supports use the affine error
$C\mathcal H'd_J^2$ in either denominator including
the shifted energy, with $\mathcal H'\le C(1+n_{\mathrm{end}})^C$.
The reciprocal error in units $1/T$ and the profile error
are bounded by $C\mathcal H'd_J^2/T$ per label, by the
lower bound $c'T$ and the profile derivative.
The affine numerators telescope. The density and squared
form change by at most $C(\mathcal H'd_*+d_*/d_J)$.
The relevant frequency and radial area is $O(d_*^2)$.
Hence even after summing labels the error in value is
bounded by
\begin{equation}\label{eq:affinecost}
 C(1+n_{\mathrm{end}})^C(d_*/T)^C
 \big(\mathcal H'd_J^2/T+\mathcal H'd_*+d_*/d_J\big)=o(g).
\end{equation}
This holds also for absolute bubbles by the reverse triangle
inequality. The signed affine integral is real by the change
$X\mapsto q_\theta-X$, since the odd mesh is preserved and
the profile divided by the denominator is odd.

More explicitly, with $f^{[i]}=f_{d_*}-f_t$ and
$\mathcal I_\theta=(ZT/\log(4))\sum_\omega\int\dd x$,
\[
 \mathcal B_i^{\mathrm{aff}}(Q)=\zeta(Q)^2
 \int |u|^2\mathcal I_\theta
   \big[f^{[i]}(X)\overline{f^{[i]}(X-q_\theta)}\big]\dd\nu_0 .
\]
The explicit bound in \eqref{eq:affinecost}, called $\eta_U$,
is smaller than every power of $U$ even after multiplication
by any fixed power of $d_*/T$, by the scale separations
above. This is a value estimate. For $Q_0\ne0$ it
already gives $o(gv^2)$ when $v\le1$, because
$v\ge2\pi T/d_*$. For static arguments arbitrarily
close to zero use the following uniform comparison.

\paragraph{The static Hessian at the current width.}
On $|\bQ|\le2t$ the fourth spatial derivatives of the
actual free bubble in units of $t$ cost at most
$C\sum_{h\le j<i}(t/d_j)^4\le C$ by the scalar
increments of Estimate~\ref{est:sector} with only
the two bare pairs. For the affine bubble the profile
vanishes on a disk of radius $ct$ about the origin
before restriction to the odd mesh. Its derivatives
of order $a\le4$ are bounded by $C_a(t+|X|)^{-1-a}$.
The same is true with the lower profile removed at
$n_{\mathrm{end}}$ on this mesh. Here $d_{n_{\mathrm{end}}}\asymp T$ by the
last frequency test. The set $|X|\le A$ has measure
$O(A^2)$ for $A\ge t$, since $T\le Ct$. Summing
over the inner disk and successive doubled annuli
gives the derivative bound also for the affine
correlation. Increase $s_0$ so $2t$ lies on the
mask plateau. A centred second difference of step
$U$ in $\bQ/t$ in any unit direction therefore bounds
the difference of the two Hessians on $|\bQ|\le t$
by $C(U^2+U^{-2}\eta_U)=o(g)$. Static evenness
and integration twice give error $o(gv^2)$ in the
subtracted values for $v\le1$.

\paragraph{Size of the affine loss.}
Without the mask the difference at zero and $Q$
is half the integrated squared translation difference
of $f^{[i]}$. Translation preserves the mesh. The
masked loss is the convex combination of this loss
and the value at zero, with weights $\zeta^2$ and
$1-\zeta^2$. The value at zero is at most
$C(1+\log(d_*/t))$, which is $O(\log(1+v^2))$
whenever the mask differs from one. For the
unmasked upper bound use the first derivative
on annuli of radius $A\ge C\max(t,|Q|)$, with
cost $C(|Q|/A)^2$ each. Inside, for $v\le1$ the
smooth difference costs $C|Q|/t^2$ on area
$O(t^2)$. For $v>1$ integrate the two squares
separately up to radius $C'|Q|$ about their own
centres, at cost $C(1+\log(v))$.

On a set of angular mass bounded below,
$\mathbf v\cdot\bQ\le-c'|\bQ|$. Indeed the normal
directions in narrow strips about the perpendiculars
have mass $O(c')$ by curvature and the bounded
density. Use inversion on the complement, or all
angles if $\bQ=0$. On this set $|q_\theta|\ge c''|Q|$.
For $v\le L_0$ fixed use a rectangle with $x$ and
$|Z\omega|$ between $At$ and $2At$, with frequency
opposite in sign to $Q_0$ (either for $Q_0=0$).
Choose $A$ large so the odd mesh gives area at
least $c_A t^2$ and both lower cutoffs vanish.
Increasing $s_0$ puts both arguments inside the
upper plateau. Each absolute coordinate is
nondecreasing under subtraction of $q_\theta$,
and one grows by at least $c|Q|$. Thus the modulus
of the reciprocal decreases by at least
$c_{L_0}|Q|/t^2$.

For $v>L_0$ use disjoint annuli from $C_1t$ to
$c_1\min(|Q|,d_*)$, each with area comparable to
its squared radius by the same rectangle count.
The original modulus is $1/|X|$ and the translated
one is at most half of it for sufficiently small
$c_1$. Choose $L_0$ sufficiently large depending on
$C_0$ before fixing $s_0$. This gives at least
$c\log(1+v^2)$ in total, also for the value at zero
on its own. These lower bounds use only moduli.
In particular for the terminal absolute bubble
$F(Q)=\mathcal B(|C_f|;Q)$ with $C_f=C'_{n_{\mathrm{end}}}$,
\eqref{eq:affinecost} gives
\[
 F(0)-F(Q)\ge c'\Lambda_T(Q)
                  \qquad(T\le |Q|\le C_0d_*).
\]
Here the translated absolute affine correlation is
nonnegative, so applying the mask can only increase
the loss.

\paragraph{Subthermal displacements.}
For $0<|Q|<T$ we have $Q_0=0$. Wherever $\zeta(Q)=1$,
expanding the arithmetic square gives exactly, with
$A=|C_f|F^{\mathrm{ev}}$ and $\tau_Q f(p)=f(p-Q)$,
\begin{equation}\label{eq:smallshift}
 F(0)-F(Q)=\tfrac12\|(1-\tau_Q)A\|_2^2
   -\tfrac14\int |C_f(p)C_f(p-Q)|
           |F^{\mathrm{ev}}(p)-F^{\mathrm{ev}}(p-Q)|^2\dd[p].
\end{equation}
The line has squared norm $O(1/g)$ by bounded overlap and
area $O(t^2)$ at width $t$ with height $C/t$.
The negative correction is therefore at most
$Cg^{-1}|Q/d_J|^2=o(|Q/T|^2)$. Set $m_Q=\lceil T/|Q|\rceil$.
To justify the next step on a grid we must compare the absolute
bubbles as well. On the active band summing the individual lines
gives
\[
 \|C_f\|_\infty\le C/T,\quad
 \operatorname{\sysr{Lip}}_{\mathrm{sp}} C_f\le C/T^2,\quad
 \|\delta_M C_f\|_\infty\le C\sqrt U S^{-6}/T .
\]
The spatial Lipschitz bound is for the bulk extension, by the first
moment. Passing to the modulus preserves it. With the forms included
the product has Lipschitz constant $C/T^3$. The spatial squares
of side $2\pi/M$ meeting the tube have frequency-area measure
$O(d_*^2)$ even after enlargement by their diameters, since
$M^{-1}\ll T$. Substitution and quadrature therefore cost at most
$C(d_*/T)^2(\sqrt U S^{-6}+S^{-1})=o(1)$ in total.
This suffices at the resolved displacement, where the lower
bound is a positive constant. The same calculation applies with
the low denominator held fixed at the stop in Section~\ref{loc:7.4},
using the reciprocal estimate of Proposition~\ref{prop:lift}.
The mask is still one at $m_Q Q$. The preceding lower bound
there and \eqref{eq:smallshift} show that
$\|(1-\tau_{m_Q Q})A\|_2\ge c'$. Unitarity gives
$\|(1-\tau_Q)A\|_2\ge c'/m_Q$ by telescoping. This argument
also works on the original momentum grid, however large $M$.

\paragraph{Interaction and normalization.}
Conjugation followed by reversal sends each prefix at $Q$
to the one at $-Q$, since the ordinary lines have that
symmetry, the masks and forms are real and even and
the Wick signs are real. Spatial inversion then gives
static reality at each prefix, including on the grid.
After subtraction at zero, \eqref{eq:pairgain} bounds
the real interaction error by
$Cg\sum_{j=h}^{i-1}\min(1,|Q/d_j|^2)$ by evenness,
using the second moment also for frequency differences.
The imaginary error vanishes on the static plane
and otherwise uses the first power instead. Splitting
at $d_j=|Q|$ gives respectively $Cg\log(1+v^2)$ and
$Cg\log(1+v)$. Together with the free comparison
this proves the quadratic assertions of
\eqref{eq:runninggap}. At $i=n_{\mathrm{end}}$, $v\gtrsim1$ for
nonstatic frequencies. Each positive spatial order
$a\le6$ in thermal units costs at most
$C_a\sum_j(T/d_j)^a=O(1)$ by Estimate~\ref{est:sector}.
Square symmetry and evenness give \eqref{eq:thermalcost}
for the quadratic, with $c\ge c_0$ by the lower bound.

For constant $z$ the free factors are
$1+|z|^2|F^{\mathrm{ev}}(p)C'_i(p)|^2$, one per up momentum.
Their negative logarithm gives the fourth term with
factor $1/2$. By \eqref{eq:pairgain} and
$t^2\sum_{j=h}^{i-1}d_j^{-2}\le C$,
\begin{align*}
 b(i)&=t^2\int |F^{\mathrm{ev}}(p)C'_i(p)|^4\dd[p]+O(g)\\
     &=t^2\int\frac{|u|^4}{B_U}
          \mathcal I_\theta[|f^{[i]}|^4]\dd\nu_0+O(g).
\end{align*}
The second line costs at most another fixed power of
$d_*/T$ in \eqref{eq:affinecost}, using the pointwise
bound $C/T$ on the two extra lines. The area element
cancels just one of the two powers of $B_U$. Annuli
of radius $A\ge t$ cost $C(t/A)^2$ each, with a
bounded inner contribution. The rectangle above at
zero shift gives a positive lower bound by angular
normalization and Cauchy--Schwarz. This proves
$b(i)\asymp1$ and hence $b\asymp1$. For later use
at $n_{\mathrm{end}}$ the strip $\omega=\pi T$, $|x|\le T$ also
has $|C_f|\ge c'/T$ and mean squared form bounded
below, by the affine comparison on the plateau and
the $O(T/d_J)$ error of the form there.

\paragraph{One grid for all prefixes.}
Only now use $q_G\asymp T^{3/2}$ and thus
$S=MT\gtrsim T^{-1/2}$ for $S_G\ge1$.
Write $b_M(i)$ with the same $2t^2$ normalization.
Stop the scalar sum of Proposition~\ref{prop:lift}
at $i-1$. At $s=2,4$ the cost is bounded by
\[
 C^s\sum_{j=h}^{i-1}d_j^{2-s}(Md_j)^{-6}
   \le \frac{C^s d_{i-1}^{2-s}(Md_{i-1})^{-6}}{1-4^{-s-4}} .
\]
Thus on each allowed grid argument,
\begin{equation}\label{eq:prefixgrid}
 |\mathcal M_{i,M}(Q)-\mathcal M_i(Q)|
                      +|b_M(i)-b(i)|\le C(Mt)^{-6}.
\end{equation}
Time is unchanged by periodization. Subtraction
at zero costs at most twice the same error and
gives zero there. Else $v\ge c/(Mt)$ by the
grid spacing and $MT\gg1$. Hence for $v\le1$ the
subtracted error is at most $C(Mt)^{-4}v^2=o(gv^2)$
uniformly since $Mt\gtrsim S$. For $v\ge1$ the
original error is $o(g)$. Static reality is exact.
This proves \eqref{eq:runninggap} on the grid.
At $n_{\mathrm{end}}$ the error is $O(S^{-6})$, also $O(|k|^4)$
for nonzero static $k$ since $|k|\ge2\pi/S$.
In \eqref{eq:tilt} the static multiplier is
$\mathcal M_M-r_M+\mu_T$ where $\kappa=1$ and
$g^{-1}+\kappa^2(\mu_T-r_M)$ on the outer taper.
Off the static plane use $\mathcal M_M$ and the positive
minimum of $\Lambda_T$ there on the band. Take $C_0>2\rho$.
For $|Q|>\rho d_*$ both $\Pi_{\mathrm{pair}}$ and $\Pi_M$ vanish by
\eqref{eq:bcut}. In particular the phase and positivity
bounds extend to every transfer. On the full grid the
real lower bound in \eqref{eq:thermalcost} holds with
$\min(\Lambda_T(Q),g^{-1})$ in place of $\Lambda_T(Q)$,
reducing $c_0$ if needed. Indeed take a bosonic frequency
in $[\tfrac32\rho d_*,2\rho d_*]$ at spatial momentum
zero. Such a frequency exists for small $U$ since
$\log(d_*/T)\asymp g^{-1}$ by the cut prescription
in \eqref{eq:window} and $g\asymp\sqrt U$.
At this transfer the bound on the band gives
$g^{-1}-r_M\ge c/g$, and likewise in bulk. The same
subtracted symbol persists outside the band, whereas
$\Lambda_T(Q)$ diverges with $|Q_0|$ at fixed $U,T$.
\end{proof}

The same scalar increments give the remaining symbol
bounds used below. At two slots the zeroth variation
costs $C/g$ and the positive thermal moments are bounded
as above. At four slots the factor $T^2$ makes
$\sum_j C T^2d_j^{-2}$ sufficient through six moments,
including any fixed polarization. On restriction to the
static slice integrate time first. Proposition~\ref{prop:lift}
gives the unweighted grid errors $O(S^{-6})$ in these units.

\paragraph{Translation at the last scale.}\label{par:translation}
For $Q=(2\pi lT,Tz)$ write $w=2\pi|l|+|z|$ as above. In the
difference of the two affine products the upper cutoff may be
removed when $Tw<c_1d$. Indeed on the annulus of radius $a$
above a fixed fraction of $d$ the error after integration costs
$CTw/a$ by a first difference. The sum is $O(Tw/d)$. The
remaining integral is \eqref{eq:thermalseries}, evaluated in
Section~\ref{sec:pairs}. On a fixed compact set this error
and the change of the crossing annulus are $\mathfrak e$.
Consequently
\[
 M_n=m_\times I+\mathfrak e,\qquad
 L_n=L_Q+\mathfrak e,\qquad L_Q=L-\mathfrak d_Q .
\]
This proves the substitution in Proposition~\ref{prop:disp}
by \eqref{eq:markedfraction}. For the outer range $Tw\ge c_1 d$
one needs only an $O(1)$ bound for the translated affine product.
Two annuli $a\le a'$ cost $Ca/a'$ per angle. For $a'\ll Tw$
either their frequency supports miss one another or the allowed
angles have length $O(a'/(Tw))$ by transversality to the
direction of translation. Summing first in $a$ and then
in $a'\lesssim d$ gives the bound.

\needspace{7\baselineskip}

\subsection{The quartic interaction and higher-order terms}\label{loc:5.6}

We define $b$ by evaluating the fourth order part of the action on
a constant spacetime field $\Delta$. Its value per unit spacetime
volume is $b|\Delta|^4/(2T^2)$. Define $c$ by
$\mathcal M(0,Tz)-r=c|z|^2+O(|z|^4)$. Both coefficients involve
the same terminal insertion.

\begin{proposition}\label{prop:bc}
With $\zeta_{\mathrm{R}}$ the Riemann zeta function,
\begin{align}
 c&=\frac{7\zeta_{\mathrm{R}}(3)}{32\pi^2\log(4)}
       \int\frac{|V_0|^2|\mathbf v|^2}{Z^2}\dd\nu_0+\mathfrak e,
       \label{eq:c}\\
 b&=\frac{7\zeta_{\mathrm{R}}(3)}{8\pi^2\log(4)}
       \int\frac{|V_0|^4}{B_U Z^2}\dd\nu_0+\mathfrak e .
       \label{eq:b}
\end{align}
In particular $b,c\asymp1$.
\end{proposition}
\begin{proof}
At $l=0$ the coefficient of $s_\theta^2$ in
\eqref{eq:thermalseries} is $7\zeta_{\mathrm{R}}(3)/(4\log(4))$.
The change of $V_Q$ contributes only at fourth order since it
is proportional to the change of $L_Q$. Square symmetry replaces
$(\mathbf v\cdot z)^2$ by $|\mathbf v|^2|z|^2/2$ under the integral.
This gives \eqref{eq:c}. For the quartic we use the four-insertion
estimate proved below. After multiplication by $T^2$ the constant
field coefficient reduces, up to $\mathfrak e$, to the fermion loop
with four terminal factors $V_0/\sqrt{B_U}$. The sign and the factor
$1/2$ in the action are those of the second term of $-\log(1+y)$
with $y=|\Delta V_0|^2/[B_U(x^2+Z^2\omega^2)]$, where the energy coordinate is
$x=\mathbf v\cdot(\mathbf p-P_{J-1})$. Removing the upper cutoff
on the four central lines costs $O((T/d_{n_{\mathrm{end}}-2L_*})^2)
=\mathfrak e$ by summing $C(T/d_j)^2$ over the omitted annuli,
with $L_*=\lceil\log^2(2/U)\rceil$. One factor $B_U/\log(4)$ is restored by the measure.
The remaining integral is
\[
 T^2 ZT\sum_\omega\int_{\R}\frac{\dd x}{(x^2+Z^2\omega^2)^2}
 =T^2 ZT\sum_\omega\frac{\pi}{2|Z\omega|^3}
 =\frac{7\zeta_{\mathrm{R}}(3)}{8\pi^2 Z^2}.
\]
This proves \eqref{eq:b}. The column is uniformly bounded by
\eqref{eq:form} on the curve and Proposition~\ref{prop:mass},
and $\|V_0\|_0\ge |u^*V_0|=p_h$. The lower bounds now follow from
transversality and $\int |V_0|^4\dd\nu_0\ge\|V_0\|_0^4$.
\end{proof}

For the nonconstant fields we need estimates on kernels with all
their arguments. By \eqref{eq:sector} their anchored six-moment
norms at width $T$ are bounded by
\begin{equation}\label{eq:scalar}
 C(1+n_{\mathrm{end}}-h)\quad(s=2),\qquad C^sT^{2-s}\quad(s\ge4).
\end{equation}
Indeed sum $C^s d_j^{2-s}$ over the remaining shells. At two slots
each positive moment of order $r'$ gains $(T/d_j)^{r'}$ and hence
has bounded sum. For example subtracting the constant part of the
quartic costs at most $CT^{-2}\sum_i |Q_i|/T$ in value by one
moment. Proposition~\ref{prop:weighinput} and the image
estimate \eqref{eq:jointimages} in Section~\ref{loc:7.2} give
\eqref{eq:scalar} with the joint weight in \eqref{eq:variation}
at a common rate $\lambda>0$ with
$|\log(\lambda)|\le C(1+\ell_T)\log(2+\ell_T)$. The image errors
in \eqref{eq:grid} gain $\exp(-\lambda' M^{1/4})$ with a possibly
smaller rate of the same kind. The rate may depend on $U,T$.
The estimates are uniform in the number of sites.

\subsubsection{The four insertions at zero momentum}
Small errors in a single returned pair need not remain small in
a sum of paths of length $1/g$. We therefore retain the full
column in \eqref{eq:markedfraction}. We show that the part on
which four such columns meet can be computed on a much shorter
interval. Let $L_*=\lceil\log^2(2/U)\rceil$.

With $C_{\mathrm{strip}}=\sum_{n-2L_*\le j<n}s_j$ we prove
\begin{equation}\label{eq:fourarms}
 b=T^2\int |C_{\mathrm{strip}}(p)|^4\,
                \frac{|V_0(\theta_p)|^4}{B_U(\theta_p)^2}
                         \dd[p]+\mathfrak e .
\end{equation}
Label the two positive and two negative ends separately
and divide by $2!2!$. Work to prescribed accuracy $U^P$.
Before expanding any minors omit ordinary orders $a\ge k$
at cost $CT^2\sum_{j=h}^{n-1}d_j^{-2}\sum_{a\ge k}(Cg)^a
=O_k(g^k)$ by Estimate~\ref{est:sector}. The returned
two-leg pairs are terminals. This time the physical ends
carry no factor $g$.

\paragraph{Counting cycles.}
The final exposed degree is eight, including all permanent
slots. Every strictly intermediate active component has
at least six slots, since a component with two or more
ends needs two real legs to continue. With narrowest
and widest line widths $t,B'$ the decreasing-width tree
bound is therefore
\[
 \frac{\prod_{\mathrm{chords}} b_e}{\prod_{\mathrm{tree}} b_e}
       \le t^{-2}\frac{t}{B'} .
\]
Here $b_e$ is the width of edge $e$. As in
Lemma~\ref{lem:signpath}, a higher initial vertex sets
$B'=1$ with its excess counted from width one. The final
degree costs two inverse powers, the strict cuts save
at least one power across each gap. Since $t\gtrsim T$,
the normalized bound is $CT/B'$. Thus any visible
label before $n-L_*$ costs $\mathfrak e$, absorbing
the polynomial count at fixed order. The mixed tree
lines and self-contractions are negligible by the
same two-angle and signed estimates as above.

With $a$ ordinary vertices there are $a+4$ terminals,
$2a+4$ lines and $a+1$ chords. The incidence graph
including the four permanent variables has $2a+9$ nodes
and at most $2a+8$ edges. As before it is a tree.
Suppress its degree-two terminal nodes. The four leaves
are the formal variables, and each interior degree
counts the lines of the corresponding fundamental cycle.
The sum of the interior degrees minus two per interior
node equals two. Either one cycle has length four,
or two have length three, with all other cycles of
length two.

At each ordinary terminal the two incidences are both
Cooper or both diagonal by charge conservation. Around
a cycle there are evenly many Cooper incidences, since
each propagator reverses charge. Thus every arm from
a mark consists of Cooper links. A central four-cycle
has four Cooper incidences of alternating orientation.
Two triangles each have two Cooper incidences and a
diagonal incidence towards the other triangle. The
intervening chain can have length zero, with a single
quartic shared by the two triangles.

\paragraph{Why a triangle disappears.}
A cycle of length $j'$ has comparable widths $t'$ and
absolute mass at most $C(t')^{2-j'}$ per angle. The
product over all cycles times $T^2$ is bounded in
either topology. The angular variables of distinct
cycles are independent. At all Cooper incidences
project the ordinary pairs to their representatives
by the preceding half-power estimate. In each telescoping
error integrate the changed terminal in its incident
angles, using the supremum bounds on the others.
On a triangle the momentum $p$ now remains only in
the three propagators and the one diagonal terminal
$\Lambda_i^{\mathrm{r}}(k,p,p,k)$ up to orientation.
Here $n-L_*\le i$ and $i$ is no later than its first
incident triangle line. Hence $p$ is on the required
$i$ test. Choose its orientation to be the momentum
at the diagonal incidence. Apply \eqref{eq:diagonalpair}
and integrate the two independent angles as above.
This removes the radial and frequency dependence even
if the same quartic touches both triangles.

At fixed angle replace the three lines by their affine
values and freeze the radial measure. With $t'$ the
narrowest triangle width the error in units $1/t'$ is
$C\mathcal H'(d_J^2/t'+t')=\mathfrak e$ by
\eqref{eq:fixedline}. The three profile differences are
even under $(x,\omega)\mapsto(-x,-\omega)$ and all
three reciprocals odd, also for the reversed momenta.
The radial interval can be extended symmetrically
over their full support and the odd mesh is symmetric.
Thus each labelled triangle integral vanishes at this
precision. The two absolute masses alone could have
cost $T^{-2}$.

\paragraph{Recovering all orders on the arms.}
Use zero transfer and put $a_*=n-2L_*$. Denote by $W_i$
the link multiplier with both labels in $[a_*,i)$
and by $\widehat W_i$ its extension by a zero scalar
block. Define
\[
 X^{\mathrm{in}}=\mathcal R_{-\widehat W_n}(\mathbb X_n),\qquad
 X_i^*=\mathcal R_{\widehat W_i}(X^{\mathrm{in}})
       =\mathcal R_{-(\widehat W_n-\widehat W_i)}(\mathbb X_n).
\]
The entrywise bounds of the ordinary and returned
vertices give $Cg$ for the scaled blocks of $\mathbb X_n$,
including $g^2|\Pi_n|\le Cg$. The absolute link sum per
angle is $O(L_*)$ so $gL_*=o(1)$ gives absolute convergence
and the same bounds for the comparison. For $i\ge n-L_*$
all openings before $a_*$ have closed. Consequently
$M_i=M_n$, $L_n-L_i=W_n-W_i$. By \eqref{eq:markedfraction}
and composition $X_i^*-\mathbb X_i=\mathfrak e$ in the
integrated norms. This accounts for links across the
artificial boundary $a_*$. Substitute the comparison
entries at the first incident labels of the remaining
graphs, dividing by $-g$ at each end. The integrated
errors are admissible by the preceding angle argument.

To check the multiplicity, expand four arms from
$X^{\mathrm{in}}$ ending on a four-cycle, with labels from
$a_*$ onwards. Sweep increasing labels, joining ties
together. An isolated path completed strictly before
its next use becomes one current terminal. Unfinished
paths with $q$ open links have $4+2q$ slots. A component
with $j'$ central terminals and $l'$ contracted central
edges has at least $4j'-2l'$ slots, counting the two
outgoing slots per arm even after a completed return.
For a proper connected central path $j'\ge2$ and
$l'=j'-1$, and the full cycle has eight slots.
Hence no central edge is absorbed into a returned
terminal. Substituting exactly the isolated paths
completed before first use inverts the sweep and
sums them to $X_i^*$. Opposite spins distinguish
the two lines in a link even at a tie. Orienting
each arm from its labelled end fixes its order, with
the same minus per link as in \eqref{eq:markedfraction}.

For the comparison, at least $k$ reduced ordinary vertices
require at least $k$ original ones. The full absolute
tail is at most $C\sum_{j\ge k}(1+j)^3(CgL_*)^j$ by
the choices of the four arm lengths and the summable
central weight $(T/t)^2$. Take $k$ sufficiently large
for $P$. Below this reduced order the same width ratio
as above discards visible labels before $n-L_*$.
Thus the comparison restores precisely the retained
physical contributions to the prescribed accuracy.

At the up-spin angle on the central cycle the arms
now give the row and column of $X_n^*=\mathbb X_n$
divided by $-g\sqrt{B_U}$, twice each. Replace their
angular parts by $V_0^*,V_0$ in $L^2$ against bounded
remaining factors. The four central labels sum
independently to $C_{\mathrm{strip}}$ and its conjugate,
twice each. The remaining cyclic orders and $2!2!$
division are those of the bare Gaussian logarithm in
Proposition~\ref{prop:thermalcost}. Its fourth coefficient
is $1/2$ per up momentum, canceled by the factor $2T^2$
in the definition of $b$. This proves \eqref{eq:fourarms}.

\needspace{7\baselineskip}

\subsection{The generating functional}\label{loc:5.7}

There are two natural measurements one can make in the integral
just obtained. Before changing the Gaussian covariance, denote by
$\widehat\Delta^-=\sqrt g\,X$ and $\widehat\Delta^+=\sqrt g\,\bar X$
the auxiliary variables. In their normalized joint integral
\[
 \langle\widehat\Delta^-_Q\widehat\Delta^+_P\rangle
       =g\delta_{QP}+g^2\langle b_Q\bar b_P\rangle .
\]
In fact inserting $s\widehat\Delta^-_Q+t\widehat\Delta^+_P$ in the
exponent leaves $\exp(gsb_Q+gt\bar b_P+gst\delta_{QP})$ after
the Gaussian integration. This measures a pair made at the cut.
To measure $P_x$ we must instead differentiate the whole dependence
on $\eta$ in \eqref{eq:ferm}. Write
$A_h=\eta_1 A_{h,1}+\eta_2 A_{h,2}+\eta_1\eta_2 A_{h,12}$.
The two coefficients of interest in $\e^{-A_h}$ are
\begin{equation}\label{eq:physicalmarks}
             -A_{h,i},\qquad A_{h,1}A_{h,2}-A_{h,12}.
\end{equation}
The second includes the scalar derivative generated before the cut.

\paragraph{Choice of the Gaussian measure.}
We want to give the static Gaussian a small positive mass even
when $r_M<0$. Put $\mu_T=bT/c$ and choose a taper of Gevrey order two with fixed rescaled profile
$0\le\kappa\le1$ with the symmetries of $\zeta$, equal to one on
its support and zero outside a fixed enlargement. Let
\begin{align}
 S_0(Q)&=\mathbf{1}_{Q_0=0}(\mu_T-r_M)-\Pi_M(Q),&
 H_Q&=g^{-1}+\kappa(Q)^2 S_0(Q),\label{eq:tilt}\\
 u^-_Q&=\kappa(Q)H_Q^{-1/2}X_Q,&
 u^+_Q&=\kappa(Q)H_Q^{-1/2}\bar X_Q .\nonumber
\end{align}
Use the same root with positive real part for both signs at $Q$.
The roots at $Q$ and $-Q$ are conjugate.

\begin{theorem}\label{thm:pairlaw}
For $|r|\le r_0$ with $r_0$ sufficiently small and $Mq_G\ge1$,
$\Re H_Q>0$ and the Gibbs partition function satisfies
\begin{equation}\label{eq:Zpair}
 Z_M(\eta)=\mathcal N_M\,\mathbb E[\e^{u^+S_0u^-}p_\eta(u)],
 \qquad
 \mathcal N_M=Z_{<h}\mathfrak F_M(0;0)\prod_Q(gH_Q)^{-1}.
\end{equation}
The identity includes both coefficients in \eqref{eq:physicalmarks}.
Near zero the negative logarithm of the factor inside the
expectation at zero source is
\[
 (r_M-\mu_T)\sum_{Q_0=0}u^+_Qu^-_Q+
                \sum_{l\ge2}K_{2l;n_{\mathrm{end}}}(u).
\]
\end{theorem}
\begin{proof}
Where $\kappa=1$ the static precision is
$\mathcal M_M(Q)-r_M+\mu_T$. Off the static plane the smallest
$|Q|/T$ is $2\pi$, so Proposition~\ref{prop:disp} gives positivity
after decreasing $r_0$. Here \eqref{eq:grid} applies since
$MT\ge c/\sqrt{bT}$ by \eqref{eq:qG}. On the taper $\Pi_M=0$
and $g^{-1}$ dominates the bounded shift.

For one mode the rate of the Gaussian after multiplication by the
exponential in \eqref{eq:Zpair} is
$1-\kappa^2 S_0/H_Q=1/(gH_Q)$, of positive real part.
Unequal powers vanish by angular integration. For equal powers $j$
the radial integral gives $j!(gH_Q)^{j+1}$. On an active mode
the two multipliers contribute $H_Q^{-j}$ and the determinant
contributes $(gH_Q)^{-1}$, leaving exactly $j!g^j$. On an inactive
mode only $j=0$ occurs and the result is one. This reconstructs
\eqref{eq:ferm} integrated with the original covariance $g$,
coefficient by coefficient, even if $p_\eta$ has zeros.
Finally \eqref{eq:act} cancels the two terms containing $\Pi_M$.
\end{proof}

To check the splitting at zero momentum, the Gaussian precision
there is $\mu_T$. Adding the remaining coefficient $r_M-\mu_T$
restores $r_M$, even if it is negative. At nonzero static momentum
the same addition restores the full dispersion. In the next
section we shall make this calculation once more after part of
the static field has been integrated. At that stage a contraction
of the quartic will enter the quadratic coefficient as well.

\clearpage

\section{Dimensional reduction and the temperature equation}\label{loc:6}\label{sec:static}

Let us compare two fluctuations of the pair field. A fluctuation
which is constant in space and oscillates once in imaginary time
costs, to lowest order, one unit more than the constant field.
A time independent fluctuation with wave vector $2\pi e_1/M$
costs only of order $(MT)^{-2}$ more. Thus, by increasing the side
at fixed temperature, we can make the latter cost arbitrarily
small. We shall integrate the time dependent fluctuations and
part of the static fluctuations, keeping the contribution of
both to the mass of the field which remains.

\needspace{7\baselineskip}

\subsection{Static and non-static modes}\label{loc:6.1}

In microscopic units let
\[
 \Delta^-(\tau,x)=\mathcal V^{-1/2}
 \sum_Q \e^{-\ii Q_0\tau+\ii\mathbf q\cdot x}u^-_Q,\qquad
 \Delta^-_0(x)=T\int_0^\beta\Delta^-(\tau,x)\dd\tau .
\]
Use the opposite phase for $\Delta^+$. The projection onto $\Delta_0$
keeps precisely $Q_0=0$. On this subspace $\Delta^+_0=\overline{\Delta^-_0}$.
On the complement the two signs involve the same complex root,
as in \eqref{eq:tilt}. In particular
\[
 \mathbb E\,u^-_Q u^+_{Q'}=\delta_{QQ'}\,\kappa(Q)^2/H_Q .
\]
The expectation of $|u^-_Q|^2$ would have $|H_Q|$ in the denominator
and would give a different contraction.

We first restrict $|r|\le r_0$ as in Theorem~\ref{thm:pairlaw}.
By Proposition~\ref{prop:disp}, on the complement
$\Re H_Q\ge c_0>0$ and $|\bar H_Q/|H_Q|-1|\le Cg$.
These are estimates at the end of the fermionic integration.
At an intermediate width $t\gg T$ the corresponding cost of the
first frequency is of order $(T/t)^2$. We use the end estimate
only after all the electronic lines have been integrated.

Write $\mathcal W_\eta(u)=\e^{u^+S_0u^-}p_\eta(u)$. At a fixed
static field $v$ the exact result of integrating the other modes is
\[
 \mathcal Z_{\mathrm{ns}}(v;\eta)=
        \mathbb E_{Q_0\ne0}\mathcal W_\eta(v+u_{\mathrm{ns}}),\qquad
 Z_M(\eta)=\mathcal N_M\mathbb E_{Q_0=0}\mathcal Z_{\mathrm{ns}}(u_0;\eta).
\]
The real part of the tilted rate is positive, and $p_\eta$ is a
polynomial on a finite grid. Thus both integrals exist absolutely
coefficientwise. This observation allows us to include a further
independent static Gaussian in the inner integral. We specify its
covariance in Section~\ref{loc:6.3}. For that combined integral we
shall need estimates uniform in $M$.

There are two reasons for keeping the integral itself. First,
the Taylor expansion of $\log(p_0)$ is local in field space.
A bound on the probability of a large field at a specified point
does not allow us to exclude large fields everywhere on a torus
of unbounded side. Secondly, even where we can expand, a contraction
of the quartic produces a quadratic term of the same order as the
mass we wish to prescribe. We compute this contraction first.
We then explain how to retain the exceptional fields in the
normalized integral.

\paragraph{The contraction of the quartic term.}
Write $S=MT$ and $k=\mathbf q/T$. Define $TB_M(l,k)/S^2$ to be
the coefficient found by placing one plus and one minus leg
of the quartic at $Q=(2\pi lT,Tk)$, the remaining two at zero,
and summing over the four placements. The normalization follows
from $1/(T^2\mathcal V)=T/S^2$. Both transfer masks are included.
The same polarization in the bulk defines $B_\infty$.
In particular $B_M(0,0)=2b_M$ and $B_\infty(0,0)=2b$. Contracting the nonstatic legs
therefore adds to the microscopic quadratic
\[
 \frac{T}{S^2}\sum_{l\ne0,k}\frac{B_M(l,k)}{\mathcal M_M(2\pi lT,Tk)} .
\]
This is one contribution to the action. Even at fixed $v$,
averaging the exponential also produces connected terms with
several vertices. We keep them in the integral.

\needspace{7\baselineskip}

\subsection{The characteristic length scales}\label{loc:6.2}

We now determine the units used in the high integral. Consider a
time independent field $\Delta$. The leading gradient and quartic
terms in the action in microscopic units are
\[
 \frac c{T^3}\sum_x|\nabla\Delta(x)|^2+
             \frac b{2T^3}\sum_x|\Delta(x)|^4 .
\]
One power of $T^{-1}$ comes from the time integral. In two dimensions
the change in area compensates the two derivatives. Thus unit
gradient coefficient fixes the field scale and the quartic fixes
the length scale. Put
\begin{equation}\label{eq:units}
 \begin{gathered}
 Y=q_Gx,\qquad t=T\tau,\qquad
 v(Y,t)=\sqrt c\,T^{-3/2}\Delta(x,\tau),\\
 \varepsilon_G=\frac{\sqrt{bT}}c,\qquad q_G=T\varepsilon_G,\qquad S_G=Mq_G .
 \end{gathered}
\end{equation}
Indeed, with area $q_G^2$ per site,
\[
 q_G^2\int_0^1\sum_x |v|^p\dd t
 =\varepsilon_G^2 c^{p/2}T^{3-3p/2}
       \int_0^\beta\sum_x|\Delta|^p\dd\tau .
\]
The two factors for $p=2,4$ are $\mu_T$ and $b/T^2$.
In orthonormal spacetime coordinates
$\widehat v^\pm_{l,p}=\sqrt{\mu_T}\,u^\pm_{(2\pi lT,q_Gp)}$.
Thus the synthesized coefficients in \eqref{eq:restore} are divided
by $\sqrt{\mu_T}$ on entering $\mathcal W_\eta$. In these units \eqref{eq:scalar} costs
$C^{2l}T^{l-2}$ per unit area and normalized time at degree $2l\ge4$,
since the centre costs $(Tq_G^2)^{-1}$ and the fields cost
$T^{3l}c^{-l}$. Only the quartic survives at order one among these
terms.

\needspace{7\baselineskip}

\subsection{The Gaussian decomposition}\label{loc:6.3}

\paragraph{The static covariance.}
In the variable $p=\mathbf q/q_G$ use the Brillouin zone of the
lattice of spacing $q_G$, with grid spacing $2\pi/S_G$. Set
\begin{align}
 C_e(p)&=\mu_T\kappa^2/H_{(0,q_Gp)},&
 \sigma(p)&=4q_G^{-2}\sum_{\nu=1}^2\sin^2(q_Gp_\nu/2),\nonumber\\
 \Lambda&=T^{1/8}/\varepsilon_G,\qquad K_f=T^{-29/64},&
 L_{\mathrm{low}}(p)&=\frac1{1+\sigma(p)}-\frac1{\Lambda^2+\sigma(p)} .
 \label{eq:low}
\end{align}
Take $\tau_f(p)=\tau(p/K_f)$ with a fixed square symmetric Gevrey
profile of order two, between zero and one, equal to one on the
unit disk and zero outside the disk of radius two. We keep a proper
complex Gaussian field $\phi$ of covariance $L_{\mathrm{low}}$, entering
the interaction through $\tau_f\phi$.

\begin{lemma}\label{lem:split}
For $S_G\ge1$ and small $U$, $C_>=C_e-\tau_f^2 L_{\mathrm{low}}$ is
nonnegative. On $|p|\le2K_f$ it is at least
$1/[2(\Lambda^2+\sigma)]$.
\end{lemma}
\begin{proof}
Here $C_>$ denotes only the complementary static covariance.
The mask is one on $|p|\le3K_f$ since
$\varepsilon_G K_f=O(T^{3/64})$. Write
$A_M(k)=\mathcal M_M(0,Tk)-r_M$, $H_e=1+A_M(\varepsilon_G p)/\mu_T$
and $\Delta_e=H_e-1-\sigma$. By the fourth moment of the bulk
symbol, $c\varepsilon_G^2=\mu_T$ and \eqref{eq:grid},
\[
 |\Delta_e|\le C T|p|^4+C S^{-6}/T .
\]
Also $H_e\asymp1+|p|^2$. Direct subtraction gives
\[
 (\Lambda^2+\sigma)C_>-1
 =-\frac{\Delta_e(\Lambda^2+\sigma)}{(1+\sigma)H_e}
       +(1-\tau_f^2)\frac{\Lambda^2-1}{1+\sigma}.
\]
The first term costs $C(T+S^{-6}/T)(\Lambda^2+K_f^2)=o(1)$,
and the second is nonnegative. Elsewhere the filter vanishes.
\end{proof}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/05-modes.pdf}
 \caption{The low integral is over the static field $\phi$ of covariance
$L_{\mathrm{low}}$. Only $\tau_f\phi$ enters the electronic interaction.
The other two contributions give the high field. At zero frequency
$\tau_f^2 L_{\mathrm{low}}+C_>=C_e$.}\label{fig:modes}
\end{figure}

We may therefore realize $v_0=\tau_f\phi+v_>$ as in
Figure~\ref{fig:modes}, with independent
fields of covariances $L_{\mathrm{low}}$ before filtering and $C_>$ for
$v_>$. At $p=0$ the two contributions to the unit variance are
$1-\Lambda^{-2}$ and $\Lambda^{-2}$. Beyond $2K_f$ the retained
field contributes nothing. In general the normalized row in
\eqref{eq:unused} has entries
$(\tau_f\sqrt{L_{\mathrm{low}}},\sqrt{C_>})/\sqrt{C_e}$ wherever
$C_e>0$. Null modes can be omitted from the output. Each real
component of $\phi$ has half the complex variance.

For the spatial estimates one further resolves the high field
into smooth windows $\sum_a\chi_a^2=1$. At spatial Fourier index
$j$ the window map is
\[
 X\longmapsto\sum_a\frac{\chi_a(j)}{N_a}
      \sum_{l\in(\Z/N_a\Z)^2}\e^{-2\pi\ii j\cdot l/N_a}X_{a,l}.
\]
Choose $N_a$ larger than the index diameter on its window and of
order one plus that diameter. The rows are orthonormal by the
finite Fourier sum. Use real windows and identical subgrids and windows on
opposite harmonics, with independent Gaussian coordinates.
Take Gevrey windows of order two with uniform rescaled bounds,
a bounded number per static dyadic annulus starting from the
central disk of thermal width $T^{1/8}$ and one of width
$\asymp d_*/T$ for each nonstatic harmonic. There are at most
$P$ windows. This restriction matters even for the same covariance.
Duplicating a window $N$ times with coefficients divided by
$\sqrt N$ could increase the absolute row sum by $\sqrt N$. The corresponding bounds of Section~\ref{loc:7.2} for the high
synthesis $H_I$ are $P$ for the absolute row sum and $PT^{3/4}$
for the integrated column in $Y,t$ units. The same proof uses the
six moments of the complementary root on disks of radius $O(\Lambda)$.
For this purpose the relative error of that root from
$(\Lambda^2+\sigma)^{-1/2}$ in localized variation with six moments
in $Y$ units is $O(PT\Lambda^2)$. Positivity alone in
Lemma~\ref{lem:split} would not give these spatial bounds.

\needspace{7\baselineskip}

\subsection{Mass renormalization}\label{loc:6.4}

We can now specify the subtraction $I$ in \eqref{eq:temperature}.
Write $\dd[k]=\dd^2k/(2\pi)^2$, $A(k)=\mathcal M(0,Tk)-r$.
For $|r|\le r_0$ in the bulk let
\begin{equation}\label{eq:massI}
 I=\int\frac{B_\infty(0,k)}{A(k)+\mu_T}\dd[k]
 +\sum_{l\ne0}\int\frac{B_\infty(l,k)}
                  {\mathcal M(2\pi lT,Tk)}\dd[k].
\end{equation}
The masks restrict the integrals to the band. The static denominator
contains the chosen Gaussian mass. We shall subtract the contribution
of the low field which has yet to be integrated.

Let $D=3K_f$, $\lambda=\varepsilon_G D$, and let $\sigma_\lambda$
denote \eqref{eq:massI} with grid symbols, measure $S^{-2}$ per
point and the static square $|k|_\infty\le\lambda$ omitted.
Denote by $c_2$ the constant-field quadratic coefficient including
the constant part of the low precision and one high contraction of
the quartic. In particular we leave all other connected terms in
the remainder. Then
\begin{align}
 c_2={}&\frac cb\biggl(\frac{r_M}T+\sigma_\lambda\biggr)
          +\frac1{\Lambda^2-1}\nonumber\\
 &+\frac1{S_G^2}\sum_{|p|_\infty\le D}
       \frac{B_M(0,\varepsilon_G p)}b
       (C_e(p)-\tau_f^2 L_{\mathrm{low}}(p)).
 \label{eq:c2}
\end{align}
Indeed the residual quadratic in Theorem~\ref{thm:pairlaw} contributes
$r_M/\mu_T-1$ and $L_{\mathrm{low}}^{-1}(0)=\Lambda^2/(\Lambda^2-1)$.
For the contraction inside the square use
$S_G=\varepsilon_G S$ and $\mu_T/\varepsilon_G^2=c$.
These identities also show that moving the boundary of this
auxiliary square within the plateau does not change $c_2$ as long
as the square contains the entire support of the filter.

\begin{proposition}\label{prop:filter}
Let $D_L$ be the plane integral of $L_{\mathrm{low}}$ over its Brillouin
zone with measure $\dd[p]$. At a solution of \eqref{eq:temperature}
with bounded $a$ and $S_G\ge1$,
\begin{equation}\label{eq:filter}
 c_2+2D_L=a+2J_\tau\Lambda^2/K_f^2+O(PT^{1/4}),\qquad
 J_\tau=\int_{\R^2}\frac{1-\tau(z)^2}{|z|^4}\dd[z]>0 .
\end{equation}
Here $\Lambda^2/K_f^2=(c^2/b)T^{5/32}$.
\end{proposition}
\begin{proof}
Denote the grid and plane integrals over $|p|_\infty\le D$ by
$\mathsf Q_D,\mathsf I_D$. Put $N=B_\infty(0,\varepsilon_G p)/b$,
$H_e^\infty=1+A(\varepsilon_Gp)/\mu_T$ and $L=L_{\mathrm{low}}$.
Outside the square the static denominator is at least $c_0\lambda^2$,
and on the other harmonics it is bounded away from zero. By
\eqref{eq:grid} replacing symbols costs at most $P\lambda^{-4}S^{-6}$
after summation. The first derivative of the quotient and the
boundary cells give a quadrature error $P\lambda^{-4}/S\le PT^{5/16}$.
Here and below $P$ absorbs fixed powers of $d_*/T$ and $\ell_T$.
Inside, the changes in $N,H_e^\infty$ cost $PS^{-6}$ and
$PS^{-6}/T$, respectively. Summing with weights $(1+|p|^2)^{-1}$
and $(1+|p|^2)^{-2}$ gives $O(PS^{-6}/T)$. The bulk equation
therefore yields
\[
 c_2-a=(\mathsf Q_D-\mathsf I_D)(N/H_e^\infty)
          -\mathsf Q_D(N\tau_f^2 L)+O(PT^{5/16}).
\]

The spacing $2\pi/S_G$ need not go to zero. To preserve the
cancellation at the origin put $R=(1+|p|^2)^{-1}$,
$E=N/H_e^\infty-2R$. Evenness and the moment estimates give
\begin{align*}
 |N-2|+|p||\nabla N|&\le PT |p|^2,\\
 |H_e^\infty-1-|p|^2|+|p||\nabla(H_e^\infty-1-|p|^2)|
          &\le PT |p|^4 .
\end{align*}
Subtracting the fractions first gives $|E|\le PT$,
$|\nabla E|\le PT/(1+|p|)$. Summing the gradient in unit annuli
and including a boundary strip costs $PT(1+D)$. Moreover
$L\le C\min(R,\Lambda^2R^2)$ gives
$\mathsf Q_D(|N-2|\tau_f^2 L)\le PT\Lambda^2\log(2+D)$.
Consequently
\begin{align*}
 c_2+2D_L-a={}&2(\mathsf Q_D-\mathsf I_D)(R-L)
   +2\mathsf Q_D((1-\tau_f^2)L)\\
 &+2(D_L-\mathsf I_D L)+O(PT^{1/4}).
\end{align*}
Replacing $R-L$ by $(\Lambda^2+|p|^2)^{-1}$ costs $Cq_G^2D^2$
by Taylor expansion of $\sigma$. Its quadrature error is
$O(\Lambda^{-1}+D^{-1})$ by summing the gradient on the central
disk of radius $2\Lambda$ and then on dyadic annuli, including
the boundary. This is the step at which separate estimates on
the quadratures of $R$ and $L$ would fail.

On the filter transition the integrand and its gradient are
$O(\Lambda^2/K_f^4)$ and $O(\Lambda^2/K_f^5)$. The quadrature thus
costs $O(\Lambda^2/K_f^3)$. Combining with the exterior plane
integral leaves twice the integral of $(1-\tau_f^2)L$ on the
whole zone. Since $\sigma\gtrsim|p|^2$, replacing $L$ by
$\Lambda^2|p|^{-4}$ there for $|p|\ge K_f$ and extending to the
plane costs at most
\[
 C\{K_f^{-2}+\Lambda^4/K_f^4+
                   \Lambda^2q_G^2(1+|\log(q_G)|)\}.
\]
Indeed the denominator errors are bounded by
$C\Lambda^4|p|^{-6}+C\Lambda^2 q_G^2|p|^{-2}$ on the zone.
All these errors fit $O(PT^{1/4})$. Rescale $p=K_f z$ to conclude.
\end{proof}

\paragraph{The radial parameter.}
Let $\lambda_4=b_M/(2b)$ and let $D_L(u)$ be the plane integral
of the covariance obtained by replacing the constant part of
$L_{\mathrm{low}}^{-1}$ by $u>0$. For a proper complex field of variance
$v$ we have
\[
 {:}|z|^2{:}_v=|z|^2-v,\qquad
 {:}|z|^4{:}_v=|z|^4-4v|z|^2+2v^2.
\]
Thus $c_2|z|^2+\lambda_4|z|^4$ equals
$\lambda_4{:}(|z|^2-u)^2{:}_{D_L(u)}$ up to a constant precisely
when $c_2=-2\lambda_4u-4\lambda_4D_L(u)$.
Uniformly with one derivative on compact positive intervals,
\[
 2[D_L(u)-D_L]=-\frac{\log(u)}{2\pi}
     +O((\Lambda^{-2}+q_G^2)\log(2+\Lambda)).
\]
To see this, subtract the two resolvents before replacing the
kinetic energy by $|p|^2$. Up to $\Lambda$ the symbol error is
$O(\Lambda^{-2}|p|^2+(\Lambda^{-2}+q_G^2)|p|^4)$ and is multiplied
by $C(1+|p|^2)^{-3}$. The tails of the differences and of their
derivatives cost $O(\Lambda^{-2})$. Changing the original constant
to one costs as much. The plane integral of the difference now
gives the logarithm by polar coordinates.

For $a=-m+(\log(m))/(2\pi)$, $m>1$ in a fixed compact interval,
$\lambda_4=1/2+O(S^{-6})$ and $D_L=O(1+\ell_T)$. The derivative
of $-u+(\log(u))/(2\pi)$ at $m$ is strictly negative. By
\eqref{eq:filter} the equation has a unique solution locally,
\begin{equation}\label{eq:radialshift}
 u_M=m-\frac{2J_\tau}{1-1/(2\pi m)}\frac{\Lambda^2}{K_f^2}
                      +O_m(PT^{1/4}).
\end{equation}
The squared displacement costs $O_m(T^{5/16})$. This adjustment
of the radial origin leaves the temperature and the physical
length scale unchanged.

\needspace{7\baselineskip}

\subsection{Temperature derivatives}\label{loc:6.5}\label{app:c3}

We shall have to distinguish two temperatures so close that
a uniform estimate of the error in the mass is of little use.
Write $\dot f=T\partial_T f$ at fixed $U,J,h$. In particular the
frequencies move, since the integer specifying a frequency is
kept fixed. As before $P=\exp(C\ell_T^{1/4})$.
The size of an error in the proof is measured after removal
of the change of the frequency arguments.

\begin{lemma}\label{lem:thermcontrol}
On the bulk construction in \eqref{eq:window},
$r$ is twice continuously differentiable in $\log(T)$ and
$b,c$ once, with
\[
 |\dot r|+|\ddot r|+|\dot b|+|\dot c|\le C_R.
\]
On $|r|\le r_0$ one has $|I|+|\dot I|\le P$.
\end{lemma}
\begin{proof}

Fix $J,h$ while varying $T$. To compare the last indices, use
a common list padded with empty integrations. At a change of
last index the extra profile is zero in a neighbourhood. Indeed
its support threshold is $\pi T/2$ whereas the least absolute
imaginary part on the tube is at least $3\pi T/4$ by
\eqref{eq:fixedline} and $Z=1+O(U^2)$. The extra determinant
is one. All estimates can therefore be made locally at fixed
labels.
\emph{The part that must be summable.}
Keep all Matsubara labels fixed, initially at fixed spatial
momenta. Orient frequencies inwards, eliminate slot $o$ and
let $\alpha=2\pi T$. On a conserving list put
\[
 \mathcal E K=\sum_{i\ne o}\omega_i
 \frac{K(\omega+\alpha(e_i-e_o))-K(\omega-\alpha(e_i-e_o))}
      {2\alpha},\qquad
 L_1 K=\dot K-\mathcal E K,\qquad L_2 K=(L_1 K)^{\displaystyle\cdot}.
\]
The stencil commutes with the dot, so
$\ddot K=\mathcal E^2K+\mathcal E L_1K+L_2K$.
Both $L_i$ annihilate the bare inverse. Use
\eqref{eq:variation} at $\lambda=0$ with three joint
moments for $L_1$ and one spatial moment for $L_2$.
All sizes below use the ordinary units of the kernel.

Consider one of the contractions in Estimate~\ref{est:sector},
opened to its terminals, with smallest width $t\gtrsim T$.
If the two input sizes relative to the ordinary bounds are
$\eta_f,\eta'_f$ for factors $f$, bounded by a fixed constant,
the ordinary positive bound for this contraction suffices for
$L_i$ after multiplication by
\begin{equation}\label{eq:thermaljoin}
 C^D\biggl((T/t)^2+\sum_f(\eta_f+\one_{i=2}\eta'_f)\biggr),
\end{equation}
where $D$ counts all slots, lines and terminals. We give
the argument including the determinant lines, which have
no tree length available for their own moments.

\paragraph{Cancellation of the volume factor.}
Use coordinates $Tx$ for each time and densities with
respect to these unit coordinates. With forward phase
$\e^{\ii\omega x}$, $\mathcal E$ on a density rooted at $y$
acts as $-\sum_{x\ne y}\partial_x(\phi(x-y)\,\cdot\,)$,
where $\phi(x)=\sin(\alpha x)/\alpha$ in physical coordinates.
Indeed shifting the frequency inserts the sine, and
multiplication by $\omega$ integrates by parts. With $V$
terminals, $N$ slots and $m'$ lines the relative densities
use $N-V+m'$ variables before joining and $N-1$ after
joining. Thus the prefactor is $T^{m'-V+1}$.

Subtract the output divergence rooted at zero, including
the internal divergences whose integrals vanish by cancellation
of the two incidence signs. In the product rule move the
differentiation of each local anchor to the other arguments
of its factor by translation invariance. The constant parts
of the velocity derivatives cancel since
\[
 (m'-V+1)-(N-V)-m'+(N-1)=0 .
\]
Let $H_0$ sum the terminal diameters and joining tree lengths.
Each slot is within $H_0$ of zero. The remaining velocity
errors obey
\[
 |1-\phi'(x)|\le CT^2H_0^2,\qquad
 |\phi(x)-\phi(y)-\phi(x-y)|\le
       CT^2H_0^2\dist(x,y).
\]
For the second inequality integrate the difference of the
cosines along shortest arcs of the same signed length from
$y$ and from zero. These estimates also allow changing the
eliminated slot. On a localized factor of width $b'$ the
derivative costs $Cb'$ in variation by a smooth frequency
projection. The local distance uses one moment. The two
powers of $tH_0$ and the three output moments then fit into
the six ordinary moments, using the product of the individual
weights before integrating.

For a sector line with Fourier symbol $G$, expose the
differentiated entry and retain the Gram estimate on the
cofactor. For $A=G,\mathcal E G,L_1 G$ respectively put
$\kappa=1,1,\eta_f$. With $\delta_\alpha$ the forward
difference divided by $\alpha$, one has
\[
 \|\omega A\|_\infty+b'\|\delta_\alpha(\omega A)\|_\infty
 \le C\kappa,\qquad
 (1+b'\dist(x,0))|\partial_x A^\vee(x,\mathbf x)|
       \le C\kappa(b')^{5/2}.
\]
The first bound uses $|\omega|\le Cb'$ on enlarged supports,
two ordinary moments for the Euler term and one joint
moment of $L_1G$. For the second integrate on sector volume
$C(b')^{5/2}$. The forward difference supplies
$2|\sin(\alpha x/2)|/\alpha\ge2\dist(x,0)/\pi$ even at
the antipode. Thus the extra distance is paid on this
entry without changing the tree.

For $L_2$ differentiate this cancellation at fixed unit
times. In these coordinates the velocity and the divergence
are fixed. A dot on $L_1$ gives $L_2$ without a gradient.
On any ordinary factor use $\mathcal E+L_1$. The Euler term
has five ordinary moments left and needs at most four,
two global, one local and one spatial at output. With $L_1$
one may replace the cosine error by two and the velocity
error by twice the local distance, since the small factor
is already present. The displayed entry estimate applies
also when the same entry receives the dot and the gradient.
Two distinct varied entries use a minor with two rows and
columns removed. Choices of entries and derivatives cost
only a polynomial in $D$. This proves \eqref{eq:thermaljoin}
for localized inputs.

\paragraph{Localization and smooth operations.}
At the point of differentiation freeze the auxiliary
spatial partitions and use the physical frequency profiles.
For $\Delta_\pm f=f(\omega\pm\alpha)-f(\omega)$ the error
of the centred Leibniz rule, before multiplication by
$\omega$, is
\[
 \frac{(\Delta_+ f+\Delta_- f)\Delta_+g
       -\Delta_- f(\Delta_+g+\Delta_-g)}{2\alpha}.
\]
Each first difference costs $C\alpha/b'$ and the second
costs $C(\alpha/b')^2$ by the moment bounds. Thus the loss
is $O((T/b')^2)$ with three moments left. Taylor expansion
of a smooth function of the localized scaled denominator
gives the same bound. The difference of the quadratic
terms factors into a first and a second difference,
and each integral remainder contains three first
differences. The outer derivatives on the segments have
bounded localized moments by the two-derivative test and
product argument of Lemma~\ref{lem:buildline}, applied to
convex combinations of translates. Continue the reciprocal
smoothly inside the excluded disk before taking differences.
On differentiating these remainders an Euler term uses
at most one extra moment. A shifted $L_1$ can use the sum
of its two norms since a remaining first difference
cancels the divisor, including for the quadratic term.
For $T\asymp b'$ all stencil terms separately suffice.
The same reasoning applies to products with physical
masks, including the zero extension of a shell line.

For clarity, extensions are chosen separately for $K,L_1 K$
and $L_2 K$ on the enlarged tests. Reconstruct the two dots
from them. This avoids differentiating any extremizing
extension. Time projections equal to one on the required
tests can be applied to every slot, using the preceding
product rule for their fixed smooth profiles. An exterior
shift follows the path between the two slots in the
joining tree, leaving the other loop labels fixed.
It changes each traversed frequency by at most one step.
The two Euler operations and up to three further differences
fit the fixed translates in Section~\ref{loc:3.5}.
On successive jumps the margins sum geometrically in
parent units. An identity carry just restricts the old
kernel to the final stencil. These arguments preserve
the conserving sector tests and use the factor $C^D$ once
on the opened contraction.

\paragraph{The time jump.}
At the initial step retain one time per local vertex,
including all coincident slots. For the infinite-time
symbol of Proposition~\ref{prop:uv} subtract
\[
       \sum_{j=0}^2(1-\xi)^j(1-\ii\omega)^{-1-j}.
\]
The remainder at infinity is $O(|\omega|^{-4})$ with
integrable derivatives of any fixed order also after
multiplication by $\omega^2$. Integration by parts gives
all fixed polynomial weights in space and time for its
first two time derivatives. The explicit inverse terms
are spatially finite, with time factors
$\one_{w>0}\e^{-w}w^j/j!$. On each signed image
$w=x+\nu/T$ a dot at fixed unit times acts as
$-w\partial_w$. Use the global divergence on the free
vertex times, canceling the derivative of their measure.
For an edge from $y$ to $z$ with $x=z-y$ the difference
between $w$ and $\phi(z)-\phi(y)$ costs at most
\[
 CT^2\big(|w|^3+H_0^2\dist(z,y)\big).
\]
Indeed $\phi(w)=\phi(x)$ and the earlier velocity estimate
applies. Its dot at fixed unit times is its negative.
The two velocities agree on each ordering face, so the
normal flux there vanishes from either side. The faces
stay fixed for the second differentiation. Self-contractions
keep the prescribed central value at $0^-$, with only the
other images varying. The extra polynomial weights are
integrable on tree lines and bounded on exposed entries.
The untouched subminors retain the ordered trace bound
of Proposition~\ref{prop:uv}. Thus either error costs
$C^k T^2$ on the ordinary bound at bare order $k$.
The local bare quartic has zero error.

\paragraph{Ordinary shells.}
Take $v=C_0\sqrt U$ sufficiently large relative to the
ordinary quartic bounds. Use $e_j=(T/d_j)^\gamma$ with
$\gamma=2$ up to the unmodified input at $h$ and $3/2$
after insertion. In each interval
\[
 \sum_{j\le i}e_j\le\frac{e_i}{1-4^{-\gamma}},\qquad
 \sum_{j\le i}d_j e_j\le\frac{d_i e_i}{1-4^{1-\gamma}} .
\]
For $l=1,2$ in the respective norms the induction reads
\begin{align}
 \|L_l\Lambda_i\|&\le C v^2 e_i,&
 \|L_l n_i\|+\|L_l D_i\|&\le C v d_i e_i,\nonumber\\
 \|L_l c_i\|+d_i\|L_l s_i\|&\le C e_i .
 \label{eq:thermalshell}
\end{align}
Here the inverse and line estimates are localized as in
Proposition~\ref{prop:moveframe} and Lemma~\ref{lem:buildline}.
Start with errors $CUT^2,CU^2T^2$ for the quadratic and
quartic. Use trial constants $A_1,A_2$ for the quartic and
the new quadratic. For a denominator constant $B'$ the
profile error is bounded by $C(1+B'v)e_i$ by the smooth
rule. In $D_i=D_{-1}+\sum_{j\le i}c_jn_j$ the undifferentiated
$n_j$ costs $Cv d_j$. Thus $B'\ge C(A_2+1+B'v)$ suffices
by the second geometric sum. The shell reciprocal and
numerator give the line bound, including the three moments
needed before exposing a differentiated entry.

For ordinary degree $p=2,4$ the cost at scale $j$ is at most
\[
 C d_j^{2-p/2} e_j[1+C'(A_1+A_2)v]
             \sum_{k\ge p/2}(C''v)^k .
\]
Indeed \eqref{eq:thermaljoin} uses $O(k)$ slots and a
changed current quartic costs $A_1 v e_j$ in its $v$ unit.
Use Estimate~\ref{est:sector} with one prescribed label
at degree two and three at degree four. Sum only the
quartic carries since each quadratic is absorbed. First
fix $A_1,A_2$ large, then $B'$ and finally $v$ small.
At the second differentiation the same coefficients
multiply the highest errors, with the first constants
already fixed. This proves \eqref{eq:thermalshell} on
each interval subject to the insertion check below.
The exponential bases still give locally uniform convergence
of the differentiated series at fixed small $U$. The same bounds apply on the padded list.

\paragraph{Motion of the angular frame.}
Put $\delta=T/d_J$, $R_d=d_h/T$. Both
$\delta$ and $d_h/d_J$ times any fixed power of $R_d$
are smaller than every power of $U$. On the first
frequency stencil the two Euler powers kill constants
and preserve a linear term. Evenness in frequency of
$\Re D_{J-1}$ and the second differences of the ordinary
symbol bound both dots at $\pi T$ by $CT^2/d_J$, using
\eqref{eq:thermalshell}. For its gradient the corresponding
bound is $CT^2/d_J^2$, using the spatial moment of $L_2$.
The radial zero $P(\theta)$ therefore moves by at most
$CT^2/d_J$ through two derivatives. In the twice differentiated
implicit equation the second spatial derivative costs
$C/d_J$ and the mixed term uses the gradient bound just
proved. The two derivatives of $\mathbf v$ along the
moving zero cost $C\delta^2$, using $C/d_J^2$ for the
third spatial derivative and $C/d_J$ for the spatial
Hessian of the first dot.

For $Z$ subtract the odd affine term interpolating the
values of $\Im D_{J-1}$ at $\pm\pi T$. Its contribution
to both derivatives of the quotient cancels against
differentiation of $1/T$. The stencil residual is
$O(T^2/d_J)$ before division, and the motion terms obey
the same estimate by the spatial bounds. Thus both
derivatives of $Z$ and of $B_U$ cost $C\delta$, using
$|P'|/|\mathbf v|=|P|/|\partial_{\mathrm{rad}}\Re D_{J-1}|$
for the angular density.

At $i=J,h$ evaluate the unmodified quartic on the two
opposite pairs. Spin interchange followed by spatial
inversion reverses all frequencies at unchanged spatial
arguments. An affine approximation in the three independent
frequency slots on this fixed stencil costs
$Cv(T/d_i)^2$ in remainder by two joint moments.
Equality at opposite lists bounds the linear part in
the sampled direction by that same remainder. Both Euler
powers at the list therefore cost $Cv(T/d_i)^2$.
Motion uses the bounds $Cv/d_i$ for the gradient and
the gradient of the first dot, and $Cv/d_i^2$ for the
Hessian. With the angular density included this gives
\[
 \|\partial_{\log(T)}^l G_i\|_\infty
        \le Cv[(T/d_i)^2+\delta],\qquad l=1,2 .
\]
By \eqref{eq:signedframe} the inverse gaps cost $C/U$
at $J$ and $C/g$ at $h$. In a local real unit gauge
differentiate $G_Ju=-g_Ju$ on the orthogonal complement,
using $\pairing{u,\ddot u}=-\|\dot u\|_2^2$ for the missing
component. At $h$ the second derivative of the eigenvalue
adds at most $C\|\dot G_h\|^2/g$. Hence
\[
 |\partial_{\log(T)}^l g|\le Cv R_d^{-2},\qquad
 |\partial_{\log(T)}^l g_J|+
 \|\partial_{\log(T)}^l u\|_2\le CU^{-C}\delta .
\]

\paragraph{Changing the interaction.}
In \eqref{eq:form} the sampled frequencies on the
incident tests are $O(d_h)$. An Euler operation there
costs $C d_h/d_J$ in the entry units because a divided
difference costs $C/d_J$. Two operations give the same
bound, including the difference of the linear multiplier.
Here and for the second error use one spatial moment,
and for the first error retain three joint moments.
The estimates also hold for the two dots by
\eqref{eq:thermalshell} and the frame motion. Integrate
against $u$ by Cauchy--Schwarz and use $g_J\asymp U$.
For the form on those tests the errors are thus at most
$CU^{-C}d_h/d_J$. The fixed transfer mask has errors
$C R_d^{-2}$ by the centred rule. Consequently the added
quartic in \eqref{eq:bcut} has errors bounded by
\[
 C v R_d^{-2}+CU^{-C}d_h/d_J=o(v^2R_d^{-3/2}).
\]
The bare mark costs $O(R_d^{-3/2})$ in its own unit.
This verifies the initial conditions for the second
interval of \eqref{eq:thermalshell}. The older terms in
the denominator retain the first exponent through $h$,
so their geometric sum fits the new bound as well.

\paragraph{Scalar coefficients.}
Use the maps $B_{ijq}$ in Estimate~\ref{est:sector} at
the first use $q$ of a returned mark. In the corresponding
one-sector norm each error $Z_i'$ of $Y_i$ satisfies
\[
 Z_i'\le C e_h+Cv\sum_{h\le q\le j<i}
            4^{-(j-q)/20}(e_j+Z_q')\le C' e_i .
\]
Indeed \eqref{eq:thermaljoin} keeps the gap weights, and
at least one ordinary terminal is required. First sum
the delay $j-q$ with $e_q\le e_j$, then use the geometric
sum over $j<i$ and absorb the term proportional to $v$.
Apply this first at order one and then at order two.
For the scalar increment with $s=2,4$ the same argument
without a compulsory ordinary terminal bounds its errors
by $C^s e_j d_j^{2-s}$ in anchored variation.

At vanishing external frequencies both Euler terms vanish
identically, also after spatial differentiation. Thus for
the mass we sum $\sum_{j=h}^{n_{\mathrm{end}}-1}e_j=O(1)$ and add the
two derivatives of $g^{-1}$, of order $O(R_d^{-2}/v)$.
For $b$ the microscopic four-leg coefficient is multiplied
by a fixed factor times $T^2$. For $c$ the coefficient
is $-T^2\partial_{\mathbf Q_1}^2\Pi(0)/2$ by square symmetry.
Two spatial derivatives of the first error are allowed by
its three moments. Including the two explicit powers of $T$
and the ordinary increments, the cost for either first dot is
\begin{equation}\label{eq:boundedbc}
 C T^2\sum_{j=h}^{n_{\mathrm{end}}-1}d_j^{-2}(1+e_j)\le C_R
\end{equation}
since $d_{n_{\mathrm{end}}-1}\asymp T$. This is where zero external
frequency improves the estimate over the full band.

At fixed $l,k$ restore the Euler part for the symbols at
$(2\pi lT,Tk)$ and differentiate the spatial argument as
well. One difference or derivative costs a moment, with
multiplier bounded in shell units by $C d_h/d_j$.
For the polarized quartic include its four placements and
$T^2$ as in the definition of $B_\infty$ in \eqref{eq:massI}. The resulting bounds
for both symbols and their dots are at most $P$, since
$R_d\le P$ and $n_{\mathrm{end}}-h=O(1/g)$. For the quadratic near
zero two more spatial derivatives in $k$ cost at most
$C(T/d_j)^2$ per shell. Subtraction of $r$ cancels the
constant also after differentiation, and inversion cancels
the gradient. Consequently on the unit disk
\[
 A(k)+\mu_T\ge c_0(|k|^2+T),\qquad
 |\dot A(k)+\dot\mu_T|\le P(|k|^2+T).
\]
Here we used Proposition~\ref{prop:thermalcost}. The
differentiated integrand is bounded by $P/(|k|^2+T)$,
with at most a logarithmic loss upon integration. Elsewhere
the gap is uniform on the support for small fixed $r_0$
and the band costs $O((1+R_d)^3)$. The smooth masks vanish
at entering frequencies. On a neighbourhood of each
positive trial temperature the list is finite with a
common integrable bound, justifying differentiation and
proving the trace estimate after increasing $P$.
\end{proof}

\needspace{7\baselineskip}

\subsection{The temperature equation}\label{loc:6.6}

We are now in a position to choose the temperature. The precision
of Proposition~\ref{prop:mass} suffices to locate a zero of the
mass to leading order. Using its error in place of the mass in
\eqref{eq:temperature}, however, would cost $O(U/T)$. We solve
the equation with the actual coefficients.

\begin{lemma}\label{lem:targets}
Let $T_\circ=\e^{c_H}4^{-X_U}$ and $A_U\ge0$. There are solutions
of
\begin{equation}\label{eq:targets}
 \mathcal A_U(T)=\frac{r/T+I}{q}=a,\qquad q=b/c ,
\end{equation}
with $T/T_\circ\to1$ uniformly for $|a|\le A_U$ if and only if
$T_\circ A_U\to0$. In that case every solution in
\eqref{eq:window} with $|r|\le r_0$ satisfies
$|r|\le T(C|a|+P)$ and $T/T_\circ\to1$ uniformly.
\end{lemma}
\begin{proof}
We have $T=T_\circ 4^{Y_U}$ and
$\log(d_*/T)=U^{-1/2}\log(4)+O_R(1)$. The nonstatic term of
\eqref{eq:massI} costs at most $C(1+d_*/T)^3$. On the static
unit disk integrate $Cs/(T+s^2)$ in the radius, and elsewhere
use the area bound. Thus $|I|\le P$ and conjugate reversal makes
$I$ real. At fixed $U$ the symbols are continuous at fixed integer
frequency labels by the dilation estimates of Section~\ref{loc:6.5}. At a
change of $N(T)$ extend the shorter list locally by empty shells,
using the strict margin in the frequency cutoff. The bounds above
on a compact temperature interval give an integrable majorant,
so $I$ is continuous. Fix $0<R'<\min(R,r_0/2)$. At $Y_U=\pm R'$
the continuous function $r+T(I-qa)$ has values $\pm R'+o(1)$
if $T_\circ A_U\to0$. This proves existence. At every solution
$|r|\le T(C|a|+P)$, so Proposition~\ref{prop:mass} implies
$Y_U=o(1)$. Conversely take the endpoint $a=A_U$ with
$T/T_\circ\to1$. Then $r=o(1)$, $TI=o(1)$ and $q$ is bounded
below, proving necessity.
\end{proof}

The value estimate alone would allow an arbitrarily oscillatory
error. We now use Lemma~\ref{lem:thermcontrol}. With the
dot of Section~\ref{loc:6.5}, on \eqref{eq:window},
\begin{equation}\label{eq:dots}
 |\ddot r|+|\dot b|+|\dot c|\le C_R,\qquad
 |\dot I|\le P\quad\text{for } |r|\le r_0 .
\end{equation}
Here $r$ is $C^2$ and $b,c$ are $C^1$ in $\log(T)$. With a locally
continuous choice of sign,
\[
 \|\dot G_J\|_{\mathrm{op}}+\|\dot u\|_0+
 |\dot g_J|+\|\dot Z\|_\infty+|\dot g|=\mathfrak e .
\]
In these estimates one follows the Matsubara grid under dilation,
including the changes of the cutoffs. The bound on $\dot q$ must
be uniform for the range of growing targets in Lemma~\ref{lem:targets}.

\begin{theorem}\label{thm:temps}
The bulk mass has a unique zero $T_{\mathrm{pair}}$ in
\eqref{eq:window}. For $T_\circ A_U\to0$ each $|a|\le A_U$ has
a unique solution $T(a)$ there with $|r|\le r_0$, strictly
increasing in $a$. Let $T_b$ be any of these solutions or
$T_{\mathrm{pair}}$, put $E_U=T_\circ(A_U+P)$ with
$P=\exp(C_R\ell_{T_\circ}^{1/4})$ sufficiently large. Then
\begin{equation}\label{eq:spacing}
 \frac{T(a_2)-T(a_1)}{T_b^2}
  =(a_2-a_1)\biggl[\frac{q(T_b)}{\dot r(T_b)}+O_R(E_U)\biggr].
\end{equation}
The estimate is uniform even as the two targets approach each other.
\end{theorem}
\begin{proof}
At a given temperature freeze the frame data in \eqref{eq:across}
and vary only $\ell_T$ in $L$. The change due to freezing is
$\mathfrak e$ on the whole bounded interval of $\log(T)$, since the
inverses and the other factors cost at most powers of $U^{-1}$.
The frozen expression has bounded second derivative, as does $r$
by \eqref{eq:dots}. A one-sided difference of step $U^j$ into the
interval therefore compares their derivatives with error
$CU^j+C_pU^{p-j}$. Choose $j$ and then $p$ arbitrarily large.
Differentiating the frozen fraction with $\dot L=-I_{\mathrm{op}}/\log(4)$
gives
\[
 (\log(4))\dot r=u^*(I_{\mathrm{op}}+L\mathcal F)^{-1}
                  (I_{\mathrm{op}}+\mathcal F L)^{-1}u+\mathfrak e
 =\|V_0\|_0^2+\mathfrak e=1+2m_\times g+O_R(U).
\]
Here $I_{\mathrm{op}}$ is the identity operator. This proves strict
increase of $r$ and the endpoint signs give the unique zero.

By Lemma~\ref{lem:targets}, all candidate solutions and the mass
zero satisfy $|r|\le CE_U$. By monotonicity of $r$ the same holds
between them, so \eqref{eq:dots} applies on that interval. There
$T|\mathcal A_U|\le CE_U$ and
\[
 T^2\mathcal A_U'(T)=
 \frac{\dot r+T(I+\dot I)}q-T\mathcal A_U(1+\dot q/q)
       =\dot r/q+O_R(E_U)>0 .
\]
This proves uniqueness and ordering. The lower bound on $\dot r$
implies $|\log(T/T_b)|\le CE_U$. Both $q/\dot r$ and $T^2/T_b^2$
therefore vary by $O_R(E_U)$ by \eqref{eq:dots}. Integrating the
inverse derivative proves \eqref{eq:spacing}.
\end{proof}

For the rest of the proof we choose the negative target in
\eqref{eq:temperature}, with $m$ in a fixed compact subinterval
of $(1,\infty)$. We have
\[
 U^2\log(1/T)=C_*+O(U)
\]
by \eqref{eq:window}. A distinct positive target
$y+(\log(y))/(2\pi)$ with $y$ large and fixed is covered by the same
scalar construction. The growing range in Lemma~\ref{lem:targets}
concerns only the equation for $T$. In particular it supplies no
uniform infrared estimate when $m$ grows with $U^{-1}$.

\needspace{7\baselineskip}

\subsection{The finite-volume correction}\label{loc:6.7}

Fix $U$ and the resulting bulk $T$. We return to a torus of arbitrary
integer side $M$ with $S_G\ge1$. Since $S=S_G/\varepsilon_G$,
\eqref{eq:grid} gives
\begin{equation}\label{eq:finite}
 \frac{|r_M-r|+|b_M-b|}T\le \frac{C S^{-6}}T
   =C\frac{b^3}{c^6}T^2 S_G^{-6}.
\end{equation}
For $b_M$ we used the factor $T^2$ in the definition of the quartic.
Thus $|r_M|\le TP$ by Lemma~\ref{lem:targets}. This verifies the
mass assumption needed in Section~\ref{loc:7.1} before we use the high integral.
The larger correction in \eqref{eq:filter} is due to the choice
of the retained field and is present even in the plane.

\clearpage

\section{Large fields in the electronic integral}\label{loc:7}\label{app:D}

The temperature equation involves coefficients of the expansion
at the origin. We now return to the integral itself. Consider, for
example, a single independent Gaussian coordinate with probability
$\e^{-F^2}$ of exceeding $F$ in modulus. If there are $r$ such
coordinates the probability that none exceeds $F$ is
$(1-\e^{-F^2})^r$. However small $T$ is, $r$ can be made arbitrarily
large by increasing the side of the torus. Discarding all the
configurations on which the expansion fails even once would
therefore change the normalization.

We keep the low field fixed. For the other variables we shall use
independent coordinates localized in space, distinguishing those
of modulus greater than $F$. The difficulty is that a large
coordinate can make the electronic determinant very large, or
make it vanish. In the first case we need a strict margin in
the Gaussian exponent. In the second we must estimate the minors
and the determinant together. The margin left over for the
\emph{low} field will be spent only in Section~\ref{loc:10}.

\needspace{7\baselineskip}

\subsection{The problem of large fields}\label{loc:7.1}

Assume $S_G=Mq_G\ge1$ and $|r_M|\le TP$, as justified in
\eqref{eq:finite} for our bounded targets. As usual the constant
in $P=\exp(C\ell_T^{1/4})$ may increase. We first specify the
quadratic comparison and the sum which has to be estimated.

Let $\xi$ be a displacement of the independent normalized Gaussian
coordinates, $D_{\mathrm{in}}^2=\|\xi\|^2$. The map $R$ from these
coordinates to the normalized modes has $RR^*=I$ on the modes
of nonzero variance. For now it can be taken to be the identity.
Let $z$ denote the corresponding two fields in microscopic units
after multiplication by the factors in \eqref{eq:tilt}. If
$a_Q,b_Q'$ are the coefficients of $(z^-,\overline{z^+})$, write
\[
 N_Q(z)=(|a_Q|^2+|b_Q'|^2)/2,\qquad
 P_Q(z)=a_Q\overline{b_Q'},\qquad \|z\|_2^2=\sum_Q N_Q(z).
\]
Then $P_Q(z)=(\bar H_Q/|H_Q|)N_Q(z)$ and
\begin{equation}\label{eq:unused}
 D_{\mathrm{in}}^2-D_{\mathrm{un}}^2=\sum_Q |H_Q|N_Q(z),\quad
 D_{\mathrm{un}}^2=\|(I-R^*R)\xi\|^2+\sum_Q(1-\kappa^2)|(R\xi)_Q|^2 .
\end{equation}
This follows by orthogonality and accounts also for directions
which give zero field.

Choose a stopping width $d_i=K_s T$ with $K_0\le K_s<4K_0$,
$K_0$ large and fixed. The pointwise projection uses the same multiplier for both signs,
\[
 P_A z=\min(1,A/|z|)z,\qquad
 |z|^2=(|z^-|^2+|z^+|^2)/2,\qquad P_A0=0 .
\]
It can generate new frequencies. For projected fields sum over all
bosonic frequencies and apply the transfer mask after projection. For fixed small $\delta$ put
$z_j=P_{\delta d_j}z$, $v=z_i$, $e_j=\|z\|_2^2-\|z_j\|_2^2$.
The reason for stopping is that the expansion at width $d_j$
is controlled on fields of size $\delta d_j$. Projecting the field
onto this disk removes some of its norm. A second loss occurs
even for the part that stays in the disk, when its frequency or
momentum is too high for the shell. To keep track of both, put
\begin{align}
 h_j(w)&=\sum_{|Q|>C_1d_j}N_Q(w),&
 \mathfrak a_s&=\sum_{h\le j<i}(e_j+h_j(z_j)),\nonumber\\
 \lambda_s(Q)&=\log(1+\min(|Q/T|^2,K_s^2)),&
 \mathcal L_s(w)&=\sum_Q\lambda_s(Q)N_Q(w),\nonumber\\
 \mathfrak b_s&=\mathcal L_s(v)+(\log(K_s))e_i+T\|z_0^{\mathrm{stat}}\|_2^2 .
 \label{eq:loss}
\end{align}
Here $z_0^{\mathrm{stat}}$ is the time average of $z$, with the full
factor $\beta$ in its squared norm.

\paragraph{Two kinds of exceptional sets.}
Write $H_I X$ for the synthesis of the independent high coordinates
of Section~\ref{loc:6.3}, including the complementary static field.
We shall keep track separately of an exceptional coordinate $X_i$
and of a cell in which the prescribed low field is large. Let
$F=\exp(\ell_T^{1/3})$, $R_{\mathrm{el}}=T^{-1/64}$ and
$p_F=1-\e^{-F^2}$. The symbol $F$ in this section denotes a
threshold. For a standard proper complex Gaussian $\gamma$ write
\[
 \gamma=p_F(\nu+\lambda),\qquad
 \nu=\mathbf{1}_{|X|\le F}\gamma/p_F,\qquad
 \lambda=\mathbf{1}_{|X|>F}\gamma/p_F .
\]
To specify the cells, fix $d>0$ and $m$ as in
\eqref{eq:radialshift}. Fix also the comparison constants before
decreasing $U$. Take $n\le M$ with $nq_G\asymp d/\sqrt m$.
Partition each axis
into cyclic intervals of integer lengths in $[n,2n]$. This is
possible by distributing the remainder of division by $n$ among
$\lfloor M/n\rfloor$ intervals. Mark cells containing a value of
modulus greater than $R_{\mathrm{el}}$ and join marked cells at graph
distance at most $R_0$. Use their components $B_a$, with $|B_a|$ counting cells, and collars
$N_a$ of radius $R_0/3$ (Figure~\ref{fig:collars}), choosing $R_0$ large with
$nq_G R_0\ge1$ and $\log(2+R_0)\le(1+\ell_T)^C$. Their enlargements
by the finite stencil of $L_{\mathrm{low}}^{-1}$ are disjoint.
Let $D_{a,0}^2$ be the minimum of
\[
 \langle z,L_{\mathrm{low}}^{-1}z\rangle=
 \frac{\Lambda^2\|z\|_2^2+(1+\Lambda^2)\|\nabla z\|_2^2+
                    \|\Delta z\|_2^2}{\Lambda^2-1}
\]
over fields supported in $N_a$, with $|\phi-z|\le F$ on $B_a$
and $|z|\le C'R_{\mathrm{el}}$ elsewhere, with $C'$ larger than the sum of the exterior and
comparison bounds in units of $R_{\mathrm{el}}$. Here $-\Delta$ has symbol
$\sigma$, and the scalar product uses area $q_G^2$. The constraints
are closed, convex and feasible by zero extension, so strict
convexity gives a unique minimizer. This definition keeps the
displacement fixed during variations of the exterior field.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/06-collars.pdf}
 \caption{The red cells form two components at joining distance
six in the graph metric. Their collars of radius two are blue.
The small integers illustrate the construction only. In the
estimate the gap must also accommodate the stencil of
$L_{\mathrm{low}}^{-1}$.}\label{fig:collars}
\end{figure}

The law $\nu$ of a restricted high coordinate is normalized.
Let $f$ be a retained field bounded by a fixed multiple of
$R_{\mathrm{el}}$ in the rescaled units, extended by zero on
the exceptional sets $B_a$. Let $\phi$ be
the field on these sets and $f_A=f+\sum_{a\in A}\mathbf{1}_{B_a}\phi$.
Put $G(f)=\nu^I[\mathcal W_0(\tau_f f+H_I X)]$, where $\tau_f$
denotes the low filter. The exact high integral is
\begin{align}
 Z_A(\eta)&=p_F^{|I|}G(f)\sum_{E\subset I}M_\eta(A,E),\label{eq:restore}\\
 M_\eta(A,E)&=\frac1{G(f)}
 \int\mathcal W_\eta(\tau_f f_A+H_I X)
            \prod_{i\in E}\lambda(\dd X_i)
            \prod_{i\notin E}\nu(\dd X_i).\nonumber
\end{align}
In $\mathcal W_\eta$ convert the arguments back to microscopic units
by $\Delta=T^{3/2}v/\sqrt c$. For the minimizers $z_a$ chosen above
the displacement in the rescaled field is
$\tau_f\sum_{a\in A}z_a+H_E X$. Its normalized input has squared norm
\[
 D_{\mathrm{in}}^2=\sum_{a\in A}D_{a,0}^2+\sum_{i\in E}|X_i|^2
\]
by disjointness of the enlarged supports of the low precision.
The sum in \eqref{eq:restore} includes the empty and the full set. For the test
$\mathcal W_0=1$ the sum is $p_F^{-|I|}$. In particular dropping
the factor in front would give an error exponential in volume.

\begin{estimate}\label{est:restore}
For the cell partitions and disjoint collars just specified,
at zero connection and sources, $G(f)$ and $Z_\varnothing(0)$ are
nonzero on the exterior polydisc just described. The latter is
positive on physical fields. At zero
source the absolute sum of the exterior series for $M_0(A,E)$,
including independent increments $\chi$ on the two signs at each
site of the activated exceptional sets, satisfies \eqref{eq:failure}.
In taking this sum replace each coefficient $K$ by
$\sum_\alpha (8R_{\mathrm{inc}})^{|\alpha|}
 |[\chi^\alpha]K(\phi+\chi)|$, with
$R_{\mathrm{inc}}=\sqrt{R_{\mathrm{el}}}/F$, keeping the minimizers
and the sets fixed at the physical base. The bound is
\begin{equation}\label{eq:failure}
 \exp\biggl\{\sum_{a\in A}
       [(1-4s_{\mathrm{el}})D_{a,0}^2+F^{C}|B_a|]
                   -s_{\mathrm{el}}F^2|E|\biggr\}.
\end{equation}
The connected correction to $\log\bigl(Z_\varnothing(0)\bigr)$ after removing
$|I|\log(p_F)+\log\bigl(G(f)\bigr)$ costs at most $\exp(-F^2/P)$ per fixed
cell with a third diameter moment. With prescribed exceptional
sets the connected expansion of the normalized factors costs at
most $\exp((1-2s_{\mathrm{el}})D_{a,0}^2+F^C|B_a|)$ per set. One or
two electronic insertions cost a further $Q_T=\exp[(1+\ell_T)^C]$
each, with a fixed reduction of the margins. These are coefficients of the logarithm of
$\sum_A\omega_A Z_A(\eta)/Z_\varnothing(0)$ with commuting
square-zero letters $\omega_a$, $\omega_A=\prod_{a\in A}\omega_a$.
In these connected coefficients the remaining marked
position is summable with a third diameter moment for a prescribed
first position, including contacts.
\end{estimate}

\needspace{7\baselineskip}

\subsection{Independent Gaussian coordinates}\label{loc:7.2}\label{app:d1}\label{app:F}

The first estimate is on the square root of the complementary
covariance. It is the square root that transports an independent
Gaussian coordinate to the field at a specified site.
We keep six moments of this map for the subsequent comparison
of two volumes.

\paragraph{Moments on the first disk.}
Assume $S_G\ge1$ and $|r_M|\le TP$ as in Section~\ref{sec:static}.
The bulk static denominator on the plateau is
$H(k)=\mu_T+\mathcal M(0,Tk)-r$.
Use the variables of \eqref{eq:low}, with $\eps=\eps_G$, and
put $A_M(k)=\mathcal M_M(0,Tk)-r_M$, $H_e=1+A_M(\eps p)/\mu_T$
on the enlarged support of the filter. We prove that on
$|p|\le C_0\Lambda$ the relative error of the root of $C_>$
with respect to $(\Lambda^2+\sigma)^{-1/2}$ costs at most
$PT\Lambda^2$ in variation with six moments in $Y$.
By \eqref{eq:grid} the inverse variation of $A_M-A$ costs
$CS^{-6}$, since subtraction at zero at most doubles the norm.
The positive moments of $A$ in thermal units are bounded by
$C\sum_{j=h}^{n_{\mathrm{end}}-1}(T/d_j)^a$ for $1\le a\le6$ by
Estimate~\ref{est:sector}. The same argument for the polarized
quartic has the extra factor $T^2d_j^{-2}$ in the summand.

For a multiplier in $p$ use $\mathcal W^j$ for the variation
of its inverse transform weighted by $(1+|Y|)^j$ with shortest
representatives on the torus. This is a normed algebra by
convolution. Restricting a Fourier transform to the reciprocal
grid periodizes its measure and contracts this norm.
A localized bound below means multiplication by a fixed rescaled
window, allowing a slightly larger window equal to one on the
first in each product. The torus grid has spacing $2\pi/S_G$.
All the windows used below are interior to the Brillouin zone.

\begin{proof}
Let $\Delta=H_e-1-\sigma$. Use a smooth dyadic partition,
with central disk of radius of order one, and annuli $|p|\asymp J$
up to $2K_f$. Here $J$ denotes a radius only. In each piece
write $p=J\xi$. For the bulk part, the inverse variations in
$\xi$ of the derivatives of the localized error of orders zero
through six are bounded by $P T J^4$. To see this, at orders
$r=4,5,6$ differentiate the measure for $A(\eps J\xi)$.
The cost divided by $\mu_T$ is at most
\[
  P(\eps J)^r/\mu_T\le C P T J^4(\eps J)^{r-4}.
\]
For $r\le3$ subtract the quadratic Taylor polynomial and
integrate order four on the segment from zero to $\xi$.
The odd derivatives at zero vanish. Dilating the Fourier
measure by any segment parameter in $[0,1]$ does not increase
its variation, including at the collapsed endpoint. The remaining
powers of $\xi$ times a smooth window have bounded inverse
variation. The lattice error $\sigma(J\xi)-J^2|\xi|^2$ obeys
the same argument with $q_G^2 J^4$ in place of $TJ^4$.
Summing the variations of these derivatives controls the sixth
absolute moment in the dual variable $JY$, hence also in $Y$.
This argument uses absolute moments of the original symbol.
A pointwise tail of order six in two dimensions would not suffice.

On the grid the additional cost in the common $Y$ norm is at most
\[
 C P S^{-6}\mu_T^{-1}(1+C S_G)^6\le C'P T^2 .
\]
This estimate uses the sixth power only once. It does not
claim a uniform sixth moment in $JY$ for the grid error.
The localized reciprocal of $1+\sigma$ costs $C/(1+J^2)$
in $\mathcal W^6$. Indeed in $\xi$ the function multiplied by
$1+J^2$ has uniformly bounded derivatives through order eight
on the support, by the explicit sine polynomial and $q_G J=o(1)$.
Apply $\|\check f\|_1\le C\sum_{|\alpha|\le2}\|\partial^\alpha f\|_2$
to each of its first six derivatives. This inequality follows
from Plancherel and Cauchy--Schwarz with $(1+|x|^2)^{-1}$.
The relative perturbation now costs $P T(1+J^2)=o(1)$ since
$TK_f^2=T^{3/32}$. Thus the Neumann series on an enlarged
window gives the same reciprocal bound for $H_e$.

The exact difference identity is
\begin{equation}\label{eq:complement}
 (\Lambda^2+\sigma)(C_e-\tau_f^2 L_{\mathrm{low}})-1
 =-\frac{\Delta(\Lambda^2+\sigma)}{(1+\sigma)H_e}
  +(1-\tau_f^2)\frac{\Lambda^2-1}{1+\sigma}.
\end{equation}
The first term costs $P T(\Lambda^2+J^2)$ on each piece.
The last vanishes below $K_f$ and otherwise costs
$C\Lambda^2/K_f^2=O(T^{5/32})$ on the transition.
This proves positivity even for a fixed bounded profile that
overshoots one. On the first disk sum the first estimate in
the common norm over $O(1+\ell_T)$ pieces and absorb this
number in $P$. The second term is absent there. After
localization on a slightly larger disk, $PT\Lambda^2=o(1)$
allows the binomial series about one in that algebra.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Independent coordinates for the complementary covariance}
Every static row of positive variance is the sum of the low and
the complementary rows of Lemma~\ref{lem:split}. Before imposing
any restrictions the two inputs are independent. Normalize the low
input by $L_{\mathrm{low}}^{-1/2}$ and use the following realization of
the complementary one.
Use the following frame throughout, including in the comparison
of real quadratic forms. On a window of width $a$ take a
subgrid of side count $N_a\asymp1+MTa$ larger than its Fourier
index diameter. Use at most $T^{-C}$ windows including the
temporal harmonics. For real profiles with $\sum_a\chi_a(k_j)^2=1$ the
map
\[
 \xi\longmapsto
 \sum_a\frac{\chi_a(k_j)}{N_a}
     \sum_{l\in(\Z/N_a\Z)^2}\e^{-2\pi\ii j\cdot l/N_a}\xi_{a,l}
\]
has orthonormal rows by discrete orthogonality. Use independent
copies for the different temporal harmonics. For every
static mode with $C_e>0$ the row on low and high normalized inputs
has coefficients
$(\tau_f\sqrt{L_{\mathrm{low}}},\sqrt{C_e-\tau_f^2 L_{\mathrm{low}}})/
\sqrt{C_e}$, composing the second entry with the window map.
At $p=0$ we have $C_e(0)=1$ and the two weights are
$(\sqrt{1-\Lambda^{-2}},\Lambda^{-1})$. Omit only rows
of zero variance, keeping the unused input directions. Denote
the combined normalized frame by $R$, so $RR^*=I$.
The row and column estimates are needed on both signs, with the same
root for the two dynamic multipliers. For a window of width
$a_i\ge T^{1/8}$ in thermal momentum, the column bound
$P/a_i^2$ in thermal area gives $P\eps_G^2/a_i^2\le PT^{3/4}$.

We use a squared partition obtained by normalizing overlapping
Gevrey functions whose sum of squares is bounded below. Choose
identical windows and subgrids for opposite time harmonics.

For the synthesis in the frame preceding
Lemma~\ref{lem:good} use a bounded number of windows
per static dyadic annulus, starting with the disk
of thermal width $\eps\Lambda=T^{1/8}$. Take one
outer window of width comparable to $d_{h_{\mathrm{e}}}/T$
per nonstatic harmonic. Use smooth profiles with
squared sum one and fixed rescaled seminorms. There
are then at most $P$ windows including the harmonics
since $d_{h_{\mathrm{e}}}/T\le P$. A squared partition
alone does not imply this row estimate. Replacing
one window by $N$ copies divided by $\sqrt N$ would
multiply its contribution to the row by $\sqrt N$.
In particular the bound $T^{-C}$ sufficient for the
density of possible labels is not used to sum their
absolute rows.

Here are details on the outer static annuli with
$T^{1/8}\le a\le1$ beyond the filter. With $H$
the bulk static denominator and $\chi$ the rescaled
window put $D(\xi)=a^{-2}H(a\xi)$. On a fixed
enlargement use the real lower bound in the
electronic hypotheses and the six absolute thermal
moments. The value of $D$ and its first derivative
are bounded by $P$ by evenness, the mass estimate
and the second moment. At orders $2\le j\le6$
the inverse variation of $\partial^jD$ is at
most $P a^{j-2}$. The localized first derivative
has inverse variation at most $P$ by the
two-derivative Plancherel estimate preceding
\eqref{eq:complement}, using derivatives
through three. When differentiating $\chi D^{-1/2}$
through six, localize each scalar function of
$D$ on a larger window and apply the same
two-derivative estimate to that function. The
other factors have the inverse variation just
proved. This bounds all six absolute moments of
the localized root in the rescaled coordinate,
with no derivatives of order seven or eight of
the electronic symbol. For the outer windows
and nonzero time frequencies use the real-part gap
of Proposition~\ref{prop:thermalcost} in
the symbol of \eqref{eq:tilt}. At each frequency
the time integration against a phase of modulus one
in the scalar sum of Estimate~\ref{est:sector} gives spatial variation
with six thermal moments at most $C(1+n_{\mathrm{end}}-h_{\mathrm{e}})$.
This, $g^{-1}$ and fixed powers of the band width
are absorbed in $P$. Derivatives of
the branch on the right half-plane obey the same
bounds. On the taper the multiplier includes
$\kappa$ without differentiating a square root
at its zeros.

Before localizing, extend the grid correction
periodically in the Fourier indices modulo $M$.
Its inverse on the continuous thermal torus is
the original atomic measure at the points $T x$,
with unchanged variation. All used windows lie
inside one zone. Thus one never needs a sharp
truncation of that measure's Fourier series.
By Proposition~\ref{prop:lift} at two legs, including
the subtraction at zero, the grid perturbation of $D$
has inverse variation at most
$P a^{-2}S^{-6}$ before weighting and at most
$P a^{-2}S^{-6}(1+C aS)^6\le P a^4$ in the
sixth rescaled weight. Here $Sa\ge1$ and the
first bound is $o(1)$ even after multiplication
by the localized reciprocal. On the outer windows $a\gtrsim1$
and on the time dependent modes use the unscaled denominator.
The two bounds are then $PS^{-6}$ and $PS^{-6}(1+C aS)^6\le P'$
since $a\le P$. For the resulting
relative perturbation $v$,
\[
 \|v^j\|_{\mathcal W^6_a}\le
 j^6\|v\|_{\mathcal W^6_a}\|v\|_{\mathcal W^0_a}^{j-1},
\]
where the weight is $(1+a\dist_S)^6$. This follows
by bounding the sixth power of the sum of the
$j$ lengths by $j^5$ times the sum of sixth
powers. Hence the binomial series has polynomial
cost on the grid as well. A supremum over sampled
momenta instead of the two-leg inverse variation
would not give the first bound.

On the first static disk and annuli intersecting
the filter, use \eqref{eq:complement} before taking
the root. The massive root at radius $J=a/\eps$
has inverse variation $C/J$ with weight
$(1+J|Y|)^6$ by the smooth rescaled sine symbol,
including the central disk $J=\Lambda$. The
correction is bounded in the common $(1+|Y|)^6$
norm by the annular estimate following \eqref{eq:complement}. This common weight suffices. In
thermal Fourier units the multiplier contains
the additional factor $1/\eps$, since the waves
in $Y$ have modulus $1/S_G$ instead of $1/S$.
Thus all these high windows have inverse variation
at most $P/a$ in weight $(1+\eps\dist_S)^6$,
allowing the fixed field normalization $\sqrt c$.

Finally each spatial column is the translated
inverse series times $S/N_a$, up to a temporal
phase, hence has weighted thermal integral at most
$P/a^2$. To check the pointwise translate sum,
convolve first with the periodized smooth
reproducing kernel $a^2\check\chi_1(a x)$ with
$\chi_1=1$ on the window. Its absolute translates
on the synthesis grid sum to at most $C a^2$
with the same weight, by rapid decrease and the
spacing $S/N_a\asymp1/a$. Convolution gives row
$P$. The same convolution also passes the integral
bound to the actual sampled thermal lattice:
the weighted sum of the reproducing kernel with
mesh areas $T^2$ is bounded independently of
translation since $Ta=o(1)$. The column in $Y$
area costs $P\eps^2/a^2\le P T^{3/4}$. Opposite
temporal phases do not affect either estimate.
This verifies the ordinary moment requirements
under the stated bulk, grid, band and window
conditions. The weak exponential representation
in Lemma~\ref{lem:spatial} remains a different
input.
\needspace{7\baselineskip}
\subsubsection{Composition with a moving cutoff}
A bound on six moments controls Lemma~\ref{lem:split}.
It leaves open the separate question of a stretched exponential
on the same kernels. For example, atoms at $\pm 2^j e_1$ with
mass $2^{-6j}j^{-2}$ for $j\ge1$ have six moments and infinite
variation with weight $\exp(s|x|^{1/4})$ for each $s>0$.
The next estimate specifies the rate required when cutoffs
depend on the current denominator.

\begin{lemma}\label{lem:rate}
In lattice units at one frequency let $f$ be a real vector
multiplier of fixed dimension, on the plane or a square torus
in position space. Write $a_x$ for its spatial inverse Fourier
coefficients. Assume
\[
  \sum_x (1+|x|)\e^{s|x|^{1/4}}|a_x|\le T^{-b},\qquad 0<s\le1 .
\]
Let $G$ be a compactly supported Gevrey function of order two,
with derivative bounds $C^{k+1}(k!)^2$. Polynomial rescalings
are allowed in $f$ by increasing $b$. For $g=G(f)$ suppose
the ordinary bound
$\sum_x(1+|x|)^r|\check g(x)|\le B'$ is known. Given any
fixed $r,A\ge0$ there are constants $c_*,B_*>0$
such that for $L_s=2+\ell_T+|\log(s)|$ we may take
\[
 s'=c_*\min(T^{B_*},s/L_s),\qquad
 \sum_x(1+|x|)^r\e^{s'|x|^{1/4}}|\check g(x)|
      \le 2 B'+T^A .
\]
Here $0<s'\le s$ and $0<T\le T_0<1$. The constants are independent of the side. The same choice
of rate works for polynomially many parallel operations with
the same bounds.
\end{lemma}
\begin{proof}
Put $n=|x|$ for a shortest representative. To estimate this
coefficient truncate the Fourier series of $f$ at $n/2$,
preserving reality, and the Fourier integral of $G$ at
$R=(s n^{1/4})^2$. On a grid one may split Nyquist terms
symmetrically. Integration by parts $k$ times in a largest
coordinate of the frequency of $G$, with $k$ a small constant
times its square root rounded down, bounds the Fourier tail
by $C\exp(-c\sqrt R)$. On the real domain the combined
uniform error is therefore at most
$C(1+T^{-b})\exp(-cs n^{1/4})$. Its sampled coefficient has
the same bound.

For the truncated functions use the strip of width
$\alpha=c_0s n^{-3/4}$. Since $\alpha|y|\le s|y|^{1/4}/2$
on the retained frequencies, the imaginary part of the
truncated $f$ is bounded by $C\alpha T^{-b}$ by the first
moment. The composite grows by at most
$C\exp(C\alpha T^{-b}R)$ there. For $n\ge T^{-b''}$ and
$b''$ sufficiently large this exponent is at most $\alpha n/4$.
Shifting towards each Fourier coefficient of length at least
$n$ gives decay $\exp(-\alpha |x'|)$ before this growth.
On a grid every alias $x'$ has length at least $n$.
Summing half the decay over the lattice costs
$C(1+\alpha^{-2})$. Put $v=sn^{1/4}$. The logarithm
of this cost is at most $C+8|\log(s)|+6\log(v)$ for
$v\ge1$, since $\alpha=c_0s^4/v^3$. For $v\ge D L_s$
with $D$ sufficiently large this is at most
$c_0v/8$. Thus $|\check g(x)|\le C T^{-b'}\exp(-cs n^{1/4})$
above both thresholds, also after summing the aliases.

Set $N=\max(T^{-b''},[D L_s/s]^4)$. Take $B_*\ge b''/4$
and $c_*$ small enough that
$s'\le\min(cs/4,(\log(2))N^{-1/4},s/2)$. The inner sum costs
$2B'$ on the actual coefficients. By summing annuli the
outer sum costs at most
\[
 C_r T^{-b'}s^{-4(r+2)}\exp(-cs N^{1/4}/2)\le T^A
\]
after increasing $D$ since the logarithm of the
prefactor, including $T^{-A}$, is at most $C_{r,A}L_s$.
Only the tail uses the pointwise estimate.
\end{proof}

A polynomial number of retained frequencies and a polynomial
time integration cost may be included in the tail by increasing
$A$ first. The inner bound must then use the original spacetime
variation on the very same coefficients. If preliminary and
sharp representations agree only on an enlarged test, multiply
both by common inner masks on all slots, including the dependent
one, before this comparison.

Over at most $C(1+\ell_T)$ successive reductions
with initial $|\log(s)|=O(1+\ell_T)$ we may keep
\begin{equation}\label{eq:latticerate}
            |\log(s_{\mathrm{final}})|
              \le C'(1+\ell_T)\log(2+\ell_T).
\end{equation}
Indeed use the largest $B_*$ and smallest $c_*$
needed. With $X=\max(2+\ell_T,B_*\ell_T,|\log(s)|)$,
one reduction increases $X$ by at most $C+\log(2X)$.
This also covers taking a fixed fraction or the
minimum with an earlier rate. The floor $B_*\ell_T$
in $X$ is paid only once. First $\sqrt X$ increases
by at most a constant, so $X=O((1+\ell_T)^2)$.
Substitute this into the increment and sum again.
The first two steps at the initial rate
$s=T^{B_*}$ give $s_1=c_*s/L_s$ and
$s_2=c_*^2s/(L_s L_{s_1})$. Replacing each minimum
by the product of its arguments would instead
charge a fresh power of $T$ at every step.
Two marked occurrences along a shortest path cost at most
$C|x|^2$. Reducing the rate by half absorbs them at cost
$Cs^{-8}$.

For the square root on the inner disk one can avoid a second
composition on an input of size $Q_T$. Put $H=H_{(0,q_Gp)}$.
Before taking a root use the single expression
\[
 \frac{\mu_T(1+\sigma)(\Lambda^2+\sigma)
              -\tau_f^2(\Lambda^2-1)H}
      {H(1+\sigma)(\Lambda^2+\sigma)} .
\]
On a slightly enlarged filter support its value is bounded
below by $cT^{29/32}$ by Lemma~\ref{lem:split} on the
support. For $2K_f<|p|\le3K_f$ the filter vanishes and
$H_e=1+\sigma+O(PT|p|^4+PT^2)$ gives the same bound.
The denominator is bounded below by a power of $T$. The symbols entering the two
polynomials need a polynomial weighted bound as in
Lemma~\ref{lem:rate}. Under this hypothesis the polynomials
have such a bound directly. Localize the positive numerator
and denominator by smooth Gevrey partitions on dyadic intervals
between their polynomial lower and upper bounds. On each pair
of intervals the square root of the ratio is a fixed smooth
analytic function away from zero times the fixed cutoffs and
a polynomially bounded prefactor. The $O((1+\ell_T)^2)$ pieces
are parallel operations. Outside this disk extract the
nonnegative taper before taking the root, including its zeros.
The argument requires Gevrey cutoffs of the specified order
and bounds on the electronic symbols before composition.

The application to the electronic multipliers, including the
estimate on the initial rate at every composition, is given
in Proposition~\ref{prop:weighinput}. There is no assumption of
spatial decay of the final interacting action in that proof.

\paragraph{Locality on the grid and in the bulk.}
We explain why all the moments just used can be kept together
with a weak spatial exponential. The regularity of the initial
profiles is essential here.
For example a profile equal to $\exp(-t^{-1/4})$ for
small $t>0$ and zero to its left is flat at zero.
An absolute Fourier bound with weight
$\exp(\lambda |x|^{1/4})$ at fixed $\lambda>0$
would imply derivative bounds $C^{k+1}(k!)^4$ by
maximizing $r^k\exp(-\lambda r^{1/4})$. This holds
also for a uniform bound along refining momentum
grids, by taking the limit on each finite set of
Fourier indices. Taylor's inequality at zero with
$k$ a small multiple of $t^{-1/3}$ would then give
$C\exp(-ct^{-1/3})$, a contradiction. The regularity
choice below precedes the bulk temperature equation.

\begin{proposition}\label{prop:weighinput}
Use Gevrey-two profiles from the beginning of the construction,
including the pair mask, the taper, the low filter and
the windows above. Assume the
ordinary, unweighted bounded-degree electronic estimates
on the enlarged tests of \eqref{eq:variation}, with the
geometry of Estimate~\ref{est:sector}. Specifically,
at width $t$ use the six-moment bounds $C/t,Cvt,Cv$ on
a sector line, the quadratic increment and the current
quartic. Use the bulk line and reciprocal bounds of
Proposition~\ref{prop:lift}, the ordered ultraviolet
prescription, the ordinary bound on the form, and the band
and dispersion estimates of Section~\ref{loc:5.5}. For the additional
claims concerning the synthesis maps and regular fields assume also
$|r_M|\le TP$, $S_G\ge1$ and the regular radii of
Section~\ref{loc:7.5}. The electronic bounds alone hold throughout
\eqref{eq:window}. Use the ordinary grid comparisons
of that proposition. On the residual interval use
$n_{\mathrm{end}}-h_{\mathrm{e}}=O(g^{-1})$ and, at $j=h=h_{\mathrm{e}}$,
\eqref{eq:sharptests} with $\lambda=0$ on the enlarged
tests, both in bulk and on the grid as proved in
Proposition~\ref{prop:pairgain}. The bound $Cv$ per
list alone would allow an order-one sum over this
interval.
Here $v=C_0\sqrt U$, with the sharper running size retained
in bulk whenever available. Then \eqref{eq:sector}
holds with the spatial weight at a rate satisfying
\eqref{eq:latticerate} in sites. The spatial input of
Lemma~\ref{lem:spatial} follows at a common rate at least
$Q_T^{-1}$ and with enlarged fixed degree bases. In
particular the scalar coefficients at degree $s\ge4$
retain $C^s T^{2-s}$ in microscopic units. The two-leg
kernel has weighted variation at most $C(1+n_{\mathrm{end}}-h_{\mathrm{e}})$.
The latter statement concerns $\Pi_M$, before adding
$g^{-1}$ and the mass shift to the inverse covariance.

For the residual interval $h=h_{\mathrm{e}}\le j<n_{\mathrm{end}}$
put $d=d_h$, $t=d_j$ and $\omega_j=g^2+g\,t/d$.
At the width of use let $A_j$ be the array of
\eqref{eq:variation} for the current ordinary
quartic with six moments and the common spatial rate.
In bulk and on the same grids one can take
\begin{align}
 \sqrt t\,|A_j|_1&\le C\omega_j,\qquad
 \sum_{j=h+q}^{n_{\mathrm{end}}-1}\sqrt{d_j}\,|A_j|_1
 \le C\big((n_{\mathrm{end}}-h-q)_+g^2+g4^{-q}\big),
 \quad q\in\mathbb N_0 .\label{eq:ordinarytail}
\end{align}
The full sum is $O(g)$. This uses the signed current
vertex at each width. The production estimate
\eqref{eq:birthtail} holds at the same spatial rate.
In particular, for fixed $H_1$ and $h\le r\le n_{\mathrm{end}}$,
\begin{equation}\label{eq:higherordinary}
\sum_{i=r}^{n_{\mathrm{end}}-1}\sum_{p\ge6,a} H_1^p
    N_{i,p,1}^{[a]}(\theta,\lambda)
 \le C_{H_1,\theta,\lambda,\delta} g^2
       \big(4^{-\delta(r-h)}+(n_{\mathrm{end}}-r)g^2\big).
\end{equation}
\end{proposition}

\begin{proof}
\emph{The weight and the reset at bounded degree.}
Use the tree length in \eqref{eq:variation}.
For a prescribed slot $x_1$ and $p$ bounded, the sum of
$|x_i-x_1|^{1/4}$ costs at most $(p-1)l$ by the path
inequality, and $l$ is at most that sum.

At bounded degree suppose that an extension on a test
has an ordinary variation bound $B$ with weight
$(1+t\operatorname{\sysr{diam}})^6$, and another extension on
the same enlarged test has preliminary spatially weighted
variation at most $T^{-b_1}$, with rate $\lambda$. Multiply
both on every slot by the same inner masks, equal to one
on the needed test and supported in the enlargement.
The mask of the dependent slot translates the other
relative arguments together. Its inverse is therefore
used just once, with bounded ordinary cost. In fixed
rectangular charts the rescaled masks have derivatives
bounded by $C^{k+1}(k!)^2$ in each coordinate. Integrating
by parts with $k$ a small multiple of the square root of
the largest scaled dual distance gives a bound by the
box volume times
\[
 C\exp[-c(\sqrt{t|x_0|}+\sqrt{t|x_\nu|}
                        +\sqrt{\sqrt t\,|x_\tau|})] ,
\]
where $\nu,\tau$ are the sector normal and tangent.
Absorb $\lambda |x|^{1/4}$ in half this decay at a
fixed cost for $\lambda\le c'T^{1/4}$. Integrate the
time envelope and compare the rotated lattice sum
with its integral on unit squares, retaining the
tangential scale. These integrals cancel the box
volume. Periodization preserves the bound with the
ordinary moments and spatial weight in shortest
distances. One may
use a bounded cover on each sector. Such fixed inner
masks are applied on the final test, never on a carried
slot at every preceding width.

After masking, eliminate the dependent momentum. The two
functions of the independent momenta now coincide
everywhere. They have the same inverse on the lattice
times the time circle, where the temporal masks keep
finitely many frequencies. This also applies on the grid
with time contacts before masking. Write $L$ for the
spatial tree cost. Time distances are at most $\beta/2$,
so the ordinary weight is at most $C T^{-6}(1+L)^{24}$.
For $0<\lambda'\le\lambda/2$, $\lambda' R\le\log(2)$,
splitting the variation of this \emph{one} inverse
at $L=R$ gives
\[
 \int (1+t\operatorname{\sysr{diam}})^6\e^{\lambda'L}\dd |K|
 \le C B+C T^{-6-b_1}\lambda^{-24}\e^{-\lambda R/4}.
\]
Indeed $(1+L)^{24}\exp(-\lambda L/4)\le C\lambda^{-24}$
for $\lambda\le1$. Take $\lambda R$ a sufficiently large
multiple of $1+\ell_T+|\log(\lambda)|$ to make the error
at most $T^A$ for any fixed $A$. Take $A$ large compared
with the powers in the target bounds. This recovers
the ordinary sizes at a loss in log rate bounded by
$C+C\log(2+\ell_T+|\log(\lambda)|)$, with the fixed
bounded-degree comparisons of costs included. Signed
cancellations in the ordinary bound have already occurred
on that inverse. The argument does not assign that
improvement to the separate summands before cancellation.

\paragraph{Induction before and after the pair cut.}
Start with Proposition~\ref{prop:uv} at width one on
the torus and in bulk. Its fixed spatial rate and
six moments apply before the bounded-degree
restriction. In particular the ordered determinant
estimate there includes the discontinuous part.

For clarity the unweighted grid inputs can be used
without any spatial estimate on their differences.
First use Estimate~\ref{est:sector} at rate zero for
the ordinary bulk contraction bounds in
Proposition~\ref{prop:lift}. In its induction each
provisional grid terminal or tree line costs the bulk
allowance up to a fixed factor in unweighted variation.
The long-path test is used on the bulk lift before the
replacements. The replacement terms require only
unweighted variation. The marked comparison follows
after constructing the ordinary lines. As at the end of
that proposition, $C(1+tM)^6$ times each ordinary
difference restores the six moments since $Mt\gg1$,
$\beta\le CM$. The restriction of the bulk inverse
periodizes without a loss. The Gram estimate on the
grid follows also by counting mesh boxes of sizes
$t,t,\sqrt t$ and using the pointwise Fourier bound
$C/t$. This completes the ordinary inputs first.

Now suppose the current terminals and numerical
lines through the integration at $t$ have the spatial
weight. Apply the first bound of \eqref{eq:sector}
with $F=1$ for the quadratic and $F=3$ for the quartic.
One fixed list costs no more than the indicated row.
At this stage we need only a polynomial preliminary
bound on the next two kernels. The increment sums
are bounded by $Cvt,Cv^2$, respectively. The quartic
has also its identity part. Even adding absolute
creation costs once over at most $1+n_{\mathrm{end}}$ widths
would suffice for the preliminary bound.

Compute these outputs on the \emph{outer} boxes at
$t/4$ for their next use. They fit inside the preceding
evaluation domains by the nesting proved above.
One refinement at bounded degree costs a fixed factor
and the moment weight at $t/4$ is smaller. Project
both estimates to the same inner masks there. The
reset recovers $Cvt$ for the new quadratic and $Cv$
for the \emph{full} current quartic, with the constants
determined by the sharp estimates and the masks alone.
In particular the previous reset constant is never
iterated on the identity. At the endpoint evaluate only
the requested outputs.

To construct the next line, assemble the masked
quadratic increments on the support of the preceding
profiles. At one frequency these local extensions can
be joined by a Gevrey partition at their own widths.
At a fixed frequency each quadratic increment at
width $d_l$ costs $Cvd_l$ locally with six moments
and hence $Cv$ with one spatial displacement since
$|x|\le d_l^{-1}(1+d_l|x|)^6$. The temporal phase
has modulus one. Sum $O(d_l^{-1/2})$ boxes at this
label and then use $\sum_{l\le j}d_l^{-1/2}\le C t^{-1/2}$.
Thus including the finite-range dispersion, division
by $t$ and the local profile products, the spatial
input norm of Lemma~\ref{lem:rate} is polynomial
in $1/T$ in bulk and on the grid. The profiles used
here were restored on their own boxes.
Construct the bulk running mask from the preceding
denominator. For the new product $c_j n_j$ use
the current localized $n_j$ on its support. Form the
new denominator by adding these products, without
iterating a bound for unlocalized products across
all widths. For the numerical inverse use a smooth
Gevrey extension of the reciprocal of the rescaled
denominator on the line support, cut off away from
zero and outside a fixed enlarged range. The lower
bound on this support is in width units. The grid
uses the restricted bulk masks and its own denominator.
These are a bounded number of successive compositions
at each width. For each, the ordinary bound on the
same inner masks is available from the line estimates.
Use Lemma~\ref{lem:rate} at fixed frequency, then the
bounded-degree reset in spacetime, allowing polynomial
costs for frequencies in the preliminary bound. This
gives the weighted $C/t$ with the original Gram bound.
No recursion calls on a subsequent line. The resets
above cost at most a fixed factor times
$2+\ell_T+|\log(s)|$ in inverse rate at incoming rate $s$.
The Gevrey masks can impose the fixed ceiling $cT^{1/4}$.
All boxes at one width are treated in parallel, and the
products use the minimum rate by subadditivity.
Thus \eqref{eq:latticerate} applies to the whole
ordinary induction. A marked tree uses this common
rate unchanged on its lines and terminals.

\paragraph{The form at the fixed frame.}
Interrupt the preceding induction at the bulk frame $J$
in \eqref{eq:form}. After masking on the four
slots of the quartic, fix $(K_\theta,-K_\theta)$ and
restrict the other pair to $(k,-k)$. The spatial frequency
dual to $k$ is $x_1-x_2$, controlled by the tree path
between these slots. The remaining phases have modulus
one. Integration against $\sqrt{B_U}u/g_J$ costs
$C/g_J$ by Cauchy--Schwarz and normalization of the
eigenvector. This is polynomial in $1/T$. Sum the
angular charts for this preliminary estimate. Use the
ordinary form estimate on the same projection in each
free box for the reset. The tests can be localized at
width $d_J$, equal to one on the remaining fermion
supports, preserving the smaller derivative cost in
units of $d_{h_{\mathrm{e}}}$. Conjugate reflection preserves
the cost. In $F^{\mathrm{ev}}(Q-k)$ a displacement in the
form translates two arguments, so the cost increases
by at most a fixed factor in the exponent. The mask
$\zeta$ is applied once to the pair. This supplies the
bare pair in the relative norms, and also a polynomial
global row after summing the boxes. Inserting the
quartic built from two such factors at $h_{\mathrm{e}}$
costs $Cg$ locally. Continue with the modified ordinary
quartics of Proposition~\ref{prop:pairgain}, keeping the open
higher children across that width. The proof uses no
spatial regularity of an arbitrary off-curve extension
of $u$.

\paragraph{Ordinary and marked rows on the actual grid.}
Apply the bounded-degree comparison with identical
slot masks and error $T^3$ to the two extreme parts
of $V_h$ in \eqref{eq:sharptests}. The transfer masks
obey the same Gevrey estimate as the slot masks.
One reduction in parallel suffices since the rough
weighted bound on $V_h$ is already available.
Use \eqref{eq:thinlists} at every width, and repeat
the proof from \eqref{eq:cutrows} with the weighted
higher inputs at $h$ and the constructed lines.
The tree weight multiplies at the same rate on each
contraction. Thus \eqref{eq:birthtail} holds with
both weights. This also proves \eqref{eq:sharptests}
and, by summing $\omega_j$, \eqref{eq:ordinarytail}.
For \eqref{eq:higherordinary} sum the tail following
\eqref{eq:birthtail} with $k=a\ge2$ and $p\le 2a+2$.
The sum is geometric for small $g$, even after the
degree weight. Both tails vanish at exhaustion.
The estimates \eqref{eq:returninterval} through
\eqref{eq:returnorders} now apply in the joint weight
on the actual grid. All ordinary denominators were
fixed before this last step.

For transport apply \eqref{eq:fixedslotrow} with
the one-sector array ($F=1$) before integrating the
joining line. For scalars use \eqref{eq:fixedslotcolumn}
after the change of units following \eqref{eq:Zpair}.
A regular input
$Y_*=\tau_f f+H_Iu$ costs at most $P T^{3/2}R_+$
per occurrence in microscopic units with its
weighted row, established below independently from
the scalar coefficients before substitution.
Put $A_{\mathrm{reg}}=P T^{3/2}R_+$. Split the row
$\epsilon_1'$ of Lemma~\ref{lem:transport} into
zero and positive commuting degree before substitution.
At width $t=d_j$ one has
\begin{equation}\label{eq:childrows}
 \epsilon_{1,j}^{(0)}\le C_{H_1}\omega_j,\qquad
 \epsilon_{1,j}^{(+)}\le C_{H_1}A_{\mathrm{reg}}/t,\qquad
 \sum_{j=h}^{n_{\mathrm{end}}-1}\epsilon'_{1,j}
       \le C_{H_1}(g+P\sqrt T R_+).
\end{equation}
Indeed the quartic contributes $H_1^4\sqrt t\,|A_j|_1$.
Higher unmarked degrees cost $O_{H_1}(g^2)$ even
summed over the entire interval, by
\eqref{eq:higherordinary} at $r=h$ and $\theta=0$.
For the marked rows the two geometric ratios
are $CH_1^4g$ and $CH_1^2 A_{\mathrm{reg}}/t$ by
$p\le4a+2s$ at order $a$ with $s$ marks. Sum
$t^{-1}$ for $O(T^{-1})$. A clipped displacement
of size $\delta t$ adds $C_{H_1}\delta$ only to
the positive-degree bound at that step. This extra
term is excluded from the sum in \eqref{eq:childrows}.

At a scalar output sum the ordinary orders first.
For $s\ge4$ use
\[
  \sum_{j=h_{\mathrm{e}}}^{n_{\mathrm{end}}-1} d_j^{2-s}
       \le d_{n_{\mathrm{end}}-1}^{2-s}/(1-4^{2-s}).
\]
At $s=2$ sum one constant per width.
At $n_{\mathrm{end}}$ the residual field is exhausted, and the action
is the negative logarithm of the integral defining $p_0$
above \eqref{eq:Zpair}, up to a constant. Thus
$H_{0,2;n_{\mathrm{end}}}=-\Pi_M$, giving the asserted bound. In particular no
weighted estimate of the grid \emph{difference} has
been inferred from its ordinary bound.

\paragraph{From this quadratic to the two synthesis maps.}
At fixed frequency extend $\Pi_M$ with its pair masks,
and set $S_0=\one_{Q_0=0}(\mu_T-r_M)-\Pi_M$ on the
entire spatial grid. There is no sharp rectangular
indicator. The symbol $H_Q=g^{-1}+\kappa^2 S_0$
and its first displacement moment have polynomial
weighted variation. Indeed the scalar argument kept
the ordinary sixth moment in thermal units, and
$\kappa$ has the fixed rescaled profile. The same
is true of the two polynomial arguments of the
quotient following Lemma~\ref{lem:rate}, since
$\sigma$ is a trigonometric polynomial with
coefficients of polynomial size.

Take a Gevrey mask $\psi=1$ through $2K_f$, zero
beyond $3K_f$. With numerator $N_0$ and denominator
$D_0$ of that quotient the static root in $Y$ units is
\[
     \psi\sqrt{N_0/D_0}
       +(1-\psi)\sqrt{\mu_T}\,\kappa H_Q^{-1/2}.
\]
Use the dyadic extensions there before multiplying
by $\psi$. On the overlap $\tau_f=0$ and $\kappa=1$,
so both formulas agree. For nonzero time frequencies
partition the modulus of $H_Q$ dyadically, using the
analytic branch on a fixed enlargement of the closed
right half of each rescaled annulus. Take the taper
outside the root on both signs. The bands used here
are interior to the spatial momentum zone. A shift to
the nearest lattice centre of a packet leaves a phase
of displacement at most one lattice spacing in each
coordinate. With a fixed interior cutoff equal to one
on the band this phase has uniformly bounded Gevrey
seminorms. For these applications of Lemma~\ref{lem:rate}
a rough ordinary bound suffices. The tail in its proof uses
only the input bound. In the disk of radius $N$ of that proof
each coefficient is at most the supremum $T^{-b}$ of the
localized function. Thus the disk costs at most
$CT^{-b}(1+N)^2\le Q_T$ by \eqref{eq:latticerate}.
Apply Lemma~\ref{lem:rate} and sum over
these parallel charts. The inverse rate still costs
at most $Q_T$ since there are only $O(1+\ell_T)$
successive reductions, including the preceding
electronic widths. For the polynomial preliminary
bound in a composition one can always spend half
the rate on a first moment when a sixth ordinary
moment is retained with the weight, simply using
$1+|x|\le T^{-1}(1+T|x|)^6$.

Each individual column now costs at most $Q_T$
with the weak weight, since $S/N_a$, the measure
conversion and the normalization of the waves
cost at most powers of $1/T$. At a fixed observation
point the pointwise estimates follow from these
absolute lattice sums with at most an inverse mesh
area. Sum over the centres at half the rate using
the density bound preceding Lemma~\ref{lem:spatial}.
This gives row and column costs $Q_T$ after
enlargement. For the very same entries put
$r=\eps\dist_S(y,y_i)$, let $L$ be the quarter
power of their lattice distance and take
$\theta=(1+\log(Q_T))^{-1}\le1/2$. Then
\[
 (1+r)^3\e^{\theta\lambda L}
  \le [(1+r)^6]^{1-\theta}
           [\e^{\lambda L}]^\theta .
\]
H\"older with the absolute sixth moments just
proved for the packets costs $B^{1-\theta}Q_T^\theta
\le C B$ for the ordinary upper bounds $B=P$
and $B=P\eps^2/a_i^2$ in $Y$ units. Here $Q_T$ was
chosen large enough that $|\log(B)|\le\log(Q_T)$.
The low filter obeys the bounded row and column
estimates directly by rescaling its Gevrey profile.
Conversion to cell distances changes only fixed
constants for fixed matching parameters. This
proves the joint assertion on the same rows.
\end{proof}

\paragraph{Combining the two estimates.}
When the two estimates are needed on the same error term we
obtain, for every even $s\ge2$,

\begin{equation}\label{eq:jointimages}
 \|\delta_M H_{0,s;n_{\mathrm{end}}}\|_{\mathrm{TV},anch}
    +T^{2-s}(|r_M-r|+|b_M-b|)
   \le C^s T^{2-s}S^{-6}\exp(-M^{1/4}/Q_T).
\end{equation}
Here $Q_T$ may grow as $\exp[(1+\ell_T)^C]$.

The constants are independent of the integer $M$. The coefficient
$b_M$ here uses the same $2T^2$ normalization as in the bulk.
We can now repeat the comparison of
Proposition~\ref{prop:lift} using the spatial
weights of the bulk inputs just obtained. We prove
that each occurrence of $e_j$ in the resulting
error bounds can be replaced by
\[
\widetilde e_j=(Md_j)^{-6}
                         \exp(-\sigma_{\mathrm{im}} M^{1/4}).
\]
Here $\sigma_{\mathrm{im}}$ can satisfy \eqref{eq:latticerate}.
Reducing it to $1/Q_T$ gives the stated weaker version.
The sixth moment is kept in this comparison.
A spatial estimate alone, with an unspecified
prefactor at fixed temperature, could change
the summability of the ordinary orders.

Use the common electronic rate $\lambda$ of
Proposition~\ref{prop:weighinput}, capped at $cT^{1/4}$.
Take $\sigma_{\mathrm{im}}\le 3^{-1/4}\lambda/2$, a fixed
fraction chosen also for the line masks below.
For a lifted tree let $D$ be the sum of the
\emph{spatial} diameters of the terminals and
the spatial lengths of the tree edges. The joint
weight in \eqref{eq:variation} bounds the
product $(1+d_jD)^6\exp(\lambda D^{1/4})$ from
above, by the path inequality and subadditivity.
Thus $D>M/3$ costs $C\widetilde e_j$ against this
weight. This bound uses only the factors already
integrated in the ordered estimate.

On $D\le M/3$ we need a pointwise estimate for a
bulk minor entry $L_t$ of width $t\ge d_j$ with
its two sector masks. On their intersection use
a rectangular Gevrey cutoff equal to one on the
support, with widths $Ct,Ct,C\sqrt t$ along the
frequency, normal and tangent axes. A bounded
number of boxes suffices. Use the auxiliary angular
partition obtained by periodizing translates of a
fixed Gevrey-two bump at the angular mesh and dividing
by their sum, with a constant partition on the broad
strip. The denominator is bounded away from zero in
mesh units and only boundedly many terms overlap.
On a rescaled sector the angular coordinate divided
by the mesh has bounded positive-order analytic
derivatives with a common radius since the annulus
stays away from the spatial origin. Thus the two masks
cost a constant after localization by the same
rescaled mask estimate as in
Proposition~\ref{prop:weighinput}. Consequently
the inverse of the localized line has joint weighted
variation $C/t$. The inverse of the extra cutoff has
weighted supremum at most $Ct^{5/2}$ with the same
sixth power and the reduced spatial rate. Indeed
use the stretched exponential of the three scaled
dual distances in that proposition, retaining half
for summing time images. The sum is bounded since
$t\beta\gtrsim1$. Multiplication by the extra cutoff
leaves the entry unchanged. Convolution and the
triangle inequality now give, uniformly in time,
\[
 |L_t^\vee(x)|\le C t^{3/2}
 (1+t|\mathbf x|)^{-6}\exp(-\lambda|\mathbf x|^{1/4}).
\]
For $|\mathbf x|\le M/3$ each nonzero translate has
length at least $2M|\nu|/3$. Extract the common
exponential and sum $|\nu|^{-6}$. The resulting
$C t^{3/2}\widetilde e_j$ has the full Gram power.
The ultraviolet contact has no nonzero spatial image
here. The remainder estimate in
Proposition~\ref{prop:uv} pays both weights at
width one, and the long tree estimate also applies
before the ultraviolet order sum.

Apply \eqref{eq:minorsegment} to these images.
The gain was paid once in the term with restricted
bulk inputs. In a replacement term telescope one
input difference, estimating the others by their
original bounds. The series in \eqref{eq:gridshellsupport}
uses its original small ratio after the first error.
The common exponential is independent of every label.
Thus the sums of $e_l$, $d_l e_l$ and the delayed
return sum in that proof have exactly the same ratios
with $\widetilde e_l$. The one changed input costs at
most a linear number of choices in the slot count,
already allowed in the fixed bases. In particular
the scalar error per increment is
$C^s d_j^{2-s}\widetilde e_j$ in anchored variation
before testing the remaining arguments. Summing
proves \eqref{eq:jointimages}. This argument also
improves the ordinary errors in
Proposition~\ref{prop:lift} by the common exponential.
So far no spatial weight on a grid difference has
been used.

\paragraph{Keeping all output positions.}

In fact the image gain and a spatial weight can be
used together. Write
\[
  \rho_M=\exp(-\sigma M^{1/4}),\qquad
  E_{j,u}=\rho_M(Md_j)^{u-6},\qquad 0\le u\le6,
\]
with $\sigma$ a sufficiently small fixed fraction
of $\sigma_{\mathrm{im}}$, still satisfying \eqref{eq:latticerate}.
Use \eqref{eq:variation} at $(t,u;\sigma)$,
$t=d_j$, also inside the sector sum $|\cdot|_1$.
On the tests of Proposition~\ref{prop:lift} one has
\begin{align}
 \|\delta_M\Lambda_j\|_{t,u;\sigma}
       &\le C v^2 E_{j,u},\nonumber\\
 \|\delta_M n_j\|_{t,u;\sigma}
 +\|\delta_M D_j\|_{t,u;\sigma}
       &\le C v t E_{j,u},\nonumber\\
 t\|\delta_M s_j\|_{t,u;\sigma}
       +|\delta_M Y_j|_{1;t,u;\sigma}
       &\le C v E_{j,u}.
 \label{eq:jointmesh}
\end{align}
The return $Y_j$ is included on the residual interval.
Indeed all these representatives have at most four
positions. On the torus a star from one position
costs at most $C_0 M^{1/4}$. Reserve $(1+C_0)\sigma$
in the preceding exponential, reducing $\sigma$ also
to at most half the bulk rate. Since $\beta\le CM$
and $Mt\gg1$, restoring the moment costs $C(Mt)^u$.
This is done once after the return sum. Use the
supported line of \eqref{eq:gridshellsupport} with
either one or both end masks.

For unbounded degree the star would spend the rate
once per slot. Instead use the union of terminal and
joining trees in Estimate~\ref{est:sector}. On long
lifts half their rate still pays the image gain. On
short lifts the chord supplies that gain separately.
In either case the union pays the projected output
length at rate $\sigma$, with the anchor fixed before
projection. This includes the initial higher vertices
at ultraviolet order $q$, with relative cost
$C^q M^{-6}\rho_M$. At a replacement retain the
spatial weight on all joining lines and terminals.
Use \eqref{eq:jointmesh} at $u=0$ on a changed
bounded input and the preceding ultraviolet estimate
on a changed higher input. Unchanged factors use their
bulk bounds plus these errors. Only the entry bound
is needed for a changed chord. Keep the same bulk
support lists throughout, with equality required
only on the conserving tests. The diameter including
time is at most $CM$ regardless of degree, so restore
its moment once on the final projection. In particular
the scalar sum above gives
\begin{equation}\label{eq:weightedscalar}
 \|\delta_M H_{0,s;n_{\mathrm{end}}}\|_{T,u;\sigma}
       \le C^s T^{2-s} S^{u-6}\rho_M
       \qquad(s\ge2\text{ even}).
\end{equation}

For the nonscalar children $K_{j;p,s}$ of
\eqref{eq:childrows} before substitution, fix any
one fermion slot. With $A\ge0$, $z=A/t$, put
\[
 \Delta_j(A,u)=t^{-5/2}
 \sum_{p\ge2,\ s\ge0}(H_1t^{3/4})^p A^s
            |\delta_M K_{j;p,s}|_{1;t,u;\sigma}.
\]
For fixed $H_1\ge1$ and sufficiently small $v,z$,
\begin{align}
 \Delta_j(0,u)&\le C_{H_1}v^2 E_{j,u},\nonumber\\
 \Delta_j(A,u)-\Delta_j(0,u)
       &\le C_{H_1}(vz+z^2)E_{j,u}.
 \label{eq:openimages}
\end{align}
Indeed the same union with this slot as origin gives
\eqref{eq:sector} at $F=1$ times $E_{j,u}$
with enlarged fixed bases, since every changed width
$d_i\ge t$ has $e_i\le e_j$. For the current quartic
use \eqref{eq:jointmesh} per list and cancel the
$Ct^{-1/2}$ lists by the factor $\sqrt t$. Higher
unmarked terms have $a\ge2$ and the quadratic has
been absorbed. For $s=1,p=2$ use the full return
difference, whose bare part vanishes. For $s=1,p\ge4$
at least one ordinary vertex is needed. With $s\ge2$
allow $a=0$. Now $p\le4a+2s$ gives geometric sums
in $CH_1^4v$ and $CH_1^2 z$. In particular, even
with fixed enlargements of $A_{\mathrm{reg}}$ one has
$z=o(g^2)$. At $u=0$ this gives
\[
 \sum_{j=h}^{n_{\mathrm{end}}-1}\Delta_j(A_{\mathrm{reg}},0)
       \le C_{H_1}g^2 S^{-6}\rho_M
\]
by summing the sixth powers towards the last width.
At $u=6$ the extra quartic row is $O_{H_1}(g^2\rho_M)$,
compatible with \eqref{eq:ordinarytail}.

\paragraph{Propagation of a change in the electronic arrays.}

On the same grid at the regular background compare
the normalized maps $\mathcal T_j^M$ of
Lemma~\ref{lem:transport} with the connected series
$\mathcal T_j^{\mathrm{res}}$ using periodized bulk children
and lines. Keep all masks, the insertion, synthesis
and radii fixed. Only the first series needs to come
from an actual flow. Compose from $a$ through $b-1$
in increasing order, $h\le a<b\le n_{\mathrm{end}}$.
Let $\|\cdot\|_j$ be its integrated norm with $t=d_j$, using the scalar norm at exhaustion.
Allow the weight $\exp(\sigma l)$ on all retained
positions, reducing $\sigma$ if needed. Prescribed
roots may be identified for this weight. Use either
unit weights on the ordinary child counts or the
absolute sum with $\mathcal D(\mathbf k)=\prod_j(c_1/\omega_j)^{k_j}$,
where $k_j$ counts the ordinary children at their step of use,
with their coefficients already formed. Fix the degree bases
before choosing $c_1$ small. Indeed \eqref{eq:childrows} gives
a weighted row $O(c_1)$ on a regular input. On a clipped input
count only the children of zero commuting degree, leaving the
other terms in the original small row.

Write $I_+$ for the positive fermion degrees.
Put $r=2$ for an even insertion and $r=1$ for an
odd one, using a Grassmann source for odd parity.
For $q=1/\sqrt2$ and any fixed $q<\gamma<1$,
\begin{equation}\label{eq:segmentprice}
 \|(\mathcal T^M_{[a,b)}-\mathcal T^{\mathrm{res}}_{[a,b)})I\|_b
 \le C E_{b-1,0}\|I_+\|_a
 \begin{cases}
  g\,q^{r(b-1-a)} &\text{at unit weights},\\
  \gamma^{r(b-1-a)} &\text{with }\mathcal D .
 \end{cases}
\end{equation}
In particular the even estimate uses $1/2$ per
preceding step at unit weights.

To prove this choose the degree bases as in
Lemma~\ref{lem:transport}, with its binomial bound
at most $\gamma^p$ on degree $p$, then $c_1$ and
$U$ small. The bound holds on both sides by
\eqref{eq:childrows} and \eqref{eq:openimages}.
Joining lines and child trees pay the entire output
tree. At a single step telescope the children, tree
lines and remaining determinant. Relative to the
fixed row and line allowances the costs, besides
$E_{j,0}$, are bounded by
\[
 \begin{array}{c|cc}
     &\text{child}&\text{line}\\ \hline
   1 & C_{H_1}g^2 & Cg\\
   \mathcal D & C_{H_1}c_1 g^2/\omega_j & Cg .
 \end{array}
\]
Here the child allowance is a fixed small constant
in the normalized norm. Use \eqref{eq:jointmesh}
for the tree line and the common density after
\eqref{eq:gridshellsupport} for the determinant.
The latter costs one choice per contracted pair,
including contractions within the root when there
are no children. All choices fit fixed enlargements
per child and per consumed slot before fixing the
bases. There is no cost on a surviving slot. Scalars
are fixed by both maps. This proves the one-step
difference bound.

For propagation to the step of change project each
earlier output onto positive degree. Parity is
preserved, so the weighted bound is $\gamma^r$.
At unit weights and input degree $r$ the only
positive output without children keeps every slot.
It costs at most $q^r$. For $p\ge r+2$ the entire
term without children costs at most
$(q+C/L')^p\le q^r$ for large fixed $L'$.
Terms with a child cost at most $C\omega_j$ uniformly
in $p$. Indeed the ordinary row is $O(\omega_j)$
since $A_{\mathrm{reg}}/t=o(g^2)$. Extract one power
of this row in the binomial sum and bound the
remaining series at a fixed small row. Consequently
the positive part after $j-a$ steps costs at most
\[
  \prod_{i=a}^{j-1}(q^r+C\omega_i)
       \le q^{r(j-a)}\exp(C'\textstyle\sum_i\omega_i)
       \le C'' q^{r(j-a)}
\]
by \eqref{eq:ordinarytail} and $n_{\mathrm{end}}-h=O(1/g)$.
After the change use the full contraction, since its
scalar output persists. Thus for two steps the sum
at unit weights costs $Cg(E_{a,0}+q^r E_{a+1,0})$.
In general for $\theta=q^r$ or $\gamma^r$,
\[
 \sum_{j=a}^{b-1}\theta^{j-a}E_{j,0}
 \le \frac{\theta^{b-1-a}E_{b-1,0}}{1-4^{-6}/\theta}.
\]
This proves \eqref{eq:segmentprice}. A scalar added
outside these maps has no such attenuation.

\needspace{7\baselineskip}

\subsection{The fermionic determinant at arbitrary fields}\label{loc:7.3}

Our aim is \eqref{eq:strong}. For each failed Gaussian coordinate
we want a factor $\exp(-A_F)$. Near a hole $B_a$ we can afford
growth in the squared distance $D_{a,0}^2$, provided its
coefficient stays strictly below one. This margin will be used
in Section~\ref{loc:10} when we integrate the low field.
The difficulty is to keep it even if the remaining fermion
determinant is zero.

Write $\mathcal W=\mathcal W_0$ for the integrand in
\eqref{eq:Zpair} and use $\Delta=T^{3/2}v_Y/\sqrt c$ for the
conversion to microscopic units. The scalar in the exponential
of $p_0$ has quadratic part $\mathcal Q(w)=\sum_Q\Pi_M(Q)P_Q(w)$.
For the moment we consider an arbitrary regular argument $y$
and a displacement $z$ in the two signs. We write
$b_s=d_i=K_s T$ for the stop, and $E_>=e_i$ in \eqref{eq:loss}.
The projections throughout this proof use a single radius in
the two signs, as in Section~\ref{loc:7.1}.

\paragraph{Successive changes of argument.}

\begin{corollary}\label{cor:clip}
Use the one-prescription estimate of
Estimate~\ref{est:sector} at successive widths with
$2\le p\le4a+2s$ open slots and $s\ge1$ marks.
There are at most $Ct^{-1/2}$ sectors.
Assume the majorants before substitution are translation
invariant with any marked position available as origin.
Write $W_j$ for the nonscalar part of the logarithmic weight
at width $d_j$ and $L_j$ for the scalar increment at that
step, with the same unmarked absorptions throughout. Use
the actual bare linear mark at entry.
On arguments of absolute pointwise size at most $C_0\delta t$,
the nonscalar marked log weight satisfies
\[
 |W_j(u)-W_j(v)|_{t,L',\bullet}
 \le C_{L'}t\int\sum_\pm |u^\pm-v^\pm|_\bullet .
\]
Let $b_s=d_i=K_s T$ be the stop and $z_j$ the radial projection
of a fixed displacement $z$ to radius $\delta d_j$, in the norm
$|z|^2=(|z^+|^2+|z^-|^2)/2$. For a regular series $y$ with
$\sup |y|_\bullet=o(b_s)$, successive changes of argument from
$y+z$ to $y+z_i$ cost at most
$\exp(C_\delta E_>)$ in the transported insertion norm, where
$E_>=\int(|z|^2-|z_i|^2)$. This assertion requires
Lemma~\ref{lem:transport} for the unchanged backgrounds.
\end{corollary}
\begin{proof}
\emph{Evaluation after radial projection.}
On the finite electronic torus fix the signed momenta
$k_b$ of the $p$ surviving fermions in their tests.
For the relative measure $\dd K(X,Y)$ of one list with
$s$ commuting slots, restore the origin $z$ and push
\[
  \exp\biggl(-\ii\sum_{b=1}^p k_b\cdot(z+X_b)\biggr)
             \dd z\,\dd K(X,Y)
 \quad\text{to}\quad (z+Y_1,\ldots,z+Y_s).
\]
The common time phase is periodic since $p$ is even.
Testing on characters of the commuting variables gives
zero off the conserving plane by integration in $z$,
and the physical coefficient times the volume on it by
Estimate~\ref{est:sector}. This includes $p=0$, with
one commuting position as origin. Only finitely many
coefficients survive the original masks. The resulting
measure has that Fourier density, since the linear span of
characters is dense in the continuous functions by
spatial inversion and time convolution with Fej\'er
kernels. Hence the identity extends to bounded Borel
arguments even with contacts in $K$. Variation estimates
use $K$ before the push-forward. No frequency restriction
on the projected fields or second mask is needed.

Telescope one mark before taking the norm. By
\eqref{eq:fixedslotcolumn} its cost is its $L^1$ norm.
The first sector costs $Ct^{-1/2}$. The power left is
$t^{3p/4-1/2+e(p,1)-s}=t^{2-s}$. The remaining $s-1$ marks
cost $(C_0\delta t)^{s-1}$. The choice of slot contributes
$s$, and $(L')^p\le \max(1,L')^{4a+2s}$. Both series converge
for small $\delta,g$ at fixed bases. The initial difference
of the bare linear terms needs no bound on $z$.

Writing $\mathcal T_j(w)$ for the normalized insertion map
of the lemma at argument $w$, set
\begin{align*}
 I_h&=\exp[W_h(y+z)-W_h(y+z_h)],\\
 I_{j+1}&=\big(\mathcal T_j(y+z_j)I_j\big)
  \exp[W_{j+1}(y+z_j)-W_{j+1}(y+z_{j+1})].
\end{align*}
Concatenation is submultiplicative.
The factor four between consecutive clipping radii is included
in $C_0$. With $r=|z|$, $r_j=\min(r,\delta d_j)$ and $h=h_{\mathrm{e}}$,
\[
 d_h(r-r_h)+\sum_{j=h}^{i-1}d_{j+1}(r_j-r_{j+1})
 \le\delta^{-1}(r^2-r_i^2)
\]
pointwise, by factoring each difference of squares. This proves
the bound without accumulating a factor per scale. The scalar
increments $L_j$ are separate. If $p_I$ denotes the Wick integral
with insertion at the stop in the original zero-field normalization,
the exact identity is
\[
 p_0(y+z)=p_{I_i}(y+z_i)
 \exp\biggl\{\sum_{j=h}^{i-1}
 [L_j(y+z_j)-L_j(y+z_i)]\biggr\}.
\]
At each step the denominator of the transported insertion
restores the unchanged step and the new nonscalar difference
changes its argument for the next integration. This proves the
identity by induction, including at a zero of the low numerator.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Integration of the remaining fermions}
The next identity separates a small-field logarithm from an
expectation which is a polynomial after multiplication by its
determinant. Its usefulness is that we may vary the former
analytically even at a zero of the latter.
Use the up annihilator and down creator as the two
column entries, with the opposite slots in the row.
Interchanging the two Grassmann variables changes
$\mathbb E(\psi_i\bar\psi_j)=C_{ij}$ to
$\mathbb E(\bar\psi_i\psi_j)=-C_{ji}$.
Thus in reversed Nambu coordinates the second block
of each covariance is the negative transpose, with
reflected momentum. Denote the linear matrix of
the source by $U(w)$ in this subsection only. Its sign
in the exponent is $-\bar\psi U(w)\psi$. The two terms of the
arithmetic form place $F^{\mathrm{ev}}$ on opposite sides of a
multiplication by the masked field. Apply the mask \emph{after}
each projection of the field. Write $C_H$ for the sum of the
high numerical lines from $h_{\mathrm{e}}$ up to but excluding $i$,
$C_L=L_L R_L$ for the covariance with denominator held at $i$
and $C_{\mathrm{tot}}=C_H+C_L=L_*R_*$. Each half has modulus the
square root of the corresponding absolute multiplier. Thus
\[
 V_H(U)=U(I+C_HU)^{-1},\quad A_L=R_L V_H(U(w))L_L,\quad
 G_L=R_L V_H(U(w_c))L_L .
\]
The two arguments $w,w_c$ need only be in the respective high
and low convergence domains. Require $I+C_HU(w)$ and $I+G_L$
invertible, as follows from $C\|w\|_\infty/b_s<1$ and
$C\|w_c\|_\infty/T<1$ with sufficiently large fixed $C$.
Set $B_c=(I+G_L)^{-1}(A_L-G_L)$.

\begin{lemma}\label{lem:low}
Removing the free high scalar and the path $V_H(U(w))$ from
the high integration leaves a scalar exponent $E(w)$ and a
nonscalar interacting exponent $J_i(w)$ including the entire
ordinary nonscalar interaction. Use the normalization
by the zero-field integral, with $E(0)=0$. Write
\[
 Z(w,v;\psi)=\mathbb E_{C_L}
  \exp[-\bar\xi V_H(U(v))\xi+J_i(w;\xi)],\qquad \xi=\psi+\xi'.
\]
Here $\xi'$ is the Wick variable, $Z_f$ omits $J_i$, and
$Z_I$ includes a multiplier $I(\xi)$ in the integrand of $Z$.
Using the same table of unmarked absorptions for both arguments,
\[
 p_I(w)=\e^{E(w)}\det(I+C_HU(w))Z_I(w,w;0)/Z(0,0;0).
\]
Let $F$ be the constant part of
$\log\bigl(Z/(Z_f Z(0,0;0))\bigr)$ at $(w,w_c)$, $\Psi$ the nonscalar
part, and $I^\sharp(\psi)=Z_I(w,w_c;\psi)/Z(w,w_c;\psi)$.
Assume the small-background
quotients exist. With $X_c=(I+B_c)^{-1}-I$ one has
\begin{align}
 p_I(w)={}&\e^{E(w)+F}\det(I+C_H U(w))
       \det(I+G_L)\det(I+B_c)\nonumber\\
 &\hspace{12mm}\cdot
 \mathbb E_{L_L(I+G_L)X_c R_L}\,[I^\sharp\e^\Psi].
 \label{eq:completion}
\end{align}
The product with the last determinant extends to singular
$I+B_c$ without dividing by the large-field integral.
\end{lemma}
\begin{proof}
For any matrix $V$, Gaussian completion with a residual test
gives determinant $\det(I+C_LV)$ and free exponent
$-\bar\psi V(I+C_LV)^{-1}\psi$. The translated tests are
$(I+C_LV)^{-1}\psi$ and $\bar\psi(I+VC_L)^{-1}$ and the new
covariance is $(I+C_LV)^{-1}C_L$. This follows by adding
independent linear Grassmann sources to the quadratic integral,
completing the square and extracting their coefficients.
Singular $C_L$ follow by continuity before dividing by the
determinant. The same calculation gives the free high path
and scalar with $C_H$.

The difference of completed low covariances at the two arguments is
\[
 L_L[(I+A_L)^{-1}-(I+G_L)^{-1}]R_L
    =L_L X_c(I+G_L)^{-1}R_L.
\]
Undoing the two translated tests at $w_c$ changes this to
$L_L(I+G_L)X_c R_L$. Indeed the left inverse test map
sends $L_L$ to $L_L(I+G_L)$ and the right one sends $R_L$
to $(I+G_L)R_L$. Apply addition of Wick covariances to
$Z_I/(Z_f Z(0,0;0))=\e^{F+\Psi}I^\sharp$ at $w_c$. This proves
\eqref{eq:completion}. The free determinants multiply to
$\det(I+C_{\mathrm{tot}}U(w))$ since
$(I+G_L)(I+B_c)=I+A_L$ and
$(I+C_L V_H(U))(I+C_HU)=I+C_{\mathrm{tot}}U$.
For each monomial of the insertion together with all
its vertices, order the Grassmann variables once.
Only equal total numbers $j$ of rows and columns survive.
Write $S,H$ for their evaluation matrices, of sizes
$j\times n$ and $n\times j$ on the low space of dimension
$n$. With $A=I+B$, initially at $B=B_c$, the contraction
up to the ordering sign is
\begin{equation}\label{eq:borderwick}
 \det A\det[S(A^{-1}-I)H]
        =\det\begin{pmatrix} A&BH\\ S&0\end{pmatrix}.
\end{equation}
This follows by the Schur complement since
$-A^{-1}B=A^{-1}-I$. Only the top $n$ rows vary with
$B$, so the polynomial on the right extends the product
through every singularity. For $j>n$ it vanishes by rank
and for $j=0$ it is $\det A$. At $w=w_c$ only the constant
term of the insertion survives.

For instance take $S=H=I_2$ and let $B$ have both
off-diagonal entries $t$ and zero diagonal. The full
answer is $-t^2$. The diagonal pairing alone, even
with the determinant, gives $t^4/(1-t^2)$ and diverges
as $t\to1$. In particular two insertions in one
expectation must retain their cross contractions.
\end{proof}

\paragraph{The two integrated slots.}
For a numerical low matrix $B$ factor it as $U_1\Sigma V_1^*$,
and set $W_c=\min(\Sigma,I)^{1/2}$. The frame is kept fixed
when summing the coefficients of a vertex. For either kinetic
half, with its adjacent unitary and $W_c$, write $d_\omega(x)$
for the norm of the evaluation vector in ray $\omega$.
Use the absolute mass $C b_s^{3/2}$ of $C_L$ per ray,
$\|C_L\|_{\op}\le C/T$ and bounded overlap of the ray masks,
justified after Lemma~\ref{lem:minortrace}. Then
\[
 \sup_{\omega,x}d_\omega(x)\le C b_s^{3/4},\qquad
 \sum_\omega\int d_\omega(x)^2\dd x
 \le C T^{-1}\Tr W_c^2 .
\]
The first bound drops the contraction $W_c$. The second
follows by Parseval on each column, summing squared masks
before summing the columns.

Here is the exact substitution at the vertex. Let
$\chi_\nu$ be the ray partition on the lines and take
a smooth enlarged mask $\chi_\nu^+$ equal to one on
the support of $\chi_\nu$ there. Write $U_c=U(w_c)$
and let $\mathsf e_\nu(x)$ be the evaluation row of
$\chi_\nu L_L U_1W_c$ at $x$. Its norm is $d_\nu(x)$.
Moving $I+G_L$ through $L_L$ gives
$(I+C_L V_H(U_c))L_L$. Hence the row of
$\chi_\omega L_L(I+G_L)U_1W_c$ is
\begin{equation}\label{eq:raytest}
 \mathsf e_\omega+
 \sum_\nu\sum_{j\ge0}(-1)^j
  \chi_\omega C_L U_c(C_H U_c)^j\chi_\nu^+\mathsf e_\nu ,
\end{equation}
where $\nu$ runs over rays and $j$ counts high lines.
The operators act on the position variable, with
the sign of the reversed block included in $C_H,C_L$.
Indeed $\sum_\nu\chi_\nu^+\chi_\nu=1$ on the low
half. Repeating the original mask would give only
$1/2$ at a point of overlap of two equal weights.
The ray tested at the vertex is $\omega$ even when
the final half has a different ray. The slot receives
this partition only at evaluation, as in
Lemma~\ref{lem:transport}. The opposite
end uses $W_c V_1^*R_L$ without a substitution.

Take the absolute coefficient kernel $\mathcal T$
of the nonidentity sum between $(\omega,x)$ and
$(\nu,y)$ in \eqref{eq:raytest}. First bound each
integral of a kernel times $\mathsf e_\nu(y)$ in
vector norm by the integral of its modulus times
$d_\nu(y)$. The sum of the coefficient norms is then
at most $\tilde d=(I+\mathcal T)d$. The row and
column integrals of $\mathcal T$ are at most one by
Lemma~\ref{lem:minortrace} below. Both evaluation estimates
therefore persist with absolute factors, since
$(\mathcal T d)^2\le(\mathcal T1)\mathcal T(d^2)$
pointwise.

For a degree $p\ge2$ vertex of $\Psi$ take the
absolute measure on positions and rays, including all
Taylor weights. Suppose the first two slot marginals
cost at most $g_p b_s^{e(p,1)}$ each. After bounding
the last $p-2$ rows by their suprema, apply
\eqref{eq:slotpair} to $\tilde d$ and the corresponding
second evaluation on ray times spacetime. This permits
coincident positions and two slots of the same sign.
Both bounds are needed. A matrix with a column of $n$
ones and zeros elsewhere has row sum one yet norm
$\sqrt n$. The common array in \eqref{eq:sector}
supplies both bounds by \eqref{eq:fixedslotrow}.
Thus the integrated vertex costs at most
\[
 C^p g_p b_s^{5/2-3p/4+3(p-2)/4}\,T^{-1}\Tr W_c^2
       = C^p g_p K_s\Tr W_c^2 .
\]
The insertion already has its centre integrated and uses
suprema alone. No factor of $\beta M^2$ occurs. The order of
the coefficient sum is essential. For $n$ disjoint indicators
of unit measure the sum of their $L^2$ norms is $n$, while
the $L^2$ norm of their absolute sum is only $\sqrt n$.
The required estimate uses the latter order at each slot.
\needspace{7\baselineskip}
\subsubsection{The matrix at the stopping scale}
Set $v=P_{\delta b_s}z$, $v_c=P_{\alpha_{K_s} T}v$,
$w=y+v$, $w_c=y+v_c$, where $P$ denotes pointwise radial
projection of the two signs together. Take $y=y_0+u$ with
$u$ of zero constant term and
$\sup_x(|y_0(x)|+|u(x)|_\bullet)\le PT^{3/2}R_+$.
Here $R_+=T^{-7/384}$ and $P$ is the subpower bound of
Section~\ref{loc:7.1}. The thresholds are chosen on the
displacement alone, so the two arguments have exactly the
same variable part. Write
\[
 A_0=T^{3/2-1/48},\qquad
 J_>=T^{-2}\int_{|v|>A_0}|v|^4 .
\]

\begin{lemma}\label{lem:minortrace}
Use a bounded-overlap partition in at most $Cb_s^{-1/2}$ rays
of angular aperture $\sqrt{b_s}$ with uniformly bounded
multipliers and local extensions on enlarged rays.
Assume the following line estimates in microscopic
units, for both orientations.
\begin{enumerate}
\item In a ray the integrated convolution rows and columns
of $C_H,C_L$ are bounded by $C/b_s,C_{K_s}/b_s$, respectively.
The low mass and operator bounds are the ones used above.
\item The form in a ray and the smooth transfer mask have
bounded convolution norms. Each masked transfer meets only
boundedly many successor and predecessor rays, including reflection.
\end{enumerate}
Then for $\delta$ small, $K_0$ fixed afterwards,
$K_s\in[K_0,4K_0)$, $\alpha_{K_s}$ sufficiently small and
finally $U$ small, the substitution in the two-slot estimate
has both required sums. Moreover,
\[
 \|B_c(y_0)\|_1\le C_{K_s}J_>,\qquad
 \|B_c(y)-B_c(y_0)\|_{1,\bullet}
       \le C_{K_s}P T^{1/4}R_+ J_>.
\]
The subscript $1$ on a matrix is the trace norm.

There is a stronger estimate for the spatially
weighted inputs of Proposition~\ref{prop:weighinput}.
Put $b=b_s$, $p_b(X)=1+b|X|$ on shortest spacetime
representatives. Require the same convolution bounds
on the lines and local form multipliers with weight
$p_b(X)^6\exp(2\sigma|\mathbf x|^{1/4})$, and
\[
  \sup_X p_b(X)^{12}\exp(2\sigma|\mathbf x|^{1/4})
       |\check\zeta(X)|\le C d_*^3,\qquad
  1\le d_*/b\le P .
\]
Use the corresponding bounded weighted integral
of the filter. Resolve the two strings on either
side of $U(v-v_c)$ in the factorization below.
Call $Z$ the input to this central multiplication
before filtering. In each string retain the
unfiltered spacetime arguments of all other
multiplications. For a coefficient $u_\gamma(Y)$
one may also include positions $P_\gamma$ if
\[
 \sup_Y\sum_{\gamma\ne0}r^\gamma |u_\gamma(Y)|
           \e^{\sigma l(Y,P_\gamma)}\le PT^{3/2}R_+ ,
\]
where $r^\gamma$ is the product of its radii and
$l$ is the spatial tree cost of \eqref{eq:variation}.
Otherwise omit those positions. For each side let
$l_i$ join its retained positions to $Z$ and put
$k_i=\lfloor\sigma l_i\rfloor$. Split the constant
and positive regular degrees of $B_c(y)$ into
$B_{0,k}$ and $\Delta_k$ according to $k=k_1+k_2$.
With $a_*=P\sqrt T R_+$, enlarging $P$ by fixed
powers, one has
\[
 \sum_{k\ge0}\e^{k/2}\bigl(
   \|B_{0,k}\|_1+a_*^{-1}\|\Delta_k\|_{1,\bullet}\bigr)
                 \le C_{K_s}J_>.
\]
The bound persists with a separate scalar factor
of modulus at most one on each side depending on
$Z$ and its own ordered input list, including
coefficient labels. The factors cannot depend on
the filtered multiplication points.
\end{lemma}
\begin{proof}
The resolvent identity with the actual ordering of the high
and low factors gives
\begin{align*}
 B_c={}&R_L (I+V_H(U(w_c)) C_L)^{-1}
          (I+U(w)C_H)^{-1}\\
       &\hspace{12mm}\cdot U(v-v_c)(I+C_H U(w_c))^{-1} L_L .
\end{align*}
Indeed subtract the two high paths first, then move the
left low inverse through $R_L$. All inverses here are taken
in their convergent domains. Put $a_*=P\sqrt T R_+$.
Partition the internal propagators into rays of aperture
$\sqrt{b_s}$. At a multiplication the two incident
momenta, allowing the reflection, are within $C d_*$
by the mask on the projected field. This holds also on
each coefficient of $u$. Delete the forbidden ray pairs
in the exact product, before taking absolute kernels in
position space. The latter need not have the same Fourier
support. Each remaining pair costs at most $C$ times
the supremum of the field coefficient norm. Indeed
the two placements in \eqref{eq:form} use the
bounded form multiplier on one incident ray and the
transfer mask on the field. The latter costs its
absolute convolution row.

For consecutive kernels the supremum of the row
integrals on rays and positions is submultiplicative
by integrating from the free end. The reverse order
gives the column assertion. The number of neighbours
is bounded in both directions. This gives geometric
ratio $C(\delta+a_*)$ on a high string at $w$.
At $w_c$ the direct substitution \eqref{eq:raytest}
and the ratio in the left low series are bounded by
\[
  C_{K_s}(\alpha_{K_s}+a_*)
     \sum_{j\ge0}\big[C(\alpha_{K_s}/K_s+a_*)\big]^j .
\]
This includes the bounded extra multiplier on the
enlarged ray. Choose both ratios below $1/2$ in
the stated order. A first occurrence of $u$ gains
$C_{K_s}a_*$ in the sum of all nonconstant terms.
In a string inside a low step sum the possible
places by $\sum_{j\ge1}j x^{j-1}=(1-x)^{-2}$ first
inside that step, then over the containing low steps.

Split the middle multiplication into rank-one evaluations.
The total absolute scalar integral costs at most
$C\int |v-v_c|$ by the mask bound. At each such point
decompose each outside vector by the ray $\nu$ on
the free Fourier index of its last half. In one ray
every translate of the bare evaluation has norm
at most $C b_s^{3/4}$ by the mass bound. For fixed
$\nu$ propagate this bound to the multiplication
point, summing the possible rays there. In detail let
$A_{\omega\nu}$ be the supremum over the output point
of the integrated absolute kernel from input ray $\nu$
to output ray $\omega$. For one high step, for example,
$A_{\omega\nu}\le C\|w\|_{\infty,\bullet}/b_s$
on the allowed pairs and is zero otherwise.
The two neighbour counts bound both sums of this
matrix. Composition is bounded entrywise by matrix
multiplication by the triangle inequality. The
low steps use the corresponding $C_{K_s}$ bound.
Thus the same geometric sums bound propagation from
one fixed input ray in the sum of the output suprema.
This uses a column sum of spatial row bounds.
For the identity path use the bare evaluation itself.
Writing $e_{x,\nu}$ for the resulting vector, we get
\[
 \|e_{x,\nu}(0)\|_2\le C_{K_s} b_s^{3/4},\qquad
 \|e_{x,\nu}-e_{x,\nu}(0)\|_{2,\bullet}
     \le C_{K_s} b_s^{3/4}a_* .
\]
Here zero sets the regular variables to zero and
$2,\bullet$ sums the vector norms of the coefficients.
The supports in the free index have bounded overlap.
Thus at zero the squared norm after summing rays
is at most $C\sum_\nu\|e_{x,\nu}(0)\|_2^2\le C_{K_s}b_s$.
For the absolute series this last operation would
fail already with one distinct letter on each of $n$
orthogonal unit vectors, giving $n$ in place of
$\sqrt n$. Sum the norms over at most $C b_s^{-1/2}$
rays on the changed side, at cost at most
\[
 C_{K_s} b_s^{1/4}P\sqrt T R_+
       \le C_{K_s}\sqrt{b_s}\,P T^{1/4} R_+ .
\]
This loss is charged only on a changed side. The product of
the two vector norms bounds the trace norm of the rank-one
term. Finally $\alpha_{K_s}T>A_0$ for sufficiently small $T$,
and
\[
 b_s\int |v-v_c|
 \le b_s(\alpha_{K_s}T)^{-3}\int_{|v|>\alpha_{K_s}T}|v|^4
 \le C_{K_s}J_>.
\]
Combining the unchanged term and the three terms
with at least one changed side proves the first assertion.

\paragraph{Summation at fixed regular inputs.}
The loss $b^{-1/4}$ came from allowing different
majorants for different free rays. We construct a
single integrable majorant before the coefficient
sum. Keep the central filter
$\check\zeta(x-Z)(v-v_c)(Z)$ apart. Fix one of its
two arithmetic placements, leaving the incident
form multiplier on the corresponding side. There
is no restriction coupling the two rays at $x$.
An incident multiplier right next to a free half
can be applied on that ray at bounded cost.

On one side fix the ordered word and all choices
between the numerical parts and $u$. In order
from $x$ to the free half, prescribe the unfiltered
arguments $Y_1,\ldots,Y_r$ and the indices
$\gamma_i$ of the $u$ occurrences. Write $Y_0=x$.
At the corresponding multiplication point $X_i$
the factor is
$\check\zeta(X_i-Y_i)u_{\gamma_i}(Y_i)\dd Y_i$.
Even with every numerical input fixed, the Fourier
transfer at an internal multiplication lies in the
original mask, since translating its kernel only
changes the Fourier phase. Thus the neighbour
deletions remain valid for the stated restrictions.
Perform those deletions before the absolute estimates.

For $k_i=j$ on this side the indicator is bounded
by $\exp(-j+\sigma l_i)$. Pay for a tree from $Z$
to $x$, along the chain of multiplications and out
to every unfiltered argument and coefficient position.
There is no edge through the free half. This uses
the joint weight on each line and filter and leaves
$\exp(\sigma|\mathbf x-\mathbf Z|^{1/4})$ for the
central filter. For the selected inputs also pay
$p_b(Y_i-Y_{i-1})^6$ along the intervening chain.
The chain intervals have disjoint edges. Each selected
filter can occur at both ends of adjacent intervals,
which accounts for the twelfth power. The other
filters use their weighted integrals.

Consequently, in place of the $r$ suprema of $u$,
a majorant for the vector density on any one free ray
uses the common factor
\[
 \e^{-j+\sigma|\mathbf x-\mathbf Z|^{1/4}}
 \prod_{i=1}^r
 \frac{C d_*^3 |u_{\gamma_i}(Y_i)|
               \e^{\sigma l(Y_i,P_{\gamma_i})}}
      {p_b(Y_i-Y_{i-1})^6} .
\]
The remaining bound is $C b^{3/4}$ times the
propagator costs, numerical suprema and a fixed
factor per letter for placements and neighbours.
Indeed integrate the numerical arguments and
intermediate multiplication points using the
weighted row bounds above, with the selected
filters bounded pointwise. This includes $r=0$.
All the vectors still have bounded overlap in
their free index. Take their square sum at this
fixed list. Its square root replaces $b^{3/4}$
by $C\sqrt b$. Only now sum the indices with
their radii and integrate the $Y_i$ in reverse order.
Since $\int p_b^{-6}\le C b^{-3}$ by comparison
with the covering space, each selected letter costs
$C(d_*/b)^3 PT^{3/2}R_+$. No such ratio occurs on
a numerical letter. With the enlarged $P$ the same
two geometric sums and first-occurrence estimate
apply, choosing the radii with the weighted constants.

The two side bounds in classes $j,j'$ therefore
give, by the rank-one identity, a factor
\[
 C_{K_s}b\,\e^{-j-j'+2\sigma|\mathbf x-\mathbf Z|^{1/4}}
\]
at degree zero, with the additional factor
$2a_*+a_*^2$ for the positive degrees. Integrate
the central filter, sum both geometric series
with weight $\exp((j+j')/2)$ and use the same
bound on $b\int |v-v_c|$. This proves the
weighted assertion. A test of the two lists
jointly could destroy the factorization at $x$.
\end{proof}

The constants in the high ratio can be chosen independently
of $K_s$. At widths $d_j>b_s$ a ray intersects boundedly many
sectors of width $\sqrt{d_j}$, and $\sum_{j<i}1/d_j\le C/b_s$.
The ray mask itself is obtained by rescaling the transverse
coordinate in a fixed annulus away from the origin. Its
rescaled derivatives of any fixed order are uniformly bounded
for a fixed smooth angular profile. The allowed multiplication
has transfer $O(d_*)$, and $d_*/\sqrt{b_s}\le P\sqrt T=o(1)$.
The multiplier $F^{\mathrm{ev}}$ may be restricted to the adjacent
kinetic support in each of its two arithmetic placements.
In a ray this support lies in boundedly many enlarged boxes
at the frame width $d_J$, since $b_s\le d_*\ll d_J$.
In \eqref{eq:form} hold the partner fixed, integrate
against the normalized angular mode and use Cauchy--Schwarz.
The $O(U)$ bound in variation on those boxes divided by
$g_J\asymp U$ gives constant cost. No global Fourier variation
of an arbitrary extension of the form is needed.
For the low line, the identity
\[
 C_L=\sum_{j=i}^{n_{\mathrm{end}}-1}s_j
      \biggl(1-\frac{D_j-D_i}{D_j}\biggr)^{-1}
\]
follows by cancellation of the successive cutoff numerators.
With the ordinary increment and reciprocal bounds the ratio
in variation on a line sector is at most $Cg b_s/d_j$.
For fixed $K_0$ this is small. A ray meets at most
$C\sqrt{b_s/d_j}$ such sectors. Hence the integrated kernel
costs at most $C K_s^{3/2}/b_s$ while its absolute Fourier
mass costs at most $C b_s^{3/2}$, by summing
$C\sqrt{b_s/d_j}/d_j$ and
$C\sqrt{b_s/d_j}\,d_j^{3/2}$ separately. This last constant
is independent of $K_s$ as needed for the final slot weight.

For the weighted assertion put $b=b_s$ and use the joint bounds of
Proposition~\ref{prop:weighinput} at a common reduced
rate $\sigma\ge Q_T^{-1}$, with $Q_T=\exp[(1+\ell_T)^C]$
enlarged as necessary. This invocation uses only the
electronic lines and forms constructed before the
large-field estimate. On the kinetic strip a ray
fits a box of tangent width $C\sqrt b$ and normal
and frequency widths $C d_*$. Bending costs $O(b)$.
Cut off outside a larger such box. A Gevrey-two
angular partition on the annulus used here has
uniform rescaled bounds since $d_*\ll\sqrt b$
and the angle is analytic away from the origin.
More explicitly, normalize translates of a fixed
bump by their sum bounded below in angular mesh
units. The rescaled derivatives of the angle divided
by $\sqrt b$ of positive order have uniform analytic
bounds. The inverse mask thus has bounded weighted
integral by the rescaled Fourier estimate of
Proposition~\ref{prop:weighinput}, taking
$\sigma\le c b^{1/4}$. The localized form uses its
joint six moments at $d_J$. Each high line at
$t\ge b$ pays the weight directly. In the low
series the weighted ratio at $t=d_j$ remains
$Cg b/t$ by the increments and localized reciprocal
at that width. Changing the sixth moment to $b$
costs $(b/t)^6$ once on the summed line, bounded
at fixed $K_0$. The high constant stays independent
of $K_0$.

For $\check\zeta$, integration by parts $m$ times
in the largest coordinate on the cover gives
$C d_*^3 C^m(m!)^2/(d_*|X|)^m$. Choose $m$ of
order $\sqrt{d_*|X|}$ with a small constant,
using $m=0$ near zero. Reserve half the resulting
decay to sum the translates, since $M d_*$ and
$\beta d_*$ are bounded below. The rest pays the
twelfth power and the spatial exponential in the
pointwise test, and gives the weighted integral
by rescaling. This proves the additional mask bounds.
\paragraph{Degree weights and order of choices.}
To apply the two-slot estimate to the actual small vertices,
the gain on the single-mark two-leg vertex is needed in addition
to the bound on its size. Write $Y^0$ for the original vertex.
Use \eqref{eq:returnorders} with $b=1$ after subtracting
the entire path $U(w)(I+C_H U(w))^{-1}$, including the
single mark. This supplies $g$ on the same representatives
for both marginals of \eqref{eq:slotpair}, with a base
$C_1$ for $\|w\|_{\infty,\bullet}/b_s$ fixed before $K_0$.

At the stop absorb the ordinary $n_i$ once, retaining
its determinant on both sides of the normalization.
Thus $C_L=c_i/D_i$, and $J_i$ contains the ordinary
terms of degree at least four and the excess nonscalar
terms. At the low step take $a\ge1$ vertices from $J_i$
and $j$ from the free path with $s_2$ low occurrences,
so $j\le s_2$. For $n=a+j$ and $l$ determinant pairs the
input degrees satisfy $\sum p_\nu=p+2(n-1)+2l$ at output
degree $p$. With $s_1$ high occurrences the exact power
of $b_s$ in one prescribed sector is
\begin{equation}\label{eq:lowpower}
 \sum_\nu e(p_\nu,1)-(n-1)+3l/2-s_1-s_2
          =5/2-3p/4-s_1-s_2 .
\end{equation}
Root at the prescribed slot. Each child then has an
entering sector and the determinant uses its absolute
Gram base. At $p=0$, $l\ge1$ since $p_\nu\ge2$.
Prescribe a determinant slot and then sum its sector
for $C b_s^{-1/2}$, giving $b_s^{2-s_1-s_2}$ with
one commuting position fixed. The constant cancels.
For $n=1$ the same count has no tree factor. Otherwise
the slot factorials sum by the tree count of
Lemma~\ref{lem:transport}, with $n!/(a!j!)\le2^n$.
The two lists have at most $2^{s_1+s_2+2n}$ weak
compositions. Hence the tree constants are covered by
$(C_{K_s}g)^a C_{K_s}^{s_2}$, with no $K_s$ per high slot.
Fix the final slot base required by the minor estimate below,
then $L',H_1$ in Lemma~\ref{lem:transport}. Take $\delta$
small enough for the high geometric sum, next $K_0$ large,
then one $\alpha_{K_s}=\alpha>0$ small on $[K_0,4K_0]$, and
finally $U$ small. The two power series have ratios bounded by
\[
 C_1(\delta+P\sqrt T R_+),\qquad
 C_{K_s}(\alpha_{K_s}/K_s+P\sqrt T R_+).
\]
The remaining ordinary series has ratio $C_{K_s}g$.
This gives $\sum_p C^p g_p\le C_{K_s}g$ at the required
fixed base on one relative majorant, before substituting
at the actual positions. The same strict inequalities
permit a common activity multiplier of modulus slightly
larger than one. The vacuum estimate in
Lemma~\ref{lem:transport} and exponentiation on that disk
identify the scalar and show that the small denominators
in Lemma~\ref{lem:low} are nonzero. The free path alone
uses the convergent determinant series at $w_c$.
Keeping the free path among the small vertices
would require absorbing a cost of order $K_s^{3/2}\delta$.
For $I^\sharp$ apply the final step of Lemma~\ref{lem:transport}
to $J'=-\bar\xi V_H(U(w_c))\xi+J_i(w;\xi)$. Its extra
tree cost is absorbed because
$C_{K_s}(g+\alpha_{K_s}/K_s+P\sqrt T R_+)$ is small in
this order of choices. The resulting integrated norm covers
the evaluation suprema at the chosen final base. This gives
the insertion bound $E_{\mathrm{ins}}$ and vertex constant
$g_0=C K_s\sum_p C^p g_p$ in the following statement.

\begin{proposition}\label{prop:wick}
Let $B_0=B_c(y_0)$ and let $d_c$ be a fixed scalar.
For every $j$ assume
\[
 \|d_c C_j(I+B_0)\|\le W b_0^j,\qquad
 C_j(A)=\det A\,\bigwedge^j A^{-1},\qquad b_0\ge1 ,
\]
where the complementary minors are defined by continuation.
Consider the last Wick expectation of \eqref{eq:completion}
multiplied by $d_c\det(I+B)$, replacing $X_c$ by
$(I+B)^{-1}-I$ there. Denote the resulting map by $\mathfrak W(B)$.
The other factors are absolute series in the regular variables
independent of the formal matrix argument $B$.
Assume the integrated vertex and insertion estimates above
for \emph{every numerical matrix} $B=B_0+E$, with costs
$g_0\Tr W_c^2$ per vertex and $E_{\mathrm{ins}}$ for the insertion,
including a fixed cost $(Cb_0)^j$ for $j$ contractions.
For any absolute matrix series $\Delta$ with zero constant term,
\[
 \|\mathfrak W(B_0+\Delta)\|_\bullet
 \le W E_{\mathrm{ins}}
 \exp\big(g_0\|B_0\|_1+\e(b_0+g_0)\|\Delta\|_{1,\bullet}\big).
\]
\end{proposition}

We prove Proposition~\ref{prop:wick} in Appendix~\ref{loc:B.4}.
The estimate is useful here even at a zero of the determinant
since the left hand side has a polynomial continuation.

With $g_0\le C_{K_s}g$ and absolute $b_0$,
Lemma~\ref{lem:minortrace} bounds the additional exponent by
$C_{K_s}(g+P T^{1/4}R_+)J_>$ under the ordinary ray
hypotheses and by $C_{K_s}(g+a_*)J_>$ with the joint
weights. Both estimates are relative.

\needspace{7\baselineskip}
\subsubsection{The common scalar in the complementary minors}
The scalar in Proposition~\ref{prop:wick} must be the same
for every minor. Here is a sufficient estimate independent
of the rank. Evaluate at $y_0$, fix $A>0$, set $m'=P_A v$,
and use $D_*(w)=R_* U(w)L_*$. Write
\[
 G=D_*(y_0+m'),\quad D=D_*(v-m'),\quad R'=(I+G)^{-1},
 \qquad h=\tfrac12\Tr((G+D)^2-G^2).
\]
Assume both matrices are off diagonal in the same two blocks,
$\|G\|\le\eta\le1/4$. For example, the bound
$\|C_{\mathrm{tot}}\|_{\op}\le C/T$ and the masked multiplication
estimate give $\eta\le C(A+P T^{3/2}R_+)/T=o(1)$ for
$T^{3/2-1/32}\le A\le T^{3/2-1/16}$. Define
\begin{align*}
 \mathcal S(D)&=\tfrac12\big(\Re\Tr D^2+\|D\|_{\mathrm{HS}}^2\big),&
 \mathcal P(D)&=\Tr[(D^*D)^2(I+D^*D)^{-1}],\\
 d_c&=\e^h\frac{\det(I+C_HU(w))\det(I+G_L)}{\det(I+G)},&
 B'&=R'D .
\end{align*}
By \eqref{eq:completion},
$d_c\det(I+B_0)=\e^h\det(I+B')$. This cancels the entire
small determinant before estimating its modulus.

\begin{proposition}\label{prop:base}
Suppose $|C_L|\le C |C_{\mathrm{tot}}|$ on the Fourier grid with
an absolute constant and $\|G_L\|\le1/2$. Then the hypothesis
on complementary minors of Proposition~\ref{prop:wick} holds
with an absolute $b_0$ and
\[
 W=\exp\big(\mathcal S(D)-c\mathcal P(D)
       +C\eta^2\|D\|_{\mathrm{HS}}^2+|\Tr G^3 R'D|\big).
\]
\end{proposition}
\begin{proof}
Put $Z=B'+B'^*+B'^*B'$ and $\psi(t)=t^2/(1+|t|)$.
For $x>0$ the inequality
$\log(x)\le(x^2-1)/2-\psi(x^2-1)/4$ follows by differentiation
on either side of one. Its right side is at least $-1$.
The norm of the $j$th complementary minor is the product
of the largest $n-j$ singular values, by the exterior
identification. Including the omitted terms in the upper
bound therefore costs at most $j$ in its logarithm. This gives
\[
 \log\bigl(\|C_j(I+B')\|\bigr)
 \le j+\Re\Tr B'+\tfrac12\|B'\|_{\mathrm{HS}}^2
       -\tfrac14\Tr\psi(Z).
\]
Choose an orthonormal eigenbasis of $D^*D$ within each block.
For a unit vector $e$ in this basis put $s=\|De\|$.
Since $\pairing{e,De}=0$,
$\pairing{e,Ze}\ge (1+\eta)^{-2}s^2-C\eta s$.
For $s\ge C'\eta$ this is at least $c s^2$, hence convexity
of $\psi$ on the spectral measure gives a contribution at least
$c' s^4/(1+s^2)$. For the other vectors the missing bound is
at most $C\eta^2s^2$ per vector. Thus
$\Tr\psi(Z)\ge c\mathcal P(D)-C\eta^2\|D\|_{\mathrm{HS}}^2$.
The identity $R'=I-G+G^2-G^3R'$ gives
$\Tr B'+h=\Tr D^2/2-\Tr G^3R'D$ since $D,G^2D$ are off
diagonal. Orthogonality of $D$ and $GD$ in Hilbert--Schmidt
norm gives $\|B'\|_{\mathrm{HS}}^2\le(1+C\eta^2)\|D\|_{\mathrm{HS}}^2$.
Together these prove $\|\e^h C_j(I+B')\|\le \e^j W$.

To return to the low space, push the kinetic halves through
the inverse in the resolvent identity. With daggers denoting
diagonal pseudoinverses,
\[
 (I+A_L)^{-1}
 = I-R_LR_*^\dagger[I-(I+G+D)^{-1}]L_*^\dagger L_L .
\]
Indeed the bracket equals $R_*U(w)(I+C_{\mathrm{tot}}U(w))^{-1}L_*$.
On null modes the corresponding low halves vanish. Elsewhere
the two ratios cost at most $\sqrt C$. Use
$(I+G+D)^{-1}=(I+B')^{-1}R'$ and
$(I+B_0)^{-1}=(I+A_L)^{-1}(I+G_L)$.
The result has the form $P_1+P_2(I+B')^{-1}P_3$
with uniformly bounded factors. Factoring through the direct
sum of the identity and this inverse, as in the proof of
Proposition~\ref{prop:wick}, and using the scalar identity once
proves the bound. At zeros take limits with $w_c$ and the
small reference fixed. The complementary minors are continuous
there.
\end{proof}

\needspace{7\baselineskip}

\subsection{Comparison of the quadratic forms}\label{loc:7.4}

It remains to compare the positive quadratic expenditure in
the determinant estimates with the original Gaussian density.
First we identify which part of the displacement is charged at
some scale. We then compare the stopped low determinant and the
sum of the high quadratic terms at the same momentum.

\begin{lemma}\label{lem:white}
With the two losses in \eqref{eq:loss},
$D_{\mathrm{in}}^2-D_{\mathrm{un}}^2\le C(\mathfrak a_s+\mathfrak b_s)$
with $C$ independent of $U,T,M$.
\end{lemma}
\begin{proof}
For $|Q|<T$ the mode is static and
$|H_Q|\le C(T+|Q/T|^2)$ by \eqref{eq:tilt} and \eqref{eq:dispM}.
For $|Q|\ge T$ the zeroth and first moments of each quadratic
increment give
\[
 |H_Q|\le C\biggl(\lambda_s(Q)+
                    \sum_{h\le j<i}\mathbf{1}_{|Q|>C_1d_j}\biggr).
\]
Indeed $\sum_{j\ge i}\min(1,|Q|/d_j)$ up to the last shell is
bounded by $C\lambda_s(Q)$, and for earlier shells on which
$|Q|\le C_1d_j$ the sum is at most $4C_1/3$. The bounded constant
is absorbed since $\lambda_s\ge\log(2)$. Outside the pair mask the
same subtraction uses $\Pi_M(Q)=0$. Projection gives
$\|z-z_j\|_2^2\le e_j$ by integrating the pointwise inequality. Consequently
$h_j(z)\le2h_j(z_j)+2e_j$ by Parseval. Likewise
$\mathcal L_s(z)\le2\mathcal L_s(v)+2\log(1+K_s^2)e_i$.
Multiply the two mode bounds by $N_Q(z)$ and use \eqref{eq:unused}.
\end{proof}

We explain where the loss $\mathfrak a_s$ is obtained. Denote by
$\pi_j(Q)$ the increment of $\Pi_M$ and $a_j=\pi_j(0)$. The shell
estimate of Lemma~\ref{lem:stoppedcost} gives $a_j\ge c_1>0$ for $h\le j<i$,
$|\pi_j|\le a_j/2$ above $C_1d_j$ and
$|\pi_j|\le a_j+C|Q/d_j|^2$ below it. Since $|P_Q|\le N_Q$,
\[
 \Re\sum_Q\pi_j(Q)P_Q(z_j)
 \le a_j\|z\|_2^2-a_j e_j-\tfrac12a_j h_j(z_j)
      +C\sum_{|Q|\le C_1d_j}|Q/d_j|^2N_Q(z_j).
\]
Summing the last term over $j$ gives, by \eqref{eq:projectedsum} below
with $C_*=C_1$, at most
\[
 C\biggl(\frac{\mathcal L_s(v)}{\log(1+K_s^2)}+e_i\biggr).
\]
For $K_0$ sufficiently large this is absorbed by the lower bound
$c(\mathcal L_s(v)+(\log(K_s))e_i)$ on the loss from the remaining
determinant. The constant quadratic coefficient from this determinant
and the sum of the $a_j$ add up to $g^{-1}-r_M$.
More explicitly, with $\omega_Q=\bar H_Q/|H_Q|$, \eqref{eq:unused}
gives
\begin{align*}
 &(g^{-1}-r_M)\|z\|_2^2-
  \biggl(D_{\mathrm{in}}^2-D_{\mathrm{un}}^2+
               \Re\sum_Q\Pi_M(Q)P_Q(z)\biggr)\\
 &\quad=-\mu_T\|z_0^{\mathrm{stat}}\|_2^2+
  (\mu_T-r_M)\|(1-\kappa^2)^{1/2}z_0^{\mathrm{stat}}\|_2^2\\
 &\qquad\quad+\sum_{Q_0\ne0}
       [g^{-1}(1-\Re\omega_Q)-r_M]N_Q(z).
\end{align*}
The last two terms cost at most $C(g+TP)\mathfrak b_s$. Here
$1-\Re(\bar H_Q/|H_Q|)=O(g^2)$ off the static plane. The taper
error is supported where $\lambda_s$ is bounded below.

In the determinant estimate one first absorbs the higher terms
with the remaining kinetic and fourth order bounds. This includes
the separate change of the static prefactor when clipping the
stopped field further. In the proof of Proposition~\ref{prop:strong}
we estimate this change by a
vanishing fraction of the sum of $\mathfrak b_s$ and the remaining
fourth order cost. After choosing
$K_0$ large and then $U$ small this leaves
$c_0(\mathfrak a_s+\mathfrak b_s)+D_{\mathrm{un}}^2$ with $c_0>0$
fixed. By Lemma~\ref{lem:white} we may reserve
$8s_{\mathrm{el}}D_{\mathrm{in}}^2$ with
$8s_{\mathrm{el}}\le\min(1,c_0/C)$. Keeping only $\mathfrak b_s$
would lose this conclusion for a displacement concentrated at a
frequency above many of the shells.

\subsubsection{Comparison of the two quadratic forms}
We now identify the part of the determinant bound that can be
paid by the Gaussian. Taking the absolute value of a line changes
the bubble. We need the difference between the two bubbles, including
the effect of freezing the denominator at the stopping scale.
Take $B=b_s=d_i=K_s T$ with $K_0\le K_s<4K_0$.
In this subsection all norms use microscopic units. Put
\[
 \Pi_H=\mathcal B(C_H;\cdot),\quad
 \Pi_*=\mathcal B(C_{\mathrm{tot}};\cdot),\quad
 F_*=\mathcal B(|C_{\mathrm{tot}}|;\cdot),\quad
 J'=\Pi_M-\Pi_i-\Pi_* .
\]
Thus $\Pi_H=\Pi_i^{\mathrm{cyc}}$. Write $\pi_j=\Pi_{j+1}-\Pi_j$,
$a_j=\pi_j(0)$ and $a_>=\Pi_M(0)-\Pi_i(0)$. For the two
Fourier entries $a_Q,b_Q$ of $(w^-,\overline{w^+})$ put
$N_Q(w)=(|a_Q|^2+|b_Q|^2)/2$, $P_Q(w)=a_Q\bar b_Q$.
The two off-diagonal blocks of $D_*(w)$ give
\begin{equation}\label{eq:twoblocks}
 -\tfrac12\Tr D_*(w)^2=\sum_Q\Pi_*(Q)P_Q(w),\qquad
 \tfrac12\|D_*(w)\|_{\mathrm{HS}}^2=\sum_Q F_*(Q)N_Q(w).
\end{equation}
Indeed a round trip has the minus sign from reversing the
hole line. Both starting blocks give the same trace by
cyclicity. Squaring absolute entries instead gives the
two individual squared amplitudes with the same absolute
bubble by exchanging the two momenta. Define
\[
 \lambda(Q)=\log(1+\min(|Q/T|^2,K_s^2)),\qquad
 \mathcal L(w)=\sum_Q\lambda(Q)N_Q(w).
\]
Use the full grid of transfers with shortest spatial
representatives, even when the initial field is band limited.

\begin{lemma}\label{lem:stoppedcost}
Use Proposition~\ref{prop:thermalcost} and its ordinary
line hypotheses, including the localized reciprocal bounds
through six moments, with $S_G\ge1$. For sufficiently
large fixed $K_0$ and then sufficiently small $U$, one has
$|C_L|\le C|C_{\mathrm{tot}}|$ and
\begin{align}
 a_j&\ge c_*,\qquad |\pi_j(Q)|\le a_j/2
                      \quad(|Q|>C_*d_j),\nonumber\\
 &
 |\pi_j(Q)|\le a_j+C\one_{|Q|\le C_*d_j}|Q/d_j|^2
                      \qquad(h_{\mathrm{e}}\le j<i),\nonumber\\
 a_>&\ge c_*\log(K_s),\qquad
 F_*+\Re J'\le a_>-c_*\lambda,\label{eq:stoppedcost}\\
 |J'|+|\Pi_*|+F_*&\le C/g,\qquad
 |\Im J'|+|\Im\Pi_*|\le C\one_{Q_0\ne0} .\nonumber
\end{align}
The kernel $k$ of $F_*-\Re\Pi_*$ has
$\int |k|\le C/g$, $T^2\int |x|^2|k(x)|\dd x\le C$.
For $R_1=J'+\Pi_H$, with shortest spacetime distances,
\begin{align}
 \int|\check R_1(x)|\dd x&\le Cg(1+\log(K_s)),\nonumber\\
 \int (T|x|)^a|\check R_1(x)|\dd x&\le Cg
                                    \quad(1\le a\le6),\nonumber\\
 |\Re(R_1(Q)-R_1(0))|+|\Im R_1(Q)|&\le Cg\lambda(Q).
                                      \label{eq:stoppederror}
\end{align}
The displayed constants are independent of $K_0,K_s$.
The threshold on $U$ can depend on $K_0$, uniformly
for $K_0\le K_s<4K_0$.
\end{lemma}
\begin{proof}
\emph{Three line estimates.}
First extend the bubble value comparison \eqref{eq:affinecost}
to the grid, including both prefixes bracketing each high
shell. For the high, low and total lines at the stop use
respective profiles $f_{d_*}-f_B,f_B,f_{d_*}$. For the
low line use the denominator at $i$ and numerator $c_i$.
The denominator change from the grid costs at most
$Cg S^{-6}$ per label in units of $1/T$ by
Proposition~\ref{prop:lift}. In replacing spatial cells
of the restricted bulk correlation by their sample points,
each differentiated line costs $C/T^2$, a differentiated
form $C/d_J$, and the enlarged frequency and radial area
is $O(d_*^2)$. The additional error is at most $CP/S=o(g)$,
also with absolute values. On the low support the outer
profile is one in the numerator and $|f_{d_*}|\ge c'/B$.
The pointwise errors in units of $1/T$ are bounded by
\[
 C(1+n_{\mathrm{end}}-h_{\mathrm{e}})(\mathcal H'd_J^2/T+g S^{-6})=o(1/K_0).
\]
Thus $|C_L|\le C|C_{\mathrm{tot}}|$ there. On the strip
$\omega=\pi T$, $|x_{\mathrm{rad}}|\le C'T$ the same comparison
gives $|C_{\mathrm{tot}}|\asymp1/T$.

Second, on an annulus of width $t$ the line has height
$C/t$ on measure $O(t^2)$, hence absolute mass $Ct$
and $L^2$ norm at most $C$. Its first mesh difference
divided by the spacing costs $C/t$ in $L^2$. Indeed apply
the first moment on an enlarged sector and include the
support translated by one mesh step. At the smallest
width the time step itself is comparable with $t$.
These estimates apply with zero, one or two factors
$F^{\mathrm{ev}}$ and to the modulus by the reverse triangle
inequality. For the stopped low line use the sector
series following Lemma~\ref{lem:minortrace}. In variation with
one moment at $t=d_j$ the sum of the increments of $D$
from $i+1$ to $j$ costs at most $Cg\sum_{i<l\le j}d_l
\le CgB$. The localized inverse costs $C/t$ with that
moment. Hence the change of the complex line costs at
most $CgB/t^2$ in variation with one moment and its
pointwise first difference quotient costs $CgB/t^3$.
This gains $C_{K_s}g$ in both $L^2$ estimates on that
annulus. We need no derivative of a difference of moduli.
For an entire line bounded
overlap gives norm $C/\sqrt g$, and summing first
differences costs $C/T$ or $C/B$ for $C_H$. For a
modulus taken after summation use the reverse triangle
inequality on the two complex sums.

Third, expand the arithmetic square. Before multiplication
by $\zeta^2$ each inverse correlation is a product of
two position kernels. Parseval and Cauchy--Schwarz give
the zeroth moment $C/g$ and, with one distance on each
factor, second moment $C/T^2$ or $C/B^2$ on the high
part. Use the mesh identity in the proof of
Proposition~\ref{prop:pairgain}. Convolution with the
smooth mask adds at most $C/(g d_*^2)$, negligible even
in units of $B^{-2}$. These prove the assertions on $k$.
\paragraph{Freezing the denominator inside a cycle.}
Let $\mathfrak n_t(f)=\int(1+t|x|)^6|\check f(x)|\dd x$
with variation for measures. This norm is submultiplicative
by the triangle inequality. Decompose
\[
 R_1=(\Pi_M-\Pi_{n_{\mathrm{end}}}^{\mathrm{cyc}})-(\Pi_i-\Pi_H)
                    +(\Pi_{n_{\mathrm{end}}}^{\mathrm{cyc}}-\Pi_*).
\]
We estimate the last parenthesis on its own, in bulk
and on the grid, by
\begin{equation}\label{eq:cyclicfreeze}
 \mathfrak n_T(\Pi_{n_{\mathrm{end}}}^{\mathrm{cyc}}-\Pi_*)
    \le C(1+\log(K_s))(\mathcal H' B^2/T+g S^{-6})
    \le C_{K_0}T(1+\ell_T)^C .
\end{equation}
Omit $S^{-6}$ in bulk. Here the polynomial choice of
$\mathcal H'$ follows from \eqref{eq:fixedline} on the
history of Proposition~\ref{prop:pairgain}. Use
$S\gtrsim T^{-1/2}$ in the last inequality.

Indeed $C_L=c_i/D_i=\sum_{i\le l<n_{\mathrm{end}}}(c_l-c_{l+1})/D_i$
since $c_{n_{\mathrm{end}}}=0$. At $u=d_l$ the change from this
summand to the running line is
\[
 E_l=(c_l-c_{l+1})(D_l^{-1}-D_i^{-1}),\qquad
 |E_l|\le C\Delta_B/u^2,\qquad
 \Delta_B=\mathcal H' B^2+CgT S^{-6}.
\]
Telescope the absorbed terms from $i+1$ to $l$ on
the supporting tests. Their bulk sum costs
$C\mathcal H'\sum_{m>i}d_{m-1}^2\le C'\mathcal H'B^2$.
With $e_m^{\mathrm{grid}}=(Md_m)^{-6}$ the grid errors cost
$Cg\sum_{m\le l}d_m e_m^{\mathrm{grid}}\le C'gT S^{-6}$
by Proposition~\ref{prop:lift}. Both denominators have
modulus at least $cu$ since $\Delta_B=o(T)$.
No small sixth derivative of $E_l$ follows from this
value comparison.

Change one line at a time in the bubble. Expanding
the square of the arithmetic mean in \eqref{eq:form}
gives terms, up to reflection and conjugation, of the form
\[
 \zeta(Q)^2\int E_l(p)F^{\mathrm{ev}}(p)^a
       L_m(p-Q)F^{\mathrm{ev}}(p-Q)^{2-a}\dd p,\qquad
                 0\le a\le2 .
\]
Here $L_m$ is one shell of either sum, $w=d_m$.
Partition only the second argument into sectors of
aperture $\sqrt w$. Each localized second factor
has $\mathfrak n_T$ norm $C/w$. For a running line
use the restored moments after Proposition~\ref{prop:lift}
and the forms localized at $d_J$. For a frozen line
on the low interval write $D_i=D_m-(D_m-D_i)$.
On the enlarged annular test the difference has
six-moment variation in $w$ units at most
$Cg\sum_{i<q\le m}d_q\le CgB$ by the raw bounds,
nesting and restoration. Thus the series about
the running reciprocal has ratio at most
$CgB/w<1/2$ after decreasing $U$ at fixed $K_0$.
This proves the same norm bound with a fixed constant.

At fixed $p$ substitution of $p-Q$ is reflection
and modulation of the inverse kernel, including
the phase turning the fermionic time sign into
the periodic one. The mask has bounded $\mathfrak n_T$
norm. Since $|\bQ|\le C d_*\ll\sqrt T$, the first
angle must belong to a fixed enlargement of the
sector wherever the mask and second factor are
nonzero. This restriction on $p$ is independent of
$Q$. Its intersection with the first shell has
measure at most $Cu^2\sqrt w$ by radial thickness
and frequency count. On the grid enlarge by one
spatial mesh step, smaller than both $u$ and
$\sqrt w$. The absolute integral of the first factor
there costs $C\Delta_B\sqrt w$. Summing the sector
bounds therefore costs $C\Delta_B/w$ in either width
ordering. All six moments were on the second factor
and the mask. Now $\sum_m d_m^{-1}\le C/T$ and at
most $C(1+\log(K_s))$ labels $l$ change. This proves
\eqref{eq:cyclicfreeze}.

\paragraph{Restoring the interaction.}
The first two parentheses together are precisely
the sum of the negatives of the $E_{2;j}$ increments
of \eqref{eq:pairgain} on $i\le j<n_{\mathrm{end}}$, each with $\mathfrak n_{d_j}$ norm
at most $Cg$. Count the
labels for the zeroth moment and sum $(T/d_j)^a$
for a positive moment. The cycle error in
\eqref{eq:cyclicfreeze} is at most $g$ by the same
order of choices. For each increment use the even
real part and reality on static transfers. The real
change costs $Cg\min(1,|Q/d_j|^2)$ and the imaginary
part costs $Cg\min(1,|Q|/d_j)$ only for $|Q|\ge2\pi T$.
For the cycle error take $T$ in place of $d_j$.
Below $T$ the sum costs $Cg|Q/T|^2$. Above $T$ the
widths larger than $|Q|$ sum geometrically, and
at most $C(1+\log\bigl(\min(K_s,|Q|/T)\bigr))$ others remain.
This proves \eqref{eq:stoppederror}. The imaginary
bounds in \eqref{eq:stoppedcost} follow from the
real affine correlations, the value comparison,
this error and exact reality on the static plane.

\paragraph{Annuli above the stop.}
At zero the affine high increment contains the square of
the new shell and two nonnegative cross products with
the preceding prefix. The square integrates to at least
a constant on a subannulus where the profile changes by
a fixed amount since $T/d_j\le1/K_0$. The error in value
and the $Cg$ interaction error preserve this bound.
Similarly $F_*(0)-\Pi_H(0)$ includes a positive constant
from each disjoint annulus between $C'T$ and $c'B$,
giving the assertion on $a_>$ by \eqref{eq:stoppederror}.

For two affine widths $t'\le t''$ the product integrates
to at most $Ct'/t''$ by the narrower support. If
$t''\ll |Q|$, the additional cost is $Ct''/|Q|$,
since $|q_\theta|\le C t''$ is necessary and curvature
bounds the allowed angular mass. With one width $d_j$
and the other at least $d_j$ the sum is therefore at
most $C(1+\log(L))/L$ for $L=|Q|/d_j\gg1$.
Choose $C_*$ so that the last bound is below $c_*/4$
and then reduce $U$ so that the value and interaction errors
together cost less than $c_*/4$. This gives the asserted
$a_j/2$ bound above $C_*d_j$. For $L\le C_*$
the first and second moments of the increment and
conjugate reversal bound the imaginary part by $CL$
and the change in real part by $CL^2$. Squaring and
using $a_j\ge c_*$ proves the modulus bound.

\paragraph{Loss of the total bubble.}
For $T\le|Q|\le B$ the resolved-displacement proof of
Proposition~\ref{prop:thermalcost} applies to $F_*$
with the grid value errors above. For $0<|Q|<T$ repeat
\eqref{eq:smallshift} on this grid with $C_{\mathrm{tot}}$
and telescope to $m_Q Q$. Thus $F_*(0)-F_*(Q)\ge c'\lambda(Q)$
up to $B$. Here $F_*(0)+J'(0)=a_>$ exactly. By the
even real parts, the high second moment and
\eqref{eq:stoppederror}, the change of $\Re J'$
costs at most
\[
 C|Q/B|^2+Cg\,\lambda(Q).
\]
Since $|Q/B|^2\le\lambda(Q)/\log(1+K_s^2)$ in this range,
increase $K_0$ first and then reduce $U$.

For $|Q|\ge B$ it suffices to show $F_*-\Re\Pi_H\le C$.
In the affine expression the two parts of
$f_{d_*}=(f_{d_*}-f_B)+f_B$ have identical phases
at each point. Mixed products sum by the ratios of
widths across $B$. For two low parts, or two high parts
with $t''\le C'|Q|$, sum $t'/t''$ first and then
$\min(1,Ct''/|Q|)$ over the larger widths. For the
remaining high terms the radii are comparable and
the loss of real part relative to the modulus is at
most $C|Q/t''|^2$ by the squared distance between the
directions of $X$ and $X-q_\theta$. This sums
geometrically. Use the comparison in value and
\eqref{eq:stoppederror}. Outside the mask both bubbles
are zero. Since $a_>\gtrsim\log(K_s)$ we obtain
\eqref{eq:stoppedcost} with a smaller $c_*$.
\end{proof}

\begin{lemma}\label{lem:projectioncost}
Under the same hypotheses let $z_j=P_{\delta d_j}z$,
$v=z_i$ and $E_>=\|z\|_2^2-\|v\|_2^2$. Then
\begin{align}
 \sum_{h_{\mathrm{e}}\le j<i}\sum_{|Q|\le C_*d_j}
       |Q/d_j|^2N_Q(z_j)
 &\le C\big(\mathcal L(v)/\log(1+K_s^2)+E_>\big),
                                           \label{eq:projectedsum}\\
 T^{-2}\sum_\pm\int |w^\pm|^4
 &\le C_{K_s}\big(\mathcal P(D_*(w))+\mathcal L(w)\big).
                                           \label{eq:projectedslow}
\end{align}
The first constant is independent of $K_s$. The second
bound holds for any two signs with $\|w\|_\infty\le C B$,
in particular for $w=v-P_Av$. Apply the transfer mask
inside $D_*$ after forming $w$.

On the full grid let $0=A_0'<A_1'<\cdots<A_r'<A_{r+1}'=\infty$
be arbitrary common radii. For $K_s=B/T\ge2$ and $B\le1$,
every square integrable pair satisfies
\begin{equation}\label{eq:allclips}
 \sum_{j=1}^{r+1}\mathcal L\big((P_{A_j'}-P_{A_{j-1}'})w\big)
   \le \frac{\mathcal L(w)}{\gamma_B},\qquad
 \gamma_B=\biggl(1-\frac{B^2}{12}\biggr)
          \biggl(1-\frac{\log(2)}{\log(1+K_s^2)}\biggr)>\tfrac12 .
\end{equation}
Here $P_\infty=I$. The loss is independent of the number of radii.
\end{lemma}
\begin{proof}
\emph{One loss for the full radial decomposition.}
Use the real Euclidean norm on the two signs with equal weights
$1/2$. Let $D_j=P_{A_j'}-P_{A_{j-1}'}$ in this argument.
For unit vectors $a,b$ and radii $u,v$ write
$D_j(ua)=f_j(u)a$. The functions
$f_j(u)=\min(A_j',u)-\min(A_{j-1}',u)$ are nonnegative,
nondecreasing and sum to $u$. Thus
\[
 \sum_j|D_j(ua)-D_j(vb)|^2
 =\sum_j (f_j(u)-f_j(v))^2+|a-b|^2\sum_j f_j(u)f_j(v)
 \le (u-v)^2+uv|a-b|^2 .
\]
The bound remains true at either zero. Apply it to every
pair of translates before imposing any Fourier mask.

Put $s(Q)=Q_0^2+4\sum_\alpha\sin^2(Q_\alpha/2)$ and $k=K_s^2$.
For $t>0$ translate time by a centred Gaussian of variance
$2t$ modulo $\beta$ and each spatial coordinate by the
difference of two Poisson variables of mean $t$ modulo $M$,
all independent. Its characteristic function is $\e^{-ts(Q)}$.
By Parseval half the mean squared translation difference
has weight $1-\e^{-ts(Q)}$ on $N_Q$. Integrate against
$(\e^{-T^2t}-\e^{-B^2t})\dd t/t$, a positive measure.
Writing its density as $\int_{T^2}^{B^2}\e^{-xt}\dd x$
and integrating first in $t$ gives the weight
\[
 F_k(s(Q)/T^2),\qquad F_k(u)=\log(1+u)-\log(1+u/k).
\]
All exchanges use nonnegative integrands. This weight is
bounded by $\lambda(Q)$ since $s(Q)\le |Q|^2$ and $F_k\le\log(k)$.

For the reverse comparison use $p=\min(|Q|^2/T^2,k)$.
Contract the shortest representative radially to length $B$
if necessary. Every summand of $s$ decreases under contraction,
and on that ball $4\sin^2(x/2)\ge x^2-x^4/12$.
Thus $s(Q)/T^2\ge(1-B^2/12)p$. The function $F_k$ is
increasing and concave with $F_k(0)=0$, and on $0<p\le k$
\[
 \frac{\log(1+p/k)}{\log(1+p)}\le\frac{\log(2)}{\log(1+k)} .
\]
Indeed the left side is a weighted average on $[0,p]$ of
the increasing derivative ratio $(1+x)/(k+x)$ with weight
$1/(1+x)$. This proves $F_k(s(Q)/T^2)\ge\gamma_B\lambda(Q)$,
including the zero mode. The radial inequality applied under
the translation integral proves \eqref{eq:allclips}. The
lower bound on $\gamma_B$ follows already at $B=1,k=4$.
The constant tends to one if $B\to0$ and $B/T\to\infty$.
The remaining electronic estimates will only use fixed $K_s$.

\paragraph{The cost of changing the radius.}
At fixed $Q$ the sum of the weights multiplying $N_Q(v)$
is at most $C\min(1,|Q/B|^2)$ by a geometric sum. Use
concavity of the logarithm. For $z_j-v$ put
$\Delta_l=z_l-z_{l+1}$, $h_{\mathrm{e}}\le l<i$.
Pointwise the vectors $\Delta_l$ have a common direction,
so $\|\sum_l |\Delta_l|\|_2^2\le E_>$.
For smooth annular multipliers $S_m$ supported on
$1/8\le |Q|/d_m\le2$ and one on $[1/4,1]$ in this ratio,
we claim for every relevant shift $r'$ that
\[
 \Biggl\|\sup_l\biggl|\sum_{j\le l} S_{j+r'}^*g_j\biggr|\Biggr\|_2
   \le C\biggl(\sum_j\|g_j\|_2^2\biggr)^{1/2}.
\]
Indeed the full sum has this bound by finite overlap.
Its smooth high pass at $d_{l+r'}$ differs from the partial
sum only on boundedly many adjacent annuli. The supremum
of these errors is controlled by their square sum over $l$
by Parseval. The complementary low pass at width $t$ has
kernel dominated by the periodization of
$C\prod_{\alpha=0}^2 t(1+t|x_\alpha|)^{-3}$, by smooth
Fourier inversion and sampling, since even the largest
radius used is $O(C_*d_*)$. Splitting into dyadic rectangles
bounds its maximum by successive one-dimensional maximal
averages on the time circle and two spatial cycles, counting
periodic repetitions. For completeness, intervals on each
circle at level $s$ have union of measure at most
$C\|f\|_1/s$ by selecting disjoint intervals in decreasing
order of length and covering by their triples, first for
finite families. Averages longer than a period are bounded
by twice the full average. Apply the level estimate to
$|f|\one_{|f|>s/2}$ at height $s/2$ and integrate against
$2s\dd s$ for the uniform squared norm estimate.

Test $S_{j+r'}(z_j-v)$ against $g_j$ and sum first over
$j\le l$ in the pairing with $\Delta_l$. The maximum estimate
and Cauchy--Schwarz give a bound
$C\sqrt{E_>}(\sum_j\|g_j\|_2^2)^{1/2}$.
By duality the sum of squared norms costs $CE_>$.
Multiply by $C4^{-2r'}$ and sum from a fixed lower shift
covering $C_*$. The annuli cover every nonzero frequency
in \eqref{eq:projectedsum}, and the zero mode costs zero.

\paragraph{Recovering each slow component.}
Let $a(x)$ be the time average of one sign of $w$,
$\widehat a(q)=M^{-1}\sum_x a(x)\exp(-\ii qx)$.
Restrict the corresponding block of $D=D_*(w)$ to
frequency $\pi T$ on both sides in reversed coordinates.
Write $r_p,l_p$ for the kinetic halves multiplied by
$\sqrt T$ and $F_p=F^{\mathrm{ev}}(\pi T,p)$ after reflection.
The matrix entry up to sign is
\[
 T^{-1}r_p l_{p'}\frac{F_p+F_{p'}}2
          \zeta(0,p-p')\frac{\widehat a(p-p')}M ,
\]
since the static coefficient $\sqrt\beta\,\widehat a$
is divided by $\sqrt{\beta M^2}$. Choose a smooth real
window $W_p$ equal to one for $|x_{\mathrm{rad}}|\le T$ and
supported on $|x_{\mathrm{rad}}|\le C'T$. Put $N_0=M^2T$.
There are at most $CN_0$ points in the window, the scaled
halves have modulus comparable to one there, and
$N_0^{-1}\sum W_p^2F_p^2\ge c'$. For the last bound
use the strip estimate of Proposition~\ref{prop:thermalcost}
and the cell error $O(P/S)$ after normalization, since a
window derivative costs $C/T$, a form derivative $C/d_J$
and the enlarged strip has area $O(T)$.

Use vectors vanishing outside this window with entries
\[
 u_{x,p}=\frac{W_p\e^{-\ii px}}{A'\sqrt{N_0}\,l_p},\qquad
 v'_{x,p}=\frac{W_p F_p\e^{-\ii px}}{A'\sqrt{N_0}\,\bar r_p}.
\]
A large fixed $A'$ makes both norms at most one, and
orthogonality gives $\sum_xu_xu_x^*\le CI/T$. Their
matrix element is $\pm T^{-1}(ma)(x)$ with symbol
\[
 m(q)=\frac{\zeta(0,q)}{2(A')^2 N_0}
         \sum_p W_pW_{p-q}F_p(F_p+F_{p-q}).
\]
Thus $m(0)\ge c'$ and $|m(q)-m(0)|\le C\min(1,|q|/T)$
by the derivative bounds on the window and form.
The convolution row has bounded sum of moduli since
each unmasked product of two waves costs at most $CN_0$
by Parseval and Cauchy--Schwarz, and the smooth mask
has bounded row. Two applications of Cauchy--Schwarz give
\[
 T^{-3}\sum_x |(ma)(x)|^4
 \le T\sum_x\pairing{u_x,(D^*D)^2u_x}
 \le C\Tr(D^*D)^2\le C_{K_s}\mathcal P(D),
\]
using $\|D\|\le C\|w\|_\infty/T$ in the last step.
The static remainder $(m(0)-m)a$ extended to the full
time circle and the nonstatic part of the same sign of
$w$ each have squared norm at most $C\mathcal L(w)$ by
Parseval, and supremum at most $CB$. Estimating two
powers by this supremum proves \eqref{eq:projectedslow}
for both blocks. The pointwise restriction matters.
For a constant field of arbitrarily large amplitude
$\mathcal L$ vanishes and $\mathcal P(D)\le\Tr D^*D$
grows at most quadratically.
\end{proof}

\needspace{7\baselineskip}

\subsection{The electronic Gaussian margin}\label{loc:7.5}\label{app:d2}

\subsubsection{Regular normalization and exceptional sets}
We return to the independent coordinates of Section~\ref{loc:7.2}.
Use $\nu$ of Section~\ref{loc:7.1} on every high coordinate,
$R_+=T^{-1/384}R_{\mathrm{el}}$ and $R_{\mathrm{el}}=T^{-1/64}$.
The next estimate also permits testing a polynomial after the
regular integration.
\begin{lemma}\label{lem:good}
The function $G(f)=\nu[\mathcal W(\tau_f f+H_Iu)]$ is nonzero
for the two independent signs of the exterior field on every
fixed multiple of the $R_+$ polydisc at sufficiently small $T$.
For a monomial $A$ in the good variables supported on $k$
coordinates, the absolute series in $f$ of the normalized
expectation satisfies
\[
 \biggl\|\frac{\nu[A\mathcal W(\tau_f f+H_Iu)]}{G(f)}
       \biggr\|_\bullet
 \le \e^{Ck}\sup_{|u_i|\le F}|A(u)|.
\]
Here each monomial uses the two signs as a variable and its
conjugate on the physical contour. Coefficients of an analytic
test in $f$ may be summed separately with their absolute weights.
\end{lemma}
\begin{proof}
Expand the logarithm of the integrand in monomials. The
microscopic pointwise size divided by $T$ costs at most
$P\sqrt T R_+=o(1)$, even with fixed larger radii. At a
specified field position a degree $2l\ge4$ costs
$C^{2l}P T^{l-2}R_+^{2l}$, allowing $P$ per field in the
geometric ratio. The quadratic costs $P R_+^2$.
By \eqref{eq:fixedslotcolumn}, prescribing a good
coordinate costs the integrated column at that slot,
also when others read the same coordinate. Thus if
$b_\gamma$ is the absolute monomial weight including its radii, and
$A_\gamma$ is the set of good coordinates used, for each
fixed $c_1$ we have
\[
 \sup_i\sum_{\gamma:\ i\in A_\gamma}
         b_\gamma\exp(c_1|A_\gamma|)
 \le \Delta_+=P T^{3/4}R_+^4=o(1).
\]
The ratio at higher degrees is at most $CPT R_+^2=o(1)$.
Terms without good coordinates factor out exactly.

For a list of $l$ monomials join two indices if their good
coordinates overlap. The absolute joint cumulant is bounded
by $2^{l-1}\prod b_\gamma$ times the number of spanning
trees of this graph. Indeed each moment factors over the
connected pieces of its induced graph. Group the terms of
the partition formula by these pieces. On their quotient
graph the coefficient equals the alternating sum over
connected spanning subgraphs. To check this, expand the
constraint that pieces in one block have no mutual edge as
a product of one minus the edge indicators. The coefficient
of a chosen edge set is the sum of partition coefficients
over coarsenings of its components, zero unless connected.
For a fixed edge order, graphs with the same greedy minimum
tree differ by any subset of the edges later than all edges
on the corresponding tree path. Their signed sum has modulus
at most one. Lift each quotient tree using one fixed actual
edge per incident pair and one fixed internal tree per piece.
Marking the internal edges recovers the pieces, at a cost
of at most $2^{l-1}$ choices per tree.

With the exponential factorial, the rooted child sum at one
coordinate is bounded recursively by
$\sup_i\sum_{\gamma\ni i} b_\gamma\exp(2|A_\gamma|x)$
when the preceding sum is at most $x$. This follows by
ordering the children and dividing by their factorial,
choosing one incident coordinate for each edge. Starting
at zero the bound stays below $2\Delta_+$, even for an
activity multiplier slightly larger than one. At fixed
volume summing one unconstrained root is finite. Thus
exponentiation of the resulting logarithm equals the
integral by continuation from zero, proving nonvanishing.
A single test root gives the logarithmic derivative with
respect to that test, hence the quotient, with children
costing at most $\exp(4k\Delta_+)$. The argument includes
$k=0$ and repeated occurrences at the same coordinate.
\end{proof}

\paragraph{The cost of a prescribed exceptional set.}
We call an exceptional component a hole when we extend the
regular field by zero on it. Put $M(A,E)=M_0(A,E)$ in
\eqref{eq:restore}. At fixed $X_E$ and with a dummy regular
variable on every failed coordinate the ratio to be tested is
\[
 \mathcal R_{A,E}=
 \frac{\mathcal W\big(\tau_f(f+\sum_{a\in A}\one_{B_a}\phi)
                    +H_{I\setminus E}u+H_E X\big)}
      {\mathcal W(\tau_f f+H_Iu)} .
\]
The denominator is the exponential of the ordinary series on
the good domain. There is no reciprocal of the numerator.

The denominator here is the regular integrand. Averaging this
ratio with that integrand, dividing by $G(f)$ and integrating
the failed coordinates gives $M(A,E)$, including the dummy
integrations of mass one.
Fix a nominal side $n$ with $nq_G\asymp d/\sqrt m$.
For the high integral use products of cyclic intervals
of lengths in $[n,2n]$ partitioning the two axes.
Measure fine distances in cell units by dividing site
distances by $n$. For sites $x,y$ in cells $i,j$ and
the corresponding periodic graph distances,
\begin{equation}\label{eq:cellcomparison}
 \dist(i,j)\le 2+\dist(x,y)/n,\qquad
 \dist(x,y)/n\le 2(2+\dist(i,j)).
\end{equation}
Indeed on a shortest fine lift each coordinate crosses
at most one more interface than the number of complete
intervals traversed. Conversely lift along a shortest
cell path and include both endpoint pieces in each
coordinate. A ball of radius $l$ meets $O((1+l)^2)$
cells. Each has area at most $4(nq_G)^2$ and perimeter
at most $8nq_G$ in $Y$ units.

Join failed cells at graph distance at most
$R_0$ to form the sets $B_a$. A failure here
requires a point of modulus at least $cR_{\mathrm{el}}$. Take
$R_0$ with $\log(2+R_0)\le(1+\ell_T)^C$ large enough that
$nq_G R_0\ge1$ and the collars $N_a$ of radius $R_0/3$
to be disjoint even after enlargement by the stencil below.
Write $N'_a$ for the collar of radius $R_0/6$. On complex
low fields in $Y$ units let
\[
 q(z)=\pairing{z,L_{\mathrm{low}}^{-1}z}
 =\frac{\Lambda^2\|z\|_2^2+(1+\Lambda^2)\|\nabla z\|_2^2+
               \|\Delta z\|_2^2}{\Lambda^2-1}.
\]
The inner product uses area $q_G^2$ per site and $-\Delta$
has symbol $\sigma$. Minimize $q(z_a)$ with support in $N_a$,
$|\phi-z_a|\le F$ on $B_a$ and $|z_a|\le C''R_{\mathrm{el}}$ in
$N_a\setminus B_a$. The constraints are closed, convex and
feasible by zero extension of the data. The minimizer is
unique by strict convexity. Here $C''$ is the constant denoted
by $C'$ in Section~\ref{loc:7.1}. We reserve $C'$ locally for the comparison
field in the next lemma. Put $D_{a,0}^2=q(z_a)$. In
particular $z_a$ is unchanged throughout the exterior series.

\begin{lemma}\label{lem:hole}
Let $\widetilde D_a$ be the distance in $\sqrt q$ of a physical
field to the set with modulus at most $F$ on $B_a$ and
$C'R_{\mathrm{el}}$ on $N'_a\setminus B_a$. If that field agrees
with $\phi$ on $B_a$ and is bounded by $CR_{\mathrm{el}}$ on
$N'_a\setminus B_a$, then for $C''\ge C+C'$,
\[
 \frac{c_m R_{\mathrm{el}}^2 |B_a|}{1+\ell_T}
   \le D_{a,0}^2\le (1+C_m/R_0)\widetilde D_a^2 .
\]
The first bound holds separately for $\widetilde D_a^2$.
\end{lemma}
\begin{proof}
With only the mass and the internal gradient on one cell $Q$,
write the energy as $q_Q$. In counting measure its matrix is
$q_G^2 I$ plus the free graph Laplacian, dropping the
closing edges also when an interval fills an axis.
For side lengths $N_1,N_2$, products of normalized
cosines at half-integer sites have modulus at most
$2/\sqrt{N_1N_2}$. The eigenvalues are
\[
 q_G^2+4\sum_{\nu=1}^2\sin^2(\pi j_\nu/(2N_\nu)),
                      \qquad 0\le j_\nu<N_\nu .
\]
The increment is at least $|j|^2/n^2$. Thus
\[
 \sup_Q |z|^2\le
 \biggl[4/(nq_G)^2+C\sum_{0<|j|\le 3n}|j|^{-2}\biggr] q_Q(z)
 \le C_m(1+\ell_T) q_Q(z)
\]
by Cauchy--Schwarz, since $\log(n)=O(1+\ell_T)$. Sum over
the failed cells using $cR_{\mathrm{el}}-F\ge cR_{\mathrm{el}}/2$.
For the upper bound multiply the unrestricted minimizing
displacement by a cutoff in $[0,1]$ equal to one on $B_a$
and supported in $N'_a$. By \eqref{eq:cellcomparison}
the gap to its complement in $Y$ units is at least
$cD$, $D=nq_G R_0$, for large $R_0$. Convolve the
indicator of the $cD/3$ neighbourhood of $B_a$ on the
continuous torus with a periodized smooth probability
bump of radius $cD/6$ and sample at the sites. The
first and second difference bounds $C/D,C/D^2$ follow
from the integral norms of the derivatives before
periodization. Use one if the collar fills the torus.
In the gradient the extra norm is at most $C\|z\|_2/D$,
and in the Laplacian it is at most
$C(\|\nabla z\|_2/D+\|z\|_2/D^2)$ by the discrete product rule.
The three terms of $q$ give the claimed bound by the triangle
inequality, for $D\ge1$. The cut displacement is admissible
by the exterior hypothesis. Only the unrestricted distance is
used as a Lipschitz function of that exterior.
\end{proof}

For the rest of the comparison write $\mathcal A$ for the
activated set, leaving $A$ for a radius. Use $Y$ units on
the right of the following assignments and convert their
images to microscopic units on the left:
\begin{align*}
 z&\longleftarrow \tau_f z_D+H_E X,\qquad z_D=\sum_{\mathcal A}z_a,\\
 y_0&\longleftarrow \tau_f\Big(\sum_{\mathcal A}\one_{B_a}\phi-z_D\Big),
&y-y_0&\longleftarrow \tau_f(f+\chi)+H_{I\setminus E}u .
\end{align*}
Thus $|y_0|\le PT^{3/2}R_{\mathrm{el}}$ and
$|y-y_0|_\bullet\le PT^{3/2}R_+$. Here $\chi$ is
supported on the activated holes and gives independent
increments on both signs at each site. Use the same
coordinate in every submoment containing its star.
We will need a sum over all coordinates even when the
angle maximizing each derivative is chosen separately.
For a numerical coefficient $P_*$ at a physical base define
\begin{align}
 R_{\mathrm{inc}}&=\sqrt{R_{\mathrm{el}}}/F=T^{-1/128}/F,\nonumber\\
 \mathfrak H_r P_*(\phi)
 &=\sum_\alpha r^{|\alpha|}|[\chi^\alpha]P_*(\phi+\chi)|
  =\sum_{k\ge0}\frac{r^k}{k!}\sum_{|\mathbf y|=k}
            |\partial_{\mathbf y}P_*(\phi)| .
                                           \label{eq:holealgebra}
\end{align}
The lists are ordered, with repetitions, giving
$k!/\alpha!$ lists per multi-index. Multiplication
uses the Cauchy product. Substitution of increments
of absolute series norm at most $r$ in each coordinate
costs at most $\mathfrak H_r$, by the triangle inequality
on each monomial. In particular
\[
 \mathfrak H_t P_*(\phi+\eta)\le\mathfrak H_r P_*(\phi)
               \quad(t+\|\eta\|_\infty\le r).
\]
With no hole this is just the modulus.

Take radius $8R_{\mathrm{inc}}$ in the joint absolute series.
The row of $\tau_f$ sums the added variables at each
output point at cost $C T^{3/2}R_{\mathrm{inc}}$ in microscopic
units, which fits the bound above. This sum precedes
the integrations in Lemma~\ref{lem:minortrace}. In particular
the increment is in the zero-constant part of $y$.
The displacement, the clipping maps on it, $y_0$ and
the complementary minors at that base all stay fixed.
The minimum and the tests specifying a hole are never
continued. Extend the comparison
weight to fields off the original rectangle by keeping the
mask inside $p_0$ and its quadratic $\mathcal Q$, and using
the polarized product on the \emph{whole} static field in
the factor with coefficient $\mu_T-r_M$. Radial projection
creates such frequencies. The intermediate extension cancels
between the two ratios below.

The scalar inputs for the next comparison, in addition to
the nonscalar bounds, are the following variations with
one centre removed. Use $r,t$ for degrees of the indicated
arguments, with ordered slots and both signs included:
\begin{align*}
 |L_{j,r}| &\le C^r d_j^{2-r} &&(r\ge2),\\
 |E_r| &\le C^r g b_s^{2-r} &&(r\ge4),\\
 |F_{r,t}| &\le C_{K_s}g b_s^2(C_1/b_s)^r(C_{K_s}/b_s)^t
                                      &&(r+t\ge2).
\end{align*}
Here $F_{r,t}$ refers to the logarithm in Lemma~\ref{lem:low}.
The first follows from Estimate~\ref{est:sector}.
For the second sum \eqref{eq:pairgain} geometrically
up to the stop. Their difference also bounds the pure high
cycles from degree four onwards, using the summed increments.
For the last estimate use \eqref{eq:lowpower} at $p=0$.
Dividing out $Z_f$ forces $a\ge1$ and the ordinary sum
retains one $g$. The high base $C_1$ precedes $K_s$.

\begin{proposition}\label{prop:strong}
Assume the cell and exterior conditions of Estimate~\ref{est:restore},
$S_G\ge1$ and $|r_M|\le TP$. Choose the stop as in
Lemma~\ref{lem:stoppedcost}. For a constant $s=s_{\mathrm{el}}>0$
independent of $U,T,M$ and $A_F=sF^2$,
\begin{equation}\label{eq:strong}
 \|M(\mathcal A,E)\|_\bullet\le
 \exp\biggl[\sum_{a\in\mathcal A}
 ((1-4s)D_{a,0}^2+F^C |B_a|)-A_F |E|\biggr] .
\end{equation}
The norm after the good average sums the exterior
series at radius $R_+$ with $\mathfrak H_{8R_{\mathrm{inc}}}$ on each
coefficient at the prescribed real base.

\end{proposition}
\begin{proof}
Use \eqref{eq:grid} and Proposition~\ref{prop:thermalcost}. We have
$b_M/b\ge1/2$, $\mu_T\asymp T$ and $|\omega_Q-1|\le Cg$
for $\omega_Q=\bar H_Q/|H_Q|$. Also

$g\asymp\sqrt U$ and hence $\ell_T\asymp g^{-4}$.
Put $D_{\mathrm{in}}^2=\sum_{\mathcal A}D_{a,0}^2+\sum_E|X_i|^2$.
This is the input norm by disjointness of the enlarged supports.

Apply \eqref{eq:unused} to
$\xi=(L_{\mathrm{low}}^{-1/2}z_D,X_E,0)$. In orthonormal units the
static amplitudes satisfy $\widehat z_Y=\sqrt{\mu_T}\widehat z$.
Using $H_Q\omega_Q=|H_Q|$ and $\kappa=1$ wherever $\Pi_M\ne0$
gives
\begin{equation}\label{eq:white}
 D_{\mathrm{in}}^2-D_{\mathrm{un}}^2+\Re\mathcal Q(z)
 =g^{-1}\sum_Q\Re\omega_Q N_Q(z)+(\mu_T-r_M)\|\kappa z_0\|_2^2 .
\end{equation}
Here and below the time average has the full time length in
its norm. Static modes have $\omega_Q=1$. The perpendicular
component $(z^--\overline{z^+})/2$ has squared Fourier
modulus $|\omega_Q-1|^2N_Q(z)/4$.

\paragraph{Subtract before estimating the scalar.}
Compare $\mathcal W(y+z)$ first with $\mathcal W(y+m')$,
$m'=P_A v$, $v=P_{\delta b_s}z$ as above. The latter is
within the ordinary convergence ball. Corollary~\ref{cor:clip}
pays $C_\delta E_>$ in the insertion exponent. For the
scalar changes the difference is instead $t_j=z_j-v$.
Put $a_0=\delta b_s$. Expand in $t_j$ around $y+v$,
retaining up to four changed slots in equal H\"older norms.
The other slots among the four cost $C a_0$ and all
additional ones cost $C\delta d_j$. By the anchored degree
$2l$ bound $C^{2l}d_j^{2-2l}$, the sum from $l=2$ costs
\[
 C\sum_{j<i}d_j^{-2}\int(a_0^3 |t_j|+|t_j|^4)
 \le C_\delta E_>.
\]
Indeed $\sum d_j^{-2}\le C b_s^{-2}$ and
$|t_j|\le (|z|-a_0)_+$. For $|z|>2a_0$ sum the fourth
powers using $\min(|z|,\delta d_j)^4$, splitting the
geometric sum at $d_j=|z|/\delta$. For the intermediate
mixed powers use $x^r\le x+x^4$ for $1\le r\le4$.
For a quadratic with one regular slot use
$\|z-v\|_1\le E_>/(\delta b_s)$, giving
$C(1+n_{\mathrm{end}}-h_{\mathrm{e}})P\sqrt T R_+ E_>/(\delta K_s)=o(E_>)$.
The quadratic
in the displacement is retained with its sign.

At the stop, remove the diagonal quadratic of the interacting
scalar $E(w)+F(w,w_c)$ in Lemma~\ref{lem:low}. Its remaining
ordered kernels have the extra factor $C_{K_s}g$ at fixed
degree from the ordinary vertex. Telescope one changed
displacement slot $e$, either $v-m'$ or $v_c-m'$, where
$A<\alpha_{K_s}T$. For $r$ large slots among four, including
the changed one,
\[
 \|e\|_{4/(5-r)}\le
 A^{-(4-r)}\|v\one_{|v|>A_0}\|_4^{5-r}\qquad(1\le r\le4).
\]
Indeed $|e|\le |v|\one_{|v|\ge A}$. Take the other $r-1$
large slots in $L^4$ and the remaining slots in supremum
at most $CA_0$. This works at each fixed translation. Extra
slots use the convergent series at the two clipping radii.
The unmatched quadratic from the secondary projection costs
$C_{K_s}gJ_>$, since the changed slot is supported on
$|v|\ge\alpha_{K_s}T$, where $\int |v|^2\le C_{K_s}J_>$
and $T\int |v|\le C_{K_s}J_>$. For a translated second slot
split at the same threshold and use Cauchy--Schwarz on the
large part. Thus the whole interacting error costs
$C_{K_s}gJ_>$.

At $y_0$ use the three determinants of \eqref{eq:completion}
with their common scalar in Proposition~\ref{prop:base}.
Lemma~\ref{lem:minortrace} and Proposition~\ref{prop:wick} handle
the last determinant and every open contraction with extra
logarithmic cost $C_{K_s}(g+P T^{1/4}R_+)J_>$, reduced to
$C_{K_s}(g+a_*)J_>$ for the weighted inputs, in addition
to the transported insertion. For the first two logarithms
take the difference between the two displacements and then
subtract its value at $y_0$. Write $q_*(w)=-\Tr D_*(w)^2/2$.
Removing the factor $\e^h$ from the common scalar restores
$-h=q_*(y_0+v)-q_*(y_0+m')$. The equal-argument quadratic
of the two logarithms is $q_*$ by \eqref{eq:completion}.
Their variation therefore completes this difference to
$q_*(y+v)-q_*(y+m')$. The secondary projection leaves at most
$C_{K_s}PT^{3/2}R_+\int|v-v_c|=o(J_>)$.
Odd cycles vanish by parity. From degree four onwards there
are both a changed displacement and a changed regular slot.
The latter gains $PT^{3/2}R_+/A$ in the four-slot estimate
or $C_{K_s}P\sqrt T R_+$ in the extra slots. Pure high cycles
use the anchored high bound. In a cycle containing low lines,
a low diagonal costs $C_{K_s} b_s^{3/2}$ in one ray, the
ray sum $Cb_s^{-1/2}$, and the remaining lines have integrated
bounds of Lemma~\ref{lem:minortrace}. Thus a length $l$ cycle with
$k$ low lines costs $C^l C_{K_s}^k b_s^{2-l}$ after removal
of one centre. Sum high strings first in $C\delta$, then
the low series in $C_{K_s}\alpha_{K_s}$, with room for both
slot choices. This leaves $o(J_>)$. The potentially singular
determinant has never been expanded in the large displacement.
\paragraph{One common radius.}
With the weight of Lemma~\ref{lem:stoppedcost} set
$\mathfrak b_s=\mathcal L(v)+(\log(K_s))E_>+T\|z_0\|_2^2$.
Use all grid frequencies, with shortest representatives.
In the notation of Proposition~\ref{prop:base}, take
$\eta_j=CA/T$, $A=T^{3/2}j$ for the dyadic $j$ in
$[T^{-1/32},T^{-1/16}]$. Write $D_j=D_*(v-P_Av)$.
The absolute bubble bound $\|D_*(e)\|_{\mathrm{HS}}^2\le
Cg^{-1}\|e\|_2^2$ gives
\[
 \sum_j\eta_j^2\|D_j\|_{\mathrm{HS}}^2\le Cg^{-1}J_>
\]
by summing $A^2$ up to $|v|$. To compare $\mathcal S(D_j)$
with $\mathcal S(D_*(v))$ use the parallel and perpendicular
parts $(v^-\pm\overline{v^+})/2$. For the parallel part
the multiplier is the absolute bubble minus the real bubble,
nonnegative, even and zero at zero. Use its kernel bounds
$\int|k|\le C/g$, $T^2\int |r|^2|k(r)|\le C$
from Lemma~\ref{lem:stoppedcost}. For its cross form between $P_Av$
and the excess use one difference on each argument by
symmetrizing in the displacement $r$. For any vectors $a,b'$,
\[
 \sum_A |P_Aa-P_Ab'|\,|(I-P_A)a-(I-P_A)b'|\le C|a-b'|^2 .
\]
For comparable lengths, below the smaller length the first
factor costs at most $2A|a-b'|/\min(|a|,|b'|)$, with boundedly
many intermediate radii. For ratio above two sum $2A$ up to
the larger length. The excess is a contraction in both cases.
Parseval against $|k|$ now bounds the sum of absolute cross
forms by $C\sum_Q N_Q(v)\min(g^{-1},|Q/T|^2)\le
Cg^{-1}\mathcal L(v)$. The parallel form of $P_Av$ can be
dropped with its negative sign.

For the other terms use $|\omega_Q-1|\le Cg$ off the static
plane and $\mathcal L(z)\le2\mathcal L(v)+2\sup\lambda\,E_>$.
The common radial multipliers give perpendicular squared norms
at most $Cg^2\mathcal L(z)$ for $v,m',v-m'$. Their nonstatic
squared norms are at most $C\mathcal L(v)$ by
\eqref{eq:allclips} at the single radius $A$ applied to $v$,
since $|Q_0|\ge2\pi T$ there. The perpendicular coefficient is
bounded by $C/g$ and the imaginary cross coefficient is bounded
and vanishes at zero temporal frequency by \eqref{eq:stoppedcost}.
Together they cost $Cg\mathfrak b_s$.

Take the least $j$ minimizing the sum of the squared trace cost
$\eta_j^2\|D_j\|_{\mathrm{HS}}^2/J_>$ and the absolute parallel
cross form divided by $\mathfrak b_s$. Omit zero denominators.
If $J_>=0$ all excesses vanish and if $\mathfrak b_s=0$ then
$z=v=0$. This choice is measurable by finite comparison of
measurable functions of $z$. Averaging over at least
$c\ell_T$ choices gives on the same $j$
\[
 \mathcal S(D_j)\le\mathcal S(D_*(v))+
 C(g+1/(g\ell_T))\mathfrak b_s,\qquad
 \eta_j^2\|D_j\|_{\mathrm{HS}}^2\le C J_>/(g\ell_T).
\]
To bound $\Tr G^3 R'D_j$ split two factors $G$ into the part
from $m'\one_{|v|>A_0}$ and the rest. The former has Schatten
fourth power at most $C J_>$. To see this, split the
Fourier support of each kinetic half $L$ into disjoint
annuli of widths $t$ from $d_*$ down to order $T$.
At each momentum only boundedly many adjacent lines contribute,
including on the last strip. The multiplier squared is bounded
by $C/t$ on a set of Fourier measure $Ct^2$ by the radial
and frequency widths and $MT\gg1$. Thus
$\|L_t\|_{\op}^2\le C/t$ and the squared evaluation norm
is at most $Ct$. The same bounds hold for the adjoint and
with the bounded multiplier $F^{\mathrm{ev}}$ on the kinetic support.
For a multiplication $f$ and right singular basis $(u_i)$
of $fL_t$, Jensen with the measures $|L_tu_i(x)|^2\dd x$
gives, in Schatten norms,
\[
 \|fL_t\|_8^8=\sum_i\biggl(\int|f|^2|L_tu_i|^2\biggr)^4
 \le \|L_t\|_{\op}^6\int |f|^8\sum_i|L_tu_i|^2
 \le C t^{-2}\int |f|^8 .
\]
The sum of the eighth norms costs $CT^{-1/4}\|f\|_{L^8}$.
For either placement of the form let $b$ be the masked
large part. The convolution by $\zeta^\vee$ has bounded
$L^1$ norm by rescaling and periodization, hence
$\int |b|^4\le C T^2J_>$. Split $b$ into two factors of
modulus $|b|^{1/2}$ and apply Schatten H\"older on the
two sides. The fourth power costs $C T^{-2}\int|b|^4$.
For the trace norm use instead the squared evaluation
bound summed over annuli, $C d_*$. Splitting the masked
excess in the same way into two Hilbert--Schmidt factors
gives $\|D_j\|_1\le C d_*\|v-m'\|_1$. With two large factors use
Schatten exponents $4,4,2$. Otherwise use the small operator
bound $CA_0/T$ and the trace norm. The resulting bound is
\[
 C\eta_j J_>^{1/2}\|D_j\|_{\mathrm{HS}}
       +C(d_*/T)(A_0/A)J_>=o(J_>),
\]
since $\|v-m'\|_1\le A^{-3}T^2J_>$ and $A_0/A\le T^{1/96}$.

\paragraph{Quadratic cancellation.}
Let $\mathcal Q_j$ be the quadratics of $L_j$.
On the diagonal the quadratic of $E+F$ is
$\mathcal Q-q_*$ by Lemma~\ref{lem:low}. Adding the
restored $q_*$ difference and subtracting the quadratic
in the prefactor of $\mathcal W$ leaves
$\mathcal Q(y+v)-\mathcal Q(y+z)$ in addition to the high
changes $\sum_{j<i}[\mathcal Q_j(y+z_j)-\mathcal Q_j(y+v)]$,
with $j\ge h_{\mathrm{e}}$. The mixed parts with $y$ cost
$o(E_>)$ as above. Thus the real quadratic before
$-\Re\mathcal Q(z)$ is
\[
 \sum_{h_{\mathrm{e}}\le j<i}\Re\mathcal Q_j(z_j)
 +\mathcal S(D_*(v))
 +\Re\Big(\mathcal Q(v)-\sum_{h_{\mathrm{e}}\le j<i}\mathcal Q_j(v)\Big).
\]

Since $|P_Q|\le N_Q$, the first sum is bounded by
\[
 \Pi_i(0)\|z\|_2^2-c_1'\mathfrak a_s+
                  C(\mathcal L(v)/\log(K_s)+E_>).
\]
Indeed apply the single-shell inequality following
Lemma~\ref{lem:white} with $C_1=C_*$ in \eqref{eq:loss},
then \eqref{eq:projectedsum}. This keeps both the deficit $e_j$
and the cost of the high frequencies of the projected field.

By \eqref{eq:twoblocks} the rest is
$\sum_Q[F_*N_Q(v)+\Re(J'P_Q(v))]$.
Replacing $P_Q$ here by $N_Q$ costs at most
$Cg\mathfrak b_s$. Indeed the real difference is twice
the squared perpendicular component, with coefficient
$C/g$. The imaginary part is bounded by twice the product
of parallel and perpendicular moduli, with bounded
coefficient supported on the nonstatic modes. Apply
the two squared norm estimates above. Thus
\eqref{eq:stoppedcost} bounds the rest by
$a_>\|v\|_2^2-c_2\mathcal L(v)+Cg\mathfrak b_s$,
where $a_>\ge c_2\log(K_s)$ and $\Pi_i(0)+a_>=g^{-1}-r_M$.
First fix $K_0$ large enough to absorb the radius changes
$C_\delta E_>$ and the square-sum errors. On subtracting
\eqref{eq:white} the static coefficient becomes $-\mu_T$,
with two remainders. Indeed
\begin{align*}
 &(g^{-1}-r_M)\|z\|_2^2
       -\big(D_{\mathrm{in}}^2-D_{\mathrm{un}}^2+\Re\mathcal Q(z)\big)\\
 &\quad=-\mu_T\|z_0\|_2^2
       +(\mu_T-r_M)\|(1-\kappa^2)^{1/2}z_0\|_2^2
       +\sum_{Q_0\ne0}
          [g^{-1}(1-\Re\omega_Q)-r_M]N_Q(z).
\end{align*}
Both remainders have $\lambda(Q)\ge c$ on their supports
since the static taper lies beyond the inner pair band and
$d_*/T\to\infty$. They cost $O(TP+g)\mathfrak b_s$ in total
by $1-\Re\omega_Q=|\omega_Q-1|^2/2$ and the bound on $\mathcal L(z)$.

The change of the explicit static prefactor contributes
\[
 (\mu_T-r_M)
    (\|z_0\|^2-\|m'_0\|^2+2\|m'_{0,\perp}\|^2)
\]
and a mixed series bounded by $CTP\|y\|_{\infty,\bullet}
\|z-m'\|_1$. The plus sign follows from
$\Re(a\bar b')=(|a|^2+|b'|^2)/2-2|(a-b')/2|^2$.
Expand the difference of squares about $m'_0$ and use
$\|z-v\|^2\le E_>$, $\|z-v\|_1\le E_>/(\delta b_s)$,
$A\|v-m'\|_1+\|v-m'\|^2\le CT^2 A^{-2}J_>$.
The total absolute cost is at most
\[
 CTP\big[(1+A/(\delta b_s))E_>+T^2 A^{-2}J_>+
                g^2\mathfrak b_s\big]=o(\mathfrak b_s+J_>).
\]
In particular $T^3 A^{-2}\le T^{1/16}$. Keep the fixed real
scalar in its exponential before summing absolute coefficients.
The logarithm on the left of \eqref{eq:realgain} is then at most
\[
 D_{\mathrm{in}}^2-D_{\mathrm{un}}^2-c_1(\mathfrak a_s+\mathfrak b_s+\mathcal P(D_j))
       + C_{K_0}\big(g+(g\ell_T)^{-1/2}+P T^{1/96}\big)J_>.
\]
Indeed the trace uses $(g\ell_T)^{-1/2}$ and
$(d_*/T)A_0/A\le PT^{1/96}$. The regular slot costs
$PT^{3/2}R_+/A\le PT^{5/384}$ when among the four
selected slots and at most $PT^{1/4}R_+$ in the matrix
variation. All remaining small losses on $\mathfrak b_s$
have been absorbed at the fixed stop range.
The coefficient of $J_>$ is $O_{K_0}(g)$.

\paragraph{The fourth power left to the static integral.}
Use $Y$ area and normalized time. Split $m'_Y=u_s+d'$ into
its parallel static part and the remainder. For a thermal
shift $r'$ put $h=\eps_G r'_{\mathrm{sp}}$. Then
\[
 \int\big(|d'|^p+|u_s(\cdot+h)-u_s|^p\big)
 \le C_{K_s} T^{1-(p-2)/16}(1+|r'|)^2\mathfrak b_s,
 \qquad p=2,4 .
\]
Indeed the squared difference multiplier is bounded by
$C(1+|r'|)^2\lambda(Q)$, by the minimum of four and
$|\mathbf Q/T|^2|r'|^2$. Apply \eqref{eq:allclips} at
$A,\delta b_s$, the nonstatic and perpendicular bounds
above and the conversion at power two. For $p=4$ use
$\|m'_Y\|_\infty\le CT^{-1/16}$ twice.

Set $a_0'=\sqrt c\,T^{-3/2}A_0$ and
$J_{\mathrm{stat}}=\int_{|u_s|\ge a_0'/2}|u_s|^4$. Then
\[
 J_>\le C_{K_s}\big(\mathcal P(D_j)+\mathfrak b_s+J_{\mathrm{stat}}\big).
\]
In fact apply \eqref{eq:projectedslow} to $v-m'$ before
masking, using \eqref{eq:allclips} for the excess. On
$|v|>A_0$ one has $|m'_Y|\ge a_0'$ since $A>A_0$.
There $|m'_Y|\le2|d'|$ if $|u_s|<a_0'/2$. Otherwise use
$|u_s|+|d'|$. The fourth power conversion factor is $b/T^2$.
Consequently there are $c_2,C_2>0$ uniform on the fixed stop
range such that for small $U$ and $C_2g\le\epsilon\le1$,
\begin{equation}\label{eq:realgain}
 \log\Biggl(\biggl\|\frac{\mathcal W(y+z)}{\mathcal W(y+m')}\biggr\|_\bullet\Biggr)
 \le D_{\mathrm{in}}^2-D_{\mathrm{un}}^2
       -c_2(\mathfrak a_s+\mathfrak b_s+\mathcal P(D_j)+\epsilon J_>)
       +\epsilon J_{\mathrm{stat}}.
\end{equation}
Choose $c_2$ with $2C_{K_s}c_2\le\min(c_1/2,1)$ and
$c_2\le c_1/2$, then take $C_2$ large enough to bound
the preceding $O_{K_0}(g)$ by $c_2\epsilon$. The remaining
applications use fixed small $\epsilon$.

\paragraph{Returning to the given denominator.}
Write
$D=\bigcup_{a\in\mathcal A} B_a$ for the active union,
$N_D$ for its cell count and $p_D$ for its perimeter,
$q_G$ times the number of nearest-neighbour edges from
$D$ to its complement. Write $\phi_D$ for the prescribed
physical field on $D$, zero elsewhere. Set
\[
 b_*=-y_0=\tau_f(z_D-\phi_D),\qquad
 w=y+m',\qquad w^o=\tau_f f+H_Iu .
\]
In this paragraph the fields on both sides are in scaled
units. The last projection fixes $b_*$ since its microscopic
size $P T^{3/2}R_{\mathrm{el}}$ is $o(A_0)$. Thus $P_Av=P_Az$
with the corresponding rescaling of the radius gives
\[
 |m'-b_*|\le |H_EX|+|\tau_f\phi_D|,\qquad
w-w^o=m'-b_*+\tau_f\chi-H_Eu .
\]
The common regular terms cancel before taking the
absolute series. The last term uses the dummy variables
of the very same good integral.

For a shortest mesh displacement $h$ in $Y$ units,
\begin{equation}\label{eq:perimeter}
  q_G^2\#\{x\in D:x+h\notin D\}\le p_D |h|_1 .
\end{equation}
Indeed telescope $\one_D$ by unit steps in each coordinate,
then sum the absolute differences over the torus. Each
step costs at most $q_G p_D$. Reversing the shift gives
the entrance estimate. Internal interfaces do not enter.
For a single cell $Q$ the same bound holds with
$p_Q\le C_m$. Write $k(h)$ for the filter kernel including
the mesh weight. Rescaling the smooth profile before
periodization gives $\sum_h(1+K_f|h|)|k(h)|\le C$,
by integrating by parts four times and summing the
envelope $C(q_G K_f)^2(1+K_f|h|)^{-4}$.
For each active cell $Q$ put
\[
 d_Q=q_G^2\sum_{x\in Q}\sum_{h:x+h\notin D}|k(h)|.
\]
Then $\max d_Q\le C_m/K_f$ and $\sum d_Q\le C p_D/K_f$.
Use the cell supremum from Lemma~\ref{lem:hole} and
$\sum d_Q^2\le C_m p_D/K_f^2$ to obtain
\begin{align}
\int_{D^c}(|\tau_f\phi_D|+|\tau_f\chi|_\bullet)
 &\le C_m K_f^{-1}\biggl[(F+8R_{\mathrm{inc}})p_D+
     \Big((1+\ell_T)p_D\sum_{\mathcal A}D_{a,0}^2\Big)^{1/2}\biggr],
                                                        \nonumber\\
 \int_D|\tau_f f|_\bullet^4&\le C_m K_f^{-1}R_+^4 p_D .
                                                \label{eq:leakage}
\end{align}
For the increment alone sum the filter coefficients
from $D$ to $D^c$ using \eqref{eq:perimeter} with
the constant input $8R_{\mathrm{inc}}$ on $D$.
In the second line $f$ vanishes on $D$. Use the entrance
estimate on one factor and the full row on the other three.
For the regular inputs $r=|y|_\bullet,\ r_o=|w^o|_\bullet$
it follows that
\[
\int_D(r^4+r_o^4)\le C_m R_{\mathrm{inc}}^4 N_D+
                         F^C N_D+P R_+^4 p_D/K_f .
\]
Indeed $\phi_D+\chi-z_D$ costs $F+8R_{\mathrm{inc}}$ on $D$ and
$C''R_{\mathrm{el}}$ outside, so split it before filtering.
The good high rows cost $PF$. These bounds include the
empty and the full torus, both of perimeter zero.

Use the ordinary logarithms at $w,w^o$ with the common
extension after Lemma~\ref{lem:hole}. Each argument costs
at most $PT^{-1/16}$ in supremum, within the convergence
ball. With any one slot fixed the kernel of degree $2l\ge4$
has variation at most $C^{2l}T^{l-2}$ including two thermal
moments by the conversion in \eqref{eq:units}.
For tuples wholly outside $D$, telescope at the changed
slot. The other three factors cost $PT^{-3/16}$ and
each further pair has ratio at most $PT^{1-2/16}$.
The static quadratic is local in space and needs only
one other slot. By the integrated white columns the cost is at most
\begin{equation}\label{eq:exteriorcost}
 P T^{-3/16}\int_{D^c}(|\tau_f\phi_D|+|\tau_f\chi|_\bullet)
              + P T^{9/16}\sum_E(|X_i|+F).
\end{equation}
This also pays $T^{-3/16}\int_{D^c}|m'-b_*|$. In particular
the filter acts on the hole increment even at fixed displacement.
For tuples meeting both
sides, choose one slot on each side. Their relative spatial
shift is $\eps_G r_{\mathrm{sp}}$ for thermal displacement
$r_{\mathrm{sp}}$. By \eqref{eq:perimeter} and the first moment,
the two logarithms together cost
$P\eps_G T^{-4/16}p_D$, including the slot choices.
On wholly interior tuples of degree at least six the
suprema already give $PT^{1-6/16}N_D$.

\paragraph{Recovering the sign on the active union.}
Use the moment estimates preceding \eqref{eq:realgain}.
At four fixed displacements with $h_1=0$ the anchor
runs over $D_{\symbf{h}}=\bigcap_i(D-h_i)$. Replace each
slot in turn by the appropriate sign of $u_s$ at the
anchor. The error in a slot costs $r+|d'|$ at its own
site plus the translated difference above. For an error
$e$ times three factors $a_i$, use
$|e|\prod_i|a_i|\le C_\epsilon |e|^4+\epsilon\sum_i|a_i|^4$.
Every shifted domain lies in $D$. After the second
moment bound, the errors and the denominator quartic
therefore cost at most
\[
 C\epsilon\int_D |u_s|^4+
 C_{\epsilon,K_s}\biggl[T^{1-2/16}\mathfrak b_s+
                              \int_D(r^4+r_o^4)\biggr].
\]
Complete $D_{\symbf{h}}$ to $D$ in the centred term.
The omitted area is at most $p_D\sum_i|h_i|_1$,
so this costs another $P\eps_G T^{-4/16}p_D$.
Only now does the signed kernel sum give its zero
momentum coefficient $-b_M/(2b)\le-1/4$. The static
quadratic costs at most $\epsilon\int_D |u_s|^4+
C_\epsilon P^2 N_D+CP\|d'\|_2^2+C\int_D(r^4+r_o^4)$
by time averaging and Young's inequality. Choose the
total quartic loss below $1/8$ before decreasing $T$.
The resulting negative term is independent of the
exterior series variables.

\paragraph{Order of absorption.}
On $D$ pay $\epsilon J_{\mathrm{stat}}$ in \eqref{eq:realgain}
from the retained fourth power by taking $\epsilon<1/16$.
Outside $D$ use $\|b_*\|_\infty=o(a_0')$. On
$|u_s|\ge a_0'/2$ this gives
$|u_s|\le 2\int_0^1|m'_Y-b_*|\dd t$ by orthogonal projection
and time averaging. The other three powers cost $CT^{-3/16}$.
Thus \eqref{eq:exteriorcost} suffices on the exterior.

We can now apply Lemma~\ref{lem:white}. The term
$D_{\mathrm{un}}^2+c_2(\mathfrak a_s+\mathfrak b_s)$ absorbs
$8sD_{\mathrm{in}}^2$ for a fixed sufficiently small $s>0$.
This choice precedes the comparison with the perimeter and is
unchanged when $U$ is decreased.
Since $T^{-3/16}/K_f=T^{17/64}$, the square root in
\eqref{eq:leakage} after \eqref{eq:exteriorcost} costs
at most $s\sum_{\mathcal A}D_{a,0}^2+
Cs^{-1}P^2 T^{17/32}(1+\ell_T)p_D$. Also
$P R_+^4/K_f=P T^{73/192}=o(1)$ and $p_D\le C_m N_D$.
The additional perimeter cost per cell is at most
$P T^{17/64}R_{\mathrm{inc}}=o(1)$. The interior cost
is larger. By Lemma~\ref{lem:hole},
\[
 P R_{\mathrm{inc}}^4 N_D
 \le C_m P(1+\ell_T)F^{-4}\sum_a D_{a,0}^2
       =o(s)\sum_a D_{a,0}^2 ,
\]
since $\log(P)=O(\ell_T^{1/4})$. This is where the
fourth power restricts the radius in this proof.
The same estimate applies after the fixed enlargements
in the exterior and interior bounds.
This leaves the bound
\[
 \log\bigl(\|\mathcal R_{\mathcal A,E}\|_\bullet\bigr)\le
(1-6s)D_{\mathrm{in}}^2+F^C N_D+
 PT^{9/16}\sum_E|X_i|+o(1)|E| .
\]
Pay the linear term with $s|X_i|^2+P^2T^{9/8}/(4s)$ per
failure. Polar integration costs at most
$(5s p_F)^{-1}\exp(-5s F^2+o(1))$ for each. Finally apply
Lemma~\ref{lem:good} monomial by monomial with the original
fixed enlargement of the good radius paying $\exp(Ck)$.
This proves \eqref{eq:strong}. For no active labels the
moment is exactly one, with no free volume term.

\end{proof}

\needspace{7\baselineskip}

\subsection{Exceptional regions and their spatial distribution}\label{loc:7.6}

Knowing \eqref{eq:strong} for each set separately does not
suffice to divide by the partition function on the regular
exterior. The number of possible failed coordinates grows
with the area. We first keep track of their positions with a
bound that may be very large at fixed temperature. We shall
then combine this with \eqref{eq:strong} on the same coefficients,
before summing a single failed coordinate.

Call a prescribed hole with all its sites a star. Keep a
fixed catalogue consisting of disjoint stars and distinct
white labels. A set $S$ in the catalogue has moment
$M(S)=M(\mathcal A,E)$ and cumulant $c(S)$ given by
\[
 1+\sum_{S\ne\varnothing}M(S)\omega_S
 =\exp\Big(\sum_{S\ne\varnothing}c(S)\omega_S\Big),
 \qquad \omega_S=\prod_{i\in S}\omega_i,\quad \omega_i^2=0 .
\]
The letters commute. Use $w_a=|B_a|+TD_{a,0}^2$ for a star
and $w_i=1$ for a failure, adding over sets. Write
$Q_T=\exp[(1+\ell_T)^C]$, allowing fixed enlargements.
Let $\tau(S,\gamma)$ be the minimal cost of a tree on the
labels and the distinct sites of the exterior monomial
$\gamma$, with edge cost $(1+\dist)^{1/4}$ in cell units
and free travel within each star. A distinct label at the
same position still costs one to join. Put
\[
\|c(S)\|_\sigma=\sum_\gamma
      (\mathfrak H_{8R_{\mathrm{inc}}} c(S)_\gamma) R_+^{|\gamma|}
                              \e^{\sigma\tau(S,\gamma)} .
\]
Any site measures are included in the coefficients.
The input density in a ball of radius $r$ is bounded by
$D(1+r)^2$, $D\le Q_T$, counting star cells separately.
Indeed in each window of thermal width $a_i$, the grid of
centres has side count of order $1+MTa_i$. A ball meets
at most $C_m(1+ra_i/\eps_G)^2$ of these centres for $r\ge1$.
There are at most $T^{-C}$ windows including the harmonics.
This count does not sum over possible shapes of the holes.

\begin{lemma}\label{lem:spatial}
Use the frame, symbol and phase bounds of Proposition~\ref{prop:strong}
and the ordered spatial estimates of Lemma~\ref{lem:transport}
at every remaining width, with a weight on the joining
lines and all slot positions of the vertices. Use the
actual frequency boxes $|\omega|\le Ct$ at width $t$
from the line support in Lemma~\ref{lem:buildline}. Use a rate
at least $Q_T^{-1}$ for distance to power $1/4$.
Assume the same weighted row and column estimates for
regular inputs as in Lemma~\ref{lem:good}, and bounds $Q_T$
for the absolute weighted kernels of the scalar quadratic
and the bare pair. Require the ordinary one-sector bound
$\epsilon_1'\le C_{H_1}(g+P\sqrt T R_+)$ with fixed $P_0$
and, for terminal scalars of degree $2l\ge4$, weighted
variation $C^{2l}T^{2-2l}$ after one centre is removed, in
microscopic units as in Proposition~\ref{prop:weighinput}. Then, for
$H,\sigma^{-1}\le Q_T$ after
enlargement,
\[
                     \|c(S)\|_\sigma\le \e^{Hw(S)} .
\]
More precisely record a labelled scalar at the number
$b$ of completed fermion integrations since the cut,
including $b=0$ at entry. Group the last connected
average by the multiset $\mathbf b$ of these indices.
For some fixed $0<\rho<1$ the same bound holds for
\[
  \sum_{\mathbf b}\rho^{-\sum_{b\in\mathbf b} b/2}
                \|c_{\mathbf b}(S)\|_\sigma .
\]
This refinement precedes the comparison with the
strong moment bound.
\end{lemma}
\begin{proof}
Propagate one integrated sum per label. This allows point masses at
the physical sources. Until the last
summation allow additional tree vertices, with edge cost
$\dist^{1/4}$. The union of the input trees and the joining
lines pays for the output. To discard extra vertices,
traverse a tree twice and stop at every prescribed vertex,
including repeated visits to a star. Shortcut the intervals
between these stops by subadditivity. A spanning tree in
the resulting connected graph costs at most twice the
original length. The extra unit costs are paid by a fixed
factor per letter and per exterior occurrence, reserving
a larger radius initially. The weak rates on the regular
packets can be obtained by interpolation of the same
absolute sums at rates zero and $Q_T^{-1}$, the latter
with bound $Q_T$. A fraction $(1+\log(Q_T))^{-1}$ of that
bound loses at most a fixed factor relative to a row or
a column of polynomial size in $T$, after enlarging $Q_T$.
Proposition~\ref{prop:weighinput} constructs the joint weights
from \eqref{eq:variation} and the localized compositions of
Lemma~\ref{lem:rate} before using this lemma. Its induction uses
the unmarked electronic lines and scalar coefficients, independently
of the choice of holes. Six moments alone do not imply these weights.

\paragraph{The initial row.}
With the good variables held fixed let $Y_*=\tau_f f+H_Iu$.
The changes are $v_i=H_i(X_i-u_i)$ on failures and
$v_a=\tau_f\one_{B_a}(\phi+\chi)$ on stars. In the normalized
fermion integral at $Y_*$ the new factor on a subset is
\[
 \int\exp\Big(\sum_i(q_i+L_i)+\sum_{i<j}q_{ij}\Big)
           \prod_{i\in E}\lambda_i(\dd X_i).
\]
Here $L_i$ is the bare pair insertion on $v_i$, and the
$q_i,q_{ij}$ are the one- and two-label parts of the
change of the scalar quadratic in $\mathcal W$. Take the
formal logarithm of the generating function of these factors
\emph{inside} the fermion integral. Each nonempty coefficient
retains the singles and replaces the cross exponential by
\[
 \sum_{\mathcal T}\int_{[0,1]^{\mathcal T}}
   \biggl(\prod_{ij\in\mathcal T}q_{ij}\biggr)
   \exp\biggl(\sum_{i<j}t_{ij}q_{ij}\biggr)
                   \prod_{e\in\mathcal T}\dd t_e ,
\]
where $\mathcal T$ runs over trees and $t_{ij}$ is the
minimum on the path from $i$ to $j$. For fixed $X$ this
follows by expanding the exponential in multiple edges
and applying the decreasing rank construction of
Lemma~\ref{lem:transport}. Disconnected terms cancel by
the partition identity. Recombine the exponential before
absolute integration.

For the full frame $R$ in \eqref{eq:unused}, constructed in
Section~\ref{loc:7.2},
put $T_0=\operatorname{\sysr{diag}}(\kappa H_Q^{-1/2})$ on its
nonzero rows. In the original orthonormal units the two
maps in \eqref{eq:tilt} are $T_0 R$ and $R^*T_0$. Thus the
precision on all normalized inputs is exactly
\begin{equation}\label{eq:fullprecision}
 I-R^*T_0 S_0 T_0 R=I-R^*R+
               R^*\operatorname{\sysr{diag}}(g^{-1}/H_Q)R .
\end{equation}
This holds also on the taper by the definition of $H_Q$.
The orthogonality $RR^*=I$ gives a real part bounded
below by $\beta_* I$ with
$\beta_*=\min(1,\inf_Q g^{-1}\Re H_Q^{-1})>0$.
In the present estimates $\beta_*\ge T^C$ by the
symbol and phase bounds. Restriction to high inputs,
then to the inclusion $\iota_E$ of failed coordinates,
is a principal compression at each step. The path
minima average the block indicators
obtained by cutting the tree at a uniform height, so they
preserve this lower bound. Keep the failed quadratic intact.

Give the coefficient on $S$ a temporary weight $\e^{-Hw(S)}$,
retaining absolute summation in all regular inputs with a
fixed reserve per occurrence. On live slots use $L't^{3/4}$
at width $t$. Write $a_t(S;\lambda)$ for the integrated
absolute sum with these factors and tree weight $\e^{\lambda l}$
for the witnessing length $l$, \emph{before} the temporary
weight. The row we propagate is
\begin{equation}\label{eq:onerow}
  x_t=\sup_i\sum_{S\ni i}\e^{-Hw(S)}a_t(S;\lambda).
\end{equation}
All live slots and sectors are summed, including those
at the vertex carrying $i$.

For a star write $r_z=1+8R_{\mathrm{inc}}+\sup_{Q_z}|\phi|$
on its cells. The increments are summed at the same
site before using the filter column. They belong to the
star and add no tree vertex. Lemma~\ref{lem:hole} gives
$\sum r_z^2\le C_m(R_{\mathrm{inc}}^2|B_a|+(1+\ell_T)D_{a,0}^2)
\le Q_T w_a$, hence $\sum r_z\le Q_T w_a$ and
$\max r_z\le Q_T\sqrt{w_a}$. For a failure use
$r_i=1+|X_i|$, absorbing the bounded dummy into the constants.

\paragraph{Vector replacements.}
We give the rest of the estimate also for a label comprising
several cells or boxes. The catalogue is fixed. Each label
has at most $Q_T w_i$ constituents, with the same polynomial
ball count as above after enlarging $D$. Integrations and
local rules split over labels at fixed good values. Keep a
label whole in the rank construction, so its internal pairs
always have multiplier one. Compression and the average
over partitions apply unchanged to the full vector in each
block. In standard real coordinates the free exponent is
$-|X|^2/2$ and the remaining precision is at least $\beta_* I$
in that convention.

For bounded constituents require $\sum r_z^2\le Q_T w(S)$
as above. Allow their joint measures within each label
to have total variation at most $\exp(Q_T w_i)$.
For unbounded constituents take $r_z=1+|X_z|$ with
at most $Q_T w(S)$ real Gaussian coordinates in all,
with restrictions and inverse probability factors at
most two per constituent. On a good box take suprema
on the restricted vector for each assigned occurrence,
reserving a fixed exponential per occurrence. This norm
is submultiplicative even when the box occurs twice.

Use absolute weighted rows and integrated columns bounded
by $Q_T$ per unit of $r_z$ for the synthesis, and the same
bounds for the quadratic and bare pair kernels. A cross
edge with its paths paid then costs at most
$\sum_{z\in i,z'\in j}a_{zz'}r_z r_{z'}$, with
$\sup_z\sum_{z'}a_{zz'}\le Q_T$ in either direction,
by convolution. A dummy retains its own position in
this estimate. In the unextracted exponent keep all
purely unbounded quadratic terms in the precision.
The bounded quadratic costs $Q_T w(S)$ by the two
sums and $2uv\le u^2+v^2$. Mixed terms cost that amount
plus $\beta_*\sum_z|X_z|^2/8$ by weighted Young, using
$\beta_*^{-1}\le T^{-C}$. Terms against the regular
background and the logarithm of the absolute bare pair
series cost $Q_T\sum_z r_z$ by the integrated columns
and the Taylor factorial.

\paragraph{From a forest to a row.}
We give the estimate also for a forest whose components
will be joined by specified insertions. Reserve part of
the spatial decay in $a_{zz'}$. Then
$\sup_z\sum_{z'}\sqrt{a_{zz'}}\le Q_T$ by Cauchy--Schwarz
with the reserved exponential and the density bound.
Each unordered pair of labels occurs at most once.
After bounding the interpolated exponential uniformly
in the forest, the sum of extracted products is thus at most
\[
 \prod_{z<z'}(1+a_{zz'}r_z r_{z'})
 \le\exp\biggl(2\sum_{z<z'}\sqrt{a_{zz'}r_z r_{z'}}\biggr)
 \le\exp\biggl(CQ_T\sum_z r_z\biggr).
\]
Indeed $1+\sum u_j\le\prod(1+u_j)$ for the constituent
pairs of each edge, and one can symmetrize $a$ first.
The bound uses $\log(1+u)\le2\sqrt u$. All paths needed
for the tree weight have already been charged. A fixed
polynomial in $1+\sum r_z+|S|$ fits the same estimate
up to $\exp(Q_T w(S))$. Young's inequality spends at
most another $\beta_*\sum_z|X_z|^2/8$ on all linear
costs. Thus at least half the precision remains even
in the real convention. In $d$ real coordinates the
integral relative to free Gaussian normalization costs
at most $(2/\beta_*)^{d/2}$ before the inverse probability
factors. This gives
\[
             a_t(S;\lambda)\le\exp(Q_T w(S))
\]
at entry, also for the connected unions with insertions
once their paths and polynomial costs are supplied.

For later use let $b_i\ge1$ bound the number of incident
cells of label $i$. For $0<\eta\le1$ we have
\[
 \sum_{S\ni i_0,\ |S|=k}
 \exp\biggl[-\sum_{i\in S} b_i-\eta\tau(S,0)\biggr]
       \le (CD\eta^{-8})^{k-1}.
\]
Choose one minimizing tree per list, rooted at $i_0$.
Ordering its children gives $\prod_i h_i!$ copies for
child counts $h_i$, since the labels are distinct.
For each plane shape allow all assignments, even with
repetition, retaining the divisors $h_i!$. From $i$ the
edge sum costs $CD\eta^{-8}b_i$ by annuli. Summing from
the leaves uses $b_i^{h_i}\e^{-b_i}/h_i!\le1$ at each
vertex. There are at most $4^{k-1}$ shapes by the doubled
walk. Only the fixed catalogue is used.

Use a fraction of the witnessing rate and the traversal
above. Here $b_i\le w_i$, and even $b_i\le Q_T w_i$
only increases the necessary $H$. Indeed after paying
$\sum b_i$ and a fixed cost per label one may retain
$A w(S)$ in the exponent with negative sign by taking
$H\ge Q_T+A$ for an enlarged $Q_T$. Absorb the tree
count there too, using $w(S)\ge k$. This bounds the
entry row in \eqref{eq:onerow} by $\sum_{k\ge1}\e^{-Ak}$.

\paragraph{The same row at the next width.}
For ordinary and labelled nonscalar exponents $J'$ and $X'$
the additional output is
$\log\Bigl(\mathbb E_C\exp(J'+X')\Bigr)-\log\Bigl(\mathbb E_C\exp J'\Bigr)$
with common residual fields. Record scalars at birth. Root
each tree at the unique vertex carrying the prescribed
label. Keep only positive fermion degrees in the
incoming row $x_t$ at rate $\lambda$. With
$0<\delta<\lambda\le1$, we claim that $j\ge2$
labelled and $k$ ordinary vertices together cost
at most
\[
 C^j x_t(D\delta^{-8}x_t)^{j-1}(C\epsilon_1')^k
\]
at rate $\lambda-\delta$, including scalar and live
outputs.
For an ordinary child use \eqref{eq:fixedslotrow}
before integrating the entering line, as in
Lemma~\ref{lem:transport}. The cost $Ct^{-5/2}$ is
cancelled by $t^{e(p,1)+3p/4}=t^{5/2}$.

For a labelled child use a point bound on the joining
line. With the original spatial weight the bound is
$C$, since temporal inversion at fixed lattice
displacement costs at most $CT(1+t/T)\le C't$
times the absolute time integral there, bounded
with the weight by $C/t$. This uses the actual
frequency support also at the last width. Without
the weight the one-entry Gram bound is $Ct^{3/2}$.
Use a fraction $\alpha=(1+|\log(T)|)^{-1}$ of the
weighted estimate. At this reduced rate the bound
is $Ct^{3(1-\alpha)/2}\le C't^{3/2}$ since
$t\gtrsim T$. It pays both slot powers. Make this
initial rate reduction just once before propagating
the row, with inverse rate still at most an enlarged
$Q_T$. Let $z$ be
the parent position, $y$ the child slot and $P_i$ the
support of label $i$. Stop on the first label reached
in the child's tree, before any free jump in a star.
Then $\min_{i\in S}\dist(z,P_i)^{1/4}\le
\dist(z,y)^{1/4}+l$. Spending $\delta$ on the incoming
line and the child's own tree bounds this sum by
\[
  C\sum_i \e^{-\delta\dist(z,P_i)^{1/4}}
          \sum_{S\ni i}\e^{-Hw(S)}a_t(S;\lambda)
   \le C' D\delta^{-8}x_t .
\]
Sum the labels at fixed $z$ by dyadic annuli. Taking
a separate supremum in $z$ for each $i$ would erase the
decay. Sum from the leaves. Each child spends its excess
once, leaving rate $\lambda-\delta$ on the union
of the trees. The root costs $x_t$.

The remaining slots use one ordered determinant. At a labelled
vertex of degree $p$ with $k'$ tree slots the binomial
sum is bounded by
$k'!(2\cdot4^{-3/4}+C/L'+1/L')^p$ after edge accounting.
Choose $L'$ large.
At an ordinary vertex take the larger fixed degree base
$H_1$. Ordering children absorbs the degree factorials up
to $C^{j+k}(j+k-1)!$ before division by $j!k!$, as follows
also from the deletion code in Lemma~\ref{lem:transport}.
These estimates include the last integration with no survivors.

When $j=1$ the whole contribution is the normalized
transport of one insertion. At degree $p\ge1$ the
last binomial bound in Lemma~\ref{lem:transport}
is at most $q_0^p$ for a fixed $q_0<1$, taking $L'$
large and $C'P_0\epsilon_1'$ small. At the final
width no slots survive. This sums the new scalar
and live outputs together. The input tree, the
ordinary trees and their joining lines already pay
for the output tree at the same rate. A scalar
input would have multiplier one and is recorded
separately for this reason.

Take $C\epsilon_1'\le1/2$. Thus the row through
a given label at the next width, including newly
recorded scalars, is bounded by
\[
 q_0 x_t+C_1 x_t\sum_{j\ge2}
                (C_1 D\delta^{-8}x_t)^{j-1}.
\]
Choose $q_0<\rho<1$. We allow new terms in the
labelled exponent at specified stages, as needed when
electronic insertions precede the failures. Let $A_b$
bound both rows added after $b$ steps, including the
initial rows at $b=0$. All additions have the original
tree rate $2\sigma_0$, within the available margin.
Index the live row $x_b$ by step after addition. Let $y_b$ be
the row of scalars born there, including scalar additions.
Choose $0<z\le1/2$ with $2C_1z\le\rho-q_0$. Set
\[
 X_b=\sum_{i=0}^b\rho^{b-i}A_i,\qquad
 \delta_b=(C_1D X_b/z)^{1/8}.
\]
It suffices that
\begin{equation}\label{eq:rowbudget}
 \sum_i A_i^{1/8}
 \le \sigma_0(1-\rho^{1/8})(z/(C_1D))^{1/8}.
\end{equation}
Indeed subadditivity of the eighth root gives
$\sum_b\delta_b\le\sigma_0$. At $x_b\le X_b$ the
ratio above is at most $z$ with this loss, so each
new row before addition is at most $\rho x_b$.
For $X_b=0$ no labelled term propagates and no rate
is spent. Adding $A_{b+1}$ now gives
$\max(x_{b+1},y_{b+1})\le\rho X_b+A_{b+1}=X_{b+1}$.
Thus the rate stays at least $\sigma_0$. For any
positive weights with $v_{b+1}\le\rho^{-1/2}v_b$,
\begin{equation}\label{eq:rowbirths}
 \sum_b v_b y_b\le\sum_b v_b X_b
       \le \frac{\sum_i v_i A_i}{1-\sqrt\rho}
\end{equation}
by summing first over $b\ge i$. With $K$ entrances
of equal size the sufficient bound per entrance in
\eqref{eq:rowbudget} scales as $K^{-8}$ independently
of the number of intervening widths.

Here only $A_0$ is needed and $v_b=\rho^{-b/2}$.
By the entrance estimate we can meet \eqref{eq:rowbudget}
and take $A_0/(1-\sqrt\rho)\le Q_T^{-C_*}$ for any fixed
$C_*$ by increasing $H$ within an enlarged $Q_T$.

Finally take the logarithm in the good average. On each
ordinary monomial first cancel the full $\Pi_M$ against
its opposite in $S_0$ as in \eqref{eq:Zpair}. In the negative
logarithm the remaining quadratic before synthesis is the
static mass with a local spatial kernel and coefficient
$cr_M/(bT)-1$ in $Y$ units.
The terminal scalar tree together with the packet trees
joins all good and exterior coordinates.
Using the weighted packet column at the prescribed occurrence
and weighted rows on the others recovers
$P T^{3/4}R_+^4$ with the weight still attached, by the
degree sum of Lemma~\ref{lem:good}. A prescribed
good coordinate also gives a small marked row by spending
half the weight along its path to a marked cell or label
and summing over that endpoint at cost $Q_T$ by density.
Terms without good coordinates pass unchanged. Keep
the recording weights in this sum, using $C_*$ large
enough to pay the density loss. For the other terms
use Lemma~\ref{lem:good} with both the small labelled
row and $\Delta_+$ for the descendants, rooted at one
specified label. Overlap joins the trees at the same good
coordinate. The normalization removes terms with no
labels. The recording weights multiply under multiset
union. The resulting row is bounded by one with the
temporary weight. Remove it on the prescribed coefficient.
A recording index at least $d$ thus costs an extra
$\rho^{d/2}$ in the unweighted sum over indices.
Sum these indices before using the strong estimate,
which applies to the full expectation.
\end{proof}
\needspace{7\baselineskip}
\subsubsection{Combining the two bounds on the same coefficients}
Use the same coefficient algebra in the next two bounds,
at radius $R_+$ on $f$ and $8R_{\mathrm{inc}}$ on $\chi$.
Let $l_i$ be additive moment allowances, so
$\|M(S)\|_\bullet\le\exp(\sum_S l_i)$, with $l_i\ge-Q_Tw_i$.
The large factor $H$ of Lemma~\ref{lem:spatial} cannot be paid
by the Gaussian margin. We reduce it before summing over the
failed coordinates.

\begin{lemma}\label{lem:trade}
Under Lemma~\ref{lem:spatial}, after enlarging $Q_T$,
\[
 \|c(S)\|_{1/Q_T}\le
 \exp\biggl[\sum_S l_i+C(1+\ell_T)^C w(S)\biggr].
\]
In particular the extra exponent involves no exterior degree.

More precisely take the common rate $0<\sigma_0\le1$
and bound $H$ of that lemma. On every sublist use the
same $H_0\ge1+H+\max_i(-l_i/w_i)_+$.
For $N=|S|\ge1$, $w=w(S)$, set
\begin{equation}\label{eq:masscost}
 A(S)=N\min\Biggl\{\log(N),\,
      C\log\biggl(\frac{C D H_0}{\sigma_0}\frac wN\biggr)\Biggr\}.
\end{equation}
The normalized unweighted sum
$\e^{-\sum_S l_i}\|c(S)\|_\bullet$ is at most $\e^{A(S)}$.
For any $0\le t\le1$, with $x=\sigma_0\tau(S,\gamma)$,
\begin{align}
 &\sum_\gamma R_+^{|\gamma|}
   \big(\mathfrak H_{8R_{\mathrm{inc}}}c(S)_\gamma\big)
   \exp\big(tx+(1-t)(x-H_0 w+A(S))_+\big)\nonumber\\
 &\hspace{12mm}\le 2\exp\biggl(\sum_S l_i+
                     (1-t)A(S)+t H_0 w\biggr).
                                      \label{eq:masslength}
\end{align}
In particular the cost at a single label has no
logarithmic loss in the unweighted norm, however large
the hole.
\end{lemma}
\begin{proof}
Multiply moments and cumulants by $\exp(-\sum_S l_i)$,
writing $m,u$ for the results in the exterior coefficient
algebra. Then $\|m\|_\bullet\le1$. For a partition into
$k$ parts the absolute cumulant multiplier is $(k-1)!$.
Ordering the parts gives at most $k^N$ surjections, so
the total cost is at most $\sum_{k=1}^N k^{N-1}\le N^N$.

For the other estimate we first allow any additive
masses $w_i\ge1$ with incidence count bounded by
$D w_i(1+r)^2$ from label $i$ and normalized spatial
sum at most $\exp(H_1w)$ on every sublist, $H_1\ge1$.
Initially $H_1=H_0$. Dropping exterior sites by doubled
traversal gives
$\|u(S)\|_\bullet\le\exp(H_1w-\sigma_1\tau(S,0))$
with $\sigma_1=\sigma_0/2$. The unit edge costs also obey
the triangle inequality along any shortcut avoiding stars.

For distinct labels set $d_{ij}=1+\dist(i,j)$. Join the
labels in $S$ with $d_{ij}\le R$ and let $u_R(S)$ be the
cumulant of the resulting $k$ components using $m$ on unions.
On a new subset recompute the components. Write $l_R$ for
their cheapest tree cost at exponent $1/4$ using minimum
distances across the components. Expanding in $u$ gives
only partitions connecting the components, since otherwise
the partition coefficient vanishes. Their total internal
tree cost is at least $l_R$. Use half the rate to sum these
partitions by choosing a canonical tree on each part.
The resulting forest determines the partition. Orient to
one root per tree, and allow each vertex independently to
have no parent or any parent. At edge cost at most $t\ge1$
there are at most $CD w_i t^8$ choices. Integrating this
count against $(\sigma_1/2)\exp(-\sigma_1 t/2)\dd t$
gives a factor $1+CD\sigma_1^{-8} w_i$ per label.
Since $\log(w_i)\le w_i$, this proves
\[
 \|u_R(S)\|_\bullet\le
 \exp(H_2 w-\sigma_1 l_R/2),\qquad H_2=H_1+C\log(2D/\sigma_1).
\]

For $R'>R$ let $G$ have the $R$ components as vertices,
adjacent if an $R'$ link joins them. For a subfamily $X$
write $S_X$ for its union of labels. Its $R'$ components
are given by the induced graph $G[X]$. Moment inversion
on those components gives
\[
 m(S_X)=\sum_{\pi\ \text{partition of }X}
  \prod_{B\in\pi}u_{R'}(S_B)
  \prod_{\{B,B'\}\subset\pi}(1-\one_{\{B\sim_G B'\}}).
\]
Here adjacency means at least one edge across the two
parts. The product permits exactly unions of whole
components. On expanding it, each graph factors over
its connected pieces with the same induced rules.
Taking the logarithm with one square-zero variable per
vertex gives, for the full vertex set,
\begin{equation}\label{eq:inducedtrade}
 u_R(S)=\sum_\pi\prod_{B\in\pi}u_{R'}(S_B)
       \sum_{H\ {\mathrm{spanning},\ connected\ in}\ G/\pi}
                         (-1)^{|E(H)|}.
\end{equation}
Use the simple quotient without loops, with sum one
on a singleton. On the path $1,2,3$ the part $\{1,3\}$
uses $m_{13}-m_1m_3$, since the middle vertex is absent.
Its partition with $\{2\}$ thus supplies one of the two
copies of $m_1m_2m_3$ in the cumulant. Only after the
signed sum use the tree bound of Lemma~\ref{lem:good}.

Start above the diameter plus one, where $u_R=m$, and propagate a
bound $\exp(A_R w)$ backwards at radii
$0,R_1,2R_1,4R_1,\ldots$, with $R_1=(32H_2/\sigma_1)^4$.
For $k=1$ or $\sigma_1 l_R\ge2H_2w$ the unit bound suffices.
Otherwise $v=(k-1)/w\le1$ and for $R>0$,
$v\le2H_2/(\sigma_1 R^{1/4})$.
Within each part join its $R'$ components by a minimal
tree and use links of length $d_{ij}\le R'$ within them.
Together with the external tree this is a two-coloured tree
on the $k$ components. Its internal colour recovers the
partition. If $J'$ is its cost, the excess over
$(k-1)(R')^{1/4}$ is at most the sum of the $l_{R'}$ of
the parts. Taking the better of the two bounds on each part
therefore gives beyond $\exp(A_{R'} w)$ at most
\[
 \exp\Bigl\{-b'\big[J'-(k-1)(R')^{1/4}-2H_2w/\sigma_1\big]\Bigr\},
 \qquad b'=(R')^{-1/4}\le\sigma_1/2 .
\]
Indeed for cost $l$ and mass $w'$ the smaller of one and
$\exp(H_2 w'-\sigma_1 l/2)$ is bounded by
$\exp[-b'(l-2H_2w'/\sigma_1)]$.
Orient to a fixed component. For each other component $Y$,
summing its possible outgoing edges with weight
$\exp[-(d_{ij}/R')^{1/4}]$ costs at most $CD(R')^2 w(Y)$
including both colours. The arithmetic-geometric mean bounds
the product of the $k-1$ masses by $v^{-(k-1)}$. Thus a
sufficient increment $A_R-A_{R'}$ is the supremum of
\[
 2H_2/(\sigma_1(R')^{1/4})+v\log(CD(R')^2/v).
\]
At $R=2^j R_1$ one has $v\le2^{-j/4}/16$. Summing the
geometric series and its first moment, including the last
step to zero, gives $A_0\le C\log(2DH_2/\sigma_1)$ here.
Since $d_{ij}\ge1$, $u_0=u$. Now fix the target list
and put $m_*=w(S)/N$ for its original masses.
Run this estimate with
\[
  w_i'=1+w_i/m_*,\qquad D'=m_*D,\qquad H_1'=m_*H_0.
\]
Both incidence counts and normalized spatial bounds
hold on every sublist since $m_*w_i'\ge w_i$.
The moment bound stays one. Using this same $m_*$
throughout \eqref{eq:inducedtrade} preserves additivity,
and $\sum_S w_i'=2N$. With
$H_2'=H_1'+C\log(2D'/\sigma_1)$ the logarithm of the
resulting bound is at most
$CN\log(C D H_0 m_*/\sigma_0)$, as claimed.

The weight in \eqref{eq:masslength} is the larger of
$\exp(tx)$ and $\exp(x-(1-t)(H_0 w-A(S)))$.
Use H\"older on the first sum between the unweighted
and spatial estimates, and the spatial estimate directly
on the second. Both use the same normalized coefficients
after summing the signed contributions. Undoing the
normalization proves the formula. Finally take
$H_0\le1+2Q_T$, $t=1/(2H_0)$ and use
$N\log(w/N)\le w-N$ to obtain the first assertion.
\end{proof}

\needspace{7\baselineskip}

\subsection{Restoration of the electronic integral}\label{loc:7.7}\label{app:d3}

\subsubsection{The denominator and the connected insertion}
Use ordinary variables $t_i$ for failures and commuting
square-zero variables $\omega_a$ for stars. At fixed values
on all holes set
\[
 \mathfrak M(\omega,t)=
 \sum_{\mathcal A,E} M(\mathcal A,E)\omega_{\mathcal A}t_E .
\]
The following identities use the same zero extension of $f$
in every coefficient. Define $Z_{\mathcal A}$ to be the full
high integral in the numerator of the comparison at
$\mathcal A$, and $Z_\varnothing=Z_\varnothing(0)$.

\begin{proposition}\label{prop:restore}
Under the joint hypotheses of Proposition~\ref{prop:strong}
and Lemma~\ref{lem:spatial}, on any fixed multiple of the
$R_{\mathrm{el}}$ exterior polydisc
the regular $Z_\varnothing$ is nonzero, and
\begin{align*}
 \log(Z_\varnothing)
   &= |I|\log(p_F)+\log\bigl(G(f)\bigr)+\log\bigl(\mathfrak M(0,1)\bigr),\\
 \log\biggl(\sum_{\mathcal A}\omega_{\mathcal A}
               \frac{Z_{\mathcal A}}{Z_\varnothing}\biggr)
   &=\log\bigl(\mathfrak M(\omega,1)\bigr)-\log\bigl(\mathfrak M(0,1)\bigr).
\end{align*}
The last term in the first line has absolute sum anchored at
one cell at most $\exp(-F^2/P)$, including a third diameter
moment. For a prescribed nonempty star set the second line
has a connected expansion with one cost
$\exp[(1-2s)D_{a,0}^2+F^{C'}|B_a|]$ per star. These bounds
keep the joint absolute sum in exterior variables and
hole increments inside any supremum over physical
hole values. Before charging the
exterior incidences one can retain $R_+$ on their slots
and the weight $\exp(\tau/Q_T)$ joining the stars and
these slots, enlarging $Q_T$ by a fixed power if necessary.
More precisely fix $A_F$ from \eqref{eq:strong} and put
\[
                 a_F=A_F-F=(1-o(1))A_F .
\]
The scalar body $\mathfrak M(0,t)$ has no zeros on
$|t_i|\le\e^{a_F}$ simultaneously. The same absolute
series estimates for the logarithms hold there with
$\exp(-F/4)$ in place of $\exp(-F^2/P)$ for the
anchored term without stars.
\end{proposition}
\begin{proof}
The moment identity expresses $\mathfrak M$ as the sum of
products of $c(S)$ over mutually disjoint nonempty sets.
Although all letters were square-zero when extracting
$c(S)$, the failure variables in this identity are ordinary
before taking the logarithm. For one failure alone the
logarithm at $t_i=1$ is $\log(1+c(\{i\}))$. The repetitions
are necessary.

We give the length estimate so it will also apply
to the marked and fixed-value integrals below.
Use $\sigma_0,H_0$ of Lemma~\ref{lem:trade} and write
\[
 b(S)=\sum_{a\in S\ {\mathrm{star}}}|B_a|,\qquad
 w_0(S)=b(S)+e+r,\qquad w(S)=w_0(S)+T E .
\]
Here $e$ counts failures and $r$ counts marked letters
(zero for now). In \eqref{eq:strong}, $E=\sum_a D_{a,0}^2$.
Use a common $H_0=1+H+A_F$ with $H$ large enough for
the spatial estimates under consideration. Choose
$h=F$ for the stated radius $a_F$. More generally allow
$F\le h\le A_F$ and set
\begin{align}
 t_h&=\min\{1/4,h/(16H_0)\},\qquad \sigma=t_h\sigma_0,\qquad
 \chi=\min\{1/2,s/(4T H_0)\},\nonumber\\
 p^\circ(S,\gamma)&=(\sigma_0\tau(S,\gamma)-H_0w_0(S))_+,
 \qquad p(S,\gamma)=(\sigma_0\tau(S,\gamma)-H_0w(S))_+ .
                                      \label{eq:freeprice}
\end{align}
Throughout $H_0,\sigma_0^{-1},\chi^{-1},\sigma^{-1}\le Q_T$
after enlargement. In the absolute sum we may keep
\begin{equation}\label{eq:jointlength}
 \exp\bigl(\sigma\tau(S,\gamma)
          +\max\{p(S,\gamma)/2,\chi p^\circ(S,\gamma)\}\bigr).
\end{equation}
Indeed $p^\circ\le p+H_0 T E$, so the maximum is
at most $p/2+s E/4$. By \eqref{eq:masslength} the
logarithmic cost beyond the moment allowances is at most
\[
 \log(2)+C N\log(C D H_0/\sigma_0)+C(w-N)+h w/16+s E/4
                      \le h w_0/4+s E/2 .
\]
Here $N\le w_0$, $\log(Q_T)=o(F)$ and $(1+A_F)T=o(s)$.
The same proof works for $h=L_T$ below once
$\log(C D H_0/\sigma_0)=o(L_T)$.

Multiply each star letter temporarily by
$\exp[-(1-2s)D_{a,0}^2-F^{C'}|B_a|]$ with $C'$ large.
This leaves at least $sD_{a,0}^2+F^{C'}|B_a|/2$
per star and $A_F-h/4$ per failure in decay.
Give each failure the factor $\exp(A_F-h)$, leaving
$3h/4$ per failure. At $h=F$ this gives $a_F$, and
$F/A_F=1/(sF)\to0$. At $h=A_F$ one may instead keep
$\exp(A_F/4)$ per failure with $A_F/2$ left for summation.

For $h=F$ write $a(S)$ for the absolute sum of the
resulting coefficients at $R_+$, including
\eqref{eq:jointlength} with $\sigma$ halved in its
first term only. Put $b_i=|B_i|$ for a star
and $b_i=1$ for a point. By doubled traversal the
other half gives decay at rate $\sigma/4$ on a tree
of labels alone. Hence for a prescribed label $i_0$,
\begin{equation}\label{eq:failuregas}
 \sum_{S\ni i_0,\ |S|=k}\e^{2k}a(S)
  \le \e^{-(3F/4-3)k}(C D\sigma^{-8})^{k-1}.
\end{equation}
Indeed use $3F/4+b_i-1$ of each remaining allowance
and the rooted sum in Lemma~\ref{lem:spatial} with
$\eta=\sigma/4$. The $2k$ in the row and the unit
refund per label account for $3k$.

The row sums to at most $\exp(-F/2)$ for small $T$.
Expand the logarithm with the alternating connected
coefficient of overlaps, bounded by its spanning trees.
A root set $S$ can receive children through any one
of its labels. With descendant row $x\le1$ their
factorial gives at most $\exp(x|S|)$. Iteration
from zero therefore preserves the row bound, with
$\exp(|S|)$ to spare. A prescribed repeated label
can be rooted by marking any one set containing it.
The sum at finite volume converges even with a fixed
further enlargement of the failure radii. Exponentiating
first near zero and continuing gives the polynomial
identity and proves nonvanishing of the scalar body.
At $t=1$ use \eqref{eq:restore}.
Each specified star occurs once. A cluster without
stars contains at least one failure, so returning to
unit radii gains at least $\exp(-a_F)$ on it.

Keep the Taylor allocation $(\gamma_j)$ on a connected
list $\mathcal C=(S_j)$ through the signed overlap sum.
Write $L_{\mathcal C}=\sum_j\tau(S_j,\gamma_j)$,
$f_{\mathcal C}=\sum_j e(S_j)$ and
$P^\circ_{\mathcal C}=\sum_j p^\circ(S_j,\gamma_j)$.
The weight still includes
\begin{equation}\label{eq:clustertail}
 \exp\bigl(a_F f_{\mathcal C}+\sigma L_{\mathcal C}/2
                       +\chi P^\circ_{\mathcal C}\bigr).
\end{equation}
For $f_{\mathcal C}=j$, $L_{\mathcal C}\ge d$ the cost
after retaining $\sigma L_{\mathcal C}/4$ is thus reduced by
\[
 \exp\Bigl(-a_F j-\sigma d/4
     -\chi\big(\sigma_0 d-H_0[b(\mathcal A)+j]\big)_+\Bigr).
\]
Indeed the positive parts add to at least the positive
part of the sum. The holes enter once, the failures
with multiplicity. At fixed real hole values one may
instead use $\tfrac12\sum_j p(S_j,\gamma_j)$, replacing
$\chi$ by $1/2$ and adding $T\sum_a D_{a,0}^2$ inside
the brackets. The estimates concern the allocated terms
before collection at a common total degree.

For an exterior anchor spend a fraction of the weight along
a path to a label and sum the endpoint by density at cost
$Q_T^C$ times its number of cells. To bound diameters,
expand the tree through the common labels. Its union has
diameter at most $\sum_a\operatorname{\sysr{diam}} B_a+\tau_*^4$
where $\tau_*$ sums the tree costs in the cluster. Indeed
one can use a simple path on the contracted supports.
Use $\operatorname{\sysr{diam}} B_a\le R_0 |B_a|$ and
$\sup_{x\ge0}(1+x^{12})\e^{-x/(C Q_T)}\le C' Q_T^{12}$.
These factors fit the reserves above. Reducing the radius
gives $(C T^{1/384})^{|\gamma|}$, paying a fixed exponential
per distinct exterior cell. No factor $Q_T$ per such cell
has been used. Throughout, the estimates hold for one fixed
choice of all hole values.
\end{proof}

\paragraph{Sign on the physical contour.}\label{par:adjoint}
At zero connection write $\check k=(-k_0,\bk)$. Conjugate
coefficients, reverse the word and exchange the two field
signs with $k\mapsto\check k$. A contracted annihilator
followed by a creator returns in that order. Reversal of
the whole word preserves crossings of contraction arcs.
For the high line this gives the conjugate coefficient
since $\xi(-\bk)=\xi(\bk)$. At a tie the ordered density
returns to itself, retaining the left limit of
Proposition~\ref{prop:uv}. The on-site vertex is fixed.
By induction the diagonal quadratic obeys
$n_j(\check k)=\overline{n_j(k)}$. Both absorption and the
real bulk profiles preserve this rule on the grid.
The real even form in \eqref{eq:form} obeys
$F^{\mathrm{ev}}(\check k)=F^{\mathrm{ev}}(k)$ since the $B_2$ mode
is even under spatial inversion. Thus $b_Q$ and
$\bar b_{\check Q}$ exchange in \eqref{eq:bcut}.
This argument works on the finite polynomial, also at its zeros.

The roots of $H_Q$ and $H_{\check Q}$ are conjugates.
Choose identical windows on these harmonics and exchange
their white input lists, keeping the static variables fixed.
The input law and good tests are invariant. The two synthesized
arguments transform by $u^\pm_Q\mapsto\overline{u^\mp_{\check Q}}$,
so the integrand in \eqref{eq:Zpair} goes to its conjugate.
The ordinary logarithm has the same property by its series
at zero. Thus the good average remains real when its
ordinary logarithmic integrand is multiplied by a real
parameter between zero and one. Lemma~\ref{lem:good} keeps
it nonzero, so it is positive. Multiplying all failure
variables by the same real parameter preserves reality by
the same permutation and nonvanishing by
Proposition~\ref{prop:restore}. Hence $Z_\varnothing>0$
there. Reversal of Grassmann order with exchange of signs
at fixed momentum, followed by spatial inversion, gives
invariance under conjugating the static argument. Translation
and square symmetries apply to the recomposed covariance
with square-symmetric profiles. A common sign of the pair
form cancels by neutrality. This reasoning requires neither
translation invariance of a conditioned subgrid nor a
positive lower bound on $Z_{\mathcal A}$ for a large insertion.

\paragraph{Conclusion of the estimate at zero sources.}
We collect the bounds for Estimate~\ref{est:restore}.
For a single failed coordinate, after the
boundary errors the comparison costs $(1-6s_{\mathrm{el}})|X|^2+
PT^{9/16}|X|+o(1)$ in the exponent. Pay $s_{\mathrm{el}}|X|^2$
for the linear term at cost $P^2T^{9/8}/(4s_{\mathrm{el}})$.
The radial integral against $\lambda$ is at most
$\exp(-5s_{\mathrm{el}}F^2+o(1))/(5s_{\mathrm{el}}p_F)$.
This leaves the allowance in \eqref{eq:failure}. For the
connected estimate it matters that the letters of the sets
$B_a$ have square zero whereas a failure can occur repeatedly
in the logarithm. Even with one high coordinate the latter
contains $\log(1+t_iM_0(\varnothing,\{i\}))$. Subtracting the
term independent of the letters $\omega_a$ at $t_i=1$ divides
by the entire restored $Z_\varnothing(0)$.

For example, write $R_A=Z_A(0)/Z_\varnothing(0)$. For two
prescribed components the coefficient of $\omega_1\omega_2$ in
the resulting logarithm is
\[
 R_{\{1,2\}}-R_{\{1\}}R_{\{2\}}.
\]
This follows already from $\log(1+z)=z-z^2/2$ in the ideal
generated by these two letters. The subtraction is meaningful
even if one of the three exceptional numerators vanishes.
The estimates with insertions will be proved in
Section~\ref{loc:8}.

\needspace{7\baselineskip}

\subsection{The effective two-dimensional theory}\label{loc:7.8}

We now let the low field vary. The list of holes is determined
by that field. In the following identity the division involves
the exterior field alone, so the preceding positivity argument
applies for every value of the field being integrated. For the
moment the identity with sources is algebraic. The estimates
on its two derivatives are the subject of Section~\ref{loc:8}.

\begin{theorem}\label{thm:staticlaw}
With $\phi$ of normalized proper complex law of covariance
$L_{\mathrm{low}}$, let $\mathcal B(\phi)$ be the full list of its
exceptional components and set $f=\phi$ off their union and zero
on it. Then
\begin{align}
 Z_M(\eta)&=\mathcal N_M\,\mathbb E_{L_{\mathrm{low}}}
       [Z_{\mathcal B(\phi)}(\eta)],\label{eq:staticZ}\\
 Z_{\mathcal B(\phi)}(\eta)
 &=Z_\varnothing(0;f)\,
    \frac{\sum_E M_\eta(\mathcal B(\phi),E)}
         {\sum_E M_0(\varnothing,E)} .\nonumber
\end{align}
The regular scalar is $p_F^{|I|}G(f)\sum_E M_0(\varnothing,E)$.
Its connected correction and the exceptional factors obey
Estimate~\ref{est:restore}. On the regular domain, upon including
the Gaussian density, the extracted local potential is
$c_2|\phi|^2+\lambda_4|\phi|^4$ and the remaining kinetic symbol
is $L_{\mathrm{low}}^{-1}(p)-L_{\mathrm{low}}^{-1}(0)$.
\end{theorem}
\begin{proof}
Compose the independent static and complementary fields of
Lemma~\ref{lem:split} with the window map. Their joint Gaussian
image has exactly the covariance in \eqref{eq:tilt}, including
the two signs on every nonstatic mode. Condition on $\phi$ and
apply \eqref{eq:restore} on the partition determined by this field.
The regular denominator is nonzero by Estimate~\ref{est:restore}.
This proves \eqref{eq:staticZ} including the vacuum. For precision,
on the regular domain the remainder in the action is exactly
\[
 -\log\biggl(\frac{Z_\varnothing(0;\phi)}{Z_\varnothing(0;0)}\biggr)
 -q_G^2\sum_x\bigl[
  (c_2-L_{\mathrm{low}}^{-1}(0))|\phi(q_Gx)|^2+
                           \lambda_4|\phi(q_Gx)|^4\bigr].
\]
The subtraction is \eqref{eq:c2} and the constant quartic evaluated
at zero external momenta. It leaves all nonlocal differences,
higher contractions and connected terms. The extracted constant
$Z_\varnothing(0;0)$ remains in the vacuum. For exceptional fields
the ratio in \eqref{eq:staticZ} is used directly.
\end{proof}

For $\eta_1,\eta_2$ coupled to $P_x(\tau),P_y^\dagger(0)$,
respectively, we obtain in the original units
\[
 G_M(x,y;\tau)=
 \frac{\mathbb E_{L_{\mathrm{low}}}[\,[\eta_1\eta_2]
                Z_{\mathcal B(\phi)}(\eta)]}
      {\mathbb E_{L_{\mathrm{low}}}[Z_{\mathcal B(\phi)}(0)]}.
\]
The coefficient is taken with \eqref{eq:physicalmarks} inside the
fermion integral. For integrated sources use \eqref{eq:source},
including $1/\beta$. For the twist one must retain the derivatives
of all scalar factors as well as those of the measure if the
covariance is varied. With the bilinear prescription of Section~\ref{loc:3.1}
we may keep the covariance fixed at its zero-twist value and
differentiate the interaction, including its second derivative.

We have thus reduced the problem to a complex field on the lattice
of spacing $q_G$ and side $S_G$. Its local potential has the Wick
form centred at \eqref{eq:radialshift}. This is a statement about
the local polynomial. To conclude that the modulus of a cell
average is concentrated near $\sqrt{u_M}$ we still have to integrate
the remainder and the exceptional configurations at fixed directions
of the averages. We shall first identify the insertions that
must be carried through this integration.

\clearpage

\section{Electronic observables in the pair field representation}\label{loc:8}

The weight obtained in Section~\ref{loc:7.8} determines the
partition function at zero source. The two derivatives of the
partition function contain additional information. For example,
the term $-A_{h,12}$ in \eqref{eq:physicalmarks} survives even
when both arguments of the auxiliary pair field are put equal
to zero, if the corresponding scalar coefficient is nonzero.
We follow both differentiations from the ordered electronic
product, retaining the positions at which they were taken.

\needspace{7\baselineskip}

\subsection{External pair sources}\label{loc:8.1}

We begin with a point about normalization. The denominator
$Z_\varnothing(0)$ used in Section~\ref{loc:7.7} was evaluated
without sources, and is to be kept fixed during both
differentiations. Thus even the term with no exceptional
component has derivatives.

\subsubsection{The connected functional with physical sources}
We specify precisely where the assertion about the third moment
in Estimate~\ref{est:restore} applies. With the convention of
\eqref{eq:restore} take the coefficients of
\[
 \log\biggl(\sum_A\omega_A\frac{Z_A(\eta)}{Z_\varnothing(0)}\biggr),
 \qquad \omega_A=\prod_{a\in A}\omega_a,\quad \omega_a^2=0 .
\]
This logarithm exists in the algebra of the letters since the
body is one. An individual $Z_A(0)$ may vanish. Also, a product
of two separate first derivatives need not be summable in their
separation. We need the cancellation of that product before
estimating the summation over the second position.

\begin{proof}[Proof of the assertion with insertions]
Use Appendix~\ref{app:b4} to bring the physical sources to the cut.
The logarithmic input there is
$\eta_1B_1+\eta_2 B_2+\eta_1\eta_2B_{12}$. It depends on the
remaining fermions only. Indeed all insertions occur before the
Hubbard--Stratonovich identity, which at fixed Grassmann argument
multiplies by a factor independent of the two letters. We include
any scalar in $B_I$. Indeed $B_I=X_h^I=-A_{h,I}$, hence
$B_{12}+B_1 B_2=A_{h,1}A_{h,2}-A_{h,12}$. First we show that we can use the same
polynomial in the spatial estimate and in the comparison of
determinants.

At fixed centres retain the trees of Appendix~\ref{app:b4}. They
contain all surviving positions and the two centres in a joint
term, and give two separate trees for $B_1 B_2$. Let $E_h$ be
the support of the remaining fermion field, and on each test
choose an extension witnessing the bound of that appendix. Fix the following
polynomial before either comparison. For $p$ surviving
fermions and test representatives $D_{\symbf{\alpha}}$
use the kernel
\begin{equation}\label{eq:cutrepresentative}
 \sum_{\symbf{\alpha}}
    \widehat D_{\symbf{\alpha}}(k_1,\ldots,k_p)
                  \prod_{i=1}^p\varpi_{\alpha_i}(k_i).
\end{equation}
Here the masks sum to one on $E_h$, reverse with the
slot and have support in the respective evaluation
boxes. For $p=0$ use the scalar itself. Use the angular
partition with Gevrey-two plateaux in the remaining
coordinates, equal to one on the relevant part of
$E_h$, within the margins of Section~\ref{loc:3.5}.

At the physical arguments this gives back the original coefficient
since the extensions agree on the respective supports.
Antisymmetrization
commutes with the sum by simultaneous permutation of
slots and tests. Concatenation multiplies the two
polynomials by independent summation. A later partition
of a contracting line is still applied just once.

For any individual coefficient on a new test retain
exactly the summands whose masks meet it, with their
full convolutions. Each original list occurs on at most
$C^p$ new lists by bounded overlap. The inverse mask at
$d=d_h$ has integrated variation bounded by $C$ even
with weight $\exp(c d^{1/4}|\mathbf x|^{1/4})$ for small
$c>0$. Indeed in the constant box axes integration by
parts $j$ times in a largest rescaled coordinate gives
$C^{j+1}(j!)^2 d^{5/2}(1+R)^{-j}$ with
$R=d|x_0|+d|x_N|+\sqrt d|x_T|$. Taking $j$ a small
multiple of $\sqrt R$ gives integrable decay after
rescaling, uniformly also on lattice squares and after
periodization with the time signs. Keep the old sites
when adding these displacements to the visible tree.
The total loss $C_{\mathrm{b}}^p$
is paid once by taking the incoming slot base at least
$C_{\mathrm{b}}$ times the required output base, also at the
ultraviolet step, before choosing $H_1,c_1,U$. Thus both
comparisons use the same polynomial at each index,
including on overlaps and all descendant tests.

\paragraph{The moment estimate.}
Multiply the first exponential of Corollary~\ref{cor:clip}
by $B_i$ or by the entire $B_{12}+B_1B_2$, retaining the order of
its fields. Lemma~\ref{lem:transport} carries this single insertion
at its initial norm. The change in the background is unchanged,
and the stopped estimate in Proposition~\ref{prop:wick} is linear
in $E_{\mathrm{ins}}$. This proves \eqref{eq:strong} for each moment
coefficient with a multiplier $Q_T^r$ for $r$ prescribed letters
and a common fixed reduction of the margins. All centres are fixed
at this stage. In particular no positional sum is inferred from
this bound alone.

\paragraph{The spatial estimate.}
Before taking the remaining fermionic expectation, form the
series on the catalogue of stars and failures as in
Lemma~\ref{lem:spatial}, at fixed regular variables. At the cut
the series with sources is the unmarked series multiplied by
\[
 \exp(\eta_1B_1+\eta_2B_2+\eta_1\eta_2B_{12}).
\]
This equality holds coefficient by coefficient even with the
failed coordinates already integrated, by the independence of
the $B_I$ from the auxiliary field. In the logarithm the only
additional initial terms are therefore the three displayed inputs.
Every one has a tree on its own list, including its prescribed
centres. In particular the term on the two-letter list is
$B_{12}$. The covariance of $B_1$ and $B_2$ enters only at
subsequent integrations. Assign mass one to each of the new
labels. The norm on these finitely many additional terms is
bounded by $Q_T^r$, so the temporary factor $\exp(-Hr)$ makes
the additional row as small as required.
The catalogue density increases by at most two, even at coincidence.
A scalar at the cut is recorded at $b=0$. Each positive
degree uses the same $q_0^p$ bound in a one-vertex
transport. For a merger, stop at the first label of each
child as in that lemma, allowing a mark as the stopping
point. All remaining contractions use one ordered minor.
No new labelled input enters at a later width. Hence
the geometric induction and the good average of
Lemma~\ref{lem:spatial} hold with the same recording
weights on the joint coefficients.

After removing the temporary weight this proves the second,
spatial bound on precisely the moments just estimated. Both
arguments are in the same exterior coefficient norm. In particular
the hole increments refer to the same fixed real bases.
These coefficients are
holomorphic in the independent hole arguments.
At fixed volume the cut space is finite, and the
insertion has no explicit auxiliary fields and has
locally normally convergent coefficients by the
integrated estimate. The remaining integrand is a
polynomial times the unmarked quadratic exponential.
Good values are bounded. On a compact set of arguments
the real part bound in \eqref{eq:fullprecision} on
the failed coordinates absorbs the linear terms with
half the Gaussian margin left. Inversions on nonempty
star lists use only the body at zero star variables,
independent of these arguments. Hence the increment
series at different bases represent the same functions.

\paragraph{Restoring the weights of the insertions.}
For each prescribed mark we shall use the same factor
$\rho_{\mathrm{el}}$. Put
\begin{equation}\label{eq:markweight}
 L_T=(1+\ell_T)^K,\qquad
 a_F^+=A_F-L_T,\qquad \rho_{\mathrm{el}}=\exp(-2L_T),
\end{equation}
where $K$ is fixed and large. In particular $L_T=o(F)$.
Use \eqref{eq:jointlength} at $h=L_T$ with the
unscaled moment allowance $C\log(Q_T)$ on a prescribed
mark. Choose the power in $L_T$ to dominate
$\log(C D H_0/\sigma_0)$ and the original $\log(Q_T)$
by a factor tending to infinity. These choices precede
rescaling the marks. Thus $H_0$ need only cover the
negative failure allowance in addition to the common
spatial bound. Use the same rate on all parts of a
marked cluster, even those without marks. Multiplication by
$\rho_{\mathrm{el}}$ for each mark commutes with
moment inversion since each partition uses each mark
once. Give failures weight $\exp(a_F^+)$ and stars
their previous normalization. The remaining decay is
at least $3L_T/4$ per point and $3L_T/4+|B_a|-1$
per star. Thus \eqref{eq:failuregas} holds with
$L_T$ in place of $F$ in its exponent. Its right side
sums to at most $\exp(-L_T/2)$ because
$\log(C D\sigma^{-8})=o(L_T)$. The same overlap
proof applies, retaining \eqref{eq:clustertail} with
$a_F^+$ in place of $a_F$. At fixed $f_{\mathcal C}=j$
the threshold in the ensuing length estimate uses
$b(\mathcal A)+j+r$, even when the marks coincide.
A mark occurs just once in a nonzero cluster coefficient,
whereas the failure weight is earned on every occurrence.
Undoing the marks costs
at most $\exp(2rL_T)$, absorbed in an enlarged
$Q_T^r$. This last enlargement is made after summation.
On unmarked lists at the smaller weight $\exp(a_F)$
the original bound of Proposition~\ref{prop:restore}
still applies.

For clarity fix an anchor $x$, put $R_*=\sum_a
\operatorname{\sysr{diam}} B_a$ on the prescribed list, and
let $\tau_*$ sum the retained costs after joining at common
labels. Every marked position is within $R_*+\tau_*^4$
of $x$. At most two positions have to be summed. In
$j\le\tau_*<j+1$ their two disks and the diameter moment
cost at most $C_T(1+R_*+(j+1)^4)^7$. The first factor
includes the bond density $O(n^2)$ per cell per mark and
$\beta$ per integrated time. Spending a fraction $\lambda$
of the rate gives
\begin{equation}\label{eq:markpositions}
 C_T\sum_{j\ge0}(1+R_*+(j+1)^4)^7\e^{-\lambda j}
       \le C_T'(1+R_*)^7 .
\end{equation}
Both constants here are bounded by an enlarged $Q_T$
since $n=O_m(T^{-3/2})$, $\beta=T^{-1}$ and
$\lambda^{-1}\le Q_T$. The polynomial in $R_*$ fits
the remaining hole reserve by
$R_*\le R_0\sum_a |B_a|$. For a scalar with no low
slot root at the first mark itself. All estimates
here are on connected outputs.
\end{proof}

This proves Estimate~\ref{est:restore}. The spatial comparison was
used only to sum the connected coefficients. The exact moment
identity \eqref{eq:staticZ} retains the disconnected terms and
the vacuum normalization.

\needspace{7\baselineskip}

\subsection{The twisted Hamiltonian}\label{loc:8.2}\label{app:d8}

Let $A$ be $1/M$ on positively oriented horizontal bonds and zero
on vertical bonds. Let $c_u$ be one on the horizontal bonds from
column $u$ to the next column and zero elsewhere. We use both
symbols for connections in pair units. We can replace $A$ by $c_u$
in \eqref{eq:twist}. Indeed, the horizontal increments
$1/M-\one_{x_1=u}$ sum to zero. Their primitive $\lambda_u$ is
therefore periodic. In the new variables $c'_x=\exp(\ii\phi\lambda_u(x)/2)c_x$
for the annihilators we have $H_M(\phi A;c)=H_M(\phi c_u;c')$.
Each density is unchanged, and the change is unitary on the finite
Fock space.

Apply this argument to two parameters, with primitive
$t\lambda_u+s\lambda_v$. Denoting the trace in a bond connection
by $Z_M(a)$, we get
\[
 Z_M(t c_u+s c_v)=Z_M((t+s)A).
\]
Thus we can compute the two derivatives on \emph{any} two
sections of the torus. The equality applies to the complete
trace. To use it after a partial integration one has to transform
the remaining variables as well.

We can now specify the two derivatives locally.
For the pair correlation their positions are the sites at which
we create and annihilate a pair. For the helicity modulus they
are the bonds at which we differentiate the hopping. Even if
the positions coincide we use two distinct commuting variables
with square zero. Their product records the mixed derivative.
In particular it retains a derivative acting twice on the same
factor, as illustrated in Figure~\ref{fig:insertions}.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/07-insertions.pdf}
 \caption{Two ways to differentiate a product. On the right both
letters are read on one factor. For example, taking them on a
single hopping gives the diagonal term in the electronic response.}\label{fig:insertions}
\end{figure}

We shall first bring these insertions to the low field
(Proposition~\ref{prop:marked}) and then integrate at fixed
directions (Proposition~\ref{prop:angularmarks}). For the twist
a local change of phase must still be possible between these
two operations. This is why we keep the dependence on individual
bonds until Corollary~\ref{cor:strip}.

\paragraph{Differentiating the electronic integral.}

In the following electronic estimates $s$ again denotes a fixed
reduced electronic margin when used in a Gaussian exponent.
The fixed-covariance prescription of Section~\ref{loc:3.1} suffices for
physical pairs. We give the additional argument required to
transport a period. In particular we need the identity under a
local rotation before integrating any of the directions. In
the next display only, brackets denote electronic Gibbs
expectations.

Here $a$ denotes a spatial connection in pair units, independent
of the mass parameter. For a positively oriented bond
$b=(x,y)$ take $h_{xy}=-\e^{\ii a_b/2}/2$ with the adjoint
entry on reversal and both spins included. Write $j_b/2$ and
$k_b/4$ for the first and second derivatives of the kinetic
Hamiltonian on that bond at zero. Thus $j_b$ is the spin sum
of $-\ii(c_x^\dagger c_y-c_y^\dagger c_x)/2$ and $k_b$ that
of $(c_x^\dagger c_y+c_y^\dagger c_x)/2$. The ordered trace
gives
\[
 (\log(Z_M))_{bc}=\frac{\beta}{4}
 \biggl(\int_0^\beta\av{j_b(\tau)j_c(0)}^c\dd\tau
                       -\delta_{bc}\av{k_b}\biggr),\quad
 \Upsilon_M=-M^{-2}\sum_{b,c\ {\mathrm{horizontal}}}(\log(Z_M))_{bc}.
\]
Indeed the second derivative of the exponential has the two
time orderings and one derivative of the inserted operator.
Cyclicity gives the relative time integral. Distinguish the
letters $t_1,t_2$ with $t_i^2=0$ even for $b=c$. Then
$[t_1t_2]$ is the full mixed derivative with no factor $1/2$.

We can now differentiate the two-parameter trace identity
at the beginning of this subsection. With the same vertical
sections $c_u,c_v$, this gives
\begin{equation}\label{eq:cuts}
 \Upsilon_M=-\sum_{b\in c_u,\ c\in c_v}(\log(Z_M))_{bc}
\qquad(u,v\in\Z/M\Z).
\end{equation}
For $u=v$
retain the diagonal contact. For $u\ne v$ there is no
common bond, and the rotations account for the contact
in the uniform formula.

For a separately invariant scalar $S$ nonzero at zero let
$H$ be any array representing the Hessian of $\log(S)$
on flat directions. Let $u(b)$ denote the starting column
of a positive horizontal bond. For nonnegative weights
$w_{uv}$ with $D=\sum_{u,v}w_{uv}>0$, its curvature is
\begin{equation}\label{eq:weightedcuts}
 -\partial_\phi^2\log\bigl(S(\phi e_1/M)\bigr)\big|_{\phi=0}
 =-D^{-1}\sum_{b,c\ {\mathrm{horizontal}}} w_{u(b)u(c)}H_{bc}.
\end{equation}
Indeed each ordered pair of columns gives the same
curvature before averaging. Only the full array needs
to represent the invariant Hessian.

For the periodic distance of initial sites suppose
$\sum_{b,c}g(\dist(b,c))|H_{bc}|\le D_T M^2$ with
$g>0$ nondecreasing. Take $w_{uv}=g(\dist(u,v))$
using circular distance. The bound is then
$D_T M/\sum_{j=0}^{M-1}g(\min(j,M-j))$.
In particular $g(t)=(1+t)^3$ gives $O_T(M^{-3})$.
We use this estimate only on separately invariant scalar factors.

\needspace{7\baselineskip}

\subsection{Differentiation of the electronic integral}\label{loc:8.3}

\subsubsection{A continuation preserving the scalar factors}

For a field of charge $q$ at $y$, transport to $x$ with
$\exp(\ii q\int_{x\to y}a)$, using shortest coordinate paths
and averaging the two orders and ties with the same endpoints.
Under a gradient the transported field rotates at $x$.
For each white coordinate use a common assigned centre for
both signs, rounding to a nearest site with a fixed tie rule.
All conclusions here concern the Taylor algebra at zero.
Only the zero-connection synthesis is used for the square
symmetries. For a fixed spatial kernel denote transport by
brackets $[a]$, distinguishing it from recomputing a product
of several transported kernels. Join the weighted extensions
by Gevrey-two masks as in Proposition~\ref{prop:weighinput}.
For $n_j$ cover the entire support of $c_j$. For the pair
cover both retained legs at $h$ and keep $\zeta$.
Use these same kernels in the insertion and its cancellation,
also when transporting them. The order of the masks imposes
no such order on the complete symbols. Extend the static part
of $S_0$ as $(\mu_T-r_M)I-\Pi_M$ on the whole spatial grid. A sharp
restriction to a proper Fourier rectangle would introduce
an artificial spatial tail.

\begin{proposition}\label{prop:continuation}
At each volume where the unmarked split is defined, the
following substitutions give the exact trace through the
two prescribed derivatives. For $C_j=c_j/D_{j-1}$ at zero
connection, use
\begin{align*}
 G(a)&=(h(a)-\ii\omega)^{-1},&
 C_>(a)&=G(a)-C_0[a],\\
 A_j(a)&=I+C_j[a]n_j[a],&
 g_j(a)&=A_j(a)^{-1}C_j[a]-C_{j+1}[a].
\end{align*}
Retain $Z_{\mathrm{free}}(a)\prod_{j<h}\det A_j(a)$.
Here the letter $G$ denotes the free line, distinct from
the good average. For the auxiliary integral let
$C(a)=\mathbb E_a u^-u^+$ be the \emph{full} contraction
in the original orthonormal units. Transport the high maps
separately, use the low covariance with precision
$\Gamma(a)=L_{\mathrm{low}}(a)^{-1}$ formed with the covariant
Laplacian, and transport $\tau_f$. In particular $C(a)$
includes the contribution of
$\tau_f[a]\Gamma(a)^{-1}\tau_f[a]^*$ with its unit conversion.
Set
\[
 D(a)=I-C(a)S_0[a],\qquad C^\natural(a)=D(a)^{-1}C(a).
\]
The following factor is exactly one before the remaining
fermionic integration:
\begin{equation}\label{eq:compensator}
 \det D(a)\,\mathbb E_a
 \exp\{u^+S_0[a]u^-+u^+b[a]+\bar b[a]u^-
                      -\bar b[a] C^\natural(a)b[a]\}.
\end{equation}
Transport of the means to their cell centres commutes with
disintegration on a periodic gradient.
\end{proposition}
\begin{proof}
For a Wick covariance $C_j[a]$ insert the two opposite
quadratics with matrix $n_j[a]$. Absorb the negative one.
Wick expansion gives determinant $\det A_j(a)$ and covariance
$A_j(a)^{-1}C_j[a]$, first for nonsingular matrices by
completion and then by the polynomial identity after clearing
the determinant. Split this contraction additively. The
positive quadratic remains in the multiplier. At zero,
$A_j^{-1}C_j=c_j/D_j$. Thus the constant inverse exists
on the support by the unmarked split and $A_j$ is the identity
on unused directions. At the ultraviolet end take
the value $G(0^-)$ on the already ordered density. A product
$c c^\dagger$ in the opposite order uses $G(0^+)$ or
the equal-time anticommutator when reordered.
For differentiated free lines the jump is constant, and the
Matsubara tail is summable since each variation contains at
least two resolvents. Equivalently differentiate the finite
ordered Fock trace before making the split.

Write $u^-=U_1\xi$, $u^+=\xi^*V_1$ with independent white
inputs after absorbing the low root into the maps. There is
no adjoint substitution for the dynamic root. The Gaussian
rate in \eqref{eq:compensator} is $I-V_1S_0[a]U_1$.
Invertibility of $D$ alone would be insufficient.
For a single output with maps $(1,x)$ and $(1,0)^{\mathsf T}$
and scalar $S_0=1/2$, one has $D=1/2$ while the
Hermitian part of the rate has determinant
$1/2-|x|^2/16$. Here \eqref{eq:fullprecision} gives
a strictly positive lower bound at zero connection.
The low whitening includes its normalizing determinant.
For real connections sufficiently close to zero at
fixed volume the low precision and the Hermitian part
of the full rate remain positive by continuity.
At fixed low argument the same holds on the high
coordinates. On compact sets of low arguments the cross
term costs at most $\beta_*\|\xi_{\mathrm{high}}\|^2/4+C$
after reducing the neighbourhood to keep at least
$\beta_*/2$. This gives local domination through both
derivatives, since the remaining insertions are polynomial.

The integral with the linear sources is the reciprocal
determinant times
$\exp(\bar b[a]U_1(I-V_1S_0[a]U_1)^{-1}V_1 b[a])$.
For positive Hermitian rates this follows by diagonalization.
Both sides are holomorphic in the matrix entries on
the convex domain of strictly positive Hermitian part
by local Gaussian domination, coefficientwise in the
even sources. A real basis of Hermitian matrices is
a complex basis of all matrices. Uniqueness along
each coordinate near the identity and then continuation
give the formula throughout this domain.
Since $U_1V_1=C(a)$, the rectangular determinant identity
and moving $U_1$ through the inverse give \eqref{eq:compensator}.
No inverse on a null synthesis mode is required. At zero
\[
 D(0)=g^{-1}/H_Q,\qquad C^\natural(0)=g\kappa^2 .
\]
This follows from $H_Q=g^{-1}+\kappa^2 S_0$ even on the
taper. On the original pair map $C^\natural(0)b=g b$.
On a differentiated map the same substitution is unjustified.
For example the mixed coefficient contains
$-\bar b_1(C^\natural(0)-gI)b_2$ and its interchange
relative to using a constant compensator. All maps transform
by their endpoint rotations. A change of variables thus
transports also the joint law of the cell means and the
conditional law. This proves covariance on gradients.
\end{proof}
For the ordered calculation let $\mathcal H_C$ denote Wick
integration with residual argument and $\mathcal M_J$
multiplication by $\exp J$. Here $h$ denotes the fermion cut
of \eqref{eq:cutlaw}. Put
$N_j=\bar\psi n_j[a]\psi$. Before any projection the
fermion string ending at the cut is
\[
 \mathcal H_{C_h[a]}\mathcal M_{J_{\mathrm{pair}}}
 \mathcal H_{g_{h-1}(a)}\mathcal M_{N_{h-1}}\cdots
 \mathcal H_{g_0(a)}\mathcal M_{N_0}\mathcal H_{C_>(a)}
                           \exp(-UW_{\mathrm{Hub}}+J_{\mathrm{phys}}),
\]
evaluated at zero residual argument. Here $W_{\mathrm{Hub}}$ is
the on-site interaction with coupling removed, $J_{\mathrm{phys}}$
the physical source, and $J_{\mathrm{pair}}$ the exponent in
\eqref{eq:compensator}. The Gaussian expectation and the
outside factor $Z_{\mathrm{free}}(a)\det D(a)\prod_{j<h}\det A_j(a)$
complete the trace. In this unnormalized string the interacting
vacuum contributions in \eqref{eq:cutlaw} and $\mathfrak F_M(0;0)$
are already present. If extracted at zero as in \eqref{eq:Zpair},
divide the string by those same values once. A scalar
extracted as a function of $a$ must retain its derivatives.

\needspace{7\baselineskip}

\subsection{Ordered contractions and contact terms}\label{loc:8.4}

\subsubsection{Opening contracted pairs in the original order}

Define left derivatives $\partial_i^\pm$ with respect to the
fields of the indicated sign and take
$\mathbb E_C\psi_i^-\psi_j^+=C_{ij}$. For a matrix $R$ put
\[
          \mathcal D_R=\sum_{ij}R_{ij}\partial_j^+\partial_i^- .
\]
In fact $\mathcal D_R(\psi_k^-\psi_l^+)=R_{kl}$. Reversing
both the signs and the indices of the derivatives while
keeping $R_{ij}$ gives $-R_{lk}$, already wrong for one
mode. If $C=C_0+t_1C_1+t_2C_2+t_1t_2 C_{12}$ and $f$ has
the same expansion, then
\begin{align}
 [t_1t_2]\mathcal H_C f
 =\mathcal H_{C_0}\big(&f_{12}+\mathcal D_{C_1}f_2+
       \mathcal D_{C_2}f_1\nonumber\\
 &+(\mathcal D_{C_{12}}+\mathcal D_{C_1}\mathcal D_{C_2})f_0\big).
 \label{eq:orderedcontact}
\end{align}
Indeed $\mathcal H_C=\exp(\mathcal D_C)$ by Wick expansion.
Each disjoint set of pairs has all orders with the same
permutation sign, and the even contractions commute.
This proves the formula including two derivatives on the
same line. For an even potential $V$ it gives
\[
 \e^V\mathcal D_R(\e^{-V})
 =\sum_{ij}R_{ij}\big((\partial_j^+V)(\partial_i^-V)
                                  -\partial_j^+\partial_i^-V\big).
\]
Use $\partial_\lambda\mathcal H_C=\mathcal H_C\partial_\lambda$
and $\partial_\lambda\mathcal M_J=\mathcal M_J
(\partial_\lambda+[\partial_\lambda J]_{\mathrm{mult}})$ for even
$J$. Push all derivatives of \eqref{eq:orderedcontact} to
the right in the unprojected string. Through an odd previous
factor the graded Leibniz rule gives a minus sign on the
continuing derivative and a contact if it hits the factor.
The last targets are the bare interaction and the original
source. Each individual target has at most four fermion
slots before deletion. A connected group of targets can
have more than four surviving slots, as counted below.
Two letters can produce four first derivatives, with at
most $C(2+h)^6$ choices of the two stages and the targets
of the four derivatives. A differentiated endpoint may lie
outside the support of an ordinary line. Moving it before
projection avoids imposing simultaneous extension estimates
on arbitrary effective vertices.

At the ultraviolet step the commutation is on occurrences
of an ordered word. In a single mode $c c^\dagger c=c$,
whereas identifying the first and last annihilation
generators before any contraction would give zero.
In particular two ordered densities in that mode give
$n^2=n$, while $(\psi^+\psi^-)^2=0$.
Give occurrence $a$ its own generator $\chi_a$ with
physical label $x_a$ including its sign. On this list
the Wick operator is the exponential of
$\sum_{a<b}K_{ab}\partial_{\chi_b}\partial_{\chi_a}$
where $K_{ab}$ is the contraction in that order with
the one-sided values of Proposition~\ref{prop:uv}.
Substitute common residual fields by a map $E$ after
the contractions. For a residual direction $v$,
\[
  \partial_v E=E\sum_a v(x_a)\partial_{\chi_a}.
\]
This follows on generators and then by the graded
product rule. The derivative sum commutes with the
even contraction operator. A pair of derivatives
selects distinct occurrences with their deletion sign,
and two pairs select disjoint occurrences. Every minor
left after deletion has the original relative order,
also for coincident physical insertions. The jump of
the free line is the fixed anticommutator, so a marked
contraction has a common boundary value from either
side. The undifferentiated entries keep their assigned
sides. This justifies the use of \eqref{eq:orderedcontact}
on that step before estimating the minors. The one-mode
example in Appendix~\ref{app:b4} shows why the two boundary
values of the unmarked line must still be distinguished.

The derivatives of the matrices are determined before any
norm estimate. With subscripts denoting the two letters and
$G$ the free line, the defining products give
\begin{align*}
 G_i&=-G h_i G,\\
 G_{12}&=G h_1G h_2G+G h_2G h_1G-G h_{12}G,\\
 C_i^\natural&=D^{-1}(C_i-D_iC^\natural),\\
 C_{12}^\natural&=D^{-1}(C_{12}-D_{12}C^\natural
                         -D_1C_2^\natural-D_2C_1^\natural),\\
 (\log(\det D))_{12}&=\Tr(D^{-1}D_{12}-D^{-1}D_2D^{-1}D_1).
\end{align*}
These include both derivatives of $D=I-CS_0[a]$. The same
product rules apply to $A_j$ and $\Gamma$. In the high
integral at fixed low input differentiate the full $C(a)$
in these formulas. Leave differentiation of the low probability
density for the subsequent integration. For a proper complex
field $\phi$ this contributes
\begin{align*}
 (\log\Bigl(\dd\gamma_{\Gamma^{-1}}\Bigr))_i
   &=\Tr(\Gamma^{-1}\Gamma_i)-\pairing{\phi,\Gamma_i\phi},\\
 (\log\Bigl(\dd\gamma_{\Gamma^{-1}}\Bigr))_{12}
   &=\Tr(\Gamma^{-1}\Gamma_{12}
       -\Gamma^{-1}\Gamma_2\Gamma^{-1}\Gamma_1)
                -\pairing{\phi,\Gamma_{12}\phi}.
\end{align*}
The derivative of the density itself also contains the
product of the two first log derivatives.

\paragraph{Locality and normalization of the two letters.}

For an open matrix use the sum over its other endpoint and
all mark positions with weight $(1+\operatorname{\sysr{diam}})^p$
on the complete set of arguments, in either direction.
Also use the sum with a prescribed marked bond, summing both
endpoints. A constant $C_T$ in this section may depend on the
chosen bulk parameters and cell size, independently of $M$.

\begin{lemma}\label{lem:lines}
For $p=3$, a transported line through two derivatives has
these bounds if it has an absolute fifth moment in a common
translate envelope, with the density included. The weak
spatial weight of Lemma~\ref{lem:spatial} suffices at fixed
$T$ for any fixed $p$. In the latter case one can retain a
smaller positive rate with cost $Q_T^C$. The same bounds
hold on products. For traced products rooted at a mark
use counting measure on discrete indices with the
normalization factors included. For continuous time
first contract identity factors and require a closing
line with the same spatial bounds in time supremum,
allowing constants depending on $T$.

Under the ordinary assumptions of
Proposition~\ref{prop:weighinput} these estimates apply to
the matrices of Proposition~\ref{prop:continuation}, including
the retained covariances on the full grid. More precisely,
for a matrix coefficient $K_I$ with $|I|\le2$ bond letters,
fix one endpoint or one of its bonds. Then
\begin{equation}\label{eq:openrow}
 \sup_{\text{fixed argument}}\ \sum_{\text{other positions}}
     \e^{s l}\, |K_I|\le Q_T^C,\qquad s\ge Q_T^{-1}.
\end{equation}
Use the spatial tree length with edge lengths
$\dist^{1/4}$ through all arguments, allowing auxiliary
vertices. Include the time measures, with the pointwise
convention above for closing a trace. A scalar trace here
is rooted at one of its derivatives. The estimate for the
free time line uses its ordered boundary values.
\end{lemma}
\begin{proof}
A path of length $r$ costs $(|q|r)^j$ for $j$ derivatives,
with all occurrences summed. The tree joining endpoints and
bonds in their path order costs at most $(j+1)(1+r)^{1/4}$.
For a prescribed bond and fixed displacement and occurrence,
at most one translation puts that occurrence there.
For a subsampled centre use the
common envelope and centre density. With several tied paths
average their derivatives, including the second moment.
The weak bound follows from
$\sup_{r\ge0} r^j\e^{-\sigma r^{1/4}/2}\le C_j\sigma^{-4j}$.
Products share an index, so the diameter of their union is
bounded by the sum of their diameters. On a discrete cycle
open at the mark and drop the last equality constraint in
the positive sum. With continuous time bound the closing
factor pointwise in its times and integrate the remaining
path, at cost at most an additional $\beta$ for its free
time origin. If this factor itself carries the mark,
sum its two spatial endpoints from that mark first.
The finite frequency bands give this bound by Fourier
inversion as in Lemma~\ref{lem:spatial}. In particular
$A_j,D$ act on finite bands and $\Gamma$ is spatial.
Time variation alone would not suffice. On a unit time
circle the Fej\'er kernel of order $N$ has integral one,
but the trace of the fourth power of its convolution
operator is $\sum_{|k|<N}(1-|k|/N)^4\asymp N$.

\paragraph{The retained covariances.}

The annular estimate for $s_j$ alone is insufficient.
For the free dispersion at a point of the Fermi curve
and $\omega=\pi T$, both masks may be one. Then $s_j=0$
while $|C_j|=1/(\pi T)$. On a sufficiently fine grid
the same example gives an order $T^{-1}$ lower bound.
Use the ordinary estimates before the spatial induction.
For $i=j-1,j$ on $\operatorname{\sysr{supp}}c_j$ we have
\[
 cT\le |D_i^M|\le C .
\]
Indeed the imaginary-part bound in
Proposition~\ref{prop:moveframe} and
Lemma~\ref{lem:buildline} covers the retained tube
(the initial dispersion has imaginary part $-\omega$).
The absolute grid correction in Proposition~\ref{prop:lift}
is at most $Cv\sum_{r\le j}d_r e_r\le Cv T S^{-6}=o(T)$.
The increments have summable suprema and the band is bounded.

At one frequency use the whole multiplier
$D_i^M=\xi-\ii\omega+\sum_{r\le i}c_r n_r^M$.
The construction in Proposition~\ref{prop:weighinput} up to
the ordinary quadratic and profile at each of these widths
gives the weighted first moment of its spatial coefficients
bounded by $T^{-b}$ for fixed $b$. Indeed the six moments in
width units pay for the first moment at cost $C/T$, and
there are polynomially many boxes. Each summand is formed
at its own width. This uses only the annular reciprocals
on earlier contracting lines. With $\chi$ a Gevrey-two
dyadic partition profile supported away from zero put
$G_*(z)=\chi(|z|)/z$, extended by zero. Simultaneously for
both $i$ form
\begin{equation}\label{eq:wholegrid}
  c_j\sum_{r}r^{-1}G_*(D_i^M/r)=c_j/D_i^M ,
\end{equation}
using all dyadic $r$ for which $r\operatorname{\sysr{supp}}\chi$
meets $[cT,C]$ and setting the right side to zero off
the mask. Apply Lemma~\ref{lem:rate} to the vector
$(\Re D_i^M,\Im D_i^M)/r$, in parallel over radii and
frequencies. For order zero in that lemma
the inner sum up to its radius $N$ costs at most
$C(1+N)^2\sup|G_*|$ by Fourier inversion. The same tail
proof applies, and $N\le Q_T^C$. Multiplication by $c_j$
and time inversion preserve \eqref{eq:openrow} after
enlargement. No lower bound on $c_j$ has been used.

Thus for $\widetilde C_j=c_j/D_j^M$ at zero,
\[
 A_j^{-1}=I-\widetilde C_j n_j^M,\qquad
 A_j^{-1}C_j=\widetilde C_j,\qquad D^{-1}=g H_Q .
\]
The first two follow by multiplication from the increment
$c_j n_j^M$, including at zeros of the mask. The last
uses the two-leg scalar bound of
Proposition~\ref{prop:weighinput} before substitution.
It controls $\Pi_M$ on the full grid. The other term
of $S_0$ is spatially local, so the estimate passes to
the tapered symbol $H_Q$.

\paragraph{The other factors.}

At zero $\Gamma^{-1}=(1+\sigma)^{-1}-(\Lambda^2+\sigma)^{-1}$
with the Laplacian symbol of Lemma~\ref{lem:split}.
Conjugate the two
resolvents by $\exp(u\,\dist(\cdot,x))$ in site units.
The perturbation of the Laplacian has norm at most
$Cq_G^{-2}u$ for $0<u\le1$ by the row and column sums.
Take $u=cq_G^2$. The Neumann series gives exponential
entries bounded by $C\exp(-u\dist)$ with summable moments.
Taking $s\le c u^{1/4}$ also gives the weak weight with
cost $C u^{-2}$ by summing annuli. The precision itself
is a polynomial of degree two in the covariant Laplacian.
Its derivatives are products of local stencils with
polynomial coefficients. For the free line the hopping
perturbation costs $Cu$, so a contour
at distance $cT$ from the real band permits $u=c'T$.
On a fixed bounded frequency interval there are $O(1/T)$
Matsubara points, and the conjugated resolvents cost
$C/T$ there. Above a sufficiently large fixed frequency
subtract $(-\ii\omega)^{-1}I$ first. The geometric series
for the remainder costs $C|\omega|^{-2}$ in weighted
spatial rows since the hopping has fixed range. The
subtracted series has the bounded ordered jump of
Proposition~\ref{prop:uv}, up to removal of finitely
many low modes at cost $C(1+\ell_T)$. For the
free determinant differentiate
$-\beta\Tr[(1+\exp(\beta h))^{-1}h_b]$ once more.
A rectangle with horizontal sides at $\pm\ii\pi T/2$ and
vertical sides one unit beyond the band represents the
Fermi function by the resolvent integral. The derivative
inserts $h_c$ on that resolvent or uses $h_{bc}$. Hence
this determinant has the asserted row estimate.

For $P=R^{-1}$, the products
$-P R_i P$ and
$P R_1P R_2P+P R_2P R_1P-P R_{12}P$
are its derivatives at zero. Use them on $A_j,D,\Gamma$
together with the product rule. In $C(a)$ the two high
maps have the row and column estimates of
Proposition~\ref{prop:weighinput}. Use both transported
filters and the actual inverse precision for the low
term, independently of the subsequent low density.
In each product start at the prescribed argument and
sum outwards in both directions. The number of factors
per differentiated matrix is bounded. Tracing the
logarithmic derivatives gives the same estimate, using the
closing rule above. The sum over $j<h$ fits a
further enlargement of $Q_T$. These large costs occur
only on the opened factors. The ordinary tree lines keep
their one-sector estimates. Separate gauge invariance gives
the decay in \eqref{eq:cuts} for the scalar determinants.
This argument has made no estimate on the logarithm of
an interacting large-field numerator.
\end{proof}

\needspace{7\baselineskip}

\subsection{Localization of the insertions}\label{loc:8.5}

\begin{proposition}\label{prop:marked}
Use Proposition~\ref{prop:restore} with the ordinary
inputs of Estimate~\ref{est:sector} up to the pairing cut,
the profiles and ordinary bounds of
Proposition~\ref{prop:weighinput}, and the ordered ultraviolet
prescription of Proposition~\ref{prop:uv}. At fixed
$U,T$ one or two prescribed bond derivatives at zero can be
included in the connected high integral, with an additional
factor $Q_T$ per letter and a fixed reduction of the hole
and failure margins, with $Q_T=\exp[(1+\ell_T)^C]$
enlarged as needed. The same holds for physical degree-two
insertions of uniformly bounded coefficients, multiplicity
and support radius about their centres, in the original time
order. The tree includes both positions also at a contact.
With one position prescribed the remaining marked positions
are summable with a third diameter moment, with the star
allowances of Proposition~\ref{prop:restore} if present.
More precisely let $A_F$ be the common strong allowance
after this reduction. For some fixed power
$L_T=(1+\ell_T)^{C_0}$ one can include in these absolute
cluster sums at $R_+$, before the final reduction for
exterior incidences, the weight
\[
  \exp(a_F^+ f),\qquad a_F^+=A_F-L_T ,
\]
where $f$ counts failed labels with repetitions. This
also holds in the unmarked connected electronic sum rooted at
a label, with the same star allowances and at most a
factor $Q_T$ outside them. Here $L_T=o(F)$.
\end{proposition}
\begin{proof}
Fix the letters first. In \eqref{eq:orderedcontact} the
endpoints of each changed line are summed from its bond by
Lemma~\ref{lem:lines}. A derivative of the bare interaction
has its other legs at that site. At $N_j$ the unused
displacement uses its absolute row. The additional cut
maps are localized by the same lemma. The initial sector
sums on a bounded number of slots cost a fixed power of
$T^{-1}$. These steps prescribe a centre for each new
factor without a free volume sum. A source at a fixed time
uses the ordered ultraviolet minor also at equal times.
The bounds apply at each finite order of the ordered
expansion. The tree sums converge with the original ordinary
smallness since the number of new factors is bounded.

For the strong bound keep the product of the inserted
terminals in its original order, introducing each at its
own stage. The transport in Lemma~\ref{lem:transport} uses
one integrated insertion, and multiplying it by the next
one costs the product of the norms. An odd intermediate
piece may be paired with an external odd generator. The
common ordered determinant is taken before estimating the
pieces. In particular no charge balance is required on a
cut piece by itself. After the cut use the same argument
for the whole polynomial through the radial projections.
All derivatives have already been taken at zero, including
those of the synthesized fields. There are at most four
additional synthesized field factors, since each opened
pair gives at most two and an explicit quadratic also uses
two. This count excludes the remaining fermions. For
example four first derivatives on different quartics
can leave twelve fermions. On the
regular arguments use the enlarged radii. On stars use the
cell estimate of Lemma~\ref{lem:hole} plus $8R_{\mathrm{inc}}$
per evaluated field in the coefficient norm, and on failed columns
their suprema. Put $\Xi=\sum_a D_{a,0}^2+\sum_E|X_i|^2$.
Since $|B_a|\le C_m(1+\ell_T)D_{a,0}^2/R_{\mathrm{el}}^2$,
the extra cost for $r=1,2$ letters on the absolute
majorant is at most $Q_T^{Cr}(1+\Xi)^{Cr}$. Indeed
the released kernels have the bound proved below,
and the column factors cost powers of $T^{-1}$.
In Corollary~\ref{cor:clip} multiply the initial
exponential by the entire insertion. The next normalized
map restores the previous denominator before changing
its argument. Iterating costs only the initial norm
as a multiplier of the original estimate. At the stop
Proposition~\ref{prop:wick} is linear in $E_{\mathrm{ins}}$.
All real displacements, minimizers and determinant
frames are unchanged. Now $(1+\Xi)^{Cr}\le
C_r s^{-Cr}\exp(s\Xi)$ and $1/s\le P$. Reducing $s$
in common leaves at least $4s$ of Gaussian precision
on the failures after paying their linear terms. Each
integral costs at most $(4sp_F)^{-1}\exp(-4sF^2+o(1))$,
so take $A_F\le sF^2$. The remaining multiplier fits
$Q_T^{Cr}$ even on the empty list of stars and failures.

Here is the algebra when the endpoints are used at different
stages. Keep one ordered copy of the Grassmann variables
for each future stage, all copies anticommuting. The fields
remaining at a differentiated multiplier belong to the
copy for that multiplier. The explicit tensors already
carry their positions. Commuting synthesis slots are
retained with their originating maps. Let $\mathcal R_j$
replace the $j$th copy by the active variables immediately
before step $j$. This substitution is a graded homomorphism
and annihilates repeated identical generators. Earlier Wick
maps act only on the active copy. One can bring the future
copies to the start since their elements commute with
earlier even operations, restoring the original graded order
before contraction. In the expansion into selected pairs
a contraction can occur precisely from the later of the two
release stages onwards. The permutation sign counts also
the inactive odd variables between the two positions.

For example with no ordinary interaction the ordered word
$\psi_x^+\eta_{j,y}^-$ survives a step $i<j$ unchanged.
At $j$ its image is
$\psi_x^+\psi_y^--(g_j)_{yx}$.
Indeed $\partial^-_i$ crosses $\psi_x^+$ once before
$\partial^+_j$ acts in \eqref{eq:orderedcontact}.
A plus sign with indices $x,y$ would
require the contraction matrix for the reversed
order, namely $-g_j^{\mathrm{T}}$. In one mode
the check is $\mathbb E_C(1-n\psi^+\psi^-)=1+nC$.

\paragraph{The initial mixed insertion.}

At fixed orders of all the original exponentials take
one commuting square-zero symbol $\lambda_v$ per vertex,
and a separate odd generator for every slot $(v,a)$.
With the two physical or bond letters in the coefficients
put $J(t)=\sum_v\lambda_v J_v(t)$, so that
$\exp J(t)=\prod_v(1+\lambda_v J_v(t))$. Each word is
even. The two prescribed sources have their given
priority at ties. Fix the time order once on the full
list and use its restriction after any deletion.

For two slots released at stages $i,l$, the line in
the final scalar evaluation is
\[
 K_{il}(t)=\sum_{j\ge\max(i,l)} C^{(j)}(t)
\]
on their physical indices, in the order specified above.
Here the stages run from the ultraviolet through the
last $C_h$. In fact each complete pairing chooses one
eligible stage independently on each pair, with the
same deletion sign since disjoint pair derivatives
commute. This identity is used to select differentiated
lines only. The unmarked integrations will still act
at their own stages. Use $\mathcal D_R$ on the occurrence
list, with $R$ in annihilation--creation order and
the boundary prescription of the original pair.

Write $J,K$ without arguments for their constant
terms, using subscripts $1,2,12$ for the letter
coefficients of the entire word sum and line matrix.
Put $L_R(J)=\e^{-J}\mathcal D_R\e^J$, with the
operator applied to the exponential, and use a prime
for variation in the even argument. For even $D$,
\[
 \e^{-J}\mathcal D_R(\e^J D)=L_R(J)D+L'_R(J)[D]
\]
by differentiation in $J$. Thus before unmarked
integration the coefficient of both letters, after
dividing out $\exp J$, is $A_1 A_2+A_{12}$, where
\begin{align*}
 A_i&=J_i+L_{K_i}(J),\\
 A_{12}&=J_{12}+L_{K_{12}}(J)+L'_{K_1}(J)[J_2]
           +L'_{K_2}(J)[J_1]+L'_{K_1}(J)[L_{K_2}(J)] .
\end{align*}
Indeed apply \eqref{eq:orderedcontact} to $\exp J(t)$
and the preceding identity to the second of two line
variations. Commutation gives symmetry of the last term.
In $L_R$ the two derivatives hit one word or join two.
In $L'_R(J)[D]$ at least one hits $D$, so at most one
additional word enters. Thus two lines in $A_{12}$
use at most three original words and delete four slots,
leaving at most eight including pending slots. One line
leaves at most six. In $A_1 A_2$ the two lines may
leave twelve. The common symbols kill a repeated use
of a vertex in the product. A second hit on that vertex
is included in the mixed insertion.

Extract all the $\lambda_v$ and sum the original
vertex choices. For $q$ integrated Hubbard vertices
the divisor $q!$ becomes $\prod_i q_i!$ in the denominator
on disjoint groups of sizes $q_i$, by the multinomial
count. Indeed relabelling the integrated even words
preserves the restrictions of the ordered line matrix
after relabelling their arguments. Ties among their
integration times or with fixed sources are null sets.
Neither prescribed letter receives a factorial, even
at coincidence. This argument precedes absolute
summation. It gives the initial contact for the normalized
iteration below without assigning a value to an unordered
product at a time jump.

\paragraph{When can a Fourier argument be discarded?}
For a periodic infinitesimal rotation, the commutator
of a diagonal multiplier $c$ with multiplication by
$\lambda$ contains $\widehat\lambda(k-l)(c(l)-c(k))$.
Choose $c(l)\ne0$, $c(k)=0$ and a cosine carrying
$k-l$. Restricting both slots to the support of $c$
before differentiation would erase this matrix entry.
This explains the order in \eqref{eq:orderedcontact}.

After moving all endpoint derivatives to their targets,
the Wick maps left in the string have the unmarked
covariances. At zero connection let $E_j$ be the set
of modes with $c_j\ne0$, using the common index for
conjugate slots. Write $\pi_j$ for substitution of
zero outside $E_j$ on the active copy alone.
The sets decrease. Indeed at a zero of $c_j$ the
bulk denominator is unchanged, so the profile argument
is multiplied by four and stays in the zero set.
The grid uses restrictions of these bulk masks.
Thus $g_j$ contracts only modes in $E_j$.
For any polynomial $X$ including future copies,
\begin{equation}\label{eq:activeslots}
 \pi_{j+1}\mathcal H_{g_j}X
       =\pi_{j+1}\mathcal H_{g_j}\pi_j X,\qquad
 \pi_j\mathcal R_j X=\mathcal R_j^{E_j}\pi_j X .
\end{equation}
Here $\mathcal R_j^{E_j}$ substitutes the active copy
restricted to $E_j$ for copy $j$. For the first identity
a monomial in the kernel of $\pi_j$ has an outside
generator. It cannot contract and is killed by
$\pi_{j+1}$. The second identity holds on generators.
Products and inverses with nonzero constant term commute
with substitution. Starting just after the ultraviolet
integration, this proves the identities at every normalized
ordinary step before the cut. In particular at $j<h$ the
ordinary quadratic in the exponent cancels $N_j$ on
$E_j$, using the actual grid quadratic on the torus.
At $h$ the quadratic $n_h$ remains in $V_h$.
The evaluation with $C_h$ reads only $E_h$ and the
residual split can start on that same set.
Earlier restrictions leave a field due for later release
untouched.

These identities specify evaluations only. To estimate
spatial variation, keep the point kernels and sum over
the smooth partitions on the contracting lines and
final tests. Expanding those lines in Fourier modes
gives exactly the evaluations of \eqref{eq:activeslots}.
By the nesting before Estimate~\ref{est:sector} the
surviving ordinary arguments stay in the enlarged tests
at every ancestor. This avoids any estimate on the
Wiener norm of a sharp projection.

After grouping the fixed tensors use the log weight.
For $j<h$ and a nonempty subset $I$ of the two letters
put $D_I=\mathcal R_j X_j^I$. On the restricted arguments
the normalized ordinary map is
\[
 \Pi_j D=
 \frac{\mathcal H_{g_j}(\e^{-\Lambda_j-R_j}D)}
      {\mathcal H_{g_j}(\e^{-\Lambda_j-R_j})},
\]
where $R_j$ contains the ordinary terms above degree four.
The denominator has nonzero constant term by the
finite-algebra argument in Proposition~\ref{prop:lift}.
Multiplication in the square-zero algebra gives
\[
 X_{j+1}^i=\Pi_jD_i,\qquad
 X_{j+1}^{12}=\Pi_jD_{12}+\Pi_j(D_1D_2)-(\Pi_jD_1)(\Pi_jD_2).
\]
Here $i=1,2$ indexes letters. The added potential $A_j$
uses $\exp(-A_j)$, so its coefficients are $-X_j^I$
including the mixed one.
This recursion locates the first join. Include the
ordered ultraviolet integration in the list
$\mathcal J=({\mathrm{uv}},0,\ldots,h-1)$. Write $T_j$ for
release followed by normalized integration, using the
unhit words and their Wick denominator on the occurrence
list at the ultraviolet step. Write $T_{<j}$ and $T_{>j}$
for the earlier and later compositions, respectively,
and $T_{\mathcal J}$ for the whole string. The symbols
$A_i,A_{12}$ below are the initial insertions of this
proof. With $D_i^{(j)}=T_{<j}A_i$ and
$\mathcal K_j(D,E)=T_j(DE)-(T_jD)(T_jE)$ we get
\begin{align*}
 B_i&=\mathcal R_h^{E_h}T_{\mathcal J}A_i,\qquad
 B_{12}^{[\mathrm{c}]}=\mathcal R_h^{E_h}T_{\mathcal J}A_{12},\\
 B_{12}^{[j]}&=\mathcal R_h^{E_h}T_{>j}
       \mathcal K_j(D_1^{(j)},D_2^{(j)}),\qquad
 B_{12}=B_{12}^{[\mathrm{c}]}+\sum_{j\in\mathcal J}B_{12}^{[j]} .
\end{align*}
Indeed iterate the mixed recursion, using multiplicativity
of the final substitution. Through step zero the joint
terms are $T_0T_{\mathrm{uv}}A_{12}$,
$T_0\mathcal K_{\mathrm{uv}}(A_1,A_2)$ and
$\mathcal K_0(T_{\mathrm{uv}}A_1,T_{\mathrm{uv}}A_2)$.
The factorial allocation above gives the same product
on disjoint ultraviolet lists in both terms of the
subtraction. The index $\mathrm c$ includes connected
hits of the last covariance. The stage $j$ identifies
an unmarked contraction joining two insertions, regardless
of which lines were opened. A purely inactive singleton
passes through $T_j$ and contributes zero to that join,
but must be kept for later use. Retain all pending
fields in the tree. Each costs at most
$C t^{-1/2}L't^{3/4}\le CL'$ on release, summing all
sectors at its position. Include $CL'$ per pending
field from the start, with no sector assignment.
Substitution is then contractive even on products.
Only the bounded original list pays these factors.
Assign masks at contraction or last evaluation.

At the cut put $B_I=\mathcal R_h^{E_h}X_h^I$ on
the remaining arguments. Exponentiating gives $B_i$
for a singleton and $B_{12}+B_1B_2$ for the mixed
coefficient. Multiply the unmarked integrand by these
insertions before the $C_h$ evaluation, keeping all
scalar factors of Proposition~\ref{prop:continuation}.
Transport and both completions are linear in the
whole insertion. In particular use \eqref{eq:borderwick}
on each entire transported
monomial of $B_1B_2$ together with its vertices, also
at a determinant zero.
This requires no division by the fermion integral
at a prescribed large field.

\paragraph{When can the two insertions join?}
In Appendix~\ref{app:b4} both sources were present from the start.
Here the two groups can become active at different steps.
Until release their pending variables are spectators in the
ordered ultraviolet minor. Thus the same estimate with $r=1,2$
terminal groups applies to its active sublist. The cost of the
initial placements is included in \eqref{eq:openrow}.

Measure $X_j^I$ \emph{before} release, with the factor $CL'$ per
pending field just introduced. Denote this norm by $a_j^I$ and
the part of the norm of $D_i$ of positive active degree by
$b_{j,i}$. Release is contractive, so $b_{j,i}\le a_j^i$.
A join uses positive active degree at both ends. The edge
entering the second insertion costs $Ct^{3/2}$ at the common
reduced rate by the frequency interpolation of
Lemma~\ref{lem:spatial}. The remaining slot sum and ordered minor
are those of \eqref{eq:activejoin}, with $q_0<1$ enlarged if
necessary. An inactive singleton can therefore pass to the next
step but contributes nothing to the join at this step. In fact
\[
 a_{j+1}^i\le \|D_i\|-b_{j,i}+q_0 b_{j,i}
             \le a_j^i-(1-q_0)b_{j,i}.
\]
Only the active degree after release enters the count $m$
in \eqref{eq:releaseorders}.

Apply \eqref{eq:joinprefix} to the sum over joining steps, keeping
the initial contact separate. Each older joint group passes
through a one-insertion map. The three counts and enlarged bases
of \eqref{eq:releaseorders} are unchanged, since the opened lines
are prescribed before choosing the ordinary children. Their at
most four additional ends are paid for by \eqref{eq:openrow}.

\paragraph{Positions before the cut and a common polynomial.}

Retain one tree for a joint $B_{12}^{[\sigma]}$ and
one per factor for $B_1 B_2$. Start with the witnessing
trees of \eqref{eq:openrow} on the connected terminals,
including pending and commuting slots. Whenever an
ordinary child enters, add its tree of \eqref{eq:variation}
on the actual representative and the selected joining
line, with cost $\dist^{1/4}$ in sites. Include the
ultraviolet step, with zero internal length at a local
quartic. Unite both input trees at a join. Keep consumed
positions. Neither a release nor a residual minor adds
an edge. Record this information on the connected trees
after the subtractions. Selecting positions separately
in the two terms of $\mathcal K_j$ could lose the
cancellation of arbitrarily distant products.

For each released factor round the total length upwards
once to an integer $k$ and attach $z_{\mathrm{d}}^k$ and
one variable $y_\sigma$. Use distinct labels for the
two singletons, the contact and each joining stage.
For products add the lengths after rounding and let
$\mathbf a$ be the multi-index of the $y$ variables.
In every subsequent use of \eqref{eq:releaseorders}
take the stronger absolute sum
\[
  \sum_{\mathbf a,m,q,n,k}
  W(m,q,n,k)\|B_{I;\mathbf a,m,q,n,k}\|,\qquad
  W(m,q,n,k)=\e^{\eta m+s_{\mathrm{d}}k}(c_1/U)^q(c_1/v)^n
\]
with $s_{\mathrm{d}}\ge Q_T^{-1}$. Keep the labels even
when all four integers vanish.
Indeed at a common site rate $s\le1$ the line, vertex
and terminal estimates pay the exponential of $s$
times the sum of all the indicated lengths before
integrating positions. The Gram estimate is unchanged
because the selection ignores its permutation. Take
$s_{\mathrm{d}}=s/4$, leaving at least $s/2$ for the tree
through the surviving positions. Rounding costs at most
$\exp(2s_{\mathrm{d}})$. By subadditivity every recorded
point lies within $k^4$ sites of the first letter of
its own factor. In particular a joint factor has
$k\ge\dist(b_1,b_2)^{1/4}$ for the two prescribed
positions. No such inequality holds for the product.

A restriction by length need not preserve agreement
of different extensions on the same Fourier test.
For example $\delta_0$ and $\delta_x$ agree at zero
momentum but only the former survives restriction
to a ball about zero of radius smaller than $|x|$.
Apply \eqref{eq:cutrepresentative} separately at each recorded
index, before either comparison. Only surviving slots carry masks.
At unit variables \eqref{eq:activeslots} gives the original
evaluation. Permuting slots and tests together preserves
antisymmetrization. The factors in $B_1B_2$ use independent
mask sums and each contracting line is partitioned just once.

In the convolution estimate following \eqref{eq:cutrepresentative}
keep the old sites in the tree. The new displacements contribute
to its length but lie outside the count $k$. The loss
$C_{\mathrm b}^p$ for $p$ surviving slots is paid once from
the incoming slot base, also in the ultraviolet. Thus both
comparisons use the same polynomial on all descendant tests.

\paragraph{Which terms survive the logarithm at the cut?}
Keep the good variables fixed and take a catalogue of
stars and failures as in Lemma~\ref{lem:spatial}. Write $J$
for a sublist, $\lambda_J$ for its failure measures and
$B_D[J]$ for the released coefficient on this input,
including any differentiated synthesis maps. With $t_D$
the product of the letters in $D$, put
\begin{equation}\label{eq:jointcut}
 \mathcal B(\omega,t)=\sum_J\omega_J\int
 \exp\biggl\{
   \sum_{i\in J}(q_i+L_i)+\sum_{i<j\ \mathrm{in}\ J}q_{ij}
        +\sum_{\varnothing\ne D\subseteq\{1,2\}} t_D B_D[J]
       \biggr\}\dd\lambda_J .
\end{equation}
All label variables at this step are square-zero. The
ordinary fermion functional $\langle\cdot\rangle_*$ at
$Y_*$ is normalized by its own zero-letter value. Thus
\[
  \sum_J\omega_J M_t(J)=
  G(f)^{-1}\nu\big[\mathcal W(Y_*)\langle\mathcal B(\omega,t)
                                      \rangle_*\big] .
\]
Here $M_t$ keeps the denominator at zero letters and
the exterior background is the same on every sublist.
This follows by inserting the exponential of the released
log weight in the numerator of $M(A,E)$. Scalar factors
carried outside the high integral can equivalently be
kept as separate logarithms throughout. At $t=0$ the
empty sublist contributes one. Its derivatives need not
vanish.

For the coefficient on $I,J$ partition the physical
letters $I$ into blocks $D$. Each kernel of $B_D$ has at
most $2|D|$ explicit commuting arguments. An explicit
differentiation of the cut exponent can leave two,
and each of the two ends of an opened contraction can
leave one. Earlier ordinary coefficients have no such
arguments. Assign each argument to the regular input or
to one selected $v_i$, applying its own map derivatives
on either sign. For example a differentiated failed
column reads $H_i^{(D')}(X_i-u_i)$, and even its negative
dummy term retains $i$. The coefficient now depends only
on the selected labels and regular variables. Join the
letters of $D$ and just these selected labels.

Apply the rank construction of Lemma~\ref{lem:spatial}
to the scalar edges on $J$, keeping the entire forest
including isolated vertices. The interpolation between
different components is zero. At fixed ranks the expression
therefore factors over the components of the union of
the forest with the marked connections. Each failure
measure occurs once in its component. Conversely all
choices on disjoint components combine, with independent
rank integrations. All the factors are even. The
exponential formula proves that $\log(\mathcal B)$ keeps
exactly the connected unions. Positivity of the interpolated
precision uses just the forest, also when the union
contains a cycle. For instance, even at $q_{ij}=0$ a
marked bilinear selecting both $i$ and $j$ can survive.
For one failure alone let $\Delta_i B_D=B_D[\{i\}]
-B_D[\varnothing]$. Dividing the coefficient of $\omega_i$
by the empty coefficient in \eqref{eq:jointcut} gives
\[
 [\omega_i t_1t_2]\log(\mathcal B)
 =\int \e^{q_i+L_i}
   \big(\Delta_i B_{12}+\Delta_i B_1\,\Delta_i B_2\big)
       \dd\lambda_i .
\]
This holds before integration as well, at a common $X_i$.
For unit exponential and differences $0,X_i,\bar X_i$
the result is $(1+F^2)\e^{-F^2}/p_F$ by polar integration,
although both separate means vanish. At $J=\varnothing$
the mixed log coefficient is $B_{12}[\varnothing]$.
The next logarithm adds the covariance of $B_1,B_2$
under $\langle\cdot\rangle_*$, and the good average adds
the covariance of the conditional means.

\paragraph{Summation with marked connections.}

Keep the witnessing tree for each $B_D$ and attach
the selected columns at their actual arguments.
With the rate reduced by a fixed fraction, the bound
\eqref{eq:openrow} and the released rows above give
an extra factor at most
\[
 Q_T^C(1+|J|)^4(1+\textstyle\sum_z r_z)^4
\]
after summing the assignments. Here $z$ runs over
all selected-sublist star cells and failures, as in
Lemma~\ref{lem:spatial}. A regular occurrence uses
its absolute row at the enlarged radius. A star column
uses the value bound $C r_z$ in its cell and a failure
uses $C(1+F)r_i$. This estimate is made with the
paths already paid. It also covers a bounded complex
increment on each specified cell.

Give each prescribed mark mass one. The forest estimate
in Lemma~\ref{lem:spatial} now applies with the displayed
polynomial. The joint tree is supplied by the connected
union, even if the scalar forest is empty. The resulting
cost is $\exp[Q_T(w(J)+|I|)]$, including the case of
marks alone. It remains to justify the released rows used
here and to propagate this bound.

For each pattern first identify coincident variables
at a common bare vertex and impose any prescribed probe
times. Contract identity kernels in all products. Only
the independent coordinates are free. The differentiated
hopping lines have at least two free resolvents, hence a
summable $O(|\omega|^{-2})$ tail also on a diagonal.
Indeed the large-frequency geometric series with the bond
endpoints fixed has this bound in spatially weighted rows.
The compact frequency pieces use Fourier inversion as
in Lemma~\ref{lem:spatial}. Thus the tensor restrictions
use time suprema with the spatial weight, paying at most
a factor $\beta$ per free time integral. This is a bounded
number of factors at fixed $T$. Shared site indices are
identified before the positive sums. One can now hold
the independent terminal positions fixed and finally sum
them from the specified marks using the rooted tensor bounds.

At the ultraviolet step use the local time jump and
integrable remainder of Proposition~\ref{prop:uv}.
A surviving slot at prescribed time can be a point
mass. Thereafter the preceding join estimate integrates
the terminal kernels with their paths attached, before
any choice of failure values. Thus its bound is available
for each $B_D$ in the forest calculation.

\paragraph{One contraction after release.}

At the pairing cut all terminals have been released,
including those responsible for a mixed contact.
From this point the input to the normalized logarithms
is $\log(\mathcal B)$ on joint lists. The two prescribed
points increase the catalogue density by at most two,
even at coincidence. The rooted sum of
Lemma~\ref{lem:spatial} makes both initial rows in
\eqref{eq:onerow} as small as required by increasing $H$.
The one-vertex and merger estimates of Section~\ref{loc:8.1}
now apply. A scalar is recorded at $b=0$. A mark can be the
first label reached in a child, and no new label enters at any
later width. This keeps the same recording weights through the
good average.

\paragraph{Cost of restoring the letters.}

Sum the post-cut scalar recording indices before using
the strong bound. The indices of \eqref{eq:releaseorders},
together with the lengths and joining stages introduced above,
can be retained throughout.
Indeed in the strong estimate insert the same series
$B_{12}+B_1 B_2$ through the common determinant and good
average. The bounds are linear on each inserted
polynomial, and the changes of background are unmarked.
In \eqref{eq:jointcut} use these very coefficients
before assigning the commuting arguments. For two
differences on one failure multiply their series before
integrating that single copy. Assignments of the slots
change none of the counts. Thus the spatial argument
and the moment estimate use the same coefficient
algebra on each sublist. The proof of
Lemma~\ref{lem:trade} needs only submultiplicativity and
the two bounds on the same coefficients, both preserved
by the weighted absolute sum. Evaluation at unit
variables gives the physical insertion.

Before spatial restriction these coefficients are holomorphic
in the independent hole arguments at every recorded index.
The only change to the argument preceding \eqref{eq:markweight}
is a polynomial of commuting degree at most $2|I|$ with locally
normally convergent coefficients. The spare half of the Gaussian
margin in \eqref{eq:fullprecision} integrates this polynomial
on compact sets. The inverted body is still independent of the
hole arguments. Thus increments about different bases represent
the same function at each index.

Apply the summation of Section~\ref{loc:8.1} from
\eqref{eq:markweight} through \eqref{eq:markpositions} to this
weighted coefficient algebra. A prescribed mark occurs once,
including at coincidence, whereas the weight $\exp(a_F^+)$
is earned at every occurrence of a failure. The common rate
and the two bounds just proved allow the same choice of $L_T$
before rescaling. Undoing $r$ marks costs $\exp(2rL_T)$ after
summation. For a scalar, take the first mark as root. In the
position sum the bond labels cost at most $O(n^2)$ per cell
per mark and each integrated time costs $\beta$. These are
the factors already allowed in \eqref{eq:markpositions}.
Enlarging $Q_T$ absorbs them and leaves the third diameter
moment on connected outputs.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Variation in the failed Gaussian coordinates}

Under the same assumptions, with the two-leg bound
of Proposition~\ref{prop:weighinput} and the phase bound
of Proposition~\ref{prop:thermalcost}, suppose also
$g(n_{\mathrm{end}}-h)=O(1)$ as after \eqref{eq:cutlaw}.
We can then
leave the values in the failed columns unresolved.
Write $\mathsf M_S(X)$ for the moment before the
$\lambda_i$ integrations of \eqref{eq:restore} and Section~\ref{loc:7.7}, with any of
the prescribed marks, and $\mathsf C_S(X)$ for its
cumulant on distinct labels. The subscript $\gamma$
selects the exterior monomial. Use a common smaller
$s\ge1/P$, $\sigma_{\mathrm{w}}=s/4$ and $A_F\le sF^2$
in the preceding estimates. Then the unmarked rows in
\eqref{eq:failuregas} and the joint rows with $L_T$
in place of $F$ hold with their respective weights
and the replacement
\begin{equation}\label{eq:resolvedfailure}
 |c(S)_\gamma|\ \longmapsto\
 \int |\mathsf C_{S,\gamma}(X)|
       \exp\biggl(\sigma_{\mathrm{w}}\sum_{i\in E(S)}|X_i|^2\biggr)
                    \prod_{i\in E(S)}\lambda_i(\dd X_i).
\end{equation}
In fact put $e=|E(S)|$, $\iota X_i=(X_i,\bar X_i)$ in
the order of the white inputs, and differentiate those
inputs independently, before the measures. The rows hold
even with the right side replaced by
\begin{equation*}
 m_{\mathrm{w}}^{e}
 \sum_{\alpha\in\mathbb N_0^{2e}}\frac{8^{-|\alpha|}}{\alpha!}
 \sup_{|X_i|>F}
 \e^{-(1-2s)\sum_i|X_i|^2}
 |\partial^\alpha\mathsf C_{S,\gamma}(\iota X)|,
 \qquad
 m_{\mathrm{w}}=\frac{\e^{-7sF^2/4}}{(7s/4)p_F}.
\end{equation*}
The zero derivative dominates the integral by polar
integration. For $e=0$ omit the white operations.
In both versions include $\mathfrak H_{8R_{\mathrm{inc}}}$,
placing the white supremum \emph{inside} its sum.
Thus each exterior monomial, hole monomial and white
derivative has its own supremum.

To see this, keep the real displacement and singular
spaces of Proposition~\ref{prop:strong}. Insert complex
increments of modulus at most one on both signs of each
$X_i$ in the regular part only. Their row costs $P$,
and the change in the return to the original denominator
costs at most $PT^{-3/16}T^{3/4}e$ by the integrated
columns. The hole increments are already in the
absolute regular series. Apply Lemma~\ref{lem:good} with
the enlarged radius before the white integrations.
Pay $PT^{9/16}|X_i|$ by $s|X_i|^2+P^2T^{9/8}/(4s)$
and absorb the marked polynomial as in
Proposition~\ref{prop:marked}. Reducing $s$ gives
\[
 \|\mathsf M_S(\iota X+\delta)\|_\bullet\le
 Q_T^{Cr}\exp\biggl[(1-5s)\sum_a D_{a,0}^2
       +F^C\sum_a |B_a|+(1-4s)\sum_i|X_i|^2+o(1)e\biggr]
\]
for $r\le2$ marks, before rescaling their letters.
This argument uses no lower cutoff on $|X_i|$.

For the weak bound on these same lists put $w_i=1+T|X_i|^2$
on a failure and keep mass one on each mark. In
\eqref{eq:jointcut} omit the failure integrals and
use $H_i(\iota X_i+\delta_i-\iota u_i)$, with the
same increment on every sublist containing $i$.
The dummy and the denominator are unchanged.
All assignments and the single-failure identity still
hold. By both incidence sums and $2ab\le a^2+b^2$,
even the absolute unextracted quadratic costs at most
$Q_T w(S)$ in the exponent, since
$(1+|X_i|)^2\le2T^{-1}w_i$. Its nonzero cross terms
are internal to the scalar forest components. The
pair exponential, extracted products and marked polynomial
fit the same allowance by the forest estimate of
Lemma~\ref{lem:spatial}. Neither the incidence counts nor
the tree lengths grow with $X$. All masses add on
disjoint lists. Thus the preceding contraction applies
uniformly on these unit disks, including zero marks.

In particular let $\mathsf C_{S,\mathbf b}$ record
the scalar indices of Lemma~\ref{lem:spatial}. We obtain
at every fixed $X$, with $H,\sigma^{-1}\le Q_T$,
\[
 \sum_{\mathbf b}\rho^{-\sum_{b\in\mathbf b} b/2}
 \sum_{\alpha\in\mathbb N_0^{2e}}
 \frac{2^{-|\alpha|}}{\alpha!}
 \|\partial^\alpha\mathsf C_{S,\mathbf b}(\iota X)\|_\sigma
 \le \exp(H w(S)).
\]
Indeed the cut numerator is entire in the independent
white inputs, with bounded good integration. For the
recorded terms the same property on each compact set
follows from the same absolute row bounds, enlarging the
masses to dominate the moduli on that set. Cauchy's formula on the
unit circles, inside the positive sums, costs at most
$2^{2e}$ after the derivative sum. This fits an increase
of $H$. A total recording index at least $d$ therefore
gains $\rho^{d/2}$ in this weak norm. Sum the scalar
indices $\mathbf b$ before applying \eqref{eq:jointlength}.
The earlier orders \eqref{eq:releaseorders} can stay in
the norm, since the increments of $X$ enter only in
the commuting arguments of the same $B_I$ on both
sides. Apply the estimate at each fixed increment with
$h=L_T$ and
$E=\sum_a D_{a,0}^2+\sum_i |X_i|^2$. The loss
$L_T w_0/4+s E/2$ uses the electronic $s$ here.
In particular $\chi p^\circ$ is independent of every
$X_i$ and of the real hole values. With the preceding
star and mark factors, denoting the rescaled cumulant
by a hat, we obtain for $\lambda=t_{L_T}\sigma_0$
and $P_2=L_T/4+1$
\[
 \|\widehat{\mathsf C}_S(\iota X+\delta)\|_\lambda
 \le \exp\biggl[-s\sum_a D_{a,0}^2-\tfrac12 F^{C'}\sum_a|B_a|
-\tfrac34 L_T r+P_2e+(1-\tfrac72s)\sum_i|X_i|^2\biggr].
\]
The norm on the left may include $\exp(\chi p^\circ)$
on each exterior coefficient. In fact one can also
use $\exp(p/2)$ at these fixed values. Only the former
weight will be moved through the separate suprema.

For each $X_i$ round $X_i+X_i/(8|X_i|)$ on the square
lattice of mesh $1/16$, obtaining $|Y_i|>F$ at distance
at most $1/4$. In the differentiated Cauchy formula
on unit circles about $\iota Y$ the sum of denominator
bounds per coordinate costs $(3/4-1/8)^{-1}<2$.
Also $(1-2s)|X_i|^2\ge(1-5s/2)|Y_i|^2-C/s$.
Bound the supremum over lattice lists by their sum.
The circles and the lattice sum are common to all
exterior and hole coefficients. More explicitly, on
each lattice cell take the uniform Cauchy kernel bound
before moving the supremum inside the circle integral.
The sum over cells then dominates every separate
supremum. Sum both monomial indices inside those
integrals and apply the last display. Even reserving
$s|Y_i|^2/4$, summing
the remaining Gaussian over annuli costs at most
$C/s$ per failure. Hence its total factor is bounded by
\[
 m_{\mathrm{w}}(C/s)\exp(P_2+C/s)\le\exp(-3sF^2/2).
\]
This covers both $a_F$ and $a_F^+$ with their spare
decay since $A_F\le sF^2$ and $F$ beats every fixed
power of $1+\ell_T$ and of $P$. The same rooted sums
prove the claim with the common reduced rate $\lambda$.
In particular no factor depending on the selected
lattice cell remains in the length threshold.

\paragraph{Rotation before integrating a failed coordinate.}

Keep the prescribed hole zeros fixed throughout.
For a nonempty list $J$ of stars and failures write
$N_{L,a}$ for the good numerator with the labels of
$L\subseteq J$ active and their failed values fixed.
Use the continuation of Proposition~\ref{prop:continuation}
in the original site frames and no physical sources.
Put $G_a(f)=N_{\varnothing,a}$, so $G_0(f)=G(f)$.
Use distinct commuting square-zero letters $y_i$,
$y_L=\prod_{i\in L}y_i$. Then
\[
 \mathsf C_J(a;X)
 =[y_J]\log\biggl(\sum_{L\subseteq J} y_L N_{L,a}/G_0(f)\biggr)
 =[y_J]\log\biggl(\sum_{L\subseteq J} y_L N_{L,a}/G_a(f)\biggr).
\]
Indeed the logarithms differ by $\log(G_a/G_0)$,
independent of $y$. Both have invertible arguments
through second order at zero, even for zeros of
inserted numerators. Extracting also one or two
distinct current letters gives exactly the joint
cumulants above. For one label this differentiates
the quotient $N_{\{i\},a}/G_a$, including its
denominator.

Let $R_\lambda$ rotate each sign at its site and
each failed coordinate at the assigned centre of
its column. Changing all integrated white variables
by their respective phases preserves their disks
and measures. Covariance of every transported map
gives the same numerator for each $L$, including
the empty list. Using the second quotient yields
\begin{equation}\label{eq:whiteward}
 \mathsf C_J(a-d\lambda;R_\lambda\phi,R_\lambda f,R_\lambda X)
      =\mathsf C_J(a;\phi,f,X)
\end{equation}
through total order two. This includes increments
on both signs by holomorphic uniqueness from
$x+\ii y,x-\ii y$ with real $x,y$. For the empty
list the invariant regular logarithm is
$\log\bigl(G_a(f)\bigr)-\log\bigl(G_a(0)\bigr)$.

To return to ordinary failure variables $z_i$, put
$c_J(a)=\int\mathsf C_J(a;X)\prod_{i\in E(J)}\lambda_i(\dd X_i)$.
Exponentiate the distinct-letter logarithm first.
Only disjoint sets occur, so their integrals factor.
Proposition~\ref{prop:restore} then gives
\begin{align*}
 \log\bigl(\mathfrak M(\omega,z;a,0)\bigr)
 &=\log(G_a/G_0)\\
 &\quad+\sum_{l\ge1}\frac1{l!}
   \sum_{J_1,\ldots,J_l\ne\varnothing}
   \varphi^T(J_1,\ldots,J_l)
   \prod_{\nu=1}^l\omega_{A(J_\nu)}
                z_{E(J_\nu)} c_{J_\nu}(a),
\end{align*}
where $A(J)$ lists the stars and $\varphi^T$ sums
the alternating connected overlap graphs. Here $G_0$ and
$G_a$ are evaluated at $f$, and the scalar logarithm
uses the branch through zero at $a=0$.
Assign each labelled derivative to one factor,
also allowing both on the same factor at the same
bond. The at most $l^2$ choices for the product fit
the spare exponential in the joint rooted sums.
Within one cumulant each coordinate has the same
value on all sublists. Repeated occurrences in the
overlap series have independent integrals. Already
the quadratic term for one failure is
$-\tfrac12(\int\mathsf C_i\,\dd\lambda_i)^2$,
which vanishes for $\mathsf C_i(X)=\Re X$.

The rotation in $X_i$ integrates out on each circle.
For example $\mathcal L=\ii(X^+\partial_+-X^-\partial_-)$
has a first-order term $-X^+\partial_+-X^-\partial_-$
in its square. It cancels the mixed term on $X^+X^-$.
The spare Gaussian in \eqref{eq:resolvedfailure}
pays the polynomial of degree at most two before
radial integration.

\paragraph{Exact location of the contact.}

Use $\mathfrak M(\omega,z;a,t)$ with ordinary failure
activities $z$, with the connection $a$ and physical source
$t$ in its numerator only, and the same $p_F^{|I|}G(f)$
at zero in all coefficients. The letter pair can be any
two prescribed derivatives of total degree two. At $z=1$
the coefficient identity is
\begin{align*}
 \mathfrak M(\omega,1;a,t)
 &=\frac{\sum_{\mathcal A}\omega_{\mathcal A}
                  Z_{\mathcal A;a,t}}{p_F^{|I|}G(f)},\\
 (\log(\mathfrak M))_{12}
 &=\frac{\mathfrak M_{12}}{\mathfrak M_0}
           -\frac{\mathfrak M_1\mathfrak M_2}{\mathfrak M_0^2}.
\end{align*}
The subscript zero in the second line sets the chosen
derivatives' variables to zero and retains $\omega$.
Its constant in $\omega$ is nonzero by
Proposition~\ref{prop:restore}. More precisely, for a
sublist-dependent insertion $D$ write $\mathcal L(D)$
for the zero-letter moment series with $D$ inserted
in its numerator. Put $[D]_*=\mathcal L(D)/\mathcal L(1)$.
Before setting the failure activities to one the
constant at zero stars and failures is one for the
denominator. By linearity and the mixed product rule,
\[
 (\log(\mathfrak M))_{12}
 =\sum_{\sigma\in\{\mathrm c\}\cup\mathcal J}
      [B_{12}^{[\sigma]}]_*
   +\big([B_1 B_2]_*-[B_1]_*[B_2]_*\big).
\]
This holds also at unit failure activities by the
absolute logarithmic estimates. The parenthesis
retains the product of the two singleton labels.
Its subtraction precedes absolute values, since
$B_1=B_2=1$ gives two unit terms at every separation.
There is no division by the value on an individual
failed configuration.

For example with one failure and no stars put
$\mathcal L(D)=a_D+z b_D$, $a_1=1$ for the unit
insertion, and $\Delta_D=b_D-b_1a_D$. Since
$[D]_* = a_D+\lambda\Delta_D$ with
$\lambda=z/(1+zb_1)$, the change in the parenthesis
from its value at $z=0$ is exactly
\[
 \lambda\big(\Delta_{B_1 B_2}-a_{B_2}\Delta_{B_1}
                         -a_{B_1}\Delta_{B_2}\big)
       -\lambda^2\Delta_{B_1}\Delta_{B_2}.
\]
Thus $b_{B_1B_2}$ uses the same failed coordinate in
both factors. Independent copies first enter the
product of the two differences at order two, with
a minus sign. This identity holds at every recorded
index by convolution, with the denominator unmarked.

In the quotient by the regular integral at the same
connection the logarithm is
\[
 \log\bigl(\mathfrak M(\omega,1;a,t)\bigr)-\log\bigl(\mathfrak M(0,1;a,0)\bigr).
\]
Thus pure connection derivatives without stars must be
restored by the regular factor. Physical source derivatives
without stars remain in this quotient. Neither the detached
product of the two first derivatives nor the Hessian of
the final physical trace has been assigned the connected
row bound of Proposition~\ref{prop:marked}.

An extra exterior low derivative need not open another
fermion line. For a degree $k$ monomial at radius $r<R_+$
the sum over the differentiated cells replaces $r^k$ by
$k r^{k-1}\le R_+^k/(R_+-r)$, by the geometric sum.
Apply this first at $R_+/2$ and then restrict all remaining
slots to $CR_{\mathrm{el}}$. The deleted site remains in the
tree. On a hole take instead a circle of radius $1/2$ in
a unit direction on one cell, using the bounded shift in
Proposition~\ref{prop:strong}. The sum costs at most
$2\sum_a |B_a|$ times the same majorant. The spatial bound
uses the same enlarged cell value $r_z+1$ and the same
fixed cost $D_{a,0}$. Spending another fraction of the
tree rate permits any fixed power of the diameter, at
fixed $U,T$. No derivative of the choice of holes or of
the distance minimizer enters this estimate.

\needspace{7\baselineskip}

\subsection{The uniform pair source}\label{loc:8.6}\label{app:c4}

In order to prove that the coefficient of the long range correlation
is different from zero we shall compute a mixed derivative. The two
arguments enter at different scales. We insert
$P_x$ in the Gibbs trace and couple a constant field to the pair
at the cut. In the Gaussian identity preceding \eqref{eq:physicalmarks}
both ends enter at the cut. It is for this reason that the contact
$g\delta_{QP}$ of that identity will not occur here.

We need to follow just one physical insertion, at zero total
momentum and frequency. The small parameter for the comparison
is a \emph{relative} error. In the units of the spacetime density
the leading response is of order $h=h_{\mathrm e}$.

\subsubsection{The two ends of the derivative}

Use $\mathcal V=\beta M^2$, orthonormal Fourier
coordinates and $f=f_{\mathrm{d}}$. Write
\[
  L_f=\frac18\int_0^\beta\sum_x P_x(\tau)\dd\tau
     =\sum_k f(\bk)\psi^-_{-k,\downarrow}\psi^-_{k,\uparrow}
\]
in the ordered Wick representation. The second
formula follows from \eqref{eq:normalization} with the time
integral fixing the total frequency. Let
$\mathcal I_i^f$ be the first coefficient in
the log weight for $+sL_f$ in the exponent.
For a single insertion $s^2=0$. Its potential
coefficient is $-\mathcal I_i^f$. In particular
write $Y_i^f(k)$ for the coefficient of the
two remaining slots in the order of $L_f$.
The higher terms of $\mathcal I_i^f$ are retained.

For clarity the unmodified step uses the masks
$c_i$, denominators $D_i=D_{i-1}+c_i n_i$
and lines $g^{(i)}=(c_i-c_{i+1})/D_i$ of
Lemma~\ref{lem:buildline}, with $D_{-1}=\xi-\ii\omega$.
On a grid restrict the bulk masks. In the
unmarked potential $V_i$ move the entire
quadratic $n_i$ into the Gaussian, leaving
$W_i^{\mathrm{int}}=\Lambda_i+R_i$ of degrees four
and above. No insertion enters this change of
covariance. Write $g^{(i)}=s_i$ as in \eqref{eq:sj},
$W_{\mathrm{Hub}}=W$, and denote Wick integration with
covariance $C$ at fixed residual argument by $\mathcal H_C$.
Then
\begin{equation}\label{eq:physicalstep}
 \mathcal I_{i+1}^f=
 \frac{\mathcal H_{g^{(i)}}(\mathcal I_i^f
                                   \e^{-W_i^{\mathrm{int}}})}
      {\mathcal H_{g^{(i)}}(\e^{-W_i^{\mathrm{int}}})} .
\end{equation}
At entry use $L_f$, $UW_{\mathrm{Hub}}$ and $C_>$
instead. The determinant and the unmarked
vacuum divide out. Indeed differentiating the
logarithm of the ordered integral gives this
quotient, including its residual variables.
The split in Lemma~\ref{lem:buildline} leaves covariance
$c_h/D_{h-1}$ after the last shell, with the grid
normalization \eqref{eq:cutlaw}. In particular $n_h$
is still in $V_h$ at this exit. There has been
no rescaling.

Use $J=\lfloor X_U-2/(\eps U)\rfloor$,
$h=\lfloor X_U-U^{-1/2}\rfloor$ and the frame at
$J$ of \eqref{eq:signedframe}. Here $\eps$
is the crossing parameter. Let $u=u_J$ be
the real unit eigenvector of the leading mode,
$g=g_h=\sqrt U+O(U)$ its strength at the cut,
and $F_Q$ the form of \eqref{eq:form}
extended from $J$. In particular $F_0$ here is
the form at transfer zero. Couple the constant
physical source $t$ to $8L_f$, and put the
direct pair field equal to the constant $\Delta$,
so $\widehat\Delta_0=\sqrt{\mathcal V}\Delta$.
Keep the conjugate coordinate independent.
For $b_Q$ of \eqref{eq:bcut} the cut
polynomial is
\[
 \mathfrak F_M(\Delta;t)=\mathbb E_{c_h/D_{h-1}}
 \exp\Bigl[-V_h^{\mathrm{r}}+8t\mathcal I_h^f
                    +\sqrt{\mathcal V}\Delta\bar b_0\Bigr],
 \qquad
 V_h^{\mathrm{r}}=V_h+g\sum_Q\bar b_Q b_Q .
\]
This displays just the two directions of
differentiation, with the grid understood. The
subtracted attraction and all zero-source choices
are held fixed. The sign of $\bar b_0$ is fixed
by reversing the order of the two annihilators.
Define
\begin{equation}\label{eq:mixedphysical}
 \chi_{P,b;M}(0)=
    \frac1{\mathcal V}\partial_t\partial_\Delta
                         \log\bigl(\mathfrak F_M(\Delta;t)\bigr)\big|_{t=\Delta=0}
      =\frac8{\sqrt{\mathcal V}}
           \operatorname{\sysr{Cov}}_{\mathrm{r}}(\mathcal I_h^f,\bar b_0).
\end{equation}
The covariance is computed in the normalized residual
fermionic integral. At
$h$ there is no explicit $t\Delta$ term in the
exponent. At a later integration with normalized
unmarked map $\Pi$, the mixed log coefficient
changes from $C$ to
$\Pi C+\Pi(IY)-(\Pi I)(\Pi Y)$ for linear
coefficients $I,Y$. This follows by multiplication
in the two-letter algebra and accounts for every
subsequent contact. The term $g\delta_{QP}$
for two Gaussian coordinates is absent from
\eqref{eq:mixedphysical}. By the definition of $L_f$
the time and site average inserts $8L_f/\mathcal V$.
Thus its linear coefficient in $\Delta$ is exactly
\eqref{eq:mixedphysical}.

We first compare the signed coefficients in infinite volume.
For the grid calculation we compare the insertion
divided by $hg$ from the outset. Let us specify which estimates we use on the two sides
of the cut in Theorem~\ref{thm:cut}.
\begin{itemize}
\item Use Lemma~\ref{lem:trace}, Corollary~\ref{cor:overlap}
and the ordinary construction of Proposition~\ref{prop:oldbox}. The moving
curves and quadratic estimates follow from
Proposition~\ref{prop:moveframe}. The later ordinary
estimates use Proposition~\ref{prop:entryboxes} and
Lemma~\ref{lem:buildline}. For the centered diagonal
test use Lemma~\ref{lem:movearray} before $J$ and
Lemma~\ref{lem:valcut} throughout.
The early mixed norm follows from \eqref{eq:shortfree}. The operator
comparison at $m_0$ is \eqref{eq:xm}.
\item Proposition~\ref{prop:moveframe} gives the
polynomial drift and signed bounds needed in
Lemma~\ref{lem:signpath} from a logarithmic index,
including drift to the actual frame at $J$.
The early change of frame is as in
Proposition~\ref{prop:short}. The thermal prescription
gives $U^2 h\to t_*>0$ and $n_{\mathrm{end}}-h=g^{-1}+O(1)$.
\item After $h$ use the ordinary residual lines
$s_i$, including their support, Gram and integrated
row bounds with six moments and the ordinary
quartic bound on the residual boxes as in
Proposition~\ref{prop:pairgain}. The estimate below
uses only the absolute return and scalar bounds
of Estimate~\ref{est:sector} and
$\Pi_{n_{\mathrm{end}}}(0)=g^{-1}-r$ with $r$ bounded.
For the grids use Proposition~\ref{prop:lift} and
the equal-time convention of Lemma~\ref{lem:trace}.
No bound on a physical running pair proportional to the
attraction is included in these inputs.
\end{itemize}

\subsubsection{A return to two slots before the cut}

Write $K_\theta=(\pi T,P_{J-1}(\theta))$ and
$B_U$ for the weight in this frame, and set
\[
   v(\theta)=\sqrt{B_U(\theta)} f(P_{J-1}(\theta)),
 \qquad \alpha_f=\pairing{u,v}_{\nu_0},\qquad
   y_i(\theta)=\sqrt{B_U(\theta)}Y_i^f(K_\theta).
\]
Use the angular kernel $G_i$ and completion
multiplier $T_i$ of Lemma~\ref{lem:signpath}
in the same frame. The symbols
$g_i$ and $g^{(i)}$ refer respectively to an
attraction and a line. As in Section~\ref{loc:3} put
$m_0=\lfloor t_0/U^2\rfloor$. For $0\le i\le h$
use the scales
\[
   \lambda_i=
   \begin{cases}
     U^2&i<m_0,\\
     g_i&i\ge m_0,
   \end{cases}
   \qquad R_i^f=\lambda_i/U^2,\qquad
   v_i=\max(U,\max_{m_0\le a\le i}g_a)
\]
with empty maximum zero. A fixed factor in
$v_i$ can be absorbed in constants. Thus $v_i=O(U)$
through $J$ and $v_i\le C_\eps g_i$ afterwards.
The $R_i^f$ are bounded below by a positive constant
and $\max_{a\le i} R_a^f\le C R_i^f$ by the same
ordinary comparisons. In particular
\begin{equation}\label{eq:sumpair}
 \sum_{j<i}v_j^2\le C,\qquad
 \sum_{j<i}\lambda_j R_j^f\le C R_i^f .
\end{equation}
For the latter bound sum $U^2$ up to $m_0$, then
use $\sum_{m_0\le j<i}g_j^2\le C g_i$ by the
comparison from $m_0$ in Corollary~\ref{cor:signedframe}.
The $\lambda_i$ of this section uses the actual
$g_i$ in place of its numerical approximation
in \eqref{eq:signedframe}.

Use the norms in \eqref{eq:variation} with the
conservation delta removed, six moments in units
of the width and one prescribed sector, including
the other sector choices. At zero transfer the
partner of a two-slot insertion has bounded
multiplicity. Let $X_i$ be the maximum of one
and these two-slot norms through $i$ on the
enlarged ordinary boxes. Use the least common
majorants up to a fixed factor, with restrictions
from earlier tests made on the physical kernels
before the last masks. For a function of $k$ write
$\|A\|_{i,{\mathrm{rad}}}$ for the $L^2(\nu_0)$ norm
of the supremum of its absolute value on the
frequency and radial range at each angle of the
$i$ tube. Allow the same fixed enlargements,
in particular all momenta at their opening.
Both norms include a fixed spin multiplicity.

\begin{proposition}\label{prop:uniformreturn}
For the uniform physical insertion,
\begin{align}
  X_i+\|Y_i^f\|_{i,{\mathrm{rad}}}&\le C_f R_i^f,
                                          &&0\le i\le h,
                                    \label{eq:probeW}\\
\biggl\|\frac{Y_h^f}{hg}-\alpha_f F_0\biggr\|_{h,{\mathrm{rad}}}
           &\le C_f U^{3/2}.        \label{eq:probesign}
\end{align}
The first estimate includes the full box norm. The
second controls the signed return in the radial and
angular norm. Its error before division by $hg$ is
bounded independently of $U$.
\end{proposition}
\begin{proof}
\emph{The ordered estimates with one uniform insertion.}
Use effective order $a$ for ordinary vertices, counting
a current quartic as one. In a contribution containing
the original insertion at the ultraviolet step use
its number of bare quartics. Use the ordered test in the proof of
Lemma~\ref{lem:localentry} and Proposition~\ref{prop:uv} with the six spacetime moments
at width one. The relative sites of the probe have
bounded distance and common time. Integrating its anchor
produces the conservation delta, which we factor out of the kernel. The minors retain the
equal-time prescription of Lemma~\ref{lem:trace}.
Consequently $Y_0^f=f+O_f(U)$ with those moments,
and a term with $a$ bare quartics has at most
$2+2a$ surviving fields.

At every first use of a two-slot return insert
the full current $Y_i^f$. Open larger terms to
these returns, the current quartics and the
ultraviolet terminals. At last active width $d_j$
the contribution of effective order $a$ to
the new coefficient of degree $p\ge2$ satisfies
\begin{equation}\label{eq:uniformorder}
 C_f X_j(C v_j)^a d_j^{e(p,1)-1},
 \qquad e(p,1)=5/2-3p/4,\qquad
 p\le 2+2a .
\end{equation}
This bounds the common sector array in the norm
just specified. For $p=2$ it concerns the increment,
not the identity carry. Both a nonidentity return
and a higher term require $a\ge1$.

Apply the single-prescription count of
Estimate~\ref{est:sector} at rate zero, before its
last return summation, with the upper bound $v_j$
through level $j$. Three facts justify this use outside
the residual interval. First, the original mark has
exactly opposite fermionic momenta even at early
widths. The disk count thus applies with zero
transfer, with no small-support assumption on any
nonzero transfer. A site insertion would fail this
test. Second, one prescription gives exactly one
at each child by the parity identity, so the sole
two-slot source costs $X_j$ and the open exponent
loses one power. When $p\ge4$ the final gap still
gains at least $p/12$ before the ordered slot cost.
A higher marked ultraviolet terminal starts at width
one with this same bound by the preceding count.
Third, on the tree of final terminals,
$p-2\le\sum_\beta(p_\beta-2)\le2a$ because each
joining consumes two slots. These facts give
\eqref{eq:uniformorder}. Iterating the absolute
two-slot return estimate over this longer interval
would introduce $\exp(C\sum_{j<h}v_j)$, for which
we have no uniform bound. The signed calculation
below is needed precisely here.

On a final box of width $d_l$ the positive
derivatives of the physical kernel of the return,
in the units of that box and before its final
masks, therefore cost
\begin{equation}\label{eq:probegrad}
 d_l^q\|\partial^q Y_l^f\|_{\mathcal W}
     \le C_f d_l^q+C_f\sum_{j<l}(d_l/d_j)^q v_j X_j ,
                \qquad 1\le q\le6 .
\end{equation}
Indeed differentiate each increment on its
enlarged test, then restrict the extension to
the final box. Equivalently a frequency difference
is estimated by its time moment before restricting.
One can apply the final masks only once to the
sum, since all its earlier extensions coincide
on the enlarged final test. Thus it remains to
estimate the unweighted Wiener norm there.

\emph{The incoming column.}
Choose $b=\lceil K_{\mathrm{p}}\log(2/U)\rceil$ with
$K_{\mathrm{p}}$ sufficiently large. This comparison index
does not change $X_U$. Through $b$ the raw increments
on any final test give $X_i\le C_f+C_f U\sum_{j<i}X_j$,
since the identity carry needs only the final mask.
Thus $X_i\le C_f'$ and $Y_i^f=f+O_f(Ub)$ there.
At the angular representatives we will use
\begin{equation}\label{eq:probeentrance}
             \|y_b-v\|_2\le C_f U^2(1+b)^2 .
\end{equation}

First, every line removed before $b$ vanishes at
$\pm K_\theta$. Indeed $D_{J-1}(K_\theta)=O(T)$,
so by \eqref{eq:movedrift}, for $0\le i\le b$,
\[
\frac{|D_{i-1}(\pm K_\theta)|}{d_i}
       \le C_A\big[(U+U^2(1+i)^2)d_i+T/d_i\big]=o(1)
\]
uniformly, including $i=0$ with the free denominator.
Thus $c_0=\cdots=c_b=1$ there and $C_>(\pm K_\theta)=0$.
The same reasoning applies to a later moving frame
whenever \eqref{eq:movedrift} holds through that frame
and $T/d_b=o(1)$.

Consider the terms with a single bare quartic at the
ultraviolet step. To return to two slots one can use
two high lines, or one high line and then one shell
line closing the four-slot terminal. If a probe slot
survives, the joining line has its opposite momentum
and vanishes by the plateau, regardless of the
equal-time value of the tadpole. Otherwise both slots
close against the local vertex. Their opposite momenta
give a product of two lines invariant under either
coordinate reflection. Its integral against $f$ is zero.
These alternatives exhaust the connected terms
since the probe has two annihilators.

For one current quartic and one two-slot return, the
joining line with a tadpole again vanishes. In the
two-line term \eqref{eq:probebubble} below the full
$Y_i^f$ at the opening $i$ has type $B_2$ by
\eqref{eq:physicalstep}. The contribution of the
constant bare quartic therefore vanishes separately
for each spin assignment. This uses the integral
after summing sector partitions. On the incident
tests the difference from that constant costs
$C U^2(1+i)$ by the bound $\|\Lambda_i-UW\|_{d_i,6}\le C_A(1+i)U^2$
in Section~\ref{loc:3} (before the restriction to the finite lattice).
The absolute link mass and the number of openings
per completion are bounded, so the sum costs
$C_f U^2(1+b)^2$. Orders at least two cost
$C_f U^2(1+b)$ by \eqref{eq:uniformorder} and the
initial ordered bound. This proves \eqref{eq:probeentrance}.

\emph{The angular comparison on a provisional prefix.}
Assume $X_j\le U^{-3}$ at the inputs of a prefix,
including the input to a candidate last step. The
ordinary coefficients are already constructed through
$h$, so their estimates use the same frame at $J$
even on a shorter prefix of the probe. We show
\begin{align}
  y_{j+1}&=(I+G_j T_j)^{-1}y_j+\epsilon_j,
       &\|\epsilon_j\|_2&\le C_f U^6,\quad b\le j<h,
                                      \label{eq:probeangular}\\
  \|Y_i^f(k)-Y_i^f(K_{\arg\bk})\|_{i,{\mathrm{rad}}}
          &\le C_f U^7, && b\le i\le h .
                                      \label{eq:probeoff}
\end{align}
The small errors in these two formulas refer
to bulk values. We supply the argument since
applying the angular equation for two ordinary
pairs to a site insertion would not justify
either assertion.

\emph{Which contractions survive.}
Truncate \eqref{eq:uniformorder} at $a<48$.
The tail of a two-slot increment costs
$C_f U^{21}$ since $v_j\le C\sqrt U$.
At the retained orders expand the determinants.
Represent the external commuting source by two
distinct permanent Grassmann slots at its
vertex. They are never contracted. Extracting
their product recovers exactly the desired
coefficient. Count four exposed slots at the
return. A proper active subgraph carried across
a width has at least six exposed slots, since
a finished two-slot return is already a terminal.
In particular a marked higher ultraviolet
terminal has at least six counting its two
permanent slots.

Choose a logarithmic starting index well before
$b$, for example $\lfloor b/4\rfloor$. For a
completion $j$ beyond it, a widest width
$w\ge\sqrt{d_j}$ costs $d_j/w$ by the integrated
tree and chord count in Lemma~\ref{lem:signpath}. Indeed
the counting identity there uses only the valence of
each terminal, the exposed slot count at every threshold
and the final count four. All three include the permanent
pair just as they include a live external pair. Its two
extra slots require no integrations.
A higher ultraviolet terminal has $w=1$.
Otherwise all labels are at least $j/2$.
On a tree edge the permanent slots occur
together, so their formal momentum cancels.
Of the other variables at most one comes from
the external pair. A mixed edge contains at least
three variables by parity and hence at least
two independent chords. At fixed external angle
integrate these two angles at tolerance
$\delta=C_{48}\sqrt w$, which covers the ordinary
radial suprema. The two-angle argument in
Lemma~\ref{lem:signpath} gives $C\sqrt\delta$
uniformly in the remaining momenta. It splits at
tangent sine $\sqrt\delta$ before exploiting the
area of the tube on the transverse part. All other lines use their
absolute mass per angle or their pointwise
tree bound. This gains a positive power of $w$.
A tadpole can occur only at an ordinary terminal.
The two remaining arguments there are equal,
and one is on an internal line by connectivity.
They are therefore in its ordinary test. Sum the
contraction with its sign as in Lemma~\ref{lem:valcut}.
Relative to the absolute line cost the bound is
$C d_s(1+j)^C\exp(C_A Uj)$ up to fixed powers
of $U^{-1}$ before $s_0$, and
$C d_s(1+n_{\mathrm{end}})^C\exp(C/U)$ for $j\ge s_0$.
Both have exponential gain in $j$, since $s\ge j/2$
and in the second case $j\ge s_0\asymp U^{-2}$.

These gains absorb the polynomial number of
label assignments at the fixed orders, the one
loss $U^{-3}$ and any fixed required inverse
power of $U$ by increasing $K_{\mathrm{p}}$. They
bound all discarded terms per completion by
$C_f U^{18}$, also with the radial supremum
at the external angle. In particular a bridge
carrying an exterior leg cannot be retained in
the following path calculation. On ordinary
external boxes it could in any case occur only
in a final bounded strip of widths.

With $a$ ordinary quartics there are now $a$
chords. The formal variables are the chords,
the outside pair and the permanent pair, giving
$a+2$ variables incident on $a+1$ vertices.
In the absence of a mixed edge each incidence
uses at least two slots. The connected incidence
graph has at most $2a+2$ edges, and hence is
a tree with every vertex of the interaction
incident on exactly two variables. Chord leaves
would be tadpoles. The two pair variables must
therefore be its only leaves. The path joining
them consists of opposite-spin Cooper links.
At one link with opening $i$ and completion $j$
the contribution is
\begin{equation}\label{eq:probebubble}
 -\int \Gamma_i^0(k,q)\,Y_i^f(q)
    \bigl[g^{(j)}(q)g^{(i)}(-q)
       +\one_{i<j}g^{(i)}(q)g^{(j)}(-q)\bigr]\dd q .
\end{equation}
The two contractions are nested in the order
of $L_f$ and its reverse, so the Wick sign is
positive. The negative sign is from the ordinary
interaction. Unequal labels admit two assignments
of spins, equal labels only one. The earlier
contraction leaves the two permanent and four
live slots if $i<j$. Thus the marked and ordinary
vertices are both those at $i$. Reordering whole
pairs preserves signs and the labelled ends
cancel the permutation factorials. Indeed the
source end fixes the orientation. At a joining
of $k$ labelled children only one contains the
source, leaving $(k-1)!$ assignments to the other
ordered positions for its Taylor factor $1/(k-1)!$.
Joinings off that component have $k!$ assignments
for $1/k!$, also at equal labels.
\emph{Projection to the curve.}
Let $c_0'$ bound the gap between the two labels
of a link by shell support. For a path of $a$
links with completion $j$, the opening labels
are at least $j-(4a+1)c_0'$.
Indeed an already begun run of links with
$q$ unfinished ones has $4+2q$ slots counting
the permanent pair when present. A run with
$q=0$ would have been extracted. Counting
changes of the completion indicator at every
cut, as in Lemma~\ref{lem:signpath}, gives
$\sum_{e<a}|b_{e+1}-b_e|\le4\sum_e(b_e-a_e)$
for opening and completion labels $a_e,b_e$.
Indeed each completed run borders an unfinished
link, which can border at most two such runs.
Since $\max b_e=j$ and $0\le b_e-a_e\le c_0'$,
the claimed delay follows. In particular
each of the retained orders has a fixed delay,
which we bound by $D_*$ for all of them.
In choosing $K_{\mathrm{p}}$ require also
$\lfloor b/4\rfloor-D_*\ge\lceil K\log(2/U)\rceil$
with $K$ sufficient for the ordinary comparisons
at the accuracy used below, and $b/12>D_*+2$.

For an ordinary vertex take $p=16$ in
Lemma~\ref{lem:signpath}, choosing $K_{\mathrm{p}}$
so that $\lfloor b/4\rfloor-D_*\ge b_{16}$.
Move an opposite pair at fixed total directly
to its representative. The normalized length
is bounded by the fixed delay, so the cost is
$O(U^{16})$ in the row and column norms. This
uses one comparison including the whole frequency
displacement. Summing a half-power bound over
individual frequency steps could lose a factor
of order $(d_i/T)^{1/2}$.

In a nonempty retained path only the last
ordinary vertex depends on the external momentum.
For increments completed at $j\ge b/2$, changing
that momentum within the final $i$ tube to its
representative, $i>j$, therefore costs at most
$C_f U^{13}$ in the radial norm. Indeed use
the preceding ordinary estimate at that end,
the bound $U^{-3}$ at the probe and the bounded
absolute link masses at each fixed angle, then
Cauchy--Schwarz through the intervening kernels.
The discarded terms cost $C_f U^{18}$ as above.
The earlier sum, including $Y_0^f$, can be moved
by the first moment at $\lceil b/2\rceil$ with
cost $C_f U^{-3}d_i/d_{\lceil b/2\rceil}$.
The drift of the curve and the enlarged tests
permit this restriction. With $i\ge 2b/3$ the
last bound can be made $O_f(U^{12})$.
There are $O(U^{-2})$ labels. Thus the left
side of \eqref{eq:probeoff} is in fact
$O_f(U^{11})$ from $2b/3$ onwards. This argument
does not differentiate a source whose input
bound is being sought.

\emph{The time order of completed links.}
For $j\ge3b/4$ replace the probe and the ordinary
vertices on the retained paths by their angular
values. The preceding estimates and the fixed
delay give a total error at most $C_f U^{10}$
per increment. In the new expression summing
the two labels of a link at fixed completion
gives the multiplier $T_j$ when its endpoints
are held fixed. One must still account for
vertices evaluated at their first incident
opening. Use the triangular operator
\[
  \mathbb B_i=
    \begin{pmatrix}G_i&y_i\\0&0\end{pmatrix},
  \qquad
  \mathbb D_i=
    \begin{pmatrix}T_i&0\\0&0\end{pmatrix}.
\]
The column of a word in these matrices has
exactly one probe, at the end. In particular
$\mathbb B_i(I+\mathbb D_i\mathbb B_i)^{-1}$
has column $(I+G_iT_i)^{-1}y_i$.
No smallness of $y_i$ is needed for the
inverse. For two ideal steps its column is
$(I+G_i(T_i+T_{i+1}))^{-1}y_i$ because the
second step uses the updated ordinary block
$(I+G_i T_i)^{-1}G_i$. Expanding through two
links gives the four ordered choices of the
two completion labels, including both orders
of unequal labels.

Here is the finite-window comparison justifying
this substitution for the actual increments.
For openings $t$ in the delay window replace
$\mathbb B_t$ by
\[
 \mathbb B_j\biggl(I-
       \sum_{t\le s<j}\mathbb D_s\mathbb B_j\biggr)^{-1}.
\]
In each ordinary block the series on this
fixed window is geometric since $\|G_j\|_{\op}
\le C\sqrt U$. In a column the final $y_j$
occurs only once. Apply the word decomposition
in Lemma~\ref{lem:signpath} with an initial label
$c_0'+2$ steps before the delay window, omitting
earlier openings in both directions. The end
containing the probe obeys exactly the same strict
inequality, since a completed end was extracted
as a two-slot return. The permanent pair does
not change the criterion $4+2q$ for a begun run.
Thus contraction of the maximal proper intervals
and reinsertion of the earlier words give precisely
the column of the triangular fraction, also at ties.
Missing earlier openings affect neither a direct
path through 47 links nor the backward multipliers
at its vertices. The tails cost
$C_f U^{-3}(C\sqrt U)^{48}$ by expanding in
the number of ordinary factors.

Let $\delta_j$ be the norm of the error in
\eqref{eq:probeangular}. On the window the ordinary
backward comparison has error $O(U^{10})$ by
\eqref{eq:signpath} with the actual link weights.
In the column the one-step
backward rule multiplies by $I+G_t T_t$.
Consequently the error in a replaced column
is at most
\[
   C_f\Bigl(U^{10}U^{-3}+
                   \max_{j-D_*\le t<j}\delta_t\Bigr)
\]
by telescoping over boundedly many labels.
A changed column in a nonempty path has at
least one ordinary factor. A changed ordinary
vertex has at most one probe of cost $C_f U^{-3}$.
This gives
\[
  \delta_j\le C_f U^7+
               C_f\sqrt U\max_{j-D_*\le t<j}\delta_t .
\]
Starting with $O_f(U^{-3})$, iteration over
blocks of $D_*+1$ labels gives
\eqref{eq:probeangular} for $j\ge b$. This
comparison used the provisional bound only at
inputs, never at the candidate output.

\emph{The coefficient of the growing mode.}
Put $L_j=(I+G_jT_j)^{-1}$ and $S_i=\sum_{b\le j<i}T_j$.
All operators preserve $B_2$ by square symmetry.
In fact the following product estimate holds
on the full angular space.
\begin{equation}\label{eq:probeprod}
       \|L_{i-1}\cdots L_k\|_{\op}
                   \le C R_i^f/R_k^f,\qquad b\le k<i\le h .
\end{equation}
For $b\le j<m_0$ the compact self-adjoint
$G_j$ has $g_j\ge0$. By \eqref{eq:signpath}
and spectral calculus
$g_{j+1}=g_j/(1-g_j)+O(U^{16})$.
The inverse map $y\mapsto y/(1+y)$ is
one-Lipschitz on the positive half-line, so
$g_j\le g_{m_0}+C m_0 U^{16}=O(U^2)$. In
particular $\|L_j\|_{\op}\le (1-g_j)^{-1}+CU^{16}$
and the early product costs $\exp(Cm_0 U^2)$.
Afterwards $g_j=(X'-j)^{-1}+\mathfrak e$ by
Corollary~\ref{cor:signedframe}. The product
of the comparison inverses telescopes to
$(X'-k)/(X'-i)$ for $k\ge m_0$, and the errors
are summable even relative to this product.
This proves \eqref{eq:probeprod}.

Put $E_j=G_{j+1}-L_jG_j$ and $z_i=(I-G_i S_i)v$.
Since $S_{j+1}=S_j+T_j$ and $I-L_jG_jT_j=L_j$,
\[
  y_{j+1}-z_{j+1}
    =L_j(y_j-z_j)+\epsilon_j+E_j S_{j+1}v .
\]
This keeps the order of the operators. By
\eqref{eq:signpath}, $\|E_j\|_{\op}\le CU^{10}$
and $\|S_{j+1}\|_{\op}\le C U^{-2}$. Apply
\eqref{eq:probeprod} to each term, using $z_b=v$
and the positive lower bound on $R_j^f$. This gives
\[
 \frac{\|y_i-z_i\|_2}{R_i^f}
 \le C_f\biggl(U^2(1+b)^2+
                 \sum_{j=b}^{i-1}(U^6+U^8)\biggr)
 \le C_f' U^2(1+b)^2 .
\]
Here the entry error is \eqref{eq:probeentrance} and
there are at most $CU^{-2}$ steps. Applying the same
product bound directly to \eqref{eq:probeangular}
gives $\|y_i\|_2\le C_f R_i^f$, also on the opening
tubes by \eqref{eq:probeoff}.

On the last interval this comparison resolves the
growing part with bounded absolute error,
\begin{equation}\label{eq:probemodel}
    \|y_i-i g_i\alpha_f u\|_2\le C_f,
                 \qquad J\le i\le h .
\end{equation}
Indeed $U^2(1+b)^2 R_i^f=g_i(1+b)^2=o(1)$ there.
Also $S_i=iI+O_{\mathrm{op}}(1+b)$ by \eqref{eq:signpath}
and $G_i=-g_i uu^*+O_{\mathcal S}(U^2)$ by
\eqref{eq:signedframe}. In $z_i$ the remaining terms
cost at most $C_f(1+iU^2+g_i(1+b))$.

At the cut $hg\asymp U^{-3/2}$. Divide
\eqref{eq:probemodel} by $hg$ and undo the bounded
density factor $\sqrt{B_U}$, bounded away from zero.
The passage to the whole tube uses \eqref{eq:probeoff}.
By the eigenvector equation at $J$,
$F(K_\theta)=u(\theta)/\sqrt{B_U(\theta)}$.
The first moment at $J$, spatial inversion and the
frequency reversal in \eqref{eq:form} change
this by at most $C(d_h+T)/d_J$ for $F_0(k)$ on the
$h$ tube, smaller than every power of $U$.
This proves \eqref{eq:probesign} if the prefix
reaches $h$.
\emph{Closing the box norm.}
Fix an output $l$ of the prefix. For a link
opening at $i<l$ let $\mathsf P_{B_2}^{(q)}$
be the projection on the character $B_2$ in
the spatial argument of the second pair. We use
the following consequence of the ordinary
one-free-pair estimates, outside a bounded
initial and a bounded final strip:
\begin{equation}\label{eq:mixedonefree}
 \Bigl\|\sup_{q\ {\mathrm{at}}\ \phi}
   \|\mathsf P_{B_2}^{(q)}\Gamma_i^0(k,q)\|_{\mathcal W(k)}
               \Bigr\|_{L^2_\phi}\le C\lambda_i .
\end{equation}
The free box in $k$ is at $l$, and $q$ ranges
over the opening tube. Only the $k$ argument
has its final masks. The projection is taken
before any absolute values.

For $l\le m_0$ apply \eqref{eq:shortfree}.
The character projector is an average over the eight
square symmetries with coefficients of modulus $1/8$.
It annihilates the constant $a_i$, and after the
triangle inequality each transformed tube has the
same norm by invariance of $\nu_0$. The supremum over
the opening variables is inside this angular norm.
For $l>m_0$ and $i<s_0$ use the same estimate with
output $m_0$. Indeed the first test is a restriction
of an enlarged test at $m_0$ by nesting and
\eqref{eq:movedrift}. On the second pair the change
of representative for a fixed polar angle is
$O(d_i)$ in a common enlarged tube. Its cost is
$CU^2$ by the last displacement estimate in the
proof of Proposition~\ref{prop:oldbox}. Thus the
constant still drops out before localization in $k$.

For $s_0\le i\le\min(l,J)$ with $l>m_0$ use
\eqref{eq:longfree} in the frame at $\min(l,J)$.
The earlier $\lambda_i'$ is comparable to $U^2$
up to $m_0$ and to $g_i$ afterwards by the
comparison in either frame. The first moment
of the positive-order increments gives cost
$C U^2\sum_{a<i}d_i/d_a$ for restoring the
second argument at the opening, with the
ultraviolet correction of the same size.
When $l>J$ restrict the resulting extensions
to the final box inside the enlarged $J$ test.
For $i>J$ the ordinary
box bound $C v_i\le C_\eps g_i$ already suffices.
All the preceding restrictions can be made
with symmetry-related tests. In particular
one does not project an already localized
angular cutoff as though it were constant.

All terms of order at least two in the return
increments through $l$ together cost
$C_f\sum_{j<l}v_j^2 X_j$ in the unweighted
Wiener norm by \eqref{eq:uniformorder}.
At order one a higher marked ultraviolet
terminal has four fields. Its contraction costs
$C_f U d_j$ at completion $j$ by the integrated
line mass, summable over $j$. For one ordinary
quartic the two joining lines give
\eqref{eq:probebubble}. The other possibility
is a single joining line and a tadpole at
the quartic. The joining line carries the
external momentum, so it is in the last
bounded strip. If the tadpole closes later,
the last label is still in that strip.
These terms together cost $C_f v_l X_{l-1}$.
The same raw bound suffices for the finitely
many final links and the initial links cost
$O_f(1)$.

For the other links $Y_i^f$ transforms by
$B_2$ by \eqref{eq:physicalstep}. The line
product and the integration measure are
invariant, so we may insert the projection
in \eqref{eq:mixedonefree} by changing the
variable in the signed integral. Apply a common
final mask in $k$ supported inside the enlarged
tests before integrating over $q$. The resulting
kernel is independent of the choice of extensions,
and multiplication by this mask costs a bounded
factor in the restricted norm. The absolute
link mass per angle is bounded uniformly.
Cauchy--Schwarz in that angle bounds the
Wiener norm of the result by
$C_f\lambda_i R_i^f$, using the radial
estimate already proved. The gap between
$i$ and $j$ is bounded. Summing and taking
the running maximum, using \eqref{eq:sumpair}
and \eqref{eq:probegrad}, gives
\[
 X_l\le C_f R_l^f+C_f v_l X_l+
                       C_f\sum_{j<l}v_j^2 X_j .
\]
In this use of \eqref{eq:probegrad} the
derivatives of the final masks are bounded
in their own units. The equivalence of the
six moments with the corresponding positive
derivative norms is on the same localized bulk extension.
Its independent momentum is $k$ with partner $-k$.
Each pure spatial derivative multiplies the inverse
by the corresponding relative coordinate up to a phase.
For time a normalized frequency difference multiplies it
by a factor of modulus
$|\sin(\pi T\tau)|/(\pi T)\in[2|\tau|/\pi,|\tau|]$
on shortest representatives. The constant and the three
pure sixth powers already dominate the full weight in
\eqref{eq:variation} up to a fixed factor. For differences
of products use translated masks on the enlarged tests,
permitted since $T/d_h=\mathfrak e$. Absorb the middle term.
After division by $R_l^f$ the induction costs
at most $\prod_{j<l}(1+C_f v_j^2)\le C_f'$.
This proves \eqref{eq:probeW}. Since
$\max_{l\le h}R_l^f\le C U^{-3/2}$, a first
failure of $X_l\le U^{-3}$ is impossible for
sufficiently small $U$. The angular calculation
therefore holds on the whole prefix.
\end{proof}

\subsubsection{The signed comparison in the final boxes}

Return to the cold window, $f=f_{\mathrm{d}}$, the frame at
$J$ and the cut $h=h_{\mathrm{e}}$. We strengthen \eqref{eq:probesign} in a
different norm at the cost of a larger error.
A small $L^2$ error on angles alone would not
control the absolute sums of inserted kernels
in the following integrations.

\begin{corollary}\label{cor:probefinal}
On every ordinary box at $h$,
\begin{equation}\label{eq:probefinal}
   \bigl\|Y_h^f/(hg)-\alpha_f F_0\bigr\|_{d_h,6}
              \le C_f g .
\end{equation}
For every fixed degree base $C_0$ and sufficiently
small $U$, the ordered coefficients with $p\ge4$
satisfy
\begin{equation}\label{eq:probehigher}
 \sum_{\substack{p\ge4\\p\ {\mathrm{even}}}} C_0^p\,
 d_h^{1-e(p,1)}
  \bigl\|(\mathcal I_h^f)_p/(hg)\bigr\|_{d_h,1}^{\mathrm{sec}}
                       \le C_{f,C_0}g ,
\end{equation}
where the superscript denotes the sum of the
common array with one sector prescribed and
six moments as in \eqref{eq:uniformorder}.
\end{corollary}
\begin{proof}
For the higher degrees restrict an output of
\eqref{eq:uniformorder} at $j$ directly to $h$.
At one prescription the unrestricted refinement
in Estimate~\ref{est:sector} leaves exponent
$p/4-1$. For $p=4$ the final free sector lies in
a disk of radius $C\sqrt{d_h}$ by zero transfer,
adding $1/2$. Thus the gain is at least
$(d_h/d_j)^{p/12}$ for every even $p\ge4$.
There is no further choice of consumed slots on
this last restriction. For an initial higher
terminal use width one. The sum over $j<h$ costs
at most $\sum_{r\ge1}4^{-r/3}$.
Now $X_h/(hg)\le C_f$ by \eqref{eq:probeW} and
$hU^2\to t_*>0$. Since $4\le p\le2+2a$, summing
the degree weights costs at most $C_{C_0}^a$.
The order sum starts at $a=1$ with ratio
$C_{f,C_0}g$, proving \eqref{eq:probehigher}.

For the first assertion keep one fixed final
box and sum from $J$ to $h-1$. The entrance
$Y_J^f$ costs $O_f(U^{-1})$. At any of the
boundedly many boundary labels where the
opening precedes $J$ or the final strip is met,
the raw increment costs
$C_f g_j R_j^f=O_f(U^{-1})$. All orders at
least two together cost
\[
       C_f\sum_{J\le j<h} g_j^2 R_j^f
             \le C_f g^2/U^2=O_f(U^{-1})
\]
by \eqref{eq:lamgrow} with power three.
The higher ultraviolet terminal is summable
as in the preceding proof.

For an interior one-link contribution put
$H_j^{\mathrm{L}}(k,\theta)=\Gamma_j^0(k,K_\theta)
\sqrt{B_U(\theta)}$. Summing the openings
in \eqref{eq:probebubble} gives
\[
          -H_j^{\mathrm{L}}T_j y_j+
                      O_{\mathcal W,f}(g_j^2 R_j^f).
\]
Indeed at the ordinary end moving the internal
radius and changing the bounded opening lag
cost $C g_j^2$ by the ordinary positive moment
and increment bounds. At the marked end the
analogous costs are $C_f g_j R_j^f$ by
\eqref{eq:probegrad} and \eqref{eq:uniformorder}.
Multiply by the other end in each case.
The link mass is bounded, and $T_j-I$ here
costs less than any power of $U$. The ordinary
estimates following \eqref{eq:freeatJ} give
\[
     \|H_j^{\mathrm{L}}\|_{L^2_\theta(\mathcal W(k))}
                 \le C g_j,\qquad
     H_j^{\mathrm{L}}u=-g_j F+O_{\mathcal W}(g_j^2)
\]
where $F$ is the unsymmetrized extension from $J$.
Insert \eqref{eq:probemodel}. The bounded remainder
in $y_j$ costs at most $C_f g_j$ on this box, by
Cauchy--Schwarz in angle. The leading sum is
$F\alpha_f\sum_{J\le j<h}j g_j^2$. Including the
omitted boundary terms, the error is bounded by
\[
 C_f\biggl[U^{-1}
       +\sum_{J\le j<h}(g_j+jg_j^3)\biggr]\le C_f' U^{-1}
\]
since $\sum g_j=O(\log(2/U))$ on this interval
and $\sum j g_j^3\le C h g^2$.
By summation by parts using
$g_{j+1}-g_j=g_j^2+O(g_j^3)$ we obtain
\[
   \sum_{J\le j<h}j g_j^2
       =hg+O(Jg_J+\sum_{J<j\le h}g_j+h g^2)
       =hg+O(U^{-1}).
\]
The sign is positive since the attractive
matrix element has a minus sign and the
joining contributes a second minus sign.

The symmetrization from $F$ to $F_0$ costs
$O_{\mathcal W}((d_h+T)/d_J)$ on these boxes,
since $F$ is real at total zero and invariant under spatial
inversion by the symmetry of the vertex and the $B_2$ mode.
Compare the values at $\omega$ and $-\omega$ with that at
$\pi T$ on the same spatial test. For a fixed time displacement
$\tau$ the difference multiplier
$\e^{\ii(\omega-\pi T)\tau}-1$ times the last frequency
mask has variation in the inverse transform bounded by
$C d_h|\tau|$. Indeed before sampling, integrate its phase
derivative in $\tau$ and use the inverse $L^1$ norm
$C d_h$ of the mask times $\omega-\pi T$. Sampling periodizes
this bound, and the same proof applies to $-\omega$. Integrate
against the first moment in Proposition~\ref{prop:entryboxes}.
The spatial tests are nested in the enlarged $J$ boxes.
For the positive derivatives
of $F,F_0$ in final units use the corresponding
moment at $J$ multiplied by $(d_h/d_J)^q$.
For $Y_h^f$ use \eqref{eq:probegrad}, which
costs $C_f g R_h^f$ before normalization.
Combining these estimates and applying the final
masks once proves \eqref{eq:probefinal}, since
$U^{-1}/(hg)=O(g)$.
\end{proof}

\subsubsection{The response at fixed pair field}

Restore both pair arguments in the integral defining $p_\eta$
above \eqref{eq:Zpair}.
Write $\Delta^-$ for the direct field and $\Delta^+$
for the independent conjugate field in spacetime
units. For an insertion $A$ in the exponent at $h$
write
\[
 \mathcal J_M(A;\Delta)=\frac{1}{\mathcal V}
       \frac{\partial}{\partial s}
       \log\Biggl(\mathbb E_{c_h/D_{h-1}}\exp\biggl[
        -V_h^{\mathrm{r}}+s A+
        \sum_Q(\widehat\Delta_Q^+ b_Q+
                    \bar b_Q\widehat\Delta_Q^-)\biggr]\Biggr)\Biggr|_{s=0}.
\]
Thus $\widehat\Delta^+_Q$ uses the dual Fourier
convention. This quantity is linear in $A$.
The coefficient of degree $q$ in the pair
arguments is written as the spacetime average
of a translated kernel in $q$ slots, with Taylor
factorials included. Denote by $|\,\cdot\,|_{t,6}$
the sum over signs and variation of that kernel
with one of the $q$ slots fixed, weighted by
$(1+t\,\mathrm{diam})^6$. The average is outside
this norm. The displacement of the original
physical insertion is no longer measured.

\begin{theorem}\label{thm:signedmixed}
Under the inputs of this section, in bulk and on
every grid with $S_G=Mq_G\ge1$ at the same bulk
parameters,
\begin{equation}\label{eq:signedmixed}
   \frac{\chi_{P,b;M}(0)}{8h}=\alpha_f+O_f(g),
   \qquad
   |\alpha_f|\longrightarrow
      \sqrt{w_0}\,|\pairing{u_*,f_{\mathrm{d}}}_{\nu_0}|>0
                \quad (U\downarrow0).
\end{equation}
In the limit on the right $f_{\mathrm{d}}$ is restricted
to the free curve at the fixed $\mu$. Reversing
the sign of $u$ reverses both mixed coefficients.
The scalar insertion $J_{P,M}=8\mathcal J_M(\mathcal I_h^f;\Delta)$
has only odd degrees. Its linear term is exactly
$\chi_{P,b;M}(0)\langle\Delta^-\rangle_{\mathrm{av}}$,
where the brackets denote the spacetime mean.
For odd $q\ge3$,
\begin{equation}\label{eq:uniformhigh}
   |[J_{P,M}]_q|_{T,6}
                    \le C_f^{q+1}hg T^{1-q}.
\end{equation}
In fact, for every odd $q\ge1$, with the same
orientation of the form on both sides,
\begin{equation}\label{eq:mixedmesh}
  \frac{\|\delta_M [J_P]_q\|_{\mathrm{TV,anch}}}{8hg}
          \le C_f^{q+1} T^{1-q}(MT)^{-6}.
\end{equation}
Here the bulk relative kernel is periodized before
subtraction, and the variation has no moment weight.
For $q=1$ the numerator is
$|\chi_{P,b;M}(0)-\chi_{P,b;\infty}(0)|$.
On finite grids the series represents the insertion on
$\max_\pm\|\Delta^\pm\|_\infty\le c_f T$ for
a sufficiently small fixed $c_f>0$. In bulk the
statements concern the anchored kernels and
their scalar evaluation on constant fields.
No spatial mean of an arbitrary bounded field
in infinite volume is assumed.
\end{theorem}

\begin{proof}
\emph{The same subtraction in bulk and on the grid.}
Keep the bulk parameters $h,g,\alpha_f$ and the same
orientation of the form. Put
\[
 A_0=\sqrt{\mathcal V}b_0,\qquad
 \mathcal E_{h,M}=\mathcal I_{h,M}^f/(hg)-\alpha_f A_0,
 \qquad
 \frac{J_{P,M}}{8hg}
   =\alpha_f\mathcal J_M(A_0;\Delta)
            +\mathcal J_M(\mathcal E_{h,M};\Delta).
\]
Here $M=\infty$ denotes the corresponding identities of
relative kernels. The last equality is linearity in the
insertion. Neither the cut nor the subtracted interaction
is differentiated. In bulk write $\mathcal E_h=\mathcal E_{h,\infty}$.
Its two-slot part costs $C_f g$ by \eqref{eq:probefinal}
since $\zeta(0)=1$ and $F_0$ is real. Its higher parts
satisfy \eqref{eq:probehigher}. Charge excludes a scalar.

The insertion $A_0$ differentiates the logarithm per unit
spacetime volume in a constant shift of $\Delta^+$.
Its linear response to the direct field is therefore
$\Pi_M(0)=g^{-1}-r_M$, with $r_\infty=r$. This follows
from the quadratic $u^+\Pi_M u^-$ of $\log(p_0)$ above
\eqref{eq:Zpair}. There is no bare Gaussian cost in this
logarithm. In degree $q$ integrate the shifted slot of
the scalar of degree $q+1$ with one of the other slots
fixed. This cannot increase the diameter and commutes with
spatial periodization. The $q+1$ choices fit an
exponential in $q$. Hence for $q\ge3$ the bulk bound
is $C^{q+1}T^{1-q}$ by Estimate~\ref{est:sector}.
For all odd $q\ge1$ the grid error in anchored variation
is at most $C^{q+1}T^{1-q}(MT)^{-6}$ by
Proposition~\ref{prop:lift}.

As a check, take just the two-slot vertex with
coefficient $Z(k)$ in the order of $L_f$ and
freeze the actual ordinary lines. With no
other interactions the linear multiplier through
$i$ is exactly
\[
 \int Z(k) F_0(k)
      \biggl|\sum_{h\le a<i}s_a(k)\biggr|^2\dd k .
\]
On a grid the integral is $\mathcal V^{-1}\sum_k$.
The spin order permits one nested contraction,
and $s_a(-k)=\overline{s_a(k)}$. Two steps add
$|s_h|^2+2\Re(s_h\bar s_{h+1})+|s_{h+1}|^2$
inside this integral. The mixed products come
from the still open insertion after the first
step. Replacing the sum of lines by disjoint
shell bubbles would lose them. For the interacting
calculation the same contacts follow from the
logarithmic rule after \eqref{eq:mixedphysical}.

\emph{One special letter in the ordered sum.}
Use the ordinary lines of Lemma~\ref{lem:buildline}
as in Proposition~\ref{prop:pairgain}, with only the unmarked
quadratic absorbed. The entry line is $c_h/D_{h-1}$,
the lines removed are $s_j$ and the remaining
covariance vanishes at $n_{\mathrm{end}}$. The scalar vacuum
is unchanged. For the moment divide the special
letter by $g$. We prove an increment bound
$C_f^{q+1}d_j^{1-q}$ with $q$ other marks at
last label $j$. For clarity we give the count
including a higher terminal at entry.

Cut the maximal proper two-slot returns with
one letter, ordinary or special, using their
whole coefficients at their next opening.
The ordinary returns are bounded by
Estimate~\ref{est:sector}. A special return can contain
no ordinary mark. For the special branch keep
one prescribed sector. Across a joining tree with
one prescription the parity rule used in
\eqref{eq:uniformorder} puts exactly one at each
child. At a scalar root choose a determinant
pair and prescribe one end, summing its sector
for $C d_j^{-1/2}$. Such a pair exists since
each child has at least two slots. If $s$ counts
all letters including the special one, use the
same identity of exponents as before with $-s$
in place of $-1$. Thus the open exponent is
$e(p,1)-s$, and the scalar exponent is
$2-s=1-q$. The marked argument fixed at zero
transfer has no coordinate. In position space
the special terminal still has a translation
sum. Root the joining tree at a remaining
field slot for a scalar, or at a surviving
slot for an open term. The integrated row
bound for each tree line removes one origin
and costs $C/d_j$. Use the ordinary six
moments on these lines and the corresponding
diameter weights at all children. This gives
the stated norm even when an intervening
subtree has no remaining field argument.
The only free translation at a scalar is
removed by $1/\mathcal V$.

For an open marked jump use the unrestricted
exponent $s-2+p/4$ of Estimate~\ref{est:sector}.
At $s=1$, $p=2,4$ the final unprescribed
sector is confined as in \eqref{eq:uniformorder}
since the ordinary transfer is at most
$C d_h\ll\sqrt T$ and the special one is zero.
Except for the two-slot returns the exponent
is at least $p/12$. The unmarked jumps and
ordinary terminals retain their original
bounds. A special terminal of degree $p_0\ge4$
at $h$ adds at most $p_0$ terminal slots to
$4a+2s$ at ordinary effective order $a$.
The number of branchings is at most $a+s-1$,
and each active unary node uses at least two
slots. The ordered compositions, deletion code
and unused-slot sum in Estimate~\ref{est:sector}
therefore cost $C^{a+s+p_0}$, retaining a
positive jump exponent at each nonreturn.
The first jump from $h$ to the first actual
use at $l$ of a higher special terminal retains
at least $(d_l/d_h)^{p_0/24}$ after paying
the unused slots. This factor also equals one
for immediate use. Take $C_0$ in
\eqref{eq:probehigher} larger than the fixed
degree costs. The sum over $p_0$ is then bounded
after division by $g$. No combinatorial factor
in the number of pair arguments is needed
beyond an exponential, by Taylor symmetrization
and the single distinguished letter.

In detail, if $X_i'$ is the running two-slot
bound for the divided special letter, the
nonidentity returns from a previous two-slot
coefficient cost $C g X_j'$ at completion $j$.
They require at least one ordinary vertex.
Those beginning with a higher special terminal
and at least one ordinary vertex cost $C_f g$
at fixed completion by the same count. At
ordinary order zero a higher terminal can
return by contracting its own slots. Sum over
its first use with the preceding first jump
and over all subsequent gaps with the positive
internal exponents. This bounds the sum over
\emph{all} such completion labels by $C_f$.
There is no sum over a production label for
a two-slot identity carry. Consequently
\[
    X_i'\le C_f+C_f g\sum_{h\le j<i}(1+X_j')
           \le C_f'\exp(C_f' g(i-h)).
\]
The last bound is uniform through $n_{\mathrm{end}}$.
At a scalar root fix $j$ and sum ordinary
orders with ratio $Cg$, using these returns.
This proves the claimed increment estimate.
Restoring the factor $g$ and summing the
increments gives
\begin{equation}\label{eq:probedifference}
 |[\mathcal J_\infty(\mathcal E_h;\Delta)]_q|_{T,6}
 \le
 \begin{cases}
     C_f g(n_{\mathrm{end}}-h)&q=1,\\
     C_f^{q+1} g T^{1-q}&q\ge3 .
 \end{cases}
\end{equation}
Only odd $q$ occur by charge. The weights can
be weakened to thermal units up to fixed
constants since the last width is comparable
to $T$. Write $R_{\mathrm{mix}}$ for the coefficient
of $z$ in $\mathcal J_\infty(\mathcal E_h;\Delta)$
at constant $\Delta^-=z$, $\Delta^+=0$.
Linearity in the insertion and $\Pi_{n_{\mathrm{end}}}(0)=g^{-1}-r$
give the exact bulk identity
\[
 \frac{\chi_{P,b;\infty}(0)}{8hg}
       =\alpha_f(g^{-1}-r)+R_{\mathrm{mix}},\qquad
 |R_{\mathrm{mix}}|\le C_f g(n_{\mathrm{end}}-h).
\]
For $q\ge3$ the bound for $A_0$ and
\eqref{eq:probedifference} give \eqref{eq:uniformhigh}
after restoring $8hg$.

\emph{The physical insertion on the grid at the cut.}
Set $S=MT$ and $e_i=(Md_i)^{-6}$. Since
$S\ge T/q_G\asymp T^{-1/2}$ for $S_G\ge1$, the lift
of Proposition~\ref{prop:lift} applies on every shell.
For $p$ live slots let $|D|_{p,i}^{(r)}$ denote the
one-prescription sum in \eqref{eq:uniformorder} on the
common tests at $i$, with $r=0$ or $6$ moments in
$d_i$ units. For each fixed $C_0$ we claim
\begin{equation}\label{eq:cutprobegrid}
 \sum_{\substack{p\ge2\\p\ {\mathrm{even}}}} C_0^p d_h^{1-e(p,1)}
  |\delta_M(\mathcal E_h)_p|_{p,h}^{(0)}
                 \le C_{f,C_0}g e_h .
\end{equation}
The difference is between the grid kernel and the
periodized bulk kernel. The $A_0$ term agrees exactly
on restriction, including its normalization. We can
therefore compare $\mathcal I_i^f/(hg)$ up to $h$.

By \eqref{eq:probeW} the six moments of the bulk return
to two arguments are bounded uniformly. Indeed,
$\max_{i\le h}R_i^f\le Cg/U^2$ and $hU^2\to t_*>0$.
Let $E_i$ bound their unweighted differences through $i$.
The bare insertion agrees. At the ultraviolet exit
a connected correction of order $a\ge1$ costs at most
$C_f(CU)^a M^{-6}/(hg)$ in the difference. Indeed add
the bounded separation of the two physical slots to
the terminal diameters in Proposition~\ref{prop:lift}.
The original anchor is integrated relative to a
surviving slot. On short lifts the ordered jump at
equal time agrees.

At completion $j<h$ use $v=Cg$ in \eqref{eq:uniformorder}.
First lift a tree with restricted bulk inputs. Its long
paths and nonzero chord images cost a factor $C^{a+1}e_j$
in the order bound, using the bulk moments once.
Then telescope changes of the numerical inputs on the
grid in unweighted variation. A line or current quartic
changes by $O(g e_j)$ relative to its allowance, by
Proposition~\ref{prop:lift}. A stopped physical return
costs $E_j$ in the difference and occurs at most once.
Thus for $p$ live slots the error at ordinary order
$a$ is bounded by
\[
 C_f(Cg)^a d_j^{e(p,1)-1}(e_j+E_j),\qquad
       a\ge1,\quad p\le2+2a .
\]
This includes a source first appearing in a higher
ultraviolet terminal. The unchanged two-slot coefficient
is restricted directly to the final test. Summing its
increments gives
\[
 E_i\le C_f U M^{-6}/(hg)+C_f g\sum_{j<i}(e_j+E_j)
                    \le C_f' g e_i .
\]
For the last inequality insert $E_j\le A g e_j$ and
use $\sum_{j<i}e_j\le e_i/(4^6-1)$. Choose $A$ large
first and then $g$ small, using $hg\to\infty$.
For $p\ge4$ the final restriction to $h$ preserves
the factor $(d_h/d_j)^{p/12}$ after scaling by
$d_h^{1-e(p,1)}$, as in Corollary~\ref{cor:probefinal}.
The degree sum costs at most a fixed exponential in
$a$ and the sum over $j$ costs $O(e_h)$. This proves
\eqref{eq:cutprobegrid}, including the initial higher
terms at width one.

The diameter on the torus is at most $C(M+\beta)$
regardless of $p$. Restoring the sixth moment in
\eqref{eq:cutprobegrid} costs at most
$(1+C d_h(M+\beta))^6\le C'/e_h$. Adding these
difference extensions to the periodized bulk ones
therefore gives the same $O_{f,C_0}(g)$ bound for
the grid insertion $\mathcal E_{h,M}$ with six moments.
This step uses the cancellation against $A_0$ before
taking the bulk norm.

\emph{Propagation of the difference from the cut.}
Use the preceding special-letter calculation with
$\mathcal E_{h,M}$, keeping its factor $g$. Its two-slot
returns cost $C_f g$ on both domains since $g(n_{\mathrm{end}}-h)=O(1)$.
Continue $E_i$ with the unweighted differences of these
returns. At $h$ the difference is unchanged by subtracting
$\alpha_f A_0$. At completion $j\ge h$ the lift costs
$C_f g e_j$ after the order sum.
In fact the total minor size is at most
$2a+s+p_0/2$ with a special terminal of degree $p_0$.
The polynomial from \eqref{eq:minorsegment} fits the
same exponential degree and order reserves, taking
$C_0$ sufficiently large in \eqref{eq:cutprobegrid}.
The lift uses the sixth moments of the bulk inputs.
On the grid the ordinary lines and terminals have
these moments by the restoration following
Proposition~\ref{prop:lift}.
A numerical change of a higher special terminal costs
$C_{f,C_0}g e_h$ in its summed norm, even when it returns
by contracting its own slots without an ordinary vertex.
An ordinary replacement costs at most $C e_j$ relative
to its allowance and leaves the special factor $g$.
A changed two-slot special return costs $E_j$ and can
feed another such return only through an ordinary
vertex. Thus the same induction continues,
\[
 E_i\le C_f g e_h+C_f g\sum_{h\le j<i}(e_j+E_j)
            \le C_f' g e_i,\qquad h\le i\le n_{\mathrm{end}} .
\]

For a scalar increment fix one of the $q$ ordinary
slots. Project the remaining $q-1$ relative positions
modulo $M$ after lifting the tree. A nonzero chord
image changes an entry of a minor and leaves this
projection unchanged. Thus the comparison holds
against any test of those positions bounded by one,
also for coincident slots. The ordinary pair returns
have error $O(g e_j)$ by Proposition~\ref{prop:lift}.
At the scalar root the special return may occur at
ordinary order zero. Use $E_j\le C_f' g e_j$ there
without a further $g$. With scalar exponent $1-q$
we obtain
\begin{equation}\label{eq:residualmesh}
 \big\|\delta_M[\mathcal J(\mathcal E_h;\Delta)]_q
         \big\|_{\mathrm{TV,anch}}
 \le C_f^{q+1}g\sum_{h\le j<n_{\mathrm{end}}}d_j^{1-q}e_j
 \le (C_f')^{q+1}g T^{1-q} S^{-6}.
\end{equation}
The ratio towards earlier labels is $4^{-q-5}$,
including at $q=1$. The order sum has ratio $C_f g$
independent of $q$ since the slot choices cost at
most an exponential in $a+s+p_0$. Thus the threshold
on $U$ is common to all degrees.

Adding back $\alpha_f\mathcal J(A_0;\Delta)$ proves
\eqref{eq:mixedmesh}. For $q\ge3$ restore the moments
at thermal width using $(1+CT(M+\beta))^6\le C'S^6$
and add the periodized bulk bound. This proves
\eqref{eq:uniformhigh}. For $q=1$ there is no relative
slot. Write $R_{{\mathrm{mix}},M}$ for the grid analogue
of $R_{\mathrm{mix}}$. In the physical units of
\eqref{eq:mixedphysical} we obtain
\begin{equation}\label{eq:alphagrid}
 \begin{split}
 \alpha_M:=\frac{\chi_{P,b;M}(0)}{8h}
        &=\alpha_f(1-gr_M)+gR_{{\mathrm{mix}},M},\\
 |R_{{\mathrm{mix}},M}-R_{\mathrm{mix}}|&\le C_f g S^{-6}.
 \end{split}
\end{equation}
In particular the change of the leading term is
$-g\alpha_f(r_M-r)$ and the remaining grid error is
at most $C_f g^2 S^{-6}$. Since $|r_M-r|\le CS^{-6}$,
$r$ is bounded and $g(n_{\mathrm{end}}-h)=O(1)$, this proves the
first assertion of \eqref{eq:signedmixed} with the
original bulk parameters.

At finite volume the scalar series of
Estimate~\ref{est:sector} converges in absolute
variation on the small ball. Its exponential agrees
coefficientwise with the normalized unmarked
polynomial, hence throughout that ball by restriction
to rays. This proves nonvanishing there. The insertion
series agrees with the logarithmic derivative near
zero by normalized Wick multiplication and throughout
the ball by the same continuation.

\emph{The limiting sign and overlap.}
The weight and curve
differ from $w_0$ and the free curve by $O(U)$
by the density formula and \eqref{eq:movedrift}.
The distance of the two rank-one projections
is $O(U)$. Indeed \eqref{eq:xm}
gives this error on the operator divided by $U^2$
at $m_0$. Project its eigenvector equation onto
the orthogonal complement of the limiting lowest
mode and divide by the fixed gap less this error.
Transport to $J$ costs $\mathfrak e$ by
Corollary~\ref{cor:signedframe}.
This gives the limit in \eqref{eq:signedmixed}.
Its squared overlap divided by $w_0\|f_{\mathrm{d}}\|^2_{\nu_0}$
is greater than $1-10^{-5}(\mu/0.3)^4$ by
Corollary~\ref{cor:overlap}. This numerical inequality concerns
the limiting mode. At fixed small $U$ retain the $O(U)$
error on the projection.
\end{proof}

\clearpage

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Part III — From the pair field to the angular measure}
{\centering\Large\bfseries Part III — From the pair field to the angular measure\par}
\medskip

\section{Radial and angular variables}\label{loc:9}\label{sec:radial}

Consider first a field of constant modulus and slowly varying
argument. The local polynomial of Section~\ref{loc:7.8} is insensitive to the
argument, whereas the kinetic energy couples the arguments at
neighbouring sites. Thus a change of modulus and a change of
argument should have quite different costs. There is a difficulty
with making this observation a starting point for the integration.
The variance of the field at a point grows with the ultraviolet
cutoff in the rescaled coordinates. Even the location of the
minimum of the polynomial without Wick ordering depends on it.

We shall use the argument of a \emph{local average}. We integrate
both the modulus of this average and all the fluctuations of zero
average, keeping the arguments fixed. Before integrating, let us
determine the scale on which to take the average.

The conditional covariance will also tell us how far changing
one average affects the field. This question enters twice. It
determines the separation we need between two exceptional regions
in Section~\ref{loc:10} and the spatial decay of the angular
interaction in Section~\ref{loc:11}.

\needspace{7\baselineskip}

\subsection{The low-temperature regime}\label{loc:9.1}

Fix $m$ in a compact interval with sufficiently large lower endpoint
and set
\[
             a=-m+\frac{\log(m)}{2\pi}.
\]
Take $U$ small for this interval and use the bulk solution of
Theorem~\ref{thm:temps}. We shall see that $m$ measures, to leading
order, the square of the modulus of the local average. In particular
the small parameter for the angular integration will come from a
large value of $m$. Lowering $U$ at fixed $m$ serves a different
purpose. It makes the electronic errors small at this choice of
temperature.

\needspace{7\baselineskip}

\subsection{The radial minimum}\label{loc:9.2}

For a proper complex Gaussian variable of variance $D$ the two
subtractions in degrees two and four are
\[
 {:}|z|^2{:}_D=|z|^2-D,\qquad
 {:}|z|^4{:}_D=|z|^4-4D|z|^2+2D^2 .
\]
Indeed there are four choices of a single contraction and two
complete pairings. Consequently, with $u=u_M$ as in
\eqref{eq:radialshift} and $D_u=D_L(u)$,
\begin{align*}
 c_2|z|^2+\lambda_4|z|^4
 &=\lambda_4{:}(|z|^2-u)^2{:}_{D_u}-c_{\mathrm{vac}},\\
 c_{\mathrm{vac}}&=\lambda_4(u^2+2uD_u+2D_u^2).
\end{align*}
The defining equation is $c_2+2\lambda_4(u+2D_u)=0$.
It is the deterministic square inside the Wick ordering which has
its minimum at $|z|=\sqrt u$.

\begin{proposition}\label{prop:origin}
Uniformly on the chosen interval,
\[
 u_M=m-\frac{2J_\tau}{1-(2\pi m)^{-1}}\frac{\Lambda^2}{K_f^2}
                      +O_m(PT^{1/4}),\qquad
 |u_M-u_\infty|\le C_m T S_G^{-6}\e^{-M^{1/4}/Q_T}.
\]
Here $u_\infty$ solves the same equation with the plane coefficients.
\end{proposition}
\begin{proof}
The first estimate follows from \eqref{eq:filter} and the variance
difference preceding \eqref{eq:radialshift}. The derivative of the
left hand side with respect to $u$ is
$1-1/(2\pi u)+o(1)$ in this neighbourhood. The common lower bound
on it and the image estimate \eqref{eq:radialimages} in
Appendix~\ref{loc:D.2} give the second assertion. The displacement
due to the filter persists on the plane.
\end{proof}

\needspace{7\baselineskip}

\subsection{The partition into cells}\label{loc:9.3}

We have found the centre of a Wick polynomial. We must still
choose the variable whose modulus will be compared with this
centre. The choice of the cell size will allow us to use the
kinetic energy on the complement of the cell averages.

\begin{lemma}\label{lem:cells}
Fix a small $d>0$. There is an odd $n$, independent of $M$, such
that $b_{\mathrm{cell}}=nq_G=d/\sqrt m+O(q_G)$. For every sufficiently
large integer $M$ there is a periodic partition with $B^2$ cells,
$B=\lfloor M/n\rfloor$, of widths $n$ and $n+1$ in each direction.
\end{lemma}
\begin{proof}
Round $d/(q_G\sqrt m)$ to the nearest odd integer. Write
$r_0=M-nB$ and put $b_i=ni+\lfloor ir_0/B\rfloor$. For $B>n$
the increments of the floor are zero or one and sum to $r_0$.
Moreover $b_{i+B}=b_i+M$. Take products of the intervals
$[b_i,b_{i+1})$ in the two coordinates.
\end{proof}

We give the calculation for equal cells first. The same change
of variables works on rectangles. The estimates for the changes
along the $r_0$ exceptional rows and columns are proved in
Section~\ref{loc:15.4}. Keep $S_G\ge1$ and take $B$ larger than
all the fixed neighbourhoods used below. In particular take
$B\gg R_0=F^{4/5}$. All integer radii, including those of order
$\log(2+m)$, are chosen for the whole interval $m/2\le u\le2m$
before varying $M$.

\needspace{7\baselineskip}

\subsection{Local averages of the pair field}\label{loc:9.4}

Throughout this construction $\phi$ denotes the field
\emph{before} filtering. Thus $Z_I(\tau_f\phi)$ will denote
the restored high integral in \eqref{eq:staticZ}. When $\eps$
denotes a length in thermal units we mean $\varepsilon_G$.

Measure distances in units of $b_{\mathrm{cell}}$, so that the
lattice spacing is $h=1/n$. Use the scalar product with measure
$h^2$ on the fine lattice and counting measure on the cell lattice.
Write $Q_i\phi$ for the average in cell $i$ with a nonnegative
density $\eta_i$ of integral one. Use the same smooth even profile
in both coordinates, constant except in a boundary strip of
width $\rho$, vanishing in an interior neighbourhood of the
boundary and bounded by $1+C\rho$ after normalization in each
coordinate. Denote the map of averages by $Q$. The decomposition
we shall use is illustrated in Figure~\ref{fig:averages}. Set
$\mathcal N=\ker Q$, $S=QQ^*$, $N=B^2$ and $d_u=b_{\mathrm{cell}}\sqrt u$.
In these units the precision in \eqref{eq:staticZ} is
\begin{align*}
 P_0&=M_0 I+c_\nabla B_\alpha,\qquad
 B_\alpha=\lambda_h+\alpha\lambda_h^2,\qquad
 \lambda_h=\nabla_h^*\nabla_h,\\
 M_0&=\frac{b_{\mathrm{cell}}^2\Lambda^2}{\Lambda^2-1},
 \qquad c_\nabla=\frac{\Lambda^2+1}{\Lambda^2-1},
 \qquad\alpha=\frac1{b_{\mathrm{cell}}^2(\Lambda^2+1)} .
\end{align*}
This follows on putting $\sigma=\lambda_h/b_{\mathrm{cell}}^2$
in \eqref{eq:low} and changing the area element.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/08-averages.pdf}
 \caption{A one-dimensional illustration of the splitting at fixed
averages. The last curve is odd about each cell centre and has
zero average for every even cell weight. The middle curve is a
possible extension. The kinetic minimizer is specified below.}\label{fig:averages}
\end{figure}

\needspace{7\baselineskip}

\subsection{The conditional Gaussian measure}\label{loc:9.5}

Prescribing $Q\phi=w$ leaves the affine space $\phi_0+\mathcal N$,
where $\phi_0$ is any one extension of $w$. We choose the extension
orthogonal to $\mathcal N$ in the kinetic form. The mass $M_0$ will
remain in the integrand. This permits a constant extension of
constant data without paying any kinetic energy.

\begin{lemma}\label{lem:means}
Put $C_z=QP_0^{-1}Q^*$ and $P=P_0^{-1}Q^* C_z^{-1}$.
Conditionally on $Q\phi=z$ the mean is $Pz$ and the covariance
is $P_0^{-1}-PC_zP^*$. For the kinetic energy alone let $E_\alpha z$
be the minimizer at the same averages, $K_\alpha=E_\alpha^*B_\alpha
E_\alpha$ and $B'=(c_\nabla B_\alpha)_{\mathcal N}$, where the
subscript denotes compression. Then $B'>0$ and the only null
vectors of $K_\alpha$ are the constants.
\end{lemma}
\begin{proof}
$S$ is diagonal and strictly positive by disjointness. Hence
$C_z>0$, $QP=I$ and $P_0Pz$ is orthogonal to $\mathcal N$.
Completing the square gives independent variables $z$ and
$\phi-Pz$. Subtracting the covariance of $Pz$ gives the formula,
including on tests annihilating the range of $P$. The only
zero-energy fields are constants, of which just zero belongs to
$\mathcal N$. This proves both the existence of the kinetic
minimizer and the assertion about its null space.
\end{proof}

\needspace{7\baselineskip}

\subsection{Radial and angular coordinates}\label{loc:9.6}

For a single complex variable, Lebesgue measure divided by
$\pi$ becomes $2r\,\dd r\,\dd\theta/(2\pi)$. For the averages
there is also a Jacobian from $Q$. We compute it now, since it
will enter the differentiated integral.

Write $\mathfrak E(v)=c_\nabla\langle v,B_\alpha v\rangle$
for the kinetic energy.

\begin{proposition}\label{prop:vacuum}
For any integrable $W$, with $\xi$ a normalized proper complex
Gaussian on $\mathcal N$ of covariance $(B')^{-1}$,
\begin{equation}\label{eq:massfree}
 \mathbb E_{P_0^{-1}}W=
 \frac{\det P_0}{\det S\,\det_{\mathcal N} B'}
 \int \prod_i\frac{\dd^2z_i}{\pi}\,
 \e^{-\mathfrak E(E_\alpha z)}
 \mathbb E_\xi\!\Bigl[\e^{-M_0\|E_\alpha z+\xi\|_2^2}
                         W(E_\alpha z+\xi)\Bigr].
\end{equation}
\end{proposition}
\begin{proof}
In orthonormal coordinates on $\mathcal N^\perp$ given by
$Q^*S^{-1/2}$ the map to the averages has matrix $S^{1/2}$.
For complex coordinates the real Jacobian of its inverse is
$(\det S)^{-1}$. Translate the fibre by $E_\alpha z$. The cross
term of the kinetic form vanishes by stationarity. Integration
of the remaining kinetic Gaussian supplies $(\det_{\mathcal N}
B')^{-1}$, leaving the full mass inside the expectation.
\end{proof}

Write $z_i=(\sqrt u+x_i)n_i$ with $n_i=\e^{\ii\theta_i}$. Then
\[
 \frac{\dd^2z_i}{\pi}=2\sqrt u\,\one_{\{x_i>-\sqrt u\}}
 (1+x_i/\sqrt u)\dd x_i\,\frac{\dd\theta_i}{2\pi}.
\]
No condition is imposed on the common angle. For fixed directions
we shall compare the energy with that at $x=0$. On a bond with
increment $w$ the exact identity
\[
 |z_i-z_j|^2=(x_i-x_j)^2+
         2(\sqrt u+x_i)(\sqrt u+x_j)(1-\cos w)
\]
explains a possible loss. If one radius is close to zero we
cannot use the second term to bound an angular difference.

Let $G$ be a smooth even $2\pi$-periodic cutoff between zero
and one, equal to one for $|w|\le5\omega_0/4$ and to zero for
$|w|\ge7\omega_0/4$ in the principal interval. Expand
\[
  1=\prod_b\bigl(G(w_b)+(1-G(w_b))\bigr).
\]
Call a bond bad when its second factor is selected. This is
\eqref{eq:bondtests} at zero connection. In particular the
list of bad bonds is a summation variable in the transition
region of $G$. Write $\mathcal B_{\mathrm{ang}}$ for this list,
$S_b$ for
their endpoints and $\Omega_0=S_b^c$. On the good bonds
$|w|\le2\omega_0$ and on the bad ones $|w|\ge\omega_0$, using
principal arguments. We keep the form $\mathcal A_{\Omega_0}$
of \eqref{eq:boxes} on the surviving sites. Proposition~\ref{prop:outer}
shows how to pay $cu\omega_0^2$ for each bad bond. Either
the two moduli stay large or a displacement of a modulus is paid
for by the local square and the gradient within its cell. One
must make this comparison on boxes since some entries of the
averaged kinetic form can have either sign.

\needspace{7\baselineskip}

\subsection{The radial covariance}\label{loc:9.7}\label{app:d4}

The real quadratic term of the deterministic square at $\sqrt u$
is $4\lambda_4d_u^2\|v\|_2^2$ on a real increment $v$. Define
\[
 D_{\mathrm{rad}}=c_\nabla B_\alpha+4\lambda_4d_u^2 I,\qquad
 K_2=(QD_{\mathrm{rad}}^{-1}Q^*)^{-1},\qquad P_x=2K_2 .
\]
Minimization at $Qv=x$ gives $v_x=D_{\mathrm{rad}}^{-1}Q^*K_2x$.
If $\mathfrak E_i$ denotes a nonnegative allocation of the kinetic
squares to their cells, then
\[
 k_i(x)=2\mathfrak E_i(v_x)+8\lambda_4d_u^2\int_{C_i}|v_x|^2,
 \qquad \sum_i k_i(x)=\langle x,P_xx\rangle.
\]
Thus $cd_u^2 I\le P_x\le CI$. The lower bound follows from
$|x_i|^2\le\|\eta_i\|_\infty\int_{C_i}|v_x|^2$. For the upper
bound test the minimum on translates of a smooth interior bump
of average one, with bounded first and second differences.
We use the real Gaussian of covariance $P_x^{-1}$, restoring
$\exp(\sum_i k_i/2)$ and the polar factors in its integrand.

The extension of one average may affect the mean in every
other cell. We need decay for arbitrary tests and, later, square
summability after normalizing the restrictions by their own
covariances. Let $\Phi_c x$ be the sum of the interior bumps
just used, with coefficients $x_i$ and with each bump of
average one in its cell. Thus $Q\Phi_c=I$. Put
$P_c=I-\Phi_c Q$ and
\[
 \mathcal L_\alpha=P_c^* B_\alpha P_c+Q^*Q,\qquad
 \|v\|_\alpha^2=\|v\|_2^2+\|\nabla_h v\|_2^2+
                                      \alpha\|\lambda_h v\|_2^2 .
\]
Assume $0\le\alpha\le1$ and $0<d_u\le1$ on a fixed compact
positive interval.

\begin{lemma}\label{lem:localGaussian}
Set $G_\alpha=P_c\mathcal L_\alpha^{-1}P_c^*$. Then
$E_\alpha=\Phi_c-G_\alpha B_\alpha\Phi_c$. In the ambient
space the complex conditional covariance in
\eqref{eq:massfree} is $G_\alpha/c_\nabla$ and each real
component has covariance $G_\alpha/(2c_\nabla)$.
Columns of $E_\alpha$ have exponential decay in local
$\|\cdot\|_\alpha$ norm and $K_\alpha$ has exponential
entry decay, uniformly in the mesh and regulator. There
are constants $C_{d_u},c>0$ such that
\[
 |(P_x^{-1})_{ij}|+|(P_x)_{ij}|\le
 C_{d_u}\e^{-c d_u\dist(i,j)},\qquad
 k_i(x)\le C_{d_u}\sum_j \e^{-c d_u\dist(i,j)}x_j^2 .
\]
\end{lemma}
\begin{proof}
The cell Poincar\'e inequality follows by removing the
uniform mean and using the first nonzero free cosine
eigenvalue, bounded below in cell units. If $Qv=0$ the
removed mean is bounded by the norm of the fluctuation
times $\|\eta_i\|_2$. Thus $\mathcal L_\alpha$ is uniformly
coercive in the displayed norm by writing
$v=P_c v+\Phi_c Qv$. Its upper form bound follows from the
bump estimates. For $r\in\mathcal N$, $P_c r=r$, so for
any source $s$,
$\pairing{r,B_\alpha G_\alpha s}=\pairing{r,s}$ by the definition
of $\mathcal L_\alpha$. This proves the covariance formula
on the constrained space and the minimizing identity.

Choose a smoothed distance $f_0$ to a specified cell,
differing from the distance by $O(1)$ with bounded first
and second differences, by convolution on the continuous
torus at unit scale before sampling. Write $W=\exp(t f_0)$
and $W_c$ for its value at cell centres. On each cell the
relative weight $W/W_c-1$ and its first two differences
are $O(|t|)$ for $|t|\le1$. Consequently
$W\Phi_c W_c^{-1}-\Phi_c$ costs $C|t|$ from cell norm
to energy norm and $W_c Q W^{-1}-Q$ costs $C|t|$ from
site norm to cell norm, also with the signs reversed.
In the gradient product rule the additional norm is at
most $C|t|\|v\|_2$. In the Laplacian,
\[
 \|(W^{\mp1}\lambda_h W^{\pm1}-\lambda_h)v\|_2
 \le C|t|(\|\nabla_h v\|_2+\|v\|_2).
\]
Indeed subtract $v$ at the central site in each translated
factor. The two remaining weight differences in one
coordinate combine into a second difference. These estimates
give a form perturbation $C|t|$ of $\mathcal L_\alpha$
between energy space and its dual. Invert by a Neumann
series at sufficiently small fixed $|t|$ and apply the
same bounds to $G_\alpha,E_\alpha,K_\alpha$. This gives the
first two decay estimates, since the weight at the source
is bounded and both signs of $t$ are available.

For $D_{\mathrm{rad}}$ replace $\|v\|_2^2$ in the norm by
$d_u^2\|v\|_2^2$. The same product estimates give a small
relative perturbation for $|t|\le c d_u$. This proves decay
of $QD_{\mathrm{rad}}^{-1}Q^*/2$. To treat the minimizing extension
without losing the rate, use
$P_c^* D_{\mathrm{rad}}P_c+Q^*Q$ in place of
$\mathcal L_\alpha$. The original uniform coercivity still
holds, with the added mass bounded above. Hence its constrained
inverse gives the same column decay for $v_x$ as for
$E_\alpha x$. Applying the argument to the minimized
quadratic gives the precision bound. Finally take a weighted
Cauchy--Schwarz sum of the columns in one local energy norm,
with a reduced rate. This bounds $k_i$ as stated.
\end{proof}

The kinetic minimizer satisfies the two-sided bound
\[
 c\sum_{i\sim j}|z_i-z_j|^2\le\mathfrak E(E_\alpha z)
                  \le C\sum_{i\sim j}|z_i-z_j|^2 .
\]
For the lower bound write $z_i-z_j$ as the average of the
difference between a field and its translate by one cell.
Telescope along the translation and use Jensen's inequality
with the bounded density $\eta_i$. Each fine difference in
one direction occurs in at most $1/h$ translated sums of
length $1/h$, cancelling the factor $h^2$ of the area element.
For the upper bound $K_\alpha\one=0$ allows us to write the
form in squared differences. A shortest path of length $s$
costs $s$ by Schwarz and passes through an edge for at most
$s$ translates. Both factors are summable against the exponential
of Lemma~\ref{lem:localGaussian}, uniformly in $h$.

\clearpage

\section{Large-field estimates}\label{loc:10}\label{app:d5}

For one prescribed failed cell it is tempting to bound the
electronic integral by its maximum on that cell and integrate
the rest independently. The electronic estimate actually grows
like the exponential of almost the whole cost of the field
needed to produce the failure. We must recover this cost in
the conditional integral, with the boundary values it has in
that integral.

\needspace{7\baselineskip}

\subsection{The geometry of exceptional regions}\label{loc:10.1}

There are two small quantities in the error estimate. Keep a fixed
$s_*>0$ below the electronic margin of Section~\ref{loc:7.5}
also after two insertions, and put
$s_{\mathrm{rad}}=\min(s_*/2,(1+\ell_T)^{-1})$. The common positive
quadratic error of Lemma~\ref{lem:tilt} has relative norm bounded by
\[
 C_m(PT^\nu+R_0^{-1}+s_{\mathrm{rad}}^2)=o(s_{\mathrm{rad}}).
\]
Indeed $F=\exp(\ell_T^{1/3})$ and $P=\exp(C\ell_T^{1/4})$, so that even
$P^CT^\nu=o(s_{\mathrm{rad}})$ for fixed $\nu>0$. Its trace on the enlarged exceptional regions
costs $F^C$ per failed cell. No factor proportional to the number
of fine sites in a cell occurs in this trace.

To pass from the sharp list in Section~\ref{loc:7.1} to smooth tests, let
$L_i$ be the normalized $L^q$ norm of the fine values in cell
$i$, with $q$ even of order $1+\ell_T$. Then
$L_i\le\|\phi\|_{\infty,i}\le C L_i$ since the number of sites
is at most $T^{-C'}$. Choose a Gevrey cutoff $H_i$ in $L_i$,
equal to one up to $cR_{\mathrm{el}}$ and zero beyond
$2cR_{\mathrm{el}}$, with $2Cc\le1$. Expand
$1=\prod_i(H_i+(1-H_i))$. Every regular cell obeys the original
upper bound and every failed cell has maximum at least
$cR_{\mathrm{el}}$. For each admissible list the full expression
$p_F^{|I|}G(f)\sum_E M_\eta(\mathcal B,E)$ in
\eqref{eq:restore} restores the electronic integral at
the full field. Multiplying by the partition and summing therefore
leaves \eqref{eq:staticZ} unchanged. No sharp indicator needs
to be differentiated.

\paragraph{Two estimates across the artificial collar.}

Take $R_0=F^{4/5}$ in cell units. Figure~\ref{fig:distances}
gives the distances used below. In specifying the regions
around the electronic holes, $\dist$ without arguments denotes
the distance to their union $\mathcal B$. Put
$O=\{i:\dist(i,\mathcal B)>.41R_0\}$, and use $0\le\theta_i,\chi_i\le1$
with $\theta=0$ through $.42R_0$. These are weights for a
quadratic estimate. Define the returned exterior form by
\[
 Q_{\mathrm{out}}(x)=\sum_j\theta_j\chi_j k_j(\one_O x)
                  -2c_0\delta d_u^2\sum_j\theta_j\chi_j x_j^2
\]
for a fixed small $\delta>0$. The following check concerns
the Gaussian cost of this form. Deriving it as a majorant
of the interacting density is a separate step.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/09-distances.pdf}
 \caption{Distances in units of $R_0$. The change of field takes
place between $.21$ and $.25$. The lower line enlarges the
outer band, showing the part of $I$ from $.40$ onwards and all
of $L$. Within that band the distinction between $.445$
and $.45$ leaves room for exponential decay before the exterior
estimate is used.}\label{fig:distances}
\end{figure}

\begin{lemma}\label{lem:radialreturn}
For small fixed $c_0$ and sufficiently large $R_0$,
$Q_{\mathrm{out}}\ge0$. If $\Sigma_O$ is the marginal covariance
of the real radial Gaussian restricted to $O$, then for some
$p>1$ independent of $T$ at fixed $\delta,d_u$,
\[
 \mathbb E_{\Sigma_O}\exp(pQ_{\mathrm{out}}/2)
 \le \exp\big(C_{\delta,d_u}|\operatorname{\sysr{supp}}(\theta\chi)|\big).
\]
\end{lemma}
\begin{proof}
Jensen in the bound on $k_j$ proves nonnegativity because
every contributing $j$ belongs to $O$. Replace $\one_O x$
by $x$ to define $Q_{\mathrm{full}}$. Then
\[
 \pairing{x,P_x x}-Q_{\mathrm{full}}(x)
 =\sum_j(1-\theta_j\chi_j)k_j(x)
     +2c_0\delta d_u^2\sum_j\theta_j\chi_j x_j^2
 \ge c\delta d_u^2\|x\|^2 .
\]
By Lemma~\ref{lem:localGaussian} the sum of the weighted
$k_j(\one_{O^c}x)$ costs at most
$C_{d_u}\exp(-c_{d_u}R_0)\|x\|^2$ since the gap is
$.01R_0$. Polarize and use Cauchy--Schwarz to obtain the
same estimate at a smaller rate for the difference between
the two forms. Since $P_x\le CI$, the truncated form is
bounded by $(1-\epsilon)P_x$ with $\epsilon\ge c'\delta d_u^2$.
Minimizing over the omitted variables gives
$Q_{\mathrm{out}}\le(1-\epsilon)\Sigma_O^{-1}$ by the Schur
complement. Also $\Tr k_j\le C_{d_u}$ by summing its
diagonal bound. Therefore
$\Tr(\Sigma_O Q_{\mathrm{out}})\le C_{d_u}|\operatorname{\sysr{supp}}(\theta\chi)|$,
identifying forms with their matrices. For $p=1+\epsilon/2$
the eigenvalues $s_l$ of $p\Sigma_O^{1/2} Q_{\mathrm{out}}\Sigma_O^{1/2}$
lie in $[0,1-\epsilon/2]$. Gaussian integration gives the
logarithm $-\frac12\sum_l\log(1-s_l)\le\sum_l s_l/\epsilon$.
The trace estimate is essential to avoid a whole-volume cost.
\end{proof}

\paragraph{The excess created by setting interior means to zero.}

For the bounded-background translation write
$v_j=(1+t_j)n_j$, $t_j=x_j/\sqrt u\ge-1$. Let $p(v)$ be
radial truncation at $3/2$. In units of $R_0$ separate
\[
 I=\{\dist/R_0\le .445\},\quad
 L=\{.445<\dist/R_0\le .45\},\quad
 E=\{\dist/R_0>.45\}.
\]
Here $I,E$ denote spatial regions only. Use
$b=\one_{I^c}p(v)$. The exact identity
$v-b=(v-p(v))+\one_I p(v)$ is relevant even at $t_j=0$
for all $j$. For any nonnegative envelope
$J_{ij}\le C\e^{-c\dist(i,j)}$ let $A_i=(J|v-b|)_i$.
The inequality $\sum A_i^2\le C\sum_{t_j>1/2}t_j^2$
fails in general. For example take $J$ equal to the identity
and all $t_j=0$ with nonempty $I$. In contrast, the bounded
part alone cannot exceed a sufficiently large threshold.

\begin{lemma}\label{lem:excess}
Let $\epsilon_0=\exp(-c'R_0)$ for sufficiently small
$c'>0$ and $R'>3\sup_i\sum_j J_{ij}$. Then
\begin{align*}
 \sum_{i\in E}A_i^2
 &\le C\sum_{j\in L\cup E,\ t_j>1/2}t_j^2
              +C\epsilon_0\sum_{j\in I}(1+t_j^2),\\
 \#\{i\in E:A_i>R'\}
 &\le \frac C{(R')^2}\biggl(
   \sum_{j\in L\cup E,\ t_j>1/2}t_j^2
       +\epsilon_0\sum_{j\in I,\ t_j>1/2}t_j^2\biggr).
\end{align*}
The bounds persist when a fixed small fraction of the
exponential rate is reserved on every joining path, taking
$R'$ for the reduced rate.
\end{lemma}
\begin{proof}
Both Schur sums between $I$ and $E$ have exponential gain
by the gap $.005R_0$. On $L\cup E$ use
$|v-p(v)|=(t-1/2)_+$. This proves the squared sum bound.
For the count subtract $J\one_I|p(v)|$ first. Its supremum
is below $R'/2$, so an exceedance requires
$(J|v-p(v)|)_i>R'/2$. Use the same Schur estimates and
Chebyshev's inequality. Without the interior term, one
arbitrarily large interior value reaching a single exterior
site through a positive entry would contradict the count.

A related error arises in products of two columns if just
one originates in $I$. For $i\in E,p\in I$ use
$2|x_p x_q|\le x_p^2+x_q^2$ against $J_{ip}J_{iq}$.
The coefficient on $x_p^2$ after summing $i,q$ is at
most $C\epsilon_0$. On $x_q^2$ the coefficients
$a_q=\sum_{i\in E,p\in I}J_{ip}J_{iq}$ satisfy
$\sup_q a_q\le C\epsilon_0$ and
$\sum_q a_q\le C\epsilon_0 |I|$, by the same two Schur
sums. This retains a trace bound as well as an operator
bound even though the second index may be anywhere.
\end{proof}

Here is the size of the correction in the application.
For a fixed constrained Gaussian exponent $p_0$, suppose
the losses per large amplitude square $t_j^2$ in $E\cup L$
are bounded by
\[
 \frac{C u(s_0 d_u^2+\omega_0^2+d_u^2)}{(R')^2}
       +C_{R',p_0}u d_u^4+C_{d_u,p_0}(1+\log^2(2+u)).
\]
Here $s_0$ is the fraction of the classical potential used
for bounded radial errors and $\omega_0$ the angle threshold.
Against a reserve $c u d_u^2$ first take $R'$ large using
a uniform bound on the row of $J$, then $d_u$ small,
$\omega_0\le d_u$ and $u$ large. In $L$ one must reserve
the required amount from the actual annular potential
where $\theta=1$, before reducing its coefficient to
$c_0\delta d_u^2$ in the returned form. In $I$ the preceding
estimates leave at most $C_u\epsilon_0\sum_I(1+x_i^2)$
and the summable second-index tilt of Lemma~\ref{lem:excess}.
By the bound on $P_x^{-1}$ the added positive radial form has
relative norm $O_{d_u,u}(\epsilon_0)$ and relative trace
$O_{d_u,u}(\epsilon_0|I|)$. These two estimates serve different
purposes. Since $|I|\le C R_0^2|\mathcal B|$, the trace costs
only a constant per failed cell. For the norm we need the
smaller allowance $s_{\mathrm{rad}}$ of Section~\ref{loc:10.1}. Indeed
$\epsilon_0/s_{\mathrm{rad}}\le P\exp(-c'R_0)=o(1)$.
A fixed loss on every interior square would exhaust this
allowance even for a single hole.

\needspace{7\baselineskip}

\subsection{Concentration on a single exceptional region}\label{loc:10.2}

Consider first a single electronic hole. In its neighbourhood
the electronic estimate uses nearly all the Gaussian decay.
We must therefore estimate the probability of the exceptional
event before taking separate suprema over the exterior
monomials. Proposition~\ref{prop:onecore} gives the estimate
for one hole. Our aim is to retain it in the presence of the
other holes and of the exterior field.

We use $s=s_*$ for the fixed allowance in the concentration
inequality and $s_{\mathrm{rad}}$ for the smaller allowance
on quadratic errors. The distinction enters the proof of
Proposition~\ref{prop:angles} through Lemma~\ref{lem:tilt}.

\paragraph{The gain on one core.}

Use the product Gaussian of the real $x$ with precision
$P_x$ and the complex $\xi\in\mathcal N$ in
\eqref{eq:massfree}. Write its unnormalized negative
logarithm as $\mathcal T_0=\mathfrak E(\xi)+\pairing{x,P_x x}/2$.
For one hole $B_a$ let $J_a,K_a$ be the sets through
$.30 R_0,.40 R_0$ respectively and keep $N'_a$ of
Lemma~\ref{lem:hole}. At arbitrary directions $n_i$ set
\[
 w_i=(\sqrt u+x_i)n_i,\qquad
 g_a=E_\alpha(\one_{K_a}w),\qquad \Phi^a=g_a+\xi .
\]
Let $M_a$ be $M_0$ times the squared fine norm restricted
to the $.20 R_0$ neighbourhood. Use the unrestricted
distance $\widetilde D_a$ of Lemma~\ref{lem:hole} on $\Phi^a$.
It uses only $N'_a$. For $P_1\ge1$ put
\[
 \mathcal T=\mathcal T_0-\tfrac12\sum_{j\in J_a} k_j(\one_{K_a}x)
       +\sum_{j\in J_a}\mathfrak E_j(g_a)
       +M_a(\Phi^a)+P_1\sum_{K_a\setminus B_a}x_i^2 .
\]
For the kinetic allocation use the gradient squares and
the squares of $\lambda_h$ at their centres, including the
nearest stencil in the regions of dependence. The expression
$\mathcal T_0-\mathcal T$ uses only core coordinates.

\begin{proposition}\label{prop:onecore}
Require a point of modulus at least $cR_{\mathrm{el}}$ in every
cell of $B_a$ and keep the regular upper test in
$N'_a\setminus B_a$. Denote this event by $\mathcal D_a$.
For $1/P\le s\le1/10$ and any fixed $C$, the reference
expectation satisfies
\[
 \mathbb E\Bigl[\one_{\mathcal D_a}
    \exp\big(\mathcal T_0-\mathcal T+
             (1-3s)\widetilde D_a^2+F^C |B_a|\big)\Bigr]
 \le \exp\biggl(-\frac{c_m s R_{\mathrm{el}}^2 |B_a|}{1+\ell_T}\biggr).
\]
The bound persists with a positive quadratic tilt having
relative operator norm $o(s)$ and relative trace at most
$F^{C'}|B_a|$ with respect to $\mathcal T_0$. Constants may
depend on the fixed compact interval, the profiles and $d_u$.
\end{proposition}
\begin{proof}
Use real coordinates for both parts of the complex Gaussian.
Let $\mathcal T_2$ be the homogeneous quadratic of $\mathcal T$.
Restoring the untruncated $k_j$ on $J_a$ changes the form
by at most $C_m\e^{-c_mR_0}\|x\|^2$ by the same separation
as in Lemma~\ref{lem:radialreturn}. Jensen applied to the
mass on $B_a$ uses $Q\Phi^a=w$ there. It controls
$c_m\sum_{B_a}|w_i|^2$. The remaining sites have their
own $k_j$ outside $J_a$ or the $P_1$ term. Hence
\[
 \mathcal T_2\ge c_m\mathcal T_0,\qquad
 \mathcal T\ge c_m\mathcal T_0-C_m |K_a|.
\]
Testing zero gives $\min\mathcal T\le C_m|K_a|$ by the
extension bounds, so the minimum point has
$\mathcal T_0$ cost $O_m(|K_a|)$. The only negative form
in $\mathcal T_2-\mathcal T_0$ is the returned radial form
$R_a=\tfrac12\sum_{J_a}k_j(\one_{K_a}x)$ of trace
$O_m(|J_a|)$. Thus
\[
 \frac{\det\mathcal T_0}{\det\mathcal T_2}
 \le\det(I+\mathcal T_2^{-1/2}R_a\mathcal T_2^{-1/2})
 \le\exp(C_m |J_a|),
\]
where the determinants use the real matrices of the displayed
quadratic forms. This follows by monotonicity on positive
matrices and $\log(1+t)\le t$. Taking the square root and
completing the square costs at most $\exp(C_m |K_a|)$.
There is no determinant loss per fine site.

\paragraph{The coefficient of the distance.}

For a variation put $g=E_\alpha(\one_{K_a}\delta x\,n)$
and $v=g+\delta\xi$. Take a smooth cutoff $\vartheta$ equal
to one on $N'_a$ and supported with a stencil buffer inside
the mass region, with first and second differences bounded
by $C/R_0,C/R_0^2$. The distance increment is at most
$\sqrt{q(\vartheta v)}$ by the triangle inequality and
agreement on its tests. In these units
$q(\vartheta v)=\mathfrak E(\vartheta v)+M_0\|\vartheta v\|^2$.
We claim
\begin{equation}\label{eq:lip}
 q(\vartheta v)\le(1+C_m/R_0)\mathcal T_2(\delta x,\delta\xi).
\end{equation}
The mass is bounded by $M_a(v)$ with coefficient exactly
one. The difference product rules used in
Lemma~\ref{lem:localGaussian} give the two kinetic energies
with weights $\vartheta^2$ and their cross term, with error
bounded by
\[
 \frac{C_m}{R_0}
 \biggl(\sum_{J_a}\mathfrak E_j(g)+\mathfrak E(\delta\xi)
                          +\sum_{K_a\setminus B_a}|\delta x_i|^2\biggr).
\]
Indeed each extra difference of the cutoff lies in the
transition strip, where the lower order norms are bounded
by the cell Poincar\'e inequality with means $\delta x_i n_i$
and zero. The same product rule moves the cross weight onto
$\delta\xi$ with that error. By orthogonality of the extension,
\[
 \mathfrak E(g,\vartheta^2\delta\xi)
 =\mathfrak E(g,\Phi_c Q(\vartheta^2\delta\xi)).
\]
Subtract the value of $\vartheta^2$ at each cell centre
using $Q\delta\xi=0$. The cell norm of the resulting
averages is at most $C R_0^{-1}\sqrt{\mathfrak E(\delta\xi)}$.
Their bump extension is supported in the strip and has this
same bound in energy norm. Cauchy--Schwarz controls the
cross term by the previous error. Dropping the weights in
the two diagonal energies and using the exponentially small
truncation error proves \eqref{eq:lip}. Bounding the mass
by the kinetic energy here would give a fixed relative loss.

\paragraph{Mean and upper tail.}

Under the normalized shifted Gaussian with quadratic
$\mathcal T_2$ the centred field on $N'_a$ has point
variance at most $C_m(1+\ell_T)$ by \eqref{eq:lip} and the
free cell evaluation in Lemma~\ref{lem:hole}. The same
inequality \eqref{eq:lip} bounds the contribution to the
squared distance from the displacement of the minimum by
$C_m|K_a|$. The deterministic field at $x=\xi=0$ has
cutoff cost of this order as well, by the bounded extension
and the cutoff product rule. For the centred fluctuations
alone, zero each point violating the constraints on $N'_a$.
This is an admissible correction. The fine site count per
cell and the largest precision eigenvalue are bounded by
powers of $T^{-1}$, so its expected squared cost is at most
\[
 C_m T^{-C}|K_a|\exp[-c_m F^2/(1+\ell_T)].
\]
Use the one-point Gaussian tail on both real components,
with no independence assumption. Therefore
$\mathbb E_{\mathcal T}\widetilde D_a^2\le C_m |K_a|$.

For completeness let $Y,Y'$ be independent real Gaussian
vectors of covariance $I/2$. For a function $f$ of Euclidean
Lipschitz constant $L$, interpolation of
$\mathbb E[f(Y)\exp(t f(rY+\sqrt{1-r^2}Y'))]$ from $r=0$
to $1$ and integration by parts gives
\[
 \operatorname{\sysr{Cov}}(f(Y),\e^{t f(Y)})\le
                \tfrac12 t L^2\mathbb E\e^{t f(Y)}\qquad(t\ge0).
\]
Indeed the derivative has integrand the scalar product
of the two gradients times the exponential and $t/2$.
The Hessian terms cancel between the two independent
integrations by parts. Smooth approximation is justified
by linear growth and the finite Gaussian exponential moments.
Integrating the log moment derivative gives
$\Pr(f-\mathbb E f>r)\le\exp(-r^2/L^2)$.
Whiten the centred density $\exp(-\mathcal T_2)$ in this
convention. Then $L^2\le1+C_m/R_0$ by \eqref{eq:lip}.
Since $R_0^{-1}=o(s)$, the inequality
$(a+b)^2\le(1+s)b^2+(1+s^{-1})a^2$ with $a$ the mean and
$b$ the positive fluctuation gives by tail integration
\[
 \mathbb E_{\mathcal T}\e^{(1-2s)\widetilde D_a^2}
       \le (C/s)\exp(C_m s^{-1}|K_a|).
\]
A positive tilt as in the statement reduces the quadratic
by a relative $o(s)$ and costs at most $\exp(C_m F^{C'}|B_a|)$
in determinant by the trace bound. Coercivity persists,
the minimum point still has cost $O_m(|K_a|)$, and the
squared Lipschitz bound changes by a factor $1+o(s)$.
Finally reserve $-s\widetilde D_a^2$ on $\mathcal D_a$.
Lemma~\ref{lem:hole} and $|K_a|\le C R_0^2 |B_a|$ finish
the estimate because $R_{\mathrm{el}}^2=T^{-1/32}$ dominates
every fixed power of $F,P,1+\ell_T$.
\end{proof}

\needspace{7\baselineskip}

\subsection{Joint estimates on separated regions}\label{loc:10.3}

\subsubsection{A common density for the exterior monomials}

There is a distinction between a bound on each integrated
coefficient and a bound allowing an absolute series to be
summed under the integral. For example let $X$ be standard
real Gaussian in dimension $l$. Take a finite $1/2$-net of
the unit sphere and let $f_v$ indicate the first maximizer
of $v\cdot X$ in the net. Then $\sum_v f_v=1$, and every
positive tilt $\epsilon vv^*$ has norm and trace $\epsilon$.
Yet
\[
 \sum_v\mathbb E[f_v\e^{\epsilon(v\cdot X)^2}]
 \ge\mathbb E\e^{\epsilon |X|^2/4}
            =(1-\epsilon/2)^{-l/2}\quad(0<\epsilon<1/2).
\]
Thus control of the separate traces alone would allow an
exponential in the fine dimension.

We give a conditional Gaussian estimate avoiding this loss.
Fix the stars. Include every cell through $.45R_0$ in the
occupied set regardless of the exterior monomial. Also
include a fixed shortest path for each edge of a spanning
tree of the failed cells of each star with jumps at most
$R_0$, so that each star lies within one proximity
component. The paths add at most $R_0|B_a|$ cells per
star, integrated with their original marginal. Use $C$
for the union of the cores through $.40R_0$, $D$ for all
cells through $.415R_0$ including the cores, and $O$ for
the occupied cells beyond $.41R_0$. Only $O$ may vary.
Thus $D$ and $O$ overlap, so a fixed stencil at their
interface can be kept whole. Discard deterministic
linear constraints within each restriction. In this subsection
$X,Y,Z$ are the restricted real variables on $C,D,O$.
Whiten $X$ in the product of the original individual core
marginals, $Y$ in its fixed original marginal and $Z$ in the
product of the exterior marginals within proximity components.
A restriction followed by whitening in its own marginal is
a coisometry from the whitened full space. This follows by
multiplying the restriction by its covariance and its
transpose. There can be deterministic relations between
the three restrictions. We never invert their joint law.

\begin{lemma}\label{lem:common}
Consider a family of centred real Gaussian laws $\nu_\gamma$
in these coordinates. Denote covariance blocks by $V_{XY}$
and similarly for other pairs. Assume uniformly
\begin{align*}
 \|V_{XX}-I\|+\|V_{ZX}\|+\|V_{YX}-L\|&\le\eta,\qquad
     \|L\|+\|V_{YY}\|\le C,\\
 \|V_{ZZ}-I\|&\le b,\qquad \|V_{ZZ}-I\|_{\mathrm{HS}}^2\le H_\gamma .
\end{align*}
Here $L$ is one fixed matrix, $\eta\le T^{-C}\e^{-cR_0}$
and $b$ is small depending on a fixed $p>1$.
Let $A_\circ\ge0$ on $(X,Y)$ be independent of $\gamma$,
$\|A_\circ\|=o(s)$ and $\Tr A_\circ\le H_\circ$. Suppose a
nonnegative integrand is bounded by
\[
 f_\gamma(X)g_\gamma(Z)
    \exp\big(\pairing{(X,Y),A_\circ(X,Y)}+\pairing{Z,A_\gamma Z}\big),
\]
where $A_\gamma\ge0$, $\|A_\gamma\|=o(s)$, and $g_\gamma$
has $L^p$ norm $D_\gamma$ in the standard exterior Gaussian.
Then its integral is at most
\begin{equation}\label{eq:common}
 D_\gamma\exp\{C_p(H_\gamma+H_\circ+
                  \Tr A_\gamma+\eta\dim X)\}
       \int f_\gamma(X)\e^{\pairing{X,A_*X}}\dd\gamma_0(X),
\end{equation}
where $\gamma_0$ is standard on $X$ and one can use the
\emph{same} form
\[
 A_*=C_p\big(J^* A_\circ J+\eta I\big),\qquad J X=(X,LX).
\]
Constants include the fixed bound on $L,V_{YY}$. There is
no smallness assumption on the covariance between $Y$ and $Z$.
\end{lemma}

The proof of Lemma~\ref{lem:common} is given in Appendix~\ref{loc:C.1}.

\subsubsection{Separated restrictions of the Gaussian field}

The estimate below uses two cutoff commutators. This
produces the square summability required by a continued
Gaussian density without a factor for the number of fine
sites in a cell. In real coordinates a whitened test on
a restriction is an ordinary linear test multiplied by
the inverse square root of its marginal covariance on
the nondegenerate subspace. Thus its variance is the
squared Euclidean norm of the test.

\begin{proposition}\label{prop:whiten}
For two sets of cells $U,V$ at distance greater than a
fixed constant, the cross covariance $B_{UV}$ in the
separately whitened coordinates satisfies
\[
 \|B_{UV}\|\le C\e^{-c\dist(U,V)},\qquad
 \|B_{UV}\|_{\mathrm{HS}}^2\le C
       \sum_{i\in U,j\in V}\e^{-c\dist(i,j)} .
\]
The estimates hold for the real components of $\xi$ and
for $x$, also for their product. For $\xi$ the constants
are independent of $h,\alpha$ and of the cell sets.
For $x$ they may depend on $d_u$ and the exponent may
be taken proportional to $d_u$. For disjoint proximity
components $U_i$ at separation at least $R_s$ the matrix
with blocks $z_{ij} B_{U_iU_j}$ off the diagonal and
zero diagonal satisfies
\begin{equation}\label{eq:crossradius}
 \|B(z)\|\le C\e^{-c'R_s},\qquad
 \|B(z)\|_{\mathrm{HS}}^2\le C\e^{-c'R_s}\sum_i|U_i|
 \quad\text{if}\quad |z_{ij}|\le\e^{c_0\dist(U_i,U_j)}
\end{equation}
for a sufficiently small $c_0>0$. The estimates hold
on subrestrictions with the original component parameters.
\end{proposition}

Appendix~\ref{loc:C.2} proves Proposition~\ref{prop:whiten}.
We now determine which constants can be kept as $d_u$ decreases.

\paragraph{The radial cost as the gap decreases.}

In the radial part of \eqref{eq:crossradius} there
is a better estimate than summing pointwise resolvent
bounds. Put $N_x=\sum_i|U_i|$. With $R_s=R_x$,
$c_0=c_1d_u$ for a sufficiently small numerical $c_1$,
$0<d_u\le1$ and $R_x\ge d_u^{-1}$,
\begin{equation}\label{eq:radialcolumn}
 \|B(z)\|\le C d_u^{-2}\e^{-c d_u R_x},\qquad
 \|B(z)\|_{\mathrm{HS}}^2\le C d_u^{-2}N_x\e^{-c d_u R_x}.
\end{equation}
These constants are uniform for the stated bounds on
the averaging densities, $c_\nabla,\lambda_4$ and
$0\le\alpha\le1$. If there are at least two components then $Bd_u\gtrsim1$, where $B$
is the cell side of the torus. Otherwise a single
component has zero cross matrix.

Let $G_h$ be the infinite mesh kernel of $D_{\mathrm{rad}}^{-1}$
with area measure. Its Fourier multiplier is
\[
 [c_\nabla(\lambda_h+\alpha\lambda_h^2)
                      +4\lambda_4d_u^2]^{-1}.
\]
At $p+\ii v$, $|v|\le c_2d_u$, the change in $\lambda_h$
is bounded by $C(|v|\sqrt{\lambda_h(p)}+|v|^2)$
from the cosine formula. Thus the change in the
denominator is bounded by $C c_2$ times its real-axis
value, using $d_u\le1$ and $\alpha\le1$. Shift both
contours with all four choices of signs. By Plancherel,
for some $a>0$,
\[
 h^2\sum_z \e^{2a d_u|z|_1}|G_h(z)|^2
       \le C\int_{\R^2} (d_u^2+|p|^2)^{-2}\dd^2p
       \le C d_u^{-2}.
\]
Indeed $\lambda_h(p)\gtrsim|p|^2$ on the fundamental
square. Periodize with half the rate. For a shortest
representative $z$, Cauchy--Schwarz on the images
uses $\sum_m\e^{-a d_u|z+Bm|_1}\le C$ since $Bd_u\gtrsim1$.
Convolving with one averaging density costs a bounded
weighted $L^1$ norm. Applying the other averages into
cell counting norm costs a bounded operator norm by
disjointness and bounded density. Therefore a column
of $P_x^{-1}$ has squared weighted norm at most
$C d_u^{-2}$ in cells. This applies also to the
averages on rectangles of sides between one and two
in nominal cell units, using physical
distances comparable to cell distances and the actual
torus side in the periodization.

Place $z_{ij}$ on the cross entries before whitening.
Their growth and the extracted separation factor use
only part of the rate. Summing the squares gives the
second estimate in \eqref{eq:radialcolumn}. For the
first, Cauchy--Schwarz on each row and column costs
another $C/d_u$ from the remaining exponential, then
apply Schur's test. For clarity, the upper bound $P_x\le CI$ used here is
uniform as $d_u$ decreases. In the variational formula of
Section~\ref{loc:9.7} test with $\Phi_c x$. Its kinetic energy is
bounded by $C\|x\|_2^2$ by bounded overlap of the differentiated
bumps and its mass term by $C d_u^2\|x\|_2^2$. Thus on every
component $U$ the restriction of $P_x^{-1}$ is at least
$C^{-1}I$, by extending vectors by zero. Its inverse square
root has norm at most $\sqrt C$. Multiplication by these
maps at both ends preserves the two estimates up to a
uniform factor.

\paragraph{The block hypotheses on a Cauchy circle.}

For a collection of occupied cells group cells at distance
less than $R_s$ and whiten in the product of those component
marginals. Suppose the cross covariances multiplied by the
Cauchy parameters give a complex symmetric matrix $B(z)$
with zero diagonal blocks and
\[
 \|B(z)\|\le b_0,\qquad
 \|B(z)\|_{\mathrm{HS}}^2\le H,\qquad b_0\ll1 .
\]
Write $I+B(z)=D_0+\ii J_0$ with real matrices and
$H_0=D_0^{-1/2}J_0D_0^{-1/2}$. The modulus of the normalized
Gaussian density is exactly
\[
 \det(I+H_0^2)^{1/4}\dd\gamma_{V},\qquad
 V=D_0+J_0D_0^{-1}J_0 .
\]
This follows from the real part of $(I+\ii H_0)^{-1}$ and
the modulus of its determinant. The prefactor is at most
$\exp(CH)$ and $\|V-I\|_{\mathrm{HS}}^2\le CH$. Also
$\|V-I\|\le b_0/(1-b_0)$. Thus for $l\ge1$ and
$l b_0\le1/8$ the complex density relative to the
original standard Gaussian has log $L^l$ norm at most
$C l H$, by the same eigenvalue computation as in
\eqref{eq:realcost}. For the core comparison use the
real probability above before taking any marginal.

Assume that between separated restrictions of the original
law the whitened cross covariance has operator bound
$C\exp(-c\,\dist)$ on unions, and use radii
$|z_{ij}|\le\exp(c_0\dist(U_i,U_j))$ between proximity
components $U_i,U_j$, with $c_0$ sufficiently small.
The covariance of $X$ in the product of component marginals
differs from identity by $O(\exp(-c'R_0))$. Indeed distinct
cores are separated by at least $.20R_0$. To avoid a cost
proportional to the size of an extended core, use the
estimate on unions directly
by averaging over bipartitions of the cores. For each cut,
the covariance between the two restrictions has norm at
most $C\exp(-c'R_0)$ in their own marginal units. In product
units the bound is multiplied by at most the norm of the
full core covariance in these units. Averaging the symmetric
off-diagonal blocks captures half of every off-diagonal entry.
Consequently if that full norm is $v$, the deviation from
identity is at most $C\exp(-c'R_0)v$, which closes the
bound. The same separation bounds the cross term from
$X$ to $Z$ inside each component by the $.01R_0$ gap.

For the perturbation from $B(z)$ require the corresponding
cellwise bounds allowing the factors $z_{ij}$ in the
Schur sum. Specifically it suffices to have bounded maps
from whitened restrictions to direct sums over their cells
with fixed enlargements, and intermediate blocks bounded by
$C\exp(-c\,\dist(i,j))$ from one such cell to another.
All cells through $.45R_0$ are included, so a restriction
at $X$ in one component has distance at least
$.05R_0-O(1)$ to any other component. The factor $z_{ij}$
uses at most a fixed fraction of this actual path length
since component distance is the minimum over its pairs.
The remaining row and column sums across the gap are
$O(\exp(-c'R_0))$ independent of the number of components.
This applies to $B(z)$ with one end on $X$ and therefore
also to the outer $J_0$ in $J_0D_0^{-1}J_0$. Whitened
exterior restrictions contract the other end. Thus the
hypotheses of Lemma~\ref{lem:common} hold with $b=O(b_0)$,
$H_\gamma=O(H)$ and $L$ the original whitened covariance
of $Y$ with $X$. Indeed the entire fixed set $C\cup D$ has
its original marginal inside each component, and the
omitted cross terms from $X$ are exponentially small.
The same bipartition argument applied to the separate
$.415 R_0$ neighbourhoods bounds the norm of the map to
the fixed whitened $Y$ coordinates, including when several
neighbourhoods belong to one component.

\paragraph{A common positive tilt.}

Use $A_\circ$ on $Y$ alone. The extra copy of $X$ in $Y$
puts every gradient crossing the boundary of $C$ in its
true marginal. Assign stencils with centre through $.412R_0$
to $D$ and the others to $O$. All fit for large $R_0$.
This avoids a cut through an arbitrarily fine gradient,
which could have a large cost if its two site values were
estimated separately. Include every allowed short stencil
in the fixed region with its maximum multiplicity. On $O$
retain only the stencils actually used. The remaining
nonlocal positive errors below are reduced to sums of
individual squares before making this assignment.

\needspace{7\baselineskip}

\subsection{Translation of the conditional field}\label{loc:10.4}

To use the preceding joint estimate, the field read on a failed
cell must agree with the field used to prove the single-region
bound. A small discrepancy in a variable which is unbounded on
the failed cell cannot simply be dropped. We shall translate the
zero-average field so as to obtain exact agreement. Here we
determine the norm in which to estimate the translation.

For a smooth shift use, on a fixed stencil enlargement $i^+$,
\[
 \|v\|_{i,+}=\|v\|_{\infty,i^+}+
   \|(v,\nabla_hv,\sqrt\alpha\,\lambda_h v)\|_{2,i^+}.
\]
It matters which norm is used for a complex ball. Consider
on a cell the first-coordinate oscillation $h(-1)^{j_1}$
times a fixed smooth cutoff equal to one on an interior
square, with its mean removed by the bump. Its supremum
plus gradient norm is bounded. Its squared regulated
second-difference norm is at least $c\alpha h^{-2}$ for
small $h$, by the interior stencil and the $O(h)$ bump
coefficient. Adding $\ii u^{-2}$ times this field at zero
multiplies the modulus of $\exp(-u\mathfrak E)$ by at least
$\exp(c u^{-3}\alpha h^{-2})$. This diverges on the matching
meshes at fixed $u$. The supremum and gradient alone
therefore do not control the deterministic kinetic
estimate on the whole ball. The next lemma controls the
regulated second differences as well.

\needspace{7\baselineskip}

\subsection{The stationary extension}\label{loc:10.5}

\begin{lemma}\label{lem:boundedcentre}
For $0\le\alpha\le1$ let $v=E_\alpha e_j$ or
$v=G_\alpha j_0$ with $j_0$ supported in cell $j$,
$\|j_0\|_2\le1$. Then
\begin{equation}\label{eq:shiftlap}
 \|v\|_{i,+}+\|\lambda_h v\|_{2,i^+}
        +\alpha\|\lambda_h^2 v\|_{2,i^+}
          \le C\e^{-c\dist(i,j)} .
\end{equation}
Differences precede restriction. For small
$d_u$, bounded data $|b_i|\le3/2$ have a stationary extension
\[
 f_b=E_\alpha b+l_b,\qquad
 l_b=-\frac{2\lambda_4 d_u^2}{c_\nabla}G_\alpha N(f_b),
 \qquad N(f)=(f\cdot f-1)f .
\]
Its expansion as a sum of trees from the output cell to
the input cells is absolutely bounded in this same norm
with weights $\exp(c' l)H^k$ for a fixed $H>1$, where $l$
sums edge lengths and $k$ counts vertices. One can first
prescribe $H$ and then reduce $d_u$. Every term of $l_b$
has zero cell averages. The extension is the unique real
minimum of
$\mathfrak E(f)+\lambda_4 d_u^2\int (f\cdot f-1)^2$
at its prescribed real means.
\end{lemma}
\begin{proof}
Let $v$ be either column with unit input, $j_0$ the fine
source for $G_\alpha$ and zero for $E_\alpha$. Use
$W,W_c$ of Lemma~\ref{lem:localGaussian} centred on
the input. Then $\|Wv\|_\alpha+\|Wj_0\|_2\le C$.
The equation tested on $\ker Q$ gives
\[
 B_\alpha v=j_0+Q^*r=:g,\qquad
 r=\Phi_c^*(B_\alpha v-j_0).
\]
Indeed subtract $\Phi_c Q$ from any test. On a bump
stencil the weight is comparable to its cell value.
The product rules for $W^{-1}$ and bounded overlap
give $\|W_c r\|_2\le C(\|Wv\|_\alpha+\|Wj_0\|_2)$
by pairing in the energy form. Thus $\|Wg\|_2\le C$
by the cell $L^2$ bound on the averaging densities.

Set $y=\lambda_h v$, so $y+\alpha\lambda_h y=g$.
For each fine bond $\{p,q\}$ the exact identity
\[
 \Re\big[(\overline y_p-\overline y_q)
              (W_p^2 y_p-W_q^2 y_q)\big]
 =|W_p y_p-W_q y_q|^2
  -(W_p-W_q)^2\Re(\overline y_p y_q)
\]
bounds the error by $Ct^2h^2|W_p y_p||W_q y_q|$.
Testing with $W^2 y$ therefore gives
\[
 (1-C\alpha t^2)\|Wy\|_2^2+
       \alpha\|\nabla_h(Wy)\|_2^2
       \le \|Wy\|_2\|Wg\|_2 .
\]
Choose $t>0$ small independently of $\alpha$. The
equation then gives $\alpha\|W\lambda_h y\|_2\le C$
as well. The commutator bound of
Lemma~\ref{lem:localGaussian} on $Wv$ implies
$\|\lambda_h(Wv)\|_2\le C$. Fourier Cauchy--Schwarz
now bounds $\|Wv\|_\infty$, since on the primary mesh
\[
 B^{-2}\sum_p(1+\lambda_h(p))^{-2}
 \le C B^{-2}\sum_{p\in(2\pi/B)\mathbb Z^2}
                       (1+|p|^2)^{-2}\le C .
\]
The last sum after normalization is bounded by
summing dyadic annuli. This proves the column
estimate even at $\alpha=0$. It applies to deterministic
sources of bounded mesh $L^2$ norm. The trace of the
fluctuation still needs its separate estimate below.

Expand the fixed point by repeated substitution. After
reserving the length and vertex weights the tree sum is
majorized by iteration from zero of
$X\mapsto C_H+C_Hd_u^2(X+X^3)$, since the nonlinearity
uses just the local supremum in its $L^2$ source. The interval
$[0,2C_H]$ is invariant with derivative at most $1/2$
for small $d_u$. The root of every nonlinear term is a
constrained inverse. The stationary equation follows by
variation in $\mathcal N$. The negative Hessian contribution
of the potential is bounded below by $-4\lambda_4d_u^2 I$,
so the constrained gap gives strict convexity. Absolute
convergence also holds with any fixed number of input
derivatives by reserving a vertex weight and taking a
slightly larger bounded input ball at the outset.
\end{proof}

Set $v=w/\sqrt u$, $F_v=f_b+E_\alpha(v-b)$ and use the
interior choice of $b$ in Lemma~\ref{lem:excess}. After the
translation of the old fluctuation by $+\sqrt u\,l_b$
the deterministic kinetic exponent is
$-\mathfrak E(E_\alpha w)-u\mathfrak E(l_b)$.
In each nonhole cell the remaining factor is
\begin{align}
 L_i(F_v,b)&=\exp\biggl[-\mathcal P_i(\sqrt u F_v+\xi)
         +4\lambda_4d_u^2\sqrt u\int_{C_i} N(f_b)\cdot\xi\biggr],
       \label{eq:actualL}\\
 \mathcal P_i(y)&=\frac{\lambda_4d_u^2}{u}
          \int_{C_i}{:}(y\cdot y-u)^2{:}_{D_u} .\nonumber
\end{align}
The linear term has positive sign since the old kinetic
cross term in the exponent was
$-2\sqrt u\,\mathfrak E(l_b,\xi)$, using real polarization.
For holes replace $\mathcal P_i$ by the actual mass and
include the missing vacuum specified in \eqref{eq:radialvacuum}.
The linear term remains there. In particular at $v=b$
the deterministic quartic is $\lambda_4 u d_u^2
\int(f_b\cdot f_b-1)^2$ and the linear term in the
translated Wick expansion cancels.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/10-translation.pdf}
 \caption{A schematic profile of the cutoff $\chi_a$. On the
plateau the remote contribution to the field cancels exactly.
Beyond $.25R_0$ the cutoff vanishes. The projection in the
translation keeps the cell averages fixed.}\label{fig:translation}
\end{figure}

\paragraph{Exact removal of the remote means.}

As in Figure~\ref{fig:translation}, let $\chi_a$ equal one on whole cells through $.21R_0$
and vanish beyond $.25R_0$, with a smooth transition
as in \eqref{eq:lip}. Write
\[
 h_a=P_c\chi_a(E_\alpha(\one_{K_a^c}w)+\sqrt u\,l_b),
 \qquad h_*=\sum_a h_a .
\]
The product rules and bump bounds preserve the column
estimates in $\|\cdot\|_{i,+}$. Each input to $P_c\chi_a$
has zero averages on its inner plateau. Replacing $\xi$
by $\xi-h_*$ is a real translation in $\mathcal N$ with
Jacobian one. Through $.21R_0$ the actual field is exactly
$\Phi^a$ of Proposition~\ref{prop:onecore}. Make this
cancellation before expanding anything there. The change
of exponent outside the local potentials and their tests is
\begin{equation}\label{eq:changeh}
 2\mathfrak E(\xi,h_*)-\mathfrak E(h_*)
        -4\lambda_4d_u^2\sqrt u\int N(f_b)\cdot h_* .
\end{equation}
Indeed in one substitution the original fluctuation is
$\xi+\sqrt u\,l_b-h_*$. The constant cross term is
$+2\sqrt u\,\mathfrak E(l_b,h_*)$, the last term of
\eqref{eq:changeh} by stationarity on $\ker Q$.
It is present even at $\xi=0$. Dependence on the
radii changes only the off-diagonal block of the
triangular Jacobian.
All other factors, including regular tests in the transition,
use the translated field. The hole threshold, its exterior
upper test through $N'_a$ and the mass on the $.20R_0$
region are real functions of core variables only.

For this comparison let $J=\bigcup_a J_a$. Throughout the
estimates at fixed holes put $b_*=\sum_a|B_a|$.
After reserving a small exponential on every connecting
path the absolute series for \eqref{eq:changeh} has bound
\begin{equation}\label{eq:htail}
 C_m T^{-C}\e^{-c'R_0}\biggl[
 |J|+\sum_{i\in J}\|\xi\|_{2,i}^2+
 \sum_{a,j\notin K_a}\e^{-c'\dist(j,J_a)}x_j^2\biggr].
\end{equation}
Indeed every exterior column travels at least $.14R_0$ to
the stencil of $\chi_a$. Every tree for $l_b$ there must
reach beyond $.445R_0$ because it has an input leaf.
For the mixed product apply $2|ab|\le a^2+b^2$ with the
exponential weight still on both terms. The rows and columns
are summable, also over the disjoint target regions.
The inverse mesh powers bound differences on $\xi$ by
its local norm, and the total of the exterior coefficients
is $O(|J|)$. This proves \eqref{eq:htail} at fixed fields.
For the exponential with a different restriction on
each list use \eqref{eq:tailordered} below.
The large rank of $\xi$ is harmless only in such exponentially
small errors. Retain each actual endpoint until summing its
path. An unused exterior coordinate acquires no factor.

\paragraph{The local polynomial on the entire added collar.}

Let $A$ consist of all cells through $.45R_0$. Then
$|A|\le C R_0^2 b_*$. Here one can afford a pointwise
lower bound on the unsaturated polynomial, including the
part where the exterior radial form is returned. For any
real translated field $y$ with $Q_i y=w_i$, any complex
perturbation of supremum at most one, and any $P_1\ge1$,
\begin{equation}\label{eq:localfour}
 \Re\mathcal P_i(y+\Delta)-M_0\|y\|_{2,i}^2
   \ge 3P_1 x_i^2-C_m(1+\ell_T^2+P_1^2).
\end{equation}
In fact the quartic coefficient is bounded below at fixed
$d_u,u$ and the lower degree coefficients grow at most
as $C_m(1+\ell_T)$ at degree two and $C_m(1+\ell_T^2)$
at degree zero, by the plane variance. The terms of degrees
one through three are absorbed by half the quartic using
Young's inequality. Jensen gives
$\int_{C_i}|y|^4\ge |w_i|^4/\|\eta_i\|_\infty$, and
$|x_i|\le |w_i|+\sqrt u$. This proves \eqref{eq:localfour}.
At a hole there is no such estimate. Its field has already
been separated and stays real. This is also why a saturation
in the local polynomial itself would invalidate the proof.

For nonholes retain the extra mass only through $.20R_0$.
On $A$ the linear source in \eqref{eq:actualL} can be
expanded with its tree weights, at cost in the exponent
\[
 C_m\varepsilon^{-1}|A|+\varepsilon
                      \sum_{i\in A}\|\xi\|_{2,i}^2,\qquad
 \varepsilon=s_{\mathrm{rad}}^2/(1+\ell_T).
\]
Use $s_{\mathrm{rad}}$ from Section~\ref{loc:10.1} here, so that
$s_{\mathrm{rad}}^2=o(s_{\mathrm{rad}})$ and
$1/s_{\mathrm{rad}}\le P$. This estimate
follows by the bounded tree sum and Young's inequality.
The linear version of \eqref{eq:tailordered} gives
the same cost on separate lists in the added collar.

Before assigning kinetic squares to cells use
\[
 \mathfrak E(E_\alpha w)+u\mathfrak E(l_b)=u\mathfrak E(F_v)
\]
by orthogonality to $\ker Q$ on the whole torus. This
identity need not hold separately at each centre. In the
exterior keep the squares of $F_v$ for comparison with
the aligned density. At centres in $J_a$ keep $\mathfrak E_j(g_a)$ in the
exponent with negative sign. Replacing $\sqrt u F_v$
by $g_a$ there, and $k_j(x)$ by
$k_j(\one_{K_a}x)$, costs a quadratic with maximal coefficient
$C_m\e^{-c'R_0}$ and sum of coefficients
$C_m\e^{-c'R_0}|J|$, plus a constant of the latter order.
Indeed expand the two column products with at least one
index outside $K_a$ and use the double sum in
Lemma~\ref{lem:excess} with gap $.10R_0$. Each additional
term containing $l_b$ has a tree reaching outside $.445R_0$
and admits the same estimate, using the bounded tree sum
and $2|x_i|\le1+x_i^2$ on the linear columns. At remaining
centres in $A$ one can discard nonnegative real kinetic
squares after the localization described below.

For the radial return take $\theta=1$ past $.44R_0$ and
$\chi=1$ through $.45R_0$.
In $A\setminus J$ the part $(1-\theta_j)k_j/2$ costs at
most $C_m\sum_{A\setminus\mathcal B} x_i^2$ and an
exponentially small tilt on the other sites. Indeed its
centres are at least $.30R_0-O(1)$ from the holes and
$.01R_0-O(1)$ from the exterior of $A$. Sum the rows of
Lemma~\ref{lem:localGaussian}, keeping the distance to
either boundary. In the $\theta$ part the truncation
to $O$ has the gap used in Lemma~\ref{lem:radialreturn}.
Choose $P_1$ sufficiently large. The reserve in
\eqref{eq:localfour} pays these costs, the subtraction
$c_0\delta d_u^2\theta_j x_j^2$ in $Q_{\mathrm{out}}/2$, the
required reserve on $L$ in Lemma~\ref{lem:excess}, and
still leaves $P_1$ on $K_a\setminus B_a$. The scalar loss
is at most $F^C b_*$ for $P_1\le P^C$. No bound growing
with $\ell_T$ per ordinary cell outside $A$ follows from
this argument.

\needspace{7\baselineskip}

\subsection{Quadratic errors and Gaussian integrability}\label{loc:10.6}

\subsubsection{Local dependence of the translated field}

First fix the catalogue of radial exceptions, their
integer classes and the mandatory balls, including balls
for zero columns. The partition is by actual sites and
classes before any expansion at a target. Otherwise a
remote value could change the support without having
been read. At ordinary inputs use a deterministic radius
and keep the ordinary radial test on every site actually
read, including those in a returned quadratic. Only
after identifying those sites expand unused tests as
one plus their difference from one. The exceptional
test and the original upper tests on $N'_a$ are retained
throughout the core comparison.
At an unbounded radial source keep its integer class
$r_j=\lceil\log(2+|x_j|)\rceil$ and a ball of radius
$C_d(\log(2+u)+r_j)$. Use the bounded input tree expansion
for $b$ and decompose $v-b$ by its actual source sites.
The bounded part $\one_I p(v)$ can be included among
the short columns with the same rule, or kept in full
on its own collar. Keep real columns whose balls meet
the target stencil, and keep bounded trees of length at
most $C_d\log(2+u)$ in an exceptional read. Apply the
same rule throughout each stencil. Require inclusion of
the source cell's own column. For any fixed $k_0$ the
omitted column from $j$ has local norm at most
$u^{-k_0}\exp(-c\dist(i,j)/2)$ by increasing $C_d$,
since $|x_j|\le\e^{r_j}$. The tree tail has total
norm at most $C_m u^{-k_0}$ with a reserved length
weight by Lemma~\ref{lem:boundedcentre}. For this
estimate the constant can be chosen uniformly for
large $u$ at fixed $d_u$ in the variables divided
by $\sqrt u$.

On the stencil of $\chi_a$ first combine the two
contributions of each outside column. The field in
the local potential is $\sqrt u Z+\xi$, where
\begin{equation}\label{eq:collarmean}
 Z=E_\alpha(\one_{K_a}v)
    +(I-P_c\chi_a)\big[E_\alpha(\one_{K_a^c}v)+l_b\big].
\end{equation}
This follows by subtracting $h_a/\sqrt u$ from
$F_v$. The separate kinetic identity above still
uses $F_v$. Every summand inside the brackets has
zero average on the stencil, column by column and
tree by tree. The projection preserves this property
and cancels each summand on cells with $\chi_a=1$
throughout, since the averaging and its bump are
cellwise. This holds identically in the transported
frame and hence through both connection derivatives.
All of $K_a$ is retained. In particular no Taylor
shift remains at a hole or on $N'_a$.

In the transition keep real all outside columns
whose balls meet the target stencil. Each such ball
already intersects the target support. A selected
omitted column records its class and the missed
intersection, without imposing absence tests on
remote cells. Use the same column bound as above
with $|v_j|\le1+\e^{r_j}/\sqrt u$. An ordinary
site without a ball has $|v_j|\le1+2\eta$ and
distance at least $.15R_0-O(1)$ from the stencil.
Every nonzero tree of $l_b$ reaches beyond $.445R_0$.
The product and bump bounds for \eqref{eq:htail}
preserve these gains under $I-P_c\chi_a$. Thus the
omitted sum has weighted row $O(u^{-k_0})$, also
with a fixed-$T$ multiplier for the one or two
differentiated links by Lemma~\ref{lem:constrainedmarks}.
The retained sum has average $v_i$ even when a very
large outside column had to be kept. Smallness of
the kernel alone would give no such control of
the discarded shift.

For the local potential use the complex ball of radius
$u^{-2}$ in the normalized shift. The increment in physical
field units is at most $u^{-3/2}$. Hence
\eqref{eq:localfour} bounds the entire exponential on
this ball with the same radial gain. For a real kinetic
argument $g$ and complex increment $z$,
\[
 \Re\mathfrak E_i(g+z)=\mathfrak E_i(g+\Re z)
                             -\mathfrak E_i(\Im z).
\]
Thus on the same ball the modulus of the kinetic
exponential is at most $\exp(Cu^{-3})$ wherever the
real square can be dropped. Where one needs that square,
the change in the exponent costs at most
$C u^{-1}(1+\|g\|_{i,+})$ for the exponent $-u\mathfrak E_i$.
No Taylor estimate is used on the main kinetic square
of a core. For a holomorphic exponential bounded by $W_i$
on the ball the symmetric $k$-linear coefficient has norm
at most $W_i(\e u^2)^k$. This follows by extracting the
coefficient of $t_1\cdots t_k$ at radii $u^{-2}/k$
and dividing by $k!$. When centring at a short sum but
using the bound at the complete real shift, take half
the radius, costing an extra $2^k$. This is allowed
since the omitted row is smaller than $u^{-2}/2$.
Consequently substitution of the
omitted shifts costs a geometric series with ratio
$C u^{2-k_0}$, keeping paths. Expanding the absolute
exponential of the cubic change at an arbitrary large
real field and paying it by a quadratic would fail.

For quadratic tails one can expand the exponent exactly
in pairs of columns. Keep the untruncated interior of
each real square. In $J_a$ its cut is $K_a$. For
$j\in A\setminus J$ keep all available inputs through
$.45R_0$ when estimating the $1-\theta_j$ part. For
$\theta_j\chi_j>0$ retain the own column and those
within $R_b/4$ before any restriction to $O$.
Classify each remaining pair by its two lengths as
in the proof preceding \eqref{eq:tailanchor}.
Increase the fixed multiplier in $R_b$ accordingly.
Pairs with one longer column have row $C_m\e^{-c_mR_b}$
and trace sum at most this times the number of centres,
using a reduced rate. Pairs reaching $D$ from a centre
with $\theta_j>0$ have instead the additional gap
$.005R_0$ and hence relative cost $o(s)$ there. The
first error on ordinary exterior coordinates must be
paid by the fixed radial margin there, before applying
Lemma~\ref{lem:common}. These statements use the
two-index estimate of Lemma~\ref{lem:excess}, also with
the two indices interchanged. Any fixed exponential
cost in the areas of the variable balls on $A$ fits
a constant $C_m(1+\log^2(2/s_{\mathrm{rad}}))$ per source plus
$C_m s_{\mathrm{rad}}^2 x_j^2$, even reserving $\exp(-r_j)$ to sum
the classes. Indeed apply $\log^2(2+t)\le C(1+t^2)$
to $s_{\mathrm{rad}}|x_j|$ after using
$\log(2+|x_j|)\le\log(2/s_{\mathrm{rad}})+
\log(1+s_{\mathrm{rad}}|x_j|)$. The constant is covered by
the $F^C b_*$ allowance on these sources.

\paragraph{The exterior form on a product of marginals.}

Use the same retained columns in every occurrence of
the radial extension in a square. Include its centre
and paths to all these columns in the occupied cells
before testing radial proximity. For $\theta_j>0$
the paths of length at most $R_b/4$ and the fixed
stencil lie in $O$ since $R_b\ll R_0$. Thus on the
actual exterior list $S$ each cut square belongs to
one component, even if several zones have merged.
The own column preserves the mean, so Jensen still
gives positivity after the diagonal subtraction.
Write $Q_S$ for the resulting sum. With the relative
gap $0<\epsilon<1/2$ of Lemma~\ref{lem:radialreturn},
take $R_b$ large enough that the further cut costs at
most $\epsilon P_x/8$. Thus $0\le Q_S\le bP_x$ on the
full space, with $b=1-7\epsilon/8$.

Let $V=\Sigma_\times$ be the product covariance of
the exterior restrictions to the components. For any
one such block $E$, positivity of the other blocks gives
\[
 Q_S|_E[y]\le b\min_{z|_E=y}\pairing{z,P_xz}
             =b\pairing{y,V_E^{-1}y}.
\]
The equality follows by completing the square in the
omitted coordinates. Consequently $R=V^{1/2}Q_SV^{1/2}
\le bI$ without a proximity loss. Splitting a square
could invalidate this inference. For an abstract test take a precision matrix
$P$ with diagonal $1$ and off-diagonal $-1/2$ on
two sites and $Q_S[x]=(x_1-x_2)^2/2$. Then
$P-Q_S=I/2$ but for the two singleton marginals
$V=4I/3$ and $\|R\|=4/3$.

For any positive semidefinite additional form $D'$ put
$H=V^{1/2}D'V^{1/2}$. If $2H\le(\epsilon/8)I$ and
$1\le p'\le1+\epsilon/2$, then
\begin{align}
 \log\Bigl(\|\exp(Q_S/2+D')\|_{L^{p'}(V)}\Bigr)
 &\le \frac{\log(4/\epsilon)}{2p'}
       \min\{\operatorname{\sysr{rank}}Q_S,\Tr R/b\}
                  +\frac4\epsilon\Tr H .\label{eq:radialtrace}
\end{align}
Indeed $I-p'(R+2tH)\ge(\epsilon/4)I$ for $0\le t\le1$.
The log norm at $t$ is $-(2p')^{-1}$ times the log
determinant of this matrix. At zero use the chord of
$-\log(1-p'r)$ from $0$ to $b$ on each eigenvalue,
or just count nonzero eigenvalues. The derivative
is the trace of the inverse times $H$, bounded by
$4\Tr H/\epsilon$ without a commutation assumption.
Here $\Tr R\le C_{d_u}\sum_j\theta_j\chi_j$ since
$\|V\|$ is bounded and deleting columns only reduces
the trace of a positive square. Thus arbitrarily
many ordinary coordinates cost only their actual
tilt trace. Small cross covariances are still needed
for the complex densities in Lemma~\ref{lem:common}.

\paragraph{The selected short centres.}

For clarity the following estimates concern the scalar
mass correction and quartic with the constant-field values
subtracted by averaging on their legs. Use the real
reflection and conjugation symmetries and the six absolute
moments in cell units
\[
   \sum_{\text{relative sites}} |K|\,l^a\le P K_f^{-a},
      \qquad 0\le a\le6,
\]
in the normalization per unit cell area, where $l$ bounds
all pair displacements of the tuple and $K_f=T^{-29/64}$.
For the quartic this follows by convolving the anchored
thermal moments with the low filters, since $\eps\le C/K_f$.
For its one contraction multiply first by the absolute
supremum of the high line and keep the moments of the
remaining displacements. The other quadratic here is the
filtered static residual after cancellation of $\Pi_M$.
It has the filter moments with the constant coefficient
in the rescaled units. A
kinetic quadratic already put in the Gaussian is excluded.

On regular sites use a smooth radial saturation equal to
the identity on the regular test and zero out the holes.
Take the saturation bounded by $C R_{\mathrm{el}}$ with
bounded Lipschitz constant. The quadratic difference is
$-|a-b|^2/2$. For the quartic use
$\Re(a_1 a_2\bar a_3\bar a_4)-\frac14\sum |a_j|^4$.
Its value and all first real derivatives vanish on the
diagonal, by direct differentiation. Thus it is bounded
by $C R_{\mathrm{el}}^2\max_{j,k}|a_j-a_k|^2$. For tuples
of diameter at most one cell sum over all centres of
the distinguished leg in cell $i$ to obtain one exponent
$v_i$. Telescoping along coordinate paths of length $l$
and Cauchy--Schwarz give a square sum with measure $h^2$
at most $Cl^2\int_{i^+}|\nabla_h\phi|^2$ for the original
unsaturated field. For a jump into a hole use the crude
fourth-power bound on a strip of area $Cl$ instead.
Indeed for nonzero displacement $h\le l$, and a fixed
enlargement meets only a bounded number of cell sides.
For the rest the Lipschitz estimate applies. Consequently
\begin{align*}
 |v_i|&\le P\biggl(T^{7/8}\int_{i^+}|\nabla_h\phi|^2+
                                              T^{25/64}\biggr)=:V_i,\\
 |\e^{-v_i}-1|&\le T^{1/16}\exp(2T^{-1/16} V_i).
\end{align*}
The powers are $R_{\mathrm{el}}^2 K_f^{-2}$ and
$R_{\mathrm{el}}^4 K_f^{-1}$. On tuples of diameter greater
than one, the third diameter moment of the absolute row
is at most $C P R_{\mathrm{el}}^4 K_f^{-6}$ by the sixth moment.
There is just one selection of $\e^{-v_i}-1$ per centre.

\paragraph{Distinct arguments in smooth reads.}

Here is the position bound used when substituting the
exterior monomials. At one target group all saturated
slots there, and take each short centre with its own
whole stencil. Use the same partial mean throughout that
stencil. Choose fixed Gevrey-two saturation and threshold
profiles, with the cell maximum replaced in the threshold
by the normalized $L^q$ norm for even $q\asymp1+\ell_T$.
The two maxima are comparable since there are at most
$T^{-C}$ points. In directions of local norm at most
$R_{\mathrm{el}}$, the $k$th differential of a normalized
read is bounded by
\[
 b_i (C k)^{Ck} P^k,\qquad k\ge1 .
\]
For a saturation normalized by $R_{\mathrm{el}}$ this follows
by the chain rule on a bounded rescaled support. For the
norm on the transition, differentiate the $q$th power
using H\"older, obtaining at order $a\le q$ a factor
$q^a$ times the norm to power $q-a$. In the outer root
the corresponding powers cancel except for degree $1-k$,
bounded in rescaled units. The cutoff is constant near
zero. For $r$ slots at one cell the extra assignment
factor $(1+r)^k$ is at most $\e^{1+r}k!$ and $C^r$
is charged to the radius of the exterior series.
For a short factor write the quartic difference by its
second differential along the segment from the diagonal.
Each of the two differences, after differentiating, is
bounded by differences of the directions and of the
original field with the same derivative constants.
This follows by subtracting one argument at a time
and using one more derivative on the saturation.
The path estimate above therefore adds only
$P T^{7/8}R_{\mathrm{el}}^2$ to $V_i$ in the differential bound.
The exponential rule and $v^j\le j!\,T^{j/16}
\exp(T^{-1/16}v)$ for $v\ge0$ retain
$b_i=T^{1/16}\exp(C T^{-1/16}V_i)$, with the indicated
addition, for every selected short factor. The other
bounded reads have $b_i$ a fixed constant after the
slot weights. For a threshold complement its support
condition remains in the estimate of the value or the
differentiated transition at the partial mean.

Fix all classifications. At a given target multiply the
linear input and the already chosen bounded input from
cell $j$ by the same scalar $t_j$ throughout the stencil.
This switches every occurrence without differentiating
a truncation. For the resulting read $g$ we have exactly
\begin{equation}\label{eq:switchread}
 g(\mathbf 1)=\sum_I\int_{[0,1]^I}
     \biggl(\prod_{j\in I}\partial_{t_j}\biggr)
                    g(t_I,0)\,\dd t_I .
\end{equation}
Apply evaluation at zero plus integration of the first
derivative once in each variable. The empty set gives
$g(0)$. Here $t$ denotes switches, independent of the
radial coordinates. Write $E_j=E_\alpha e_j$ and
$tb=(t_j b_j)_j$. The deterministic field at the target
before saturation, in the units of $w$, is
\begin{equation}\label{eq:facefield}
 \sum_j t_j\Big(I-\sum_{a:\,j\notin K_a}P_c\chi_a\Big)E_j w_j
 +\sqrt u\,\Big(I-\sum_a P_c\chi_a\Big)l_{tb}.
\end{equation}
Indeed $E_\alpha(tb)$ cancels in $f_{tb}+E_\alpha(tv-tb)$.
Subtract the translations of \eqref{eq:collarmean} with
these same inputs. On the inner plateau the surviving
columns are exactly those with $j\in K_a$, including
when some switches vanish.

Consider the face $t_{I^c}=0$. Even for its tangential
derivatives the zero test through $.445R_0$ in $b_j$
is needed only at $j\in I$. The equation in
Lemma~\ref{lem:boundedcentre} depends on holes only
through $tb$, so internal tree vertices require no tests.
A translation can contribute only within $.25R_0+O(1)$
of its own star, which also determines $K_a$. Thus a
star with its exclusion neighbourhood disjoint from
the target stencil and $I$ cannot change the read.
Both radii fit inside $R_0/2$ for large $R_0$.
This holds through two connection derivatives since
the geometry is fixed and the extension kernels are
independent of the hole list.

For a partition of $I$ into $k$ nonempty parts
the chain rule gives the $k$th differential on $k$
shift derivatives, one per part. Expand just these
vectors in trees. In an ordered
list of trees the marked leaves recover both the parts
and their union, so there is no further subset sum.
At multiplicity $r$ the choice to mark none or one
of the occurrences costs at most $1+r\le2^r$, covered
by the reserved vertex weight. A linear column has
just its own source as mark. Source tests and prescribed
collars stay on the corresponding supports.

Choose one marked input from each tree. The paths to
these distinct sites have total length at least
$c k^{3/2}-Ck$ by counting sites in disks. A fraction
of their exponential weights absorbs $(Ck)^{Ck}$.
In the product a linear source $j$ occurs at most once
at any target, with bounded multiplicity for the fixed
stencils. For $l$ occurrences the opposite count of
target sites about $j$ thus gives $c l^{3/2}-Cl$.
Since
\[
 \sup_x |x|^l\e^{-T^\nu x^2}
               =(l/(2\e T^\nu))^{l/2},\qquad 0<\nu<1/32 ,
\]
another fraction absorbs $l^{l/2}$. Each derivative
has the factor $P/R_{\mathrm{el}}$ when applied to an
unscaled input. More precisely, for a product over a
set of targets $\mathcal I$ let $k_i$ count its vectors
at $i$, and $L'$ the total number of tree vertices
plus the sum of path lengths with multiplicities.
After extracting the $b_i$ once each and one tilt
$\exp(T^\nu x_j^2)$ per used source, the numerical
majorants $c(\mathcal T)$ of the lists satisfy
\begin{equation}\label{eq:switchcost}
 \sum_{\mathcal T}c(\mathcal T)\,
    \e^{aL'} T^{-\sigma\sum_i k_i}
    \le C_m^{|\mathcal I|},\qquad
       0\le\sigma<1/64-\nu/2 .
\end{equation}
Indeed each vector contributes at most one linear
power. After both length allowances the remaining
column and tree sums with small $a>0$ cost a fixed
constant per vector. Sum the ordered lists geometrically
at each target with ratio $C_m P T^{1/64-\nu/2-\sigma}$.
It tends to zero, in particular for $\nu=\sigma=1/128$.
The stability costs in $b_i$ are estimated separately.

The numerical majorant can be chosen as a product of
one factor per target. To see the order of the bounds,
write $l_j$ for the number of linear powers at $j$ and
$L_i'$ for the length including vertices at $i$. For
any sufficiently small fixed $\epsilon>0$ the second
distance count first gives
\[
 \prod_{j:l_j>0}l_j^{l_j/2}
 \le C_\epsilon^{\sum_i k_i}\exp(\epsilon\sum_i L_i').
\]
Indeed each selected linear column contributes its
distance to just one source count. Assign the right
side and $T^{-\nu k_i/2}$ target by target. The remaining
series at each target is the geometric sum just proved.
The product concerns the numbers after the common tilt.
It would be invalid to extract a separate exponential
in $x_j^2$ for every visit to $j$.

When several objects share one such read, keep their
common cell in all of them and assign the added paths
to one incident object by a fixed order. They already
meet there. For an original support $X$ including
the target stencils, let $X'$ include its assigned
paths of total length $L'$. Then $|X'|\le|X|+C_0L'$
and no new connected piece is created. If
$b C_0\le a/4$ and $\lambda_0=a/(4C_0)$,
\begin{equation}\label{eq:readpath}
 \one_{\{z\in X'\}}\e^{b|X'|}
 \le \e^{b|X|+aL'/2}\sum_{i\in X}\e^{-\lambda_0\dist(i,z)} .
\end{equation}
Some $i\in X$ is within $C_0L'$ of $z$ whenever
the left side is nonzero. Thus after the target sums
a rooted row at $z$ costs at most $C(1+\lambda_0^{-2})$
times the original rooted bound including the fixed
allowances per target. This follows by summing $i$ on
the torus. Half the length exponent remains for fixed
moments. The argument does not fill the gaps between
different pieces of $X$.

\begin{lemma}\label{lem:tilt}
For the preceding errors one common form in
Lemma~\ref{lem:common}, expressed before whitening, is
a sufficiently large fixed multiple of
\begin{align*}
 & P T^{13/16}\sum_{\dist(i,\mathcal B)\le .412R_0}
                       \int_{i^+}|\nabla_h\xi|^2
       +\frac{s_{\mathrm{rad}}^2}{1+\ell_T}\sum_{i\in D}\|\xi\|_{2,i}^2\\
 &\quad + C_m(T^\nu P^C+R_0^{-1}+s_{\mathrm{rad}}^2)\sum_{i\in D}x_i^2
       + T^{-C}\e^{-c'R_0}\sum_{i\in D}\|\xi\|_{2,i}^2 .
\end{align*}
Here $P$ may be enlarged. Its norm in the fixed whitened
marginal is $o(s_{\mathrm{rad}})$ and its trace is at most $F^C b_*$.
On the other side of the assignment use only actual
centres and endpoints, with the analogous trace cost per
used cell. This assertion concerns the small errors, with
the exterior radial return estimated separately.
\end{lemma}
\begin{proof}
For targets $\mathcal D$ of bounded multiplicity let
$u_i$ be their deterministic partial means in
\eqref{eq:switchread}, each with its own set $I_i$ and
parameters. Simultaneously,
\begin{equation}\label{eq:partialrows}
 \sum_{i\in\mathcal D}\|u_i\|_{i,+}^2
 \le C_m|\mathcal D|+
 C_m\sum_j x_j^2
         \sum_{i\in\mathcal D:\, j\in I_i}\e^{-c\dist(i,j)} .
\end{equation}
Indeed the bounded trees cost $C_m$ per target even
on partial inputs. For the linear part use Cauchy--Schwarz
with the exponential row of \eqref{eq:shiftlap} before
summing targets. On any stencil at most one collar
translation acts, and $P_c\chi_a$ preserves the bound
by the product rules and bump estimates. Thus the inner
sum is bounded uniformly in $j$, and its sum over $j$
is at most $C|\mathcal D|$. In the short exponent
$T^{-1/16}T^{7/8}=T^{13/16}$, so the resulting cost
per reached radial source fits the stated form.
Use a single partial mean on both ends of a difference.
Gradients of the fluctuation keep their full stencil
on one side by the overlap and have bounded multiplicity.

For a gradient test the constrained inverse quadratic
is bounded by the unrestricted inverse on the complement
of constants, by the variational formula since gradients
annihilate constants. The gradient covariance thus has
bounded operator norm and trace per unit area at most
\[
 C B^{-2}\sum_{p\ne0}(1+\alpha\lambda_h(p))^{-1}
       \le C\alpha^{-1}(1+\log(1/h))\le P T^{-3/4}.
\]
The middle bound follows by dyadic annuli, using
$\lambda_h(p)\ge c|p|^2$ on the primary zone. The last
uses the bulk choice of $\Lambda$. Hence this part of
the trace costs $P T^{1/16}$ per cell. Point variances
are $O(1+\ell_T)$ by the cell evaluation of
Lemma~\ref{lem:hole} and the constrained Poincar\'e
inequality. The $L^2$ covariance has bounded norm by
the same gap. The radial covariance has bounded norm
at fixed $d_u$. All these estimates pass to the indicated
marginals by restriction. Finally
$T^{-C}\exp(-c'R_0)$ beats any fixed inverse mesh power.
Together with $|D|\le C R_0^2 b_*$ this proves both
claims. No multiplicity from the number of monomials
has entered the form.
\end{proof}

\needspace{7\baselineskip}

\subsection{The large-field bound}\label{loc:10.7}

There are two orders of operations to distinguish. For each
fixed choice of directions we first integrate with one common
quadratic error, including the contributions of all collars.
For the angular integration we need a sum of bounds, each
uniform in the directions read by its own coefficient. We
explain the passage between the two estimates.

\subsubsection{Absolute coefficients at fixed directions}

Fix the actual failed cells and the stars they determine.
Put $C=\bigcup K_a$ and write $X$ for their restrictions
as in Lemma~\ref{lem:common}. Write
$R_a(X,n)=\mathcal T_0-\mathcal T$ for the localized
exponent of Proposition~\ref{prop:onecore} and
$\mathcal D=\bigcap_a\mathcal D_a$. In this subsection
$\psi$ denotes the two signs of the fields on the holes
only. A holomorphic coefficient $F_\gamma(\psi)$ need
not be holomorphic in any of the thresholds.

\begin{proposition}\label{prop:angles}
Use the fixed list above. Assume $F_\gamma$ is holomorphic
in both signs throughout the indicated increment balls.
Suppose the coefficients and
nonnegative scalar weights satisfy, for physical core
fields with the threshold bounds relaxed by one,
\begin{equation}\label{eq:fixedholes}
 \sum_\gamma w_\gamma |F_\gamma(\psi+\Delta)|
 \le W \exp\biggl((1-2s)\sum_a D_{a,0}(\psi)^2+F^C b_*\biggr),
        \qquad \|\Delta\|_\infty\le1 .
\end{equation}
The increments in the two signs are independent.
Let $A_*$ be a common positive quadratic of relative
norm $o(s)$ and trace at most $F^C b_*$ in the product
of the original core marginals $\gamma_0$. Then
\begin{align*}
 &\sum_\gamma w_\gamma \sup_n
 \int \one_{\mathcal D}|F_\gamma(\Phi|_{\mathcal B})|
               \exp\biggl(\sum_a R_a(X,n)+A_*[X]\biggr)
                         \dd\gamma_0(X)\\
 &\hspace{20mm}\le W
       \exp\bigl(-c_m s R_{\mathrm{el}}^2 b_* /(1+\ell_T)\bigr).
\end{align*}
Here $\Phi$ agrees with $\Phi^a$ on each $N'_a$. Polynomial
weights of fixed degree in the core coordinates are also
allowed at a fixed-$T$ cost independent of the volume
for prescribed positions.
\end{proposition}
\begin{proof}
For each core site complexify its angle on the disk of radius
$r_i=cT^{a_0}/(1+\sqrt u+|x_i|)$ with $a_0$ a sufficiently large
fixed number. The two signs acquire opposite phases.
By Lemma~\ref{lem:boundedcentre} the change of the field
from any centre to a point of its disk, or from the real
part to that point, is at most $C_m T^{a_0}$ simultaneously,
by summing the exponential row. For fixed $X$ apply the
submean inequality on each disk to the modulus of the
holomorphic coefficient. This inequality follows from
Cauchy's formula by averaging the circle radii with the
area weight.

Before enlarging the disks compare the real majorant at
the centres with its value at the real parts in the disks.
The tests there can be relaxed by one. With $G$ the sum
of the positive kinetic and mass squares in $-R_a$ over
all cores, the change in the upper bound for the exponent
is at most
\[
  \epsilon G+C_m\epsilon^{-1}T^{2a_0}\sum_a |K_a|.
\]
This follows by polarization and the energy column
estimate, since each input change is $O(T^{a_0})$.
The purely radial part is unchanged. The form $G$ is
bounded by $C_m\sum_a |K_a|$ plus a common quadratic
in the real variables independent of the angles. For
example use $C_m\sum_{i\in C}x_i^2$ for the mean part
by the column bound, and the sum of the actual local
mass squares of $\xi$ for the rest. The latter has
bounded relative norm and trace at most
$C_m(1+\ell_T)|C|$. Take $\epsilon=T^{a_0/2}$.

Now enlarge each disk to a full periodic angle strip of
height $2r_i$. Its normalized uniform measure costs at
most $C/r_i$ relative to the normalized disk in this
upper bound. Change imaginary variables to $r_i t_i$
with $t_i\in[-1,1]$ so that the integration domain and
probability on the angles are independent of $X$.
In particular the bound no longer depends on the
centres of the original disks. With
$\delta_T=s_{\mathrm{rad}}^2/(1+\ell_T)$ use
$\log(1+|x|)\le C+\tfrac12\log(1/\delta_T)+\delta_T x^2$.
Thus
\[
 \prod_{i\in C} C/r_i
 \le\exp\biggl[C_{a_0,m}(1+\ell_T+\log(1/s_{\mathrm{rad}}))|C|
                               +\delta_T\sum_{i\in C}x_i^2\biggr].
\]
The bounded radial covariance makes this tilt
$o(s)$ even for fixed $s$. The same estimate pays fixed
polynomial factors, using the point variances for fine
evaluations and an extra $o(s)$ positive tilt. Thus one
can take each supremum separately and then sum under the
common integral. Use \eqref{eq:fixedholes} at the new
real parts. Lemma~\ref{lem:hole} applies there with the
enlarged fixed upper constant in the displacement test,
chosen at the outset. The lower threshold is still
at least $c'R_{\mathrm{el}}$. The resulting coefficient of
$\sum\widetilde D_a^2$ is at most
$(1-2s)(1+C_m/R_0)\le1-3s/2$.

To apply the one-core proof with margin $s/2$, lift each
core marginal to its own independent copy of the full
reference. Pulling back $A_*$ and the additional common
tilts by the direct sum of the restriction coisometries
preserves the operator and trace bounds. These tilts
can couple different copies. The untilted quadratic
and determinant estimates add over the copies. The
positive tilt reduces the full quadratic by a relative
$o(s)$ and the logarithmic determinant cost is bounded
by its trace times $C_m$. The squared norm of the
translated minimum is at most $C_m\sum_a|K_a|$ as in
the one-core proof. Apply concentration to the single
function $(\sum_a\widetilde D_a^2)^{1/2}$. Its squared
Lipschitz constant is bounded by the maximum in
\eqref{eq:lip} times $1+o(s)$, by the reverse triangle
inequality for a Euclidean vector and the direct sum
energy. Write $D$ for this function under the
translated, tilted Gaussian. Its second moment is
at most $C_m\sum_a |K_a|$ by the pointwise tail
estimates of that proof. To see the remaining
margin explicitly, its squared Lipschitz bound is
at most $1+s/8$ for small $T$. Since
$(1-s)(1+s/2)(1+s/8)\le1-3s/8$, the centred
tail estimate in Proposition~\ref{prop:onecore}
gives
\[
 \mathbb E\e^{(1-s)D^2}
 \le \frac{8}{3s}
       \exp\biggl((1+2/s)C_m\sum_a|K_a|\biggr).
\]
Indeed split $D$ into its mean and its positive
deviation for an upper bound and integrate the
tail of the squared deviation. This leaves
$\exp(-sD^2/2)$ on the joint threshold, which pays
all scalar costs since $\sum_a|K_a|\le C R_0^2 b_*$
and $s R_{\mathrm{el}}^2/(1+\ell_T)$ dominates each
fixed power of $F$.
\end{proof}

For the connected coefficients of Proposition~\ref{prop:restore}
we have the stronger hypothesis with $\mathfrak H_{8R_{\mathrm{inc}}}
F_\gamma(\psi)$ in place of the shifted modulus in
\eqref{eq:fixedholes}. In this case the conclusion
keeps $\mathfrak H_{2R_{\mathrm{inc}}}$ with a separate
angular supremum for each monomial. In fact even
$4R_{\mathrm{inc}}$ on the input suffices. Apply the proof
to a finite sum of derivatives, each at its own
angles. At the common strip point the shift from its
real part costs at most one. Sum there by
\eqref{eq:holealgebra}, since $2R_{\mathrm{inc}}+1\le4R_{\mathrm{inc}}$,
and pass to all orders by monotone convergence.
This avoids any cost per site in a hole. The coefficients
after summing failures are holomorphic in the increments
since the denominator is independent of every hole
argument and the numerator is a locally dominated
integral of entire functions. Indeed only $p_\eta$ in
\eqref{eq:Zpair} is polynomial. For the high synthesis $R_I$
in normalized variables the real quadratic exponent,
including the Gaussian, is
\[
 -\|(1-R_I^*R_I)^{1/2}X\|^2
 -\sum_Q\Re(1/(gH_Q))|(R_I X)_Q|^2
 \le -c_{M,T}\|X\|^2,
\]
with $c_{M,T}=\min(1,\min_Q\Re(1/(gH_Q)))>0$.
On compact sets the extra exponent is bounded above
by $C_{M,T,K}(1+\|X\|)$. Volume uniformity is unnecessary
for this holomorphy argument.
No supremum of separate Taylor coefficients has been
taken before \eqref{eq:fixedholes}. For several connected
parts use the bound for a prescribed partition and charge
each star once. The sum over partitions with their
positional weights is a further operation.

\paragraph{Order of the two comparisons.}

For each fixed exterior monomial and its supporting sets,
the complex covariance comparisons for the radial and
constrained fields are performed on separate products.
The two real probabilities obtained by taking moduli
are independent across the two kinds of fields. First
fix \emph{all} radial variables and apply the conditional
proof of Lemma~\ref{lem:common} on the constrained
variables with $p_\xi=2$. In particular the exterior
bound may depend on the fixed radial variables. Hold
$X_\xi$ in its resulting integral and apply the radial
comparison with $p_x>1$ sufficiently close to one for
Lemma~\ref{lem:radialreturn}. This gives, for an exterior
factor depending only on the two exterior restrictions,
the norm
\[
 \Bigl(\mathbb E_{Z_x}
   \big(\mathbb E_{Z_\xi}|g(Z_x,Z_\xi)|^2\big)^{p_x/2}
                                              \Bigr)^{1/p_x}.
\]
More generally after the first norm any dependence on
the intervening radial cells must be bounded by the
common radial errors before taking the second norm.
The estimates in Lemma~\ref{lem:tilt} are of this form.
Mixed positive quadratics are dominated by twice the
sum of their diagonal blocks. The two resulting majorants
on $X$ are therefore fixed across all choices of exterior
monomials. Apply Proposition~\ref{prop:angles} only now,
with the remaining scalar exterior costs in $w_\gamma$.
This conclusion requires the stated bounds on those costs.

At no stage is a fixed power greater than one required of
the integrated core factor. For example for independent
real standard $X,Y$ and $0<s<1$, the integral of
$\exp((1-s)(X+Y)^2/4)$ is $s^{-1/2}$. Integrating first
in $Y$ gives $\sqrt{2/(1+s)}\exp((1-s)X^2/(2(1+s)))$.
Its $p$th moment fails for $p\ge(1+s)/(1-s)$.
This elementary obstruction persists however small the
number of exceptional cells.

\begin{estimate}\label{est:cores}
For a prescribed list of $b_*$ failed cells the integration over
their enlarged regions, with the coefficients normalized as in
\eqref{eq:fixedholes}, costs at most
\[
       \exp[-c_m s_*R_{\mathrm{el}}^2 b_* /(1+\ell_T)] .
\]
The estimate is on the sum of the suprema in the directions of
the integrated coefficients.
\end{estimate}
\begin{proof}
The return to zero in the collar of Lemma~\ref{lem:hole}
costs a relative $C_m/R_0$, so that
$(1-2s_*)(1+C_m/R_0)\le1-3s_*/2$. Use the concentration estimate
of Proposition~\ref{prop:onecore} with this reserve. For different
regions the conditional Gaussians are compared on their actual
ranges by Proposition~\ref{prop:whiten}. Lemmas~\ref{lem:common}
and~\ref{lem:tilt} put the positive errors under one density.
The loss in its determinant is at most $\exp(F^C b_*)$, absorbed
since $F^C(1+\ell_T)=o(R_{\mathrm{el}}^2)$. Proposition~\ref{prop:angles}
performs the remaining change from fixed directions to separate
suprema by the submean inequality before the sum of the moduli.
\end{proof}

\clearpage

\section{Integration of the radial fluctuations}\label{loc:11}\label{app:d7}

At fixed directions we can now integrate the two remaining
variables of Section~\ref{loc:9}. Consider the logarithm obtained
by integrating the field of zero average when all the local tests
are regular. This logarithm depends on the radii, which are still
to be integrated. If one cell fails a test, all the terms of
the logarithm which require an ordinary fluctuation in that
cell have to be removed. What if a term requires such a fluctuation
in two failed cells? The answer is particularly simple if the
division is made before we expand the radial integral.

\needspace{7\baselineskip}

\subsection{The regular region}\label{loc:11.1}

We first carry out the integration of the fluctuations with
zero cell average on the whole torus. This gives a common
denominator for all the exceptional regions. We determine its
dependence on the bounded extension before specializing to any
particular list of failed tests.

\paragraph{The ordinary fluctuation integral.}

Write $d=d_u$ locally and use the exact $u$ and $c_\nabla$.
For a bounded deterministic shift $f$ put
\begin{align*}
 U_i(f)=2\lambda_4d^2\int_{C_i}\big[&
 (f\cdot f-1){:}|\xi|^2{:}+2{:}(f\cdot\xi)^2{:}\\
 &+2u^{-1/2}{:}(f\cdot\xi)|\xi|^2{:}
                         +(2u)^{-1}{:}|\xi|^4{:}\big].
\end{align*}
The dots are the bilinear extensions of real scalar
products. Colons still use the plane complex variance
$D_u$ with multiplier $(d^2+c_\nabla B_\alpha)^{-1}$
in cell units. Expanding \eqref{eq:actualL} at $F_v=f_b$
gives $\exp(-U_i(f_b))$ after extracting the deterministic
potential. Denote by $P_i(f)=\tfrac12\int_{C_i}(f\cdot f-1)^2$
the latter's normalized polynomial.

\needspace{7\baselineskip}

\subsection{Wick ordering and the local potential}\label{loc:11.2}

\begin{lemma}\label{lem:localwick}
For each fixed $p_0<\infty$ with $p_0\ge1$ and fixed $R$
the following bounds hold for $u\ge1$ and small enough
$d$, uniformly in both mesh cutoffs. For complexified
shifts with $\|f\|_\infty\le R$,
\[
 \|\exp(-U_i(f))-1\|_{p_0}
       \le C_{R,p_0}d^2(1+|\log(d)|)^C .
\]
For real $F$ of supremum at most $R$ and bounded $f_b$,
\[
 \log\bigl(\|L_i(F,b)\|_{p_0}\bigr)\le
 C_{R,p_0}-2\lambda_4ud^2P_i(F)
       + C_{p_0} u d^4\|N(F)-N(f_b)\|_{2,i}^2 .
\]
For arbitrary real $F$ and bounded $f_b$,
\begin{align*}
 \log\bigl(\|L_i(F,b)\|_{p_0}\bigr)
 &\le -cud^2(|Q_iF|-1)_+^2+C_{p_0}u d^4\\
 &\quad+C_{d,p_0}\big[1+\log^2(2+u)+
                              \log^2(2+\|F\|_{\infty,i})\big].
\end{align*}
Constants include the fixed bound on $f_b$. The last
two upper bounds hold with enlarged constants and
possibly reduced $c$ on balls of radius $u^{-2}$ about
these real shifts, measuring the right sides on the
real centres. For a real fraction of the exponent in
$[0,1]$ one can multiply the corresponding log bound
by that fraction.
\end{lemma}
\begin{proof}
\emph{The subtraction at a smoothing radius.}
Suppress the common $1/c_\nabla$ in the constrained
covariance temporarily. For $R_1=(1+B_\alpha)^{-1}$ and
$G_1$ its conditional covariance at zero cell averages,
\[
 G_1=R_1-R_1Q^*(QR_1Q^*)^{-1}QR_1,\qquad
 G_\alpha-G_1=G_1(I+G_\alpha)G_1 .
\]
For the first identity apply the conditioning formula of
Lemma~\ref{lem:means} with precision $I+B_\alpha$.
The second follows by
diagonalizing the compression of $B_\alpha$ to $\ker Q$.
The middle inverse in the first has bounded norm by
testing disjoint bumps. On a dyadic frequency annulus
of radius $2^j\ge1$ the column of $R_1$ has $L^2$ norm
at most $C2^{-j}$ and supremum at most $C$ by the
Fourier sum. The lowest disk costs $C$ in both norms.
A translation by $t$ adds a factor $C\min(1,2^j|t|)$
to both bounds. Interpolation gives uniform $L^8$ and
an $L^4$ translation estimate $C|t|^\kappa$ for some
$\kappa>0$. The two correction kernels are bounded and
H\"older in each variable by Cauchy--Schwarz on the
columns in $L^2$, the bounded middle inverse and the
constrained gap. In the second identity use the $L^2$
column estimates for $G_1$ obtained from the first.
All kernel norms needed below are on fixed cell boxes.

Use an even nonnegative normalized smoothing $S_r$ on
a ball of radius $r\le1/8$, sampled from a smooth bump
positive near zero, and use the identity if $r<h$.
On $C_i$ set $\xi_r=S_r\xi-Q_i S_r\xi$, subtracting
the constant on this cell only. The correction has
standard deviation at most $Cr$. Indeed on $\ker Q$
\[
 |Q_i(S_r-I)v|\le C r\|\eta_i\|_2\,\|\nabla_h v\|_2
\]
by telescoping the mesh translations, followed by
duality in the constrained energy. Its covariance with
a point is $O(r^\kappa)$ by the local translation bound
on columns and Cauchy--Schwarz with $\eta_i$. This
argument needs only bounded height of the averaging
density. The corrected field has exactly zero cell mean.

Let $c_r$ be the plane variance using $S_r$ without
the mean correction, restoring the kinetic prefactor
in both covariances. For $r<h$ use $c_r=D_u$ as well.
Frequency annuli give $c_r\le C(1+|\log(d)|+|\log(r)|)$.
The difference of actual and plane point variances is
at most $C(1+|\log(d)|)$ and changes under smoothing by
at most $C(1+|\log(d)|)r^\kappa$, decreasing $\kappa$
if necessary. To see the cancellation of the divergent
part, compare first at mass one in the $B_\alpha$ units.
The gradient of the periodic multiplier of $R_1$ is
bounded by $C(1+|p|)^{-3}$, by differentiating the
sine symbol. The multiplier of $S_r$ has modulus at
most one, differs from one by $C\min(1,r|p|)$ and has
gradient bounded by $C r(1+r|p|)^{-3}$. The latter
bound and the decay $C_k(1+r|p|)^{-k}$ follow by discrete
summation by parts on the normalized bump and its first
coordinate moments, since the $\ell^1$ norms of their
$k$th differences in lattice steps are $O((h/r)^k)$
and $O(r(h/r)^k)$. The grid discrepancy is bounded
by the grid spacing times the sum of areas times
suprema of the gradient over grid squares. For $R_1$
this is bounded, and for $R_1(|\widehat S_r|^2-1)$
it is $O(r(1+|\log(r)|))$, by summing the annuli below
and above $1/r$. Changing only the plane mass from
$c_\nabla$ to $d^2$ costs $C(1+|\log(d)|)$ below unit
frequency and a tail bounded by $C(1+|p|^2)^{-2}$ above.
The same estimates with the smoothing difference give
the asserted change. The two correction kernels and the
mean correction were already bounded above.

\paragraph{Integrated Wick monomials.}

For a mesh integral on a cell of a monomial of degree at
most four, with deterministic coefficient bounded by one,
let $V,V_r$ denote its values ordered with $D_u,c_r$
on $\xi,\xi_r$. Then for $p\ge2$,
\begin{equation}\label{eq:smoothing}
 \|V\|_p+r^{-\kappa'}\|V-V_r\|_p
               \le C p^2(1+|\log(d)|)^C
\end{equation}
for some $\kappa'>0$. Indeed reorder at the actual
covariances by expanding the Gaussian generating
exponential. Each diagonal pair contributes a variance
difference just estimated, with the factor $1/2$
for a real component. In the squared $L^2$ norm of
the remaining ordered integral, at most four kernels
join the two copies. For the difference telescope
the changed products, also using the mixed covariance
of $\xi,\xi_r$. Every changed kernel costs $O(r^\kappa)$
in local $L^4$ by the column estimates. H\"older bounds
the integral, and taking a square root reduces the
power. To pass to $L^{2q}$ for integer $q$, represent
a homogeneous ordered polynomial of degree $k$ by
its symmetric coefficient tensor on independent real
standard Gaussians. The squared $L^2$ norm is $k!$
times its squared tensor norm by Wick pairing.
In the $2q$th moment all pairings go between distinct
ordered copies. Each contraction is bounded by the
product of the tensor norms, by merging two tensors
along all their common indices and using Cauchy--Schwarz
at each merge. There are at most $(2kq)^{kq}$ pairings.
Taking roots and rounding the exponent up proves
\eqref{eq:smoothing} since $k\le4$.

\paragraph{Uniform exponential moments.}

At the smoothing, completing the quartic against the
cubic gives for bounded complex $f$
\[
 \Re U_{i,r}(f)\ge
   -C_R d^2\biggl(1+c_r^2+\int_{C_i}|\xi_r|^2\biggr).
\]
Indeed $u^{-1/2}|\xi_r|^3$ is bounded by an arbitrarily
small fraction of $u^{-1}|\xi_r|^4$ plus $C|\xi_r|^2$,
and the Wick quadratic from the quartic is paid by
another such fraction plus $C c_r^2/u$. The linear
contractions are bounded by $C_R(c_r^2+|\xi_r|^2)$.
The last integral after centering has an exponential
moment at a positive fixed parameter. Its covariance
has bounded norm and bounded squared Hilbert--Schmidt
norm by the row estimates. In its eigenvalue product
the linear term of the logarithm cancels on centering.
The mean is at most $C(1+|\log(d)|+|\log(r)|)$.

At threshold $t\ge1$ choose $r=\exp(-b\sqrt t/d)/8$.
First take $b$ small, then $d$ small, so the deterministic
loss including the mean is at most $t/4$. The centred
tail costs $C\exp(-ct/d^2)$. In \eqref{eq:smoothing}
take $p=\lceil At\rceil+2$ with $A$ fixed and large.
The ratio of the error norm to $t/2$ is at most
$C_{A,R} d^2(1+|\log(d)|)^C t\exp(-\kappa' b\sqrt t/d)$,
uniformly small as $d$ decreases. Thus the negative tail
of $\Re U_i$ decays faster than any prescribed fixed
$\exp(-A' t)$ after choosing $d$ for this $A'$. The
error is zero below the mesh. Integrating the tail
and applying H\"older to
$|\exp(-U_i)-1|\le |U_i|(1+\exp(-\Re U_i))$ gives
the first assertion. The deterministic identity
\[
 L_i(F,b)=\exp\biggl(-2\lambda_4ud^2P_i(F)-U_i(F)
    -4\lambda_4d^2\sqrt u\int_{C_i}(N(F)-N(f_b))\cdot\xi\biggr)
\]
and the Gaussian linear moment give the second. On a
bounded complex ball of radius $u^{-2}$ the change in
the deterministic exponent is $O_R(d^2/u)$ and the
additional squared linear cost is $O_R(d^4/u^3)$
after doubling the original quadratic allowance by
$\|A+\Delta N\|^2\le2\|A\|^2+2\|\Delta N\|^2$.

For an arbitrary shift set $y=\sqrt u F+\xi_r$. The
ordered numerator at $y$ is
$(y\cdot y-u)^2-4c_r\, y\cdot y+2c_r^2+2uc_r$.
For $y=y_1+\ii y_2$,
\[
 \Re (y\cdot y-u)^2\ge
 \tfrac34(|y_1|^2-u)^2-C(u|y_2|^2+|y_2|^4)
\]
by expanding the square and using Young's inequality.
The last three terms of the ordered numerator, after
division by $u$, cost a further fraction of the square
plus $C(c_r+c_r^2/u)$ for $|y_2|\le C u^{-3/2}$.
Jensen on $z\mapsto(|z|^2-1)_+^2$ with $Q_i\xi_r=0$
therefore retains $cud^2(|Q_i F|-1)_+^2$, decreasing
$c$ to allow the real perturbation of size $u^{-2}$.
For $A=(2+u)(2+\|F\|_{\infty,i})$ use
$r=c_1 A^{-C_1}\exp(-b\sqrt t)$. The polynomial loss
in \eqref{eq:smoothing} is at most $C_d A^{C_2}$ by
expansion of the shifted numerator. Choose $C_1$ large
so $\kappa'C_1>C_2$, then $b$ small so the deterministic
loss is at most $C_{d,p_0}(1+\log^2(A))+t/4$.
With $p=\lceil 8p_0 t\rceil+2$ and $c_1$ sufficiently
small the error norm divided by $t/2$ is at most
$1/2$, since $t\exp(-\kappa'b\sqrt t)$ is bounded.
Integration and a separate H\"older estimate on the
linear source of \eqref{eq:actualL} give the third
assertion. The fraction statement follows by H\"older
between powers zero and one.
\end{proof}

\needspace{7\baselineskip}

\subsection{The regular logarithm}\label{loc:11.3}\label{app:d6}

\subsubsection{One denominator for every list of holes}

At fixed radii and directions let $b^0=p(v)$ on all
cells, and $b^\sigma$ be this argument set to zero on
the interior $I$ of the prescribed list $\sigma$.
Use
\[
 H_i(b)=\e^{-U_i(f_b)},\qquad h_i(b)=H_i(b)-1,\qquad
 D(b)=\mathbb E_\xi\prod_i H_i(b) .
\]
This $D$ denotes an integral, distinct from the fixed
region used in the covariance comparison. The common
denominator will be $D(b^0)$, including its dependence
on \emph{all} radii. We first give its local logarithm.

\paragraph{Products in a component.}

Let $X$ be real standard Gaussian and $P_iX$ the
separately whitened cell restrictions, $P_iP_i^*=I$.
The norm of the matrix with blocks $P_iP_j^*$ is at
most a fixed $p_g$ by Proposition~\ref{prop:whiten}
for separated pairs, and the bound one on the remaining
blocks. The same holds for bounded multiplicity of
fixed stencils with a changed constant. For nonnegative
functions,
\[
 \mathbb E\prod_i f_i(P_iX)
    \le\prod_i(\mathbb E f_i(P_iX)^{p_g})^{1/p_g}.
\]
Indeed let $U_t$ be convolution with the Gaussian of
covariance $tI$ and $v_i=\log\Bigl(U_t(f_i^{p_g})\Bigr)$. For
$V=\exp(\sum_i v_i(P_ix)/p_g)$ the heat equation gives
\[
 \frac{2\partial_t V-\Delta V}{V}
 =\sum_i|\nabla v_i|^2/p_g-
                  \biggl|\sum_i P_i^*\nabla v_i/p_g\biggr|^2\ge0 .
\]
Integrate the derivative of $(U_{1-t}V)(0)$ from zero
to one, first for positive smooth functions bounded
above and away from zero. Truncation and approximation
in the individual Gaussian spaces, followed by Fatou,
give the assertion. This proof works in each component
and in their product. In particular for an exterior
$L^2$ estimate on a product the individual exponent
$2p_g$ suffices, up to fixed H\"older enlargements.

\begin{proposition}\label{prop:ordinarylog}
For small enough $d$ the real logarithm of $D(b)$ for
$|b_i|\le3/2$ admits an expansion
\[
 \log\bigl(D(b)\bigr)=\sum_\tau \ell_\tau(b),\qquad
 \sup_j\sum_{\tau:\, j\in T_\tau}
        \e^{a|T_\tau|}\sup_b|\ell_\tau(b)|
       \le C\epsilon_d,\qquad
 \epsilon_d=C d^2(1+|\log(d)|)^C .
\]
Here $a>0$, $T_\tau$ contains all input sites, occupied
fluctuation cells $I_\tau$ and filled connecting paths.
One may keep multiplicities in the length and the sum
of absolute input derivatives of any prescribed fixed
order after reducing the weights. Only $I_\tau$ is used
for Gaussian exclusions. In suppressing an arbitrary
set of $h_i$ in the integral, retain precisely the terms
whose $I_\tau$ avoid that set.
\end{proposition}
\begin{proof}
Choose the constrained proximity radius $R_\xi$ in
\eqref{eq:crossradius} large at a fixed exterior
exponent, independently of small $d$. For each cell
expand $\exp(-U_i(f))-1$ at $f=0$ on a complex ball of
radius $R$ larger than $4\e$ times the weighted row
of $f_b$ in Lemma~\ref{lem:boundedcentre}. That row
has a fixed upper bound before reducing $d$.
Lemma~\ref{lem:localwick} and multilinear polarization
give $\epsilon_d(\e/R)^l$ for the degree-$l$ coefficient
in the individual Gaussian norm. The constant term
is included. Substitution of the input trees thus
costs at most $2\epsilon_d$ per occupied cell, with
a spare exponential in the degree and lengths.

Expand $\prod(1+h_i)$ and group the occupied cells at
distance less than $R_\xi$. For the resulting components
$U_i$ use the analytic Gaussian density with covariance
$I+B(z)$ of \eqref{eq:crossradius}, in the product marginal
coordinates. Its branch at zero is fixed by continuity.
The earlier modulus formula and the conditional density
calculation with zero mean show that its $L^2$ norm
relative to the product is at most
$\exp(C\|B(z)\|_{\mathrm{HS}}^2)$. Cauchy's formula and the
preceding product estimate therefore bound the integrated
coefficient of $\prod_{i<j}z_{ij}^{k_{ij}}$ by
\[
 (2\epsilon_d)^n\exp(C\e^{-cR_\xi}n)
    \prod_{i<j}\exp(-c_0 k_{ij}\dist(U_i,U_j)),
 \qquad n=\sum_i |U_i| ,
\]
summing the local tree bounds. A positive power joins
the two components along a fixed shortest path between
closest sites. At zero values of the other parameters
the corresponding density factors across the connected
groups. Hence the coefficient factors as well. The
original integral is the sum of products of these
connected activities with separation at least $R_\xi$
between their occupied fluctuation sets. All input
decorations are kept when forming a product, even at
intersections.

Reserve part of $c_0$ for path lengths and sum excess
powers geometrically. The sum of the remaining pair
weights over distinct component pairs is bounded by
$C\e^{-c'R_\xi}n$, by charging each pair to its closest
sites and summing the exponential row. Thus surplus
edges cost at most $\exp(C\e^{-c'R_\xi}n)$. For a
connected object retain a spanning tree on its original
occupied sites with edge kernel bounded by
$\one_{\{\dist<R_\xi\}}+C\e^{-c'\dist}$. A proximity
tree inside each component and a tree of selected
intercomponent pairs supply such a tree. The row of
this kernel, including a small length weight, is
bounded by $C_{R_\xi}$. Fixing one of $n$ labelled
sites, the remaining position sums are estimated from
leaves to root. Division by $(n-1)!$ for the remaining
labels yields a bound
\[
 (C_{R_\xi}\epsilon_d)^n\, n^{n-2}/(n-1)! ,
\]
with ratio one at $n=1$. The tree count follows by
successively recording the neighbour of the least
labelled leaf up to the last edge. This bound is summable
with a fixed exponential in $n$ for small $d$.

The alternating connected coefficient for the logarithm
is bounded by trees of exclusions as in
Lemma~\ref{lem:good}. A child incompatible with an
occupied set $U$ has an occupied cell within $R_\xi$
of $U$. Even allowing an edge path of that length,
the sum of enlarged child weights including
$\exp(|I_{\mathrm{child}}|)$ is bounded by
$C_{R_\xi}\epsilon_d |U|\le |U|$. Exponentiate this
child sum, with the factorial for unordered descendants,
and iterate from leaves. This proves absolute convergence
with a spare length and size weight. Exponentiating
the logarithm from zero activities justifies its branch
at the required point, also with any subset of the
activities suppressed by setting the corresponding $h_i$
to zero. For real data the integral is positive.

All estimates are uniform under translation. To root
at any site of a decorated tree, sum translations of
an anchored shape. At most one plus the total length
and vertex count translations place that site on the
decoration. Cut a fixed fraction of the exponential to
pay for this. Paths on a periodic tie may be chosen
by a translation invariant displacement convention.
The spare vertex weights pay derivatives on individual
leaves, with the absolute sum over their locations.
This proves the result.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Division in the presence of insertions}

For each term of an expansion at fixed $x,n$, denote
by $N_\sigma$ the constrained integral with some prescribed
joint functions replacing local factors, and with the
remaining factors $H_i(b^\sigma)$. Absorb into the
joint functions, once, every unreplaced ordinary $H_i$
whose fluctuation cell is already read by them. Include
the entire added collar and the mandatory paths
joining failed cells of each star in the prescribed
set before forming either collection of Gaussian
components. In particular a path cell outside $A$
with an auxiliary read of one still carries its
original $H_i$ if unreplaced. Its $1+h_i$ costs
at most a fixed constant in the stated norm.
Suppressing its ordinary cluster while keeping just
the auxiliary one would already give $(1+b)^{-1}$
instead of one for a single constant factor $1+b$.
Where
the actual local factor is used, do not multiply by
another $H_i$. A difference from the zero-excess value
in an ordinary cell must carry a path to an actual
source. For example after extracting the deterministic
bounded potential, put $a=F_v-f_b$. At $a=0$ the
factor is $H_i(b)$. On a bounded complex ball in $f_b$
the deterministic change costs $C_R u d^2\|a\|_\infty$
and the linear coefficient costs $C_R\sqrt u d^2
\|a\|_\infty$ for $\|a\|_\infty\le u^{-2}$. The expansion
in the proof of Lemma~\ref{lem:localwick} and Cauchy's
formula thus allow the tail series with its constant
term removed. Every term has at least one such path
and the sum with a prescribed remote source is
$O_d(u^{2-k_0})$ by summing the other endpoint first.
The bounded arguments on that ball admit the same
input tree substitution as above.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/11-division.pdf}
 \caption{The fluctuation support $I_\tau$ meets both exclusion
neighbourhoods. The indicator in \eqref{eq:division} vanishes
and the entire contribution is $-\ell_\tau(b^0)$, independently
of how many of the neighbourhoods it meets.}\label{fig:division}
\end{figure}

Expand the remaining $H_i=1+h_i$ and introduce the
Gaussian parameters as in Proposition~\ref{prop:ordinarylog}.
Keep every incidence of a prescribed joint function when
forming connected groups, as well as proximity and
positive powers. Let $\mathcal R$ run over compatible
families of groups containing insertions, covering the
prescribed insertions exactly once. Write $K_R^\sigma$
for their integrated coefficients and $S$ for the union
of their actual occupied fluctuation cells, including
the ordinary $h_i$ in these groups. At fixed data the
following identity holds whenever the coefficients are
absolutely integrable on the indicated circles:
\begin{align}
 \frac{N_\sigma}{D(b^0)}
 &=\sum_{\mathcal R}\biggl(\prod_{R\in\mathcal R}K_R^\sigma\biggr)
                    \exp\biggl(\sum_\tau\Delta_\tau\biggr),
                  \label{eq:division}\\
 \Delta_\tau&=\one_{\{\dist(I_\tau,S)\ge R_\xi\}}
             \ell_\tau(b^\sigma)-\ell_\tau(b^0) .\nonumber
\end{align}
Indeed all cross variables absent from a coefficient
are set to zero, so the remaining connected groups
are exactly the ordinary gas with cells at distance
less than $R_\xi$ from $S$ suppressed. Its logarithm
was just computed. This proves \eqref{eq:division}
first for bounded insertion functions. For integrable
ones take increasing absolute cutoffs and pass under
the Cauchy integrals with their density majorants.
For a joint $L^1$ core one may keep those integrals
unevaluated until the radial comparison, by Fubini
with the joint absolute bound of Proposition~\ref{prop:angles}
and the scalar exterior bounds. No separate $L^{p_x}$
bound on $K_R^\sigma$ is required.

For each $\tau$ expand one factor
$1+(\exp(\Delta_\tau)-1)$. It can contribute only if
\[
 T_\tau^+=T_\tau\cup\{j:\dist(j,I_\tau)<R_\xi\}
                          \quad\text{meets }S .
\]
Indeed the inputs where $b^\sigma\ne b^0$ lie in the
mandatory occupied collar. Include the tested cells of
$T_\tau^+$ and the contact test in the resulting
support. A single term touching several groups links
all of them. Since $|T_\tau^+|\le C_{R_\xi}|T_\tau|$,
Proposition~\ref{prop:ordinarylog} and
$|\e^z-1|\le |z|\e^{|z|}$ give for some $a'>0$
\[
 \sum_{\tau:\, T_\tau^+\cap S\ne\varnothing}
  \e^{a'|T_\tau^+|}\sup|\exp(\Delta_\tau)-1|
               \le C_{R_\xi}\epsilon_d |S|.
\]
To root in the enlargement sum the possible original
roots within $R_\xi$. Thus division costs at most an
exponential in the number of occupied cells with a
small coefficient. There is no charge per empty cell.
If a cluster is excluded by two insertions, as in
Figure~\ref{fig:division}, its loss
is exactly $-\ell_\tau(b^0)$ once. Assigning a separate
copy to each insertion would already fail for two
interacting cells and both local factors replaced by one.

Finally restore $D(b^0)$ by its local logarithm
\emph{before} integrating the radii. Only the aligned
constant of this logarithm is a scalar vacuum term.
The radius $R_x$ for the radial component comparison
can now be chosen after $d$ and the radial margin.
Using $R_x$ from the beginning in the constrained
gas would require a new smallness estimate on
$C_{R_x}\epsilon_d$.

\needspace{7\baselineskip}

\subsection{The angular energy}\label{loc:11.4}

We can now return to the integral at fixed directions $n_i$.
An electronic hole, a large radial displacement and a large
angle between neighbouring cells are three distinct exceptions.
They can occur separately or on overlapping sets. We first determine how much angular energy
remains when we remove the endpoints of the bad bonds.

The identity \eqref{eq:reassembled} will give the integral with
all contributions restored. The rest of the argument leads
to \eqref{eq:angularcost} and \eqref{eq:angularrow}. The first
estimate keeps the dependence on the angles. The second sums
the coefficients of the sets containing a prescribed cell.
We need both estimates to integrate the angles in Section~\ref{loc:14}.

\paragraph{The angular energy left after removing bad endpoints.}

Let $\mathcal B_{\mathrm{ang}}$ be the prescribed bad bonds
of the cell directions and $S_b$ their endpoints.
Use a partition supported on $|w_e|\le2\omega_0$ on good
bonds and $|w_e|\ge\omega_0$ on bad bonds, with $w_e$
the principal angle. For this comparison no choice
between sharp and smooth partitions is needed. The
symbols $S_b$ and $\mathcal B_{\mathrm{ang}}$ refer to
angular labels, independently of the electronic holes.
Let $D_\Omega(v)$ sum $|v_i-v_j|^2$ over unordered nearest
bonds in $\Omega$. Denote by $K^Q$ the free gradient
minimum at prescribed cell averages on a translate
$Q$ of an $r$ by $r$ square of cells. Here the superscript
denotes a box, while $Q_i$ continues to denote averaging.

\begin{lemma}\label{lem:boxes}
For $r\ge2$, $B\ge4r$, sufficiently small $\rho$, $\sqrt\alpha\le1/r$
and $\Lambda^{-2}\le1/r$, the following decomposition
with $\Omega$ the whole torus gives exactly
$\mathfrak E(E_\alpha n)$:
\begin{equation}\label{eq:boxes}
 \mathcal A_{\Omega}(n)=D_\Omega(n)+
 r^{-2}\sum_{Q\subset\Omega}(K^Q(n)-D_Q(n))
          +\sum_{\gamma\subset\Omega}t_\gamma
                          |n_{i(\gamma)}-n_{j(\gamma)}|^2 .
\end{equation}
The paths in the last sum go first in one coordinate
then in the other by shortest displacements. Average
over orders and ties. Uniformly,
\[
 K^Q\ge(1-C\rho)D_Q,\qquad
 |K^Q_{ij}|\le C\e^{-c\dist(i,j)},\qquad
 |t_\gamma|\le C r^{-1}\e^{-c|\gamma|}.
\]
\end{lemma}
\begin{proof}
Telescope each sample of the one-dimensional cell
average over the $n$ mesh shifts to the adjacent cell.
The resulting average of the derivative has weights
given by convolution of the averaging density with
the normalized indicator of $n$ steps. They are
nonnegative, their mesh integral is one and their
unit-cell translates sum to one on the edges. Jensen
with the transverse density of height $1+C\rho$ and
summation over internal bonds gives the first inequality.
All derivative samples of a bond stay in its two
incident cells, including their common interface.

Apply the proof of Lemma~\ref{lem:localGaussian} on a
free box with $\alpha=0$. The cell gap and interior
bumps are unchanged and only the first difference
product rule is needed. This proves the entry bound.
Write $K_0$ for the torus gradient minimum. Its compression
to a box dominates $K^Q$ by restriction. For the reverse
diagonal bound take the free extension for a unit input
at $i$, cut it to zero within one cell of the boundary
and leave it unchanged beyond two cells. Restore any
lost averages with the bumps and extend by zero. The
error in gradient energy is at most
$C\exp(-c\dist(i,\partial Q))$ by the exponential column
estimate, summing over the strip. Near the boundary
the trial bump gives the same bound after increasing
$C$. Cauchy--Schwarz for the positive matrix difference
and the separate entry estimates now give
\[
 |(K_0)_{ij}-K^Q_{ij}|\le
 C\e^{-c'(\dist(i,j)+\dist(i,\partial Q)+\dist(j,\partial Q))}.
\]
Of the $r^2$ boxes through $i$ there are at most $Cr$
for each given boundary distance and at most
$Cr\dist(i,j)$ missing $j$. Averaging gives an error
$Cr^{-1}\exp(-c'\dist(i,j))$ with reduced rate.
The nearest-bond discrepancy has the same bound since
each bond lies in $r(r-1)$ boxes.

Finally $\lambda_h E_0=Q^*K_0$ by the constrained Euler
equation. Testing with $E_0$ gives
$0\le K_\alpha-K_0\le\alpha K_0 QQ^*K_0\le C\alpha K_0$.
Taking the geometric mean of the operator error and
the entry decay gives the additional
$C\sqrt\alpha\,\exp(-c'\dist(i,j))$.
The factor $c_\nabla$ changes the error by
$O(\Lambda^{-2})$ with the same decay. All the forms
annihilate constants. For a real symmetric matrix
$K$ with this property the unordered coefficient of
$|n_i-n_j|^2$ is $-K_{ij}$. This determines the residual
in \eqref{eq:boxes}, including its sign and multiplicity.
\end{proof}

For the physical angular subtraction use
$\Omega_0=S_b^c$. In the proof only, remove also the
added collar $A$ and put $\Omega=(S_b\cup A)^c$.
With the same $\chi$ the subtracted local sum is
unchanged. The change of \eqref{eq:boxes} on the unit
directions costs at most $C_r|A|$. Indeed each lost
term meets $A$. At any one site at most $r^2$ boxes
are lost, each costing $O(r^2)$ before normalization
by the exponential entry row. The incident bond and
path rows are summable. This uses no bound on a
deleted mean of unbounded radius. Charge the at most
$4|A|$ bad bonds
touching $A$ to this same allowance. These modifications
do not change the actual partition or its labels.

Let $X_0$ be the union of $S_b,A$, the declared radial
exceptions and their mandatory
large-shift balls. Put $\chi_i=\max(0,\min(1,2-
\dist(i,X_0)/R_b))$ or zero for $X_0$ empty. Thus the
plateau has width $R_b$, the transition has Lipschitz
bound $1/R_b$. Require $0<2\eta<1/2$ and a catalogue
containing all $|t_i|>2\eta$ and only $|t_i|\ge\eta$.
Thus every $t_i>1/2$ lies on the plateau. In the
overlap the chosen label fixes the catalogue.
Use $R_b=C_d\log(2+u)$, large compared with $r/\delta$.
Let $\mathcal Z$ be its support enlarged by $R_b/2$
and the fixed stencils. For the following bound set
\[
 a_j(n)=\mathfrak E_j(E_\alpha n),\quad
 \mathcal A_\chi=\mathcal A_{\Omega_0}(n)
                          -\sum_j(1-\chi_j)a_j(n),\qquad
 E_j=\mathfrak E_j(F_v)+2\lambda_4 d^2 p_j .
\]
Here $d=d_u$, $t_i=x_i/\sqrt u$, $v_i=(1+t_i)n_i$.
Normally $p_j=P_j(F_v)$ for the real field. At exterior
sites where the last bound of Lemma~\ref{lem:localwick}
is used take $p_j=c_1(t_j)_+^2$ with $c_1>0$ sufficiently
small. Those replacements are allowed only at
$A_j^{\mathrm{exc}}>R'$ for the exponential envelope
$A_j^{\mathrm{exc}}$ of $v-b$ in Lemma~\ref{lem:excess}.
All such sites lie on the plateau by the choice of
the balls, taking $R'$ larger than the bounded background
row. Use half of each incident gradient square at a
cell interface for the kinetic allocation.

\begin{proposition}\label{prop:outer}
At a fixed small $d$, choose $\delta$ small, then
$\rho\ll\delta$, $r^{-1}\ll\delta$ and
$\omega_0\ll\delta d$. Take $u$ sufficiently large and
then $T$ sufficiently small in the stated matching range.
With $E=A^c$, the following real comparison holds for
$R'$ sufficiently large:
\begin{align}
 \sum_{j\in E}\chi_j E_j
 &\ge \mathcal A_\chi+c\omega_0^2|\mathcal B_{\mathrm{ang}}|
    +c\delta d^2\sum_{j\in E}\chi_j t_j^2
    +c d^2 \sum_{j\in E,\ t_j>1/2} t_j^2 \nonumber\\
 &\quad-\tfrac\delta2\sum_{e\ {\mathrm{good}\ in}\ \mathcal Z}
                   (1-\cos w_e)-C_r |A|-\mathcal R .\label{eq:outer}
\end{align}
Here $\mathcal R$ allows exponentially small path tails
with rooted row $C_r\e^{-cR_b}$ and the charges on $I,L$
of Lemma~\ref{lem:excess}. One may retain in addition
$c d^2$ per replaced site with the corresponding charges
on $I,L$. The error for paths is supported on actual
paths reaching a weighted cell or a deleted endpoint.
\end{proposition}
\begin{proof}
First recover a radial reserve. Write
$V_i=\int_{C_i}\eta_i |F_v-v_i|^2$.
The cell Poincar\'e inequality bounds it by
$C\int_{C_i}|\nabla_hF_v|^2$ using internal gradients.
For $-1\le t_i<0$,
\[
 |t_i|\le 1-|v_i|^2
 \le (2\|\eta_i\|_\infty P_i(F_v))^{1/2}+V_i.
\]
Use $|t_i|\le1$ to cap the last term by one.
For $t_i\ge0$ use Jensen on the positive part squared.
Thus $P_i(F_v)\ge c t_i^2-C V_i$, and for positive
$t_i$ the variance loss is unnecessary. Spend a fraction
$s_0=c_4\delta$ of the potential in the first estimate,
retaining a fixed fraction for $t_i>1/2$. This uses at
most $C s_0d^2$ of the internal gradient energy.
At replaced sites the only missing radial gain costs
$C s_0d^2$ per negative $t_i$.

On a bad bond with both radii at least $1/2$ the
squared difference of the means is at least
$c\omega_0^2$. The tent proof of Lemma~\ref{lem:boxes}
pays it from gradients within the two endpoint cells
and across their common interface. For a smaller radius
either the variance or the unsubstituted potential there
is bounded below by a positive constant, by the preceding
inequality. Use a fixed fraction of the endpoint energies,
dividing by the at most four incidences. A replacement
may cost $C\omega_0^2$ per incidence. By the count in
Lemma~\ref{lem:excess} the two losses and the extra
$d^2$ per replacement are paid from a fraction of the
large-radius reserve for $R'$ large. For $L$ charge
the reserve of \eqref{eq:localfour}, and for $I$ keep
the exponentially small error. On $\Omega$ no endpoint
gradient has been used.

\paragraph{The angular part on the surviving cells.}

Write $\chi_Q=\min_Q\chi$, $\chi_e=\min_e\chi$. Use
\[
 \mathcal A_{0,\chi}(v)=
 \sum_{e\subset\Omega}\biggl(\chi_e-
         r^{-2}\sum_{Q\supset e,\ Q\subset\Omega}\chi_Q\biggr)
                |v_{e^+}-v_{e^-}|^2+
 r^{-2}\sum_{Q\subset\Omega}\chi_Q K^Q(v).
\]
Here the following comparison works for any deleted cells
and arbitrary $0\le\chi_i\le1$. Write $a_i$ temporarily
for the sum of $r^{-2}\chi_Q$ over retained boxes through
$i$, and $b_e^0$ for the coefficient in parentheses.
Then $a_i\le\chi_i$, $0\le b_e^0\le\chi_e$, and
\[
 a_i+b_e^0\le \chi_e+\chi_i/r
                      \qquad(i\in e).
\]
Indeed the boxes containing the edge cancel and at most
$r$ placements through $i$ miss the specified neighbour.
The bond coefficient alone can be one on an isolated
surviving pair of unit weights.

Test each free minimum with $F_v$ restricted to the box,
using $Q_\eta F_v=v$. On an internal fine edge in cell
$i$ the box contribution costs at most $a_i$ times
its gradient energy. For the other sum the tent proof
of Lemma~\ref{lem:boxes} costs at most
$(1+C\rho)\max_{e\ni i} b_e^0$ on this edge, taking
zero for an empty maximum. For an interface the same
two bounds hold from either incident cell, since a
contributing box or bond contains both. Split that
energy equally. The combined coefficient is at most
$(1+C\rho+r^{-1})\chi_i$ in each cell charged.
With $G_i$ the allocated gradient energy without
$c_\nabla$ this gives
\begin{equation}\label{eq:tentalloc}
 \mathcal A_{0,\chi}(v)\le(1+C\rho+r^{-1})
                     \sum_{i\in\Omega}\chi_i G_i(F_v).
\end{equation}
Since $c_\nabla\ge1$ and the remaining kinetic squares
are nonnegative, after the radial charge the kinetic
cost retained on $\Omega$ dominates
$(1-C(s_0+\rho+r^{-1}))\mathcal A_{0,\chi}(v)$.

Write the last form as $\frac12\sum H_{ij}|v_i-v_j|^2$
and put $b_i'=\sum_j |H_{ij}|\,|n_i-n_j|^2$.
Every pair in a box uses a shortest elbow inside that
box, with $\chi_e\ge\chi_Q$. The exponential entry
bound of Lemma~\ref{lem:boxes} gives
\[
 b_i'\le C\chi_i\omega_0^2,\qquad
 \sum_{\chi_i>0}(b_i')^2/\chi_i
             \le C\omega_0^2\sum_{e\subset\Omega}\chi_e w_e^2 .
\]
For the second bound use the first once and telescope
along the paths, bounding each squared difference by
the length times the sum of bond squares. At a given
edge only a polynomial number of pairs of each length
can use it, and the total normalized box weight for
a pair using it is at most $\chi_e$. These estimates
also bound $\mathcal A_{0,\chi}(n)$ by $C\sum\chi_e w_e^2$.
Use the exact identity
\[
 |v_i-v_j|^2=(t_i-t_j)^2+(1+t_i)(1+t_j)|n_i-n_j|^2 .
\]
Positivity of the form on $t$ leaves the angular form
at $n$ minus at most $\sum_i b_i'(|t_i|+t_i^2/2)$.
The quadratic error is absorbed since $\omega_0^2\ll
s_0d^2$. Completing the square for the linear error
against part of the radial reserve costs
$C\omega_0^2/(s_0 d^2)$ times the weighted bond sum.

\paragraph{Moving the weights between the two allocations.}

On the full lattice write $a_j(n)$ with unordered chord
coefficients $A^j_{ik}$ and the individual terms of
\eqref{eq:boxes} with coefficients $H^l_{ik}$, indexed
by their bond, box or elbow $l$. The first representation
exists since the constant extension has zero energy at
each centre. Its coefficients are bounded by
$C\exp[-c(\dist(i,j)+\dist(k,j))]$ by the local column
estimate. Write $\chi_l=\min_l\chi$ and
$\vartheta_{ik}=(\chi_i+\chi_k)/2$. The equality
$\sum_j A^j_{ik}=\sum_l H^l_{ik}$ follows entrywise
from equality of the quadratic matrices. The difference
between the weighted full allocations has coefficient
\[
 \sum_j(\chi_j-\vartheta_{ik}) A^j_{ik}
       +\sum_l(\vartheta_{ik}-\chi_l)H^l_{ik}.
\]
Restrict first to terms of diameter at most $R_b/4$,
including the anchor. A nonzero weight difference
then stays away from every deleted endpoint by the
plateau. In detail, writing $W_l$ for a full-lattice
piece, the difference between $\mathcal A_\Omega-
\sum_j(1-\chi_j)a_j$ and the sum of the surviving
$\chi_l W_l$ is the displayed allocation difference
summed on chords, minus
$\sum_{l\cap\Omega^c\ne\varnothing}(1-\chi_l)W_l$.
For a deleted short piece $\chi_l=1$. Thus these short
differences use only good paths in the enlarged region.
The Lipschitz loss is at most $C(r+l')/R_b$ for a span
and anchor distance of order $l'$. Summing the paths
as above with their length moments costs
$C(1+r)/R_b$ times the good-bond squares. The surviving
weighted residual elbows cost at most $C/r$ times
the same sum. For longer terms retain an incident
weighted site or a deleted endpoint and their actual
connecting paths. The row, including a smaller length
weight, is at most $C_r\e^{-cR_b}$, by summing the
exponential estimates, with no phase lift across a
deleted bond. In the first sum one uses the union of
the two column paths and in the second the actual
box or elbow. At the added collar the change of
deletion set was already charged at $C_r|A|$.

In total the coefficient lost on good squares is bounded by
\[
 C\big(s_0+\rho+r^{-1}+(1+r)/R_b+
                           \omega_0^2/(s_0d^2)\big).
\]
Taking $c_4$ small and then the stated parameters makes
this less than the required fraction of $\delta$ after
using $w_e^2\le C(1-\cos w_e)$. This proves
\eqref{eq:outer} with the stated reserves.
\end{proof}

\needspace{7\baselineskip}

\subsection{Restoration of the exceptional regions}\label{loc:11.5}

We can now put back the regions which were excluded in computing
the regular logarithm. We first specify the tests which select an
exceptional region. We then check the scalar multiplying the
angular integral, including the part of the local potential which
was subtracted only on regular cells.

On the complement one must also account for a large radial
increment, a large angular increment and a failure of a regular
test. Lemma~\ref{lem:cover} assigns each family of tests to
a minimal cover. A term of the local logarithm lost at two
different holes is subtracted only once by \eqref{eq:division}. The relevant set is the union
of the cells occupied by its fluctuations. Lemmas~\ref{lem:attach}
and~\ref{lem:starproduct} and Proposition~\ref{prop:starrow}
sum the attached factors with one specified cell.

\subsubsection{Ordinary fluctuations and their overlaps}

We detail how the ordinary Taylor cancellations survive
at fixed angles. Set
\[
 e_j(b)=\mathfrak E_j(f_b)+2\lambda_4d^2 P_j(f_b).
\]
Its tree expansion, including four absolute input
derivatives and an exponential weight on total length,
follows from Lemma~\ref{lem:boundedcentre} by multiplying
at most four local columns, including the kinetic stencil.
For $-\log(D)$ assign each term of Proposition~\ref{prop:ordinarylog}
to an occupied site with weights adding to one.
Average each of the two expansions over common rotations
and conjugation. This preserves the sums by the real
covariance and stationary equation. Use connected filled
trees and keep the path choices as labels. Denote by
$\hat t_i$ the bounded radial displacement, so
$b_i=(1+\hat t_i)n_i$ with $0\le 1+\hat t_i\le3/2$.

At the aligned unit input $f_b=1$. The first variation
in an angular direction is the imaginary harmonic
extension, since the differential of $N$ vanishes in
that direction. In a real radial direction it is
the minimizing extension for $D_{\mathrm{rad}}$, since
$DN(1)$ acts there by two. The first derivatives of
both densities making up $e_j$ vanish separately at
the constant minimum. Thus the degree-two part of
$e_j$ in radial displacements is exactly $k_j(\hat t)/2$,
and the degree-two part in angles is the kinetic energy
at $j$ of their harmonic extension. There is no mixed
term. These are local identities, since the first
variation of the energy density itself vanishes.

In each individual tree of $e_j$ subtract the constant,
linear radial and quadratic radial Taylor terms at
alignment. For its angle Hessian $H$ there also subtract
\[
              -\tfrac14\sum_{i,k}H_{ik}|n_i-n_k|^2 .
\]
The Hessian has zero row sums by common rotation, so
the quadratic part of the displayed expression is
$\tfrac12\vartheta^{\mathsf T}H\vartheta$ on angles
$\vartheta$. The sum of the chord subtractions at $j$
is exactly $a_j(n)$ even across bad bonds, by the
pair representation used in Proposition~\ref{prop:outer}.
This performs the cancellation on the full tree sum
before separating the short trees. In $-\log(D)$ subtract
only the aligned constant. In the Jacobian take out
$2\sqrt u$ and leave the logarithm of $1+t_i$ on
ordinary sites. The region near $1+t_i=0$ uses the
actual Jacobian in the exceptional integral.

For the complementary fraction $1-\chi_j$ multiply the
deterministic remainder by $u$. On trees of total
length at most $R_b/4$ every path from such an anchor
is good and the radial inputs satisfy $|x_i|\le2\eta\sqrt u$.
The restored logarithm has coefficient one even
where $\chi_j=1$. Its short trees require a separate
test. Use the bounded row on every tree meeting
$A$, a declared radial exception or an endpoint
of a bad bond, as detailed below in the proof of
Proposition~\ref{prop:unmarked}. On a remaining
short tree $Z$ put
$X_Z=\max_{i\text{ read by }Z}|x_i|$ (empty maximum zero), $W_Z=\max_{e\in Z}|w_e|$,
with $W_Z=0$ on a singleton. The resulting signed
factors in the exponent satisfy
\begin{align}
 |V_Z|&\le a_Z\big[u^{-1/2}(X_Z+X_Z^3)
       +\sqrt u W_Z^2 X_Z+W_Z^2 X_Z^2
                         +u W_Z^4+W_Z^2\big],\label{eq:shortordinary}\\
 \sup_i\sum_{Z\ni i}a_Z\exp(c\,l_Z)&\le C_d .\nonumber
\end{align}
Here $l_Z$ includes tree lengths and vertices with
multiplicity. To prove this, rotate to the anchor and
choose each angle representative by summing along a
path in the tree. Each representative has modulus
at most $l_Z W_Z$. Evenness under conjugation removes
odd total angular degrees at real radial inputs.
Taylor expansion first in angles through order three
then in radii at angle zero through order two gives
a fourth angular remainder, a second angular term
varying at most linearly in $X_Z/\sqrt u$, and a
cubic radial remainder. The chord subtraction differs
from its quadratic part by at most the fourth angular
bound. The logarithm needs only the first radial and
second angular bounds. For the Jacobian use
$|\log(1+t)|\le2|t|$ on this domain. All intermediate
radii stay in the bounded interval. Fixed powers of
$l_Z$ are absorbed by the available exponential.
This proves \eqref{eq:shortordinary} without a lift
on any path outside $Z$.

For longer bounded trees estimate also the subtractions
in absolute value. Their rooted row is at most
$C_d u\exp(-cR_b)$ with a spare length exponential.
Near a complementary anchor replacing $\hat t$ by $t$
in the returned square involves a column reaching
the plateau. Use the two-index estimate of
Lemma~\ref{lem:excess}, giving row $C_d\e^{-c_dR_b}$
on the affected $x_i^2$ and $C_d u\e^{-c_dR_b}$ on
constants. One can choose the multiplier in $R_b$
to make these rows smaller than $u^{-k_0}$ for
prescribed $k_0$. Contributions reaching the inner
region $D$ keep the further $\exp(-c_d'R_0)$ from
the separation to the exterior of $A$. The bounded
tails, the unbounded excess paths and the small
ordinary terms thus have distinct estimates.

\begin{lemma}\label{lem:cover}
Let a collection of ordinary terms obey
\eqref{eq:shortordinary} on its active radial and
angular tests. Use any fixed exponent $q<\infty$,
$q\ge1$, for the radial product, in a real Gaussian
with covariance bounded by $C_d I$. For a fixed
union of ordinary supports $Y$ the sum of absolute
products of $\e^{-V_Z}-1$ with precisely that union,
in $L^q$ and after removing the angular allowance
\[
        \exp\biggl[\tfrac\delta2 u\sum_{e\ {\mathrm{good}\ in}\ Y}
                                         (1-\cos w_e)\biggr],
\]
is bounded by the sum over inclusion-minimal covers
$\mathcal F$ of $Y$ of
\[
       \prod_{Z\in\mathcal F} u^{-1/2}\,\widetilde a_Z,
       \qquad
       \sup_i\sum_{Z\ni i}\widetilde a_Z
                       \exp(c' l_Z)\le C_{d,q,\delta}.
\]
One can assign each contributing family to a single
minimal cover, sum the absolute products in each class
inside the norm, and then sum the norms with a separate
angular supremum for each cover. Here $\eta,\omega_0$ must
be sufficiently small for $q,d,\delta$ and $u$
sufficiently large. The empty family has value one.
\end{lemma}
\begin{proof}
First work with finitely many labelled terms. Every
subfamily of union $Y$ contains a minimal subcover.
For each such cover bound selected factors by
$|V_Z|\exp(|V_Z|)$, and sum each unselected factor
using $1+|\e^{-V_Z}-1|\le\e^{|V_Z|}$. The resulting
bound is
\[
 \sum_{\mathcal F}\prod_{Z\in\mathcal F}|V_Z|
                    \exp\biggl(\sum_{Z\subset Y}|V_Z|\biggr).
\]
Each term in the stable exponential occurs only once.
All uses of the same ordinary radial test may be made
with the same indicator on its domain.

Given $\epsilon>0$, the exponent is at most
\[
 \epsilon\sum_{i\in Y}x_i^2
     +\tfrac{\delta}{4}u\sum_{e\ {\mathrm{good}\ in}\ Y}(1-\cos w_e)
     +\epsilon |Y| .
\]
Indeed use $X_Z^3/\sqrt u\le2\eta X_Z^2$,
$\sqrt u W_Z^2X_Z\le\omega_0 X_Z^2+C u W_Z^4/\omega_0$,
$W_Z\le2\omega_0$, and the rooted rows, first making
$\eta,\omega_0$ small and then increasing $u$. The
linear term costs $O_d(u^{-1/2})$ per site and the
same coefficient on the squares. Choose $\epsilon$
so small that the $L^{2q}$ cost of the radial
exponential is at most $\exp(c|Y|/16)$ by the
Gaussian determinant product, with room for the
scalar $\epsilon |Y|$ in a further $c|Y|/16$.

For each selected $Z$ choose the maximizers in
\eqref{eq:shortordinary}, expanding the bound as a sum
over those choices and the finitely many monomials.
There are at most $C(1+l_Z)^2$ choices. With
$y_e=u w_e^2$ each term is bounded by
$C u^{-1/2}a_Z(1+|x_i|^3)(1+y_e^2)$.
A product using the same edge $k$ times costs at most
$(C_\delta k)^{2k}$ there after using the remaining
angular allowance. For the radial powers use an
arbitrarily small fixed $\epsilon'$ and
\[
  (1+|x_i|^3)^k\le (C_{\epsilon'} k)^{3k/2}\e^{\epsilon' x_i^2}.
\]
The $L^{2q}$ cost of the latter exponentials can be
kept below $\exp(c|Y|/16)$.

Every member of a minimal cover has a private site
outside the other members. If $k$ members use the
same maximizing site or edge, the sum of distances
to their distinct private sites is at least
$c_1k^{3/2}-C_1 k$ by the two-dimensional disk count.
Allocate a fixed small fraction of each length to
the edge count and another to the radial count.
Since $\log(k)=o(\sqrt k)$, these fractions pay all
the powers of $k$ up to a constant per selected
member. The polynomial numbers of choices and
$\exp(3c|Y|/16)$ can likewise be paid from the length
reserve, since $|Y|\le\sum_{\mathcal F}l_Z$. This
gives the claimed $\widetilde a_Z$ independently of
the cover. Monotone convergence on the positive sums
gives the result for countably many terms.
\end{proof}

\begin{proposition}\label{prop:radialregular}
Let $Z(0)$ be the restored electronic integral at zero low field,
and $D(\one)$ the fluctuation integral at the aligned argument
of Proposition~\ref{prop:ordinarylog}. The factor independent of
the directions at zero sources is
\begin{equation}\label{eq:radialvacuum}
 \mathcal N_M Z(0)
 \frac{\det P_0}{\det S\,\det_{\mathcal N}B'}
 \frac{(2\sqrt u)^N(2\pi)^{N/2}}{\sqrt{\det P_x}}\,
 \exp\biggl(b_{\mathrm{cell}}^2 c_{\mathrm{vac}}\sum_i |C_i|\biggr)
 D(\one),
\end{equation}
where $|C_i|$ is the area in cell units. On any list of holes
the integrand retains the mass on the holes and the inverse of
their share of the displayed exponential.
\end{proposition}
\begin{proof}
Apply \eqref{eq:massfree} to \eqref{eq:staticZ}. In the regular
integral subtract the logarithm at zero and the local terms as
in Section~\ref{loc:7.8}. Combine the local quadratic with $M_0$ before
Wick ordering. On a hole neither subtraction was made, so
restore the original mass there. The change to the normalized
real Gaussian gives the factor $(2\pi)^{N/2}/\sqrt{\det P_x}$.
Finally the local logarithm for the fluctuations of zero average
is divided out at the actual radii and restored at those same
radii by \eqref{eq:division}. Extract only its value at alignment.
This gives \eqref{eq:radialvacuum} and the integral
\eqref{eq:reassembled}.
\end{proof}

\subsubsection{The integral at fixed directions}

Use a physical zero-connection field $\phi$ before
filtering. For each list $\sigma$ of failed cells write
$\mathcal B=\bigcup B_a$, $f_a=\one_{B_a}\phi$,
$f=\one_{\mathcal B^c}\pi_R(\phi)$ with the saturation
chosen above and $Z(g)=Z_I(\tau_f g)$. At zero sources
put
\begin{align*}
 \mathcal G_\sigma(\omega)
   &=\sum_{S\subset\sigma_{\mathrm{stars}}}\omega_S
             Z(f+\textstyle\sum_{a\in S}f_a)/Z(f),\\
 V(f)&=-\log(Z(f)/Z(0)),\\
 P_{\mathrm{loc}}(f)&=b_{\mathrm{cell}}^2\int
     \Bigl[\big(c_2-\Lambda^2/(\Lambda^2-1)\big)|f|^2
                                    +\lambda_4 |f|^4\Bigr].
\end{align*}
The integral in this display is in cell units.
Let $T_\sigma(\phi)$ be the product of the original
threshold partition factors on the full mesh field.
Then the exact electronic residual after taking out
$Z(0)$ and the local potential off the holes is
\[
  \mathcal R_\sigma(\phi)=T_\sigma(\phi)
        \exp[-V(f)+P_{\mathrm{loc}}(f)]\,
      [\omega_{\sigma_{\mathrm{stars}}}]\exp(\log(\mathcal G_\sigma)).
\]
Indeed on the partition support $f=\one_{\mathcal B^c}\phi$.
Multiplication by $\exp[-P_{\mathrm{loc}}(\one_{\mathcal B^c}\phi)]$
and $Z(0)$ gives $T_\sigma Z(\phi)$. By
Proposition~\ref{prop:restore} the regular denominator
is nonzero and the body of $\mathcal G_\sigma$ is one.
Only after this identity expand unprotected regular
tests, leaving the unsaturated potential and all
protected tests fixed. The holes in every submoment
are those of the original list.

Write $V_M$ for the scalar outside the normalized
Gaussian and high integral in \eqref{eq:Zpair}, namely
$Z_{<h}\mathfrak F_M(0;0)\prod_Q(gH_Q)^{-1}$
in that convention. The free trace is included once by
\eqref{eq:cutlaw}. The factor $Z(0)=Z_I(0)$ already
contains both the probability of the white truncation
and its exact restoration. With $N=B^2$ put
\begin{align}
 \mathcal V_M={}&V_M Z(0)
     \frac{\det P_0}{\det S\,\det_{\mathcal N} B'}
     (2\sqrt u)^N\frac{(2\pi)^{N/2}}{\sqrt{\det P_x}}\,
     \exp(N b_{\mathrm{cell}}^2 c_{\mathrm{vac}})D(\one).
                 \label{eq:fullvac}
\end{align}
Here $\one$ is the aligned unit input, and $S=QQ^*$
as in Proposition~\ref{prop:vacuum}. Use independent
normalized $x,\xi$ of that proposition and the radial
reference. For $\phi=E_\alpha w+\xi$ define
\begin{align*}
 \mathcal I_\sigma={}&
 \prod_i \one_{\{x_i>-\sqrt u\}}(1+x_i/\sqrt u)
 \exp\bigg[\frac12\sum_j k_j(x)-\mathfrak E(E_\alpha w)
                    -b_{\mathrm{cell}}^2c_{\mathrm{vac}}|\mathcal B|\\
   &\hspace{25mm}
      -M_0\sum_{i\in\mathcal B}\|\phi\|_{2,i}^2
                       -\sum_{i\notin\mathcal B}\mathcal P_i(\phi)\bigg]
                              \mathcal R_\sigma(\phi).
\end{align*}
For an angular partition $T_{\mathcal B_{\mathrm{ang}}}(n)$
with its prescribed endpoint set define
\[
 \mathcal Z_{\mathcal B_{\mathrm{ang}}}(n)=
 \frac{\exp(u\mathcal A_{\Omega_0}(n))}{D(\one)}
        \sum_\sigma\mathbb E_{x,\xi}\mathcal I_\sigma .
\]
Then the trace at zero connection is exactly
\begin{equation}\label{eq:reassembled}
 Z_M(0)=\mathcal V_M\int\prod_i\frac{\dd\theta_i}{2\pi}
 \sum_{\mathcal B_{\mathrm{ang}}} T_{\mathcal B_{\mathrm{ang}}}(n)
      \e^{-u\mathcal A_{\Omega_0}(n)}
                 \mathcal Z_{\mathcal B_{\mathrm{ang}}}(n).
\end{equation}
This follows by the two partitions of unity and the
Wick and radial identities after \eqref{eq:massfree}.
The expression for $\mathcal I_\sigma$ precedes both
real translations. After them use \eqref{eq:actualL}
and \eqref{eq:changeh} for that same integral. In
particular \eqref{eq:division} restores
$D(b^0)/D(\one)$ inside the radial integration. An
aligned value at nonzero connection requires a
transport convention before taking current derivatives.
For two physical source letters at zero connection
replace $Z$ only in the numerator of $\mathcal G_\sigma$
using the ordered insertions of Appendix~\ref{app:b4} and Section~\ref{loc:8.1}. The logarithm
then includes its degree-two contact, even at no holes.
These are coefficient identities. A convergent expansion
of $\mathcal Z_{\mathcal B_{\mathrm{ang}}}$ with the required
spatial weights is a further assertion.

\paragraph{Unprotected threshold complements.}

A smooth complement at a selected cell requires the
maximum of the field at the argument being evaluated
to exceed $cR_{\mathrm{el}}$. The same is true of its
differentiated transition. In a finite difference the
argument is the particular partial sum, so this test
cannot be imposed on the complete field instead.
For centres in $A$ outside the protected part one can
pay a fixed cost per cell and sum the test choices
there by $\exp(C|A|)$. Elsewhere split the test at
half the threshold between the random and deterministic
parts. For the random part the point variance bound of
Lemma~\ref{lem:tilt} and a union over at most $T^{-C}$
fine points give
$\exp(-c_mR_{\mathrm{el}}^2/(1+\ell_T))$ per selected cell
in any fixed single-cell norm. Use the product estimate
preceding Proposition~\ref{prop:ordinarylog} and fixed
H\"older exponents for the other constrained factors.

For the deterministic exceedances $S'$ apply
\eqref{eq:partialrows} to these targets only.
Its left side is at least $c R_{\mathrm{el}}^2|S'|$.
Multiply by a small multiple of $s_{\mathrm{rad}}^2$. The quadratic
on the right fits the $s_{\mathrm{rad}}^2$ term of Lemma~\ref{lem:tilt}
on $D$ and the small exterior radial margin elsewhere.
Indeed the column bound controls its norm and the row
bound gives diagonal sum at most $C_m s_{\mathrm{rad}}^2|S'|$.
There is no point variance loss on these deterministic
columns. The splitting therefore leaves a factor
\begin{equation}\label{eq:manythreshold}
 \exp\bigl[-c_m R_{\mathrm{el}}^2
         \min\{s_{\mathrm{rad}}^2,(1+\ell_T)^{-1}\}\bigr]
\end{equation}
per selected complement outside the collar. Since
$1/s_{\mathrm{rad}}\le P$ and $R_{\mathrm{el}}^2=T^{-1/32}$, the exponent
absorbs the two choices per centre and the fixed norm
losses, still giving $\exp(-T^{-1/32}/P)$ after enlarging
$P$. Each centre is tested once regardless of derivative
order. No further gain is required from
a threshold in the core.

\needspace{7\baselineskip}

\subsection{The connected expansion}\label{loc:11.6}

In \eqref{eq:reassembled} a specified set of angles has already
been assigned its leading energy. It remains to justify the
expansion of the factor multiplying this exponential. In estimating
a sum over sets containing one cell, that cell might belong to a
collar, to an ordinary term lost in the division, or to a distant
piece of an electronic kernel. Each possibility must allow the
same summation over the other cells.

\subsubsection{Disjoint supports and marked positions}

Here we give the summation implication separately from
the estimates on individual insertions. It also specifies
which weights have to be checked before invoking it.

\begin{lemma}\label{lem:attach}
Let a countable list of labelled objects have nonempty
finite supports $S_o$, nonnegative weights $w_o$ and
\[
 b=\sup_i\sum_{o:\,i\in S_o} w_o\e^{(\kappa+\lambda)|S_o|}.
\]
Suppose a link between specified sites $i,j$ has
nonnegative cost $K_{ij}$, including the weight
$\exp(\kappa l)$ for any added length $l$, with
$\sup_i\sum_j K_{ij}\le D$. For $Db\le\lambda$,
the sum over rooted trees of objects containing a
prescribed site in the root, with the factorial for
unordered children, is at most $b$ with weight
$\exp(\kappa\sum_o |S_o|)$ and the indicated link
costs. This bounds connected families of distinct
objects if one sums their spanning trees, or labelled
lists with the exponential factorial.
\end{lemma}
\begin{proof}
With a bound $z\le b$ on the subtree through an
attachment site, all descendants immediately below
$o$ cost at most $\exp(Dz|S_o|)$. The weighted root
sum stays below $b$, starting with no descendants.
For distinct objects the child factorial cancels
their possible orders. The same calculation with
labelled lists follows by distributing the nonroot
labels among the subtrees. Monotone convergence
removes the depth and catalogue cutoffs.
\end{proof}

For the ordinary factors of Lemma~\ref{lem:cover}
first group the selected supports by intersection.
A connected group has a connected union $Y$ because
each individual support includes its local paths.
At fixed union take the same radial restriction on
every cell of $Y$, including cells used only to fill
paths, and keep the state tests on all potential reads
before expanding unused tests. Additional integration
variables have the original marginal. The proximity
components in the next pass are then the same for
the whole sum in the norm of Lemma~\ref{lem:cover}.
A minimal subcover can be disconnected by intersection,
as for $\{i\},\{j\}$ in the family also containing
$\{i,j\}$ for neighbours $i,j$. Nevertheless every
such cover is connected by overlap or adjacency.
Otherwise the entire covered union would split into
two nonadjacent sets. Use this larger link relation
in the bound alone. Lemma~\ref{lem:attach} with a
fixed fraction of $c'$ from Lemma~\ref{lem:cover}
and $D$ the size of the unit ball gives a rooted
row at most $C_{d,q,\delta}u^{-1/2}$ for these
connected ordinary groups. The initial hypothesis
is the weighted \emph{sum} in \eqref{eq:shortordinary}.
Pointwise exponential decay alone would be insufficient,
as there are $2^l$ distinct supports of monotone paths
of $l$ steps from the origin on sufficiently large tori.

\paragraph{Positive covariance powers.}

For either Gaussian pass let $R_s$ be its own proximity
radius. In product marginal coordinates multiply the
off-diagonal covariances by $z_{ij}$ as in
\eqref{eq:crossradius}. Cauchy extraction on the circles
there supplies
\[
 \prod_{i<j}\exp(-c_0 k_{ij}\dist(U_i,U_j))
\]
for the selected powers. The modulus of the density
costs at most $\exp(C_p\e^{-c'R_s}\sum_i|U_i|)$ on
the ordinary part by the density calculation after
Proposition~\ref{prop:whiten}, with the separate common
core allowances when present. The coefficient factors
over components joined by positive powers, proximity
and every original incidence, since all other cross
parameters are set to zero. A joint function of several
pieces is kept throughout. Each positive-power pair
is represented by a closest pair of sites with a
canonical shortest path. After retaining a fraction
of its rate for this path, its total cost over positive
powers is at most $C\e^{-c_0\dist(U_i,U_j)/2}$.
The product of one plus these costs over surplus pairs
is bounded by $\exp(C\e^{-c''R_s}\sum_i|U_i|)$ by
the closest-site sum. A prescribed site on an added
path has at most $C(1+l)^4$ possible endpoint pairs
for length $l$, since both endpoints are within
distance $l$. Thus rooting on such a path also uses
a summable row with a reserved length exponential.
One may equivalently root a translation-independent
majorant by summing its translates, using the total
number of occupied sites and path lengths once.

A proximity link is between original occupied cells.
For the bound choose a tree of crossings between the
objects it connects, without paying for the diameter
of an object at each crossing. To see the count, contract
each original joint function to one vertex, retaining
all its incidence sites for possible links. Connect
the vertices inside each proximity component along
actual neighbouring occupied cells with distance less
than $R_s$, then connect the components by the selected
positive powers. Remove redundant links to get a tree
on the vertices. Only links between distinct objects
need a new proximity path. Inside one object, distinct
local pieces that are already joined by a long electronic
edge need no such path. The row between attachment
sites is bounded by
\[
    \e^{\kappa R_s}\one_{\{\dist<R_s\}}
                    +C\e^{-c_0\dist/4},\qquad \kappa<c_0/4 .
\]
When a positive power is internal to an object it is
included in the surplus estimate, with its path cost.
For a given configuration choose the proximity paths
by an order fixed on the whole catalogue and then
restricted to the component. Use the same convention
on all trees and witness pairs: a disjoint additional
component must leave every earlier choice unchanged.
The positive-power families lost
when dropping the surplus links were summed before
this tree bound. Actual electronic edges remain
unfilled. The angular allowance on the original good
bonds remains valid on adding paths, by nonnegativity.

\paragraph{Removing residual exclusions.}

Between different groups after a Gaussian pass there
is still an exclusion at distance less than $R_s$
on the original fluctuation or radial cells. Two
disjoint singleton supports within this distance
already demonstrate the difference from disjointness.
Keep these tests until the corresponding integrations
are complete. Merge intersecting decorations with their
internal tests. On a labelled list $D$ of the resulting
disjoint supports let $E_{ij}$ indicate a failed
original exclusion. For each tree $t$ on a subset
of $D$ use a fixed edge order and let $L(t)$ consist
of the nontree edges later than every edge on their
tree path. Give $t$ the coefficient
\[
 c(t)=\prod_{ij\in t}(-E_{ij})
                  \prod_{ij\in L(t)}(1-E_{ij}).
\]
Indeed the graphs giving $t$ by increasing-edge
selection are exactly $t$ with any subset of $L(t)$
added. This includes the singleton of weight one.

For a nonzero term fill each edge between a chosen
witness pair at distance less than $R_s$ by a shortest path.
For $A\subseteq D$ nonempty let $m(A,Y)$ sum
$\prod_t c(t)$ over forests on $A$ whose filled tree
supports have connected intersection graph and union
$Y$. Then
\begin{equation}\label{eq:forest}
 \prod_{\{i,j\}\subset D}(1-E_{ij})
  =\sum_{\pi\ {\mathrm{partition}\ of}\ D}
    \ \sum_{\{Y_A:A\in\pi\}\ {\mathrm{disjoint}}}
                          \prod_{A\in\pi}m(A,Y_A).
\end{equation}
Expand the left side in graphs, select a tree per
component and partition the forest by intersection of
its filled supports. Conversely disjoint unions on the
right reconstruct a unique forest with these parts.
Unselected edges between trees have weight one.
The order and path rules restrict to each tree,
so averaging independent symmetric choices also works.
If only $E_{12}=1$ and its path meets a third support,
the empty edge set contributes $1$ and the filled edge
with the third singleton contributes $-1$ on their
joint union. Keeping only the pair would miss this
cancellation.

\paragraph{The cost of the last two tree sums.}
\label{par:lastforest}
Write $Y_i^-$ for the support just before this exclusion
expansion. For arbitrary nonnegative bounds $Q_i$ put
\[
 q_-=\sup_x\sum_{i:\,x\in Y_i^-}Q_i\e^{3\zeta|Y_i^-|},
 \qquad A_s=\sup_x|\{y:\dist(x,y)\le R_s+1\}|
              \le C(1+R_s)^2 .
\]
If $A_s\e^{2\zeta(1+R_s)}q_-\le\zeta$, then
\[
 \sup_x\sum_{D,Y:\,x\in Y}\e^{\zeta|Y|}
    \sum_{\text{forests in }m(D,Y)}
       \biggl|\prod_t c(t)\biggr|\prod_{i\in D}Q_i
 \le A_s q_- .
\]
Here disjointness is imposed before the forest and
the inner sum includes any path averaging probabilities.
Indeed $|c(t)|\le\prod_{ij\in t}E_{ij}$. A tree edge
can be counted by summing all witnessing endpoint
pairs, allowing $1+R_s$ sites per path. Use
Lemma~\ref{lem:attach} with output exponent $2\zeta$
and loss $\zeta$. A tree through a prescribed original
site costs at most $q_-$. For a root on any added path
one original endpoint lies in the displayed ball.
Sum over that endpoint, also allowing the original
root itself. This costs $A_s$ just once per rooted
tree. Discarding the other path constraints here is
valid since the total choice probability is one.
Apply the lemma again to the filled trees with the
intersection kernel, output exponent $\zeta$ and
loss $\zeta$. Its condition is $A_s q_-\le\zeta$.
Dropping exclusions only in these positive sums gives
the assertion, including a one-vertex forest.

The estimates just given apply with several successive
uses of Lemma~\ref{lem:attach}. For a fixed finite
number of uses divide the spare exponent into that
many fractions, including the cost of possible roots
on paths. On the constrained pass fix $R_\xi$ before
$d$ and charge the fixed losses to fluctuation cells.
Only on the radial pass make $\exp(-c'R_x)$ small
compared with the allocated fraction, choosing
$R_x>2$ after the radial gap is fixed. The resulting
finite link costs can be paid by taking $u$ large for
the ordinary rows and $T$ small for electronic rows.
In particular on the radial pass a rate proportional
to $d$ in Proposition~\ref{prop:whiten} permits a
remaining $\kappa$ proportional to $d$ with a smaller
numerical coefficient. This argument requires a row
bound for \emph{each} type of initial object. It does
not supply such a bound for an unspecified insertion.

\paragraph{Powers and diameters on the original incidences.}

For the portion of a connected coefficient represented
by electronic hyperedges $h$, keep the individual
original endpoint diameters before any attachments.
Suppose the filled local pieces have total internal
connecting length $l$ and there are further marked
chains of lengths $l_j$. Then
\[
  1+\operatorname{\sysr{diam}}(Y\cup\mathbf b)
       \le(1+l)\prod_h(1+\operatorname{\sysr{diam}}h)
                          \prod_j(1+l_j).
\]
Indeed a simple path in the bipartite graph of local
pieces and electronic edges crosses any one hyperedge
at most once. Use its original pair of entry and
exit positions. Motion within pieces and along
marked chains is bounded by their summed lengths.
Cubic moments of the local lengths are therefore
paid by the spare exponential. One cannot charge
the enlarged diameter at every incidence. For $r$
incident edges on a single length $l$ this could
produce $(1+l)^{3r}$, which exceeds any fixed
exponential in $r+l$ along $l=r\to\infty$.

For a prescribed star of size $b$ the connected
cover, exclusion tests through $R_0/2$ and collar
cost $O(R_0^2 b)$ sites. The shapes through one site
are bounded by $(C(1+R_0)^2)^{2(b-1)}$ by traversal
of a tree. Even the product of this count with
$\exp(C_m F^C b)$ is absorbed by a fixed fraction
of the gain of Proposition~\ref{prop:angles}. In
a fixed connected coefficient with $k$ exterior
occurrences, reducing the radius gives
$(C_m T^{1/384})^k$ by Proposition~\ref{prop:restore}.
For the ordinary good average the estimates below give
$T^{3/4}R_+^6=T^{41/64}$ for the two quartics with
one shared white coordinate and $T^{3/4}R_+^4$ for
the remaining terms beyond the single quadratic and
quartic, up to $P$ factors. The long tuple power
$R_{\mathrm{el}}^4 K_f^{-6}$ is $T^{85/32}$. Thus for
these estimates any sufficiently small fixed
$\kappa''>0$ permits a weight
$T^{-\kappa''\max(1,\deg h/4)}$
when an incidence is paid by a distinct original
occurrence or prescribed label. An occurrence with
no gain, such as a distinguished derivative, needs
a separate finite marked row.

If $t_Y>1$ pieces are connected by the hyperedges then
$t_Y\le\sum_h\deg h$. Hence any fixed $H_1^{t_Y}$ can
be paid by a fraction of those powers since
$H_1^{\deg h}T^{\kappa''\max(1,\deg h/4)/2}\le1$
at sufficiently small $T$ after $H_1$ is fixed.
For a single piece charge $H_1$ only once. In
particular a constant depending on $u$ at this
point must not be used per input ordinary object.

\paragraph{Two distinguished letters.}

The following is a conditional counting statement.
Suppose the absolute rows of the one- and two-letter
input coefficients with the indicated positions and
length weights are $D_1,D_2<\infty$ at fixed $U,T$.
Root at every possible cell of the support and sum
the mark positions. Include $H_1^{t_o}$ for the
number of original local pieces of a marked object
or retain the incidence powers paying it as above,
allowing a bounded number of missing powers. This
condition cannot be dropped. For instance translates
of $j$ isolated cells at spacing two with a single
mark at the first cell and weights
$\exp(-(\kappa+\lambda)j)(1+j)^{-8}$ have bounded
rooted third moments with the spare exponent $\lambda$.
They violate the row with $H_1^j$ for $H_1>\e^\lambda$,
regardless of a fixed positive radius for that mark.
Give two distinct commuting square-zero letters
weight $\varrho_T$ each, also when the positions
coincide. With the subset convolution for the product
the sum of the four weighted absolute coefficients
is submultiplicative. Position sums are taken on
the indicated incident objects, using the preceding
diameter inequality. For
$2\varrho_T D_1+\varrho_T^2 D_2$ smaller than the
spare initial row in Lemma~\ref{lem:attach}, the
same proof applies to the weighted sum. Undoing the
weights costs at most $\varrho_T^{-2}$ if
$0<\varrho_T\le1$. For a scalar contact one must
root at the first mark, since its low support can
be empty. In particular this argument for connected
coefficients makes no claim of summability over
the second centre of two separate charged factors.

\needspace{7\baselineskip}
\subsubsection{Summation over the electronic holes}

There is a useful strengthening of the common-density
argument. For a fixed list, Proposition~\ref{prop:angles}
allows an arbitrary common tilt, including one mixing
cores. For a sum over partitions we can actually take
a sum of individual star tilts for the errors of
Lemma~\ref{lem:tilt}.

\begin{lemma}\label{lem:starproduct}
In the two comparisons leading to
Proposition~\ref{prop:angles}, with the fixed errors
of Lemma~\ref{lem:tilt}, one can choose
$A_*[X]=\sum_a A_a^*[X_a]$, where the form for a star
depends only on its own shape and location. The forms
have relative norms $o(s)$ and traces at most
$F^C |B_a|$ individually. Scalar errors of the form
$\exp(C_m F^C b_*)$ may likewise be charged per star.
\end{lemma}
\begin{proof}
Whiten $Y$ in the product of the original marginals
on the individual $.415R_0$ neighbourhoods. These
neighbourhoods are separated by $.17R_0$ or more.
Their union covariance in these coordinates has
norm at most $1+C\e^{-c'R_0}$ by the bipartition
argument after \eqref{eq:crossradius}. The same
holds for $X$ on the cores. For $L$ in
Lemma~\ref{lem:common} take the direct sum of the
within-star cross covariances of $Y_a$ with $X_a$.
All the deleted cross terms have operator norm
$O(\e^{-c'R_0})$. Indeed $X_a$ is a whitened
subrestriction of $Y_a$, hence a coisometric image
in that marginal. The off-diagonal matrix from $X$
to $Y$ is the off-diagonal matrix on $Y$ composed
with these adjoints. This remains true for the
unperturbed component product, since all cells of
a star neighbourhood belong to the same proximity
component. For the latter assertion the mandatory
collar about a star must be connected by occupied
cells. Include also a fixed shortest path for each
edge of a spanning tree of the failed cells of
that star, with jumps at most $R_0$. These paths are
in its $R_0/2+O(1)$ neighbourhood. They may connect
different stars, which causes no change to the
separation of their inner neighbourhoods. Include
these bounded-test cells in both Gaussian passes.
The excess cost is $O(R_0^2|B_a|)$ per star. The
perturbation from the circles still crosses the
$.05R_0$ buffer at $X$.

Every term of the fixed positive form on $Y$ lies
inside one such neighbourhood. The coefficients in
Lemma~\ref{lem:tilt} are uniform over all other
objects, since every incoming column was bounded by
the sum over all possible targets. Thus $J^* A_\circ J$
in Lemma~\ref{lem:common} splits into the claimed
blocks. Choose the coefficient of $\eta I$ uniformly
at its upper bound. The two comparisons add such
forms, and the proof of Lemma~\ref{lem:tilt} gives
the trace separately. The scalar statement follows
by additivity of $b_*$.
\end{proof}

For a nonempty collection $P'$ of mutually compatible
stars let $c_{P',\gamma}$ be the coefficient of
$\omega_{P'} f^\gamma$ in $\log(\mathcal G_\sigma)$ at
zero physical sources, including all restored white
labels. Every slot in $\gamma$ is a physical exterior
field position, with sign and multiplicity. To see the
dependence on other stars, first use independent regular
variables of both signs near zero, fixing the exceptional
arguments. Let $\rho_{\mathcal B}$ set the regular slots on
$\mathcal B$ to zero. Then
\begin{equation}\label{eq:slotrestriction}
 [\omega_{P'}]\log(\rho_{\mathcal B}\mathcal G_\sigma)
   =\rho_{\mathcal B}[\omega_{P'}]\log(\mathcal G_{P'}) .
\end{equation}
Setting all other markers to zero preserves the denominator
and removes precisely the subsets using those markers.
This substitution and $\rho_{\mathcal B}$ commute with the
logarithm about one. The restriction is the same in every
submoment, also for the empty list and coefficientwise
with the physical letters and connection of Section~\ref{loc:8.2}.
For $V$ only the regular substitution is needed.
Thus another star can delete a monomial only at an
original slot, before applying $\tau_f$. A projection
after a nonlocal filter need not give this deletion.
Retain the absence test at every slot and use the actual
coefficient after summing the auxiliary labels.
Put $b(P')=\sum_{a\in P'}|B_a|$ and
\[
 j(P',\gamma)=
 \sup_n\int |c_{P',\gamma}(\Phi|_{\cup_{a\in P'}B_a})|
 \prod_{a\in P'}\Bigl[
 \one_{\mathcal D_a}\e^{R_a(X_a,n)+A_a^*[X_a]}\dd\gamma_{0,a}(X_a)
 \Bigr].
\]
Here the hole coefficient is evaluated only on its
own stars. Take $S(P',\gamma)$ to be the union of
their mandatory collars and exclusion tests, their
local filling paths, and the sites of $\gamma$.
For the exclusion of two stars within $R_0$ one may
include balls of radius $\lceil R_0/2\rceil+1$ and
check the actual distances within intersecting
groups. All sites other than the slots are within
$C R_0$ of an actual failed cell. Thus
$|S(P',\gamma)|\le C R_0^2 b(P')+|\gamma|$
before exterior decorations. Use hyperedge diameter
$L_h$ on the original positions of the failed cells
and exterior slots.

\begin{proposition}\label{prop:starrow}
Under the electronic assumptions of
Proposition~\ref{prop:restore}, for every fixed
$C_0,C_1$ and $\kappa\ge0$, and sufficiently small
fixed $\zeta>0$, one has
\begin{align*}
 \sup_i\sum_{P',\gamma:\,i\in S(P',\gamma)}
 & j(P',\gamma)\,(C_0 R_{\mathrm{el}})^{|\gamma|}
     \exp\big(\kappa |S(P',\gamma)|+ F^{C_1}b(P')\big)\\
 &\quad\cdot(1+L_h)^3 T^{-\zeta (b(P')+|\gamma|)}
                 \le \exp(-T^{-1/32}/P)
\end{align*}
after enlarging the slowly growing $P$. The constant
$C_0$ can include the fixed read cost at each exterior
occurrence. For a partition of a prescribed list of
stars the corresponding integrated upper bound after
the common comparisons is the product of the $j$'s
when the remaining factors have been bounded by
scalar costs and the fixed common forms above.
\end{proposition}
\begin{proof}
First keep $P'$ fixed. The proof of
Proposition~\ref{prop:restore} permits reserving the
weight $\exp(\tau(P',\gamma)/Q_T)$ after increasing
$Q_T$. In fact the connected logarithm is a union
of trees joined at shared labels. Use one fixed
fraction of their length before summing failure
labels and descendants. Erasing auxiliary vertices
by the doubled traversal through the original sites
and stars costs at most a factor two. Travel inside
a star is free in this tree metric. This operation
does not consume any radius per exterior site.
The weighted bound holds for simultaneous increments
as in \eqref{eq:fixedholes}, including the absolute
series in \eqref{eq:holealgebra}. Thus one can keep
$\mathfrak H_{2R_{\mathrm{inc}}}$ in $j$, taking the
supremum and integral separately on each coefficient.
Apply Proposition~\ref{prop:angles} with these scalar
weights, also including $R_+^{|\gamma|}$. It gives
\[
 \sum_\gamma j(P',\gamma) R_+^{|\gamma|}
               \e^{\tau(P',\gamma)/Q_T}
 \le\exp\biggl(-\frac{c_m s R_{\mathrm{el}}^2}{1+\ell_T}b(P')\biggr).
\]
Choose $\zeta<1/384$. The conversion to the desired
radius, including $\exp(\kappa|\gamma|)$, costs at
most one per occurrence for small $T$. Also
$L_h\le R_0 b(P')+\tau(P',\gamma)^4$ by following
a simple path on the contracted supports. A fraction
of the reserved length therefore pays the cubic moment
at cost $C Q_T^{12}(1+R_0 b(P'))^3$.

The remaining weight must sum the positions of the
stars even if the root is an exterior slot. Drop the
other exterior positions by doubled traversal, keeping
the prescribed root as a singleton if necessary.
For a root in a collar first choose a failed cell
within $O(R_0)$ of it, at cost $C(1+R_0)^2$. Otherwise
there is an extra tree edge to the root. One may
use the additional singleton in either case by
increasing the cost by $\exp(C(1+R_0)^{1/4}/Q_T)$.
The length on this smaller tree is at most twice
the original length plus the possible root correction.
Bound its exponential by the sum over rooted trees
with edge weights $\exp(-(1+\dist)^{1/4}/(C Q_T))$.
For a child shape of size $b'$ the translation sum
from a parent of size $b$ costs $C Q_T^8 b b'$ by
the two-dimensional distance sum. The shape count
given above uses only a fixed exponential in
$b'\log(2+R_0)$.

For explicit accounting, for $k$ outgoing edges
at a star the parent and child endpoint factors cost
at most $b^{k+1}$. Ordering these children and dividing
by $k!$ costs at most $2^{k+1}\exp(b)$ after using
$b^{k+1}\le(k+1)!\exp(b)$. The number of ordered
rooted tree shapes with $l$ edges is at most $4^l$
by recording the outward and return steps. Distinct
children have distinct positions or shapes before
dropping the exclusions. Consequently the entire
additional logarithmic cost, including the displayed
footprints and the star powers of $T$, is at most
\[
 C_m\big[F^{C'}+(1+\ell_T)^{C'}\big]\, b(P')
\]
with a fixed exponent $C'$. This is less than any
fixed fraction of $s R_{\mathrm{el}}^2 b(P')/(1+\ell_T)$
for small $T$. The remaining geometric sums over the
positive sizes and number of stars give the stated
row.

Finally the exponential of the connected series in
commuting square-zero star variables sums precisely
over partitions of the selected list, with no
factorial left for the unordered parts. In the
common bound the core integral of the product
factors over those parts by Lemma~\ref{lem:starproduct}.
The supremum of a product is bounded by the product
of the individual suprema. Thus the connected parts
can enter Lemma~\ref{lem:attach} directly with the
row just proved. One never pays the number of set
partitions of a large unlocated catalogue. This
factorization applies to the positive core bound.
The actual coefficients $K_R^\sigma$, the occupied
set in \eqref{eq:division}, the translations and the
two families of proximity components continue to
use the full list $\sigma$.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{The exterior of the exceptional regions}

We specify how to use the exterior reserve for
localized products. In particular a small error in the
norm of a quadratic is insufficient if one has already
summed away its support.

\paragraph{A bound before choosing a common marginal.}

Keep the list of paths in each power of the exponential.
Different lists may require different Gaussian restrictions.
For example a cancellation $q_1+q_2=0$ at fixed fields
gives no absolute estimate on lists using one term alone.
Group the exponential by anchor and type before any
restriction. This preserves the original multiplicities
by the multinomial identity. Keep every path and test
as a label until the integration support has been chosen.

At a prescribed anchor $i$ write the exponent as
$\sum_\tau q_{i\tau}$ with a connected path to each input,
total length $l_\tau$ including tree degrees, and
\[
 |q_{i\tau}|\le b_{i\tau}
       \prod_{\nu=1}^{p_\tau}(1+|z_{j_\nu}|),\qquad
 p_\tau\le2,\qquad
 \sum_\nu\dist(i,j_\nu)\le C_{\mathrm{path}}(1+l_\tau).
\]
Here $|z_j|^2=x_j^2+\|\xi\|_{2,j}^2$ with unused
coordinates omitted throughout each list. Repeated inputs are allowed. For the actual
unbounded inputs $I_i$ of a nonempty ordered list take
\[
 X_i=1+c_\sigma\sum_{j\in I_i}
              \e^{-\sigma\dist(i,j)}|z_j|^2 .
\]
Choose $c_\sigma$ so the kernel has column sum at most
one, uniformly on the torus. Thus $\sum_i(X_i-1)$
costs each used squared norm at most once regardless
of multiplicities. Split the allowance between a fixed
number of types at the same anchor. For $0<\zeta\le1$
and $0<C_{\mathrm{path}}\sigma<a$ we have
\begin{equation}\label{eq:tailordered}
 \frac1{n!}\prod_{j=1}^n
       \e^{a l_{\tau_j}}|q_{i\tau_j}|
 \le \e^{\zeta X_i}
       \prod_{j=1}^n
       \Bigl(C_\sigma\zeta^{-1}\e^{2a l_{\tau_j}}b_{i\tau_j}\Bigr).
\end{equation}
Indeed each input costs $C_\sigma\sqrt{X_i}$
times $\exp(\sigma\dist(i,j)/2)$,
and $(\zeta X_i)^n/n!\le\e^{\zeta X_i}$.
The empty list costs one without a tilt. For purely
linear terms $p_\tau\le1$ the same argument with the
square root gives the sharper numerical bound
\[
 \frac1{\sqrt{n!}}\prod_{j=1}^n
       \Bigl(C_\sigma\zeta^{-1/2}\e^{2a l_{\tau_j}}b_{i\tau_j}\Bigr)
\]
after removing $\e^{\zeta X_i}$. It requires no small
ratio since $\sum_{n\ge0} t^n/\sqrt{n!}\le\sqrt2\,\e^{t^2}$
by Cauchy--Schwarz with weights $2^{-n}$.

For quadratic lists let $B_i$ sum the single numerical
factor of \eqref{eq:tailordered} over $\tau$. For $r=1,2$
let $B_i^{(r)}$ use instead the coefficients bounding
the derivatives of $q_{i\tau}$ with the same power
convention, summed over the $r$ bond positions with
weight $(1+\max_b\dist(i,b))^3$ in cell units.
Include all paths of differentiated entries even if
their value at zero is zero. For $B_i<1$ the unmarked
nonempty row and the first two differentiated rows
after extraction of the tilt cost respectively
\begin{equation}\label{eq:tailmarked}
 \frac{B_i}{1-B_i},\qquad
 \frac{B_i^{(1)}}{(1-B_i)^2},\qquad
 \frac{B_i^{(2)}}{(1-B_i)^2}
       +\frac{2(B_i^{(1)})^2}{(1-B_i)^3}.
\end{equation}
Indeed there are $n$ placements on one factor and
$n(n-1)$ on distinct factors. The two separate weights
dominate the joint one. The factorial is used before
the placement sum. These estimates also cover a purely
marked term without dividing by its value at zero.
For linear lists allow the same placements in the
square-root series. The resulting polynomial in $n$
is absorbed by increasing the base by a fixed factor,
with the marked row constants outside the power.

\paragraph{Assignment of the endpoints.}

Keep the signs in the identity. The following estimates
are for the numerical sums at each permitted anchor.
Retain all short real squares as specified before
\eqref{eq:radialtrace}.
\begin{enumerate}
\item In $J_a$ the differences of kinetic and radial
squares contain a column from outside $K_a$ or a bounded
tree with a leaf outside $I$. Each term of
\eqref{eq:changeh} has a factor $h_*$. The linear source
in \eqref{eq:actualL} through $.44R_0$ includes a tree
reaching past $.445R_0$, also at holes. These assertions
hold after varying the connection since the bounded
input on $I$ is identically zero. In $A\setminus\bigcup_a J_a$
the $1-\theta_i$ radial square retains all columns
from $A$. Its discarded pairs travel at least
$.01R_0-O(1)$ on one column. For the other radial
tails below put any pair with a column of length
at least $.004R_0$ in this same long class.

For each of these sums
\[
 \sum_\tau \e^{2a l_\tau} b_{i\tau}\le T^{-C_m}\e^{-c R_0}.
\]
Reserve part of the exponential from
Lemmas~\ref{lem:localGaussian} and~\ref{lem:boundedcentre}
on the long path, then sum each column or tree at its
anchor. The same estimate for the differentiated sums
follows from the chains in Lemma~\ref{lem:constrainedmarks}
below. There are at most two changed links and a fixed
number of local kinetic stencils. Their mesh losses
are polynomial in $1/T$ by the prescribed mesh and
finite stencil bounds. The detours to the marked bonds
pay the third moment with a reduced rate.
Take $\zeta=\exp(-cR_0/2)$, reducing $c$ first if needed.
All three rows of \eqref{eq:tailmarked} are exponentially
small in $R_0$, and the tilt fits Lemma~\ref{lem:tilt}
even with the full mesh rank.

\item At a centre with $\theta_i\chi_i>0$ the difference
between $k_i(x)$ and the retained local square uses
all pairs except those with both columns short.
The remaining pairs after the long class have lengths
below $.004R_0$, so both inputs lie beyond $.415R_0$
by the lower bound $.42R_0$ on the centre distance,
allowing for the fixed stencil. One column reaches
$R_b/4-O(1)$ and the weighted row is $C_d\e^{-c_dR_b}$.
The split uses column lengths alone. No test for
the absence of another star at an omitted endpoint
is required.

\item For $1-\chi_i>0$ put $\hat x=\sqrt u\,\hat t$.
The remaining returned square is
$(1-\chi_i)[k_i(x)-k_i(\hat x)]/2$.
In each column product use
\begin{equation}\label{eq:tailanchor}
 x_j x_l-\hat x_j\hat x_l
       =(x_j-\hat x_j)x_l+\hat x_j(x_l-\hat x_l).
\end{equation}
Anchor at the index of the difference, say $j$,
interchanging indices in the second product.
It is in $I$ or has $t_j>1/2$, hence belongs to
$A$ or a declared radial exception. Its distance
to $i$ is at least $R_b-O(1)$ by the plateau.
Keep both paths $j,i,l$ and the weight test at $i$
in the term, including all profile incidences there.
The row at $j$ costs at most
$C_d u\e^{-c_dR_b}$ by summing the exponential
columns first over $l$ and then over $i$, allowing
$\sqrt u$ for each bounded input. The longer pairs
use the first class with the same order of summation.
Otherwise both endpoints are exterior since $i$
is outside $A$. Charging a constant at every possible
$i$ here would produce a volume factor.
\end{enumerate}
For the last two classes outside the long part take
$\zeta=u^{-k_0}$ and increase the multiplier in
$R_b=C_d\log(2+u)$ so that $B_i\le u^{-k_0}$.
These are real radial forms independent of the
connection. Their tilt is paid by \eqref{eq:radialtrace}.
On the remaining strip of $A$ the linear source uses
the purely linear estimate with
$\zeta=s_{\mathrm{rad}}^2/(1+\ell_T)$. Its weighted coefficient row
costs $C_m$ by the bounded input trees, so the scalar
logarithmic cost is at most $C_m/\zeta$ per collar
site as allowed after \eqref{eq:localfour}. In particular
this argument does not require the linear coefficient
to be small at the outer edge of $A$. Only the one or
two differentiated links incur the additional mesh
losses, outside this exponential.

Use one owner for each anchor in intersecting supports
and keep the exact intersection tests. After the common
tilts the quadratic lists cost at most
$\exp(\sum_i(\zeta+2B_i))$ including the constant parts
of the tilts for $B_i\le1/2$. Only the mandatory collars
and exceptional zones supply anchors. At a root inside
an added path reserve a fraction of its length exponential
for the distance back to its anchor. All paths join
their anchors and add no separate radial component.
The two possible differentiated factors retain
\eqref{eq:tailmarked} or the corresponding linear bound.
Thus these are listwise bounds before either Gaussian
power in \eqref{eq:jointpowers} is summed.

\paragraph{A common completion for the comparison.}

Choose a radial partition on $x_i>-\sqrt u$ consisting
of an ordinary test $\varphi_i$ supported at
$|t_i|\le2\eta$, equal to one for $|t_i|<\eta$, and
its complement there. Take $2\eta<1/2$. Let $D_{\mathrm{exc}}$
be the set with the latter choice. On unreached
ordinary sites the extension of $\varphi_i$ by zero
to the whole real axis is used in
$1+(\varphi_i-1)$. Its difference is supported on
$|x_i|\ge\eta\sqrt u$. For a set of such differences,
use
\[
 \prod_{i\in H}\one_{\{|x_i|\ge\eta\sqrt u\}}
\le \exp\biggl(-a_{\mathrm{rad}}\eta^2u|H|+a_{\mathrm{rad}}\sum_{i\in H}x_i^2\biggr).
\]
Take $a_{\mathrm{rad}}$ small compared with the spare radial gap.
The determinant product on these coordinates costs
at most $\exp(C_{d,\delta}a_{\mathrm{rad}} |H|)$, by the bounded
covariance after the permitted tilt. Every site in
$A$ already carries its actual radial test.

Keep the ordinary test on every reached ordinary
coordinate. For a fixed term set all other ordinary
radii to their aligned values \emph{only in comparing
energies}. This is allowed because no remaining
function in the term reads those radii. Use the same
completion on all cells. At an exceptional read the
short shift and this full real shift differ by at
most $C_d u^{-k_0}$ in the stronger local norm, by
the ball construction. The half-radius Cauchy bound
therefore uses the same $F_v$ for the comparison on
every cell. In particular the large-field estimate
does not require the deterministic envelope to be
a function of a single activity. The test on the
completed shift decides which upper bound to use,
and never defines an extra partition of the density.

At an exterior centre with $\chi_j>0$ first write
\begin{align*}
 \e^{-u\mathfrak E_j(F_v)}L_j(F_v,b)
  &= J_j\,\e^{-u(1-\chi_j)e_j(b)},\\
 J_j&=\e^{-u\mathfrak E_j(F_v)}L_j(F_v,b)
                         \e^{u(1-\chi_j)e_j(b)} .
\end{align*}
Keep the last factor of the first line in the ordinary
exponent. For the constrained insertion take a single
Taylor expansion of $J_j$ in $(F_v,f_b)$ at the short
sums, retaining all input paths. Where $\chi_j=1$,
Lemma~\ref{lem:localwick} retains $-2\lambda_4u d^2 P_j(F_v)$
in the bounded case. For the large estimate use the
indicated replacement in Proposition~\ref{prop:outer}.
In the transition $0<\chi_j<1$ all excess columns are
already long and $F_v-f_b=O_d(u^{-k_0})$ in local norm.
Both energy densities are Lipschitz on the bounded ball
in the stronger norm there. Hence the compensating
exponent changes by $O_d(u^{-1})$ on the complex ball
of radius $u^{-2}$, and $e_j(b)=E_j+O_d(u^{-k_0})$
at the full real inputs. The single-cell norm bound
for $J_j$ before radial integration thus has exponent
$-u\chi_j E_j+C_d(1+u^{1-k_0})$, also for the Cauchy
estimate on that ball about the short sums.
The short deterministic
remainders at these transition centres are mandatory
in the zone. Include them only in the common stability
exponential of Lemma~\ref{lem:cover}, summed once
together with the optional ordinary terms. They
require no gain from a minimal cover. Their long
parts in this bound cost $C_d u\e^{-c R_b}$ per
mandatory centre. In the actual density all tails
are expanded before taking norms, on their original
paths. For the complex kinetic ball at the other
exceptional centres the loss is at most
$C_d u^{-1}(1+(A_j^{\mathrm{exc}})^2)$ by the column
bounds, paid below along with the bounded-shift
loss. For $\chi_j=0$ the difference from
the zero-excess term carries a path as in the
argument before \eqref{eq:division}. The deterministic
kinetic change there is
$2\mathfrak E_j(f_b,E_\alpha(v-b))+
\mathfrak E_j(E_\alpha(v-b))$ before multiplication
by $u$. Its linear columns are small by the same
radius rule, and bilinear tails can be summed as
above. Keep the bounded input trees in the linear
term. On the enlarged collar the real square and the
actual polynomial have already been treated by
\eqref{eq:localfour}. There is no ordinary subtraction
on a cell carrying this whole replacement.

The comparison uses the weighted sum in
Proposition~\ref{prop:outer} together with
$u\sum_j(1-\chi_j)e_j(b)$. In the complementary
region the chord and radial subtractions of
\eqref{eq:shortordinary} cancel the remaining
kinetic and radial references, up to their stated
tails. In the weighted region the angular subtraction
is precisely $u\mathcal A_\chi$. The difference
between its full and localized versions, estimated
in the proof of \eqref{eq:outer}, consists of actual
paths rooted at this region or a deleted endpoint.
For the bounded deterministic trees use their
absolute row also for this localization. For example
the difference of the two allocations can be written
directly as the sum of the coefficient differences
in that proof, together with the deleted terms,
so a tail is selected only when its path is present.
A local maximum defining $\chi$ is computed from all
mandatory neighbourhoods that reach the site. If
several meet, retain their meeting in the support,
using the maximum once. Sites outside these
neighbourhoods have weight zero independently of
the labels beyond their prescribed balls.

\paragraph{Remaining losses on the weighted exterior.}

Take $R'$ large using the uniform exponential envelope,
then make $d$ small for that bounded ball and the
fixed constrained exponent. At bounded shifts
\[
 \|N(F_v)-N(f_b)\|_{2,j}^2\le C_{R'}(A_j^{\mathrm{exc}})^2 .
\]
Sum using Lemma~\ref{lem:excess}. The large-shift
estimate costs $C_{p_0}u d^4$ per replacement plus
$C_{d,p_0}(1+\log^2(2+u)+\log^2(2+A_j^{\mathrm{exc}}))$.
The count of replacements and
$\log^2(2+t)\le C(1+t^2)$ put these charges within
the allowance after Lemma~\ref{lem:excess}, for
large $u$. Thus a strict fraction of the $ud^2$
reserve on $t_i>1/2$ remains. The other radial
exceptions use a fraction of
$c\delta d^2 u\chi_i t_i^2$ in \eqref{eq:outer}.
Keep $c_0$ in $Q_{\mathrm{out}}$ small compared with
this coefficient. Jacobian factors on exceptional
sites cost at most $\log(1+|t_i|)$ in the exponent.
For ordinary sites treated with a whole factor the
Jacobian is bounded and costs a constant per such
site. On the inner cells use the $s_{\mathrm{rad}}^2 x_i^2$ allowance.

In particular, after extracting the good-bond
allowance in \eqref{eq:outer} the comparison on
the weighted sites has the following costs, in
addition to the original core factors, the common
small tilts and the retained support weights:
\begin{align}
 &\exp\bigg[\frac12 Q_S(x)
        -c u\omega_0^2|\mathcal B_{\mathrm{ang}}|
        -c\delta d^2 u\!\!\sum_{j\in D_{\mathrm{exc}}\setminus A}t_j^2
      +C_{d,\delta}(1+\log^2(2+u))|\mathcal Z|
      +F^C b_*\bigg] .\label{eq:zonerow}
\end{align}
Here $Q_S$ is the returned form on the used exterior
sites defined before Lemma~\ref{lem:tilt}. The
$O(u|A|)$ allowance is included in $F^C b_*$ for
$u$ fixed on the cold compact interval. The bound
refers to the constrained norm at fixed radii, with
core coordinates held as in the common comparison,
not to the pointwise density in every exterior
fluctuation. The angular factor has been taken out
only once.

For clarity the enlarged area obeys
\[
 |\mathcal Z|\le C_d\bigg[
 R_b^2|\mathcal B_{\mathrm{ang}}|+
 \sum_{j\in D_{\mathrm{exc}}}\big(\log^2(2+u)+r_j^2\big)
           +(R_0+R_b)^2 b_* \bigg].
\]
This follows by covering each endpoint, exceptional
ball and original failed cell with its enlarged disk.
On $D_{\mathrm{exc}}\setminus A$ the logarithmic costs
including an extra $r_j$ per class are an arbitrarily
small fraction of $x_j^2$ for large $u$, since
$|x_j|\ge\eta\sqrt u$ and
$\log^2(2+t)/t^2$ decreases for $t$ large. In $A$
use instead the inequality with $s_{\mathrm{rad}}^2x_j^2$ above.
The factor $1+\log^2(2+u)$ is fixed before reducing
$T$. The bad-bond cost absorbs any fixed power of
$\log(2+u)$ per bad bond. The radial determinant
in the product marginal costs $\exp(C_{d,\delta}
|\operatorname{\sysr{supp}}(\theta\chi)|)$, by the trace
calculation for $Q_S$. Thus the added areas, a fixed
exponential in their size, and the sum over integer
classes leave $\exp(-c_{d,\eta,\delta}u)$ per exterior
radial exception and a strict part of the bad-bond
gain. For a prescribed root in a ball, the number
of possible centres is at most its area up to a
constant. Reserve one more factor $\exp(-r_j)$
when summing the classes to pay this polynomial
in the radius.

Finally put all exterior radial tilts of order
$O_d(u^{-k_0})$ and those for $\varphi_i-1$ in the
exterior factor $g_\gamma$ of Lemma~\ref{lem:common}
together with $\exp(Q_S/2)$. At fixed $u$ these
tilts need not be $o(s)$. Decrease $a_{\mathrm{rad}}$ and increase
$u$ so their total quadratic form in twice the
exponent is at most $(\epsilon/8)\Sigma_\times^{-1}$,
by the row bounds and the bounded radial covariance.
Use \eqref{eq:radialtrace} at $p'=1+\epsilon/2$.
The additional log cost is at most
$C_{d,\delta}(a_{\mathrm{rad}}+u^{-k_0})$ per reached site by the
diagonal majorants of the selected tails. Use
$p=1+\epsilon/4$ in
Lemma~\ref{lem:common} and $q=pp'/(p'-p)$ for
Lemma~\ref{lem:cover} by H\"older. Choose the small
radial exponential there after fixing $q$.
The ordinary terms require only the real radial
covariance bound and their good-interval tests.
The constrained Wick exponent was fixed earlier.
This order is essential. For example at $f=0$ and
$u\to\infty$ the bounded fluctuation exponent
$-U_i(0)$ tends to $2\lambda_4 d^2\int_{C_i}{:}|\xi|^2{:}$.
In this test of the local estimate hold $d$ and
the regulated covariance fixed. At fixed mesh a
nonzero eigenvalue $\lambda$
of the restricted complex covariance prevents an
exponential moment at $2p_0\lambda_4 d^2\lambda\ge1$.
Fatou therefore excludes a bound uniform in $u$ at
arbitrarily large prescribed $p_0$ for fixed $d$.

\needspace{7\baselineskip}

\subsection{The effective angular interaction}\label{loc:11.7}

We must distinguish the cost of joining nearby cells from that
of an electronic kernel joining widely separated pieces. For
example, two small pieces joined by one long electronic line
should cost a moment of the length of that line. Charging an
exponential in the length of a connected set filling the gap
would require a different estimate. We retain a separate label
for the incidence which joins the pieces.

\subsubsection{The angular interaction at zero connection}

We record the implication for the unmarked measure.
It is useful to isolate the assumptions on the regular
electronic representation. They concern coefficients
before either of the two integrations of this section.

\begin{proposition}\label{prop:unmarked}
Assume the hypotheses of Proposition~\ref{prop:restore},
the mass splitting of Proposition~\ref{prop:filter}, the
real symmetries and the six-moment assumptions specified
for the short centres. In the good white expansion of
Lemma~\ref{lem:good} assume the same anchored kernel
rows with a third spatial moment in cell units and
the packet row and integrated column bounds there
also with that moment on either sign. Require these
estimates on the same positive representation, with
a fixed exponential enlargement of the degree. Use
the exact high covariance for the single contraction
and the threshold choices above.
For small $d=d_u$, then $\delta\ll d$, the corridor,
box, threshold and large $u$ choices of
Proposition~\ref{prop:outer} and Lemma~\ref{lem:cover},
and finally sufficiently small $T$ on the prescribed
branch, the zero-source expansion in
\eqref{eq:reassembled} has the following bounds.
There is an expansion into disjoint occupied sets $Y$
covering every prescribed bad bond with its two
endpoints, with weights $z(Y,\mathcal B_Y;n_Y)$.
On the prescribed good and bad domains,
\begin{align}
 |z(Y,\mathcal B_Y;n_Y)|\le z_Y
  \exp\biggl[\delta u\!\!\sum_{e\ {\mathrm{internal}\ good\ in}\ Y}
     (1-\cos w_e)-c_{\mathrm{ang}}u\omega_0^2|\mathcal B_Y|\biggr],
                       \label{eq:angularcost}
\end{align}
where $c_{\mathrm{ang}}>0$ and each bad bond is owned once. There are constants
$\kappa_c=c d>0$, $\kappa',\kappa''>0$ such that
\begin{align}
 \sup_i\sum_{Y\ni i,\ {\mathrm{classical}}}
   \e^{\kappa_c|Y|}z_Y&\le C_{d,\delta}u^{-1/2},
                  \label{eq:angularrow}\\
 \sup_i\sum_{Y\ni i,\ {\mathrm{electronic}}}
  \e^{\kappa_c|Y|}z_Y\prod_{h}
     (1+\operatorname{\sysr{diam}}h)^3
       T^{-\kappa''\max(1,\deg h/4)}&\le T^{\kappa'} .
                     \nonumber
\end{align}
Here the sums may retain the constituent labels.
Classical sets are connected. In the second row
the original electronic incidences join all the
remaining local pieces. A hyperedge $h$ meets
$\deg h$ such pieces, and its diameter is measured
at its original incident positions. Coefficients
are invariant under common rotation. The constants
are uniform in the admitted volumes at the fixed
parameters. This result is an implication for
zero connection, without differentiated rows.

More precisely one can take $\kappa'=1/20$ and
$\kappa''=1/6144$. On the numerical electronic
row retain also the weight
\begin{equation}\label{eq:elcount}
 T^{-(q-1)/20-N_{\mathrm{el}}/3072}\exp(g_* B_{\mathrm{el}}),
 \qquad g_*=\frac{c_m' s R_{\mathrm{el}}^2}{1+\ell_T}
\end{equation}
for sufficiently small $c_m'>0$ with the common
core margin $s$. Here $q\ge1$ counts initial electronic
objects before any attachments. For one such object
count $b_i^\circ$ original failed cells and $k_i^\circ$ exterior
slots in a logarithm, allowing an empty star list.
Count two or four original legs in a long reference
difference. Count one slot for a whole selected
short factor or a threshold complement outside $A$.
These last types have $b_i^\circ=0$. Sum $b_i^\circ+k_i^\circ$
for $N_{\mathrm{el}}$ and $b_i^\circ$ for $B_{\mathrm{el}}$, with
repetitions. The separate scalar, the tests charged
to the collar and the internal Gaussian and failed
white lists carry no such count. If the electronic
row is restricted to $Y$ with more than one local
piece, its right hand side, still with
\eqref{eq:elcount}, can be replaced by
$C_{d,\delta,m}P^C T^{83/128}$. On this restricted
row one may additionally keep $T^{-13/384}$ if
$N_{\mathrm{el}}<6$.
\end{proposition}
\begin{proof}
We first isolate the term of degree six in the regular logarithm,
since it costs two more powers of the field radius than the
remainder in \eqref{eq:goodsextic}. The main point in passing
from this logarithm to the angular measure is to keep track of
which cells are occupied. The fluctuations and the radii see
different sets of cells. We extract the two sets of covariance
powers on the same list in \eqref{eq:jointpowers}. This allows
us to sum the fluctuation terms in \eqref{eq:beforeradii}
while retaining the information needed for the radial integral.

\emph{The regular part.}
In $\log\bigl(G(f)\bigr)$ drop the constant in $f$. Use the sum
of absolute coefficients rooted at an exterior cell,
with radius $R_{\mathrm{el}}\le R\le R_+$ per occurrence
and weight $(1+\operatorname{\sysr{diam}})^3$ in cell units.
Count an occurrence at the root also if its site repeats. Denote the supremum of
these sums by $\|\cdot\|_R^{\mathrm{cell}}$. Write $V_2,V_4$
for the quadratic and quartic of $\log(\mathcal W)$
evaluated at $\tau_f f+H_Iu$. Let $B$ be the part of
$V_4$ linear in the good white variables, counting
both signs. With constants in $f$ removed throughout,
\begin{align}
 \log\bigl(G(f)\bigr)&=\nu(V_2+V_4)+S_6+\mathcal E,\qquad
                  S_6=\tfrac12\nu(B^2),\nonumber\\
 \|S_6\|_R^{\mathrm{cell}}&\le P^C T^{3/4}R^6,\qquad
 \|\mathcal E\|_R^{\mathrm{cell}}\le P^C T^{3/4}R^4 .
 \label{eq:goodsextic}
\end{align}
The square is bilinear in the logarithmic expansion.
Indeed if $B=\sum_i(b_i u_i+c_i\bar u_i)$ then
$S_6=\sum_i b_i c_i\,\nu|u_i|^2$. No reality or
positivity of the coefficients is needed.

To prove this, root an overlap tree of Lemma~\ref{lem:good}
at one exterior occurrence. By \eqref{eq:fixedslotcolumn}
the filter column summed over the cell costs at most
a constant times its $Y$ area, with normalized time. The root costs $P R^4$
and each further vertex $P T^{3/4}R^4$, by prescribing
the shared white coordinate and summing the other slots
by \eqref{eq:fixedslotrow} with the origin fixed.
These estimates use $F\le R$ and hold with a fixed
degree enlargement. For the cubic moment join the
actual paths at the common coordinates. A sum of $k$
lengths cubed is bounded by $k^2$ times the sum of
their cubes. Charge the third moment to one factor,
absorbing polynomial counts by the spare degree weights
and a fixed exponential per vertex. In the rooted tree
bound of Lemma~\ref{lem:good} one may multiply every
nonroot weight by $c/(P T^{3/4}R^4)$ for small fixed
$c$, with $P$ enlarged first. The descendant sum then
stays bounded. Undoing two such factors shows that
three or more vertices cost at most $P^C T^{3/2}R^{12}$.

A single vertex of degree at least six costs $P^C T R^6$
by the ratio $CPT R^2$. In a two-vertex list such a
degree likewise costs an extra $PT R^2$ over the
degree-four allowance there. All three bounds fit the
error in \eqref{eq:goodsextic} since $R\le T^{-7/384}$.
For two remaining vertices each must use the shared
coordinate. There are at most eight white and exterior
occurrences together. At fixed indices the absolute
white moments through order eight are bounded uniformly,
by independence and the Gaussian moments divided by
$p_F$ per distinct coordinate. This also bounds the
product of the two means in the covariance. Keep the
overlap condition before applying that bound. The total
white degree is even by common rotation. Six exterior
slots therefore occur only with two quartics linear
in white variables, giving exactly $S_6$ by the second
cumulant. All other terms have at most four exterior
slots. The column still costs $PT^{3/4}$, proving
\eqref{eq:goodsextic}. This uses the moment at the
actual occurrences even when all white indices coincide.
In the quadratic the polarization cancels in
$\log(\mathcal W)$, leaving the filtered static
residual. In the single quartic the term with
two high slots is the contraction in $c_2$,
up to the white truncation. Odd high degree
vanishes by symmetry and constants were removed
with $Z(0)$. For one truncated proper white
coordinate the variance differs from one by
$-F^2\exp(-F^2)/p_F$ by radial integration.
The column and kernel rows above therefore give
an exponentially small correction at this
contraction. The constant-field subtractions leave
exactly the short and long differences treated
before Lemma~\ref{lem:tilt}. Pure failure terms
use Proposition~\ref{prop:restore}. This accounts
for the regular part without a high-field Taylor
expansion on any hole.

\needspace{7\baselineskip}
\subsubsection{Factorization before taking absolute values}

Work initially at fixed volume with finite restrictions
on series indices. The following grouping is applied
to the coefficients of the complete series; no logarithm
of a cut-off exceptional numerator is taken.

\begin{enumerate}
\item Choose the angular labels, the electronic stars
and the radial labels with their classes. Include
each bad bond with both endpoints as one object.
Use the union of the prescribed balls with a fixed
multiple of $R_b$ added for the local reads and
transition in the definition of $\chi$. Around the
electronic stars include the mandatory neighbourhoods
of Lemma~\ref{lem:starproduct} and the separation
tests. Overlapping mandatory sets are joined.
All input positions of a test of absence remain
in its support. In particular at a fixed ordinary
anchor any exceptional ball that would change the
anchor's weight must contain that site in its
enlargement. Such a ball cannot come from a disjoint
group. A test of the zero background on $I$ and
the choice of protected thresholds have the same
property. All sites of short stencils and local
angle paths are included. Thus the local rules
can be evaluated within each group. A long
electronic incidence joins its original read
sites without filling the intervening region.
\item Use the coefficient identity defining
$\mathcal R_\sigma$, retaining the physical stars
until every marker is used exactly once. Expand
only the unprotected regular tests. Use the same
partial shift throughout a short centre. For every
nonempty selection of a long smooth read use
\eqref{eq:switchcost} and \eqref{eq:readpath} with
the fixed support rates chosen sufficiently small.
This pays a fixed constant per original read and
retains a length weight even for a root on a path.
Multiplicity of saturated slots in a single cell
is paid by the degree weight, grouping them before
differencing. At the same site all these slots
have the same argument. In the exact regrouping
they already intersect. A product of differentiated
terms in a finite difference is used solely as a
bound on that grouped read.
\item Use \eqref{eq:division} for the first Gaussian
on the full occupied set, with the bridge cells
and actual replacement convention. Take the
Cauchy moduli retaining $X_\xi$ and the radial
variables. Use the fixed-exponent product estimate
in the exterior with Lemma~\ref{lem:localwick}.
The number of simultaneous local Wick factors at
a cell is one, since a replacement removes the
ordinary factor there. Additional bounded tests,
gradient exponentials and the selected complements
use a fixed number of H\"older factors. Choose
the exponent for the Wick lemma for these uses
before reducing $d$. In the interior the real
potential uses \eqref{eq:localfour} and the
positive errors use Lemma~\ref{lem:tilt}.
Pure ordinary clusters are removed by
\eqref{eq:division}. The absolute sums of the
remaining $h_i$ attached by proximity or positive
powers, and the division terms, have cost
$\exp(C_{R_\xi}\epsilon_d |S_{\mathrm{ins}}|)$ with a
spare exponential on their own positions and
lengths. Here $S_{\mathrm{ins}}$ counts the original
insertion cells. On any such cell, including a bridge,
expand each absorbed unreplaced $H_i(b^\sigma)$ as
$1+h_i(b^\sigma)$ with its actual input trees,
even when already inside a joint function. The
weighted cost per cell is $1+C\epsilon_d$ by
Proposition~\ref{prop:ordinarylog}. A uniform bound
without those trees would lose the radial support.
For the other cells retain a parent path from
each attached group to an insertion and use the
child sum of Proposition~\ref{prop:ordinarylog}
starting at those cells. Extra incidences of a
group on other insertions do not repeat its
weight. They are retained as meetings with the
support enlarged for the test. The fluctuation
paths reaching a second insertion are thus either
selected covariance paths or contacts of filled
sets. The estimate before attaching any radial
paths uses $R_\xi$ only.
\item On restoring $D(b^0)/D(\one)$ write
$E_*=A\cup D_{\mathrm{exc}}\cup S_b$. For each tree use
the difference $\ell_\tau(b^0)-\ell_\tau(\one)$,
including the transport of the aligned term when
taking derivatives as in Section~\ref{loc:8.2}. Its coefficient
in the restored logarithm is independent of $\chi$.
For example a hit in \eqref{eq:division} cancels the
whole $\ell_\tau(b^0)$ against the division correction
even on the plateau. Multiplying the restored term
by $1-\chi$ would spoil this cancellation.

When $T_\tau$ meets $E_*$ write its exponential as
one plus its difference from one, keeping the original
sites and paths. Each selection meets a mandatory set.
Using Proposition~\ref{prop:ordinarylog} on both inputs,
the absolute product sum costs at most
$\exp(2C\epsilon_d|E_*|)$ with spare length weight.
Indeed use $1+|\e^v-1|\le\e^{|v|}$ on each tree
and sum its possible meeting sites for the bound
only. Multiple hits change no multiplicity.
This cost fits \eqref{eq:zonerow}. The logarithm
copies have already been integrated. They add no
fluctuation cells to the numerator. For the other
trees all short paths are good and all inputs are
ordinary, including on the plateau, since $b^0=p(v)$
everywhere. Use \eqref{eq:shortordinary} there and
the length tail on the long trees. The Jacobians
on $A$ were also estimated separately. Short trees
from $1-\chi_j$ start at distance greater than
$R_b$ from $A$ and stay farther than $3R_b/4$.
Thus no term put in the ordinary radial norm
reads a core or an intervening coordinate outside
$O$. Long paths reaching those coordinates use
their bounded estimates or the separated tilts.
For each fixed union in Lemma~\ref{lem:cover}
give the entire sum the same radial restriction.
The tests outside the reads are specified
below before \eqref{eq:jointpowers}. The comparison
of $Q_S$ is for the sum of all the returned
squares at once. Thus \eqref{eq:zonerow} and
the determinant bound apply with the near-one
exponent for the radial Cauchy moduli. Take a
slightly larger exponent on the returned form
and its fixed conjugate on the ordinary terms
as specified above. The angular costs of
Proposition~\ref{prop:outer} and Lemma~\ref{lem:cover}
add to at most the allowance in \eqref{eq:angularcost}.
If good paths from different factors meet, the
two estimates are applied to the union of their
terms before any angular supremum. Both use a
single allowance per bond. No incidence number
multiplies this allowance.
\item Only the original hole coefficients remain
under the common core integrals. Indeed the
saturation terms and the radial powers from
their partial means were bounded by scalar
read costs and the fixed form of
Lemma~\ref{lem:tilt}. The remaining scalar
dependence on the exterior monomial is paid
at its actual sites, by the radius and the
reserved length weights. Use
Proposition~\ref{prop:starrow} on the connected
parts of the star partition. The original
components of the Cauchy parameters and all
their exclusions have been kept fixed for
each term. Although \eqref{eq:division} was
performed first as an identity at fixed radii,
only the joint absolute estimate was used
on its core coefficients.
\end{enumerate}

\needspace{7\baselineskip}
\subsubsection{Joint extraction of the two sets of powers}

Here is the joint estimate underlying the last two
operations.
Freeze a term of \eqref{eq:division}, including its
ordinary decorations. Write $P_\xi$ for the actual
occupied fluctuation cells $S$ of that formula and
$k$ for the powers between their proximity components.
The original insertion cells alone need not suffice.
The test selecting the groups is on this fixed $k$.
Indeed with $I_{\mathrm{hit}}$ the indicator of distance
less than $R_\xi$ from $S$, the difference there is
\[
 -I_{\mathrm{hit}}\ell_\tau(b^\sigma)
          +\ell_\tau(b^\sigma)-\ell_\tau(b^0).
\]
Dropping the latter difference could change the
background even in the absence of a hit. The
logarithms in this factor have already been integrated
on their own Gaussian lists. They share no covariance
variables with the retained numerator.

To specify the radial list, let $R$ include all
the potential radial reads of this term, including
the full ordinary union, every input of a selected
logarithm, $P_\xi$, mandatory sets, tested endpoints,
decorations and stencils. Include all reads of the
differentiated terms even for a vanishing value.
Keep $R$ common within a fixed union in
Lemma~\ref{lem:cover} with the other labels fixed.
Before adding the fluctuation fillings use
\begin{equation}\label{eq:radialunused}
 \prod_{i\notin D_{\mathrm{exc}}}\varphi_i
  =\prod_{i\in R\setminus D_{\mathrm{exc}}}\varphi_i
    \sum_{H\subseteq R^c}\prod_{i\in H}(\varphi_i-1),
 \qquad D_{\mathrm{exc}}\subseteq R .
\end{equation}
The exceptional branch keeps its complement on the
physical half-line. The other coordinates use the
extension of $\varphi_i$ by zero. Indeed before this
identity the term on the simultaneous ordinary domain
depends only on radii in $R$. Extend it constantly in
the other variables. A shared read carries one test,
and each site of $H$ pays the tail proved above on
the full line.
Take $S_{\mathrm{rad}}$ to be $R\cup H$
with the filled fluctuation paths adjoined by marginal
consistency. A filling adds the unit integrand at
a new site and keeps any difference already there.
Join intersections without changing $H$ or the hit
test on $P_\xi$. Both lists keep the required collars.
Completion is only an estimate. For powers
$l$ between the radial proximity components and the
remaining integrand $J$ including the scalar factors,
the two normalized continued Gaussian laws give
\begin{equation}\label{eq:jointpowers}
 J_{k,l}=[z^kw^l]\int J(\xi,x)\dd\Gamma_\xi(z)(\xi)
                                 \dd\Gamma_x(w)(x).
\end{equation}
A later path used only for counting changes neither list.
This follows first on bounded domains by extracting
$z^k$ at fixed radii and then $w^l$. To remove the
bounds use the product of the two absolute densities
on their Cauchy circles. At fixed radial variables
apply Lemma~\ref{lem:common} on the fluctuation side
with the fixed exponent of the exterior Wick test.
The remaining dependence on its core is still inside
the integral. By Tonelli apply that lemma next on
the radial side with $p_x=1+\epsilon/4$ as above.
The forms of Lemma~\ref{lem:tilt} are additive on
the two lists and the exterior radial powers and
returned form were estimated together. Thus only
the radial comparison calls for the proximity
choice made after fixing the gap $\epsilon$. Using
$p_x$ on both lists could require a smaller covariance
perturbation in the first gas as well.

After the angular allowance the resulting majorant
is the product of the scalar read costs and the
integrated star bounds, times
\[
 \exp\biggl(
    \epsilon_\xi |P_\xi|+\epsilon_x |S_{\mathrm{rad}}|
      -c_\xi\sum_{a<b} k_{ab}\dist(P_{\xi,a},P_{\xi,b})
      -c_x\sum_{a<b} l_{ab}\dist(S_{{\mathrm{rad}},a},S_{{\mathrm{rad}},b})
      \biggr).
\]
Indeed the two negative terms are the inverse powers
of the respective Cauchy radii. The two density
costs are given by Proposition~\ref{prop:whiten}
and Lemma~\ref{lem:common} separately, with the
fixed exponent constants absorbed before reducing
each perturbation. The core factors split by
Lemma~\ref{lem:starproduct} on the disjoint lists
of stars in the partition. No power greater than
one was taken on a core coefficient. This proves
absolute integrability on the circles, hence the
coefficient identity also for the original domains.

\paragraph{Summation of the costs.}

Here are details on the use of smallness in this
grouping. A weighted exterior zone gets a fixed
exponential in its area, including every deterministic
stencil enlargement, by the bounds after
\eqref{eq:zonerow}. It retains an exponentially
small cost in $u$ per bad bond or exterior radial
exception, even after summing classes and rooting
in the enlarged area. An added collar and its
radial labels have area costs $\exp(F^C b_*)$
after the common tilts, allowed in
Proposition~\ref{prop:starrow}. Multiple labels
on mandatory cells cost at most an exponential
in their number. The small ordinary groups already
have the row in Lemma~\ref{lem:attach} with a
spare length weight. The unused radial tests
have the exponentially small row just proved.
The bounded and quadratic tails have row at
most $C_d u^{-k_0}$ after increasing the constants
in the radii, with $k_0$ arbitrarily prescribed.
For a Taylor tail each selected occurrence is
summed with its own path and the polarization
cost $2\e u^2$. At least one of the occurrences
leads to the specified source in a difference and
summing the other occurrences is geometric.
For the exponential of a quadratic tail the
ordered-list bound preceding \eqref{eq:zonerow}
plays this role. A tail with a source in a
mandatory zone remains incident on that zone.
Thus no decoration of an empty cell is counted
as a free component. The possible ordinary
corrections created by the constrained division
have already been attached to their insertions.
Their order $\epsilon_d=O(d^2(1+|\log(d)|)^C)$
per occupied site is smaller than the available
order $d$ in the exponent. On the first pass
constants per distinguished electronic read
are allowed even without this smallness.

\needspace{7\baselineskip}
\subsubsection{Summation at fixed radial powers}

Separate the actual fluctuation cells $P_\xi$ from the
cells used only as inputs. Call the preceding classical
and electronic insertions the initial objects, including
the scalar unions of Lemma~\ref{lem:cover}. Keep as
auxiliary objects the selected ordinary $h_i$ attached
to these insertions, with their input trees, and the
individual factors $\exp(\Delta_\tau)-1$ from
\eqref{eq:division}. Include the tested neighbourhood
of radius $R_\xi$ at each actual fluctuation cell.
For the identity join original incidences, intersections
of supports, constrained proximities and positive
constrained powers. Keep the original lists at this
point. An auxiliary $h_i$ in a retained component
reaches an insertion by the rule defining $\mathcal R$.
A selected division factor meets that component by its
test on $T_\tau^+$. Thus every group contains an initial
object. A family of short scalar supports with a fixed
union can be counted by its minimal cover with extra
adjacency links, as proved after Lemma~\ref{lem:attach}.
The union and its cells are unchanged by this bound.

Fill the constrained connections by the paths described
there. Write $X_G$ for a resulting support, $t_G$ for
its number of nearest-neighbour pieces and $X_i,t_i$
for the data before filling. Then
\[
 |X_G|\le\sum_{i\in G}|X_i|+\sum_\pi|\pi|,\qquad
 t_G\le\sum_{i\ {\mathrm{initial}\ in}\ G} t_i .
\]
Indeed each local auxiliary support is connected, and
its path to an initial object is filled. A long electronic
incidence can already have several pieces, all counted
on its own list. Intersections created by filling can
only decrease the count.

Here is a quantitative row estimate for this first sum.
Choose $\kappa>0$ a sufficiently small fixed multiple
of $d$, allowing a fixed number of further reductions.
Keep a fixed factor $\e^{D_x t_G}$ for the radial
step, charging it only on the initial objects. With the
tree convention above the radial link row already pays
for all short crossings. Even if the local pieces of
each group are joined along a forest of short links
within radial proximity components, there are at most
$t_G$ extra links per group. It suffices to take
$D_x\ge C\kappa(1+R_x)$ after fixing $R_x$ and before
choosing $u,T$.
The factor $\exp(\epsilon_x|S_{\mathrm{rad}}|)$ and the
radial powers are still omitted. A constrained
proximity tree, the test neighbourhoods, the density
cost $\exp(\epsilon_\xi |P_\xi|)$ and the surplus
positive pairs together cost at most $\exp(C_{R_\xi}|P_\xi|)$,
including $8\kappa$ per added path site. For the last
assertion sum the closest-pair bound after
Lemma~\ref{lem:attach}. Distinct positive links of a
joining tree use distinct covariance pairs, since each
pair is represented by one path and all other owners
of either chosen endpoint meet there. Surplus pairs
need only their own length and multiplicity sums.

The auxiliary rooted row, with these costs and
$\exp(8\kappa |X_i|)$, is at most $C\epsilon_d$.
This follows from Proposition~\ref{prop:ordinarylog}
and the estimate on $T_\tau^+$, using $R_\xi$ fixed
before $d$. For initial objects the fixed charge per
actual fluctuation cell is allowed in the zone and
electronic estimates above. At a remote excess target
use the first excess source in the ordered term.
Assign it to the radial exception there or to the
star with that site in its added collar, breaking
ties by the fixed order. Keep all other contacts and
source tests.
The paths join the target to that source and to
every input, so no additional piece is charged.
Their total length including degrees bounds the
added size and the distance back to the original
support up to a fixed factor. Apply \eqref{eq:readpath}
after the smooth reads, using a second summable
kernel to move the root. The remaining sum per source
is $O_d(u^{2-k_0})$ by the estimate before
\eqref{eq:division}, including the fixed charge per
target. Exponentiate this cost separately at each
source, as detailed for all orders through two
after \eqref{eq:excessmarked}. No fixed charge of
this kind is made per site of an arbitrarily long
radial path. Estimate the initial rows with
the same support weight and the piece factors. The classical objects are
connected. We have $b_{\mathrm{c}}=O_{d,\delta}(u^{-1/2})$.
For the electronic row first include the weight
$T^{-(b_i^\circ+k_i^\circ)/768}\exp(g_* b_i^\circ)$ on each initial
object, in place of its piece, incidence and slot
powers. With the original moments and fixed support
allowances the result is $O_{d,\delta,m}(T^{47/768})$.

Indeed set $n_i^\circ=b_i^\circ+k_i^\circ\ge1$ locally. The radius
conversion per regular occurrence including this
power is $C_m T^{1/384-1/768}=C_m T^{1/768}$.
It covers fixed bases per read, even at a repeated
target by the product estimate preceding
\eqref{eq:switchread}. For the regular logarithm take
$R=C_m T^{-1/768}R_{\mathrm{el}}=C_m T^{-13/768}$
in \eqref{eq:goodsextic}, including those fixed bases.
It is below $R_+$ for small $T$. Thus $S_6$ costs
$P^C T^{83/128}$ and the remaining error
$P^C T^{131/192}$, since $3/4-6(13/768)=83/128$
and $3/4-4(13/768)=131/192$.
The variance error and the failure logarithm of
Proposition~\ref{prop:restore} are smaller than every
fixed power of $T$, even with the indicated failure
weight there. With stars take $\zeta=1/768$ in
Proposition~\ref{prop:starrow}, reserving $g_*$ below
a quarter of the gain per cell before the shape sum.
The collar, tilt and shape losses there are $o(g_*)$
per failed cell. A long reference term costs at most
$C_m P T^{85/32-4/768}$. For a short centre the
prefactor is exactly $T^{1/16-1/768}=T^{47/768}$.
The gradient trace costs $P T^{1/16}$ in the
exponent by Lemma~\ref{lem:tilt}, and the constant
and direction terms after multiplication by
$T^{-1/16}$ cost at most $C_m P T^{1/16}$ as well.
Hence the extra exponential stays bounded. The
factors $P$ per differentiated input in a switched
read have already been paid by the small ratio
$P T^{-\nu/2}/R_{\mathrm{el}}$ in \eqref{eq:switchcost}.
The
complement in \eqref{eq:manythreshold} absorbs
$T^{-1/768}$ with room to spare. All these estimates
include roots on the added paths by \eqref{eq:readpath}.

For each object its initial piece count $t_i$ and
the surviving degree $j_i$ are at most $n_i^\circ$.
Indeed a collar is connected to its star, a short
stencil is connected, and a slot can meet at most
one final piece. Keep the original cubic moment
on its incident positions. For fixed $H_1\ge1$ take
$D_x+\log(H_1)\le\ell_T/1536$. Then
\[
 \e^{D_x t_i} H_1^{j_i}
 T^{-n_i^\circ/3072-\max(1,j_i/4)/6144}\le T^{-n_i^\circ/768}
\]
since $4+2+1<8$ in units of $n_i^\circ/6144$, also
when the incidence disappears. Including the multiplier
$T^{-1/20}$ for each initial electronic object gives
\[
 b_{\mathrm{e}}=O_{d,\delta,m}(T^{47/768-1/20})=o(1).
\]
The constant may depend on $H_1$, which is chosen before $T$.

To carry the separate orders through the summation,
bound the first links by
\[
 K(i,j)=C\Bigl(\one_{\{\dist(i,j)\le 2R_\xi+2\}}
                         +\e^{-c_\xi\dist(i,j)/4}\Bigr)
\]
with a fixed row sum $D$ independent of $d$. Include
a spare $\kappa$ per path site to move the root.
Set $b_*'=\kappa/(4(1+D))$. The auxiliary row is
below $b_*'$ for small $d$ since $\epsilon_d=o(d)$.
For fixed $d$ take $u$ large, then $T$ small to put
each initial row below this same threshold. To bound
a group meeting a specified initial class of row $b>0$
multiply its weights by $b_*'/b$. The total row is
still at most $3b_*'$. Lemma~\ref{lem:attach} with
loss $\kappa$ now applies. A root on a path may be
moved to an original site by the reserved exponential,
at cost $C_\kappa$ after summing the displacement.
Undoing at least one multiplier gives a row $C_\kappa b$,
also for a root in an auxiliary object. A class of
zero row is absent. Omit the electronic class when
estimating purely classical terms.

Merge any intersections of filled groups, retaining
all original tests inside the merged list. Use the same
estimate with intersection links, spending one more
$\kappa$. This gives numerical bounds $\beta_G$ for
the first part of the joint majorant with
\begin{equation}\label{eq:beforeradii}
 \sup_y\sum_{G:\,y\in X_G,\ {\mathrm{class}}\ i}
  \beta_G \exp(4\kappa |X_G|+D_x t_G)
   \le C_{d,\delta} b_i,\qquad i={\mathrm{c}},{\mathrm{e}}.
\end{equation}
A merged group is electronic if any member is.
Keep the ordinary covers distinct as in the argument
after Lemma~\ref{lem:cover}, with one row per group.
Between disjoint groups a forbidden constrained
proximity would already intersect a tested neighbourhood.
Any extra adjacency exclusion on scalar unions is local
and can be tested within a radial proximity component,
taking $R_x>2$.

For the identity fix the entire first list and its
fillings before forming the actual radial restriction
on their union. Inserting a cell with function one
uses consistency of the real Gaussian at full covariance.
Individual powers of the radial continuation can change
when this is done. For example take two cells in
separate components and the product of their centred
radial coordinates. Its expectation is $w_{12}C_{12}$
for covariance $C$. A chain of unit factors joining
the components puts the same $C_{12}$ in degree zero.
Only on the final list do we extract the radial powers.
Equation~\eqref{eq:beforeradii} was a sum of numerical
majorants of the joint coefficients. The exact splitting
of the lists is checked below.

For the second pass fix a common lower bound
$d_-\asymp d$ on $d_u$ over the whole family of tori.
Use a Cauchy rate $c_1 d_-$ in \eqref{eq:radialcolumn} and take
\begin{equation}\label{eq:radialrange}
 R_x=\bigl\lceil C_*' d_-^{-1}
           (1+\log(1/(\delta d_-)))\bigr\rceil .
\end{equation}
Indeed take $\epsilon$ a sufficiently small multiple
of $\delta d_u^2$ in Lemma~\ref{lem:radialreturn}.
Then $p_x=1+\epsilon/4$ gives $q=p_x/(p_x-1)
\le C/(\delta d_u^2)$ in Lemma~\ref{lem:common}.
By \eqref{eq:radialcolumn} and \eqref{eq:realcost},
both the small-norm test and the log density cost per
occupied cell from the cross perturbation are bounded by
$C\delta^{-1}d_u^{-4}\exp(-c d_u R_x)$. The real
covariance used after taking the modulus has the
same orders by the estimate after \eqref{eq:radialcolumn}.
The separate regression errors involving $\eta$ are
absorbed by taking $T$ small at fixed $d_u,\delta$.
The surplus pair sum per cell costs at most
$C d_-^{-2}\exp(-c d_- R_x)$ by ring counting.
Choose $C_*'$ large enough for the norm test and
a combined cost below $\kappa/32$, using $d_u\asymp d$.
This also fixes $D_x$ and the proximity link row
before increasing $u$. For the additional tilts the cost
in the logarithm per such cell is at most
$C_{d,\delta}(a_{\mathrm{rad}}+u^{-k_0})+o_T(1)$ by the relative
trace bound in the common completion and the small
electronic row. Make this smaller than $\kappa/32$
by decreasing $a_{\mathrm{rad}}$, increasing $u$ and then decreasing
$T$. The radial link sum is fixed independently of
$u,T$. Use \eqref{eq:beforeradii} and
Lemma~\ref{lem:attach} for the radial links and
intersections. Reserve $3\kappa_c$ per site of the
resulting supports for the estimate in
the last two tree sums after \eqref{eq:forest}, with $R_s=R_x$ and
$\zeta=\kappa_c$ a sufficiently small fixed multiple
of $d$. This is possible by dividing the initial
rate into fixed fractions. At fixed $d,\delta$ the
two initial rows can be made arbitrarily small
for this link sum. The same class multiplier
preserves the two initial orders.
In this order of choices fix $\eta,\omega_0$ for the
resulting ordinary exponent before increasing $u$.
The numerical electronic weights multiply in both
groupings. In particular at fixed union the shared
radial tests and the sums over optional classical
supports do not change the original electronic
list. In the final forest each product retains
the sum of the counts of its factors, including
equal exponential occurrences with their factorials.
The bounded link sums therefore give a weighted
electronic row at most $C_{d,\delta} b_{\mathrm{e}}\le1$
for sufficiently small $T$. Removing just one of
the $q$ multipliers $T^{-1/20}$ gives the second
line of \eqref{eq:angularrow} with \eqref{eq:elcount}.
All remaining groups are connected by local paths
and inherit the first line. Its constants refer to
the fixed threshold and profile choices.

\paragraph{Which initial terms can separate the support?}
Set aside the selected short centres and the
individual threshold complements. Both have connected
support. Even a remote change of a smooth read
includes the path to its source. In the rest of the
initial electronic class the preceding bounds, with
all the weights used in $b_{\mathrm{e}}$, give a row
bounded by
\[
b_{\mathrm{r}}=C_{d,\delta,m} P^C T^{83/128-1/20}.
\]
Indeed use \eqref{eq:goodsextic} at the reduced radius.
The long differences have power $85/32-4/768$,
and the variance error, failure and star bounds are
smaller than every fixed power. On lists omitting
$S_6$ one can use $T^{13/384}b_{\mathrm{r}}$ since
$131/192-83/128=13/384$.
Multiply just this remaining class by $\epsilon/b_{\mathrm{r}}$
with $\epsilon>0$ fixed sufficiently small for both
attachment tests and the final forest. This is possible
because all their link sums are fixed before $T$.
The total initial electronic row is now at most
$b_{\mathrm{e}}+\epsilon$, and the final weighted row is
bounded by a constant independent of $T$.

Every final group with more than one local piece
contains an occurrence of that class. Otherwise all
initial supports would be connected, and every
subsequent joining would be through a filled path
or an intersection, including the last exclusion
forest. The argument applies on the lists before
the absolute sums. Undoing at least one of the new
multipliers and removing one $T^{-1/20}$ as before
costs at most $T^{1/20} b_{\mathrm{r}}/\epsilon$. This
proves the restricted row, keeping all the counts
in \eqref{eq:elcount}. Repeat with the smaller bound
on lists omitting $S_6$. The restriction $N_{\mathrm{el}}<6$
ensures this omission because the count precedes
all identifications of sites. One can split the
positive majorant at \eqref{eq:goodsextic} even when
the signed coefficient was collected before taking
its modulus.

All estimates above are for absolute sums of
the grouped coefficients, including the angular
suprema. Within a fixed supporting union the
unselected ordinary factors were summed inside
the common positive norm. The bounds justify
the limits in the series and the Cauchy integrals
by absolute convergence of these groups at each
finite volume. One can first truncate integrands
to bounded sets for the circle calculations and
then pass under the joint bounds.

\needspace{7\baselineskip}
\subsubsection{Reconstruction of a list from its parts}

\label{par:listunion}
Let $a_i$ retain the actual coefficient
\eqref{eq:jointpowers} after the radial grouping and
merger of intersecting fillings. Distinguish all its
choices even at equal support or zero value. Write
$P_i,R_i,H_i,X_i$ here for its $P_\xi,R,H,S_{\mathrm{rad}}$
of \eqref{eq:radialunused}--\eqref{eq:jointpowers},
respectively. Thus
\[
 P_i\subseteq R_i,\quad R_i\cap H_i=\varnothing,\quad
 R_i\cup H_i\subseteq X_i\subseteq Y_i^- .
\]
The last enlargement is by radial paths. Use full
torus kernels with all absent selections at their
unit terms. At fixed bad bonds $\mathcal B_{\mathrm{ang}}$
a family $D$ of such indices occurs before the
exclusion expansion exactly when
\[
 \mathcal B_{\mathrm{ang}}=\dot\bigcup_{i\in D}\mathcal B_i,\qquad
 Y_i^-\cap Y_j^-=\varnothing,\qquad
 \dist(X_i,X_j)\ge R_x\quad(i\ne j).
\]
Here $\mathcal B_i$ lists the bonds owned by $i$.
The common angular weight and masks are left outside.
Necessity follows because proximity components are
never split and intersecting fillings have merged.
For sufficiency take the union with zero cross powers
between indices. The following checks ensure that it
splits back into the prescribed terms.

A new star neighbour would intersect a separation
test. Slot deletion uses \eqref{eq:slotrestriction}
and only switched inputs on the face in \eqref{eq:facefield}
can require a new zero test. A site summed internally
in a fixed kernel imposes no such test. A ball changing
a short read or its profile covers the anchor in its
enlargement. Selected long terms retain the status
tests at their read sites. Unselected unit terms
require none. In the fixed union of Lemma~\ref{lem:cover}
a connected optional support cannot straddle two
lists since all its sites belong to the union and
$R_x>2$.

The $P_i$ are separated at range $R_\xi$ by their
included test neighbourhoods. Every ordinary component
required to reach an insertion still does so, since
all its positive powers and proximity links are
internal. For a selected division copy belonging to $i$,
\[
 \one_{\{\dist(I_\tau,\cup_j P_j)<R_\xi\}}
    =\one_{\{\dist(I_\tau,P_i)<R_\xi\}} .
\]
Indeed $T_\tau^+$ misses every other list. Thus even a
multiple hit uses just the one subtraction in
\eqref{eq:division}. The $H_i$ remain outside all
$R_j$. A difference $\varphi_v-1$ on a constrained
path stays a difference, since changing it to
$\varphi_v$ would give $1+\varphi_v$ on summing the
two choices at an unused site. The constrained fillings
therefore restore exactly $\dot\bigcup_i X_i$.
No new test occurs on $Y_i^-\setminus X_i$.
The radial proximity components agree by the last
distance condition, and the same paths are selected
within each group. This argument fixes the choices
before testing intersections. Under averaging, make
the choices independently on the pieces being filled,
using only their internal orders.

Now take the constant coefficient in the cross
variables between lists first. Each covariance in
\eqref{eq:jointpowers} becomes the direct sum of
the corresponding restrictions, on $P_i$ and $X_i$
respectively. Its inverse and normalized density
split on their fixed ranges with determinant branch
chosen at zero parameters. Both connection derivatives
have the same property because a differentiated cross
block still carries its parameter. Extracting the
internal powers consequently gives the product of
the $a_i$, also in the source algebra of Section~\ref{loc:8.2}.
There the letters are partitioned among the indices,
with no separation test on their positions.

For each nonempty $D$ with disjoint $Y_i^-$, now allowing
failed distance tests, the contribution
on $Y$ with its inherited labels is
\begin{equation}\label{eq:signedgas}
                    m(D,Y)\prod_{i\in D}a_i .
\end{equation}
Equation~\eqref{eq:forest} restores all exclusions in
the disjoint gas, with empty term one. For each colour
of repeated exponential insertions the number of ways
to distribute $r$ labels into specified parts of sizes
$r_j$ is $r!/\prod_j r_j!$, leaving just the separate
factorials after division by $r!$. A forbidden pair
in a forest uses two separately computed coefficients.
Their comparisons use only internal bonds on disjoint
supports before filling. Thus \eqref{eq:angularcost}
adds in the exponent even in a cancelling term, and
each bad bond still has a single owner. Common rotation
invariance follows from contraction of every angular
argument within its own group.
\end{proof}

\needspace{7\baselineskip}

\subsection{The angular measure}\label{loc:11.8}

\paragraph{Checking the ordinary spatial moments.}

The extra polynomial row requirements in
Proposition~\ref{prop:unmarked} have a useful reduction
to the earlier electronic inputs. Use Estimate~\ref{est:residual} for the scalar outputs and in
Estimate~\ref{est:sector} retain the sixth moment in the
scalar estimate. Each active width is at least of order
$T$, so summing as in Proposition~\ref{prop:weighinput}
at rate zero gives the six thermal moments on the anchored
coefficients in the units following \eqref{eq:Zpair}.
Writing $\eps=\varepsilon_G$, a displacement $l$ in those coordinates
becomes $\eps l/b_{\mathrm{cell}}$ in fine cell units.
Keep this distance for every positive power giving
a small factor. Even one fine step can cross a cell
interface. Use \eqref{eq:cellcomparison} only on
weights with a constant term, so the relative moments
apply with the same degree base
up to a fixed enlargement. For the subtracted
quartic and the single contraction the $j$th
displacement power costs $C_m P\eps^j$ before the
filters. The absolute covariance supremum in a
contraction is bounded by the product of the
absolute synthesis rows. The low filter contributes
$C_m K_f^{-j}$ in cell units by inversion of its
fixed profile. In the negative logarithm the quadratic after
cancelling $\Pi_M$ in \eqref{eq:Zpair} has the constant
coefficient $cr_M/(bT)-1$ before the filters,
as follows also from $\mu_T/\varepsilon_G^2=c$.
These estimates give the moments used for the short
centres since $\eps K_f=o(1)$.

In particular we can now read \eqref{eq:reassembled} as an
integral of a function of $N$ angles alone. For a fixed assignment
of bond tests and on the support of $T_{\mathcal B_{\mathrm{ang}}}$,
its last factor is
\[
  \mathcal Z_{\mathcal B_{\mathrm{ang}}}(n)
   =\sum_{\mathcal P}\prod_{Y\in\mathcal P}
                 z(Y,\mathcal B_Y;n_Y).
\]
Here the sets in $\mathcal P$ are disjoint, and each bad bond is
assigned to just one of them with both its endpoints. In the
absence of bad bonds the empty family contributes one. The
smallness in \eqref{eq:angularrow} is a bound at a prescribed
cell. It allows a number of occupied sets proportional to the
volume. For this reason we shall keep the sum inside the angular
integral also when computing an observable.

\clearpage

\section{Electronic observables in the angular representation}\label{loc:12}

At fixed directions an electronic insertion can be detected
even if its integral vanishes by rotation invariance. To see what
happens to two insertions, suppose for a moment that their
dependence on the directions is exactly $a_i n_i$ and
$\bar a_j\bar n_j$. Integrating each separately gives zero in
a rotation invariant measure. Integrating their product gives
$a_i\bar a_j$ times the correlation of the directions. We have
to keep this product as well as the contribution in which the
two insertions are already joined before integrating the angles.

The physical derivatives can be followed at fixed covariance as
in Appendix~\ref{app:b4}. For the twist we use a different
representation of the same trace. Parallel transport in
Proposition~\ref{prop:continuation} makes the change of variables
under a local rotation valid for each complete coefficient.
In particular the two derivatives act also on the constrained
determinant \eqref{eq:varvac}. The auxiliary real law of the
radii stays fixed. All these assertions concern derivatives at
zero. We use two commuting letters with square zero, even when
their positions coincide.

\needspace{7\baselineskip}

\subsection{Gauge transformations and cell averages}\label{loc:12.1}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/12-supports.pdf}
 \caption{The two letters can occur in two disjoint occupied sets or
in a single set. The product in the first case is still a function
of the angles. It contributes to the correlation after integration
over the angles.}\label{fig:supports}
\end{figure}

\paragraph{The signed insertion at fixed directions.}

Return to $h=1/n$. In the source algebra use $t_i=\eta_i$
for the physical pair, independently of the radial displacements. For any further normalized
integration $\Pi$ independent of these letters, write the insertion
in the logarithm as $t_1f_1+t_2f_2+t_1t_2 B_{12}$. Multiplication
and extraction of the mixed coefficient give
\[
 B'_{12}=\Pi B_{12}+\Pi(f_1f_2)-(\Pi f_1)(\Pi f_2).
\]
Figure~\ref{fig:supports} illustrates the distinction between
a product and a joint contribution. In particular a constant with no low legs survives. For the twist
the density itself contributes to all three coefficients.

The volume remains finite. Throughout this section $T$,
the cell size and the bulk subtraction are fixed. A
bound $C_T$ may deteriorate as $T$ decreases and must
be independent of the side. We need a sum over two electronic bonds
at fixed \emph{cell directions}, with a diameter moment
and a cost for every connected piece of the low support.
A bound for the second derivative of an already
integrated scalar would not give that input.

\needspace{7\baselineskip}
\subsubsection{The connection in the conditional integral}

Use the commuting letters $t_1,t_2$ with $t_1^2=t_2^2=0$ and the convention
$a\mapsto a-d\lambda$. For a cell $i$ with chosen centre
$c_i$, put $\alpha_x(a)=\int_{c_i\to x}a$ along fixed
internal paths of length $O(n)$ and use $\e^{\ii\alpha_x(a)}\phi_x$ as
the fine coordinate. Its gauge rotation is by
$\lambda(c_i)$. A fine difference on $(x,y)$ in these
coordinates uses
\[
  \widehat a_{xy}=a_{xy}+\alpha_x(a)-\alpha_y(a).
\]
Thus $Q,\mathcal N,\Phi_c$ are fixed, including in the
derivatives. Undo the change of frame before applying
any electronic map in site coordinates. Write
$\lambda_h(a)$ for the resulting nonnegative covariant
Laplacian, with the mesh normalization of Section~\ref{loc:9.4}, and set
\[
 B(a)=\lambda_h(a)+\alpha\lambda_h(a)^2,\quad
 P(a)=M_0 I+c_\nabla B(a),\quad B'(a)=c_\nabla B(a)_{\mathcal N}.
\]
Here $\alpha$ without subscript is the regulator in
$B_\alpha$. Both factors of the square vary. Define $G(a)$
as the inverse of $B(a)_{\mathcal N}$ extended by zero on
$\mathcal N^\perp$. This local notation for the conditional inverse
is independent of the free fermion line in Proposition~\ref{prop:continuation}. Then
\[
 E(a)=\Phi_c-G(a)B(a)\Phi_c,\qquad
 K(a)=E(a)^* B(a) E(a).
\]
These satisfy $QE=I$ and $B(a)E(a)\perp\mathcal N$.
All the complex adjoints are taken for real $a$
before extracting the real derivatives. By the same
change of variables as in \eqref{eq:massfree}, the
new vacuum multiplier and complex constrained
covariance are exactly
\begin{equation}\label{eq:varvac}
 J_{\mathrm{vac}}(a)=\frac{\det P(a)}{\det S\,\det_{\mathcal N}B'(a)},
 \qquad C_\xi^{\mathbb C}(a)=G(a)/c_\nabla .
\end{equation}
The Schur complement $K(a)$ need not be inverted.
The mean term in the exponent is
$-c_\nabla\pairing{w,K(a)w}$. In particular these formulas
are regular at a zero mode of the unrestricted
massless kinetic form.

Keep $P_x,k_i(x),\det P_x$ and the law of $x$ fixed
at their zero-connection values. Multiplication and
division by the same positive radial density is exact
for every $a$. A substitution of parallel transports
in a fixed quadratic of real radii could change an
off-diagonal term $2K_{ij}x_i x_j$ by a factor
$\cos(\lambda_i-\lambda_j)$ on a pure gradient. The
radii have zero charge. The charged quantity in the
Schur complement is $w_i=(\sqrt u+x_i)n_i$.

\needspace{7\baselineskip}

\subsection{Differentiation of the conditional measure}\label{loc:12.2}

In the original site coordinates the connection enters both
the constraint on the averages and the kinetic form. In the
cell coordinates of Section~\ref{loc:12.1} we can take both
derivatives on the fixed space $\mathcal N$. We must still
differentiate its Gaussian density, including the normalization.

\begin{lemma}\label{lem:constrainedmarks}
The log Hessian of $J_{\mathrm{vac}}$ has an absolute
third-moment row anchored at either bond, bounded by
$C_T$. For $G,E,K$ the one- and two-letter kernels
have exponential bounds joining their endpoints and
the bonds in cell distance. The corresponding bounds
hold on the trees of Lemma~\ref{lem:boundedcentre}
with reduced length and multiplicity exponents.
For the Taylor coefficients in the Gaussian parameters
of Proposition~\ref{prop:whiten}, differentiation of
the normalized constrained density on any occupied
restriction costs at most a polynomial in its size
and the Gaussian variables times $C_T$, with the
positions summed back to the restriction. The
Cauchy gains on the cross parameters persist at a
smaller positive rate.
\end{lemma}
\begin{proof}
A differentiated covariant Laplacian uses a prescribed
bond on a stencil or a path inside an incident cell.
There are at most $C n$ positions per path and
$C n^2$ choices for a cell site. Thus the first two
derivatives of $B(a)$ are supported in fixed cell
neighbourhoods and cost $C_T$, also summing the
other bond. For example the second derivative of
the square contains the two products of first
derivatives in both orders. The fixed orthogonal
projection onto $\mathcal N$ acts within single cells.
Inverses $R=A^{-1}$ are differentiated by
\[
 R_1=-RA_1R,\quad
 R_{12}=RA_1RA_2R+RA_2RA_1R-RA_{12}R .
\]
At zero use Lemma~\ref{lem:localGaussian} for the
constrained inverse. For $P^{-1}$ use the two
massive resolvents in Lemma~\ref{lem:lines}. A
product from $i$ through marked cells $j_1,j_2$ to
$k$ is therefore bounded, up to a constant $C_T$,
by
\[
 \exp[-c(\dist(i,j_1)+\dist(j_1,j_2)+\dist(j_2,k))]
\]
or the reversed order, with the analogous one-mark
bound. Here for $G,E,K$ the exponent can be fixed
from the cell estimates for $G_\alpha$ at zero.
Only finitely many marked factors incur the mesh
loss. For a trace use
$\Tr(RA_{12}-RA_2RA_1)$, with the sign reversed for
the denominator in \eqref{eq:varvac}. Root the cycle
at the prescribed bond and sum the remaining path.
This proves the vacuum assertion. In the equation
for $f_b$ replace $G_\alpha,E_\alpha$ by $G(a),E(a)$.
On each tree choose at most two differentiated
links, allowing the same link twice. In the stronger
local norm of Lemma~\ref{lem:boundedcentre} the two exceptional links
may use norm equivalence at fixed mesh, at cost
$C_T$. All other links keep their original uniform
estimates. Each marked chain retains a positive
length weight after summing bond locations. The
polynomial in the number of links is absorbed in
the spare vertex weight.

\paragraph{The occupied density.}

In an orthonormal real basis of the constrained
space the covariance is
\[
 C(a)=\frac{1}{2c_\nabla}
  \begin{pmatrix}\Re G(a)&-\Im G(a)\\
                  \Im G(a)& \Re G(a)\end{pmatrix}.
\]
Restrict first to the actual occupied cells, removing
the two null tests of the average in each. Multiply
the cross blocks by their parameters $z_{ij}$ and
use a \emph{fixed} whitening given by the zero-connection
product of the component marginals. Denote the
resulting matrix by $V_z(a)$. Its value at $a=0$
is $I+B(z)$ of \eqref{eq:crossradius}. The whitening
has norm at most $C_T$ on every such restriction,
because the full real covariance on the constrained
space is bounded below by the reciprocal of twice
the upper precision bound. Compression preserves
this lower bound. Whitening has no derivative.
For $R=V_z(0)^{-1}$, $\|R\|\le2$ by the choice
of the proximity radius.

Let $y$ denote the real vector in these coordinates,
$V_i,V_{12}$ the variations of $V_z$. The two
logarithmic insertions in the normalized density are
\begin{align*}
 L_i&=-\tfrac12\Tr(RV_i)+\tfrac12 y^{\mathsf T}RV_iRy,\\
 L_{12}&=-\tfrac12\Tr(RV_{12}-RV_2RV_1)\\
   &\quad+\tfrac12 y^{\mathsf T}
    (RV_{12}R-RV_2RV_1R-RV_1RV_2R)y .
\end{align*}
For the density use $L_{12}+L_1L_2$. These follow
by differentiating the determinant and quadratic
on the same branch as the unmarked density. The
empty restriction has zero insertions.

Write $S_\xi$ for the occupied cells in this group.
For a cross block between components $U_i,U_k$,
the chain length from any of its endpoints through
the marks to the other is at least $\dist(U_i,U_k)$.
Thus $|z_{ik}|\le\exp(c_0\dist(U_i,U_k))$ uses only
a fraction of its decay, choosing $c_0$ small from
the start. In the unwhitened matrix sum absolute
entries by the chain estimate. Restore the fixed
whitening by its norm. For either derivative of
order $j=1,2$ this gives
\[
 \sum_{\mathbf b}
   \exp\biggl(c'\sum_{\ell=1}^j\dist(b_{\ell},S_\xi)\biggr)
           \sup_z\|\partial_{\mathbf b} V_z(0)\|
          \le C_T |S_\xi|.
\]
The supremum is on the full product of parameter disks
since each block was estimated with its own maximum
radius before summation. Start a chain at any occupied fine site,
drop its terminal restriction and sum all increments
with half the remaining decay. The same proof works
for a prescribed bond as root with the initial and
terminal restrictions retained. Matrix products in
$L_{12}$ can now use just $\|R\|\le2$. Each trace
costs at most the dimension $C_T|S_\xi|$ times the
operator bound. The two insertions, with the indicated
position sums, therefore cost at most
$C_T(1+|S_\xi|)^4(1+|y|^4)$ multiplying the original
density modulus. Cauchy integration retains the
original powers of the radii chosen above.

The covariance integral factors at zero cross
parameters between two groups, also as a function
of $a$. Hence coefficients using only specified
positive cross powers can be differentiated on
each connected group separately. There is no
trace on the union of all unused cells. The
distance from each new position to this group
and the diameter of the group pay for the diameter
including both positions.
\end{proof}

\paragraph{The polynomial losses under the two integrations.}

We record the integrability needed for this use of Cauchy's
formula. Bound the fixed whitening and its inverse by $C_T$
only in the polynomial. For the physical restricted coordinates
$v$, for every $\epsilon_T>0$ the additional polynomial is
bounded by
\[
  C_{T,\epsilon_T}(1+|S_\xi|)^4
             \exp\biggl(\epsilon_T\sum_{i\in S_\xi}\|v_i\|_2^2\biggr).
\]
The same argument covers a fixed number of further powers
of $v_i$ or $x_i$ on read cells. Assign the squares first
in physical coordinates, using the fixed intervening set
$D$ and the occupied exterior $O$ defined before Lemma~\ref{lem:common}. On $D$ use
\emph{all} its cells and the same coefficient for all terms.
On $O$ use only occupied cells. The covariance norms on
these restrictions are bounded, and the dimension per
cell is at most $C n^2$. Choose $\epsilon_T$ such that
$C_T n^2\epsilon_T$ is below the available per-cell
exponential reserve and $C_T\epsilon_T=o(s)$, allowing
the fixed multiplicity of the two marks. Thus the
additional trace on $D$ is at most $F^C b_*$ and the
trace per exterior site can be as small as required.
The comparison of Lemma~\ref{lem:common} and the product
construction of Lemma~\ref{lem:starproduct} use precisely
such forms. If a tail is instead estimated by the
near-one radial exponent, use the spare relative
gap following \eqref{eq:zonerow}. The polynomial in
occupied size costs a fraction of the spare support
exponential. This procedure incurs $C_{T,\epsilon_T}$
per differentiated group only.

For clarity fix $P=P_\xi$, $X=S_{\mathrm{rad}}$ and both
powers in \eqref{eq:jointpowers}. Write $J_{k,l;\mathbf b}$
for the term with only the constrained density differentiated
at the ordered bonds $\mathbf b$, and $\mathfrak M_{k,l}$
for the joint absolute majorant there with the angular
exponential removed. Use the same convention on the
left below, denoting the resulting supremum by
$\|\cdot\|_{\mathrm{ang}}$. For any small $\epsilon>0$,
some $c'>0$ and $1\le j\le2$,
\begin{equation}\label{eq:fixedjet}
 \sum_{\mathbf b:\,|\mathbf b|=j}
   \e^{c'\sum_{i=1}^j\dist(b_i,P)}
   \|J_{k,l;\mathbf b}\|_{\mathrm{ang}}
 \le C_{T,\epsilon}(1+|P|)^4
             \e^{\epsilon(|P|+|X|)}\mathfrak M_{k,l}.
\end{equation}
For $P=\varnothing$ there is no derivative. Otherwise
bound each density ratio on the circles by its numerical
chain bound times $1+|y|^4$, in the fixed whitened
coordinates of Lemma~\ref{lem:constrainedmarks}.
Only the numerical bound depends on the positions.
Apply the preceding tilt with exterior trace cost below
$\epsilon$ per cell, reserving the common core form
with this tilt from the outset. Both inverse radius
factors are unchanged. This gives the stated order
of supremum and sum with exponent one on the core.
The argument differentiates the continued density
before taking its modulus. It makes no comparison
with the value of a possibly vanishing integral.

\paragraph{Periods of an occupied density.}

Suppose the occupied cells $P$ fit in a lifted square
of side $B/3$ and let $A_{\mathrm{s}}$ have horizontal
period one, supported on vertical sections at distance
at least $aB$ from the square. Use a single section
or any average of them. With the whitening and cross
parameters of Lemma~\ref{lem:constrainedmarks},
\begin{align}
 V_z(\phi A_{\mathrm{s}})&=V_z(0)+
 \sum_{v\in\Z^2:\,v_1\ne0}(\e^{\ii v_1\phi}-1)V_{z,v},
                                                   \nonumber\\
 \sum_{v_1\ne0}\e^{cB|v|_1}(1+|v_1|)^2
 \sup_z\|V_{z,v}\|_{\mathrm{tr}}&\le C\e^{-cB}.
 \label{eq:tracewind}
\end{align}
The constants are independent of mesh, regulator and
list for large $B$. Write $A_{\mathrm{s}}=d\lambda$ on
the cover. Inside cell $i$ put $H_x=\lambda(x)-\lambda(c_i)$.
In site coordinates the projection is
$\e^{-\ii\phi H}P_c\e^{\ii\phi H}$, with first two
variations
\begin{equation}\label{eq:framecontact}
 \ii(P_cH-HP_c),\qquad 2HP_cH-H^2P_c-P_cH^2 .
\end{equation}
For instance across a unit jump the second variation
negates the off-diagonal entry. In the cell frame of
\eqref{eq:varvac} the projection stays fixed. The
centre phase $D_i=\e^{\ii\phi\lambda(c_i)}$ preserves
$\ker Q$ and both kinetic stencils are conjugated by
$D$, so the constrained inverse on the cover is
$D^{-1}G_{\alpha,\infty}D$. Since $\lambda$ is
constant over the square, a source on its cell
$j$ is repeated at $j+Bv$ with relative phase
$\e^{\ii v_1\phi}$. Its plane solutions sum absolutely
in local energy by Lemma~\ref{lem:localGaussian}.
The sum satisfies the projected equation on compact
tests and has the prescribed period characters.
Rotating back gives the unique periodic solution by
the constrained gap. For the real covariance separate
the two characters of a rotation and replace $v$
by $-v$ on the conjugate one. At zero all images
are still present.

Apply the endpoint maps of Proposition~\ref{prop:whiten}
for the actual torus marginals. They act on the
lifted solutions too. To check this, multiply a plane
field by a second cutoff equal to one on the whole
representing neighbourhood with its stencil collar,
apply $P_c$ and embed the result in the torus.
It agrees on the tested cells and on every stencil
of the representation. Use this at both ends of
\eqref{eq:cuttrace}. For $v\ne0$, in the cell metric
\[
 |i-j-Bv|_1\ge\sum_{k:v_k\ne0}
       (B|v_k|-B/3-O(1))\ge B|v|_1/2
\]
for the enlarged squares and large $B$, including
unequal cells.
The growth of each cross multiplier uses only a
fraction of the decay, since the component distance
is bounded by the lifted distance plus a constant.
Sum the trace bounds on the cell pairs. There are
at most $C|P|^2\le CB^4$ pairs including enlargements
with multiplicity. This proves \eqref{eq:tracewind}
at reduced rate, uniformly on the same circles.

For the normalized density divide each derivative at
zero by the density there. Resolve this ratio into
terms $R_{j,\mathcal I}(y)$ by the ordered images of
the differentiated covariance factors only. With
$w(\mathcal I)=\sum_{v\in\mathcal I}|v|_1$, for $j=1,2$,
\begin{equation}\label{eq:windratio}
 \sum_{\mathcal I}\e^{cB w(\mathcal I)}
 \sup_{z,y}\frac{|R_{j,\mathcal I}(y)|}{1+|y|^4}
 \le C\e^{-cB}.
\end{equation}
Use $\ii v_1 V_{z,v}$ and $-v_1^2 V_{z,v}$ in the
two logarithmic derivatives above. Each trace uses
one trace norm, all other factors operator norms,
with $\|V_z(0)^{-1}\|\le2$. A second derivative
on one covariance pays one image. Opposite images
on two covariances pay both lengths even at zero
net winding.

Consequently in \eqref{eq:fixedjet} replace the bond
sum by the sum of these separate image insertions
with weight $\exp(cB w)$ on the section derivative.
The prefactor $C_{T,\epsilon}(1+|P|)^4$ can then
be replaced by $C_\epsilon\exp(-c'B)$ for $B\ge C R_0$.
Indeed the polynomial in $y$ alone uses the same
positive diagonal. The inverse covariance on each
component is bounded by the full upper precision,
polynomial in $1/T$ by the stencils and mesh size.
Thus $\epsilon_T$ can be taken to be a sufficiently
high fixed power of $T$ for these insertions.
The conversion and polynomial costs are at most
$C_\epsilon T^{-C}(1+B)^C$, absorbed since
$R_0=F^{4/5}\gg 1+\ell_T$. Keep each cross parameter
on its own block, also on a differentiated image.
Zero cross powers still separate the lists and
Cauchy's formula keeps both radius gains. This
estimate concerns a restricted density. The vacuum
trace on the whole torus has no such lift.

\needspace{7\baselineskip}
\subsubsection{The scalar and the subtractions in the same integral}

Let $\mathcal H(a,f;t)$ collect the electronic Wick
integrals and the high white expectation with low
input $f$ in the cell frame, including the scalar
prefactors of Proposition~\ref{prop:continuation}.
Here $t$ denotes the two physical letters, if used.
In this notation
\[
 Z_M(a;t)=\int\mathcal H(a,\phi;t)\dd\gamma_{P(a)^{-1}}(\phi),
 \qquad
 \mathcal H(0,f;0)=V_M Z(f).
\]
The filter is inside $\mathcal H$. In particular the
compensator uses the full $C(a)$ of Proposition~\ref{prop:continuation} with the
low contraction, even though its argument here is held
fixed. Continue the regular and exceptional parts by
\begin{align*}
 V_a(f)&=-\log\biggl(\frac{\mathcal H(a,f;0)}{\mathcal H(a,0;0)}\biggr),\\
 \mathcal G_{\sigma,a}(\omega;t)&=
  \sum_{S\subset\sigma_{\mathrm{stars}}}\omega_S
    \frac{\mathcal H(a,f+\sum_{j\in S} f_j;t)}
         {\mathcal H(a,f;0)} .
\end{align*}
The denominators have nonzero constant term. At $t=0$
the $\omega$-constant is one. At physical letters it
is the full regular ratio, including its mixed term.
These formulas reproduce the original integrand on the
partition support after multiplication by the same
unsaturated polynomial off the holes as in \eqref{eq:reassembled}.
No physical letters enter the scalar at $f=0$ under
this convention. They remain in the numerator even
when they have no low slots.

For the bounded ordinary integral $D_a(b)$ use the
same Wick coefficients, with $f_b(a)$ and the true
constrained covariance from \eqref{eq:varvac}. Its
logarithm has a continuation $\sum_\tau\ell_\tau(a;b)$
with the same tree supports. For each such tree choose
a root $o$ and paths in the filled tree from its input
sites to $o$. Define
\begin{align}
  A_\tau(a)&=\int_0^{2\pi}
     \ell_\tau\Biggl(a;
      \biggl(\e^{\ii\int_{i\to o}a+\ii v}\biggr)_i\Biggr)
                                      \frac{\dd v}{2\pi},
       \nonumber\\
 \mathcal V_M(a)&=\mathcal H(a,0;0)J_{\mathrm{vac}}(a)
   (2\sqrt u)^N\frac{(2\pi)^{N/2}}{\sqrt{\det P_x}}\,
   \exp\biggl(Nb_{\mathrm{cell}}^2 c_{\mathrm{vac}}
                          +\sum_\tau A_\tau(a)\biggr).
                         \label{eq:markedvac}
\end{align}
A tree with no input is evaluated without the common
angle. At zero this is \eqref{eq:fullvac}. The
continuation of the division identity is
\begin{align}
 \frac{N_{\sigma,a}}{\exp(\sum_\tau A_\tau(a))}
   &=\sum_{\mathcal R}\biggl(\prod_{R\in\mathcal R}
                    K_R^\sigma(a)\biggr)
       \exp\biggl(\sum_\tau
       [\Delta_\tau(a)+\ell_\tau(a;b^0)-A_\tau(a)]\biggr),
       \label{eq:markeddivision}\\
 \Delta_\tau(a)&=\one_{\{\dist(I_\tau,S)\ge R_\xi\}}
                 \ell_\tau(a;b^\sigma)-\ell_\tau(a;b^0).
                 \nonumber
\end{align}
The occupied set $S$ belongs to the term $\mathcal R$.
Physical letters, when present, are included in its
joint factors. The ordinary denominator here is the
one at the same connection. Differentiating a summand
of the form $\exp B$ gives the mixed coefficient
$\exp(B_0)(B_{12}+B_1B_2)$. In particular a cluster
suppressed by two different insertions still appears
just once in the exponent, including in its derivatives.

\begin{lemma}\label{lem:alignedmarks}
For the ordinary logarithm count in $l_\tau$ all vertices,
input degrees and path lengths with multiplicity. Put
$r_\tau(\mathbf b)=\sum_{b'\in\mathbf b}\dist(b',T_\tau)$
in cell units, using zero for an empty list. There are
fixed $c_1,c_2>0$ such that for $0\le j\le2$,
\begin{equation}\label{eq:alignedrow}
 \sup_i\sum_{\tau:\,i\in T_\tau}\sum_{|\mathbf b|=j}
   \e^{c_1 l_\tau+c_2 r_\tau(\mathbf b)}
   \sup_b|\partial_{\mathbf b}\ell_\tau(0;b)|
          \le C_j\epsilon_d .
\end{equation}
Here $|b_i|\le3/2$, the bonds are ordered and may coincide,
and only $C_1,C_2$ may depend on the mesh. The estimate
includes two further input derivatives summed over their
sites and components. It holds for the absolute integrals
after grouping the connected signs, with separate Gaussian
coordinates for each activity. It gives the third diameter
moment with smaller rates, since the diameter is bounded
by $C(1+l_\tau+r_\tau)$. The same position bound holds
for $A_\tau$. The scalar
$\mathcal V_M(a)$ is separately gauge invariant and
its log Hessian has an absolute third-moment row
bounded by $C_T$ in site units. In particular
\[
\Bigl|\partial_\phi^2\log\bigl(\mathcal V_M(\phi e_1/M)\bigr)
                                \big|_{\phi=0}\Bigr|
                \le C_T M^{-3}.
\]
\end{lemma}
\begin{proof}
\emph{One copy at fixed covariance powers.}
Use the expansion of Proposition~\ref{prop:ordinarylog}.
For an activity with $p$ occupied cells, let $\gamma$
be the product of its real component marginals in fixed
whitened coordinates $y$. On the Cauchy circles let $D_z$
be the density relative to $\gamma$, $V_z=I+B(z)$ at
zero connection. Take $R_\xi$ large enough that
$\|B(z)\|\le1/16$ in \eqref{eq:crossradius}. Then
\[
 \log\bigl(\|D_z\|_{L^4(\gamma)}\bigr)
 =-\tfrac12\log\bigl(|\det V_z|\bigr)
  -\tfrac18\log\Bigl(\det(4\Re V_z^{-1}-3I)\Bigr)
 \le C\|B(z)\|_{\mathrm{HS}}^2\le Cp .
\]
Indeed the second determinant is positive by the
Neumann bound. The linear traces in the two logarithms
cancel and every higher trace is bounded using two
Hilbert--Schmidt factors and operator norms for the rest.
Thus the bound costs a fixed factor per occupied cell
even as the dimension per cell increases.

For a differentiated density use the polynomial in
Lemma~\ref{lem:constrainedmarks}, including the product
of first logarithmic derivatives at order two. Its
position sum with $\exp(c_2 r_\tau)$ is bounded by
$C_T(1+p)^4(1+|y|^4)$ since the occupied set lies in
$T_\tau$. If $N\le C_T p$ is the real dimension,
$\int |y|^{16}\dd\gamma=\prod_{k=0}^7(N+2k)$ by radial
integration. H\"older with exponents $4,4$ therefore
bounds the $L^2$ norm of the differentiated density
by $C_T(1+p)^6\e^{Cp}$ after this position sum on the
polynomial majorant. At order zero omit the polynomial
and $C_T$. These estimates use the same circles for
all placements, hence retain every covariance power gain.

Use $L^4$ for the product of the Taylor coefficients
of the cell insertions and reserve another $L^4$ factor
for a possible Gaussian tilt. The product inequality
before Proposition~\ref{prop:ordinarylog} and
Lemma~\ref{lem:localwick} with exponent $4p_g$ still
give $\epsilon_d(\e/R)^l$ per cell of degree $l$.
At fixed shift the plane Wick constants do not vary.
A derivative on $f_b(a)$ selects a link of its tree.
Each marked chain starts at a tree vertex and its
length bounds the distance to every assigned bond up
to a fixed stencil error. Reserve a fraction of its
decay for each of the at most two distances before
summing positions. The remaining rate can be taken
common to the original and the marked links by
Lemma~\ref{lem:constrainedmarks}. This substitutes a
numerical link estimate even when the unmarked entry
vanishes.

\paragraph{Summation and identification.}

Use distinct copies in a product of activities even
for repeated occupied cells. The exclusion coefficient
is independent of the connection. In the entire connected
term at most two copies incur a marked constant.
Choosing these copies, links and input leaves for the
additional derivatives costs a fixed polynomial in
$1+l_\tau$. The spare degree, size and length weights
absorb this polynomial. The two tree sums of
Proposition~\ref{prop:ordinarylog} now apply with
$(C\epsilon_d)^p$ per activity, with $C$ fixed before
decreasing $d$. Rerooting on a path or a test within
$R_\xi$ costs a further fixed fraction of the length
and size exponents. This proves \eqref{eq:alignedrow}.

To identify the derivatives at fixed volume, give each
activity the factor $v^p$ and compute with two commuting
square-zero letters for the variations. At every degree
in $v$ the connected identity holds by formal expansion.
The density bounds and the convergent mean trees justify
its coefficients under the integrals. A spare exponential
in the occupied count gives convergence of the logarithm
for $|v|<1+\eta$ for some $\eta>0$. Exponentiate before
setting $v=1$. The positive body fixes the logarithm and
the two derivatives, also after suppressing any list of
ordinary factors. This proves \eqref{eq:markeddivision}
with the exclusions of \eqref{eq:division}, without a
common analyticity radius in the connection.

There is a point about gauge covariance before taking
derivatives. Keep the two real components together and
the \emph{same} cross parameter on the two transposed
blocks in the original coordinates. The covariance
then transforms by conjugation by cell rotations for
every parameter. The fixed whitening is a device for
estimation and need not commute with the rotations.
An integral of charged factors with their contracted
indices therefore has the stated covariance separately
at each cross power. This follows first for small real
cross parameters by change of variables, then by
coefficient extraction. The contraction series for
$f_b(a)$ is equivariant term by term, with $b$ rotated
at its own cell. Group all components of each vector
contraction together. The same applies to the common
angle projection and, in the real classical terms,
to conjugation when \emph{both} the field and the
connection are reversed, $(b,a)\mapsto(\bar b,-a)$.
Averaging just over $b,\bar b$ at fixed $a$ would
not give this conclusion.

Under a gradient the transported inputs of $A_\tau$
acquire the local rotation and the common angle changes
by a constant. Hence each $A_\tau$ is invariant.
At most $C n l_\tau$ site bonds occur on any one
transport path. A choice of two occurrences and
input leaves costs a polynomial in $n,l_\tau$.
For positions on differentiated kernels use the
same chain estimates as above. This proves the
assertion about $A_\tau$, retaining also an exponential
of the distance of each differentiated bond from
the tree, since a transport lies on its filled paths.
To root at a prescribed first bond sum back to a
nearest tree cell with this exponential. The third
moment of the other bond is paid by the remaining
decay and the tree length. In contrast, evaluation
at an untransported nonzero vector would turn even
the chord $|1-\exp(\ii a_{ik})|^2$ into a scalar
varying on a pure gradient.

At zero low input the electronic scalar in
\eqref{eq:markedvac} is invariant by the electronic
rotations, including those of the white coordinates.
Its independent determinants use Lemma~\ref{lem:lines},
and its connected high logarithm with the first bond
as root uses Proposition~\ref{prop:marked}. This is
the zero-star, zero-low-slot case of the numerator
before division by the regular factor. The constrained
determinants use Lemma~\ref{lem:constrainedmarks}.
The other factors are constant. All conversions of
cell distances to microscopic distances cost at most
a fixed power of $n$ here. Summing over the first
bond gives the hypothesis of \eqref{eq:weightedcuts}
with $p=3$ for these separately invariant scalars.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{A logarithm on the covering plane}

A local rotation can remove a twist from a short list.
We need the error with the bond positions still available,
since the other factors in \eqref{eq:markeddivision} can
also be differentiated. Write $\|\cdot\|_{b,k}$ for the
sum through order $k$ of the suprema in
\eqref{eq:alignedrow} over ordered real input derivatives,
including the value. Compare with the plane of the
same mesh, using only integrated finite lists there.
First freeze $u,\lambda_4$ at their torus values.
Then allow the plane values $u_\infty,1/2$. In the
two cases respectively put
\[
  E_B=\exp(-c'B),\qquad E_B=\exp(-c_T B^{1/4}),
\]
where the rates may be reduced. Here and below $C_T$
may include the fixed cold data.

Choose one centre $o$ per list. For $l_\tau\le a_*B$
with $a_*$ small, lift the list there. For an input cell
$i$ let $L_i(a)$ be the sum of the connection from $o$
to $c_i$ along the lift, using the reverse of its
alignment path. On the finite labels put
\[
  \ell_\tau^{\mathrm{loc}}(a;b)=
  \ell_{\tau,\infty}\big(0;(\e^{\ii L_i(a)}b_i)_i\big)
\]
on these short lists and zero otherwise. For $0\le j\le2$
the order-$j$ derivatives at zero of
$\ell_\tau^{\mathrm{loc}}-\ell_{\tau,M}$ on flat connections
have ordered representatives $d_{\tau;\mathbf b}$ with
\begin{equation}\label{eq:flatcopy}
 \sup_y\sum_{\tau:\,y\in T_\tau^+}\e^{c l_\tau}
   \sum_{|\mathbf b|=j}\e^{c r_\tau(\mathbf b)}
        \|d_{\tau;\mathbf b}\|_{b,4}\le C_T E_B .
\end{equation}
The representatives are independent of $y$ and of
all other insertions. The estimate includes a common
exclusion test in \eqref{eq:markeddivision} on identical
local data, the transported evaluation in
\eqref{eq:markedvac} and its subtraction. A single bond
variation in general has nonzero plaquette sums.
Equation \eqref{eq:flatcopy} does not identify the
derivatives of the two functions in such directions.

\begin{proof}
\emph{Locality at zero connection.}
We prove the comparison in a box of radius $R$ in cell
units about $y$ where the two meshes agree, taking
$R=\lfloor B/4\rfloor$ for the lift. The argument will
also apply between two plane subdivisions in Section~\ref{loc:15.4}.
Use identical local choices on ties. For
$l_\tau\le aR$ with $a$ small, the entire list lies
within $R/8$ for large $R$. Every pair distance used
for proximity, including unselected exclusions, and
every test in $T_\tau^+$ agree. Thus the factorials,
connected signs and cross powers agree. Longer lists
on either side, counted separately, cost $C\e^{-cR}$
by \eqref{eq:alignedrow} with smaller weights. Indeed
any fixed number of further input derivatives selects
ordered leaves at polynomial cost in $1+l_\tau$, by
the degree reserve. We use six here. The plane bounds
follow by the same rooted sums on finite lists, or by
exhaustion for each finite subsum. No extensive plane
logarithm is needed.

In cell bases of $\ker Q$ let $H_k$ be the two
compressions of $B_\alpha$ and $R_k=H_k^{-1}$.
Let $\chi$ identify identical cell coordinates up to
radius $R/2$ and be zero elsewhere. Then
\[
 R_1\chi-\chi R_2=R_1(\chi H_2-H_1\chi)R_2 .
\]
The middle matrix lives in a shell of fixed thickness.
The column bounds of Lemma~\ref{lem:localGaussian}
on both sides give a difference between cells $i,j$
in the inner box bounded by
$C_T\exp[-c(R+\dist(i,j))]$. The polynomial shell
count is absorbed by reducing $c$. The same bound
holds in the link norms for $G_\alpha,E_\alpha$ by
the bump formula, converting entries at fixed mesh
only on the changed link. Infinite inverses exist
by the constrained gap. Equivalently, on expanding
periodic boxes the same identity gives convergence
of all fixed restrictions, and the inverse equation
passes to the limit by finite range.

For the Gaussian integration of one activity with $p$
occupied cells use the first product of component
marginals as a common reference. On the original
Cauchy circles let $V_0,V_1$ be the covariances in
these same whitened coordinates. By the upper precision
bound at this mesh the inverse square roots on all
restrictions cost at most $C_T$. Cross multipliers
cost at most $\exp(CaR)$, and the dimension is at most
$C_Tp$. Hence, decreasing $a$,
\[
   D=V_1-V_0,\qquad \|D\|_{\mathrm{HS}}\le C_T p\e^{-cR}.
\]
As $p\le C l_\tau$, for large $R$ the segment
$V_t=V_0+tD$ stays within $1/8$ of the identity in
operator norm and $\|V_t-I\|_{\mathrm{HS}}^2\le Cp$.
The determinant calculation above bounds the fourth
norm of its density $g_t$ by $\exp(Cp)$ with the
same uniform type of constant. With $z$ the real
standard Gaussian coordinates and $J_t=V_t^{-1}$,
\[
 \partial_t g_t=\tfrac12g_t
     (z^{\mathsf T}J_t D J_t z-\Tr(J_t D)).
\]
The polynomial has second norm at most
$C_T(1+p)^2\e^{-cR}$ by the fourth Gaussian moment.
Use exponents $4,4,2$ for the density, the product of
cell coefficients and this polynomial. The original
cross power gains are intact. Telescoping the copies
and links thus inserts one factor
$C_T(1+l_\tau)^C\e^{-cR}$ into the absolute tree
estimates. This argument bounds a changed factor even
when its original value vanishes. It gives the
zero-connection comparison through six derivatives
with reduced length rate. Bounded $R$ uses the two
absolute rows.

At fixed geometry $d_u/\sqrt u=nq_G$ is constant, so
the constrained kinetic covariance is unchanged along
the segment between the two parameter pairs.
Differentiate the scalar coupling of the stationary
trees or one local exponential. The former costs at
most a constant times the vertex count on a compact
positive parameter interval. In the latter the extra
polynomial in $\xi$ has degree at most four, with
bounded coefficients on the shift ball at fixed mesh,
since $D_L(u)$ is smooth there. Use
Lemma~\ref{lem:localwick} with $8p_g$ and Gaussian
moments to bound this changed cell in $4p_g$, including
the unit in $\exp(-U_i)$. Recover the Taylor estimates
on the same circles. Loss of $\epsilon_d$ on one cell
costs a single fixed prefactor. The extra error in the
row is therefore at most
$C_T(|u_M-u_\infty|+|\lambda_{4,M}-1/2|)$.
Use \eqref{eq:radialimages} and take $a_*$ small
enough for the preceding box comparison.

\paragraph{Recovering the bond positions.}

For a short list take unit sections $s_\mu$ transverse
to the axes at distances at least $B/4-O(1)$ from
$T_\tau$. Put $Pa=\sum_\mu s_\mu\Phi_\mu(a)$, with
$\Phi_\mu$ the sum on a positive coordinate cycle
through $o$. For flat $a$ the field $a-Pa$ has zero
plaquette sums and periods. Its primitive vanishing
at $o$ is single valued and equals $L_i(a)$ at the
inputs since the paths avoid both sections.
By the covariance at fixed powers proved above,
\[
 \ell_{\tau,M}(a-Pa;b)
     =\ell_{\tau,M}(0;(\e^{\ii L_i(a)}b_i)_i).
\]
Subtract this intermediate function. For the difference
of the rotated coefficients, each path has absolute
bond sum at most $Cn(1+l_\tau)$ and lies within
$C(1+l_\tau)$ cells of the tree. The chain rule
uses at most two of the six derivatives in addition
to the four retained ones. In particular it includes
the single differential on
$-L_i(a_1)L_i(a_2)b_i$ as well as the second
differential on the two first variations. Repeated
bond indices are allowed. The length reserve absorbs
both the polynomial and a small detour weight.

In the remaining difference expand the original
$j$-linear derivative on $(I-P)a_k$ in all slots
and cancel the term with no $P$. Each replaced slot
takes an old index on a distant section to at most
$2M$ new cycle indices. For the old and new sums of
detours one has $r_{\mathrm{old}}\ge B/4-C$ and
$r_{\mathrm{new}}\le r_{\mathrm{old}}+CB$. Consequently
\[
 (2M)^2\e^{c r_{\mathrm{new}}}
     \le C_T\e^{-c'B}\e^{c_2 r_{\mathrm{old}}}
\]
for small enough $c,c'$. Sum the original indices
by \eqref{eq:alignedrow}. For omitted torus lists
take the negative original derivatives with the length
tail. This proves \eqref{eq:flatcopy}. For alignment
the short lifted rotations cancel the transports.
The actual aligned term is invariant under periodic
gradients, hence equals $A_\tau(Pa)$ for flat $a$.
Apply the section estimate to every differentiated
slot. The exclusion test depends only on the common
occupied neighbourhood and is kept before taking
absolute values.
\end{proof}

For the direction $e_1/M$ let $D_y$ rotate each
lifted $b_i$ at speed $i_1-y_1$. With the common
phase removed, the generator of the short rotation
is $D_y/B$. Thus \eqref{eq:flatcopy} bounds the
length-weighted row of
$B^j\partial_\phi^j\ell_{\tau,M}(\phi e_1/M;b)|_0
 -D_y^j\ell_{\tau,\infty}(0;b)$ in $\|\cdot\|_{b,4}$,
since $B/M=1/n$. Count unmatched plane terms by
their own length tail, paying two additional leaf
choices and speeds at most $C(1+l_\tau)$.
In particular, writing $W_{\mathrm{al}}=\sum_\tau A_\tau$
in the sign of \eqref{eq:markedvac}, we have
\begin{equation}\label{eq:alflat}
  \big|\partial_\phi^j W_{\mathrm{al}}(\phi e_1/M)\big|_{\phi=0}
       \le C_T\e^{-c'B},\qquad j=1,2 .
\end{equation}
Indeed use the frozen comparison even at the actual
finite centre, sum over at most $B^2$ roots and
reduce the rate. This concerns one summand of the
logarithm of the vacuum multiplier.

\needspace{7\baselineskip}

\subsection{The differentiated angular interaction}\label{loc:12.3}

We are going to differentiate three factors, the partition of
the angular domain, the reference energy and the remaining
interaction. The first two depend on the choice of paths between
cell centres. We fix this choice before expanding the third.

For a path $\gamma$ from cell $i$ to $k$ use the
corresponding paths between centres on the fine
lattice. Define the transported chord
\[
  d_{ik,\gamma}(a;n)=
    2-2\Re\Biggl(\bar n_i\exp\biggl(\ii\int_\gamma a\biggr)n_k\Biggr).
\]
Average the individual chords over the specified orders
and ties. Squaring a difference after averaging the
phases would give a different second derivative. For
example two unit phases $\exp(\pm\ii t)$ at equal
directions give $2-2\cos t$ by chord averaging, whereas
$(1-\cos t)^2$ has zero second derivative at zero.
Use these chords in \eqref{eq:boxes}, including the
pair representation of its box forms, and denote the
result by $\mathcal A_{\Omega_0}(a;n)$. For a nearest
cell bond $b=(i,j)$ take the straight path $\Gamma_b$
between translated centres, oriented from $i$ to $j$,
with signed multiplicities across seams as elsewhere.
Use a smooth even $2\pi$-periodic $0\le G\le1$ equal
to one through $5\omega_0/4$ and zero from $7\omega_0/4$
in absolute principal angle. Put
\begin{equation}\label{eq:bondtests}
 t_b=\theta_j-\theta_i+\int_{\Gamma_b}a,\qquad
 T_{\mathcal B_{\mathrm{ang}}}(a;n)=\prod_b G_b(t_b),\qquad
 G_b=\begin{cases}
  1-G & b\in\mathcal B_{\mathrm{ang}},\\
  G & b\notin\mathcal B_{\mathrm{ang}}.
 \end{cases}
\end{equation}
This partition and the reference are displayed outside
the activities. Their derivatives enter the full trace.

\begin{proposition}\label{prop:angularmarks}
Use the hypotheses of Propositions~\ref{prop:unmarked},
\ref{prop:marked} and \ref{prop:weighinput}. Choose in
advance any fixed $H_1\ge1$ independent of $T,M$, with
$T$ then sufficiently small. In the two-letter algebra
introduced in Section~\ref{loc:8.2} one has
\begin{align}
 Z_M(a;t)&=\mathcal V_M(a)\exp B_\emptyset(t)
       \int\prod_i\frac{\dd\theta_i}{2\pi}
       \sum_{\mathcal B_{\mathrm{ang}}} T_{\mathcal B_{\mathrm{ang}}}(a;n)
          \e^{-u\mathcal A_{\Omega_0}(a;n)}
           \sum_{\mathcal P}\prod_{Y\in\mathcal P}
                 z_Y(a,n;t) .\label{eq:angjets}
\end{align}
Here use either two bond letters, with $B_\emptyset=0$,
or two opposite physical pair letters at zero connection.
The notation $z_Y(a,n;t)$ includes the original bad
labels. At degree zero these are the grouped activities
of Proposition~\ref{prop:unmarked}. The same disjointness
and ownership tests are used at every degree. For the
connection, the identity for each complete coefficient
before selecting the individual bond derivatives is
\begin{equation}\label{eq:groupcov}
 z_Y(a,n;0)=
 z_Y(a-d\lambda,(\e^{\ii\lambda(c_i)}n_i)_{i\in Y};0)
\end{equation}
through degree two, with the right hand side expanded
in all its varying arguments. It suffices to use this
on periodic gradients and flat connections. A physical
one-letter insertion has its original charge.
Let $z_{Y;\mathbf b}$ majorize the absolute differentiated
coefficient after taking out the exponential in
\eqref{eq:angularcost} and taking the supremum on its
angular domain. For one or two positions, in cell units,
\begin{equation}\label{eq:tworow}
 \sup_i\sum_{Y\ni i}\sum_{\mathbf b}
  \e^{\kappa_* |Y|}H_1^{t_Y}
      (1+\operatorname{\sysr{diam}}(Y\cup\mathbf b))^3
              z_{Y;\mathbf b}\le D_T .
\end{equation}
Here $t_Y$ counts nearest-neighbour pieces, $\kappa_*>0$
is a reduced constant of order $d$, and $D_T$ is independent
of the side. The positions can also be the sites of the
physical letters at specified times. In that case the
two-letter coefficient in the high logarithm with
no stars and no low slots is
$B_{\emptyset,12}$, with a third-moment row rooted at
the first letter. The estimate \eqref{eq:tworow} concerns
letters in a single connected activity.
\end{proposition}
\begin{proof}
There are two reasons for keeping the positions of the
insertions in \eqref{eq:angjets}. To prove \eqref{eq:tworow}
we have to sum over these positions \emph{after} taking
the angular supremum. We shall do this at fixed covariance
powers in \eqref{eq:jointmark}, before summing the connected
groups. To prove \eqref{eq:groupcov} we need to vary the
connection by a gradient. We first identify the terms which
cancel under a change of phase, then justify the rotation
under the integral in \eqref{eq:localward}.

\emph{The identity and its supports.}
Use \eqref{eq:varvac} and retain the same Jacobian,
radial reference and local potential as at zero. In
the two real translations replace the minimizing
extension and the bounded stationary extension by
their actual values for $a$. The Euler equations used
in \eqref{eq:actualL} still hold in the fixed constrained
space. The projected translation in \eqref{eq:changeh}
still belongs to that space and cancels the distant
means on the same plateau. This is an identity of
the original real integrals near zero at each finite
volume, or of their Taylor coefficients by translation.
The radial classes depend only on $x$. Keep the same
trees and the same possible zero columns for every
class. Insert \eqref{eq:markeddivision} and multiply
and divide by the displayed angular reference. The
physical constant, if present, is the empty-support
part of $\log(\mathcal G_{\sigma,a})$ with no stars,
evaluated at zero low field. Its first degree vanishes
by charge. It is independent of the chosen star list.
These operations give the indicated scalar factors.

\needspace{7\baselineskip}
\subsubsection{The cancellation at fixed directions}

At zero connection write $a_j(n)=n^*K_j n$ using the real
symmetric matrix of the kinetic density in Section~\ref{loc:11.4},
including $c_\nabla$. Each $K_j$ kills constants, since
their extension is constant and each kinetic stencil
annihilates them. For every unordered pair use the same
average $d_{ik}(a;n)$ of shortest cell elbows, independently
of the anchor and of the tree. Define
\begin{equation}\label{eq:angtransport}
 \widetilde a_j(a;n)=-\tfrac12\sum_{i,k}(K_j)_{ik}d_{ik}(a;n),
 \qquad
 \sum_j\widetilde a_j(a;n)=\mathcal A_{\mathrm{full}}(a;n).
\end{equation}
Here the sum counts both orders and the right side is the
reference of \eqref{eq:boxes} on the full torus. Indeed
$\sum_jK_j=c_\nabla K(0)$ as quadratic matrices on arbitrary
complex cell data. Compare off-diagonal entries before
transport, including all images in the finite torus
residual. Within a box either elbow is internal and has
the same transport on flat connections, since the box
does not wind. Use the same averages also for its bond
coefficients. The full identity thus follows by linearity.
In the reference with holes keep every individual path
test, including each tie, before summing surviving terms.

Write $A_j(a;n)$ for the kinetic density on $E(a)n$ and
$\Delta=\mathcal A_{\mathrm{full}}-\sum_j A_j$. To see why
$\Delta(0,n)=0$ is insufficient, join $1$ to $z$ by two
chains whose closed difference winds once. Give each
edge the length of its chain as coefficient. In a gauge
with the cut on the second chain the two transports
are $1$ and $\e^{\ii\phi}$. Equal division of the
transported displacement gives the true minimum
$|1-z|^2+|1-\e^{\ii\phi}z|^2$. Transporting the whole
zero-angle minimum by the first chain gives $2|1-z|^2$.
The latter minus the former is $-2\sin\phi$ at $z=\ii$
and $-2(1-\cos\phi)$ at $z=1$.

\paragraph{The winding contribution at fixed cell directions.}

Let $B>4r$ and use the plane kernel $K_{\alpha,\infty}$
constructed in the first paragraph of the proof of
Lemma~\ref{lem:fixedslope}. Only the constrained inverse
of Lemma~\ref{lem:localGaussian} is needed there.
For $x$ in one cell period and $z\in\Z^2\setminus\{0\}$
put $J_x(z)=-c_\nabla K_{\alpha,\infty}(x,x+z)$.
Write $d^{\mathrm{lift}}_{x,z}$ for the chord travelling
the full displacement $z$ on the cover, with the
cell values extended periodically. On real flat
connections one has
\begin{equation}\label{eq:windchord}
 \Delta(a,n)=\sum_{x,z}\delta_{x,z},\qquad
 \delta_{x,z}=\tfrac12 J_x(z)
          \big(d_{x,x+z}(a;n)-d^{\mathrm{lift}}_{x,z}(a;n)\big).
\end{equation}
The first chord reduces the endpoint modulo $B$ and
uses all shortest ties. In particular $z=B e_1$ gives
$-J_x(z)(1-\cos\phi)$ for horizontal pair twist $\phi$.
This one oriented summand contributes $-J_x(z)$ to
the second derivative, even at coincident endpoints.

Indeed on the cover write $a=d\lambda$. In the framed
variables of \eqref{eq:varvac} the extra phase on an edge
from cell $i$ to cell $k$ is $\lambda(c_k)-\lambda(c_i)$.
Multiplying all fields in cell $i$ by $\e^{\ii\lambda(c_i)}$
therefore untwists both kinetic terms and rotates
its prescribed mean by the same factor. The transformed
data acquire the two boundary characters of this phase.
Apply the plane extension to these bounded data.
Absolute convergence and periodicity of the operators
give the same characters on the extension and preserve
the equations $QE_\alpha=I$ and
$B_\alpha E_\alpha=Q^*K_{\alpha,\infty}$. The latter
follows by orthogonality and testing against the
extension of each mean. Uniqueness on the period
follows from the positive gradient energy on the
zero-mean space, also with these characters.
Pairing the multiplier with the transformed means on
one period gives $\sum_j A_j=c_\nabla n^*K(a)n$ as
the lifted chord sum with coefficients $J_x(z)/2$.
Here the plane matrix kills constants since the
constant extension solves the periodic problem for
constant data. Reversing a path conjugates its transport. With trivial characters
the same construction gives the image sum for $K(0)$.
Applying \eqref{eq:angtransport} to those entries
gives the shortest chord sum and proves \eqref{eq:windchord}.

Use zero representatives for $|z|_\infty<B/2$ since
the two transports agree on the flat subspace. For the
rest differentiate the displayed paths on individual
fine bonds. These arrays represent derivatives along
flat directions only. Let $S_{x,z}$ be the union of
the projected paths including endpoints and ties.
For some $c,\sigma>0$ the full quadratic satisfies
\begin{equation}\label{eq:windrow}
 \sup_y\sum_{x,z:\,y\in S_{x,z}}\e^{c|z|_1}
 \sum_{j\ge0}\frac{(\sigma/n)^j}{j!}
   \sum_{|\mathbf b|=j}\sup_{a,n_i}
       |\partial_{\mathbf b}\delta_{x,z}|
                  \le C r^{-1}\e^{-cB}.
\end{equation}
Take real flat $a$ and unit directions. Indeed the
box terms cannot reach these plane displacements,
so $|J_x(z)|\le Cr^{-1}\e^{-c_0|z|_1}$ by
Lemma~\ref{lem:boxes} in the plane limit. For one
path the ordered sum costs at most twice the $j$th
power of its total absolute signed multiplicity for
$j\ge1$, including repetitions of the same bond.
This multiplicity is at most $n|z|_1$. The order
zero cost is at most four. The series thus costs
$C\exp(\sigma|z|_1)$ per unit coefficient. At a given
$y$ there are at most $C(1+|z|_1)$ possible starting
cells by translation of each of the finitely many
elbows. Sum over $|z|_1\ge B/2$ with $c,\sigma$
small compared with $c_0$. This also pays every fixed
diameter moment at reduced rate. Summing over cells
and testing on $e_1/M$ bounds the full $j$th twist
derivative by $C j!\sigma^{-j}r^{-1}B^{2-j}\e^{-cB}$.
Only orders through two are used for the Gibbs trace.

\paragraph{Exact cancellation.}

In \eqref{eq:angjets} the whole discrepancy cancels
before any restriction of the paths. Suppress the
factor $u$ and let $e_j=e_j(a;b)$ be the true bounded density.
Then
\begin{align}
 \mathcal A_{\Omega_0}-\sum_j(1-\chi_j)e_j
 &=-\sum_j(1-\chi_j)(e_j-\widetilde a_j)
   +\sum_j\chi_j\widetilde a_j
   -(\mathcal A_{\mathrm{full}}-\mathcal A_{\Omega_0}).
 \label{eq:transportallocation}
\end{align}
In particular starting with $e_j-A_j$ leaves
$\sum_j\chi_j A_j+\mathcal A_{\mathrm{full}}-\sum_j A_j$
before the deletion. The compensating term
$+\sum_j(1-\chi_j)(A_j-\widetilde a_j)$ converts this
to $\sum_j\chi_j\widetilde a_j$ exactly. Do this at
fixed labels before any good-path restriction, so the
exponentials agree also in the product of first
derivatives at mixed order. The transition factor $J_j$
still uses the actual transported density and the actual
kinetic stencil on $F_v$.

For each tree of $e_j$ subtract its radial Taylor terms
at zero connection as in \eqref{eq:shortordinary}, and
$-\tfrac14\sum_{i,k}H_{ik}d_{ik}(a;n)$ for its angular
Hessian $H$ at alignment and zero connection. The radial
sum gives the original bounded radial reference and
$\sum H=2K_j$ at this anchor. This realizes the first
term on the right of \eqref{eq:transportallocation}
after radial subtraction. Use the same chords with weight
$\chi_j$ in the second term. The remaining allocation
uses the actual deleted paths as in Proposition~\ref{prop:outer}.
Each tree transforms covariantly because the matrix
indices at contracted slots cancel their rotations, the
projections are internal to cells and the nonlinear
vertex commutes with the rotations. Conjugation also
reverses $a$. The chord transport transforms by
$\exp(\ii(\lambda(c_i)-\lambda(c_k)))$ from $k$ to $i$,
so the subtracted tree keeps its covariance on its
own support.

On a tree of length $l$ including its anchor the new
paths use at most $Cn(1+l)$ fine bonds. Differentiating
a path exponential inserts its signed bond multiplicities
with factor $\ii$ per derivative, including repeated
bonds. The two position sums with the third moment
therefore cost at most $Cn^2(1+l)^5$ times the sum of
absolute Hessian entries. These entries are covered
by the input derivatives of the bounded trees in
Lemma~\ref{lem:boundedcentre}. A fixed fraction of the length exponential
pays for the polynomial and the extra paths at reduced
rate. Their interiors add no field arguments.

For the regular electronic exponent $-V_a(f)+P_{\mathrm{loc}}(f)$
continue its zero-connection expansion as follows. In
each neutral monomial transport the signed low arguments
to a common original site along shortest coordinate
elbows, undoing the cell frame as needed. For a short
quadratic or quartic difference
apply this operation to the saturated tuple, leaving
the diagonal subtractions on the moduli unchanged.
For ties transport the saturated data on each path
before averaging. A mean of unit phases need not
be a rotation and cannot in general be moved
through a saturation. Use the same argument for repeated
occurrences of a field. Subtract the sum of these
transported terms from the \emph{actual} exponent and
add this difference as a further interaction. It is
zero at degree zero in the connection. For its expansion
one can collect the two series by low monomial before
subtraction, retaining the incident sites and summing
internal indices. The zero identity holds coefficient
by coefficient in the independent low signs. To avoid
artificial extra sites on collecting terms, diagonal
contributions to a one-site monomial use only that
site, and their transport is trivial. On the terms with
stars use the true quotient $\mathcal G_{\sigma,a}$
throughout. The physical letters use that same
numerator at zero connection.

Here it matters which logarithm is expanded. At zero
physical sources let $N_a(\omega)$ denote the sum of
the numerators in $\mathcal G_{\sigma,a}$ with their
star monomials. For each nonempty star list $D$,
\begin{equation}\label{eq:warddenom}
 [\omega_D]\log(\mathcal G_{\sigma,a})
   =[\omega_D]\log(N_a)
   =[\omega_D]\log\bigl(\mathfrak M(\omega,1;a,0)\bigr).
\end{equation}
The ratios of these generating functions are independent
of $\omega$ by the identity after Proposition~\ref{prop:marked},
with all failures summed. Thus the frozen denominator
$G(f)$ drops out, even though its value at a rotated
$f$ need not be the same. Without stars use $V_a(f)$
itself and the transported difference above, including
the zeroth order. A frozen normalization on an individual
moment would not justify a rotation.

Under $a\mapsto a-d\lambda$ each numerator is invariant
when its low arguments are rotated in their cell frames.
Indeed undo those frames and apply \eqref{eq:whiteward}
and the change of variables proved there before restoring
the failures. If a monomial of the
exterior signs has signed multiplicities $q_i$ by cell,
its coefficient at the changed connection and rotated
star arguments therefore picks up precisely
$\exp(-\ii\sum_i q_i\lambda(c_i))$ by coefficient
extraction before saturation. Its product with the
monomial is invariant. Saturation and setting an argument
to zero commute with rotation. The constrained Gaussian
rotates at each cross power by the argument in
Lemma~\ref{lem:alignedmarks}, also on independent
copies in the exclusion expansion. The real radial
variables and geometric tests remain fixed.
No restriction is imposed by
an auxiliary comparison of the energies, which is
used only to bound the absolute values at zero.
This gives the transformation in \eqref{eq:groupcov}
on the original supports before integration, with
the simultaneous rotation of the constrained variables.
We justify its integrated form below. It uses the
sum of the product-rule terms of each group.
It does not assert invariance of each placement of
a derivative separately. Mark positions used only
to estimate a kernel do not enlarge its low exclusion
set. Every direction actually read stays in it.
For a physical pair the same argument at common
rotation gives its charge, with the opposite rotation
on the source.

\needspace{7\baselineskip}
\subsubsection{Estimates for the differentiated factors}

A derivative on a path of a transported regular
monomial with $k$ arguments costs, for the two
positions summed, at most
$C_T(1+k)^2(1+\operatorname{\sysr{diam}})^2$.
The positions themselves lie within this diameter
up to a fixed factor and a fixed additive constant.
Thus the third moment in \eqref{eq:tworow} here
needs the fifth moment on the original tuples.
For the ordinary good logarithm repeat the
first paragraph of the proof of
Proposition~\ref{prop:unmarked} with
$(\sum_{j=1}^r l_j)^5\le r^4\sum_j l_j^5$.
The sixth-moment bounds on the same kernels,
filters and high columns give the fifth moment
on any chosen factor. The polynomial in the
total number of slots and vertices uses part of
the spare degree and order weights. Long quadratic
and quartic tuples use their sixth moments directly.
In the restored failure terms spend a fraction
of the weak rate of Proposition~\ref{prop:restore}.
These estimates are needed at fixed $T$ at the
distinguished occurrences only. They hold before
discarding any of the original external sites.
The actual differentiated electronic kernels use
Proposition~\ref{prop:marked}. Hence the difference
of exponents has a finite marked row. In its
exponential through degree two there is only one
mixed interaction or a product of two first-order
ones. A sole third-moment bound on an arbitrary
unmarked kernel would not suffice for this argument.

\paragraph{Summing the pieces of a marked electronic object.}

We give more detail because assigning a small radius
to a letter alone would not prove the factor
$H_1^{t_Y}$. For the true connected electronic logarithm
first prescribe the $j=1,2$ mark positions $\mathbf b$.
Write $P'$ for its stars, $b_*=\sum_{P'} |B_a|$ and
$k=|\gamma|$ for the exterior degree. At a fixed hole
argument, before the final reduction of the radius in
Proposition~\ref{prop:marked}, its proof gives
\begin{align}
 \sum_\gamma R_+^k\,
    \e^{\tau(P',\gamma,\mathbf b)/Q_T}
   |c_{P',\gamma;\mathbf b}(\psi+\Delta)|
  &\le C_T^j
   \exp\biggl((1-2s)\sum_{a\in P'}D_{a,0}^2+F^C b_*\biggr).
                     \label{eq:markedstar}
\end{align}
The sum includes the connected contributions and
the weight joins the marks. One can take $C_T\le Q_T$
after enlargement and replace the shifted modulus by
$\mathfrak H_{8R_{\mathrm{inc}}} c_{P',\gamma;\mathbf b}(\psi)$.
Indeed retain the joint weight of
Proposition~\ref{prop:marked} through the overlap sum
and use doubled traversal at repeated failure centres.
The factors $\rho_{\mathrm{el}}^{-1}$ have already been paid on the
$j$ prescribed letters. For $P'=\varnothing$ this gives
$Q_T^j$ without spending any star gain.

\paragraph{Taking the angular supremum before summing positions.}

Let $P'\ne\varnothing$. A pointwise sum at the given
directions would be too weak. For example, consider the $N$ functions
\[
 f_j(\theta)=\biggl|N^{-1}\sum_{l=0}^{N-1}\exp(\ii l(\theta-2\pi j/N))
\biggr|^2,\qquad 0\le j<N .
\]
By orthogonality their sum is one for every $\theta$. Each
attains one at $2\pi j/N$, so their suprema sum to $N$.

Assign $I$ of the letters to the coefficient at fixed input
and the rest in nonempty blocks $J_1,\ldots,J_q$ to its
hole arguments. Use elementary coordinates $y$ consisting
of a fine site and a sign. For each allocation the chain
rule gives terms
\[
  (\partial_{y_1}\cdots\partial_{y_q}
      c_{P',\gamma;\mathbf b_I})(\Phi)
           \prod_{l=1}^q \partial_{\mathbf b_{J_l}}\Phi_{y_l}.
\]
A block of size two uses the second variation of the same
argument. In addition allow $k$ further ordered
derivatives of the first factor, summed at radius
$R_{\mathrm{inc}}$, with the directions, tests and density
held fixed. Sum over the $q$ selected coordinates too.
For each fixed pair of lengths concatenation is a
bijection even on lists with repetitions. The weight
relative to the full series after the angle strips is
\begin{equation}\label{eq:holeslots}
 \frac{R_{\mathrm{inc}}^k}{k!}\frac{(k+q)!}{(2R_{\mathrm{inc}})^{k+q}}
 =\frac{q!}{(2R_{\mathrm{inc}})^q}\binom{k+q}{q}2^{-k}
 \le \frac{q!}{R_{\mathrm{inc}}^q}.
\end{equation}
Use \eqref{eq:markedstar} inside the common strip
integral of Proposition~\ref{prop:angles}, with the
unmarked bound of Proposition~\ref{prop:starrow} for
$I=\varnothing$. In particular the cost at $q=0$
is at most one, even for an arbitrary number of
undifferentiated objects.

For the other factors use \eqref{eq:changeh} in the
transported frame first. The complementary extension
and bounded shift have zero cell average on the plateau
and are removed exactly by the projected translation.
On a hole in $B_a$ the field is therefore
$E(a')(\one_{K_a}w)+\xi$ in this frame, where $a'$
denotes the connection. Undo the local frame on each sign.
With $K'=\bigcup_{a\in P'}K_a$ this yields numerical
bounds independent of directions and Gaussian values,
\begin{align}
 |\partial_{\mathbf b_J}\Phi_y|
 &\le B_{y;\mathbf b_J}
       (1+\|x_{K'}\|_2+\|\xi_{K'}\|_2),\nonumber\\
 \sup_y\sum_{\mathbf b_J}
   (1+\max_{l\in J}\dist(y,b_l))^3 B_{y;\mathbf b_J}
 &\le C_T,\qquad 1\le |J|\le2 .
 \label{eq:holepaths}
\end{align}
Indeed sum the absolute kernels of
Lemma~\ref{lem:constrainedmarks} over the source cell,
keeping the chain through both differentiated stencils.
The modulus of its input is bounded by $\sqrt u+|x_i|$.
The frame change on the fluctuation has a local path
of length $O(n)$ per derivative. Point evaluation costs
a fixed mesh constant.

Fix the extra diagonal $\epsilon_T$ as in the proof of
\eqref{eq:fixedjet}, with room for fixed multiplicities.
Use half of it in the two Gaussian comparisons on the
occupied sets, including all of $D$ in their common
forms. Denote the resulting $A_a^*$ of
Lemma~\ref{lem:starproduct} by $A_a^{(0)}$ and use this
choice also in $j(P',\gamma)$ at order zero. Write
$\dd\mu_{P'}^{(0)}$ for the product in that integral,
including the indicators and radial factors. For one
allocation and $\mathbf y=(y_1,\ldots,y_q)$ set
\[
 j_{\mathbf b,\mathbf y}=
 \sup_n\int
 \Bigl|\partial_{\mathbf y}c_{P',\gamma;\mathbf b_I}(\Phi)\Bigr|
 \prod_{l=1}^q|\partial_{\mathbf b_{J_l}}\Phi_{y_l}|\,
 \dd\mu_{P'}^{(0)} .
\]
Let $j_{\mathbf b}(P',\gamma)$ be the sum over allocations
and coordinates with their chain rule multiplicities.
The product inside the integral uses the actual directions.
In particular $j_{\varnothing}=j$. Then, with
$g_*=c_m s R_{\mathrm{el}}^2/(1+\ell_T)$ for a reduced $c_m$,
\begin{align}
 \sum_{\mathbf b,\gamma} R_+^{|\gamma|}
   \e^{\tau(P',\gamma)/Q_T'}
   (1+\operatorname{\sysr{diam}}(S(P',\gamma)\cup\mathbf b))^3
   j_{\mathbf b}(P',\gamma)
 &\le C_T\e^{-g_* b_*} .
 \label{eq:holeposition}
\end{align}
To estimate this row let $N_{P'}=\|x_{K'}\|_2^2+
\|\xi_{K'}\|_2^2$ in the original real coordinates.
In $j^*_{\mathbf b_I,\mathbf y}$ replace just the product
of directions in $j_{\mathbf b,\mathbf y}$ by
$\exp(\epsilon_T N_{P'}/2)$. By \eqref{eq:holepaths},
\begin{equation}\label{eq:corevectors}
 j_{\mathbf b,\mathbf y}
 \le C_q\epsilon_T^{-q/2}
 \biggl(\prod_{l=1}^q B_{y_l;\mathbf b_{J_l}}\biggr)
 j^*_{\mathbf b_I,\mathbf y}.
\end{equation}
Indeed maximize $(1+\sqrt{2t})^q\e^{-t/2}$ at
$t\ge0$ after scaling by $0<\epsilon_T\le1$.
Here $C_0=1$. The sum of the $N_{P'}$ over disjoint
blocks is independent of the partition. In the core
references the added form has relative norm at most
$C_T\epsilon_T$ and trace at most
$C_T n^2\epsilon_T$ per cell by the covariance and
dimension bounds before \eqref{eq:fixedjet}. Since
$|K'|\le C R_0^2 b_*$ this leaves the bounds of
Proposition~\ref{prop:onecore} in force. Only blocks
carrying a letter can cost an extra constant.

Now at fixed $\mathbf b_I$ keep the indicator
$l\le\tau(P',\gamma,\mathbf b_I)<l+1$ inside the
coefficient sum in Proposition~\ref{prop:angles}.
Use \eqref{eq:holeslots} there after
\eqref{eq:corevectors}, with the numerical direction
bounds outside the supremum. Spend a fraction
of the tree rate to erase the
marked points by doubled traversal, leaving the rate
$1/Q_T'$ for the remaining sites. Spend a second fraction
on $\exp(-l/(C Q_T))$. From a fixed failed cell every
retained point and each position in $\mathbf b_I$ is within
$C R_0(1+b_*)+(l+1)^4$, including the collar enlargement.
The two disks for these positions and the diameter cubed
cost at most $C_T(1+R_0 b_*+(l+1)^4)^7$. For the other
positions add their distances from the $y_l$ and use
\eqref{eq:holepaths}. Summing $l$ leaves a polynomial
in $b_*$, absorbed by reducing the gain once.
All mesh costs occur a bounded number
of times per differentiated object. This proves
\eqref{eq:holeposition} in the order required by
\eqref{eq:tworow}.

\paragraph{Flat variations of a hole argument.}

Here one can dispense with the inverse diagonal cost
in \eqref{eq:corevectors} and keep the distance travelled
by each differentiated argument. Fix a lift of the site
$y$ in cell $i$ of $B_a$. Repeat the actual cells and
their profiles on the plane. For each lifted cell $z$
choose a path from $y$ to its centre of length at most
$C n H_z$, $H_z=1+|z-i|_1$. Denote its signed traversal
numbers after projection by $p_b(y,z)$. At $z=i$ use
the reverse frame path. On real flat connections,
in the original coordinate of charge $+1$ (the one
transforming by $\e^{\ii\lambda(y)}$),
\begin{equation}\label{eq:holecover}
 \Phi_y(a')=\e^{\ii p(y,i)\cdot a'}\xi_y+
 \sum_{z:\,\bar z\in K_a}
 E_{\alpha,\infty}(y,z)\e^{\ii p(y,z)\cdot a'} w_{\bar z}.
\end{equation}
The other sign uses conjugate phases and data. Indeed
the rotation in the proof of \eqref{eq:windchord} gives
the centre phase of each lifted mean. Undoing the cell
frame subtracts the site phase. The fluctuation is fixed
in the frame. In particular a lift one period farther
can change the derivative even at a coincident endpoint.

To see absolute convergence uniformly in the mesh,
apply \eqref{eq:shiftlap} to the column on the plane.
One can truncate the smoothed distance at height $N$
with bounded first and second differences, use the same
weighted energy argument and let $N$ increase. In the
last Fourier estimate replace the sum by the integral
of $C(1+|p|^2)^{-2}$ over the plane. Thus the entry
is bounded by $C\e^{-c H_z}$ even for $\alpha=0$.
This also justifies the character extension on unequal
cells, since only the uniform bump and gap estimates
are used.

Keep an image index $z$ on a differentiated term,
with $z=i$ also for the separate fluctuation term.
For $j=|J|=1,2$ its derivative at zero has multiplier
$\ii^j\prod_{r\in J}p_{b_r}(y,z)$ for charge $+1$.
Hence the absolute multiplier sums to
$(\sum_b|p_b|)^j$, including $p_b^2$ at a repeated bond.
Writing $L_J=\max_{r\in J}\dist(i,b_r)$ in cells on
the torus, the derivative is bounded by a numerical
array $B^{\mathrm{fl}}_{y,z;\mathbf b_J}$ times
$1+\|x_{K'}\|_2+|\xi_y|$, with
\begin{equation}\label{eq:holeflight}
 \sup_y\sum_{z,\mathbf b_J}
  \e^{c_1 jH_z}(1+L_J)^6 B^{\mathrm{fl}}_{y,z;\mathbf b_J}
       \le C_m n^j .
\end{equation}
Indeed $L_J\le C H_z$ on contributing paths. Take the
array to be the absolute multiplier times the absolute
column and $1+\sqrt u$, or just the absolute multiplier
for the fluctuation. Choose $c_1>0$ small independently
of the mesh, regulator and side. These arrays only
represent restrictions to flat directions.

Fix $\mathbf b_I$ and let $j'=\sum_l |J_l|$. In the
integral defining $j_{\mathbf b,\mathbf y}$ use the
indicated image terms on the $q$ arguments, writing
$j^{\mathrm{fl}}_{\mathbf b,\mathbf y,\mathbf z}$ for the result.
Put $H=\sum_l |J_l|H_{z_l}$ and
$\tau_I=\tau(P',\gamma,\mathbf b_I)$. For $t\ge0$,
\begin{align}
 &\sum_{\gamma:\,\tau_I\ge t}
  R_+^{|\gamma|}\e^{\tau_I/(2Q_T)}
  \sum_{\mathbf y,\mathbf z,\mathbf b_{I^c}}
    \e^{c_1 H}\prod_l(1+L_{J_l})^6\,
               j^{\mathrm{fl}}_{\mathbf b,\mathbf y,\mathbf z}
       \nonumber\\
 &\qquad\le C_T^{|I|} C_m^{j'} n^{j'}q!
  \biggl(\frac{C_m}{R_{\mathrm{inc}}}
           \sqrt{\frac{1+\ell_T}{s}}\biggr)^q
         \e^{-g_* b_*-t/(2Q_T)} .
 \label{eq:holeflatrow}
\end{align}
One may include the additional series in \eqref{eq:holeslots}.
The exponential rate on images does not extend to letters
in $I$.

Indeed retain the factors $1+\|x_{K'}\|_2+|\xi_y|$
through the angle disks. They are unchanged at the new
real parts. There the relaxed large test still gives a
maximum exceeding $2F$ on each failed cell. At that
maximum the correcting displacement for
$\widetilde D_a$ has modulus at least half the maximum.
By the cell estimate of Lemma~\ref{lem:hole} and
\eqref{eq:holecover} at zero, with
$D^2=\sum_a\widetilde D_a^2$ at these real parts,
\[
 |\xi_y|\le C_m(1+\|x_{K'}\|_2+\sqrt{1+\ell_T}\,D).
\]
For $q\le2$ scalar maximization pays the product by
$(C_m\sqrt{(1+\ell_T)/s})^q$ times
$\exp(\epsilon_m s\|x_{K'}\|_2^2+sD^2/4)$.
The distance coefficient in Proposition~\ref{prop:angles}
is now at most $1-5s/4$. The new radial tilt has relative
norm at most $C_m\epsilon_m s$ and trace at most
$C_m\epsilon_m s|K'|$ by the lower bound on
$\mathcal T_2$. Choose $\epsilon_m$ so that the squared
Lipschitz bound in that proof is at most $1+s/8$
including all previous errors. The determinant and
minimum estimates there still apply by coercivity.
Use $1+s/8$ also in separating the positive fluctuation
from the mean. Since $(1-s)(1+s/8)^2\le1-s/2$, the
exponential moment with coefficient $1-s$ leaves the
same type of scalar cost and $sD^2/4$ of gain.
Now sum \eqref{eq:holeflight} for each ordered coordinate
list before using \eqref{eq:holeslots} and
\eqref{eq:markedstar} under the common integral.
Reserving half the tree rate proves \eqref{eq:holeflatrow}
with reduced $g_*$. No tilt on all fine coordinates
was added for these directions.

The shape sum now follows from Proposition~\ref{prop:starrow}.
With no stars and a prescribed exterior occurrence, start
the two disks at that occurrence and use \eqref{eq:markedstar}
directly. If the exterior list too is empty, root at the
first mark as after \eqref{eq:markpositions}. For derivatives of regular
arguments use two successively smaller radii between
$R_+$ and $R_+/2$, retaining the original sites.

An electronic block with $b_*$ failed cells and $k$
regular arguments meets at most $b_*+k$ local pieces
before attachments. Each star already has a connected
collar. External positions retained only for the
moment create no new pieces. At fixed $D_x,H_1$ take
$T$ so small that
\[
  (\e^{D_x}H_1)^{b_*+k}\le T^{-(b_*+k)/1536}.
\]
This covers both the input cost in \eqref{eq:beforeradii}
and the output piece weight. For the slots use
$(C_m R_{\mathrm{el}}/R_+)^k=(C_m T^{1/384})^k$,
leaving room for a fixed exponential in the degree.
For the failed cells use a fraction of the gain
$\exp(-c_m s R_{\mathrm{el}}^2 b_* /(1+\ell_T))$.
The same count for transported regular monomials uses
the enlarged radius or their fixed degree. Unmarked
electronic objects still carry the incidence
powers of \eqref{eq:angularrow}. On a final
disconnected support, every local piece is
incident on such an original edge or on a marked
one. Merging and filling local paths cannot
increase this count. If the result has only one
piece charge $H_1$ once at the end. In particular
there is no $H_1$ per ordinary site.

\paragraph{Differentiating local reads and comparisons.}

Differentiate \eqref{eq:switchread} before the absolute
estimates. Each of the $k$ chosen shift derivatives
keeps its marked leaves when differentiated in the
connection. Its new links are those of
Lemma~\ref{lem:constrainedmarks}. The base argument
$u_i$ of the differential requires a separate estimate.
For example, with the $k$ directions held fixed, the
two derivatives of $F(u_i)$, $F=D^k f_i$ for the
local function $f_i$, give
\[
 DF(u_i)[u_{i,12}]+D^2F(u_i)[u_{i,1},u_{i,2}] .
\]
Here subscripts after the comma are bond labels.
These directions need not have distinct sources.

For one or two such labels $\mathbf b$ set
$R_i(\mathbf b)=\max_{b\in\mathbf b}\dist(b,i^+)$.
For the deterministic partial mean at $I_i$ we have
numerical bounds independent of angles and switches,
with some $\zeta>0$,
\begin{align}
 \|\partial_{\mathbf b}u_i\|_{i,+}
 &\le A_i(\mathbf b)+
             \sum_{j\in I_i}A_{ij}(\mathbf b)|x_j|,
                                                   \nonumber\\
 \sum_{\mathbf b}\e^{\zeta R_i(\mathbf b)}
    \biggl(A_i(\mathbf b)+\sum_j
      \e^{\zeta\dist(i,j)}A_{ij}(\mathbf b)\biggr)
 &\le C_T .\label{eq:switchjets}
\end{align}
Use the absolute differentiated linear columns for
$A_{ij}$, including the projected collar translation.
Sum their constant parts in $A_i$ and add all bounded
trees with the prescribed derivatives. Dropping the
restriction to $I_i$ in this last majorant costs only
the full bounded tree sum. In the exact term all
nonzero input leaves still lie in $I_i$. Each distance
in the exponent costs at most the total length of
the corresponding tree with its derivative chains,
up to a fixed stencil enlargement. Reserve twice
$\zeta$ in Lemma~\ref{lem:constrainedmarks}. A frame
derivative on the fluctuation itself is local and
costs $C_T$ times its mesh norm on the stencil.

We now sum the whole list at a target. First set
aside the derivatives of the explicit coefficients
and transport paths, with their own positions and
the moments proved above. Let $D$ label the remaining
derivatives at $i$, acting on the base, the selected
vectors or the local frame. Write $c_{i,D}$ for the
numerical bound in \eqref{eq:switchcost} at that
target, with these derivatives taken before bounding.
Keep the same stability exponential and slot radii,
allowing loss of the small short-centre prefactor at
a differentiated centre. For $r$ local slots,
$1\le |D|\le2$, and the same $\nu,\sigma$ as there,
\begin{equation}\label{eq:markedread}
 \sum_{\mathcal T_i,\mathbf b_D}
 c_{i,D}(\mathcal T_i,\mathbf b_D)
 \e^{aL'_i+\zeta R_i(\mathbf b_D)}T^{-\sigma k_i}
 \le C_T C^r
\end{equation}
with reduced positive rates and $C$ independent of $T$.

Indeed, keep the old endpoints of a differentiated
link. Its replacement chain has length at least
their distance, up to fixed stencil errors. Each
new bond is within the length of this chain plus
$C(1+L'_i)$ of the target stencil. Spend a fraction
of the chain rate on the old distance and a second
fraction on the new distance, using also spare decay
on the other links back to the target. For the base
use \eqref{eq:switchjets}. Maxima for disjoint label
sets are bounded by the sum of their maxima. Thus
all sums are absolute after the angular supremum.
The at most two extra field powers use the polynomial
estimate after Lemma~\ref{lem:constrainedmarks},
even at a repeated source. Neither the original
distinct marked inputs nor the two distance counts
in \eqref{eq:switchcost} have changed.

For $k=k_i>0$ the slot choices cost at most
$(1+r)^{k+2}\le\e^{1+r}(k+2)!$. The placements on
the base and vectors cost $C(1+k)^2$, with the link
choices paid by the vertex reserve. Together with
the differential bound these fit in
$(C(k+2))^{C(k+2)}$ after extracting $C^r$ and the
two extra powers of $P$. The first distance count
absorbs this growth and leaves the same geometric
sum. For $k=0$ use just the first two differential
bounds and $(1+r)^2$. This includes a marked empty
list. No step divides by an unmarked value.

Assign this entire list by the fixed order of
\eqref{eq:readpath} to one incident object, even
when two different slots were hit. Every incident
object retains the common target. Its own explicit
derivatives stay with it. For an upper bound allow
independent lists at the incidences, including the
empty unmarked choice of weight one, and partition
the derivative labels before identifying positions.
Every original placement then occurs, including
two labels at the same bond. Only the distinguished
lists cost $C_T$. Choose the support rate in
\eqref{eq:readpath} for the reduced $a$. The extra
distance in \eqref{eq:markedread} pays the cubic
moment from the stencil to the marks. Numerical
chains add no integration variables or exclusions.
The switches commute with frame rotations, so
\eqref{eq:groupcov} still applies to the signed sum.

A phase on a transported short
tuple costs at most two path lengths as above.
The absolute short powers still use the real
zero-connection estimate for the exponential.
If the derivatives remove the two difference
gains in its exponent, the original bounded
saturated factors and the anchored tuple sum
give $C_T$ for the one or two distinguished
terms. No such loss is taken on untouched terms.
Real cutoff derivatives have support on the same
enlarged transition at the argument being used.
In particular a differentiated occurrence at a
hole uses that actual field after the plateau
cancellation. None of the auxiliary distances
in the bounds is differentiated.

\paragraph{Two derivatives in the exceptional integral.}

Use \eqref{eq:tailmarked} first for the expanded
exponentials. We estimate the local terms left over
on the same occupied sets $P,X$ as in \eqref{eq:fixedjet}.
Write
\[
  W=1+\|x_X\|_2+\|\xi_P\|_2 .
\]
In each separate Gaussian copy use its own $P,X,W$.
For a retained kinetic, mass or Wick exponent $B_i$
including its sign, and one or two bond derivatives,
we claim
\begin{align}
 |\partial_{\mathbf b}B_i|
   &\le A_i(\mathbf b) W^4,\qquad
 \sum_{\mathbf b}(1+\max_{b\in\mathbf b}\dist(i,b))^3
               A_i(\mathbf b)\le C_T .
 \label{eq:localjet}
\end{align}
The majorants are numerical, uniform in the directions
and on the permitted shift circles. Indeed each linear
mean uses $|w_j|\le\sqrt u+|x_j|$. Take out $C_m W$
and sum the remaining column entries, using the
chains of \eqref{eq:switchjets} when differentiated.
For a bounded tree drop the restriction to retained
leaves in the majorant. A fluctuation or a derivative
of its frame costs one power of $W$ by the local
mesh bound. Thus every field costs at most one power,
also on fixed stencils. The independent arguments
on the shift circles are held fixed in this frame.
The Wick subtraction is fixed, the energy is quadratic
and even the linear coupling in \eqref{eq:actualL}
has total degree at most four. Multiplication of
the numerical rows pays the joint maximum weight.
This proves \eqref{eq:localjet}.

On a single exponential the two insertions are
$B_{i,1}$ and $B_{i,12}+B_{i,1}B_{i,2}$ multiplying
the original exponential. Consequently one or two
differentiated exponentials cost at most $C_T W^8$
after the position sums. For an order $k$ Taylor term
apply Cauchy's formula and polarization to the
differentiated integrand. On the smaller shift balls
the untouched modulus uses Lemma~\ref{lem:localwick}
or the collar estimate at the same real completion.
Derivatives on the inserted vectors use the changed
column rows or tree links, retaining their distance
gain as proved below for the distant excess. There
are at most $C(1+k)^2$ placements, absorbed by the
spare geometric decay. This includes differentiation
of the retained real shift at $k=0$. No estimate
relative to a Taylor coefficient is used.

For protected real tests, let $p_i$ denote the regular
cutoff on $\Phi^a$ in $N'_a$. Through order two the
support indicators for $1-p_i$ on a hole and for $p_i$
on a regular cell can be taken to be
\[
 \one_{\{\max_{C_i}|\Phi^a|\ge cR_{\mathrm{el}}\}},
 \qquad
 \one_{\{\max_{C_i}|\Phi^a|\le CR_{\mathrm{el}}\}},
\]
respectively. This follows from the flat regions of
the cutoff and comparability of the normalized cell
norm with the maximum. Use the absolute differential
bounds preceding \eqref{eq:switchread} and
\eqref{eq:holepaths}, valid on this whole plateau.
There are at most two further powers of $W$.
Thus the real tests still imply $\mathcal D_a$ of
Proposition~\ref{prop:onecore}, with its original
choice of threshold constants. Take the relaxation
in Proposition~\ref{prop:angles} only afterwards.
No division by a cutoff occurs. Off the protected
region use \eqref{eq:manythreshold} and \eqref{eq:markedread}.

For an ordinary occurrence of $\exp(-U_i(f_b))-1$
use the expansion of Proposition~\ref{prop:ordinarylog}.
At fixed $f_b,\xi$ in the cell frame there is no
explicit connection in this polynomial exponent.
Differentiating its input distinguishes at most
two tree links with the same spare degree and
vertex weights. The local coefficient still has
its $\epsilon_d$ bound. All density changes, including
contacts between different sites, use \eqref{eq:fixedjet}
in their own Gaussian copy.

Fix an allocation before summing positions. Put
$N=\|x_X\|_2^2+\|\xi_P\|_2^2$. Apart from directions
on hole arguments of electronic coefficients, the
polynomial degree is at most four for the density,
eight for the local exponentials together, two for
protected tests and two for the other read directions.
Since $W\le1+\sqrt{2N}$,
\begin{equation}\label{eq:outerpowers}
 W^{16}\le C\epsilon_T^{-8}\e^{\epsilon_T N/2}
\end{equation}
by the same maximization as in \eqref{eq:corevectors}.
Use this half of the diagonal once for the entire
numerator in addition to the tilts of \eqref{eq:tailordered}.
On $D$ it gives precisely the convention $A_a^{(0)}$.
On the exterior use the reserved trace and moment bounds
before \eqref{eq:fixedjet}. With $\sum q\le2$ over
the blocks, the two polynomial estimates together
cost at most $C\epsilon_T^{-9}$ per affected integral.
The choice of at most two targets costs a polynomial
in the actual support sizes or the tree sizes for
logarithms.

\paragraph{A distant excess after differentiation.}

Consider $\chi_i=0$ outside the added collar. In the
fixed cell frame put $f=f_b(a)$ and
$Y_j=E(a)(\one_j(v-b))$, $Y=\sum_jY_j$. In
\eqref{eq:actualL} denote the second argument of $L_i$
by $[f]$ to indicate the field in its linear term.
Before changing the fluctuation density set
\[
 D_i(a;f,Y)=
 \exp\big\{-u[\mathfrak E_i^a(f+Y)-\mathfrak E_i^a(f)]
            +2\lambda_4u d_u^2 P_i(f)\big\}\,
            L_i(f+Y,[f]).
\]
After extracting $\exp(-u e_i(a;b))$ the difference
from the ordinary factor is exactly
\begin{equation}\label{eq:excessdifference}
 D_i(a;f_b(a),Y)-D_i(a;f_b(a),0).
\end{equation}
Indeed the second term is $\exp[-U_i(f_b(a))]$.
Its argument moves in both terms. Consequently a
derivative on the bounded field or on the kinetic
stencil alone cannot leave a term without an excess
column, even for two letters on that same stencil.

Let $d_i(\mathbf b)$ be one plus the largest cell
distance of the marked bonds from $i$, equal to one
for the empty list. Keep the classes and ball tests
fixed, including inputs whose column vanishes at zero.
By \eqref{eq:shiftlap} and Lemma~\ref{lem:constrainedmarks},
for $r=0,1,2$ and a source ball missing the stencil,
\[
 \sum_{|\mathbf b|=r}d_i(\mathbf b)^3
      \|\partial_{\mathbf b}Y_j\|_{i,+}
 \le C_r u^{-k_0}\e^{-2\sigma\dist(i,j)} .
\]
Indeed the chain from $j$ to $i$ pays the position sums
and their moment at a reduced fixed rate. Before the
ball test this leaves $C_r(1+|x_j|)\e^{-c\dist(i,j)}$.
Use the ball rule of Section~\ref{loc:10.6} for this reduced $c$,
then choose $\sigma$ small. The collar correction uses
the same tests on its source columns. Here and below
$C_0$ is uniform at fixed $d_u$, while $C_1,C_2$ may
depend on the fixed physical parameters and mesh.

In the ordered expansion of \eqref{eq:excessdifference}
write $\mathcal T$ for a term with $k$ columns and
the bounded input trees, $l(\mathcal T)$ for their
total length including degrees, and $D_{i,\mathcal T}$
for its local factor. For a prescribed source $j$,
\begin{align}
 &\sum_{\mathcal T:\, k\ {\mathrm{columns}},\,j\ {\mathrm{used}}}
 \sum_{|\mathbf b|=r}d_i(\mathbf b)^3
 \e^{\sigma l(\mathcal T)}
 \|\partial_{\mathbf b}D_{i,\mathcal T}\|_{p_0}
 \nonumber\\
 &\hspace{25mm}\le C'_r(1+k)^3(Cu^{2-k_0})^k
              \e^{-\sigma\dist(i,j)},\qquad k\ge1 .
 \label{eq:excessmarked}
\end{align}
To see this use separate complex radii $R_f$ and
$c_* u^{-2}$ for $f,Y$ in the stronger local norm.
The kinetic and deterministic potential differences
cost $C_{R_f}u\|Y\|_{i,+}$ and the new linear coefficient
costs $C_{R_f}\sqrt u\|Y\|_{i,+}$.
Apply the first bound of Lemma~\ref{lem:localwick} at
$f+Y$ and the Gaussian exponential bound for the linear
term by H\"older. Explicit connection derivatives at
fixed fields hit only the kinetic difference, with
finite stencil sums. Cauchy's formula and polarization
at degrees $l,k$ now cost $(\e/R_f)^l(Cu^2)^k$.
Choose $R_f$ larger than $\e$ times the bounded tree
row with spare length weight, taking $d_u$ small for
this fixed radius. At most two differentiated links
in these trees use the marked chain estimates. Their
choices and detours use the spare degree and length.
Choose one of $k$ occurrences of $j$, retain its
exponential and sum the other columns. The at most
$C(1+k)^2$ placements of the two marks give the
displayed polynomial, including repeated sources.
Only the prefactor can carry a fixed-temperature loss.

\needspace{7\baselineskip}
\subsubsection{Summation over placements at fixed powers}

Three products use the same counting rule. At fixed
sets write $v$ for a counting variable and $q_r$ for
the positive cost of order $r$ per possible anchor,
including the ordered position sum. For $h$ anchors
a coefficientwise majorant through degree two is
\begin{equation}\label{eq:anchorproduct}
  \exp(hq_0)\bigl[1+hq_1v+
       (hq_2+h^2q_1^2)v^2/2\bigr].
\end{equation}
Indeed give each occurrence weight $v^r/r!$.
An exponential uses the exponential of its positive
coefficient bounds. A target that occurs at most
once with total positive series $P_i$ uses
$1+P_i\preceq\exp P_i$ coefficientwise. Sum $P_i$
over targets and then by anchor in the exponent.
The product rule supplies the factorials also on
repeated bond positions. Here are the three choices.

\begin{enumerate}
\item For \eqref{eq:excessdifference} take the possible
sources in $A\cup D_{\mathrm{exc}}$, since $v_j-b_j$ in
the field notation vanishes elsewhere on the ordinary
domain. Assign each occupied target to the first
excess source as in Proposition~\ref{prop:unmarked}.
For the estimate sum all terms using that source.
At fixed paths first bound each bounded leaf by
$3/2$. For each excess column on an admissible class
use $(1+|x_j|)\e^{-c\dist(i,j)/2}\le C u^{-k_0}$
outside its ball, choosing the ball for this rate.
This gives a common numerical bound on each ordered
list, zero actual contribution on inadmissible lists.
No sum over classes at the other endpoints enters.
A bound on the sum for each class separately would
not suffice for this interchange.

For an initial support $X$ with $h$ eligible sources
let $X'$ include the assigned targets and paths.
Write $b(v)$ for the product of their numerical
weights before charging for the added lengths, with
the fixed cost per occupied fluctuation cell included.
With $t(X)$ the number of pieces and $Q(v)=
q_0+q_1v+q_2v^2/2$, the rooted bound through order two is
\[
 \sum_{\mathrm{assignments}} b(v)\one_{\{z\in X'\}}
       \e^{8\kappa|X'|+D_x t(X')}
 \preceq
 \e^{8\kappa|X|+D_x t(X)+hQ(v)}
           \sum_{y\in X}\e^{-c'\dist(y,z)} .
\]
Indeed $t(X')\le t(X)$. Apply \eqref{eq:readpath}
to each assignment first, using half the length
rate in \eqref{eq:excessmarked} and small $\kappa$.
Summing the remaining exponential over $i$ and
the series in $k$ gives $q_r=C''_r u^{2-k_0}$ for
$Cu^{2-k_0}<1/2$. Now apply \eqref{eq:anchorproduct}
on the sources of $X$. In Lemma~\ref{lem:attach}
keep the enlarged parent fixed when using this
bound on each child. Pay the descendants from the
parent's spare size weight before summing its own
assignments. Only the numerical sum relaxes the
target exclusions.

\item For division, $\Delta_\tau$ vanishes through
both orders if $T_\tau^+$ misses $S$. Use the cells
of $S$ and $q_r=C_r\epsilon_d$. Indeed with reduced
rates \eqref{eq:alignedrow} gives
\[
 \sum_\tau\sum_{|\mathbf b|=r}
 \e^{c_1 l_\tau+c_2 r_\tau(\mathbf b)}
 \sup|\partial_{\mathbf b}\Delta_\tau(0)|
 \le C_r\epsilon_d |S|,\qquad 0\le r\le2 .
\]
There are only a bounded number of possible meeting
cells per original root within $R_\xi$. The exponent
contains a cluster meeting several groups once.

\item For the restored logarithm meeting $E_*$
use its cells and the same $q_r$ with enlarged
constants. Apply \eqref{eq:alignedrow} to both the
tree on $b^0$ and its aligned transport $A_\tau$.
The detour from the enlarged union is at most that
from the individual tree. No factor $1-\chi$ is
available on these terms.
\end{enumerate}
Only $q_1,q_2$ allow fixed-temperature losses.
The exponential in \eqref{eq:anchorproduct} is
charged before summing the initial objects, and
the polynomial in $h$ fits the spare size weights.
Lengths and detours add over the original lists,
so their total has an exponential tail at fixed $h$.

\paragraph{The ordinary cover with two distinguished factors.}

For a fixed union $Y_0$ of short supports, prescribe
the list $\mathcal D'$ of distinct differentiated
factors, of size at most two. At a distinguished
support $Z$ use the bound
\[
  \e^{|V_Z|}|V_{Z,1}|
  \quad\text{or}\quad
  \e^{|V_Z|}(|V_{Z,12}|+|V_{Z,1}V_{Z,2}|).
\]
Here the extra subscripts denote derivatives at
zero. Their position rows on the ordinary tests
cost $C_T$ with the reduced tree weight by
\eqref{eq:alignedrow}, the bounded radii and
the local estimates above. For example in the
deterministic terms each bond is on a chord path,
on a kinetic stencil or on a chain to a specified
tree link. The actual tree length and its vertex
weight pay all choices of the two links. A bound
proportional to $|V_Z|$ on a distinguished support
would fail already for $V_Z(a)=a_b$.

Complete $\mathcal D'$ by an inclusion-minimal
subfamily of the remaining supports covering
$Y_0$ together with $\mathcal D'$. Each member
of that subfamily has a private site outside
\emph{all} the other selected supports, including
$\mathcal D'$. Apply the proof of Lemma~\ref{lem:cover}
to these members. Sum each optional factor inside the
norm using $1+|\e^{-V_Z}-1|\le\e^{|V_Z|}$. The stable
exponential is at most $\exp(\sum_{Z\subseteq Y_0}|V_Z|)$
with each label counted once, including those in
$\mathcal D'$. When the distinguished supports cover
$Y_0$ the minimal completion is empty. In every case
the completed cover determines $Y_0$, so no further
subset count occurs. Its lengths pay the support cost.
For the mixed product on a single support let $a_Z'$
majorize the sum of the first derivatives with their
position weights. Then
\[
 \sum_{Z\ni i}\e^{c l_Z}(a_Z')^2
       \le\biggl(\sum_{Z\ni i}\e^{c l_Z}a_Z'\biggr)^2 .
\]
Use the larger of the two first-order majorants if
necessary. Thus each ordinary member of the completion
keeps its $u^{-1/2}$ gain and each distinguished one
has a finite anchored row. This also accounts for
a derivative acting on an ordinary term that was
mandatory in a transition region.

\paragraph{A common bound for all placements at fixed powers.}

Fix a connected list with its fillings $Y$, both
powers $k,l$ in \eqref{eq:jointpowers}, and an
allocation $\pi$ of the $j=1,2$ ordered letters.
Keep the prescribed unions in the ordinary cover.
Write $P=P_\xi$, $X=S_{\mathrm{rad}}$ and let
$\mathcal L(k,l)$ be the sum of the two distances
with their rates and multiplicities in the bound
following \eqref{eq:jointpowers}. Write
$J^\pi_{k,l;\mathbf b}$ for the indicated contribution
including its original multiplicities. We use the
angular norm of \eqref{eq:fixedjet} on the original
domains. In particular any common angular allowance
is removed only once.

Partition the stars into the blocks $A$ of the
electronic logarithm, with exterior lists $\gamma_A$.
Keep a derivative of a hole argument with its
coefficient, and one on an exterior slot with the
read at that slot. For a block put
\[
 d_A^\pi=\sum_{\mathbf b_A}
  (1+\operatorname{\sysr{diam}}(S(A,\gamma_A)\cup\mathbf b_A))^3
               j_{\mathbf b_A}(A,\gamma_A),
\]
where $\mathbf b_A$ is its assigned sublist.
Use the contribution of the prescribed chain rule
term or its positive majorant in \eqref{eq:holeposition}.
At order zero take $j(A,\gamma_A)$ with the same
common tilt. The enlargement from the original
diameter $L_h$ to that of $S$ then costs at most
$C(1+R_0)^3$ by the collar bound, absorbed by the
star gain. Charge slot radii only to the reads.

For each remaining factor other than the numerator
density let $b_i^\pi$ denote its numerical majorant
with the assigned positions summed. For a regular
electronic incidence include the cubic diameter
weight on the original sites and its positions,
also at order zero. On local factors include instead
the cube of one plus the largest distance of these
positions to the target or occupied set, equal to one
for no positions. Use the actual path lists in
\eqref{eq:tailmarked}, \eqref{eq:markedread} and
\eqref{eq:excessmarked}, with the ordinary unmarked
estimates on untouched factors. For a scalar union
the product denotes the cover bound just proved,
including the sum over its remaining supports.
A logarithm copy in \eqref{eq:markeddivision} has
its own integrated bound \eqref{eq:alignedrow}.

For arbitrary small $\epsilon'>0$ these choices give
\begin{align}
 &\sum_{\mathbf b}(1+\operatorname{\sysr{diam}}(Y\cup\mathbf b))^3
                     \|J^\pi_{k,l;\mathbf b}\|_{\mathrm{ang}}
                                                        \nonumber\\
 &\quad\le C_{T,\epsilon'}(1+|Y|)^7
    \e^{(\epsilon_\xi+2\epsilon')|P|
       +(\epsilon_x+2\epsilon')|X|-\mathcal L(k,l)}
                  \prod_A d_A^\pi\prod_i b_i^\pi .
 \label{eq:jointmark}
\end{align}
Here the constant may depend on all fixed branch
parameters. For no letters use the estimate following
\eqref{eq:jointpowers} without this prefactor.

Indeed fix the positions on both Cauchy circles and
expand the hole contractions in coordinates. Keep each
direction with the coordinate derivative it multiplies.
Use the density array in Lemma~\ref{lem:constrainedmarks}
before its position sum and the numerical arrays for
the other factors. Apply \eqref{eq:outerpowers} once,
reserving exterior trace cost below $\epsilon'$ per
cell in each comparison.

For example, with $b$ on the density and $b'$ on
a hole argument $y$, the modulus of the density
derivative divided by its undifferentiated density,
times the differentiated coefficient, is bounded by
\[
 C_T\widetilde A_b(1+N^2)
 |\partial_y c_{A,\gamma_A}(\Phi)|\,|\partial_{b'}\Phi_y|.
\]
Here $\widetilde A_b$ includes the size polynomial of
\eqref{eq:fixedjet}. At fixed core values the last two
factors are constant in both exterior integrations by
the plateau cancellation preceding \eqref{eq:holepaths},
even for $b=b'$. This also holds for two directions
on the same core. Neither factor uses a cross parameter,
so the inverse radii still give $\e^{-\mathcal L(k,l)}$.

Apply \eqref{eq:common} first on fluctuations and then
on radii with the two exponents of \eqref{eq:jointpowers}.
At fixed angles the remaining integral factors over $A$
with the forms $A_a^{(0)}$ by Lemma~\ref{lem:starproduct},
since each star occurs once. Separate suprema bound it
by the product of the $j_{\mathbf b_A,\mathbf y_A}$.
Summing the coordinates gives at most the product of the
$j_{\mathbf b_A}(A,\gamma_A)$ before the position sums.
Only the subsequent row estimate \eqref{eq:holeposition}
uses \eqref{eq:corevectors}. Thus the high coefficient
enters to power one throughout.

To check the position weight, span each local piece
of $Y$ by unit edges. A simple path through the pieces
and original incidences uses at most $|Y|$ such edges
and crosses each incidence at most once. Include
its assigned positions in its diameter $D_h$.
Other positions reach $Y$ by detours of maximum
length $D_0$, zero if absent. Hence
\[
  1+\operatorname{\sysr{diam}}(Y\cup\mathbf b)
     \le 2(1+|Y|)(1+D_0)\prod_h(1+D_h).
\]
The two detours at the ends account for the factor
two. The cubic detour cost is bounded by the product
of the individual weights, using the exponential in
\eqref{eq:fixedjet} for the numerator density.
Now sum the nonnegative arrays. The sublists have
disjoint labels even when their positions coincide,
so their sums multiply. The density contributes at
most $C_T(1+|P|)^4$ besides the allowed exponential.
Since $P\subseteq Y$, this proves \eqref{eq:jointmark}.
For the final forest estimate keep the individual
moments in reserve until the filled union is fixed.

\needspace{7\baselineskip}
\subsubsection{The connected sum with two prescribed insertions}

Take first a finite catalogue and retain every
support of a possible coefficient, including those
with zero body. For each term of \eqref{eq:signedgas},
the contribution differentiated at an ordered list
$\mathbf b$ is
\[
 m(D,Y)\!
 \sum_{\dot\bigcup_{i\in D}J_i=\{1,\ldots,|\mathbf b|\}}
                  \prod_{i\in D}\partial_{\mathbf b_{J_i}}a_i .
\]
The sets may be empty. Geometry is fixed, even for
two equal bonds. The two assignments to different
factors in opposite orders then give the required
multiplicity two. No bond used only to estimate a
coefficient adds an exclusion. The inverse radii
and the forest coefficients stay unchanged.

Fix one forest in $m(D,Y)$ with absolute weight
$w_{\mathrm{for}}=\prod_t |c(t)|$ after the graph sums
of \eqref{eq:forest}. For each $i\in D$ denote by
$Q_{i,J_i}$ the exponential and the two products in
\eqref{eq:jointmark} with the assigned letters, using
the unmarked estimate and its incidence moments when
$J_i$ is empty. The position sum with angular norm
and cubic moment for this allocation is bounded by
\begin{equation}\label{eq:forestposition}
 C_{T,\epsilon'}(1+|Y|)^{11}w_{\mathrm{for}}
                      \prod_{i\in D}Q_{i,J_i}.
\end{equation}
Indeed each tree is connected on adding its incidence
edges and the filled trees have connected intersection
graph. New exclusion paths lie within the final local
pieces. Apply the diameter inequality in the proof of
\eqref{eq:jointmark} once on $Y$, retaining the original
incidences even on unmarked factors of the path.
Using that inequality first on each marked group and
again on $Y$ could require a sixth moment. The angular
allowances add by disjointness before filling. The
power eleven pays three for the final diameter and
four for each of at most two numerator densities.

For each type of initial or auxiliary object use
the positive row with weights $\varrho_T^j/j!$ on
the sums over ordered positions, $0\le j\le2$.
The product of two such polynomials through degree
two is exactly the allocation bound above, since
$\binom ji/j!=1/(i!(j-i)!)$. This also applies
before the forest expansion. Use the individual
weights in \eqref{eq:jointmark} at this stage.
Reserve its common size polynomial for the output.
For each independent logarithm the polynomial from
its own density has already been paid in its
tree length and multiplicity in \eqref{eq:alignedrow}.

Let $D_1,D_2$ bound the positive-order row coefficients
of the three classes entering \eqref{eq:beforeradii}
before attachment. They are finite at fixed $T$
by the preceding estimates. The numerator density
is kept outside these rows. Choose the losses
$2\epsilon'$ inside the strict per-cell reserves
of the two Gaussian passes. Choose $\varrho_T\le1$
independently of $\rho_{\mathrm{el}}$ so that the row increase
$\varrho_T(D_1+D_2)$ fits the remaining slack in
Lemma~\ref{lem:attach}. Every first group still
meets an initial object, since each retained ordinary
component has a path to an insertion and each division
factor disjoint from the occupied list vanishes
through both orders by \eqref{eq:markeddivision}. Thus the class multiplier
argument giving \eqref{eq:beforeradii} applies with
$b_i$ replaced by $b_i+\varrho_T(D_1+D_2)$, omitting
any empty class.

Let $Q_i$ be the resulting numerical polynomial
evaluated at $\varrho_T$, including the incident
moments and omitting only the common size polynomial
and the numerator density derivatives. The factors
are majorants before taking the modulus of the
integrated coefficient. For the unmarked electronic
objects use $j_i=t_i$ in the power comparison before
\eqref{eq:beforeradii}, so the piece cost is covered
also before a merger. Use the same estimate following
\eqref{eq:holeposition} on the marked objects.
The radial attachment argument now gives, in the
notation after \eqref{eq:forest},
\[
 q_-\le C_{d,\delta}
  (b_{\mathrm{c}}+b_{\mathrm{e}}+\varrho_T(D_1+D_2)),
 \qquad R_s=R_x,\quad \zeta=\kappa_c .
\]
Indeed the radial density costs and lengths are
same as in the proof of Proposition~\ref{prop:unmarked} with the indicated strict
reserves. Choose $u,T$ and then $\varrho_T$ so that
$A_s\e^{2\kappa_c(1+R_x)}q_-\le\kappa_c$.
Thus the forest sum through a specified site costs
at most $A_s q_-$ with rate $\kappa_c$.
No positive lower bound on $b_i$ is used.

At most two numerator densities are differentiated
in a forest term. Their occupied sets are contained
in the final $Y$. The choice of which densities
receive labels costs at most $(1+|Y|)^2$ since
the disjoint factors are nonempty. Together with
their two fourth powers and the single diameter
cost this leaves at most $C_T(1+|Y|)^{13}$ on
the output. For $h$ numerator letters out of $j$ the
weight splits as
$\binom jh\varrho_T^j/j!=(\varrho_T^h/h!)
(\varrho_T^{j-h}/(j-h)!)$, so these choices are
covered without a factor per undifferentiated list.
Removing the weights costs at most $2\varrho_T^{-2}$.
Use $(1+|Y|)^{13}\le C_{\kappa_c}\exp(\kappa_c|Y|/2)$,
taking $\kappa_*=\kappa_c/2$ and $\delta$ small
for this rate from the start.
This proves \eqref{eq:tworow}. The absolute
bounds on the grouped sums justify removing
the finite cutoffs coefficient by coefficient.

\needspace{7\baselineskip}
\subsubsection{Local rotations after restoration of the Gaussian tails}

Fix a volume. Restore all white labels as in
\eqref{eq:warddenom} before selecting a finite sum of
complete contractions. Keep the two sets of covariance
powers fixed. For arbitrary velocities $v_i$ choose
periodic $\lambda$ with $\lambda(c_i)=v_i$. We claim
for the integrated coefficients $Z^{(j)}$ without
factorials, and a flat direction $A$,
\begin{equation}\label{eq:localward}
 \partial_{\theta,v}Z^{(0)}=Z^{(1)}[d\lambda],
 \qquad
 \partial_{\theta,v}Z^{(1)}[A]=Z^{(2)}[d\lambda,A].
\end{equation}
This needs only the bounds at zero connection.

Write $\Xi$ for the original real constrained variables
of all the copies, placing the densities in the integrand
$F$. A forbidden pair has two separate integrations.
Let $B_\lambda$ generate the cell rotations on their
direct sum. It is skew, since each average constraint
is fixed as a subspace. At orders $j=0,1$ the integrand
identity above reads
\[
  \bigl(\partial_{\theta,v}
           +(B_\lambda\Xi)\cdot\nabla_\Xi\bigr)
           F^{(j)}[\mathbf A]
       = F^{(j+1)}[d\lambda,\mathbf A],
\]
where $\mathbf A$ is empty or consists of $A$.
Indeed the joint rotation at connection $tA$ equals
the unrotated expression at $tA+s\,d\lambda$ for
rotation parameter $s$, through the coefficients of
$s$ and $st$. This fixes the sign and includes the
density arguments. The real radial variables do not
rotate. The identity commutes with the Cauchy extractions.

For the full high integrals on bounded sets use
the compact-set domination proved for
\eqref{eq:compensator} and the nonvanishing regular
denominator on the prescribed domain. For a scalar exponential
first use finite covariant tree sums with their own
aligned subtractions. On compact sets the values and
the two connection coefficients pass to the limit by
\eqref{eq:alignedrow} and the ordinary tree bounds.

Multiply by a smooth cutoff on $\|\Xi\|^2+\|x\|^2$
equal to one below $R^2$ and zero above $4R^2$, and
test against a smooth $\psi$ compactly supported on
the open angle domain. Integration by parts in $\Xi$
gives zero by skew symmetry and invariance of the
cutoff. Thus for the truncated integrals
\[
 -\int (\partial_{\theta,v}\psi)Z_R^{(j)}[\mathbf A]\dd n
    =\int \psi Z_R^{(j+1)}[d\lambda,\mathbf A]\dd n .
\]
No derivative crosses a radial class boundary.
Use a common cutoff at fixed scalar union and for
the exclusion signs of fixed original factors.
It is independent of the Cauchy variables. For internal
scalar series one may first integrate their separate
copies by \eqref{eq:alignedrow}, with the same argument
on each finite term. The absolute integrals in
\eqref{eq:jointpowers} and \eqref{eq:jointmark} then
dominate both sides with one power per core. The angular
allowance is bounded at fixed volume. Pass first in
the integrals and then in the grouped sums to obtain
\eqref{eq:localward}, including $A=d\lambda$. This
justifies the local form of \eqref{eq:groupcov}.
For the full torus we now distribute the partition.

\paragraph{Internal bonds after the signed sum.}

With the original bad labels fixed, keep the full
product in \eqref{eq:bondtests} common throughout
\eqref{eq:signedgas}. For each resulting family of
disjoint sets let $I_Y$ consist of all nearest bonds
internal to $Y$, counted once. Then
\begin{equation}\label{eq:internaltest}
 T_{\mathcal B_{\mathrm{ang}}}(a;n)\prod_Y z_Y(a,n;t)
  =\prod_Y \widehat z_Y(a,n;t)
       \prod_{b\notin\cup_Y I_Y}G(t_b),\qquad
 \widehat z_Y=\biggl(\prod_{b\in I_Y}G_b(t_b)\biggr)z_Y .
\end{equation}
Indeed every bad bond has an owner. Filling can create
a new internal good bond between separately completed
factors. Its test depends on the final support. It
enters once even if neither factor needed that bond
in its own estimate.

Each internal test product is supported strictly
inside the good and bad angle domains of Section~\ref{loc:11.4}. Multiply there
and extend by zero. Near a boundary of those inequalities
the product vanishes identically, and the two charts
at angle $\pi$ agree by periodicity. Each $t_b$ is
invariant modulo $2\pi$ under \eqref{eq:groupcov},
since the endpoint increments cancel the integral of
$-d\lambda$. Thus \eqref{eq:localward} holds globally
for $\widehat z_Y$, including weak derivatives. For
products, convolve the extended coefficients in the
angles, use the product rule and pass in finite $L^q$
by the bounded weak derivatives through order two
on values and one on flat first derivatives. This
also justifies the full partition identity without
differentiating a sharp domain.

For the common rotation one further fact is needed.
With $d\lambda=0$, \eqref{eq:localward} alone says
nothing about the rotation derivative of the second
coefficient. Instead rotate by a finite constant angle
at the cutoff used above. At any connection the two
ends of a hopping have opposite electronic phases and
each interaction has equal creation and annihilation
counts. The two pair signs rotate by opposite pair
angles. Thus the substitution works coefficientwise
in the connection. The cell constraints are preserved
as subspaces, the real substitution is orthogonal and
the densities transform with their arguments. Radial
tests, cutoff, ownership rules and the internal masks
are unchanged. Apply this to complete contractions
after restoring the white sums, and remove the cutoff
as above. In particular every masked coefficient
without physical letters is neutral even with two
current insertions.

For a coefficient $z$ let $N_j(z)$ denote the inner
sum over ordered electronic bond positions in
\eqref{eq:tworow}, including the cubic moment and
taking the angular supremum separately at each list
after removing the exponential of \eqref{eq:angularcost}.
At $j=0$ use just the cubic support weight on the
same value bound. Put $D_G=\max(1,\|G'\|_\infty,
\|G''\|_\infty)$. Each path has length $n$ and
$|I_Y|\le2|Y|$. Thus the position sums of the first
and second derivatives of the multiplier alone cost
at most $2D_G n|Y|$ and
$2D_G n^2|Y|+4D_G^2 n^2|Y|^2$. The first summand
at order two includes repeated positions on the
same path. All these positions lie in the two
endpoint cells up to the bond convention. Hence
\begin{equation}\label{eq:testrow}
 N_j(\widehat z_Y)\le C\sum_{i=0}^j\binom ji
   [C D_G n(1+|Y|)]^{j-i}N_i(z_Y),\qquad 0\le j\le2 .
\end{equation}
For the unmarked electronic inputs to the first wave,
fix $H_1\ge1$ before $T$ and take $\kappa_*$ to be
a fixed fraction of $\kappa_c$. Then
\[
 \sup_i\sum_{Y\ni i,\ {\mathrm{electronic}}}
  \e^{\kappa_*|Y|}H_1^{t_Y}(1+\operatorname{\sysr{diam}}Y)^3 z_Y
\le C_{d,H_1}T^{\kappa'} .
\]
Apply the path estimate of Section~\ref{loc:11.6} on the original
incidences with a spanning tree in each local piece
and no marked chains. Thus $l\le |Y|$, and the cube
costs at most $(1+|Y|)^3$ times the product of incidence
moments in \eqref{eq:angularrow}. For $t_Y>1$ use
$t_Y\le\sum_h\deg h$ and $H_1\le T^{-\kappa''/8}$,
spending at most half the incidence powers. For one
piece pay $H_1$ once. This argument also preserves
\eqref{eq:elcount}. On the subclass $t_Y>1$ one has
the sharper bound
\begin{equation}\label{eq:splitangular}
 \sup_i\sum_{\substack{Y\ni i,\ {\mathrm{electronic}}\\ t_Y>1}}
 \e^{\kappa_*|Y|}H_1^{t_Y}(1+\operatorname{\sysr{diam}}Y)^3 z_Y
\le C_{d,\delta,m,H_1} P^C T^{83/128+\kappa''}.
\end{equation}
On $N_{\mathrm{el}}<6$ there is the additional factor
$T^{13/384}$ on the same row. Indeed
$A_Y=\sum_h\max(1,\deg h/4)\ge1$ and
$t_Y\le4A_Y$. Keep $H_1^4$ in the constant and use
$H_1^{4(A_Y-1)}\le T^{-\kappa''(A_Y-1)}$.
This leaves one full incidence power in the
restricted row of Proposition~\ref{prop:unmarked}.
The same argument with only the second row in
\eqref{eq:angularrow} gives $C_{d,H_1}T^{\kappa'+\kappa''}$.

For the whole forest with labelled positions the
estimate proved above gives
\[
 \sup_x\sum_{Y\ni x}\e^{\kappa_*|Y|}H_1^{t_Y}
     \sum_{j=0}^2\frac{\varrho_T^j}{j!}N_j(\widehat z_Y)
       \le C_{T,H_1,\kappa_c}\,A_s q_- .
\]
Indeed \eqref{eq:testrow} adds at most two powers
to the thirteen above. Use the same half of the
support exponent once on their product, before
removing the letter weights. For a single piece
include one extra $H_1$ in the constant. This
constant need not be small. The value estimate
\eqref{eq:angularrow} uses just the bound one on
the mask, also before summing bad labels. At zero
connection physical letters never differentiate
these tests.
\end{proof}

\needspace{7\baselineskip}

\subsection{Summation over the insertion positions}\label{loc:12.4}

\subsubsection{The sum over positions and the explicit period}

For flat tests after the signed grouping, retain the
allocation $\pi$, including individual images on the
arguments in \eqref{eq:holecover}. Sum $H$ of
\eqref{eq:holeflatrow} over these occurrences only,
calling the sum $H_\pi$. Let $d_\pi$ count their
letters with multiplicity. For $j=1,2$ the masked rows
admit numerical bounds satisfying
\begin{equation}\label{eq:imageangular}
 \sup_x\sum_{Y\ni x}\e^{\kappa_* |Y|}H_1^{t_Y}
 \sum_{|\mathbf b|=j,\pi}
 (1+\operatorname{\sysr{diam}}(Y\cup\mathbf b))^3
 \e^{c_1 H_\pi} z^\pi_{Y;\mathbf b}\le C_T .
\end{equation}
Here $H_1$ outside the inner sum is the original
component weight. Indeed in \eqref{eq:jointmark}
keep both exterior integrations unchanged. In the
resulting core integral use \eqref{eq:holeflatrow}
on each affected incidence, taking $t$ equal to the
lower end of the annulus in \eqref{eq:holeposition}.
The sixth powers there cover the cubic moment on the
positions. The exponential multiplies on disjoint
letter sets and is independent of the exclusion
choices. Apply \eqref{eq:forestposition} once on the
filled support and \eqref{eq:testrow} with zero count
on masks. This increases only the positive-order
constants, for which $\varrho_T$ can be reduced.
A derivative of the high kernel at fixed site input
has zero count. This convention includes all electronic
filters and the white integrations of that kernel.

For the other low derivatives, including those on
the constrained densities, add to $H_\pi$ the sum of
the distances of their bonds from $Y$. Exclude the
explicit paths between different sites of a transported
regular electronic monomial. These have only the
original moment bound. The enlarged estimate
\eqref{eq:imageangular} holds at a reduced positive rate.

Indeed on a marked link use the chain through both
stencils. From any target to either bond the distance
is bounded by the chain length plus the path from the
target to the link and a stencil constant. Both
distances together cost at most twice this bound.
The exponential in \eqref{eq:markedread} already
pays their maximum, also on the base in
\eqref{eq:switchjets}. In \eqref{eq:localjet} and
on the protected tests use those same columns,
without changing the powers of the fields. Frame
paths inside a cell have bounded cell length.
In \eqref{eq:excessmarked} reserve the exponential
on the chain before choosing the ball for the
remaining rate, leaving the two source sums and
the attachment estimate unchanged. In
\eqref{eq:tailmarked} keep separate fractions for the
long column, its assignment and the marked detours.
Each use is justified by
$(1+l)^3\exp(2\nu l-cl)\le C_c\exp(-cl/2)$
for $\nu<c/4$. Choose the initial rates accordingly.
The density uses \eqref{eq:fixedjet}, each logarithm
copy uses \eqref{eq:alignedrow}, and a differentiated
classical chord uses the length of its own tree.
These estimates apply to the distinguished factors
of the cover before summing the optional ones.
Enlarging the final support can only decrease each
distance. Hence the same forest bound applies and
the radial law remains fixed.

\paragraph{What is summed at a fixed physical source?}

For two physical positions $x,y$ denote by $b(Y;x,y)$
the majorant including the piece and support weights
of \eqref{eq:tworow}, before the diameter moment.
Charging a cell $z$ of each nonempty $Y$ gives
\[
  \sup_x \sum_{Y\ne\varnothing,y} b(Y;x,y)
  \le D_T\sup_x\sum_z(1+\dist(z,x))^{-3}<\infty .
\]
Here $z$ runs over cells, and $x$ is identified
with its cell for the distance only. The analogous
one-letter sum is finite. Thus at two prescribed
positions a product of separate charged activities
is bounded by the product of those two sums.
Summing the second position before a connection
has been made would already cost the volume for
two singleton factors $\exp(\ii\theta_x)$ and
$\exp(-\ii\theta_y)$ in the absolute norm.

For clarity, let $I_0,I_1,I_2,I_{12}$ be the
four coefficients of the complete angular integral
in \eqref{eq:angjets} after the scalar factors
are removed. In the physical case
\[
  (\log(Z_M))_{12}
   = B_{\emptyset,12}+\frac{I_{12}}{I_0}
                          -\frac{I_1 I_2}{I_0^2}.
\]
In $I_{12}$ one sums one mixed activity or two
different activities with one letter each. The
two linear integrals vanish by total charge, but
the second kind of term in $I_{12}$ need not.
For the uniform connection the same quotient
formula has $(\log(\mathcal V_M))_{12}$ in place
of $B_{\emptyset,12}$ and includes both derivatives
of the angular reference and threshold factors.
The stiffness has the opposite sign. These formulas
preserve the site and time normalizations of
Section~\ref{loc:1}. They leave the angular response and the
separation dependence of two charged insertions to the subsequent
integrations.

\needspace{7\baselineskip}

\subsection{Local rotations and winding contributions}\label{loc:12.5}

Moving the twist from one vertical section to another leaves
the electronic trace unchanged. Before angular integration we
must rotate the directions at the cell centres as well. We now
estimate the dependence on the connection that remains after
this rotation.

\paragraph{Local rotation and the explicit period at entry.}

We compare two representations of the \emph{same}
uniform pair twist. A single distant column uses
the third diameter moment for an $O_T(B^{-3})$
bound at a short support. By distributing the
column over a macroscopic empty strip one can
keep the microscopic factor $M^{-1}$ for every
explicit derivative at this step.

In the strip estimate and the angular projections
use $z_Y$ for the extended coefficient $\widehat z_Y$
of \eqref{eq:internaltest}, with its corresponding
majorants. In formulas displaying the full partition
the coefficients remain unmasked. Let $A=e_1/M$ in
site units. For $j=1,2$ set
\[
  d_{Y,j}=\sum_{\mathbf b}
      (1+\operatorname{\sysr{diam}}(Y\cup\mathbf b))^3 z_{Y;\mathbf b}.
\]
Denote the exponential in \eqref{eq:angularcost}
by $W_Y(n)$. We suppress the physical letters.
\begin{corollary}\label{cor:strip}
If $\operatorname{\sysr{diam}}Y<B/10$ one can choose a
periodic primitive $\lambda$ with the ordinary
lifted horizontal coordinate divided by $M$, up
to a common constant, on the centres in $Y$.
With $n_\phi=(\e^{\ii\phi\lambda(c_i)}n_i)_i$,
\begin{align}
  \Bigl|\partial_\phi^j
  \bigl[z_Y(\phi A,n)-z_Y(0,n_\phi)\bigr]_{\phi=0}\Bigr|
   &\le C M^{-j}B^{-3} W_Y(n)d_{Y,j},
        \qquad j=1,2 .\label{eq:strip}
\end{align}
For $\operatorname{\sysr{diam}}Y\ge B/10$ the same bound
holds for the derivatives of $z_Y(\phi A,n)$ alone.
In particular the rooted sum with
$\exp(\kappa_*|Y|)H_1^{t_Y}$, with the angular
exponential removed, costs at most $C D_T
M^{-j} B^{-3}$. A common primitive can be used
on any group fitting in one square of side $B/3$,
with its constituent supports in place of $Y$
in the short estimate. For measurable coefficients
the rotated terms denote weak derivatives, with
bounded representatives supplied by \eqref{eq:localward}.
Their use at prescribed outgoing fields is justified
below after \eqref{eq:dressone}.
\end{corollary}
\begin{proof}
A set of diameter less than $B/10$ lifts into a
square of side $B/3$ by measuring displacements
from any one of its cells. Choose at least $cM$
whole electronic columns in the complementary
horizontal interval, at cell distance at least
$cB$ from this square. This is possible for all
sufficiently large $B$. For this set $J$ put
\[
 C_J=|J|^{-1}\sum_{l\in J}c_l,\qquad
                  d\lambda=A-C_J .
\]
Each row sum of the right side is zero and the
horizontal coefficients do not depend on the row.
Integrating them constructs the periodic primitive
with the claimed lift. Both $C_J$ and $d\lambda$
have supremum at most $C/M$. Equation
\eqref{eq:groupcov} gives the two identities
\[
 z_Y(\phi A,n)=z_Y(\phi C_J,n_\phi),\qquad
 z_Y(0,n_\phi)=z_Y(\phi\,d\lambda,n).
\]
In particular the derivative of the difference
at fixed original $n$ is the pairing of the
bond derivative with $C_J$. Its second derivative
is the pairing of the Hessian with
\[
  A\otimes A-d\lambda\otimes d\lambda
     = C_J\otimes A+d\lambda\otimes C_J .
\]
This includes the variation of the rotated
directions in the first identity. At least one
index in every pairing belongs to the distant
strip. The diameter moment supplies $C B^{-3}$,
while the supremum of the product of bond
coefficients supplies $C M^{-j}$. With a large
$Y$ the support diameter alone suffices and
one uses $A$ in every slot. Sum by
\eqref{eq:tworow}. The strip is a function of
the supporting square only. No sum over choices
of strip or change of shared integration
variables has occurred.
\end{proof}

On rectangles use $A'$ in place of $A$ throughout this
argument, as in Section~\ref{loc:15.4}. The primitive at the
centres then advances by $1/B$ on the horizontal lift.

This gain concerns the explicit remainder of
one activity. The rotated zero-connection term
is still present. A short disconnected activity
can acquire a relative phase between its charged
pieces even when its total charge vanishes.
After integration and regrouping, a lift used
on one group can also be incompatible with a
lift used on another. Estimate \eqref{eq:strip}
by itself does not control either operation.

\begin{theorem}\label{thm:angular}
Choose $d$ small, followed by $\delta\ll d$, $\rho,r^{-1}\ll\delta$
and $\omega_0\ll\delta d$. Take $m$ sufficiently large and $U$
sufficiently small in this order. With $a$ now denoting a bond
connection in pair units, use either a flat connection through
second order or two opposite pair sources at zero connection.
In each case the partition function is
\begin{align*}
 Z_M(a;t)={}&\mathcal V_M(a)\e^{B_\emptyset(t)}
 \int\prod_i\frac{\dd\theta_i}{2\pi}
 \sum_{\mathcal B_{\mathrm{ang}}}T_{\mathcal B_{\mathrm{ang}}}(a;n)
 \e^{-u\mathcal A_{\Omega_0}(a;n)}
 \sum_{\mathcal P}\prod_{Y\in\mathcal P}z_Y(a,n;t).
\end{align*}
The sum runs over disjoint occupied sets covering the bad bonds,
each with a single owner. At zero letters $\mathcal V_M(0)$ is
\eqref{eq:radialvacuum}. The bounds are \eqref{eq:angularcost},
\eqref{eq:angularrow} and \eqref{eq:tworow}, with the rectangular
changes of Section~\ref{loc:15.4}. In particular the ordinary
row at a cell is $O_{d,\delta}(u^{-1/2})+O(T^{\kappa'})$ after
removal of the angular exponential.
\end{theorem}
\begin{proof}
Use \eqref{eq:reassembled} and the preceding estimates. The
additional hypotheses of Proposition~\ref{prop:unmarked} follow
from the six moments of Estimate~\ref{est:sector}, the common
weighted representatives of Proposition~\ref{prop:weighinput}
and the synthesis bounds of Section~\ref{loc:7.2}. The third
moment is taken before rounding distances to cells. The local
subtractions are those of Theorem~\ref{thm:staticlaw}. The
ordered insertions and contacts obey Proposition~\ref{prop:marked}.
Apply Proposition~\ref{prop:angularmarks}, which includes the
derivatives of the reference and the partition. For rectangles
use Proposition~\ref{prop:rectentry} on the same integral.
\end{proof}

\begin{corollary}\label{cor:localangles}
After the angular exponential has been extracted, the connected
row with both physical insertions is summable in the second
position at fixed $U,T$. The empty contact retains a third moment. For a short support the explicit twist left after rotation
costs $C_T M^{-j}B^{-3}$ in the rooted sum for $j=1,2$.
\end{corollary}
\begin{proof}
In \eqref{eq:tworow} fix the first position $x$ and sum over a
root $z$ of each nonempty support. The third moment pays
$\sum_z(1+\dist(x,z))^{-3}<\infty$ in two dimensions.
The empty contact already has the insertion as root. To
estimate the twist derivatives move the period to a distant strip as
in Corollary~\ref{cor:strip}. At least one differentiated bond
is in the strip and the third moment pays $B^{-3}$.
\end{proof}

Denote the angular integral in the theorem by $I(t)$. For the
pair sources the normalized mixed derivative is
\[
 B_{\emptyset,12}+\frac{I_{12}}{I_0}
                          -\frac{I_1I_2}{I_0^2}.
\]
The last term vanishes by the common rotation. In $I_{12}$ the
two insertions may belong to different occupied sets. Nothing in
the corollary bounds the sum over their relative position in
this case. It is precisely this term which will give the long
distance contribution.

\needspace{7\baselineskip}

\subsection{The uniform pair insertion}\label{loc:12.6}\label{app:d9}\label{app:d4signal}

The bounds for two prescribed positions allow a constant
depending on $T$. To rule out cancellation of the leading
coefficient as $U$ is decreased we now use the more precise
one-source calculation of Section~\ref{loc:8.6}.

The bound \eqref{eq:tworow} permits us to sum the absolute
values of the connected coefficients at fixed temperature.
It does not tell us whether the leading contribution of one
insertion survives the integration. For this purpose we sum
over the position and time of the insertion \emph{before}
taking absolute values. We work on equal cells, as required
in Section~\ref{loc:17.6}.

Theorem~\ref{thm:signedmixed} determines the response at fixed pair
field. We must now integrate this field with the same constraints
as in the absence of the insertion. Two details will matter. The
constant Fourier coefficient of the field integrated on a white
disk has a boundary term. Also, the flat average of a fluctuation
with prescribed weighted average need not vanish.

In this calculation $h=h_{\mathrm e}$ is the electronic cut index.
The microscopic mesh width in cell units is $1/n$.
Use $f_{\mathrm{d}}$ only for the electronic form
factor below. Return to $f$ for the exterior low
field, $F$ for the white cutoff and $P$ for the
slowly growing bounds of Section~\ref{loc:6}. With the
white variables $v$ and signs of Section~\ref{loc:7.2} let
\[
  Y_*=\tau_f f+H_Iv,\qquad
  \Delta_*^\pm=T^{3/2}Y_*^\pm/\sqrt c,\qquad
  \mathcal Q(A)=\nu[A\,\mathcal W(Y_*)]/G(f).
\]
Here and below the high sign $+$ acts on the
conjugate white variable. Set $D_+G(f)=
\partial_z G(f^++z,f^-)|_{z=0}$ for the
constant direction on the entire fine torus.
For a series $D=\sum_\gamma D_\gamma f^\gamma$
in the independent low signs use the norm
\[
  \mathfrak r_R(D)=N\sup_i
     \sum_{\gamma\ {\mathrm{meeting}}\ C_i}
            |D_\gamma|R^{|\gamma|}
           (1+\operatorname{\sysr{diam}}\gamma)^3 .
\]
The diameter is in cell units, the coefficients
include site measures and $N$ is the number of
cells. Use this only for series with no constant.
In particular it bounds the absolute series since
each nonempty support meets at least one cell.
Use the equal or unequal cells above, with
$N|C_i|_Y/S_G^2\le C_m$ and cell sides in $Y$
units comparable to $b_{\mathrm{cell}}$.

\begin{proposition}\label{prop:regularsignal}
Assume Theorem~\ref{thm:signedmixed} and the
regular kernel, filter and packet bounds of
Proposition~\ref{prop:unmarked}, on both signs.
On the finite grids in their common domain,
put $\alpha_M=\chi_{P,b;M}(0)/(8h)$. For every
fixed $C_0$, $R_{\mathrm{el}}\le R\le R_+$ and sufficiently small $T$,
\begin{align}
  \frac{\sqrt c}{8hT^{3/2}}\mathcal Q(J_{P,M}(\Delta_*))
    &= \alpha_M\langle f^-\rangle_{\mathrm{av}}
                       + D_{\mathrm{good}}(f),\label{eq:goodprobe}\\
\mathfrak r_{C_0 R}(D_{\mathrm{good}})
    &\le C_m P (T^{3/4}+gT)R^3
        \le C_m P T^{89/128}. \label{eq:goodprobeerr}
\end{align}
Here the mean is $M^{-2}\sum_x f^-_x$. The quotient
is the logarithmic derivative on the good white event
without active holes. To resolve the error in the
same norm use $V_2,V_4,S_6$ of \eqref{eq:goodsextic}
and $D_3$ of \eqref{eq:probeunits} below. Put
\begin{equation}\label{eq:probepolynomial}
 \begin{split}
 D_{\mathrm{poly}}&=\frac{\alpha_M\Lambda^{-2}}{S_G^2}
                      D_+\nu(V_2+V_4)+\nu[D_3(Y_*)],\\
 D_{\mathrm{quint}}&=\frac{\alpha_M\Lambda^{-2}}{S_G^2}D_+ S_6 .
 \end{split}
\end{equation}
The first polynomial has only degrees one and three.
The second is homogeneous of degree five. One has
\begin{align}
  \mathfrak r_{C_0R}(D_{\mathrm{good}}-D_{\mathrm{poly}})
       &\le C_m P T^{3/2}R^5 ,                    \label{eq:proberesidue}\\
  \mathfrak r_{C_0R}(D_{\mathrm{good}}-D_{\mathrm{poly}}-D_{\mathrm{quint}})
       &\le C_m P T^{3/2}R^3 .                    \label{eq:probequint}
\end{align}
\end{proposition}
\begin{proof}
The source-independent exponential in
\eqref{eq:Zpair} cancels in the logarithmic
derivative at fixed field. The derivative of
the normalized good integral is therefore
the indicated quotient by $G(f)$, since the
probability of the product event also cancels.
The field lies in the convergence ball even
with fixed enlarged absolute radii, since
$P\sqrt T R_+=o(1)$ and $F\ll R_+$.
All terms carry the charge of a single direct
field by simultaneous rotation and the invariance
of the product of disks. There is no constant.

First change units before averaging the white field.
Put $A_{\mathrm{el}}=8hT^{3/2}/\sqrt c$. For a spacetime
field $Y$ in the rescaled ball, write
\begin{equation}\label{eq:probeunits}
 \begin{split}
 \frac{J_{P,M}(T^{3/2}Y/\sqrt c)}{A_{\mathrm{el}}}
   &=\alpha_M\langle Y^-\rangle_{\mathrm{av}}
           +\sum_{q=3,5,\ldots} D_q(Y),\\
 |D_q|_{T,6}
   &=\frac{(T^{3/2}/\sqrt c)^q}{A_{\mathrm{el}}}
                 |[J_{P,M}]_q|_{T,6}
     \le C^{q+1}g T^{(q-1)/2}.
 \end{split}
\end{equation}
Indeed use \eqref{eq:uniformhigh} and $c\asymp1$.
In degree one the factor $T^{3/2}/\sqrt c$ cancels
exactly, leaving $\alpha_M$ of \eqref{eq:alphagrid}.
For $q\ge3$ the net temperature power in this change
of units is $3(q-1)/2+1-q=(q-1)/2$.

\emph{The zero mode on the white disks.}
At $Y=Y_*$ the linear contribution after division by
the good integral is
\[
 \alpha_M\langle f^-\rangle_{\mathrm{av}}
       +\alpha_M\mathcal Q(\langle H_I^-v\rangle_{\mathrm{av}}),
\]
since $\tau_f(0)=1$. The second term need not vanish.
For a standard proper complex variable conditioned
on its disk, integration by parts gives
\[
   \nu[v_i A]=\nu[(1-\e^{|v_i|^2-F^2})
                                \partial_{\bar v_i}A].
\]
Indeed $\partial_{\bar v_i}(\e^{-|v_i|^2}
-\e^{-F^2})=-v_i\e^{-|v_i|^2}$ and the primitive
vanishes on the boundary. With $H_i^\pm$ denoting
the columns, $a_i=\langle H_i^-\rangle_{\mathrm{av}}$,
we obtain the exact expression
\[
  \mathcal Q(\langle H_I^-v\rangle_{\mathrm{av}})
   =\sum_i a_i\,\mathcal Q\Bigl[
         (1-\e^{|v_i|^2-F^2})
             \partial_{\bar v_i}\log\bigl(\mathcal W(Y_*)\bigr)\Bigr].
\]
Separate the two multipliers before taking moduli.
For the first one write $R_{0i}^{\mathrm{w}}$ for the
entries of the normalized white window row at zero
in Section~\ref{loc:7.2}, before multiplication by the high
standard deviation. The flat mean selects precisely
this row. Thus $a_i=\Lambda^{-1}R_{0i}^{\mathrm{w}}/S_G$.
The conjugate window row in $H_i^+$ pairs with it
only at zero by discrete orthogonality. Dynamic rows
use separate coordinates. Hence
\[
   \sum_i a_i H_i^+(Y,t)=
       \frac{C_e(0)-\tau_f(0)^2 L_{\mathrm{low}}(0)}{S_G^2}
       =\frac{\Lambda^{-2}}{S_G^2}.
\]
Indeed $H_{(0,0)}=\mu_T$, $C_e(0)=1$ and
$L_{\mathrm{low}}(0)=1-\Lambda^{-2}$. The normalized
constant wave supplies $1/S_G$ on each leg.
This is a contraction of the synthesis maps before
averaging on the disks. Pointwise in the white
variables the chain rule therefore gives
\[
 \sum_i a_i\partial_{\bar v_i}\mathcal W(Y_*)
    =\frac{\Lambda^{-2}}{S_G^2}D_+\mathcal W(Y_*),
\]
since the low filter passes the constant direction.
Integrate before dividing by $G(f)$. This gives
\begin{align}
 D_{\mathrm{good}}
  &=\frac{\alpha_M\Lambda^{-2}}{S_G^2}D_+\log(G)
       -\alpha_M E_F+\mathcal Q\Big(\sum_{q\ge3}D_q(Y_*)\Big),
                                    \label{eq:probezero}\\
 E_F&=\sum_i a_i\mathcal Q\big[
   \e^{|v_i|^2-F^2}\partial_{\bar v_i}\log\bigl(\mathcal W(Y_*)\bigr)\big].
                                    \nonumber
\end{align}
The sum runs over odd degrees. In particular the
derivative has a positive sign and
$\Lambda^{-2}=(b/c^2)T^{3/4}$. For a constant
integrand both white terms vanish.

\emph{The derivative of the ordinary logarithm.}
For a neutral series $V$ the following comparison uses
only its nonconstant part,
\[
 \mathfrak r_{C_0R}(S_G^{-2}D_+V)
     \le \frac{C N}{S_G^2 R}\|V\|^{\mathrm{cell}}_{2(1+C_0)R}.
\]
Indeed each surviving root was present before deletion,
diameter can only decrease and the $k$ choices of
deleted slot in degree $k$ cost at most $2^k$.
Neutrality excludes a linear input. Use the complete
series before setting any exterior sites to zero.
The radius enlargement in \eqref{eq:goodsextic} is
legitimate since $PT R^2$ and $PT^{3/4}R^4$ still
tend to zero there. With $N/S_G^2\le C_m$, the
three contributions to the first term of
\eqref{eq:probezero} satisfy
\[
 \mathfrak r_{C_0R}\biggl(
   \frac{\alpha_M\Lambda^{-2}}{S_G^2}D_+V\biggr)
 \le C_m P
 \begin{cases}
 T^{3/4}R^3 & V=\nu(V_2+V_4),\\
 T^{3/2}R^5 & V=S_6,\\
 T^{3/2}R^3 & V=\mathcal E .
 \end{cases}
\]
Here the first input costs $C_m P R^4$ and the
last two use \eqref{eq:goodsextic}. In particular
if the part of $V_4$ linear in the white variables
is $\sum_i(b_i v_i+c_i\bar v_i)$, then
\[
 D_+ S_6=\sum_i\nu|v_i|^2
             \big[(D_+ b_i)c_i+b_i(D_+ c_i)\big].
\]
Both $b_i$ and $c_i$ are cubic in the exterior field.
The factor $1/2$ in the second cumulant cancels the
two orderings of the white pair. This is a bilinear
contraction on the independent low signs.

\emph{One disk factor or one nonlinear insertion.}
Keep the common factor $S_G^{-2}$ outside the
integrated rows. Indeed the microscopic averaging
measure $\mathcal V^{-1}\sum_x\int\dd\tau$ is
$S_G^{-2}\int\dd Y\dd t$. For $E_F$ the integrated
column gives $S_G^2|a_i|\le PT^{3/4}$. Replace one
slot of the ordinary logarithm by $H_i^+$, sum $i$
by its packet row and keep $i$ in the overlap graph
even when only the disk factor reads $v_i$. Its cost
in the cumulant bound of Lemma~\ref{lem:good} is
\[
  \delta_F=\nu[\e^{|v_i|^2-F^2}]
        =\frac{F^2\e^{-F^2}}{1-\e^{-F^2}} .
\]
In each product of moments exactly one connected
piece contains the test. Bound all its other factors
by their suprema before integrating this coordinate.
This proves the same tree inequality with $\delta_F$
once, even on repeated white indices. As a check on
both normalizations, applying the disk formula to
$A=\bar v_i$ gives $\nu|v_i|^2=1-\delta_F$, hence
\[
 \nu\big[\langle H_I^-v\rangle_{\mathrm{av}}
                     (H_I^+\bar v)(Y,t)\big]
     =(1-\delta_F)\frac{\Lambda^{-2}}{S_G^2}.
\]
Using this smaller covariance in the chain rule and
then subtracting the boundary term would count the
loss twice.

Thus the distinguished row per centre, with a fixed
degree enlargement, costs respectively
\[
 A_F'=P T^{3/4}R^3\delta_F,\qquad
 A_q=C^{q+1}g T^{(q-1)/2}(P R)^q .
\]
The differentiated quadratic and quartic cost
$P(R+R^3)$ before the column and disk factors.
The remaining ordinary degrees use the ratio
$CPT R^2=o(1)$. For $A_q$ use \eqref{eq:probeunits}
and $F\le R$. Thermal moments suffice since
$\varepsilon_G/b_{\mathrm{cell}}$ stays bounded.

Write $A$ for either row. With one prescribed white
coordinate the row integrated over the centre costs
$PT^{3/4} A$ by \eqref{eq:fixedslotcolumn}. For an
overlap at the disk factor itself use the integrated
column of $H_i^+$ in place of its row, retaining
the bound on $S_G^2|a_i|$. Ordinary vertices have
the corresponding costs $P R^4$ and
$\Delta_R=PT^{3/4}R^4$. Root at a surviving exterior
argument in a specified cell. Summing its filter
column costs $C|C_i|_Y$. With the distinguished
vertex at the root, its single-vertex term costs
$C|C_i|_Y A$. Requiring at least one child costs
an additional $C\Delta_R$ by the rooted exponential
of Lemma~\ref{lem:good}, using $\e^x-1\le x\e^x$
for $x\ge0$ and the degree reserve. With an ordinary
root, distinguish the path to the insertion. The
child on that path cancels one factor in the child
factorial. Summing the other children as before gives
\[
 C|C_i|_Y P R^4
       \sum_{l\ge0}(C\Delta_R)^l P T^{3/4} A
                      \le C|C_i|_Y\Delta_R A ,
\]
enlarging $P$ in $\Delta_R$. For the cubic diameter
weight join the actual positions through the shared
coordinates, including $i$ at its differentiated
column. Charge the third moment to one length at a
time as in \eqref{eq:goodsextic}. The polynomial
counts fit the same fixed enlargements.

Restore $N/S_G^2$. The disk contribution is smaller
than any fixed power of $T$. The single cubic term
$\nu[D_3(Y_*)]$ has only one or three exterior slots
and costs $C_m P g T R^3$. Trees containing this cubic and at least one
ordinary vertex cost $C_m P g T R^3\Delta_R$. Degrees at least five
sum with ratio $CPT R^2=o(1)$. Thus
\[
 \mathfrak r_{C_0R}\biggl(
    \mathcal Q\Big(\sum_{q\ge3}D_q(Y_*)\Big)-\nu[D_3(Y_*)]\biggr)
 \le C_m P g(T^{7/4}R^7+T^2 R^5)
             \le C_m P T^{3/2}R^3 ,
\]
since $T^{1/4}R^4+T^{1/2}R^2=o(1)$ even at
$R_+=T^{-7/384}$. Combining this with the three
ordinary derivative bounds proves \eqref{eq:probequint}.
Adding back $D_{\mathrm{quint}}$ gives \eqref{eq:proberesidue},
and $T^{3/4}R_+^3=T^{89/128}$ gives \eqref{eq:goodprobeerr}.
For the adjoint reverse the signs and conjugate the
ordered integral with the same windows on reflected
harmonics.
\end{proof}

Keeping the exact $\alpha_M$ here matters.
Replacing it by $\alpha_f$ at radius $R_+$
would give only the divergent upper bound
$C_f gR_+$. Also the mean in \eqref{eq:goodprobe}
is the flat mean. The constrained fluctuation
belongs to $\ker Q_\eta$, which in general
does not kill its flat mean. On an equal cell
of unit area in cell coordinates, for example,
$1-\eta_i/\|\eta_i\|_2^2$ extended by zero is in that kernel
and has positive integral for a nonconstant
averaging density. The remaining comparisons
must retain this fluctuation, the shifts of
the conditional centre, the failed white
coordinates and the low holes before testing
the sign of the physical amplitude.

\needspace{7\baselineskip}
\subsubsection{The cost of one pair on the exceptional regions}

We apply the quantitative two-letter estimate of
Proposition~\ref{prop:marked} to one physical pair,
with no derivative of a line or frame. Its logarithmic
cost is $o(F)$, small enough to preserve the failure
gain even after the position sum.

Write $x$ for a microscopic site with a prescribed
time, and use one commuting square-zero label
$\bar\eta_x$ for $P_x$. Suppress the time in the
notation. In $\mathfrak M$ of Section~\ref{loc:7.7} let
the numerator for each choice of stars and
failures include $1+\bar\eta_xP_x$ in the original
ordered expectation. The denominator remains at
zero source. Call the resulting function
$\mathfrak M_x(\omega,t;\bar\eta_x)$ and define
\[
  D_{P',x}=[\omega_{P'}\bar\eta_x]\log\bigl(\mathfrak M_x(\omega,1;\bar\eta_x)\bigr)
\]
for a set $P'$ of stars, possibly empty. In
particular $D_{\varnothing,x}$ is the derivative
of the logarithm of the full high integral at
the regular low field. Denote by $D_{G,x}$ the
same coefficient with $t=0$ on every failure
and no stars. Its spacetime average is exactly
$\mathcal Q(J_{P,M}(\Delta_*))$.
For $P'\ne\varnothing$ use the integrated
majorant $j_x(P',\gamma)$ of
Proposition~\ref{prop:starrow}, with the
exterior coefficient of $D_{P',x}$ in place
of its unmarked coefficient. For either case
let $L_x$ be the diameter of the cell of $x$
together with the cells of $\gamma$ and those
of all $B_a$ in $P'$. Failed white labels are
already summed. Keep the tests $S(P',\gamma)$
unchanged, with no additional test at $x$.

\begin{proposition}\label{prop:exceptionalsignal}
Assume the inputs of Proposition~\ref{prop:marked}
with the weighted ordinary estimates of
Proposition~\ref{prop:weighinput}, and those
of Propositions~\ref{prop:angles} and
\ref{prop:starrow} for nonempty stars. Use
$R_0=F^{4/5}$ and the cell choices above.
Let $c_{x,\gamma}^{\mathrm{fail}}$ be the coefficients
of $D_{\varnothing,x}-D_{G,x}$. With a fixed
$C_0$, the following bounds hold uniformly in
the prescribed position and time:
\begin{align}
  \sum_\gamma |c_{x,\gamma}^{\mathrm{fail}}|
      (C_0 R_{\mathrm{el}})^{|\gamma|}(1+L_x)^3
     &\le \exp(-F^2/P),\label{eq:onefail}\\
  \sum_{P'\ne\varnothing,\gamma} j_x(P',\gamma)
       (C_0 R_{\mathrm{el}})^{|\gamma|}
             (1+L_x)^3\, W(P',\gamma)
     &\le \exp(-T^{-1/32}/P),\label{eq:onestar}\\
 W(P',\gamma)&=\exp\big(\kappa|S(P',\gamma)|
                           +F^{C_1}b(P')\big)
           T^{-\zeta(b(P')+|\gamma|)} .\nonumber
\end{align}
Here $\kappa,C_1$ are fixed and $0<\zeta<1/384$.
The same estimates hold with a cell prescribed
in the exterior support or the test set and a
sum over all $x$ with time average. They hold
also after multiplication by $N/M^2$ and
$\sqrt c/(8hT^{3/2})$, enlarging $P$. The second
bound already includes the common core comparisons.
The first concerns the restored high integral
before averaging the low field. More precisely, in
\eqref{eq:onefail} keep the signed connected overlap
coefficient for each list and count failed white labels
with multiplicity as in the proof of \eqref{eq:markedstar}.
The sum of the norms for lists with at least $j$
occurrences, $j\ge1$, is bounded in either rooting by
\begin{equation}\label{eq:probetail}
Q_T^C\exp(-a_F^+ j).
\end{equation}
Here $a_F^+=A_F-L_T$ is from Proposition~\ref{prop:marked}.
With $a_F=A_F-F$ for this same reduced $A_F$, this is at most $\exp(-a_F j-F/4)$
for small $T$, since $L_T+\log(Q_T^C)=o(F)$.
\end{proposition}
\begin{proof}
The point $x$ is one of the degree-two insertions
of Proposition~\ref{prop:marked}. Its support and
multiplicity are fixed, and the prescribed time uses
the ordered ultraviolet convention. At zero failure
activity with no stars its coefficient in the logarithm
is $D_{G,x}$. Subtracting this term removes precisely
the clusters with no failure from $D_{\varnothing,x}$.
No disconnected product survives. In every remaining
cluster the activity carrying $x$ is unique and the
weight $\exp(a_F^+ f)$ counts even repeated failures.
Thus at $R_+$ and fixed $x$, with
$\exp(\tau(x,\gamma)/Q_T)$ retained, the absolute
tail from $f\ge j$ costs at most $Q_T\exp(-a_F^+j)$.
For nonempty star lists use \eqref{eq:markedstar}
with its bound $Q_T$ per letter, including the
simultaneous increments.

For a prescribed nonempty $P'$ apply
Proposition~\ref{prop:angles} with this last
constant as $W$, on the same scaled exterior
coefficients. The result is
\[
 \sum_\gamma j_x(P',\gamma) R_+^{|\gamma|}
            \e^{\tau(P',\gamma,x)/Q_T}
    \le Q_T^C
          \exp[-c_m s R_{\mathrm{el}}^2 b(P')/(1+\ell_T)] .
\]
Use two fractions of the length weight. The first
pays for the diameter and any sum over the probe.
On a simple path the internal distances in stars
sum to at most $R_0 b(P')$, and the other distances
sum to at most $\tau^4$. Thus
$L_x\le C(1+R_0 b(P')+\tau^4)$, also on unequal cells.
If the prescribed cell belongs to $S(P',\gamma)$,
it lies on an exterior slot or within $CR_0$ of a
star. For $b(P')=0$ only the first case occurs.
In the annulus $l\le\tau<l+1$ the number of possible
$x$ times the cubic diameter weight is bounded by
\[
  C n^2(1+R_0 b(P')+(l+1)^4)^5 .
\]
This bound applies also when $x$ itself is prescribed.
It is independent of the exterior coefficients.
At each fixed $P'$ and root, restrict to this annulus
before summing $\gamma$, use the displayed count
and sum $\exp(-l/(C Q_T))$ times that polynomial.
This costs $Q_T^C(1+R_0 b(P'))^5$, since
$n=O_m(T^{-3/2})$ and the time weights sum to one.
Without stars this proves \eqref{eq:probetail}, and
then \eqref{eq:onefail} at $j=1$ after enlarging $P$.

For $b(P')>0$ the second fraction must still sum
the star positions. If $x$ is fixed, retain it as
a singleton and erase all exterior slots. In the
other rooting erase $x$ and all exterior slots except
a site in the prescribed cell if it is an exterior
root. For a collar root attach the cell to the nearby
star with additional cost $C(1+R_0)^{1/4}$. In each
case the tree length on the stars and the fixed cell
is at most twice the original length plus this last
allowance. Indeed traverse each edge twice, recording
each visit to a retained vertex. Shortcut the intervening
paths by subadditivity and take a spanning tree.
No erased vertex allows free travel within a star.
The resulting bound depends only on the stars and
the fixed cell, so it can be taken outside the preceding
annular sums. The translation and shape sums of
Proposition~\ref{prop:starrow} now apply, with the extra
logarithmic cost $C\log(Q_T)+C\log(1+R_0 b(P'))$
absorbed by a fraction of $s R_{\mathrm{el}}^2 b(P')/(1+\ell_T)$.
The radius change supplies $T^{1/384}$ per
occurrence. This proves \eqref{eq:onestar}.
The asserted normalizations cost at most powers
of $T^{-1}$ and are absorbed by the same margins.
\end{proof}

In particular let $D_{\mathrm{full}}$ denote the
spacetime average of $D_{\varnothing,x}$.
On the regular exterior, at fixed zero sets
on the holes, we have
\begin{equation}\label{eq:fullprobe}
 \frac{\sqrt c}{8hT^{3/2}}D_{\mathrm{full}}
     =\alpha_M\langle f^-\rangle_{\mathrm{av}}+D_{\mathrm{reg}}(f),
 \qquad
 \mathfrak r_{C_0 R_{\mathrm{el}}}(D_{\mathrm{reg}})
\le C_m P T^{45/64}.
\end{equation}
With both corrections of \eqref{eq:probepolynomial},
\begin{align*}
  \mathfrak r_{C_0R_{\mathrm{el}}}(D_{\mathrm{reg}}-D_{\mathrm{poly}})
                     &\le C_m P T^{91/64},\\
  \mathfrak r_{C_0R_{\mathrm{el}}}(D_{\mathrm{reg}}-D_{\mathrm{poly}}-D_{\mathrm{quint}})
                     &\le C_m P T^{93/64}.
\end{align*}
Indeed take the spacetime mean of the failure
coefficients of \eqref{eq:onefail}. For the norm
at a prescribed exterior cell the sum over all
physical sites with time average costs
\[
 \mathfrak r_{C_0R_{\mathrm{el}}}(D_{\mathrm{reg}}-D_{\mathrm{good}})
 \le \frac{N}{M^2 A_{\mathrm{el}}}\,
                \exp(-F^2/P).
\]
Here $L_x$ dominates the diameter of the remaining
monomial. Charge excludes a constant. The right
side is smaller than every power of $T$, since
$\log(P)=O(\ell_T^{1/4})$ and $F=\exp(\ell_T^{1/3})$.
Use \eqref{eq:goodprobeerr}, \eqref{eq:proberesidue}
and \eqref{eq:probequint} at $R_{\mathrm{el}}=T^{-1/64}$.
Setting additional exterior sites to zero after
the differentiation just deletes their monomials. The
coefficients involving active stars are separate
and have \eqref{eq:onestar}. In particular this
estimate for a letter carried by a star does
not remove the absence tests on the ordinary
terms, or the possibility that the leading
linear letter later joins an ordinary star.
Neither the low Gaussian integral nor the
angular projection has yet been performed in
\eqref{eq:fullprobe}.

\needspace{7\baselineskip}

\subsection{The sign of the leading contribution}\label{loc:12.7}

\subsubsection{The flat mean in the angular measure}

We estimate the leading amplitude of the physical
observable, with its normalization unchanged. Charge alone
would not suffice. For instance $n_i-n_{i+e_1}$ has
charge one and vanishes on taking the uniform mean.
We need an error small compared with $A_{\mathrm{el}}\sqrt u$
in the units of \eqref{eq:probeunits}, with $h=h_{\mathrm{e}}$.
Here $u=m+o(1)$ is the radial parameter and $n_i$ is the
unit direction. It suffices to do this calculation on
the equal cells $M=nB$. We will use the common limit
of the spatial averages in Section~\ref{sec:paircorr} only after taking
the large-volume limit at fixed parameters.

For clarity fix the allocation of the two position
insertions before making any estimates. Write $m_i$ for
the flat mean over the $n^2$ sites of the cell $C_i$,
of area one in cell coordinates. Use $n_i^\varepsilon$
for the character with the charge of the letter under
consideration. The coefficients $\alpha_M^\varepsilon$
are $\alpha_M$ for the letter in \eqref{eq:fullprobe}
and its conjugate for the other. In the high logarithm
at fixed stars, replace the single regular coefficient
at a prescribed site $x\in C_i$, divided by $A_{\mathrm{el}}$,
by the sum of
\begin{equation}\label{eq:splitmean}
  A_{\mathrm{el}}^{-1}D_{\varnothing,x}
       -\alpha_M m_i f^- ,
   \qquad
       \alpha_M\one_{i\notin\mathcal B}m_i\phi^-
\end{equation}
and use the reversed rule on the adjoint. Here $\phi$
is the full field before filtering. Keep every coefficient
with an active star and the entire mixed coefficient in
the logarithm. This is an identity on the support of
$T_\sigma$ in Section~\ref{loc:11.5}, since there
$f=\one_{\mathcal B^c}\phi$. It is made before expanding
the complements of the unprotected tests. To check the
contact, let $L$ be the high logarithm in the star
algebra with both letters in these units. For commuting
square-zero $t_1,t_2$,
\[
 [t_1t_2]\exp L=\e^{L_0}(L_{12}+L_1L_2).
\]
In each $L_j$ split only the coefficient with empty
star set. Keep all four products of the two summands
when both coefficients have empty star set. This leaves
$L_{12}$ unchanged, including $B_{\emptyset,12}$ in
the same units. The identity precedes extraction of the
full star set and holds also at coinciding sites. Each
summand has its own extension off the partition support.

On taking the uniform mean of the first term of
\eqref{eq:splitmean}, collect equal exterior monomials
before any moduli. The anchor $x$ is not an extra
exclusion site. The monomial determines its tests and
its treatment under the two Gaussian integrations.
The result is precisely $D_{\mathrm{reg}}$ in
\eqref{eq:fullprobe}, since
$M^{-2}\sum_x m_{i(x)} f=N^{-1}\sum_i m_i f$.
Use explicit covered local paths for the second term.
Its part depending only on the angle at $i$ is multiplied
into the angular gas after the Gaussian integrations.
A term of this type is compatible with every unmarked
configuration. If $i$ already belongs to one of its
disjoint activities, multiply that activity by the
term. Otherwise use the singleton $i$. With two such
factors apply the rule on the actual product. If just
one is free, construct the gas with the other letter first,
allowing the activity at $i$ to be marked already. At
the same free site keep $n_i n_i^{-1}=1$ as a singleton
with both labels. It is not the contact generator.
This avoids assigning
a fictitious fluctuation or a radial occupation to an
angular character.

For one letter let $z_{Y;{\mathrm{av}}}$ be a majorant
after averaging, dividing also by $\sqrt u$, and
removing the allowance in \eqref{eq:angularcost}.
Use $t_Y$ as in \eqref{eq:tworow}. For a subseries
of these coefficients write
\[
 \mathfrak b(z)=N\sup_i\sum_{Y\ni i}
     \e^{\kappa_0|Y|} H_1^{t_Y\one_{t_Y>1}}
        (1+\operatorname{\sysr{diam}}Y)^3 z_{Y;{\mathrm{av}}} .
\]
Here $\kappa_0>0$ is a reduced multiple of $d_u$.
The free choice of $H_1$ is made after fixing the cold
compact interval. On a single connected piece the
electric charge is prescribed. A factor growing with
the upper end of that interval must be avoided there.

\begin{proposition}\label{prop:lowletter}
Under the hypotheses of Propositions~\ref{prop:unmarked},
\ref{prop:angularmarks}, \ref{prop:regularsignal} and
\ref{prop:exceptionalsignal}, the angular coefficients
with the convention \eqref{eq:splitmean} still satisfy
the fixed-temperature estimates for one and two
physical letters. The single uniform letter divided by
$A_{\mathrm{el}}\sqrt u$ has the free singleton terms
$\alpha_M^\varepsilon n_i^\varepsilon/N$ and a remainder.
For some $\kappa_1>0$ the remainder satisfies
\begin{equation}\label{eq:lowletter}
 \mathfrak b(z_{\mathrm{rem}})
   \le C_{d,\delta}u^{-1/2}
                  + C_{m,H_1} P T^{\kappa_1}.
\end{equation}
The first term can be taken to consist only of connected
local pieces, independently of $H_1$. The singleton
terms here are the cases with $i$ unoccupied before
insertion. More precisely, for the part of the second
term of \eqref{eq:splitmean} coming from $m_i-Q_i$,
the right hand side of \eqref{eq:lowletter} can be
multiplied by $\delta_\eta=\|\one_{C_i}-\eta_i\|_2$.
Here $Q_i$ is the prescribed average of Section~\ref{loc:9.4} and
the norm uses the fine mesh measure in cell units.
\end{proposition}
\begin{proof}
\emph{The local difference.}
Write $x_j$ for the radial variable, so $w_j=(\sqrt u+x_j)n_j$.
For the second term in \eqref{eq:splitmean} suppress the
component and its coefficient. Write $r_i=\one_{C_i}-\eta_i$
with the density extended by zero off the cell. Since
$\int_{C_i}\eta_i=1$ and the cell has area one,
\[
 \delta_\eta^2=\|\eta_i\|_2^2-1\le\|\eta_i\|_\infty-1\le C\rho,
 \qquad m_i-Q_i=\delta_\eta d_i,\qquad
 d_i v=\pairing{r_i/\delta_\eta,v}.
\]
Take $d_i=0$ if $\delta_\eta=0$. Thus $d_i$ kills
constants and has norm at most one on the cell in $L^2$.
By \eqref{eq:actualL} and \eqref{eq:changeh},
$\phi=E_\alpha w+\sqrt u\,l_{b^\sigma}+\xi-h_*$.
Since $QE_\alpha=I$ and $l_{b^\sigma},\xi,h_*\in\ker Q$,
we have the pointwise identity
\begin{equation}\label{eq:flatshift}
 \begin{split}
 \frac{\one_{i\notin\mathcal B}}{\sqrt u}m_i\phi
    &= n_i-\one_{i\in\mathcal B}n_i
       +\one_{i\notin\mathcal B}\biggl[
          \frac{x_i n_i}{\sqrt u}+\delta_\eta d_i V_i\biggr],\\
 V_i&= E_\alpha(n-n_i\one)+l_{b^\sigma}
                +\frac{E_\alpha(xn)+\xi-h_*}{\sqrt u}.
 \end{split}
\end{equation}
Here $E_\alpha\one=\one$ by kinetic minimization.
The two tests of absence in the bracket stay at the
output. The unrestricted $n_i$ has no such test.
Its products with an already present activity have
the small row \eqref{eq:angularrow} after summing
$i\in Y$ for a factor $|Y|$. A fixed reduction of the
size exponent pays this factor. For the diameter and
piece costs use the bound following \eqref{eq:testrow}
on electronic sets and the local size on connected
classical sets.

We estimate the $d_i$ insertion with $\delta_\eta$
outside all sums. Its deterministic outputs cost at most
their local $L^2$ norm. The stationary extension of a
constant unit direction is that same
direction by Lemma~\ref{lem:boundedcentre}. Thus
$l_{n_i\one}=0$. At each output subtract from each
tree for $l_{b^\sigma}$ its value with every leaf
equal to $n_i$. These subtractions sum to zero.
In $E_\alpha(n-n_i\one)$ use the difference at the
input of each column. Telescope one changed leaf at a
time. For a path $\gamma_{ij}$ within the filled tree
from the output to the changed leaf,
\[
 |b^\sigma_j-n_i|
      \le |x_j|/\sqrt u+\one_I(j)
              +\sum_{e\in\gamma_{ij}}|n_{e+}-n_{e-}|.
\]
This follows from nonexpansiveness of the radial
projection, which fixes the unit circle, and from
$b^\sigma_j=0$ on $I$. Keep the test of $I$ also in
the other leaves. The same estimate with only the
last term applies to $n_j-n_i$. A product difference
can be taken on the real components and then projected
to its original charge by common rotation, with cost
at most one. All other leaves are bounded by $3/2$.
The choices of leaf and of path edge, the length cube
and the sum over possible output cells for a root
inside the tree cost at most a polynomial in the
vertex count and the total filled length, apart from
a fixed base per vertex. Reserve the exponential and
vertex weight of Lemma~\ref{lem:boundedcentre}. For
a root other than the output one may sum the output
within the disk of that length before the remaining
tree sum.

On a good edge reserve a fraction of the angular
allowance. This is possible by using, for instance,
half the allowed $\delta$ in the preceding estimates
with the corresponding strict choices of thresholds.
Since $|n_{e+}-n_{e-}|^2=2(1-\cos w_e)$,
\[
  |n_{e+}-n_{e-}|
           \exp[-\delta u(1-\cos w_e)/2]
                           \le C_\delta u^{-1/2}.
\]
Only one difference was selected. If this edge is bad,
its prescribed owner meets the path and belongs to
the group. The strict exterior bad-bond gain pays
$u^{-1/2}$ after retaining a reduced bad-bond allowance.
In a mandatory star neighbourhood use the star gain
below. No sum over bad edges independent of their
owners has been made.

\emph{Fluctuations and the common core.}
The local $x_i n_i$ and the radial terms from a changed
leaf or $E_\alpha(xn)$ each need one $|x_j|$, possibly
with $j=i$. In the exterior
use the exponents following \eqref{eq:zonerow}. Keep
$p_x=1+\epsilon/4$ and $p'=1+\epsilon/2$ for the
comparison and the returned form. In the remaining
$L^q$, $q=p_xp'/(p'-p_x)$, use $2q$ each for this
factor and the ordinary cover, fixing the small
exponential in Lemma~\ref{lem:cover} accordingly.
The radial marginal has bounded covariance at fixed
$d_u$, so this costs $C_{d,\delta}$ independently of $u$.
This step cannot be replaced by a uniform bound on the
ordinary domain. Even $x_j=\eta\sqrt u/2$ there would
lose the desired gain.

For the remaining read, the reference Gaussian in
\eqref{eq:massfree} gives exactly
\begin{equation}\label{eq:flatnoise}
 \mathbb E[(m_i\xi)\overline{(m_j\xi)}]
    = c_\nabla^{-1}\pairing{r_i,G_\alpha r_j},\qquad
 \mathbb E[(m_i\xi)(m_j\xi)]=0 .
\end{equation}
Indeed $m_i\xi=\pairing{r_i,\xi}$ and the complex law is
proper. The first entry costs at most
$C\delta_\eta^2\e^{-c\dist(i,j)}$ by \eqref{eq:shiftlap}
on the normalized source. In particular the variance
of the flat mean of this noise over the whole torus
is at most $C\delta_\eta^2/N$ by summation. The diagonal
entry is strictly positive for nonconstant $\eta_i$.
The test $\one_{C_i}-\eta_i/\|\eta_i\|_2^2$ belongs to
$\ker Q$ and has positive flat integral, and the compressed
covariance is positive definite there.

We use only the single-cell moment in the interacting
estimate. In Lemma~\ref{lem:common} take it under the
standard exterior law of $Z$ after extracting the density
on the comparison circles. Whitening in its own marginal
is a coisometry, so $\|d_i\xi\|_p\le C\sqrt p$ for $p\ge2$
by the Gaussian integral. In the $p_\xi=2$ comparison
use $L^4$ for this read and $L^4$ for the remaining
exterior product, fixing the Wick exponent before $d_u$.
This read occupies its own cell. Retain any unreplaced
$H_i$ there as $1+h_i$ in \eqref{eq:division} with its
actual input trees. The reference variance alone would
not estimate a normalized interacting coefficient.

A read in the core region, a change of $b$ on
$I$, the explicit hole term in \eqref{eq:flatshift}
or a term of $h_*$ meets a mandatory star collar.
For $h_*$ it is the output of the column that is in
the collar. Keep the path to its remote end. An
ordinary exterior endpoint of $E_\alpha(xn)$ alone
forces no star. On the inner plateau the cancellations
in the potential and its tests precede this estimate
as in \eqref{eq:changeh}.
For $h_*$ keep the projected columns of
\eqref{eq:changeh} and their paths. On the bounded
part they have summable norms by
Lemma~\ref{lem:boundedcentre}. Any unbounded exterior
endpoint is paid as above. Inside use, for the single
extra read, the inequalities
\[
 |x_j|\le C T^{-\nu/2}\e^{T^\nu x_j^2},\qquad
|d_i\xi|\le C(1+\ell_T)^{1/2}s^{-1}
                  \exp\biggl(\frac{s^2\|\xi\|_{2,i}^2}{1+\ell_T}\biggr)
\]
with $\nu$ as in Lemma~\ref{lem:tilt} and
$s=s_{\mathrm{rad}}=\min(s_*/2,(1+\ell_T)^{-1})$. These
charges fit a fixed enlargement of its common form
at the original sites. The trace and norm conditions
there have slack for this enlargement. Thus the
extra scalar is at most polynomial in $1/T$ for
fixed $m$. No higher power of a hole coefficient
enters the comparison in Proposition~\ref{prop:angles}.
Use a fixed fraction of the gain per occupied star
in Proposition~\ref{prop:starrow}. In particular
this argument works when the letter itself belongs
to a regular factor and the star coefficient is an
unmarked one. The test which forced the meeting has
to remain in the support. A star in a disjoint
component would supply no such bound.

\emph{Electronic incidences and attachment.}
For the first part of \eqref{eq:splitmean}, use
\eqref{eq:fullprobe} at $C_0R_{\mathrm{el}}$ with $C_0$
chosen after $H_1$. Each exterior slot costs at most
$C_mR_{\mathrm{el}}$ with the length reserve for the
smooth reads of Section~\ref{loc:10.6}. Keep the tests of absence
on these same slots. Each is incident on at most
one local piece before attachments. This pays the
extra $H_1$ per piece and the degree reserves.
For an active star letter use the second rooting in
\eqref{eq:onestar}, with the factor $N/M^2$.
The number of pieces is at most $|\gamma|+b(P')$,
paid by the spare power in $W(P',\gamma)$.
This leaves the exponential gain there with an
enlarged $P$. The pure white failures already obey
\eqref{eq:onefail}. The use of $N$ here compensates
the mean exactly once.

For precision, in the two Gaussian expansions a
linear local read is an insertion wherever it reads a
random variable. Include the input paths and any tests
on the output, and use only the reached cells in
each list of the proof of Proposition~\ref{prop:unmarked}.
The costs for a prescribed output in the uniform
mean carry $1/N$. The same bounds hold with a
prescribed site anywhere in its support by the
length argument above. Use the actual occupied
sets for the two Cauchy coefficient extractions.
After those estimates one may sum the attachments
as follows. Work separately in each of the preceding
classes with its row cost before recovering any star
gain, allowing even $D=C_m T^{-c}$ on the core.
Give a term of row $D/N$ containing
the letter a formal square-zero multiplier of
weight $\lambda_0 N/D$. Take $\lambda_0>0$ small
enough for Lemma~\ref{lem:attach} at each of the
finitely many passes, leaving the same strict
ordinary inequalities. This is possible since the
link rows are fixed before $u,T$ and the ordinary
decorations in \eqref{eq:division} have already
been summed with a spare length exponent. Keep
the multiplier in subsequent passes, reducing
$\lambda_0$ by fixed factors if necessary. Removing
it costs $C D/N$ in the final rooted sum, including
roots on a decoration.

To restrict this count to a connected group
containing an unmarked star, increase its initial
star weight first by an exponential using a fixed
fraction of the reserved $T^{-1/32}/P$ per failed
cell. This still satisfies the same hypotheses.
Recover at least one such gain in the restricted
sum, which absorbs the polynomial losses above.
Similarly retain a fraction of the electronic
powers of \eqref{eq:angularrow} before summing.
These pay the additional disconnected pieces
even when the only electronic object belongs to
an attachment, and leave $T^{\kappa_1}$ for
some $\kappa_1>0$. The diameter cube is paid by
the local length reserve and the incidence moments
as after \eqref{eq:testrow}. The complementary
groups have one connected support and use only the
local estimates with fixed constants. Restoring
$\delta_\eta$ on the $d_i$ terms proves both bounds
in Proposition~\ref{prop:lowletter}.

Finally, at prescribed $x$ and fixed $T$, the two added
cell means have support in its own cell before extending
the local inputs. The saturated mean uses a bounded
read and the unsaturated one uses just the linear
estimates above. For two positions use $L^8$ for
each extra exterior fluctuation and $L^4$ for the
remaining product. On the radial side use $4q$ for
each extra radius and $2q$ for the cover. The core
requires only a fixed enlargement of its common form
even for two reads of the same coordinate. In particular
a contraction in \eqref{eq:flatnoise} belongs to the
product term of \eqref{eq:physicalmarks} transported to the angular integral. It creates
no additional logarithmic contact.

When joined, the two positions are linked by the
actual union, with their local paths retained. For
each added mean, summing the microscopic anchor at
a fixed output cell costs $n^2$, even for two labels
in one cell with this factor charged twice. This is
a fixed-temperature cost. For the other factors use
\eqref{eq:markedstar} with the original physical
anchors. Thus the third-moment
argument of \eqref{eq:tworow} applies with either allocation.
The new representative of a physical position is in its own cell.
For a singleton with no other slot use that very cell as root.
For two representatives on the same cell the bound uses $n^4$.
This proves the requisite row before fixing the physical positions.
At fixed positions use the summation over the root in
Section~\ref{sec:paircorr}. The scalar contact is unaltered.
Both terms in the splitting transform with the charge of the
insertion and the added mean is independent of its time.
\end{proof}

\clearpage

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Part IV — The infrared analysis}
{\centering\Large\bfseries Part IV — The infrared analysis\par}
\medskip

\section{Spin waves and vortices}\label{loc:13}\label{sec:waves}

There are two reasons why the angles at distant cells may differ
appreciably even if most neighbouring angles are close. Many small
increments can add up along a path. There is also the possibility
that, on going round a closed path, the angle makes a whole turn.
To see the effect of the first phenomenon we shall temporarily use
a real field. We shall then recover the compact integral of
Theorem~\ref{thm:angular}, including the configurations with
nonzero circulation.

\needspace{7\baselineskip}

\subsection{The Gaussian approximation}\label{loc:13.1}

Let $\nabla$ denote the forward difference on the cell torus
with unit spacing. Use counting measure, with one positive
orientation for each bond. Take a translation and square invariant
positive matrix $A$ on bonds satisfying \eqref{eq:fixedslope}
below. Let $\mathcal K=\nabla^*A\nabla$ and $K>0$. The distinction
between $\mathcal K$ and $K$ will be useful. The former contains
the momentum dependence of the quadratic form, the latter is
a number to be determined.

\begin{lemma}\label{lem:spinwave}
On the orthogonal complement of the constants take the real
Gaussian probability proportional to
$\exp(-K\langle\varphi,\mathcal K\varphi\rangle/2)$. Then
\[
 \mathbb E\,\e^{\ii(\varphi_x-\varphi_y)}
    =\e^{-V_B(x-y)/K},\qquad
 V_B(z)=\frac1{B^2}\sum_{p\ne0}
             \frac{1-\cos(p\cdot z)}{\mathcal K(p)} .
\]
\end{lemma}
\begin{proof}
The covariance is $K^{-1}\mathcal K^\dagger$, the inverse being
zero on constants. The test $\delta_x-\delta_y$ is orthogonal
to constants and its squared Fourier modulus is
$2(1-\cos(p\cdot(x-y)))$. The characteristic function of a
centred real Gaussian is the exponential of minus half its
variance.
\end{proof}

\begin{proposition}\label{prop:gaussianpower}
For $t$ the shortest Euclidean distance from $z$ to zero on the
cell torus,
\[
 V_B(z)=\frac{\log(1+t)}{2\pi c_\nabla}+O_R(1).
\]
In particular the Gaussian correlation is comparable to
$(1+t)^{-1/(2\pi Kc_\nabla)}$ uniformly in $B$ at fixed $K$.
\end{proposition}
\begin{proof}
At zero momentum $\mathcal K(p)=c_\nabla |p|^2+O_R(|p|^4)$
by finite range and reflection symmetry. Away from zero it is
bounded below on compact subsets of the momentum torus.
For bounded $t$ use $1-\cos v\le v^2/2$. Otherwise cut off
smoothly below $d=C/t$ with $C$ large enough that $d>8\pi/B$.
The omitted part costs $O(t^2d^2)$. On a dyadic annulus of
radius $a\ge d$ the error of replacing the nonoscillating sum
by its integral is $O_R(1/(Ba))$, by the gradient bound
$C_R a^{-3}$, including the cutoff. The errors sum to $O_R(1)$.
Integrating the leading term in polar coordinates with measure
$\dd^2p/(2\pi)^2$ gives the logarithm.

In the oscillating sum choose a coordinate with
$t/\sqrt2\le |z_i|\le B/2$. Summation by parts costs at most
$CB/t$, since the phase changes by $2\pi z_i/B$ at a mesh step.
The normalized sum of absolute first differences is bounded by
$C_R\sum_{a\ge d}1/(Ba)\le C_R/(Bd)$ on the same dyadic annuli.
This proves the assertion.
\end{proof}

In particular the variance of a difference is unbounded on growing
tori. A uniform expansion of the exponential in the angle itself
would miss the effect we have just calculated.

\needspace{7\baselineskip}

\subsection{Compactness of the angular variable}\label{loc:13.2}

Use the pair twist of \eqref{eq:twist} and write
$\Phi=\phi e_1/B$. On equal cells the integral of the microscopic
connection between consecutive centres is precisely the corresponding
component of $\Phi$. On rectangles choose the flat representative
of Section~\ref{loc:15.4} with the same property. Let $\nu$ be an
integer on each oriented bond, antisymmetric on reversal, and put
\[
        U_\nu=2\pi\nu+\Phi,\qquad w=\nabla\theta+U_\nu .
\]
Choose a nonnegative smooth $\chi_a$ supported on
$[-\pi-0.3,\pi+0.3]$ with $\sum_{j\in\Z}\chi_a(t+2\pi j)=1$,
by dividing a bump positive on $[-\pi,\pi]$ by its periodization.
With $G$ as in \eqref{eq:bondtests} set $g=\chi_aG$ and
$h=\chi_a(1-G)$. For the bad bonds $\mathcal B$ the lifted weight is
\[
 T^\uparrow_{\mathcal B}(w)=\prod_{b\notin\mathcal B}g(w_b)
                                      \prod_{b\in\mathcal B}h(w_b).
\]
Summing in $\nu$ gives the original partition by periodicity,
separately for every $\mathcal B$. Thus we have introduced no
approximation to the interaction.

A common rotation by $\alpha$ multiplies a product
$\prod n_j^{\sigma_j}$ by $\exp(\ii\alpha\sum_j\sigma_j)$.
Haar integration kills the product unless $\sum_j\sigma_j=0$.
This condition on the whole product allows two distant factors
with opposite nonzero charges. It is independent of the circulation
of $w$.

\needspace{7\baselineskip}

\subsection{Integer currents and vorticity}\label{loc:13.3}

Each term in the lifted sum carries an integer field $\nu$.
Replacing the site representatives by $\theta+2\pi g$ for an
integer function $g$ leaves $w$ unchanged after the reindexing
$\nu\mapsto\nu-\nabla g$. We first determine the local information
invariant under this change.

Write $\mathcal C w$ for the oriented sum around each plaquette,
starting with the positive horizontal side. Thus
$\mathcal C w=2\pi q$ with $q=\mathcal C\nu$ and $\sum q=0$.
On the support of the partition,
\begin{equation}\label{eq:curls}
 q_p=0\ \text{if all four bonds are good},\qquad |q_p|\le2
                                    \ \text{otherwise}.
\end{equation}
Indeed $8\omega_0<2\pi$ and $4(\pi+0.3)<6\pi$. Keep this
restriction also when expanding $g=1+(g-1)$. Two sets sharing
an incident plaquette must be grouped so that the test is
made just once.

\needspace{7\baselineskip}

\subsection{Winding numbers}\label{loc:13.4}

A horizontal circuit at a fixed height may go once around the
torus without bounding a set of plaquettes. Hence the plaquette
charges alone cannot specify the integer field modulo gradients.
There are two further integers.

\begin{lemma}\label{lem:periods}
Every integer $q$ of sum zero has an integer primitive $\nu^q$
of curl $q$. Modulo integer gradients the primitives are indexed
by $p\in\Z^2$. For the representative $\nu$ with the two seam
currents of strengths $p$ added to $\nu^q$,
\[
 B^{-1}\sum_x\nu(x)=p+\omega(q),\quad
 \omega(q)=B^{-1}\sum_x\nu^q(x)
  =B^{-1}\Big(\sum_x x_2 q_x,-\sum_x x_1 q_x\Big)\pmod{\Z^2}.
\]
\end{lemma}
\begin{proof}
Route the charges on a dual spanning tree towards one vertex.
Neutrality supplies the equation at that vertex. The corresponding
signed flows across the primal bonds give $\nu^q$. The difference
of two primitives is closed. Subtract its periods times the
currents equal to one on the bonds crossing the corresponding
seams. Path integration from a fixed vertex now gives a single
valued integer function since the integrals around all plaquettes
and both generators vanish. A seam has $B$ bonds. Finally sum
$x_i\mathcal C\nu^q$ by parts, discarding multiples of $B$ at
the seams.
\end{proof}

Even a pair of neighbouring opposite vortices can shift the
harmonic energy. The horizontal unit bond at the origin in
Figure~\ref{fig:periods} has
$q=\delta_0-\delta_{-e_2}$ and $\omega_1=1/B$ modulo one.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/13-periods.pdf}
 \caption{The horizontal unit bond has opposite circulations on the two
adjacent squares. Translating it along a whole vertical seam
cancels the circulations but leaves a horizontal period. The top
and bottom rows on the right are identified.}\label{fig:periods}
\end{figure}

\needspace{7\baselineskip}

\subsection{Decomposition of the angular field}\label{loc:13.5}

We now specify $A$. On a square containing no bad endpoint
the bond field has a primitive. Replace each chord by the
square of its lifted increment, keeping the paths of
\eqref{eq:boxes} up to length $R$. Lemma~\ref{lem:fixedslope}
in Section~\ref{loc:13.6} organizes these terms into positive
local forms $A_i$ with sum $A$. The missing forms and the
small correction fixing $A(0)=c_\nabla I$ are kept in the
interaction. In particular $A$ is the same periodized matrix
for every sufficiently large side, including the sides with
exceptional lines.

At nonzero momentum let $d=(\e^{\ii p_1}-1,\e^{\ii p_2}-1)^{\mathsf T}$
and $r_p=(-d_2,d_1)$ be the symbols of $\nabla$ and $\mathcal C$.
The orthogonal projections in the $A$ scalar product are
\[
 P_L=\nabla\mathcal K^\dagger\nabla^*A,\qquad
 P_T=(\operatorname{\sysr{adj}} A)\mathcal C^*\mathcal K^\dagger\mathcal C,
 \qquad P_Hw=N^{-1}\sum_x w(x).
\]
Indeed $r_p(\operatorname{\sysr{adj}} A)r_p^*=d^*Ad$ and $r_pd=0$,
so the first two are complementary rank-one projections
off zero. The adjugate acts on the two by two symbol.

\begin{proposition}\label{prop:unfold}
Put $g_\nu=\mathcal K^\dagger\nabla^*A\nu$ and set
\[
 w_0=\nabla\varphi_0+2\pi(P_T+P_H)\nu+\Phi,\qquad
 n_j=\e^{\ii\alpha+\ii\varphi_{0,j}-2\pi\ii g_\nu(j)} .
\]
Define, subject to \eqref{eq:curls},
\begin{equation}\label{eq:Pzero}
 \mathcal P_0=\sum_{\mathcal B}T^\uparrow_{\mathcal B}(w_0)
  \e^{K\langle w_0,Aw_0\rangle/2-u\mathcal A_{\Omega_0}(a;n)}
             \sum_{\mathcal P}\prod_{Y\in\mathcal P}z_Y(a,n;t).
\end{equation}
Then with the probability of Lemma~\ref{lem:spinwave},
\begin{align}
 Z_M(a;t)&=Z_{\mathrm{vac}}^{(0)}
 \sum_{\sum q=0}\sum_{p\in\Z^2}
 \e^{-K\langle U_\nu,A(P_T+P_H)U_\nu\rangle/2}
 \int_0^{2\pi}\frac{\dd\alpha}{2\pi}
                    \mathbb E_{\varphi_0}\mathcal P_0 ,
                                \label{eq:liftedwave}\\
 Z_{\mathrm{vac}}^{(0)}
 &=\mathcal V_M(a)\e^{B_\emptyset(t)}
       \sqrt N(2\pi)^{1-N}
       \det{}'\!\biggl(\frac{K\mathcal K}{2\pi}\biggr)^{-1/2}.
                                  \label{eq:vacwave}
\end{align}
\end{proposition}
\begin{proof}
Pin the integer primitive of a gradient at one site and use
relative angles there. Summing over gradients unfolds the $N-1$
relative angles onto $\R^{N-1}$ exactly once. Projecting the
pinned coordinates onto the mean-zero hyperplane has Gram matrix
$I-\one\one^{\mathsf T}/N$ in dimension $N-1$, of determinant
$1/N$. This gives $\sqrt N$ in the inverse change of variables.
Absorb the mean into $\alpha$. Translate the remaining real
variable by $2\pi g_\nu$ to remove $P_L\nu$. This explains the
minus sign in $n_j$. Multiply and divide by the Gaussian weight.
Orthogonality and the $N-1$ factors $(2\pi)^{-1}$ give
\eqref{eq:liftedwave} and \eqref{eq:vacwave}. At fixed $B$ only
finitely many lifts occur on the original support for bounded
twists, so the identities hold through both derivatives.
\end{proof}

A change of primitive by an integer gradient $\nabla l$ changes
$g_\nu$ by $l-\bar l$, removed by a shift of the Haar angle.
A change by a seam current reindexes the sum over $p$. As a check,
omit the interaction $\mathcal P_0$, take $q=0$ and sum over all
periods at zero twist. Since $\nabla g_\nu=\nu-p/B$, the normalized
two-point function of the directions in this Gaussian test equals
\[
 \e^{-V_B(z)/K}
 \frac{\sum_{p\in\Z^2}\e^{-2\pi^2 Kc_\nabla|p|^2}
                    \cos(2\pi p\cdot z/B)}
      {\sum_{p\in\Z^2}\e^{-2\pi^2 Kc_\nabla|p|^2}} .
\]
This test already distinguishes the harmonic sum from the
fluctuations of zero mean.

\needspace{7\baselineskip}

\subsection{The interaction between vortices}\label{loc:13.6}\label{app:e1}

The quadratic cost in \eqref{eq:liftedwave} is
\[
 2\pi^2 K\langle q,(\det A)\mathcal K^\dagger q\rangle+
 \frac{Kc_\nabla}{2}|2\pi(p+\omega(q))+\phi e_1|^2 .
\]
This follows from $A\operatorname{\sysr{adj}} A=(\det A)I$.
The first term couples charges at all distances. Its full
value cannot be used to sum the integers since part of the same
quadratic form occurs with the opposite sign in \eqref{eq:Pzero}.

\begin{estimate}\label{est:coreswave}
Take $B\ge8R$ and $K$ close enough to $2u$ for the margins of
Proposition~\ref{prop:entrydebt}. A fixed positive fraction of
the first shell energy remains
available after Gaussian integration and the translations used
for differentiation. For $b$ bad bonds, summing the plaquette
charges on their incident plaquettes with this fraction costs
at most $(1+C\e^{-cK})^{2b}$.
\end{estimate}
\begin{proof}
The first shell kernel is $\mathfrak f_0$ of \eqref{eq:wavepoly}.
By \eqref{eq:originF} and \eqref{eq:fixedslope},
$4\pi^2\langle q,(\det A)\mathfrak f_0 q\rangle\ge c\sum q_x^2$.
Proposition~\ref{prop:entrydebt} gives a strict upper bound on
the quadratic returned to the integrand, also at deleted bonds.
Apply \eqref{eq:wavegain} and Lemma~\ref{lem:firstwhite} to
retain a fraction of $1-\tau>0$. There are at most $2b$ distinct
incident plaquettes. Dropping neutrality increases the sum of
the majorants and the one-plaquette sum is bounded by
$1+2\e^{-cK}+2\e^{-4cK}$.
\end{proof}

At later integrations a small component of nonzero total
circulation, once concentrated at a representative site, gains
$l^{-\pi Kc_\nabla/4}$ per isolated step of ratio $l$
by Lemma~\ref{lem:translatedgain}. This is the additional cost
of keeping an uncompensated vortex separated from the others.

We now construct the bond matrix used above. The
positive decomposition will have to serve two purposes. It
allows us to delete the terms meeting a bad endpoint and it
gives a local bound that can be transported through all the
integrations. We use the counting measure on the cell lattice.

Use positively oriented edges of the cell lattice, one per
unoriented edge, with counting scalar product. A bond field
changes sign on reversal. Write $\nabla$ for the forward
difference with unit spacing and $\mathcal C$ for the
plaquette circulation, with symbols
\[
 d=(\e^{\ii p_1}-1,\e^{\ii p_2}-1)^{\mathsf T},\qquad
                  r_p=(-d_2,d_1).
\]
Here $p\in(2\pi/B)\Z^2$ modulo $2\pi$. Let
$\lambda=\nabla^*\nabla$. The notation $R$ below refers to
the truncation of the paths of \eqref{eq:boxes}, with
$R\ge 2r$ fixed independently of the side.

\begin{lemma}\label{lem:fixedslope}
Use Lemma~\ref{lem:boxes} with $\nu=C\rho<1/8$ in
the bound $K^Q\ge(1-\nu)D_Q$, and $r$ sufficiently large.
There is a translation and square invariant real bond
matrix $A$, obtained by periodizing a fixed range-$O(R)$
matrix, such that
\begin{equation}\label{eq:fixedslope}
  \tfrac12 I\le A\le C_r I,\qquad A(0)=c_\nabla I,
       \qquad \mathcal K=\nabla^*A\nabla .
\end{equation}
The zero in $A(0)$ denotes zero momentum. Its entries
are exponentially summable uniformly in $R$. Write
$A$ as a sum of positive semidefinite local forms.
Delete a form if its footprint touches $S_b$ and call
their sum $A_{\mathrm{del}}$. On surviving bonds and on
fields which are gradients on each surviving square,
the short quadratic of \eqref{eq:boxes}, through
length $R$, is
\begin{equation}\label{eq:deleted}
  \pairing{w,(A-A_{\mathrm{del}})w}+D_{\mathrm{extra}}(w)
               -\Delta_R\sum_{b\subset\Omega_0}w_b^2
               +I_{B,R}(w).
\end{equation}
Here $D_{\mathrm{extra}}$ is diagonal, nonnegative, within
$O(R)$ of the deleted sites, and zero without deletions.
One has $|\Delta_R|\le C_r\e^{-cR}$ and $I_{B,R}$ is
a sum on the retained paths with coefficient bounded by
$C_r\e^{-c B}$ per path for $B\ge8R$. Every surviving
bond has a separate term at least $w_b^2/2$ in $A-A_{\mathrm{del}}$.
\end{lemma}
\begin{proof}
\emph{The infinite-volume coefficients at fixed mesh.}
Use the same cell constraints on the plane. The inverse
of $\mathcal L_\alpha$ in Section~\ref{loc:9.7} exists there by the
same coercivity on finite-support functions and completion.
For the exponential estimate use bounded truncations
of the smoothed distance, with the same difference
bounds, and then let the truncation increase. This gives
exponentially summable blocks of the inverse between
local tests. Its image sum on the torus solves the
periodic inverse equation by locality and uniqueness.
The formula for $E_\alpha$ and the product defining
$K_\alpha$ thus give the exact image sum for the latter.
Equivalently in the product one fixes one translate
and sums the relative translates by absolute convergence.
In particular its entries for displacements through
$R$ differ from the plane entries by $C\e^{-cB}$.
The free square forms are the same in both calculations.
Taking the limit at fixed displacement in Lemma~\ref{lem:boxes}
gives plane path coefficients $t_\gamma^\infty$ with
$|t_\gamma^\infty|\le Cr^{-1}\e^{-c|\gamma|}$. The
original finite-torus coefficients on short paths equal
these plus the claimed image errors. Long paths, including
the periodic ties, keep their original finite-volume values.

The coefficient of $|p|^2$ in the plane minimum is
$c_\nabla$. To check the normalization, decompose the
fine field over one cell with boundary character $p$.
The $n^2$ waves of momenta $p+2\pi l$ modulo $2\pi n$
are orthonormal in mesh area $h^2$. If
$\widehat\eta(k)=h^2\sum_{x\ {\mathrm{in}\ cell}}\eta(x)\e^{\ii k\cdot x}$
in cell coordinates, Cauchy--Schwarz with equality
gives, for $p\ne0$ near zero,
\[
 K_\alpha(p)^{-1}
 =\sum_{l\ {\mathrm{mod}}\ n}
 \frac{|\widehat\eta(p+2\pi l)|^2}
 {\lambda_h(p+2\pi l)+\alpha\lambda_h(p+2\pi l)^2}.
\]
Indeed the constrained minimum for average one is
the reciprocal of the squared dual norm of the
average. For $|p|\le1$ the squared modulus of the
zero-mode numerator factor $\widehat\eta(p)$ is
$1+O(|p|^2)$ by averaging the cosine on two copies of
the cell. Also $\lambda_h(p)=|p|^2+O(h^2|p|^4)$.
Thus the $l=0$ term is $|p|^{-2}+O(1)$. For every
other term some component of $p+2\pi l$ has modulus
at least $2\pi-1$ after reduction modulo $2\pi n$.
The sine bound on $[-\pi/2,\pi/2]$ gives a uniform
lower bound on the denominator. The sum of numerators
is the squared mesh norm of the density by Parseval,
uniformly bounded. Restoring $c_\nabla$ proves
the assertion. The slope here is that of the plane
symbol, without differentiating a function given only
on the finite momentum grid.

\paragraph{The bond extension.}

On an $r$-square $Q$ project the internal bonds orthogonally
onto gradients and recover the primitive modulo constants.
Use the form $r^{-2}[K^Q-(1-\nu)D_Q]$ of this primitive.
It is positive with norm bounded by $C_r$, by the
finite-square Poincar\'e inequality. For an oriented path
denote its signed sum by $l_\gamma(w)$ and put
\[
 c_{\gamma b}=|t_\gamma^\infty|\,|\gamma|\,
                                  \one_{\{b\in\gamma\}} .
\]
Use the forms
\[
  t_\gamma^\infty l_\gamma(w)^2+\sum_b c_{\gamma b} w_b^2,
 \qquad
  \biggl(1-\nu\lambda_b^0-\sum_\gamma c_{\gamma b}\biggr)w_b^2,
 \qquad
  \lambda_b^0=r^{-2}\#\{Q:b\subset Q\},
\]
where the sums use the retained paths only. The first
form is positive by Cauchy--Schwarz. At a fixed bond
there are at most $C(1+j)^2$ paths of length $j$,
by counting displacements and placements of the bond.
Consequently the subtracted path sum is $O(1/r)$,
also with a small exponential in the length. These
forms, the projected squares and the single bonds
define $A^{(R)}$. They are square symmetric after
the stated path averages. Collecting the coefficients
of the full form on gradients gives exactly the
truncated plane quadratic, since a square contributes
back the fraction $\nu D_Q$ that was removed from
the single bonds. This also follows by writing
$K^Q-(1-\nu)D_Q=(K^Q-D_Q)+\nu D_Q$.

By symmetry $A^{(R)}(0)=a_R I$. To compare the two
possible orders of periodization and truncation let
$t(z)$ denote the full plane coefficient per unordered
pair before averaging paths, as in \eqref{eq:boxes}.
Use $\tfrac12\sum_x\sum_{z\ne0}$ for this pair sum.
Let $A_B^{(R)}$ on the plane use instead the short
coefficients lifted from the torus, with zero mode
$a_{R,B}I$. For $B>4R$ and $R\ge r$ there are no
ties on retained displacements. The image identity
above, also valid for the fixed square terms, gives
the lifted pair coefficient $\sum_{l\in\Z^2}t(z+Bl)$
for $0<|z|_1\le R$. On gradients the path sum
telescopes, the projections fix the bonds and the
two compensating diagonals cancel. Each displacement
therefore contributes its coefficient times
$1-\cos(p\cdot z)$ to the symbol. Comparing the
$p_1^2$ terms on the plane gives
\begin{equation}\label{eq:liftedpairs}
 c_\nabla-a_R=\tfrac12\sum_{|z|_1>R}z_1^2t(z),
 \qquad
 a_{R,B}-a_R=\tfrac12\sum_{0<|z|_1\le R}
                  z_1^2\sum_{l\ne0}t(z+Bl).
\end{equation}
A diagonal image has zero displacement in the
lifted stencil. The first difference is bounded
by $Cr^{-1}\e^{-cR}$. For the second one has even
\[
 |a_{R,B}-a_R|\le
 \sum_{x\in\Z^2}\e^{c|x|_1}
     \|(A_B^{(R)}-A^{(R)})(0,x)\|
 \le Cr^{-1}\e^{-cB},
\]
grouping orientations at their base site. Indeed
the first inequality uses the sum at zero momentum.
A path of length $j$ has at most $j$ placements
through a prescribed bond and $j$ choices of the
second bond. The change in either diagonal uses
$\big||t'|-|t|\big|\le|t'-t|$ and the same $j^2$
bound. Thus the row costs at most
$Cj^2\e^{c(j+2)}$ per unit coefficient change.
The images are distinct with $|z+Bl|_1\ge B|l|_1-R$.
Summing the exponential tail of $t$ gives the claim
for sufficiently small $c$, uniformly in the mesh.

Use the plane coefficients for the common matrix. Add
$\Delta_R=c_\nabla-a_R$ to the coefficient of every
single bond. The new coefficient is still at least
$1/2$ for the above choices. The resulting $A$
has \eqref{eq:fixedslope}. For $B\ge8R$ the short
displacements lift uniquely, and periodization
preserves the zero-momentum value. The constants
in the upper bound and exponential row follow
by summing the fixed squares and the path estimates.

For $b\subset\Omega_0$ put
$\lambda_b^\Omega=r^{-2}\#\{Q\subset\Omega_0:b\subset Q\}$.
After deletion the missing diagonal is
\[
   \nu(\lambda_b^0-\lambda_b^\Omega)
     +\sum_{\gamma\not\subset\Omega_0,\ |\gamma|\le R}
                    c_{\gamma b}\ \ge0 .
\]
The remaining single bonds contain the added $\Delta_R$.
Returning its negative and adding the actual image errors
times $l_\gamma(w)^2$ gives \eqref{eq:deleted}. There is
no evaluation of a projected primitive across deleted bonds.
\end{proof}

Assign each full local form equally to the sites of
its footprint, with endpoints included for every bond.
Write the result as $\sum_i A_i(w)=\pairing{w,Aw}$.
The single bonds and the same summation of paths give
\begin{equation}\label{eq:windowA}
  \tfrac14\sum_{b\ni i} w_b^2\le A_i(w)
   \le C_r\sum_{j:\,\dist(i,j)\le C R}
     \e^{-c\dist(i,j)}\sum_{b\ni j} w_b^2 .
\end{equation}
The lower bound uses the single bond coefficient
before division between its two ends. This decomposition
is independent of the locations of the bad bonds.
Choose $C_A\ge\|A\|$ uniformly as in \eqref{eq:fixedslope}
and use spectral calculus with $0\le v\le\pi/2$,
\begin{equation}\label{eq:wavepoly}
 \sin^2 v=\mathcal K/(8C_A),\quad
 Q_k=\biggl(\frac{\sin(\ell_k v)}{\ell_k\sin v}\biggr)^{16},
 \qquad E_k=Q_k-Q_{k+1},\qquad \mathfrak f_k=E_k/\mathcal K .
\end{equation}
The value of $Q_k$ at zero is one. The multiple angle
formula at integer ratio gives $0\le Q_{k+1}\le Q_k\le1$.
For odd $\ell$ the sine quotient is a polynomial of
degree $(\ell-1)/2$ in $\sin^2 v$, by expanding
$(\cos v+\ii\sin v)^{\ell}$. Thus $Q_k$ has degree
$8(\ell_k-1)$ and the polynomial division in $\mathfrak f_k$
gives range $O(R\ell_{k+1})$ in cells. Taylor expansion gives
\begin{equation}\label{eq:originF}
 \mathfrak f_k(0)=\frac{\ell_{k+1}^2-\ell_k^2}{3 C_A},\qquad
                   \mathfrak f_0\ge c/C_A .
\end{equation}
For the lower bound write $\ell=\ell_1\ge3$.
When $\ell v\le\pi/2$, the deficit of the squared sine
quotient from one is
$\ell^{-2}\sum_{a,b=0}^{\ell-1}(1-\cos(2(a-b)v))$.
Using $1-\cos t\ge 2t^2/\pi^2$ on $[-\pi,\pi]$ gives a
lower bound $c(\ell^2-1)v^2$. Otherwise
$\ell\sin v\ge\ell\sin(\pi/(2\ell))\ge\sqrt2$ and the
deficit is at least $1/2$. Raising the squared quotient
to the eighth power only increases the deficit.

At fixed representatives the retained fields and energies are
\begin{align}
  w_k&=\nabla\varphi_k+2\pi(Q_kP_T+P_H)\nu+\Phi,\qquad
   \operatorname{\sysr{Cov}}\varphi_k=K^{-1}Q_k\mathcal K^\dagger ,
                                                    \label{eq:retained}\\
  V_k&=\pairing{U_\nu,A(Q_kP_T+P_H)U_\nu},\qquad
  \mathcal E_k(q)=4\pi^2\pairing{q,(\det A)\mathfrak f_k q} .       \label{eq:waveenergy}
\end{align}
The real independent noise $\zeta_k$ of covariance
$\mathfrak f_k/K$ gives the normalized split
\begin{align}
 \varphi_k&=\varphi_{k+1}+\zeta_k\quad\text{modulo constants},
                    &V_k&=V_{k+1}+\mathcal E_k(q),\nonumber\\
 w_k&=w_{k+1}+\nabla\zeta_k+v_k(q),
                    &v_k(q)&=2\pi(\operatorname{\sysr{adj}} A)
                                     \mathcal C^* \mathfrak f_k q . \label{eq:wavesplit}
\end{align}
Indeed $P_T$ contains the inverse of $\mathcal K$ and
$A\operatorname{\sysr{adj}} A=(\det A)I$. The energy identity
uses the neutrality of the total $q$. Real Wick contractions
of two shell bonds are the entries of
$\nabla \mathfrak f_k\nabla^*/K$, with no complex factor of two.
In an integral with Haar angle one can use the entire
noise and absorb its mean in $\alpha$. Retain the polynomial
value \eqref{eq:originF} in the energy of individual lists.
Subtracting it on two distant pieces of respective sums
$h,h'$ introduces a cross term
$-8\pi^2(\det A)(0)\mathfrak f_k(0)hh'/N$ even beyond the range.

Thus in \eqref{eq:liftedwave} one may replace $V_0$
by $V_1$ and $\mathcal P_0$ by
$\e^{-K\mathcal E_0/2}\mathbb E_{\zeta_0}\mathcal P_0$
using \eqref{eq:wavesplit} inside. A second such operation
on this output gives $V_2$, a spent charge kernel
$4\pi^2(\det A)(1-Q_2)/\mathcal K$ and the sum of the
two independent waves. For a nonzero mean-zero scalar
test $f$, the exact retained fraction of its Gaussian
variance, however large, is
\[
  \frac{\pairing{f,Q_2\mathcal K^\dagger f}}
       {\pairing{f,\mathcal K^\dagger f}} .
\]
The conditional noise carries the complementary fraction.
These are Gaussian identities. Two steps of the interacting
expansion also require control of the new activities,
their derivatives and the changes of representative.

\paragraph{The distinction between two types of charge.}

For integer endpoint charges $\sigma$ set $h=\sum_j\sigma_j$
and retain the factor
\begin{equation}\label{eq:wavechar}
 \e^{\ii h\alpha}\mathcal X_k(\sigma)=
 \exp\{\ii h\alpha+\ii\pairing{\sigma,\varphi_k}
       -2\pi\ii\pairing{A\nabla\mathcal K^\dagger\sigma,\nu}\}.
\end{equation}
This is $\prod n_j^{\sigma_j}$ at entry. The charges of
the two physical labels are opposite in pair units.
Multiply the factors before the Haar test, which kills
exactly the sectors of nonzero total endpoint charge.
The scalar contact in \eqref{eq:angjets} stays outside.
A shell gives the factor $\e^{\ii\pairing{\sigma,\zeta_k}}$
inside the expectation, using the same mean convention
for every factor. For an empty integrand its expectation
is $\exp(-\pairing{\sigma,\mathfrak f_k\sigma}/(2K))$. Even coincident
charges are transported without division by this number.

For $h=0$ take any integer path current $\gamma$
with $\nabla^*\gamma=\sigma$, obtained by routing on
a tree. Then
\begin{equation}\label{eq:wavepath}
 \mathcal X_k(\sigma)=\exp\biggl\{
  \ii\pairing{\gamma,w_k-\Phi}
  +2\pi\ii\pairing{\gamma,(\operatorname{\sysr{adj}} A)\mathcal C^*
                      \frac{1-Q_k}{\mathcal K}q}\biggr\}.
\end{equation}
In fact the last pairing in \eqref{eq:wavechar} is
$\pairing{\gamma,P_L\nu}$. Modulo an integer its negative
equals $\pairing{\gamma,(P_T+P_H)\nu}$. Subtracting the part
already in $w_k$ gives the second term of \eqref{eq:wavepath}.
The labels $p$ and the harmonic projection are retained
in \eqref{eq:retained}, whereas $\mathcal C w_k=2\pi Q_k q$
need not be integer in units of $2\pi$. A row integral
cannot in general be used as an integer period after
smoothing. Even at $q=\nu=\varphi_k=0$ dropping $-\Phi$
would insert $\e^{\ii\phi/B}$ on a single horizontal bond.

\paragraph{A bound preserved by Gaussian integration.}

Use $W=\sqrt K w$ and write $H[W]=\pairing{W,HW}$
for a positive semidefinite matrix. In this notation
$A_i[W]=K A_i(w)$. For a set $J$ of cells take
$H_J=\kappa_0\sum_{i\in J}A_i$, $0<\kappa_0<1$.
Choose $\tau,\vartheta<1$ positive and $\eps'>0$ with
$\beta_*=(\tau\vartheta)^{-1}$ and
$\beta_*(1+\eps')\kappa_0<1$. There is a polynomial
$g_A$ in $\det A$, even in momentum, with
\[
  1\le g_A\det A\le 1+\eps'.
\]
Indeed on $[a,b]=[1/4,C_r^2]$ sum the first $m$
terms of $b^{-1}\sum_{l\ge0}(1-x/b)^l$ and divide
by $1-(1-a/b)^m$. A fixed $m$ suffices, so the
range is $O(R)$.
For $f=E_k$ or $1-Q_k$ define
\begin{align}
 C[f]&=\nabla\frac f{\mathcal K}\nabla^*
   +(\operatorname{\sysr{adj}} A)\mathcal C^* g_A
         \frac f{\mathcal K}\mathcal C(\operatorname{\sysr{adj}} A),
                                                              \nonumber\\
 \mathcal D(H,C)&=H^{1/2}
   (I-\beta_* H^{1/2}CH^{1/2})^{-1}H^{1/2},\qquad
 D_k(J)=\mathcal D(H_J,C[1-Q_k]).                 \label{eq:Dwave}
\end{align}
With the exact reciprocal in $C[f]$ the result is
$f A^{-1}$ by the projections above, including the zero
value on constants. Hence
$f A^{-1}\le C[f]\le(1+\eps')f A^{-1}$. The polynomial
version has finite range $O(R\ell_{k+1})$ for $E_k$,
and $O(R\ell_k)$ for $1-Q_k$.

\begin{lemma}\label{lem:wavebound}
For $G_k=Q_k A^{-1}$ the forms satisfy
\begin{align}
\mathcal D(D_k(J),C[E_k])&=D_{k+1}(J),\qquad
    G_k^{1/2}D_k(J)G_k^{1/2}\le\kappa_0 I,    \label{eq:Diterate}\\
  D_k(J)&\le D_*\sum_{i\in J}A_i,\qquad
       D_*=(\kappa_0^{-1}-\beta_*(1+\eps'))^{-1}.\nonumber
\end{align}
They increase with $J$ and add for disjoint window
supports at distance exceeding the range of $C[1-Q_k]$.
For any $0\le H\le D_k(J)$, set
$\Gamma_k=\nabla \mathfrak f_k\nabla^*$ and
$X=\Gamma_k^{1/2}H\Gamma_k^{1/2}$. With a deterministic
retained field $W'$ and any local list $q$,
\begin{align}
 &\e^{-K\mathcal E_k(q)/2}
  \mathbb E_{\zeta_k}\exp\Bigl\{
     \tfrac12 H[W'+\sqrt K\,v_k(q)+\sqrt K\nabla\zeta_k]\Bigr\}
                                                          \nonumber\\
 &\quad\le\det(I-X)^{-1/2}
     \exp\Bigl\{\tfrac12 D_{k+1}(J)[W']
                    -(1-\tau\vartheta)K\mathcal E_k(q)/2\Bigr\}.
                                                   \label{eq:wavegain}
\end{align}
\end{lemma}
\begin{proof}
On the image of $H$, the inverse of $\mathcal D$ is
$H^\dagger$ minus $\beta_* C$ compressed to this image.
Addition gives the first identity. In fact, with
$p=\beta_*(1+\eps')\kappa_0<1$, the matrix subtracted
from $I$ in \eqref{eq:Dwave} is bounded by $pI$
even with both covariances added, since $H_J\le\kappa_0 A$.
This also gives $D_*=\kappa_0/(1-p)$ and the compressed
inverse is block diagonal for the stated separation.
For monotonicity in $H$ complete the square to obtain
\begin{equation}\label{eq:supwave}
 \mathcal D(H,C)[W]=
 \sup_{y\in\operatorname{\sysr{ran}}C}
     \{H[W+y]-\beta_*^{-1}\pairing{y,C^\dagger y}\}.
\end{equation}
This holds for singular matrices by using $y=C^{1/2}z$
and the minimum norm preimage.

To bound the spectrum enlarge $H_J$ to $\kappa_0 A$.
The resulting inverse acts separately at each momentum.
Since $A^{1/2}C[1-Q_k]A^{1/2}\le(1+\eps')(I-Q_k)$
and $Q_k$ is scalar there,
\[
 G_k^{1/2}D_k(J)G_k^{1/2}
 \le \kappa_0 Q_k\big((1-p)I+pQ_k\big)^{-1}
 \le \kappa_0 I .
\]
The last inequality uses $(1-p)(I-Q_k)\ge0$.
This includes zeros of $Q_k$. For all windows together
the constant modes attain $\kappa_0$, since $Q_k(0)=1$
and $C[1-Q_k]$ vanishes there. For trace estimates
we keep the original $H$.
In \eqref{eq:wavegain}, $0\le X\le\kappa_0 I$ by
$\Gamma_k\le E_k A^{-1}\le G_k$, comparing the norms
of $H^{1/2}\Gamma_k^{1/2}$ and its adjoint. Completing
the square on the Gaussian coordinates gives the
displayed determinant times the exponential of half
the supremum of
\[
 H[W'+\sqrt K v_k(q)+y]-\pairing{y,\Gamma_k^\dagger y}
                           -K\mathcal E_k(q),
       \qquad y\in\operatorname{\sysr{ran}}\Gamma_k .
\]
In the metric of $(E_k A^{-1})^\dagger$ the longitudinal
cost is exactly $\pairing{y,\Gamma_k^\dagger y}$ and its cross
term with $v_k$ vanishes. This follows mode by mode from
$d^*Ad=\mathcal K$ and $r_p d=0$. The transverse cost
for $v_k$ alone is
\[
  \mathcal E_k(q)-
    4\pi^2(\det A)(0)\mathfrak f_k(0) N^{-1}\Big|\sum_p q_p\Big|^2 ,
\]
using $(\operatorname{\sysr{adj}} A)A=(\det A)I$.
Modes of zero $E_k$ at nonzero momentum give zero
in both expressions. Enlarging to $C[E_k]$ can only
reduce the cost on this range. Spend the fraction
$\tau\vartheta$ of both costs on \eqref{eq:supwave}
and discard the unused longitudinal cost. This proves
\eqref{eq:wavegain}. The equality for neutral charges
concerns the exact metric, and the inequality suffices
for the finite-range majorant.
\end{proof}

In particular two successive Gaussian bounds give
$H_J^\dagger-\beta_* C[1-Q_2]$ compressed to the
initial image for the second inverse. At $k\ge1$
the logarithm of the determinant factor for $H\le D_k(J)$
is bounded by $C_{\beta_*}\Tr(\Gamma_k D_k(J))\le
C D_* |J|/\ell_k^2$. Indeed translation invariance
and cyclicity give for every $i$ the exact identity
\begin{equation}\label{eq:tracecell}
 \Tr(\Gamma_k A_i)=N^{-1}\Tr(\Gamma_k A)
   =N^{-1}\sum_p E_k(p).
\end{equation}
Here $E_k(0)=0$ and $0\le E_k\le Q_k$. One has
$N^{-1}\sum_p Q_k(p)\le C/\ell_k^2$ by summing
$\min(1,C(\ell_k^2\lambda(p))^{-8})$ on dyadic rings
starting at radius $1/\ell_k$, including zero in the
inner disk. At entry we need a sharper trace on the
part of $H_J$ actually used.

\needspace{7\baselineskip}

\subsection{The initial effective potentials}\label{loc:13.7}

Call a connected group of nearby occupied cells a local component.
An electronic coefficient can depend jointly on several such
components. We retain this dependence as a single function with
one distinguished site per component. Integrating a common
rotation in one component gives an integer Fourier index $h_i$.
The factor $\prod n_i^{h_i}$ at the distinguished sites is kept
explicitly. The sum of the $h_i$ is the physical charge of the
insertion. The vortex charge is instead the sum of $q$ on its
plaquettes. Either sum can vanish without the other vanishing.

\begin{proposition}\label{prop:liftinput}
Let $K$ be close to $2u$, $\mu_0=1-2u/K$. The lifted interaction
admits the expansion \eqref{eq:incoming}. Besides the angular
coefficients of Section~\ref{loc:12.5} its single ordinary factors on the
invariant mesh, before grouping, have a sum rooted at a cell
bounded, after the indicated Gaussian majorization, by
\[
 C_{r,\delta}\Bigl(|\mu_0|+u^{-1}+\e^{-c'R}
                                     +\e^{-c\delta u\omega_0^2}\Bigr).
\]
The additional paths on rectangles have row
$O_\delta(\epsilon_{\mathrm{g}})$ by \eqref{eq:linekin} and
Corollary~\ref{cor:lineangular}. The two physical insertions
satisfy \eqref{eq:tworow} before
the angular projection. For the twist keep the derivatives of
the vacuum, the lifted reference and the partition in addition
to the explicit derivatives of the activities.
\end{proposition}
\begin{proof}
Expand the exponential of each difference from the reference
as one plus its increment. For the stiffness separate also the
linear term. Use Proposition~\ref{prop:entrydebt} with the
original bad-bond owners. The polynomial in the length of a
path is summable against its exponential, including the possible
translations through a fixed cell. The determinant cost on
deleted neighbourhoods is absorbed by the bad-bond factor for
large $u$ at fixed $R$. For the marked rows first use
Proposition~\ref{prop:angularmarks}. The order of the Fourier
sum and the first integration is justified in Section~\ref{loc:14.2}.
\end{proof}

The remaining task is to propagate these estimates through a
number of integrations which increases with the volume. A fixed
loss at every integration, however small, would be insufficient.

\paragraph{Stability in the presence of deleted bonds.}

Let $Q_\Omega(w)$ denote \eqref{eq:deleted} with
$\Omega=\Omega_0$. Write $\mathcal A_\Omega$ for the
actual transported expression of Section~\ref{loc:12.5}. Set
$X_i=KA_i(w)/2$. The exact exponent in \eqref{eq:Pzero} is
\begin{align}
  &\mu_0\sum_i X_i+
   u\biggl\{A_{\mathrm{del}}(w)-D_{\mathrm{extra}}(w)
   +\Delta_R\sum_{b\subset\Omega} w_b^2-I_{B,R}(w)
                   +Q_\Omega(w)-\mathcal A_\Omega\biggr\}.
                                                \label{eq:exactdebt}
\end{align}
Here $\mathcal A_\Omega$ is the reference for equal cells. On
rectangles the additional exponent is the sum of
$-2u\Delta t_\gamma(1-\cos l_\gamma(w))$ on the actual surviving
paths, as proved in Corollary~\ref{cor:lineangular}. We keep the
resulting terms separate throughout the extraction.
For the stiffness equation allow an independent complex
$\mu_{\mathrm{w}}$ in place of $\mu_0$ in the first term alone.
Equality to the physical law requires $\mu_{\mathrm{w}}=\mu_0$.
In particular $2u/K$ in the second term is still real and
must itself be close to one.

\begin{proposition}\label{prop:entrydebt}
Under \eqref{eq:angularcost}--\eqref{eq:angularrow},
for $\delta$ sufficiently small, $r$ sufficiently large
and $\omega_0$ sufficiently small as in Proposition~\ref{prop:outer},
there is $\eta>0$ independent of $R,B,T$ on the prescribed
branch such that the following holds for large $R$,
$B\ge8R$. Take $|\mu_0|$ and $|\mu_{\mathrm{w}}|$ sufficiently
small depending on the margin. In an expansion of
\eqref{eq:Pzero} every joint term has a majorant
\begin{equation}\label{eq:incoming}
 \prod_Y z_Y\,\e^{-c_{\mathrm{ang}} u\omega_0^2|\mathcal B|/2}
 \prod_o b_o\ \exp\{\tfrac12 H[\sqrt K w]\},\qquad
 0\le H\le H_J,\qquad \kappa_0=1-\eta .
\end{equation}
Here $t_\gamma^B=t_\gamma$ in \eqref{eq:boxes}.
The $Y$ are the selected angular sets and $o$ the
additional selected factors below. $J$ contains the
sites assigned to all forms used in the estimate and
fits inside the one-block halo of the receiving supports
when $\ell_1\gg R$. With $j=|\gamma|$ and constants
independent of $R,B,u,K$, one can take
\begin{align*}
 b_o&\le C|\mu_{\mathrm{w}}|\quad\text{for a linear stiffness term},
      & b_o&\le C|\mu_{\mathrm{w}}|^2\quad\text{for its remainder},\\
 b_o&\le C_{r,\delta}/u\quad\text{for an edge or box error},
      & b_o&\le \e^{-c\delta u\omega_0^2}\quad\text{for }g-1,\\
 b_o&\le C_\delta(1+j)^C |t_\gamma^B|/u
                              \quad(j\le R),
      & b_o&\le C_\delta(1+j)^C |t_\gamma^B|
                              \quad(j>R)
\end{align*}
for the path errors and tails, respectively. The two
compensations $\Delta_R,I_{B,R}$ have combined row at
any cell at most $C_{r,\delta}\e^{-c'R}$.
In \eqref{eq:wavegain} at $k=0$ the determinant factor
costs at most $\exp(C_{r,\eta}R^2|\mathcal B|)$ for the
deleted neighbourhoods, $\exp(C\delta)$ per ordinary
angular cell, $\exp(C\delta j)$ per path and a fixed
factor per remaining object. This statement concerns
zero connection and insertions in $z_Y$ alone, replacing
$z_Y$ by $z_{Y;\mathbf b}$ in \eqref{eq:tworow} for
the selected electronic letters. Derivatives of the
restrictions or the reference at fixed original angles
require separate estimates. For instance the second
derivative of $u[t^2-2(1-\cos t)]$ at $t=u^{-1/2}$
tends to one although the value is $O(1/u)$.
\end{proposition}
\begin{proof}
\emph{The expansion.} At fixed lift and fixed angular
family put $I=\cup_Y I_Y$ and let $E$ be the bonds
outside $I$ incident to $S_b$. Using $w_b=t_b$ modulo
$2\pi$, the factor in \eqref{eq:Pzero} at that family is
\begin{equation}\label{eq:liftallocation}
 T^\uparrow_{\mathcal B}(w)\prod_Y z_Y(a,n;t)
 =\prod_Y\widehat z_Y(a,n;t)\,
   \prod_{b\in I}\chi_a(w_b)
   \prod_{b\in E}g(w_b)
   \prod_{b\notin I\cup E}[1+(g(w_b)-1)] .
\end{equation}
Here the left uses the unmasked activities. Every bad
bond belongs to $I$. Use the union in $E$ even for
overlapping neighbourhoods. Keep all label, disjointness
and curl tests, inserting \eqref{eq:curls} before the
expansion. Eligibility of a selected $g-1$ is decided
at its two endpoints by the owners meeting them. The
difference has modulus at most one and vanishes on
$|w_b|<\omega_0$.
For the stiffness use
\[
  \e^{\mu_{\mathrm{w}}X_i}=1+\mu_{\mathrm{w}}X_i+
              (\e^{\mu_{\mathrm{w}}X_i}-1-\mu_{\mathrm{w}}X_i).
\]
For $|\mu_{\mathrm{w}}|\le\eps/2$ the last two terms,
after multiplication by $\e^{-\eps X_i}$, are bounded
by $C|\mu_{\mathrm{w}}|/\eps$ and $C|\mu_{\mathrm{w}}|^2/\eps^2$.
Use the integral Taylor formula and maximize the
remaining polynomial against $\e^{-\eps X_i/2}$.
Only one term is selected at each site. A nonzero
quadratic remainder in $\mu_{\mathrm{w}}$ persists in a pure
reference change, even without any electronic vertices.

For the last difference in \eqref{eq:exactdebt}, express
each box as its sum of pair differences by the zero
row sums, keeping the whole box as one object. Choose
paths internal to it, with the symmetric average over
equivalent choices. In the short terms use
$t_\gamma^B$ including the actual images. For the
difference between a squared sum $t=l_\gamma(w)$ and
$2(1-\cos t)$, extend the error by a smooth multiplier
equal to one when all edges have $|w_b|\le2\omega_0$
and zero if some $|w_b|\ge3\omega_0$. On a box use
all its internal edges. On the original support this
changes nothing. On the expanded support equality
holds on summing the restrictions at fixed lift.
In particular no transition factor $g$ is multiplied
twice. For $j>R$ keep the whole signed negative chord
in the exponent. Expand each such local exponent $y$
as $1+(\e^y-1)$, including separate factors for
$u\Delta_R w_b^2$ and the negative image quadratic.
All these terms require their full footprints inside
$\Omega$. Retain the deletion exponential, with the
favourable $-D_{\mathrm{extra}}$, once on the union of
overlapping deleted neighbourhoods.

\paragraph{The cost of the new factors.}

On an extended short path,
\[
 |2(1-\cos t)-t^2|
  \le |t|^4/12\le (j^3/12)\sum_{b\in\gamma}|w_b|^4
  \le C\omega_0^2j^3\sum_{b\in\gamma}w_b^2 .
\]
For a tail use $2(1-\cos t)\le t^2\le
j\sum_{b\in\gamma} w_b^2$. The incidence count of
Lemma~\ref{lem:fixedslope} and the exponential rows
give a joint exponent at most
$C_r(\omega_0^2+\e^{-cR})u\sum w_b^2$ on the
surviving bonds used, with each bond counted once.
Here $r$ is fixed, so the finitely many internal box
coefficients touching a site have a fixed sum as well.
Take this coefficient below $\delta$. To bound the
prefactor in $|\e^y-1|\le |y|\e^{|y|}$ use extra
shares $q_j=c\delta(1+j)^{-6}$ of
$X_\gamma=u\sum_{b\in\gamma} w_b^2$, reserving fixed
shares depending on $r$ for the boxes and nearest edges.
They sum to at most $\delta$ per bond by the same count.
The bounds on the short and long terms follow from
$\sup_{x\ge0}x^h\e^{-q_j x}=(h/(\e q_j))^h$ for
$h=2,1$ respectively, since
$u\sum w_b^4\le X_\gamma^2/u$. A further share on
each selected $g-1$ gives its stated cost.

For the new compensations $|y|\le v X_\gamma$, with
$v=|\Delta_R|$ for one edge or
$v=j|t_\gamma^B-t_\gamma^\infty|$ on a short path.
After allocating separate shares of the same kind
one has $v\le q_j/2$ and
\[
  |\e^y-1|\e^{-q_jX_\gamma}\le 2v/(\e q_j).
\]
Their row is at most
$C_{r,\delta}(|\Delta_R|+(1+R)^{10}\e^{-c B})$.
This proves the claimed uniform smallness, including
the signs in \eqref{eq:exactdebt} that give back the
original short chords. No factor $1/u$ was used for
a quadratic compensation.

\paragraph{A strict margin.}

Let $I$ be the edges incident to $S_b$ and $N_R$
the bonds within the range of deleted forms.
Then $|I|\le8|\mathcal B|$ and
$A_{\mathrm{del}}(w)\le C_r\sum_{b\in N_R}w_b^2$.
For a fraction $\eta_1$ of this last cost on $I$ use
$|w_b|\le\pi+0.3$. Internal good edges there also
cost at most $2\delta u\omega_0^2$ each in
\eqref{eq:angularcost}. Here $c_{\mathrm{ang}}$ can be fixed before
$\delta$. Indeed the endpoint estimate in
Proposition~\ref{prop:outer} uses a fixed fraction
of the energy on the removed cells. Reserve a quarter
of its bad-bond coefficient in \eqref{eq:zonerow},
increasing $u$ after all area costs have been fixed.
The small tilt $a_{\mathrm{rad}}$ affects only the radial
tests. Thus one may require $\delta\le c_{\mathrm{ang}}/64$ as
well as $\delta\ll d$ from the outset. After fixing
$r,\omega_0$ choose $\eta_1>0$ so that
\[
 8 C_r\eta_1(\pi+0.3)^2+16\delta\omega_0^2
       \le c_{\mathrm{ang}}\omega_0^2/2,\qquad C_r\eta_1\le\delta .
\]
Write $E_g$ for the union of internal good bonds
in \eqref{eq:angularcost} and $P_b(w)\ge w_b^2/2$
for the private surviving term in \eqref{eq:deleted}.
Then on the retained tests
\begin{align*}
 \eta_1 A_{\mathrm{del}}(w)+\delta\sum_{b\in E_g}(1-\cos w_b)
 &\le \tfrac12 c_{\mathrm{ang}}\omega_0^2|\mathcal B|
       +3\delta\sum_{b\in(N_R\cup E_g)\setminus I}P_b(w).
\end{align*}
Indeed on $I$ use the first inequality above. Outside
$I$ the joint coefficient of $w_b^2$ is at most
$C_r\eta_1+\delta/2$, using $1-\cos t\le t^2/2$
and disjointness of angular sets. This pays each
private term once even for overlapping deletions.
The preceding path and edge estimates add at most
$C\delta u w_b^2$ per surviving bond before stiffness.

In units $K/2$ the deleted forms thus use at most
$(1+|\mu_0|)(1-\eta_1)$ of their weight, the
surviving private forms at most
$2C(1+|\mu_0|)\delta$, and the selected stiffness
windows at most $\eps$ in addition on either part.
Take $|\mu_0|,\eps\le\eta_1/8$, $\eps\le\delta$,
decreasing them if needed. This gives
\eqref{eq:incoming} with $\eta=\eta_1/2$.
Include all sites of the charged private and deleted
terms in $J$ and the centres of the selected $A_i$.
No other forms are needed. Use the actual path and
box supports for assignment and only the centre for
a stiffness insertion. Its other sites are read in
the halo. Include the endpoints of every restriction
used and join intersecting deletion rules before
estimation. Thus all required sites are inside the
asserted halo.

\paragraph{The determinant.}

Write $X=X_D+X_s$ as in Lemma~\ref{lem:wavebound}
using the actual $H$ before enlargement to $H_J$.
Put the deleted forms and the extra payment on
$N_R\setminus I$ into $X_D$. Their rank is bounded
by $C R^2|\mathcal B|$ by support. The remaining
positive $X_s$ has norm at most $C\delta<1/2$ by
the private form bound and $\Gamma_0\le A^{-1}$.
The full norm is at most $1-\eta$. In decreasing
order the eigenvalues after the first
$\operatorname{\sysr{rank}}X_D$ are bounded by those of
$X_s$ starting at the first one, by restricting the
minimax subspaces to $\ker X_D$. Hence
\[
  -\log\bigl(\det(I-X)\bigr)\le
    \operatorname{\sysr{rank}}X_D\log(1/\eta)+2\Tr X_s.
\]
Use $\|\Gamma_0\|\le2$ and the bounded trace of a
single $A_i$ from \eqref{eq:windowA}. Each paid edge
costs $C\delta$, each path at most $C\delta j$ and a
fixed square a bounded amount. This proves the
determinant claim. At fixed $R$ the cost exponential
in $R^2$ per bad bond is absorbed by part of the
remaining bad-bond gain for sufficiently large $u$.
\end{proof}

\paragraph{The first charge reserve.}

Choose a small $c_{\mathrm{r}}>0$. Regard the initial charges
as born at scale zero, one per plaquette, and put
\begin{equation}\label{eq:birthone}
 \mathcal R_0=c_{\mathrm{r}}\sum_p q_p^2,\qquad
 \mathcal R_1=4\ell_1^{-2}\mathcal R_0+
                              c_{\mathrm{r}}\mathcal E_0(q).
\end{equation}
The distinction between the energy and the number of
births matters for a later translation of a whole group.
By \eqref{eq:originF} and $\det A\ge1/4$ there is $c_0>0$
with $\mathcal E_0(q)\ge c_0\sum_p q_p^2$ even without
neutrality. Take
$c_{\mathrm{r}}(1+4/c_0)<(1-\tau)/8$.
After keeping $\exp(-K\mathcal R_1)$ the unused gain
in \eqref{eq:wavegain} pays the sum over local lists,
bounded by
\[
  (1+2\e^{-cK}+2\e^{-4cK})^{2|\mathcal B|}
                                  \le\e^{C\e^{-cK}|\mathcal B|}.
\]
This follows by dropping the global test in the estimate
only and using the two incident plaquettes per bad bond.
Separated groups have additive energy beyond the range of
$(\det A)\mathfrak f_0$. The harmonic sum in
\eqref{eq:liftedwave} has not entered this bound.

\clearpage

\section{The infrared multiscale expansion}\label{loc:14}\label{sec:infrared}\label{app:E}

The calculation of Section~\ref{loc:13} leaves one number undetermined.
Which value of $K$ should we use in the Gaussian measure? At
the first step the coefficient of the quadratic energy in the
action is close to $u$. This suggests taking $K=2u$. Suppose,
however, that integrating the first fluctuation changes this
coefficient by a small amount. In two dimensions the size of
a quadratic gradient term is unchanged by a change of scale.
Even a small error in $K$ can therefore affect the exponent
of the correlation at arbitrarily large distances.

We shall integrate at a trial value of $K$, recording at every
step the quadratic term still in the interaction. We then choose
$K$ so that this term vanishes at the last step. All integrations
are on the same cell torus. Only the range of the covariance
and the distance at which two terms are grouped will change.

\needspace{7\baselineskip}

\subsection{The multiscale decomposition of the covariance}\label{loc:14.1}

The estimates of Section~\ref{loc:14.2} allow the ratio of
successive lengths to vary in $[L,L^2]$ for $L$ sufficiently
large. Here fix one odd integer $l$ in this interval and write
$\ell_k=l^k$. For equal
cells stop at the largest $k_*$ for which $\ell_{k_*}\le B/l^3$.
For unequal cells use $\ell_{k_*}\le B/(nl^3)$. We require
$k_*\ge2$, and the fixed lower bounds on $B$ of Sections~\ref{loc:9.3}
and~\ref{loc:13}. For either choice the number of steps tends to infinity
at fixed $U,T$. A distance $\ell_k$ represents $n\ell_k$
electronic spacings on the regular part of the lattice, with
one additional spacing per exceptional interval crossed.

\begin{lemma}\label{lem:splitwave}
With $C_A\ge\|A\|$, define $Q_k$ by \eqref{eq:wavepoly}.
Then $Q_0=1$, $0\le Q_{k+1}\le Q_k$, and
$\mathfrak f_k=(Q_k-Q_{k+1})/\mathcal K$ extends to a positive
semidefinite polynomial of range $O(R\ell_{k+1})$ in cells.
On the mean-zero space,
\[
 \mathcal K^\dagger=\sum_{j<k}\mathfrak f_j+
                                      Q_k\mathcal K^\dagger .
\]
\end{lemma}
\begin{proof}
With $\sin^2 v=\mathcal K/(8C_A)$ the ratio
$\sin(\ell_k v)/(\ell_k\sin v)$ is a polynomial in
$\sin^2 v$ because $\ell_k$ is odd. Its sixteenth power is
$Q_k$. Multiplication of the length by $l$ introduces a factor
bounded by one since $|\sin(lx)|\le l|\sin x|$. The difference
vanishes at zero and the quotient there is
$(\ell_{k+1}^2-\ell_k^2)/(3C_A)$ by Taylor expansion. The
identity follows by telescoping. The degree and the lower bound
for the first covariance are proved in Section~\ref{loc:13.6}.
\end{proof}

The value at zero is needed on an individual list of vortices,
which can have nonzero sum. Only the union of the lists is
neutral. Removing the constant from each local energy would
create an interaction between arbitrarily distant lists.

\begin{proposition}\label{prop:centres}
At scale $\ell$ let $X(P)$ be the set of centres of an object
$P$ on the cell lattice. For nonnegative weights $z(P)$ use
\[
 \mathfrak R_\ell(z)=\sup_D\sum_{P:\,X(P)\cap D\ne\varnothing}z(P)
\]
over all translates of a square of side $\ell$. Assigning
each object to a nonempty subset of its centres at scale $l\ell$
costs at most $l^2$ in this norm. The sum over all objects
is at most $(B/\ell)^2\mathfrak R_\ell(z)$.
\end{proposition}
\begin{proof}
Each test square of side $l\ell$ splits into $l^2$ squares
of side $\ell$, also at a seam. A hit after assignment requires
a hit before assignment. For the second assertion sum over all
$B^2$ translates. Every nonempty set is counted at least
$\ell^2$ times. Both bounds survive averaging over assignments
with total weight one.
\end{proof}

In particular the test squares need never partition the torus.
For a small component choose one of its centres uniformly.
For a large component retain a separated subset by the rule
in Lemma~\ref{lem:centre}. The latter lemma bounds the distance
to the assigned set. Section~\ref{loc:14.3} gives the local
estimates in a square of the relevant scale. In using those
estimates below we always use \eqref{eq:movingrow} for positions,
\eqref{eq:pointmarginal} for the quadratic and \eqref{eq:pointvac}
for the scalar. Proposition~\ref{prop:allBstep} proves the
estimates with these replacements.

\needspace{7\baselineskip}

\subsection{The first integration step}\label{loc:14.2}\label{app:e2}

Set $E_k=Q_k-Q_{k+1}$. In the integral at scale $k$ write
\begin{align*}
 w_k&=\nabla\varphi_k+2\pi(Q_kP_T+P_H)\nu+\Phi,\qquad
 \operatorname{\sysr{Cov}}\varphi_k=K^{-1}Q_k\mathcal K^\dagger,\\
 V_k&=\langle U_\nu,A(Q_kP_T+P_H)U_\nu\rangle .
\end{align*}
The weight outside the normalized Gaussian expectation is
$\exp(-KV_k/2)$. For a real independent $\zeta_k$ of covariance
$\mathfrak f_k/K$ the operation on the remaining integrand is
\begin{equation}\label{eq:operation}
 \mathcal P\longmapsto
 \e^{-K\mathcal E_k(q)/2}\,
 \mathbb E_{\zeta_k}\mathcal P\big(w_{k+1}+\nabla\zeta_k+v_k(q)\big),
\end{equation}
where
\[
 \mathcal E_k(q)=4\pi^2\langle q,(\det A)\mathfrak f_kq\rangle,\qquad
 v_k(q)=2\pi(\operatorname{\sysr{adj}} A)\mathcal C^*\mathfrak f_k q .
\]
Here and below the argument in \eqref{eq:operation} abbreviates
also the change $\varphi_k=\varphi_{k+1}+\zeta_k$ in all
characters \eqref{eq:wavechar}. Its constant part is absorbed
in the common angle. Equation~\eqref{eq:wavesplit} gives
$V_k=V_{k+1}+\mathcal E_k(q)$, so this is an identity of
integrals.

\begin{lemma}\label{lem:firsttranslation}
At $k=0$ the expectation regularizes the coefficients in the
directions of local gradients. On a component with $j$ derivatives
of the explicit period one may retain $4-j$ field derivatives,
$0\le j\le2$. The Fourier series in the charges of the components
is absolutely summable after this integration.
\end{lemma}
\begin{proof}
For disjoint reading sets $V_i$ reserve independent constant
translations on each $V_i$ of variance $v_i=c/(K|V_i|)$.
This spends at most $cI/K$ of the covariance by orthogonality.
By \eqref{eq:originF} a second positive white covariance remains.
The first translations multiply the Fourier coefficients by
$\exp(-\sum_i v_i h_i^2/2)$, as in \eqref{eq:firstprojection}.
Translate the second Gaussian density by a local primitive of
the test gradient. Its derivatives are Gaussian polynomials.
Lemma~\ref{lem:firstwhite} bounds their integrals with the
positive quadratic of \eqref{eq:incoming}, giving
\eqref{eq:whitesum}. A change of period on a winding circuit
has no periodic primitive. For this change use the product
rule of Corollary~\ref{cor:firstperiod} at fixed $w-\Phi$.
\end{proof}

Group the assigned centres by jumps of length at most $s\ell_1$
with $s$ larger than the ranges in units of $\ell_1$. Groups
also joined by a common electronic factor keep their joint
dependence. The following distinction will be used at every step.
For a short group first split off the square bracket in
\eqref{eq:splitperiod}. It retains an explicit period label
even on a single cell. A group without a short lift also
retains this label. Both the period and the physical labels
are inherited under mergers. Only for the rotated term free
of either label do we make the following distinction. If it
has one local component it is ordinary. Otherwise record the
original diameter and postpone conversion to an ordinary term
until the components have come together. The precise tests are given before
Proposition~\ref{prop:entryone}.

For clarity we describe the norms used in the estimates. On a
component $X$ divide the coefficient by the positive function
$\mathcal G_k(X)$ of \eqref{eq:zoneguard}. It permits a specified
part of the local quadratic energy and requires a reserve
$\exp(-K\mathcal R_k(X))$ for the charge. Take the supremum of
the absolute values through four derivatives in directions
of size
\[
 \sqrt K\,\ell_k\max_{0\le i\le2}
                 \ell_k^i\|\nabla^i f\|_\infty\le1
\]
with the additional harmonic test of \eqref{eq:directions}
for ordinary and delayed terms. For permanent and physical
terms use periodic gradients only. At explicit period order
$j$ retain $4-j$ local derivatives. For a reduced variable omit $D_k$ from
the field bound, retaining $T_k$ and the charge reserve
$\exp(-Kc_{\mathrm r}\bar q^2)$. A constant in a reduced
neutral variable needs no regulator. The derivatives
act on the coefficient alone. On several components take mixed
derivatives up to this order in each and divide by the product
of their bounds. The endpoint characters remain outside.
The size weights of \eqref{eq:firstmarked} and Section~\ref{loc:14.5}
are included before summing histories. Use the resulting row
for the ordinary remainder $F_k$. Denote by $Z_k^m$ the row
of the families awaiting conversion, with the extra factor
$(D/\ell_k)^3$ for original diameter $D$. The joint row $Z_k$
includes the permanent terms with $D=B$. On them sum the
explicit derivatives with weights
$(\rho_T B/(\sqrt K\ell_k))^j/j!$ as in \eqref{eq:periodradius}.
For a nonempty subset $I$ of the physical labels,
$\mathfrak h_k(I)$ sums compatible labelled families over all
centres with each specified insertion used once.

\begin{proposition}\label{prop:waveentry}
For $\mu_{\mathrm w}$ close to zero use the independent trial
coefficient of \eqref{eq:exactdebt}. At the first output,
\begin{align*}
 \mu_1&=\mu_{\mathrm w},\qquad
 a_0=\frac{\mu_{\mathrm w}}{2N}\sum_p E_0(p),\\
 \|F_1\|&\le C_L(e_o+|\mu_{\mathrm w}|^2)+e_m,\qquad
 Z_1^m\le e_m/\ell_1,\qquad Z_1\le e/\ell_1,\qquad
 \mathfrak h_1(I)\le C_{U,T,L}.
\end{align*}
Here $e_o=u^{-1/2}+\e^{-c'R}$, $e_m=C_{L,K_+}T^{\kappa'}$
on equal cells and $K_+$ bounds the trial interval. The fixed
ranges, then $m$, then the bound on $U$ can be chosen to make
the ordinary and joint entries small. For the permanent
derivatives choose $\rho_T>0$ at the fixed temperature.
\end{proposition}
\begin{proof}
A lone linear stiffness insertion is
$K\mu_{\mathrm w} A_x(w_0)/2$. Its average gives the same
quadratic at $w_1$ and the scalar $a_0$ by \eqref{eq:tracecell}.
The correction from the unused centres starts at second order
by \eqref{eq:vacchange}. For the other terms apply
Proposition~\ref{prop:entryone} and Corollary~\ref{cor:firstperiod}
with the assignments of Proposition~\ref{prop:allBstep}.
On a short lift the rotation of the endpoints gives exactly
\eqref{eq:dressone}. The remaining explicit period derivatives
are estimated before summing the lifts. In a product of an
explicit factor $F$ and a rotated factor $L$ the second
coefficient is $F''L+2F'L'+FL''$, also when both derivatives
originate on the same bond. For physical insertions the scalar
$B_{\emptyset,12}$ stays in \eqref{eq:vacwave}.
\end{proof}

We detail the first integration and then the estimates needed
to repeat it. To separate the estimate on a function from the
sum over its positions we first write the local calculation
for square blocks of side $\ell_k=L_1\cdots L_k$, $\ell_0=1$,
with odd $L\le L_i\le L^2$. Whenever a parent block is used
in this calculation one can take $B$ a multiple of the
largest block. For the actual sum on an arbitrary torus use
the assignments and scalar per centre of Section~\ref{loc:15.3}.
That proof gives the replacements in each estimate, including
the position factor in the linear term. In either calculation
there are at least $L^3$ lengths of the largest scale across
the torus.

\paragraph{Smoothing before the sum over endpoint charges.}

Use the maximum distance on the torus of receiving
blocks. Choose $s$ even and greater than four times
the largest range in receiving units of the shell
kernels, their products in the energy and the local
exclusion tests, increasing it by a fixed constant
for the halos. Join occupied blocks at distance at
most $s$. Retain the identity of an angular set
meeting several resulting components. Connectedness
of a joint family uses both these proximity relations
and the identity of its sets. Its local components
$X_i$ use proximity only. In particular crossing a
long electronic incidence costs no volume of a filled
rectangle.

For $j_i=|X_i|$ let $U_i$ contain the occupied blocks,
the actual sites read by local terms and the paths
joining them. These sets can be taken connected,
disjoint, and such that
\begin{equation}\label{eq:firstpatch}
 |U_i|\le C(1+s)\ell_1^2 j_i,\qquad
       \operatorname{\sysr{diam}}_{\mathrm{int}}U_i
                          \le C(1+s)\ell_1 j_i .
\end{equation}
Use a spanning tree of the jumps, following shortest
block paths, splitting each jump at its midpoint.
For diagonal steps connect corner sites by two axial
steps, taking one of the intermediate blocks inside
the distance $s/2$ neighbourhood. Equivalently, on
either side of a midpoint take the coordinate steps
towards that endpoint without increasing the maximum
distance. These neighbourhoods are disjoint between
components. Each jump needs at most $C(1+s)$ blocks.
The actual extra readings have range $O(R)$ in cells
and fit in one block of padding. The paths used only
to estimate primitives do not enlarge the assignment
or the support of $H$.

\begin{lemma}\label{lem:firstwhite}
Work at zero twist with a fixed term of
Proposition~\ref{prop:entrydebt}, including a prescribed
coefficient of the physical letters if present.
For each local component choose a representative
$a_i$ inside an assigned block of $X_i$.
Let $V_i\subset U_i$ consist of $a_i$, the angular sites
read and both endpoints of every bond read there.
Project by independent rotations on $V_i$ to
integer charges $h_i$.
Their sum is the physical pair charge of the term.
After integration the characters are
\eqref{eq:wavechar} at $k=1$ with
$\sigma=\sum_i h_i\delta_{a_i}$.
For the remaining joint coefficient the bound
\eqref{eq:wavegain} with the prefactors of
\eqref{eq:incoming} holds, for the value and up to six
derivatives simultaneously in each component, with
additional factor at most
\begin{equation}\label{eq:whitesum}
 \prod_i C_\eta[(1+s)^2\ell_1]^6(1+j_i)^{12}
\exp\biggl(-\frac{c h_i^2}{2K|V_i|}\biggr).
\end{equation}
Here a unit direction $f$ is a gradient on the
patch, $\sqrt K\ell_1\|f\|_\infty\le1$. The estimate
therefore applies also with the stronger norm involving
two differences. A common rotation of a single unmarked
component forces $h_1=0$. Otherwise summation with
$\prod_i(1+|h_i|)^4$ costs at most an additional
$\prod_i C(1+K|V_i|)^{5/2}$ in place of the Gaussian
decay. A representative with $h_i=0$ still records
the dependence on the local field if other components
are present.
\end{lemma}
\begin{proof}
\emph{Projection at fixed vortex history.}
Each $V_i$ lies within $\ell_1/4$ of the assigned
blocks by the stencil bound. Thus the sets $V_i$ are
separated by at least $(s-1/2)\ell_1$, beyond the noise
range, even if the auxiliary patches $U_i$ are adjacent.
Use \eqref{eq:originF} to split $\zeta_0$ into two
independent white fields of variance $c/K$ each and
an independent remainder of finite range with covariance
$(\mathfrak f_0-2cI)/K\ge0$. Let $d_i$ be the average
of the first field over $V_i$. Then
$\zeta_*=\zeta_0-\sum_i d_i\one_{V_i}$ is independent
of these mutually independent averages, of variances
$v_i=c/(K|V_i|)$.

Use the common Haar translation after \eqref{eq:wavesplit}.
At $x\in V_i$ the angle modulo $2\pi$ is
$\eta_x+\psi_i+d_i$, where
\[
 \eta_x=\int_{a_i}^x(w_1+v_0(q)-\Phi+\nabla\zeta_*),
 \qquad
 \psi_i=\alpha+\varphi_1(a_i)-2\pi g_\nu(a_i)+\zeta_*(a_i).
\]
Indeed $w_0-2\pi\nu-\Phi=\nabla(\varphi_1+\zeta_0-2\pi g_\nu)$,
also on circuits. On a path in $U_i$ the noise telescopes
to its endpoint difference, and $v_0$ uses only the local
charge list by its range. A primitive on the patch extends
by arbitrary site values outside, allowing any periodic
gradient direction even beyond the covariance range.

Write $F(\eta+\gamma)$ for the joint term at component
angles $\gamma_i$ and fixed lifted bonds. Each read bond
has both ends in one $V_i$, so these rotations preserve
its value and \eqref{eq:curls}. The majorant
\eqref{eq:incoming} holds uniformly. Let $F_h(\eta)$ be
its Haar coefficient against $\e^{-\ii h\cdot\gamma}$.
A common rotation forces $\sum_i h_i=Q$ for physical
charge $Q$, with $Q=0$ in the unmarked case. With
$\sigma_h=\sum_i h_i\delta_{a_i}$ one obtains
\begin{equation}\label{eq:firstprojection}
 \mathbb E_d F(\eta+\psi+d)=
 \sum_{\sum_i h_i=Q}\e^{-\sum_i v_i h_i^2/2}
 \e^{\ii Q\alpha}\mathcal X_1(\sigma_h)
 \e^{\ii\sum_i h_i\zeta_*(a_i)} F_h(\eta).
\end{equation}
Indeed the law of each $d_i$ modulo $2\pi$ has Haar
density $\sum_{n\in\Z}\e^{-v_i n^2/2+\ii n\gamma_i}$
by its characteristic function and uniqueness on
trigonometric polynomials. This series converges
absolutely and uniformly, so integration against the
measurable read selects index $-h_i$ in the density.
This proves the formula without a pointwise expansion
of $F$ or a factorization over components.

After taking the modulus of the residual phases restore
fresh averages of the same law. The projected integrand
is independent of them, so even a majorant using bonds
outside $V_i$ can use the original covariance. First
do this for finite sets of charges and then use the
summable bound below.

\paragraph{Derivatives.}

For a direction on $U_i$ choose its primitive $v$
zero at $a_i$ and extend the site values by zero
outside. By \eqref{eq:firstpatch},
\[
  \sqrt K\|v\|_\infty\le C(1+s)j_i,\qquad
  \sqrt K\|v\|_2\le C(1+s)^{3/2}\ell_1 j_i^{3/2}.
\]
Translate the second white field by $v$ on $V_i$
and by zero elsewhere. The same norm bounds apply.
For a real translation this implements the direction
on every argument read and does not change the
character at $a_i$. Use the translated density,
which is entire in the translation, with the original
integrand evaluated on real noises. For at most six
directions per component take simultaneous complex
radii
\[
  c_\eta\big/[(1+s)^2\ell_1(1+j_i)^2] .
\]
In standard Gaussian coordinates the squared norm
of the displacement is at most $C_\eta$ per
component by disjointness. Its density ratio has
modulus at most $\exp(\pairing{b,z}+C_\eta t)$ for
$t$ components, $\|b\|^2\le C_\eta t$.
To see that no volume determinant is lost, write
the full scaled gradient noise as $Pz$ with
$PP^*=\Gamma_0$. Square completion gives the same
determinant as before since $P^*HP$ and $X$ have
the same nonzero spectrum. Write $z_*$ for the
maximizer including the density tilt. Only at this
point use
\[
 \pairing{b,z_*}\le(1-\tau)\|z_*\|^2/4+
                              \|b\|^2/(1-\tau).
\]
Replacing the Gaussian cost by $\tau\|z_*\|^2/2$
therefore leaves a gain $\exp[-g\|z_*\|^2]$,
$g=(1-\tau)/4$. The remaining cost covers the
$\tau\vartheta$ used in \eqref{eq:wavegain} since
$\pairing{Pz,\Gamma_0^\dagger Pz}\le\|z\|^2$.
This also gives domination on smaller polydiscs.
Cauchy's formula gives \eqref{eq:whitesum}, absorbing
fixed factorials into $C_\eta$. Finally sum the
Gaussian times the fourth-degree weight by comparison
on intervals of length one with its integral.
\end{proof}

This smoothing concerns exact directions of the
coefficient with its character removed. A variation
of a constant connection is such a direction on a
lifted disk. On a circuit its integral need not vanish,
whereas the gradient of every scalar Gaussian has
zero integral. Thus even a discontinuous function
of the period alone would pass unchanged through
this convolution.

\paragraph{Grouping at the first receiving scale.}
The purpose of the first grouping is to keep the extracted
stiffness, the joint insertions and the new remainder in
one gas. Let $D$ denote a block and $A_D=\sum_{i\in D}A_i$.
A local component $X$ is a set of blocks connected by
jumps of length at most $s$. Write $X^+$ for the cells
in its one-block halo. For later use, on the phase sector
set
\begin{align}
  T_k(X)&=\kappa\sum_{j=0}^4\ell_k^{2j}\nabla^{j*}
                         \chi_{k,X}\nabla^j,\nonumber\\
  \mathcal G_k(X)&=\exp\{\tfrac12(D_k(X^+)+T_k(X))[\sqrt K w_k]
                                             -K\mathcal R_k(X)\}.
                                                    \label{eq:zoneguard}
\end{align}
Here $\kappa>0$ is small, $\chi$ is the square of the
linear taper equal to one up to distance $\ell_k$ from
$X$ and zero beyond $2\ell_k$, and the differences
include all coordinate strings. At entry use
\eqref{eq:birthone} on the list in $X$. The smooth
form is additional at this step. On a field restricted
to the specified neighbourhood use the norm
\begin{equation}\label{eq:directions}
 \|f\|_k=\sqrt K\,\ell_k\max_{0\le j\le2}
                        \ell_k^j\|\nabla^j f\|_\infty .
\end{equation}
Use all orientations of the test stencils, based on
the corresponding bonds. On a reading neighbourhood
$U$ use restrictions of $f=\nabla v+\symbf{\sigma}/B$,
where $v$ is a periodic site function and
$\symbf{\sigma}\in\mathbb R^2$. Take the maximum
of \eqref{eq:directions} and $\sqrt K|\symbf{\sigma}|$,
minimized over representations on $U$. The minimum
exists by finite dimensionality. When every circuit in
$U$ has zero winding, a constant integrates to zero
on every circuit and can be absorbed in $v$ by path
integration. The minimum then uses zero harmonic part.
This test is square invariant even for a vertical strip.
Only the horizontal twist enters the response.
For permanent and physical terms restrict the local
tests to periodic gradients, with the explicit
parameter treated separately below.

For a component take the maximum through four derivatives
on unit directions of the absolute coefficient divided
by \eqref{eq:zoneguard}, in supremum over compatible
fields. Take the sum over histories after this maximum.
For a family of $t$ components the denominator is their
product and the maximum includes all mixed orders up to
four in each component simultaneously. A family can be
a joint function of those components. Keep the character
outside this norm. All components at this first output
are unreduced. The ordinary remainder norm is
$\sup_X B_*^{|X|}|F_1|_X$ with the above convention.
For a family $P$ use
\begin{equation}\label{eq:firstmarked}
 z_1(P)=(a_1^\sharp)^t B_*^{b}
       |P|_{X_1,\ldots,X_t}\prod_{i=1}^t C_h'(1+|h_i|)^4 ,
                  \qquad b=\sum_i |X_i| .
\end{equation}
Here $a_1^\sharp,B_*,C_h'\ge1$ are fixed weights.
For a delayed family put one link on its representatives,
including the zero charges. Give it length $D(P)$ equal
to the diameter of the union of its occupied blocks in
the chosen lift, in cell units. Use
\[
  Z_1^m=\sup_D\sum_{P:\,D\in\cup X_i}
                   z_1(P)(D(P)/\ell_1)^3 .
\]
This is a sum including positions. For a family carrying
a physical label omit the diameter, retain the label
even when two charges cancel, and use \eqref{eq:firstmarked}
also for one component. Explicit period errors have their
own estimate below.

\paragraph{The scalar in the first block.}

Assign a linear stiffness insertion to the block of
its centre, including when its local form reads across
a block boundary. If isolated in the first grouping,
all nearby vortex lists vanish. By \eqref{eq:tracecell},
summing these possibilities in $D$ gives
\begin{equation}\label{eq:scalarone}
    \frac{K\mu_{\mathrm{w}}}2 A_D(w_1)+a^{\mathrm{vac}}_0,
    \qquad
    a^{\mathrm{vac}}_0=\frac{\mu_{\mathrm{w}}\ell_1^2}{2N}
                            \sum_{p\ne0}(1-Q_1(p)).
\end{equation}
Indeed the linear cross term has zero expectation.
Every centre of $D$ has the same assignment, with
all its tests against other factors inside the
proximity neighbourhood. If every block read by
$A_i$ were used for this assignment, the boundary
centres could produce an extra multiblock term of
first order in $\mu_{\mathrm{w}}$.

\paragraph{A vacuum factor for distinct occupied blocks.}

Let $\Lambda'$ be the receiving torus and $S$ the
union of the assigned sets $S_o$ of all original
objects, including each marked family in full.
Compute $a_D$ from the isolated placements at $D$
in the incoming gas, independently of this particular
configuration. At this step $a_D=a=a^{\mathrm{vac}}_0$.
Before grouping the assigned objects insert
\begin{equation}\label{eq:distinctvac}
 1=\exp\biggl(\sum_{D\in\Lambda'}a_D\biggr)
       \prod_{D\in S}\e^{-a_D}
       \sum_{E\subseteq\Lambda'\setminus S}
                  \prod_{D\in E}(\e^{-a_D}-1).
\end{equation}
At an unused block the two choices sum to $\e^{-a_D}$,
also for complex $a_D$. Two objects assigned to the
same block require this factor only once. Using it
twice would leave an extra $\e^{-a_D}$ on that
configuration. The product over objects of
$\exp(\sum_{D\in S_o}|a_D|)$ bounds the modulus
of the occupied factor.

Treat each member of $E$ as a singleton with no field
argument, charge or link. Keep the tests of distinctness
and membership in the complement. Group these sites
and the original objects by the same proximity rule
before the projections of Lemma~\ref{lem:firstwhite}
and, at later steps, before rewriting or converting
charges. An added site can join two sites at distance
in $(s,2s]$ from each other. In that case use the
new component for choosing representatives and paths.
The random increment along a path still telescopes
and the covariance is restricted to the actual arguments.
An enlarged allowance dominates the old one by
monotonicity in \eqref{eq:zoneguard}. A group of added
sites alone has just its scalar product of weights.

Across separated groups the extra tests hold automatically
and the occupied product splits. Conversely the labelled
groups recover $E$ by taking the union of their added
sites. Thus the regrouping is exact after summation.
For an isolated block the two alternatives of a lone
linear insertion and an added site impose identical
external tests. Combine them before taking a norm.
Equation~\eqref{eq:scalarone} then leaves the field term
$Y_D=K\mu_{\mathrm{w}} A_D(w_1)/2$ and the correction
\begin{equation}\label{eq:vacchange}
  (\e^{-a}-1)Y_D+(1+a)\e^{-a}-1 .
\end{equation}
The correction is $O_L(|\mu_{\mathrm{w}}|^2)$ in the
ordinary norm for $|a|\le1$. In fact $D_1(D^+)$
dominates $\kappa_0 A_D$. By \eqref{eq:windowA} the
quadratic on a unit direction satisfies $K A_D(f)\le C_r$.
Cauchy--Schwarz controls the mixed term, and the
exponential in \eqref{eq:zoneguard} absorbs all the
resulting polynomials. Here $|a|\le|\mu_{\mathrm{w}}|\ell_1^2/2$.
No other term is evaluated at zero field at this step.

\paragraph{The new gas.}

In \eqref{eq:liftedwave} replace the vacuum by
$Z_{\mathrm{vac}}^{(1)}=Z_{\mathrm{vac}}^{(0)}
\exp(a^{\mathrm{vac}}_0 N/\ell_1^2)$, the energy by $V_1$
and the expectation by the probability of $\varphi_1$
in \eqref{eq:retained}. Use the sum of products of
\begin{equation}\label{eq:firstordinary}
   F_1(X;w_1)+\one_{\{X=\{D\}\}}\,K\mu_1 A_D(w_1)/2,
             \qquad \mu_1=\mu_{\mathrm{w}},
\end{equation}
and the joint families just described, with their
characters. In this formula the indicator term is zero
unless $X$ is a singleton, in which case $D$ is its
unique block. Include the period families described
below in the sum. All distinct local components are at
distance greater than $s$ and the sum of the plaquette
lists must equal the outer $q$. The empty product is
admitted only at $q=0$. Each coefficient is defined
by the expansions in Proposition~\ref{prop:entrydebt},
\eqref{eq:wavesplit} with its spent exponential,
Lemma~\ref{lem:firstwhite} and the empty-site identity,
summing exactly the histories of that group.
The list energies add. In a path used to recover a
relative phase, the random part telescopes to the
difference of the endpoint noises. The actual noise
arguments, including representatives and the bonds
read in local factors, therefore lie within one block
of the assigned supports. Their Gaussian integrations
are independent by finite range. Independence on the
entire sets $U_i$ would not follow from disjointness.
All tests
between distinct output groups have already been passed
by separation. A single angular set can join separated
pieces, which is why the joint coefficient is retained.
These operations give equality in the original trace
at $\mu_{\mathrm{w}}=\mu_0$, with the physical contact still
in \eqref{eq:vacwave}. This is a measure on the same
cell variables with block resolution $n\ell_1$ sites,
or $n q_G\ell_1$ in $Y$ coordinates. There is no
additional amplitude integral or rescaling of the angles.

\paragraph{The sums at first entry.}

Classify a group by its geometry before estimating it.
Include the sites in \eqref{eq:distinctvac}, every
selected factor even when only a derivative survives,
and the paths of the lifted corrections. Forget the
positions of the current insertions in this test.
Use a short lift when the occupied blocks have torus
diameter less than $B/20$ in cells, including the
extra readings, cell frames and connecting paths in
a square of side $B/3$. Even the closed $s/2$-block
neighbourhoods fit in this square by shortest displacements
from any one block since $s\ell_1\ll B$. The choice
can be made with translation, reflection and square
symmetry by averaging tied choices. Otherwise keep a
permanent period label. In a short group with no
physical or period label there are two cases.
One local component has zero endpoint charge and
enters \eqref{eq:firstordinary}, regardless of its
internal diameter. With two or more components there
is a delayed link, necessarily of length greater than
$\ell_1$. Use one representative in each component even
when every $h_i$ vanishes. For instance a joint function
of two distant gradient configurations can be invariant
in both angles without being a product. In the physical
observable keep the unlabelled background classified
as above and give priority to the physical label on
every group containing one.

\begin{proposition}\label{prop:entryone}
Use the angular representation of Propositions~\ref{prop:unmarked}
and \ref{prop:angularmarks}. For the numerical sums it
suffices to have the classical row of \eqref{eq:angularrow},
the electronic bound following \eqref{eq:testrow} and
\eqref{eq:tworow} for the insertions, with their separate
scalar bounds. Fix $d,\delta,r,\omega_0$ and the margins
as above. Write
$e_o=u^{-1/2}+\e^{-c'R}$, allowing a reduction of $c'$.
At zero twist, with the choices of constants below, one has
\begin{align}
  \|F_1\|&\le C_L(e_o+|\mu_{\mathrm{w}}|^2)+e_m,\qquad
  Z_1^m\le e_m\ell_1^{-1},\qquad
e_m=C_{L,K_+}T^{\kappa'}.                     \label{eq:firstrows}
\end{align}
Here $K_+$ is a fixed upper bound on the compact
stiffness interval. The constants $C_L$ include the
fixed weights and separation, independently of $K_+$.
The terms with a period label at zero twist have
rooted row with the weight $(B/\ell_1)^3$ at most
$C_L(e_o+|\mu_{\mathrm{w}}|^2)+e_m$ using
\eqref{eq:firstmarked}. For fixed physical positions and
a prescribed nonempty subset of the two letters the sum
of the products of \eqref{eq:firstmarked} over compatible
lists of labelled families using these letters once is
bounded by $C_{U,T,L}$. For a single connected two-letter
input this bound includes summation over the second
position with the first fixed. The scalar contact has the
same summability separately. For unlabelled delays
with the microscopic input of \eqref{eq:splitangular}
one can replace $e_m$ in the bound on $\ell_1 Z_1^m$ by
\begin{equation}\label{eq:sepentry}
e_{\mathrm{sep}}=C_{s,d,\delta,m,L,K_+}P^C T^{83/128+\kappa''}.
\end{equation}
In particular $e_{\mathrm{sep}}=o(T^{83/128})$ where $P$
denotes the subpower bound of Theorem~\ref{thm:temps}.
On delayed lists of total $N_{\mathrm{el}}<6$ the bound
on $\ell_1 Z_1^m$ gains a further $T^{13/384}$.
\end{proposition}
\begin{proof}
\emph{Counting at the receiving scale.}
A connected set of $m$ cells hits at most
$4+C m/\ell_1$ receiving blocks. Cut a doubled tree walk
into intervals of fewer than $\ell_1$ steps. Each such
interval has coordinate spans less than $\ell_1$ and
hits at most four blocks, also across the seams.
The estimate applies per connected piece and per path.
Extra fixed neighbourhoods of a bad bond can be charged
as a bounded number of blocks since $R\ll \ell_1$.
For the angular exclusions, keep the label at its original
endpoints, reading its neighbourhood in the halo.
Hence a root in an assigned block can be counted from
$C\ell_1^2$ possible cells there or within the halo.
No root has to be chosen on a long abstract connection.

Use the following elementary bound. Let $S_o$ be the
assigned block set of an object of weight $z_o\ge0$,
possibly disconnected, with its parts already joined
by its identity. For $D_s=(2s+1)^2$ and
$b_*=\sup_D\sum_{o:D\in S_o}z_o\e^{|S_o|}\le1/D_s$
the sum over connected sets of objects meeting a
specified block is at most $b_*$. With at least two
objects it is at most $D_s b_*^2$. Indeed, root a
spanning tree there, use the exponential series for
unordered distinct children and then drop the
distinctness test in each ordered sum. The iteration
from zero of
\[
  t\longmapsto\sup_D\sum_{o:D\in S_o}
                     z_o\exp(D_s t|S_o|)
\]
is bounded by $b_*$. Rescaling all weights by
$1/(D_s b_*)$ proves the second claim when $b_*>0$.
This also bounds attachments to specified roots
of total size $b_0$ by $\exp(D_s b_* b_0)$,
by joining the roots for counting only.

\paragraph{The weights to which the bound applies.}

The support contains $b$ distinct assigned blocks.
Join adjacent blocks of each local piece and include the
local jumps of the group. For every electronic or
distinguished angular object $Y$ add one vertex joined
to all its assigned blocks. Write $d_Y$ for the diameter
of $Y$, including any specified positions in its moment.
Along a simple path each block occurs at most once.
A local jump costs $C(1+s)\ell_1$, and passage through
the vertex of $Y$ costs at most $C\ell_1+d_Y$, regardless
of the number of pieces. Hence in a short lift
\begin{equation}\label{eq:linklength}
 (1+D(P)/\ell_1)^3
 \le C_s(1+b)^3
      \prod_{Y\ {\mathrm{electronic}\ or\ distinguished}}(1+d_Y)^3 .
\end{equation}
Indeed the diameter is at most $C_s\ell_1(1+b)+\sum_Y d_Y$.
All short displacements between the occupied blocks
are consistent in their common square. For a long
group the same path in torus distance bounds
$(B/\ell_1)^3$ up to a fixed factor since its diameter
is at least $B/20$. No intermediate blocks are added
between separated pieces.

When $t>1$ each local component has to meet a
disconnected angular object to join the others, and
a given local piece lies in only one component.
Thus $t\le\sum_{Y:t_Y>1}t_Y$, including distinguished
objects. By \eqref{eq:firstpatch}
and \eqref{eq:whitesum}, the polynomial in $j_i$
after summation is bounded by $C(1+j_i)^{15}\le C'\e^{j_i}$,
and the remaining fixed cost per component is at most
\[
  C_\eta[(1+s)^2\ell_1]^6
          (1+C K_+(1+s)\ell_1^2)^{5/2}
                      a_1^\sharp C_h' .
\]
For a single neutral component the factor containing
$K_+$ is omitted. In particular a long classical chain
does not require a separate charge sum for each object.
Choose $H_1$ large enough to pay for each such
component and the fixed block costs per piece. Fix it
after $L,K_+$ and before reducing $T$. The bound
following \eqref{eq:testrow} and the marked row
\eqref{eq:tworow} pay this factor and the diameter
simultaneously. The connected classical row needs
neither factor.

In this count the two sums on a fixed list can
be made together. First divide the mixed derivative
bound by the product of \eqref{eq:zoneguard}.
Indeed $H$ is supported with its payments on
the disjoint halos, and $C[1-Q_1]$ has range
smaller than their separation. Thus the enlarged
$D_1$ on their union is the sum of the individual
forms, and the extra $T_1$ is positive. The
density translation leaves the same determinant
by Lemma~\ref{lem:firstwhite}. The unused energy,
even with coefficient $(1-\tau)/2$ in place of
$(1-\tau\vartheta)/2$, pays \eqref{eq:birthone}
and the whole plaquette sum above. The Fourier
sum in \eqref{eq:whitesum} is separate and uniform
in that list of plaquettes. Hence for $t$ components,
before the vacuum adjustment and before diameter
and block weights, the joint bound is
\[
  C_{s,L,\eta}^{\,t}\e^b
  (1+K)^{(5t/2)\one_{\{t>1\}}}
   \e^{-c_{\mathrm{ang}} u\omega_0^2|\mathcal B|/4}
   \prod_Y z_Y \e^{C\delta |Y|}
   \prod_o C b_o \e^{C\delta n_o}.
\]
Here $n_o$ counts path steps plus one, or a
fixed stencil size on other corrections. Include
also the two compensations in the last product
with their costs from Proposition~\ref{prop:entrydebt}.
On marked terms use the corresponding $z_{Y;\mathbf b}$. The
trace on an isolated stiffness window costs a
constant. Use the determinant estimate following
\eqref{eq:incoming} and take $u$ large after
$R$. At $t=1$ the only Fourier charge is the
prescribed total, of bounded magnitude also
with the two physical letters. At $t>1$ the
product of the polynomial costs fits $C^t\e^b$
as above.

For clarity, assign a weight $(B_*\e^{C_0})^{|S_o|}$
to every object, with $C_0$ a sufficiently large
numerical constant to include the tree exponential,
the polynomial in $b$, the preceding $\e^b$, the
vacuum factor for $|a|\le1$ and a fixed spare
exponential in $b$. The estimate uses
$b\le\sum_o |S_o|$. The cost proportional to $|Y|$
from the block count and the determinant is at most
\[
   \exp\{[C\delta+C(1+\log(B_*))/\ell_1]|Y|\}.
\]
It fits inside a fraction of both angular exponents
by $\delta\ll d$ and $L\min(\kappa_c,\kappa_*)\gg
1+\log(B_*)$. The analogous cost along a path fits
inside a fraction of its exponential decay. The
constant per connected piece is polynomial in $B_*$
and is paid as above, or once per ordinary object.
The determinant and the list sum on the deleted
neighbourhoods are absorbed at fixed $R$ by the
bad-bond saving. When the input already sums over
bad labels no second such sum is needed. With an
unassigned internal list the bound
$(1+\e^{-c u\omega_0^2})^{2|Y|}$ follows by allowing
each internal edge independently and uses a further
arbitrarily small fraction of the angular exponent.

Consequently, including the root positions, the
undistinguished objects in the tree bound have row
at most
\[
C_L(e_o+|\mu_{\mathrm{w}}|)+\beta_{\mathrm{e}},\qquad
 \beta_{\mathrm{e}}=C_{L,K_+}'T^{\kappa'} .
\]
Here a complementary cutoff
uses $\e^{-c\delta u\omega_0^2}\le C/u$ and the
paths use the summable rows of
Proposition~\ref{prop:entrydebt}. At a prescribed block
there is one possible added site, costing at most
$2|a|\le\ell_1^2|\mu_{\mathrm{w}}|$ for $|a|\le1$,
without a sum over incoming cells. Its assigned set
has size one. It requires no separate Gaussian estimate.

\paragraph{A common disk for the initial marginal.}

Keep $K$ fixed. Choose $r_{\mathrm{w}}$ so that on
$|\mu_{\mathrm{w}}|\le2r_{\mathrm{w}}$ the deletion margin holds,
$L^4r_{\mathrm{w}}\le1$ and the stiffness and added-site
rows together cost at most $1/(8D_s)$. Their constants
are polynomial in the fixed ranges by the one-component
estimate. No factor $D_T$ enters. Require the remaining
classical row and $\beta_{\mathrm{e}}$ to be at most
$1/(8D_s)$ each. On the whole disk multiply every
undistinguished electronic weight by
$(8D_s\beta_{\mathrm{e}})^{-1}$. Its class now has row at
most $1/(8D_s)$, so the tree test still holds. This
changes only the positive majorant. Keep the same
geometric labels throughout the disk.

Split $F_1=F^{\mathrm{st}}+F^{\mathrm{rem}}$ by putting in
$F^{\mathrm{st}}$ just the groups of stiffness and added
sites alone, with the marginal removed. Its norm
is bounded by $C_L$ on this disk. It has a double
zero at the origin. Indeed terms with two objects
or more and the single higher stiffness term start
at degree two. For the other singleton alternatives
use their sum \eqref{eq:vacchange} as one coefficient
before taking absolute values. A lone linear insertion
or added site cannot carry a long label.

For groups with at least $j\ge1$ electronic angular
objects the sum recovers a factor at most
$(8D_s\beta_{\mathrm{e}})^j$ on removing the multiplier.
This counts final angular objects. Several initial
objects may already have merged inside one of them.
Every delayed group has at least one. In the remaining part of
$F^{\mathrm{rem}}$ increase the nonstiffness classical row
alone to $1/(8D_s)$ if nonzero, then undo at least
one multiplier. Thus on the full disk
\[
  \|F^{\mathrm{rem}}\|+\ell_1 Z_1^m\le C_L e_o+e_m,
      \qquad \ell_1 Z_1^m\le e_m ,
\]
absorbing $\ell_1\le L^2$ in $C_{L,K_+}$.
The same reasoning bounds the weighted long row.
The strict Gaussian margins dominate the integrals,
including the translated densities for field derivatives.
For a finite sum of coefficients integrate absolute
values on the Cauchy circle before taking the field
suprema and summing, then exhaust the labels by
the positive bounds. The double zero gives
\eqref{eq:firstrows} on the half disk and
\begin{equation}\label{eq:firsttrial}
 \|\partial_{\mu_{\mathrm{w}}}F_1\|
 \le C_L r_{\mathrm{w}}^{-2}|\mu_{\mathrm{w}}|
       +r_{\mathrm{w}}^{-1}(C_L e_o+e_m).
\end{equation}
The derivative of the delayed coefficients in their
sum norm costs at most $e_m/(r_{\mathrm{w}}\ell_1)$.
Only coefficients are differentiated here.

\paragraph{The delayed row at zero sources.}

We prove $\ell_1 Z_1^m\le e_{\mathrm{sep}}$ on the whole
disk. On the half disk its coefficient derivative row
times $\ell_1$ costs at most $e_{\mathrm{sep}}/r_{\mathrm{w}}$.
Using only the incidence row of \eqref{eq:angularrow}
in place of its microscopic proof gives the same
conclusions with $C_{s,d,L,K_+}T^{\kappa'+\kappa''}$ instead.

Indeed every unlabelled delayed group has distinct local
components even after grouping the added sites.
Some electronic $Y$ must meet two such components,
and then $t_Y>1$ and $d_Y\ge c_s\ell_1$ by their
separation. Along the path proving \eqref{eq:linklength}
one may therefore use
\[
 (1+D(P)/\ell_1)^3
 \le C_s(1+b)^3\ell_1^{-3}
           \prod_{Y\ {\mathrm{electronic}}}(1+d_Y)^3 .
\]
To see this use the linear diameter bound in cell
units, absorbing $\ell_1$ in the product
and using $\sum d_Y\le\prod(1+d_Y)$. This uses the
large diameter once on the entire group and entails
no choice of a witness in the sum.

Before the common $\ell_1^{-3}$, the subclass
$t_Y>1$ has row at most $C\ell_1^2 P^C T^{83/128+\kappa''}$ by
\eqref{eq:splitangular}, including
the root count and the fixed charges per piece.
Choose the same $H_1$ as for \eqref{eq:linklength}.
In a separate application of the tree test increase
just this subclass to row $1/(8D_s)$
if nonzero, keeping all other electronic objects at
their original weights. The tree test still holds.
Undo at least one such multiplier, and then apply
$\ell_1^{-3}$. This proves the claimed bound, with
the Cauchy estimate as above. The incidence-only
version uses the corresponding subclass bound in
the same argument. For the additional gain restrict
the subclass to $N_{\mathrm{el}}<6$ and use its smaller row.
Every list of total count below six still has the
required witness, and the other factors can be summed
without the count restriction. These estimates concern unlabelled
delays. The ordinary output can include connected
electronic objects, and a labelled object need not
satisfy this temperature gain.

\paragraph{The physical position sums.}

To retain the origin of a connected contact, give
the mixed insertion in the high electronic logarithm
a separate generator of degree two, with all products
of higher degree zero. Identify it with $t_1t_2$
only after collecting its descendants. This selects
a subfamily of the positive estimates in the proof
of Proposition~\ref{prop:angularmarks}. A pair of
one-letter insertions that first join later never
acquires this generator.
For a distinguished angular weight $b(Y;x,y)$
including the preceding costs, the spare weights
in \eqref{eq:tworow} give
\[
  \sup_z\sum_{Y\ni z}\sum_{x,y}
   (1+\operatorname{\sysr{diam}}(Y\cup\{x,y\}))^3 b(Y;x,y)
                                                    \le C_{U,T,L}.
\]
Choose one cell $z$ of each nonempty $Y$. Fixing
$x$ and summing $y$ costs at most this bound times
$\sum_z(1+\dist(z,x))^{-3}<C$, uniformly in the
side by two-dimensional ring counting. The one-letter
case is identical. For two one-letter roots with
both positions fixed take the product of their
bounds and include both separate and joined histories.
Attachments cost at most the spare exponential by the
tree estimate, combining the roots only for counting.
No summability in the separation of these two roots
is inferred. A scalar contact has no assigned block,
hence no exclusions, and is already controlled in
Proposition~\ref{prop:angularmarks}.
\end{proof}

\paragraph{The explicit period derivatives of a first family.}

We retain the factor $M^{-1}$ per explicit derivative from
Corollary~\ref{cor:strip} through the first integration.
We compare at fixed $\widetilde w_1=w_1-\Phi$, keeping
$K$ and the scalar parameters fixed. All derivatives
in this subsection are at zero. No estimate on an
interval of real twists is assumed.

On a short group take a common $\lambda$ as in
Corollary~\ref{cor:strip}. Write $A'$ for the unit connection of
Section~\ref{loc:15.4}, equal to $e_1/M$ on equal cells.
For the angular coefficients we have
\begin{equation}\label{eq:splitperiod}
   \prod_Y z_Y(\phi A',n)=\prod_Y z_Y(0,n_\phi)
   +\biggl[\prod_Y z_Y(\phi A',n)
                       -\prod_Y z_Y(\phi\,d\lambda,n)\biggr].
\end{equation}
The primitive advances by $1/B$ between consecutive horizontal
centres on the lift, also on the rectangles.
The first product on the right, with the original reference
and constraints, uses $w_0$ on local paths. For a list
of projected endpoints its only extra factor is
\begin{equation}\label{eq:dressone}
    \exp\biggl(\ii\phi\sum_i h_i\lambda(c_{a_i})\biggr)
          =\exp(\ii\pairing{\gamma,\Phi})
\end{equation}
with an integer connecting current as in
\eqref{eq:wavepath} in that lift. Route inside the
square. A path with an extra winding could change
the frequency by an integer. At one component the
factor is one. With several components leave it
attached to the character, outside the coefficient.
The term in brackets, starting at positive order,
and every long group with its full original product
carry permanent period labels. For them use
$\widetilde w_1$, the undressed character and the
actual dependence on $\phi$. Before integrating
the noise hold $q,p,\alpha$ and the noise fixed as
well. Then $w_0-\Phi$ fixes the original $n$ up to
a common rotation, immaterial in this neutral sector.

\paragraph{Projection at a prescribed field.}

Write $Z$ for the whole angular product with the
internal tests in \eqref{eq:internaltest}. On a short
lift put $e=e_1/B$ on cell bonds. For a connection
direction $a$ on electronic bonds let
\[
 F^a_{h,j}(W)=\int \e^{-\ii h\cdot\gamma}
 Z^{(j)}[a^{\otimes j}](I(W)+\gamma)
                 \prod_i\frac{\dd\gamma_i}{2\pi},
 \qquad I_x(W)=\int_{a_i}^x W\pmod{2\pi}
                    \quad(x\in V_i).
\]
Here $W=w_1+v_0(q)+\nabla\zeta_*$ at the first split,
and $\gamma_i$ shifts all angles in $V_i$.
Through order two at fixed true $W$ the identity is
\[
 \sum_{j=0}^2\frac{\phi^j}{j!}F^{A'}_{h,j}(W-\phi e)
 =
 \e^{\ii\phi\sum_i h_i\lambda(c_{a_i})}
 \sum_{j=0}^2\frac{\phi^j}{j!}F^{C_J}_{h,j}(W)
                  \pmod{\phi^3}.
\]
Indeed $\lambda(c_x)-\lambda(c_{a_i})=I_x(e)$
on the chosen paths, taking the real lift.
The rotation in Corollary~\ref{cor:strip} cancels
$-\phi I_x(e)$ and adds $\phi\lambda(c_{a_i})$ to
the integration angle. Translating that angle gives
the positive sign. Common rotation gives $\sum h_i=0$,
so summation on the connecting paths gives
\eqref{eq:dressone}. Its derivatives alone belong to
the short term. For estimates of the bracket substitute
$W=\widetilde W+\phi e$ \emph{before} differentiating,
where $\widetilde W$ is fixed. This is precisely the
difference at fixed angles in \eqref{eq:splitperiod}.
In particular one cannot charge a derivative of the
endpoint phase alone to a distant bond.

For weak coefficients this computation is made under
the remaining white integral. At each fixed volume
smooth the angular product on its torus. The weak
identities commute with convolution. All terms needed
at order $j$ converge in finite $L^q$, including the
angular derivatives through $2-j$ for the flat tests,
by \eqref{eq:localward} and the product rule after
\eqref{eq:internaltest}. To pull these identities back,
write the second white field on each $V_i$ as its
value at $a_i$ and its differences from that value.
This triangular change has determinant one. With the
representative value and the other noises fixed, the
variables $\gamma_i$ and those differences give every
read angle independently up to a triangular shear and
fixed translations. This includes singleton sets.
Repeated readings of a site use one angle throughout.
Consequently null sets pull back to null sets for
\emph{every} fixed outgoing argument, also after
independent local gradient shifts. On bounded noise
sets this follows directly by integrating the finite
number of translates modulo $2\pi$. Exhausting the
noise space gives the coefficient identities almost
everywhere there, prior to integrating the lifted
multipliers. Apply the absolute estimates to the
original coefficients on this full-measure set.
No uniform majorant for the smoothed angular budget
or point evaluation of a weak derivative is needed.

\begin{corollary}\label{cor:firstperiod}
Use \eqref{eq:firstmarked} for the period families with
the coefficient replaced by its $j$th explicit derivative
at fixed $\widetilde w_1$, keeping the character outside.
Call this weight $z_{1,j}^{\mathrm{per}}$. It suffices to
retain local gradient orders through $4-j$ in every
component, and at entry one can keep four. For $j=1,2$,
\begin{equation}\label{eq:periodrow}
   \sup_D\sum_{P\ {\mathrm{permanent}}:\,D\in\cup X_i}
                   z_{1,j}^{\mathrm{per}}(P)
                         \le C_{U,T,L} B^{-3}M^{-j} .
\end{equation}
Here the sum concerns the period terms of the curvature
calculation alone. The bound at $j=0$ is the long row of
Proposition~\ref{prop:entryone} with its diameter weight
removed. The extracted scalar \eqref{eq:scalarone}
has zero explicit derivatives.
\end{corollary}
\begin{proof}
\emph{Angular coefficients.}
Telescope the difference in \eqref{eq:splitperiod}
before differentiating at fixed $n$. Each nonzero
term through order two contains one differentiated
difference, since its value at zero vanishes. By
\eqref{eq:strip} that factor pays $B^{-3}$ and
$M^{-1}$ for every slot on it. Any other differentiated
angular factor uses $\|A'\|_\infty+\|d\lambda\|_\infty
\le C/M$ and \eqref{eq:tworow}. There is no
differentiation of a separately stripped dressing
in this calculation. Its frequency alone could be of
order one. For long groups use \eqref{eq:tworow}
on the original angular coefficients and pay $B^3$
on the whole group by \eqref{eq:linklength}.
If the diameter comes from a differentiated object,
the moment on that very object is needed.

\paragraph{Other factors at fixed original angles.}

Now $w_0=\widetilde w_1+\nabla\zeta_0+v_0(q)+\Phi$,
so each bond variation contributes $1/B=n/M$ on equal cells
and $1/B=(n+r_0/B)/M\le(n+1)/M$ on rectangles.
The integer tests are fixed. Derivatives of $\chi_a,G$
are bounded on the same closed transition domains,
and the derivatives of $g-1$ vanish for $|w|<\omega_0$.
Use smooth extensions flat on the whole good support.
For long paths a differentiated chord contributes at
most $C u |t_\gamma^B|(1+j_\gamma)^2$ apart from the
powers of $1/B$, where $j_\gamma$ is path length.
For the exponential of a local exponent the additional
factors are its first derivative, its second derivative
and the square of its first derivative. On short
corrections all derivatives of the cutoff and polynomial
through order two are bounded at fixed $R,u$ on the
extension. For the unbounded quadratic terms use
Cauchy--Schwarz in the quadratic form, or on a single
path use $|l_\gamma(w)|^2\le j_\gamma\sum_\gamma w_b^2$.
For example, for the two compensations in
\eqref{eq:exactdebt}, put $j=j_\gamma$, $U=u j/B^2$
and $X=X_\gamma$. The bounds
$|y'|\le2v\sqrt{XU}$ and $|y''|\le2vU$ with
$v\le q_j/2$ as in Proposition~\ref{prop:entrydebt}
give
\[
  \e^{-q_j X}|(\e^y-1)'|\le C v\sqrt{U/q_j},
  \qquad
  \e^{-q_j X}|(\e^y-1)''|\le C U(v+v^2/q_j).
\]
Thus even their differentiated coefficients keep
the small image or truncation factor.
On a deletion neighbourhood the first and second
derivatives of the positive quadratic $P$ in a
constant direction $f$ are bounded by
$2\sqrt{P(w)P(f)}$ and $2P(f)$, with
$P(f)\le C_r |N_R|\|f\|_\infty^2$. The same bound
applies to the nonnegative extra diagonal. Its
negative exponential absorbs powers of its own
quadratic. Powers of the other local fields are
absorbed by a fraction of the strict margin in
\eqref{eq:incoming}, using the private terms.
One may take half the final $\eta$ there from the
start. On ordinary cells use at most another
$C\delta$ of the private terms for these polynomials.
The resulting constants may depend on $u,n,R$
at fixed temperature. In particular this argument
does not assign a differentiated short chord the
undifferentiated gain $1/u$.

Altogether at most two distinguished factors have
a finite enlarged row after removing $M^{-j}$,
with exponential path decay and spare angular size
weights. Polynomial factors in their sizes and in
the number of bad bonds are absorbed in the unused
size weights and bad-bond gain. For a direct counting
bound multiply each order-$i$ distinguished weight,
with these powers of $M$ removed, by $x^i$.
The tree estimate of Proposition~\ref{prop:entryone}
holds for $x=c/(1+C_{U,T,L})$ sufficiently small
by the finite rows. Nonnegativity bounds each of the
two required coefficients by the tree bound times
$x^{-j}$.

To check the mixed derivatives in this count, fix
the other noises and write $\zeta$ for the second
white field of Lemma~\ref{lem:firstwhite}, with density
$p$ of covariance $(c/K)I$. Let $W(\zeta)$ be the
bond field at $\phi=0$ on the read set. Denote by
$F_j$ the relative Fourier coefficient of the $j$th
explicit derivative of the angular product, or of
the bracket in \eqref{eq:splitperiod}, at fixed original
angles. Thus $F_j$ includes the internal periodic
tests of \eqref{eq:internaltest}. In both products of
the bracket these tests have identical arguments since
the internal paths miss the strip. Let $L_j(W)$ be
the derivative at zero of the remaining lifted factors
at $W+\Phi$, including just $\chi_a$ on those internal
bonds as in \eqref{eq:liftallocation}. For simultaneous local directions
take the sum $h$ of their primitives with parameters,
zero at the representatives and outside the respective
patches. Translate $\zeta_{\mathrm{old}}=\zeta-h$.
The gradient additions then disappear on all read
bonds. At fixed $\widetilde w_1$ the angular differences
read $W(\zeta)$ for every $\phi$, while the lifted
terms read $W(\zeta)+\Phi$. Thus the second derivative,
apart from factors independent of this integration,
is the integral of
\begin{equation}\label{eq:fixedwhiteperiod}
  \e^{\ii\pairing{\sigma,\zeta}}p(\zeta-h)
     (F_2 L_0+2F_1 L_1+F_0 L_2)(W(\zeta))\dd\zeta .
\end{equation}
The representative character is unchanged. For the
short bracket $F_0=0$ but $2F_1L_1$ remains.
There is no $\phi$ in this density because
$w_0-\Phi$ was fixed before introducing $h$. If
instead a change of variables translated the density
by $\phi u$, its second derivative would include
$[(K\pairing{\zeta-h,u}/c)^2-K\|u\|^2/c]p(\zeta-h)$
and the two cross terms from its first derivative.
This distinction is used again when joining ordinary
inputs to permanent terms after \eqref{eq:periodradius}. In the present
calculation all local derivatives act on $p(\zeta-h)$.
The identity holds first for real translations, also
for measurable angular factors by the projection
argument of Lemma~\ref{lem:firstwhite}. Its density
estimate now supplies the simultaneous four local
orders without differentiating $F_2$. With the same
domains and a reduced margin this proves
\eqref{eq:periodrow}. The isolated stiffness term
belongs to the first, short part, with trace
\eqref{eq:scalarone} independent of $\phi$.
\end{proof}

\paragraph{Order of the choices at entry.}

Fix $0<y\le1/2$ below the remaining margin in
\eqref{eq:incoming}, reserving the margin also for the explicit
derivatives estimated in Section~\ref{loc:14.8}. Keep the actual $H$ in the first
determinant. Set $\tau=\vartheta=1-y/64$ and $\eps'=y/64$.
For propagation use three choices, $j=0,1,2$,
with $0<\xi\le y/128$,
\[
 (\kappa_{0,j},\kappa^{(j)},c_{{\mathrm{r}},j})=
 \big((1-y/2)(1+\xi)^j,\ \kappa(1+\xi)^j,\
                             c_{\mathrm{r}}(1+\xi)^{-j}\big).
\]
Here $\kappa$ multiplies the smooth form of \eqref{eq:zoneguard}.
The first choice is used for the ordinary iterations,
the second for a derivative and the third for comparison
at a common stiffness in Section~\ref{loc:15.2}. In all three,
\[
 \log\big(\beta_*(1+\eps')\kappa_{0,j}\big)
 \le y(-1/2+2/128+1/64+2/63)\le-3y/8 .
\]
Thus $1-\beta_*(1+\eps')\kappa_{0,j}\ge y/4$
by $\exp(t)\ge1+t$ for $t=3y/8$, and $D_*\le4/y$.
Also $1-\kappa_{0,j}\ge3y/8$ by
$(1+\xi)^j\le(1-2y/128)^{-1}$.
Take $\kappa$ so small that $C\kappa^{(2)}\le y/8$ and
$C\max(4,1/[\tau(1-\vartheta)])\kappa^{(2)}<1/8$,
using the largest multiplier and taper constants in
Section~\ref{loc:14.3}. The spectral bound with both forms
is then at most $1-y/4$, including at the terminal
integration. All these choices and the degree of
the inverse polynomial precede $R$.

Take $s=O(R)$ sufficiently large for the ranges.
Use the largest reserve coefficient $c_{\mathrm{r}}$ for
\eqref{eq:birthone}, \eqref{eq:carry} and the upper
tests for translation in Lemma~\ref{lem:translatedgain}. In the lower
bound on $L^2$ there use $c_{{\mathrm{r}},2}$ and the
smallest smooth coefficient $\kappa$. Thus we can
still take $L\gg s$, with $L$ a
sufficiently large power of $1+R$. We may take the
first weights $B_*,a_1^\sharp,C_h'$ bounded by fixed
powers of $L,s,R$ with $L\kappa_c,L\kappa_*\gg
1+\log(B_*)$. Indeed the first tree costs, powers
of $\ell_1\le L^2$, density translations and fixed
costs per short connected piece are polynomial along
these choices. The exponential determinant on deleted
neighbourhoods is charged only to bad bonds. Take the
disk for $\mu_{\mathrm{w}}$ inversely polynomially small
also for the position sums and $|a_0^{\mathrm{vac}}|$.
Choose $R$ large along these powers so that the
polynomials multiplying $\e^{-c'R}$ are harmless,
then $u$ large for the other ordinary terms and the
bad-bond saving. Fix the cold compact interval,
$K_+$ and $H_1$, then reduce $T$ on the bulk branch
for the electronic sums. The condition on
$|1-2u/K|$ from the deletion bound persists throughout.
These choices establish the first output. Uniform
iteration requires a separate estimate for the terms
of \eqref{eq:firstordinary} and the surviving links
after the next convolution.

\needspace{7\baselineskip}

\subsection{Neutral and charged contributions}\label{loc:14.3}

\paragraph{Integration of the retained angular measure.}

We take \eqref{eq:firstordinary} and its joint families
as input at $k=1$. The physical resolution after the
next step is $n\ell_2$ electronic sites. The Gaussian
and its energy are \eqref{eq:retained}--\eqref{eq:wavesplit}.
To advance the interacting estimate we need to recover
a small ordinary remainder after the extraction and to
keep the joint families summable. We first prove the
local estimates for $1\le k<k_*$, writing
$\ell=\ell_k$, $\ell'=\ell_{k+1}=l\ell$.
There are at least $L^3$ blocks across the torus even
at the last receiving scale.

\paragraph{How much of the quadratic bound is needed?}

Assign a component of at most 16 blocks to the parent
of one of its blocks, averaging these alternatives with
equal weights. A larger component uses all the parents
it meets. Group the assigned sets by proximity as in
Section~\ref{loc:14.2}. For one local output write $X=\bigcup X_i$
for the union of its incoming components and $Y$ for
its receiving blocks. Empty-site factors have no
incoming field cost. Write $J=X^+$ and
\[
  M_T=T_{k+1}(Y)-T_k(X).
\]
The incoming components have mutual block distances
greater than $s$. Hence the old forms in
\eqref{eq:zoneguard} add to the forms on the union
by disjoint tapers and Lemma~\ref{lem:wavebound}.
A component without the $D_k$ part can also be bounded
this way, retaining the option to omit it when isolated.
Every old block lies within $(15s+1)\ell$ of its
assigned support, or inside it. Thus $J\subset Y^+$
for $L\ge128s$ and the old taper and its stencils
are inside the new plateau. All distances in the
tapers are measured in cells. Use all ordered forward
differences in \eqref{eq:zoneguard}, so the squared
symbol at order $j$ is $\lambda^j$. The estimates
also hold with reflected stencils by applying the
same bounds to each reflected difference.

\begin{lemma}\label{lem:jointwave}
Choose $\kappa$ sufficiently small depending on the
strict margins, independently of $k$ and $l$.
Integrating the product of the old field bounds in
\eqref{eq:zoneguard}, including the spent exponential
of \eqref{eq:wavesplit}, costs at most
\begin{align}
  &\exp\biggl\{C_0\sum_i |X_i|-K\sum_i\mathcal R_k(X_i)
                      -(1-\tau)K\mathcal E_k(q_X)/2\biggr\}
                                                          \nonumber\\
  &\qquad{}\times
    \exp\Bigl\{\tfrac12\big(D_{k+1}(J)+T_k(X)
                       +M_T/8\big)[\sqrt K w_{k+1}]\Bigr\}.
                                                   \label{eq:jointwave}
\end{align}
Here $q_X$ is the list in this group. Only its
transverse shift reaches the old forms. Indeed the
incoming readings and charge positions are within
$(15s+C)\ell$ of the assigned supports, distinct local
outputs are separated by at least $s\ell'$ in cells,
and the shell ranges are below $s\ell'/4$. The same
separation makes the spent energies additive. If just one
small component is assigned to one block, there is
a cutoff $h$ equal to one through distance $\ell'/2$
from that block and zero past $3\ell'/4$ such that
\begin{align}
 &\pairing{hw,(I+\ell'^4\lambda^2)hw}
   +\ell'^2\max_{j\le2}\ell'^{2j}
                 \sup_{\{h=1\}}|\nabla^j w|^2
                      \le C M_T[w]/\kappa,           \label{eq:fieldbox}\\
 &T_k(X)+D_{k+1}(J)
     \le C_r(1+D_*/\kappa)l^{-2} M_T .                \label{eq:smallgain}
\end{align}
For a singleton with only $T_k$ one may replace
$\tau$ by $1/4$ in the charge cost and omit $D_{k+1}$.
\end{lemma}
\begin{proof}
\emph{The excess of the smooth form.}
Write $\chi,\chi'$ for the two tapers, including the
square. Since $\chi'\ge\chi$ and $l\ge2$,
\[
 M_T[w]\ge\kappa\pairing{w,(\chi'-\chi)w}
    +\frac{\kappa}{2}\sum_{j=1}^4\ell'^{2j}
                              \|\sqrt{\chi'}\nabla^j w\|_2^2 .
\]
The sine formula gives $E_k\lambda^j\le C\ell^{-2j}$
for $0\le j\le4$ and $E_k\le C\ell'^2\lambda$.
For the latter use $E_k\le1-Q_{k+1}$ and the
cosine sum used at \eqref{eq:originF}, now with
$1-\cos t\le t^2/2$ and $v^2\le C\sin^2 v$.
Consequently
$\|E_k^{1/2}T_k E_k^{1/2}\|\le C\kappa$.
Put $\beta'=1/[\tau(1-\vartheta)]$, or $4$ for
$T_k$ alone. The transform \eqref{eq:Dwave} with
$\beta'$ and $C[E_k]$ exceeds $T_k$ by at most
$C\beta' T_k E_k T_k$ by the geometric series.
For $j\ge1$ the squared norm of the $j$th term
of $E_k^{1/2} T_k w$ is at most
$C\kappa^2\ell^{2j}\|\sqrt{\chi'}\nabla^j w\|_2^2$.
For the zeroth order write $\chi w=\chi'w-(\chi'-\chi)w$.
The second term uses $E_k\le I$ and the first costs
at most $C\ell'^2\|\nabla(\chi'w)\|_2^2$ before the
factor $\kappa^2$. For adjacent $a,b$ with
$\chi'(a)\ge\chi'(b)$ use
\[
 \big|(\chi'w)(a)-(\chi'w)(b)\big|
 \le\chi'(b)|w(a)-w(b)|+|w(a)||\chi'(a)-\chi'(b)|.
\]
The squared taper gives
$\ell'^2|\chi'(a)-\chi'(b)|^2\le4\chi'(a)$, and
$\chi(a)=0$ whenever that difference is nonzero.
The smaller endpoint weight is bounded by the
weight at the forward difference origin. Together
the five orders cost at most $C\beta'\kappa M_T[w]$,
which we take below $M_T[w]/8$. This proof includes
the case of a full torus with no outer boundary.

\paragraph{Integration on the union.}

Complete the Gaussian square once as in
Lemma~\ref{lem:wavebound}, using the fractions
$\tau\vartheta$ and $\tau(1-\vartheta)$ in the
common supremum for $D_k$ and $T_k$ respectively.
In the $T_k$-only case spend $1/4$ there. The
longitudinal determinant has spectral argument at
most $\kappa_0+C\kappa<1$ by \eqref{eq:Diterate}
and the whole-torus bound for $T_k$.
The first trace costs $C D_* |J|/\ell^2$ by
\eqref{eq:tracecell}. For the second,
\[
 N^{-1}\sum_p\lambda(p)^j Q_k(p)\le C\ell^{-2-2j},
                      \qquad 0\le j\le4 ,
\]
by the same ring sum with an extra $\lambda^j$.
The taper support has at most $C\ell^2\sum_i |X_i|$
cells. This proves \eqref{eq:jointwave}. For a
merger one may now enlarge $J$ to $Y^+$, using
$T_k+M_T/8\le T_{k+1}$. Doing this separately for
several inputs with the same parent could charge
the same output form several times.

\paragraph{An isolated small input.}

On the square of side $3\ell'$ concentric with the
receiving block, $\chi'=1$ and $\chi$ vanishes on a
fixed fraction for large $L$, since its support
has area at most $C\ell^2$. The sum of squared
deviations from the mean is bounded by
$C\ell'^2$ times the squared internal gradient sum.
Indeed write the deviations as averages of differences,
take a horizontal and a vertical segment for each
pair, use the length bound in Cauchy--Schwarz and
count at most $C\ell'^3$ pairs through a bond before
division by the area. Bound the mean by the values
on the indicated fraction and the deviations.
This gives $\kappa\|w\|_{2,\mathrm{square}}^2\le C M_T[w]$.
Take $h$ by rescaling a smooth square cutoff. Its
order-$j$ differences cost $C_j\ell'^{-j}$ through
order four by integration of its derivatives.
The product rule controls the four weighted
differences of $hw$ as well. Use another cutoff
with a slightly larger plateau for stencils meeting
$\{h=1\}$. For any lattice field $v$ and $1\le b\le B$,
\[
 \|v\|_\infty^2\le
  \biggl[N^{-1}\sum_p(1+b^4\lambda(p)^2)^{-1}\biggr]
                  \pairing{v,(I+b^4\lambda^2)v}
       \le C b^{-2}\pairing{v,(I+b^4\lambda^2)v}
\]
by Fourier Cauchy--Schwarz and ring counting.
Taking $b=\ell'$ on this field and its first two
differences proves \eqref{eq:fieldbox}. The old
zeroth order occupies $O(\ell^2)$ cells and the
other terms gain $l^{-2j}$. Also $|J|\le144\ell^2$
and the forms based in $J$ read only inside the
plateau of $h$. Apply \eqref{eq:windowA} and
\eqref{eq:Diterate} to obtain \eqref{eq:smallgain}.
\end{proof}

Keeping the old halo until \eqref{eq:smallgain} is
essential. For $q=0$ take the true constant field
$w=2\pi e_1/B$ from a unit period with zero twist.
Then $D_{k+1}(Y^+)[w]\ge c\kappa_0\ell'^2|w|^2$
while $M_T[w]\le C\kappa\ell'^2|w|^2$ for a one-block
receiver. The enlarged form would lose the factor
$l^{-2}$. Nor can the estimate $T_k\le C l^{-2}M_T$
be extended to arbitrary unions. On the full torus
the same constant gives $M_T[w]=0$ and $T_k[w]>0$.

\paragraph{Changing the integer representative.}

A local output with several inputs, or with a single
large input, keeps the list of old charges. Use its
new reserve
\begin{equation}\label{eq:carry}
  \mathcal R_{k+1}=4l^{-2}\sum_i\mathcal R_k(X_i)
                               +c_{\mathrm{r}}\mathcal E_k(q_X).
\end{equation}
This fits in \eqref{eq:jointwave} when
$c_{\mathrm{r}}<(1-\tau)/2$. Such an output keeps both
forms in \eqref{eq:zoneguard}. Call it unreduced.
A single small input can be rewritten, with just
the smooth form at output. Select a plaquette $c$
next to the centre of the \emph{old} block used for
the assignment and average the equivalent choices.
Replace its list by $\bar q\delta_c$ with
$\bar q=\sum q_X$, keeping only $c_{\mathrm{r}}\bar q^2$
as the new reserve. The total plaquette sum is preserved.
At this stage the neutrality of a local component
always refers to $\bar q$, independently of the charges
in \eqref{eq:wavechar}.

Let $s_X$ be a real current supported in a square of
side $C(1+s+R)\ell$ as in Lemma~\ref{lem:twoscales},
with $\mathcal C s_X=q_X-\bar q\delta_c$.
Route this same neutral difference as an integral
current $r_X$ on a dual tree in the square. Then
$r_X-s_X=\nabla g$ with $g$ zero outside a slightly
larger square, since the difference is closed and
has zero periods. First use the new representative
$b=\nu-r_X$. Write $Q=Q_{k+1}$. In the retained
Gaussian use the translation
\[
  \varphi_{k+1}=\varphi'+
               2\pi Q\mathcal K^\dagger\nabla^*A s_X .
\]
This is in the support of the Gaussian even at zeros
of $Q$. If $w'$ denotes the field with $b,\varphi'$,
the old field and the ratio of the Gaussian and
energy weights to the new ones are
\begin{align}
  w_{k+1}&=w'+2\pi Qs_X,\nonumber\\
  \mathfrak t_X(w')&=\exp\{-2\pi K\pairing{s_X,Aw'}
                   -2\pi^2 K\pairing{s_X,AQs_X}\}.       \label{eq:transwave}
\end{align}
Indeed the change of gradient is $2\pi QP_Ls_X$,
and the change in the other two components is
$2\pi(QP_T+P_H)s_X$ since both kill $\nabla g$.
The Gaussian norm on the image uses the inverse
of $Q$ there. Its cross term is
$-2\pi K\pairing{s_X,A\nabla\varphi'}$.
Expanding $V_{k+1}$ gives the other cross terms,
including $\Phi$, and the three quadratic terms add
as stated because $QP_H=P_H$. Distinct simultaneous
rewritings have disjoint patches beyond the range of
$AQ$ by the choice of $s$ and $L$. To return to the
convention of Proposition~\ref{prop:unfold} subtract
the chosen representative of the new list from $b$.
The closed difference gives a bijective reindexing
of the two periods and an integer gradient, with
its common Haar shift. Keeping an unchanged period
index for arbitrary representatives would not suffice.

For a factor \eqref{eq:wavechar} of total endpoint
charge $h$ the additional multiplier is
\begin{equation}\label{eq:transchar}
 \exp\Biggl(-2\pi\ii\biggl[
  \pairing{A\nabla\frac{1-Q}{\mathcal K}\sigma,s_X}
                  +\pairing{\sigma,g}-h\bar g\biggr]\Biggr).
\end{equation}
Indeed $\pairing{A\nabla\mathcal K^\dagger\sigma,\nabla g}
=\pairing{\sigma,g}-h\bar g$. For simultaneous replacements
use the sum of their $g$'s, including those from
unlabelled terms. Before returning to the convention
for representatives one has
\[
 \e^{\ii h\alpha+\ii\pairing{\sigma,\zeta_k-\bar\zeta_k}
                         +2\pi\ii h\bar g}
 =\e^{\ii h\alpha'+\ii\pairing{\sigma,\zeta_k}},
 \qquad \alpha'=\alpha-\bar\zeta_k+2\pi\bar g
                           \pmod {2\pi}.
\]
This is one translation for the whole product at
fixed history and noise. The next step adds its
increment to the same angle. The mean phases cancel
for opposite total charges and Haar integration
kills all other totals. The local factors retain
the full polynomial covariance including its zero
mode. The other terms of \eqref{eq:transchar} have
modulus one and are local by polynomial division.
The endpoint charges remain present even for a
coefficient constant in its local variable.

\begin{lemma}\label{lem:twoscales}
For a single small input let $P=1+s+R$ and put
$N_b(a)=\pairing{a,(I+b^4\lambda^2)^{-1}a}$.
There is one $s_X$ supported within $C P\ell$
of the chosen old block satisfying both bounds
\begin{equation}\label{eq:twoNs}
 N_b(s_X)\le C P^6(\ell/b)^2\,\mathcal R_k(X)/c_{\mathrm{r}},
                         \qquad b=\ell,\ell' .
\end{equation}
Also $|\bar q|^2\le C P^2\mathcal E_k(q_X)$.
The constants are independent of the number of waves.
\end{lemma}
\begin{proof}
\emph{The history still present.}
A block projection preserves connectedness for jumps
of length at most $s$, so a component is never split.
A rewriting discards the entire old list and starts a
new birth. There is at most one birth per block of
the birth scale, since only isolated components are
rewritten. At zero this is the assignment of plaquettes.
The distance from a retained point to the current
assigned support increases by at most
$(15s+C)\ell_i$ at step $i$, and the same is true
up to a fixed cell margin at entry. Summing this
geometric progression keeps the distance $O(\ell)$
at the old scale for $L\gg s$. All surviving points
of the small component are therefore within $C P\ell$
of the old centre.

Write $q_i^{\mathrm{new}}$ for the surviving births at
$i$ and $q^{(j)}=\sum_{i\le j}q_i^{\mathrm{new}}$.
Iteration of \eqref{eq:birthone} and \eqref{eq:carry}
gives
\begin{align}
 \mathcal R_k(X)/c_{\mathrm{r}}
   &=\sum_{i\le k}4^{k-i}(\ell_i/\ell)^2
                  \|q_i^{\mathrm{new}}\|_2^2\nonumber\\
   &\quad+\sum_{j<k}4^{k-1-j}(\ell_{j+1}/\ell)^2
                         \mathcal E_j(q^{(j)}).       \label{eq:ancestry}
\end{align}
Earlier distinct output groups have zero cross term
at the step where their shell energies were recorded.
If an ancestor has been replaced, none of its old
charges or old energies appears. This proves the
formula by induction, including the case of a fresh
rewritten charge. The polynomial convention at zero
is essential for adding the histories.

\paragraph{The short range part.}

Put $\Sigma(a)=(\operatorname{\sysr{adj}} A)\mathcal C^*
[(1-Q_k)/\mathcal K]a$. We use
\[
 s_X=\Sigma(q_X)-\Sigma(\bar q\delta_c)+s_2,
 \qquad \mathcal C s_2=Q_k(q_X-\bar q\delta_c).
\]
The curl identity follows from the symbol calculation
before Proposition~\ref{prop:unfold}. The telescoping
identity
\[
 (1-Q_k)q_X=\sum_{i\le k}(1-Q_i)q_i^{\mathrm{new}}
                            +\sum_{j<k} E_j q^{(j)}
\]
holds coefficient by coefficient. Use polynomial
quotients after division by $\mathcal K$ also at zero.
Since $\lambda/(1+b^4\lambda^2)\le b^{-2}$ and
$\mathfrak f_j\le C\ell_{j+1}^2$, the contribution
of one shell to the squared norm is at most
$C b^{-2}\ell_{j+1}^2\mathcal E_j(q^{(j)})$.
For one birth the squared kernel norm of
$(1-Q_i)/\mathcal K$ is bounded by $C\ell_i^2$,
summing $\min(C\ell_i^4,C\lambda^{-2})$ with
normalized measure, using the first value at zero.
Its translates at that scale overlap at most
$C P^2$ times by range and the birth restriction.
The squared contribution is thus at most
$C P^2(\ell_i/b)^2\|q_i^{\mathrm{new}}\|_2^2$.
Apply Cauchy--Schwarz to the sum of square roots
with inverse geometric weights $4^{i-k}$ and
$4^{j+1-k}$. Equation~\eqref{eq:ancestry} bounds
$N_b(\Sigma(q_X))$ by the right side of
\eqref{eq:twoNs} with $P^2$ instead of $P^6$.

\paragraph{The residual curl.}

For every shell, uniformly in the integer ratio,
\begin{equation}\label{eq:lastshell}
 \ell_{j+1}^2 Q_{j+1}^2\le 8\pi^2 C_A\mathfrak f_j,
 \qquad
 \ell_{j+1}^2\|Q_{j+1}q\|_2^2\le 8 C_A\mathcal E_j(q).
\end{equation}
For the first inequality set $r=L_{j+1}$,
$z=\dist(\ell_j v,\pi\Z)$ and $y=r^2\sin^2 z$.
Then $Q_{j+1}=Q_j\rho$ with
$\rho=(\sin(rz)/(r\sin z))^{16}$ by continuity.
For $rz\le\pi/2$ the cosine sum in \eqref{eq:originF}
gives $1-\rho\ge 8(r^2-1)z^2/(6\pi^2)\ge y/\pi^2$.
Otherwise $r\sin z\ge\sqrt2$ and $\rho\le 2^{-8}$.
Thus $1-\rho\ge\pi^{-2}\min(1,y)$, whereas
$y\rho^2\le\min(1,y)$ directly from the quotient.
Since $(\ell_j\sin v)^2Q_j^{1/8}=\sin^2 z$,
\[
 \ell_{j+1}^2\mathcal K Q_{j+1}^2
   =8 C_A Q_j^{15/8}y\rho^2
   \le 8\pi^2 C_A Q_j(1-\rho).
\]
This includes internal zeros without division by $Q_j$.
At zero momentum use \eqref{eq:originF}. The second
bound follows for arbitrary $q$ by \eqref{eq:waveenergy}
and $\det A\ge1/4$ from \eqref{eq:fixedslope}.

The support of $Q_k q^{(k-1)}$ has area at most
$C P^2\ell^2$. The square of its sum is therefore
bounded by $C P^2\mathcal E_{k-1}(q^{(k-1)})$ by
\eqref{eq:lastshell}. There are at most $C P^2$
births at $k$ here and $\ell^2\|Q_k\delta_c\|_2^2
\le C$ by the ring bound. It follows that
\[
 |\bar q|^2+\ell^2\|Q_k(q_X-\bar q\delta_c)\|_2^2
                 \le C P^2\mathcal R_k(X)/c_{\mathrm{r}}.
\]
This also bounds the single birth term for
$\Sigma(\bar q\delta_c)$. Applying \eqref{eq:lastshell}
instead to $Q_{k+1}q_X$ on its support of area
at most $C P^2\ell'^2$ gives the separate bound on
$|\bar q|^2$ in the statement.

To realize the residual curl, in a square of side
$C P\ell$ containing its support subtract row means
from the neutral array. Take the horizontal partial
sums of the remainders and the vertical partial sums
of the row means, repeated along each row. Both vanish
at the far edge. Rotating the resulting flux gives
the desired curl with zero exterior flux. Each partial
sum operator has norm at most the side by Cauchy--Schwarz.
Use the least squared norm solution there to respect
the symmetries of the square. Thus
\[
   \|s_2\|_2^2\le C P^4\mathcal R_k/c_{\mathrm{r}},\qquad
   \|s_2\|_1^2\le C P^6\ell^2\mathcal R_k/c_{\mathrm{r}}.
\]
The normalized sum of $(1+b^4\lambda^2)^{-1}$ is
$O(b^{-2})$, giving the required estimate from the
last inequality. All these squares fit since
$B/\ell'\ge L^3$.
\end{proof}

\paragraph{The gain on a rewritten component.}

For a rewritten one-block output use the regulator
\eqref{eq:zoneguard} with $D_{k+1}$ omitted. Its norm
is unweighted by $B_*$. Denote this kind of term by
type $\mathrm r$ and an unreduced term by type
$\mathrm n$. The ordinary norm $\|F_k\|$ is the sum
of the two suprema, with the factor $B_*^{|X|}$ on
type $\mathrm n$ alone. The field derivative convention
is that of \eqref{eq:directions}. For $k=1$ all
ordinary remainders were of type $\mathrm n$.

\begin{lemma}\label{lem:translatedgain}
For a single small input the operation
\eqref{eq:jointwave} followed by \eqref{eq:transwave}
and \eqref{eq:transchar} is bounded, through four
derivatives in old unit directions on the patch,
by $C_P$ times the incoming coefficient norm before
its size weight, times
\begin{equation}\label{eq:transout}
  \exp\Bigl\{\tfrac14 T_{k+1}(Y)[\sqrt K w']
                                  -K c_{\mathrm{r}}\bar q^2\Bigr\}.
\end{equation}
The constant can be taken polynomial in $P=1+s+R$
for the fixed margins. For a type $\mathrm r$ input
with nonzero charge there is the additional gain
$l^{-\pi K c_\nabla/4}$. A direction need only be
specified within $C P\ell$ of the assigned old block
to estimate the dependence of the rewritten coefficient.
This estimate transmits each available order up to
four with allowed mixed derivatives in other
components held fixed. For order $j$ in an explicit
period one needs only $4-j$ local derivatives.
\end{lemma}
\begin{proof}
\emph{Choice of reserve.}
Reduce $c_{\mathrm{r}}$ from \eqref{eq:birthone} so that
$c_{\mathrm{r}} C P^2\le(1-\tau)/4$ with the constant
in Lemma~\ref{lem:twoscales}. Its reciprocal need
grow only polynomially in $P$. The new reserve is
then covered by the unused shell energy in
\eqref{eq:jointwave}. For a rewritten input with
only $T_k$ the same choice spends at most one quarter
of the original $K\mathcal E_k/2$ on the new reserve
by further decreasing $c_{\mathrm{r}}$ if necessary.
For a carried component \eqref{eq:carry} also holds.

\paragraph{Derivatives and values use different lengths.}

Use a cutoff on a square of side $C P\ell$, equal
to one on $\operatorname{\sysr{supp}}(As_X)$ and with
differences through order two bounded by $C_j\ell^{-j}$.
For an old unit direction $f$ its product with this
cutoff has squared $(I+\ell^4\lambda^2)$ norm at
most $C P^2/K$ by the product rule and area bound.
Since $A$ commutes with $\lambda$, \eqref{eq:twoNs}
at $b=\ell$ gives
\[
  K|\pairing{s_X,Af}|\le C P^4\sqrt{K\mathcal R_k/c_{\mathrm{r}}}.
\]
Thus up to four derivatives on the density ratio
cost $C_P\exp(K\mathcal R_k/4)$ after using the
polynomial bound against the exponential. The other
derivatives go directly to the incoming coefficient.
For fields, take $L$ so large that the cutoff $h$
of \eqref{eq:fieldbox} is one on $\operatorname{\sysr{supp}}(As_X)$.
Now use $b=\ell'$ to obtain
\[
  2\pi K|\pairing{s_X,Aw'}|
  \le \tfrac K{16}M_T[w']+C K N_{\ell'}(s_X)/\kappa .
\]
The remaining term in the exponent of \eqref{eq:transwave}
is nonpositive. The translated argument $Qs_X$ itself
can reach much farther than the cutoff. For that term
use the whole-torus estimate
\[
  \biggl[1+\sum_{j=1}^4(\ell'^2\lambda)^j\biggr] Q^2
                      \le C/(1+\ell'^4\lambda^2).
\]
To obtain this inequality from \eqref{eq:wavepoly}, treat the
ranges $\ell'^2\lambda\le1$ and $\ell'^2\lambda>1$ separately.
Applying it to the translated field gives
$(T_{k+1}+D_{k+1}(J))[Qs_X]\le C(\kappa+D_*)N_{\ell'}(s_X)$.

Before translation the form in \eqref{eq:jointwave}
is at most $3M_T/16$ by \eqref{eq:smallgain} and
large $L$. Bound its value at the translated sum by
twice its value on each summand. In units $K/2$ the
coefficient on $M_T[w']$ is at most
$2(3/16)+1/8=1/2$. The total other field cost is at
most $K\mathcal R_k/4$ if
\[
 L^2\ge C P^6(1+D_*+\kappa^{-1})/c_{\mathrm{r}},
\]
by \eqref{eq:twoNs}. This leaves enough of the old
reserve for the derivatives as well. Since
$M_T\le T_{k+1}$, this proves \eqref{eq:transout}.
The incoming readings, the local integrals of
$w'$ in the translation ratio and the derivatives
just used lie in the stated patch. The factor
\eqref{eq:transchar} has no field derivative.
New unit gradient directions restricted to that
patch have old norm at most $l^{-1}$.

\paragraph{An already concentrated charge.}

For a type $\mathrm r$ input the current list is a
single $q\delta_x$. We claim
\begin{equation}\label{eq:isolatedenergy}
     \mathcal E_k(q\delta_x)\ge
                     (2\pi c_\nabla\log(l)-C)q^2 .
\end{equation}
The symbol estimates are uniform by
Lemma~\ref{lem:fixedslope}. Near zero one has
$\det A/\mathcal K=c_\nabla/|p|^2+O(|p|^{-1})$.
On $C_1/\ell'\le |p|\le c_1/\ell$,
$E_k\ge1-C\ell^2|p|^2-C(\ell'|p|)^{-16}$
by the two sine bounds. The normalized momentum sums
of the errors after multiplication by the symbol
are bounded by constants, summing on dyadic rings.
For $|p|^{-2}$ the difference from the normalized
integral is bounded by
$C B^{-1}\int_{C_1/(2\ell')}^\infty r^{-2}\dd r$
plus $C\ell'/B$ on the two boundary rings, by the
gradient bound on each mesh cell. The radial integral
times $4\pi^2/(2\pi)^2$ gives $2\pi\log(l)+O(1)$.
Discard the nonnegative contribution elsewhere.
This proves \eqref{eq:isolatedenergy}. The $T_k$-only
bound spends one quarter for integration and at most
one quarter for the new reserve. The remaining
$\exp(-K\mathcal E_k/4)$ gives the asserted gain for
$|q|\ge1$, taking $L$ sufficiently large before
increasing $K$.
\end{proof}

\needspace{7\baselineskip}

\subsection{Localization of the quadratic interaction}\label{loc:14.4}

Consider first the translation invariant terms. Write
$A_x$ for the single-cell form in \eqref{eq:windowA}. At scale
$k$ the local quadratic left in the interaction is
$Y_{k,x}=K\mu_k A_x(w_k)/2$. Let $S_x$ sum the isolated small
ordinary terms assigned to $x$ whose vortex charge is zero
after integration and change of representative. Exclude the
quadratic itself and the families converted at this step.

\begin{lemma}\label{lem:subtract}
The constant and the quadratic which can be extracted from
$S_x$ are $S_x(0)$ and $KJ_k A_x/2$ with
\[
             J_k=\frac{S_x''(0)[e_1,e_1]}{Kc_\nabla}.
\]
After subtraction the linear operation on the small neutral
terms gains $C l^{-4}$ before the position sum.
\end{lemma}
\begin{proof}
A constant gradient $c$ is tested using a local primitive.
The complete sum at $x$ is even by conjugation and its Hessian
on constants is a scalar matrix by square symmetry. Since
$A_x(c)=c_\nabla|c|^2$, this fixes $J_k$. To see why the next
order is four, approximate the field on the old reading set
by its constant and linear parts at bond midpoints. In old
units these have sizes $O(l^{-1})$ and $O(l^{-2})$ and the
error has size $O(l^{-3})$. Inversion about $x$ cancels the
mixed quadratic term between the constant and linear fields
in the sum. The two remaining quadratic errors and the fourth
order Taylor remainder thus cost $O(l^{-4})$. Lemma~\ref{lem:neutralwave}
proves the estimate through four derivatives, including the
correction from replacing the constant by the actual local
form. The per-centre version is proved in
Proposition~\ref{prop:allBstep}.
\end{proof}

The resulting change of variables in the interaction is
\[
 \mu_{k+1}=\mu_k+J_k,\qquad
 a_k=S_x(0)+\frac{\mu_k}{2N}\sum_p E_k(p).
\]
The vacuum is multiplied by $\exp(Na_k)$. Indeed for the
set $S$ of distinct assigned centres multiply by
\[
 \e^{Na_k}\prod_{x\in S}\e^{-a_k}
 \sum_{E\subset S^c}\prod_{x\in E}(\e^{-a_k}-1)=1.
\]
At an isolated centre with raw value $a_k+Y+R'$ the new
remainder is $\e^{-a_k}R'+(\e^{-a_k}-1)Y+(1+a_k)\e^{-a_k}-1$.
This accounts also for the empty alternative. The trace term
in $a_k$ is of order $|\mu_k|/\ell_k^2$ per centre. Using a
scalar of order $|\mu_k|$ at every centre would destroy the
position estimate.

\paragraph{Neutral extraction in the ordinary gas.}

At zero connection choose the angular cutoffs even,
the placements and the tie weights equivariant under
translations and the square group. For the electronic
input the symmetries must be imposed on the complete
coefficients. In Proposition~\ref{prop:restore} first
restore the failed variables in the two logarithms.
At fixed physical star set this leaves the full high
Gaussian integral or its logarithmic coefficients.
In an exterior expansion in $f^\alpha\bar f^\beta$
with hole values $f_h$, the permutations and order
reversal following that proposition give
$\overline{c_{\alpha\beta}(f_h)}=c_{\beta\alpha}(f_h)$
and $c_{\alpha\beta}(\bar f_h)=c_{\beta\alpha}(f_h)$,
with the corresponding exchange of internal signs.
Pair these indices before extraction on the physical
contour. The recomposed terms have reality, conjugation
symmetry and covariance under simultaneous spatial
changes of the arguments and indices. This statement
does not require a fixed conditioned white subgrid to
have the symmetries. The low filter, in contrast,
remains in the restored covariance. Evenness alone
would allow a perturbation of its profile by
$(z_1^2-z_2^2)\chi(|z|)$ in the transition annulus.
For a radial profile nonzero there, the cross term in
the square breaks axis exchange. This explains the
condition on $\tau_f$ preceding Lemma~\ref{lem:split}.
Use the actual low arguments and star sets for the
exclusion tests. Indices used solely in a positive
majorant are summed within their coefficient.
The symmetric cell average, internal paths at zero
connection, box forms and real Gaussian restrictions
commute with these operations. Even for even $n$,
rotation about a geometric cell centre maps the fine
grid into itself, since twice its coordinates are
integers of the same parity. The odd block ratios
preserve centres on the cell lattice. The projections
use Haar probability, so sign reversal pairs opposite
endpoint characters and vortex lists. Representatives,
connecting paths and local fluxes are chosen with
symmetric ties before the products are formed.
Consequently the sum of all ordinary contributions
assigned to a fixed old block is equivariant under its
square group and even in the field. Reality holds for
real parameters. These linear symmetry identities
extend to complex trial marginals at fixed real $K$.
The test for a short lift must treat both axes alike.
In particular at first entry keep winding in either direction
among the permanent labels, irrespective of the
direction later used to measure a current.
Averaging the individual factors of an already
formed gas without a symmetry of the coefficient
identities would not justify them.

For a prescribed old block $D$ let $S_D$ be the sum of
the integrated and rewritten small neutral singleton
contributions from $F_k$ assigned to $D$, including
their probabilities $1/|X|$. Do not include the
marginal term or a link converting at this step.
All these histories have the same receiving block $Y$.
In the singleton sector every other receiver is more
than $s$ blocks away. Neither its old exclusions nor
its shell integrals test the shape assigned to $D$.
The neutral change of representative leaves no local
charge or endpoint, and preserves the entire period
sum by reindexing. The empty-site adjustment also
tests only $Y$. Thus the local functions can be added
before extraction. For two retained lists of the same
total charge this argument would fail if their
individual plaquettes were still tested. The assignment
to $D$ uses no boundary of $Y$, even at a corner.
Every term reads a patch of radius $C P\ell$ about
$D$. After the rewriting $w'$ there is a gradient.
Indeed there is no remaining local charge in the
patch, other charges are beyond the range of $Q$,
and the patch has a contractible enlargement. The
local primitive extends by site values and may be
varied irrespective of zeros of $Q$.

\begin{lemma}\label{lem:neutralwave}
Let $f_D$ be the sum of the incoming norms assigned
to $D$ for these terms, multiplied by their constants
in Lemma~\ref{lem:translatedgain}. There is a scalar
$J_k=\Lambda_k F_k$, independent of $D$, such that
\begin{align}
  S_D(w')&=S_D(0)+\tfrac K2 J_k A_D(w')+
                       \operatorname{\sysr{Rem}}_D(w'),\nonumber\\
 |J_k|+|S_D(0)|&\le C f_D,\qquad
       |\operatorname{\sysr{Rem}}_D|_{\mathrm r}
                  \le C_{P,\kappa} l^{-4} f_D .       \label{eq:neal}
\end{align}
The last norm is in the receiving block, with
zero charge. Constants grow at most polynomially in $P$
for the fixed margins.
\end{lemma}
\begin{proof}
\emph{The polynomial on bond midpoints.}
Let $o$ be the centre of $D$ and use positively
oriented edges with initial site $x$. For $w=w'$
set
\[
  H_{ij}=\nabla_j w_i(o),\qquad
  c_i=w_i(o)-H_{ii}/2,\qquad
  b_i(x)=\sum_j H_{ij}(x_j-o_j+\delta_{ij}/2).
\]
Here $H$ is a local Hessian, symmetric because the
field is a gradient. Thus $b$ is the gradient of
the quadratic polynomial of matrix $H$, and $c$
is a constant gradient. The remainder $r=w-c-b$
and its first differences vanish at $o$. Define
\[
  V=\sqrt K\,\ell'\max_{j\le2}\ell'^j
       \sup_{\dist(x,D)\le C P\ell}|\nabla^j w(x)|
\]
with enough padding for the stencils. Telescoping
first the differences of $r$ and then $r$ along
coordinate segments gives
\[
  \|c\|_k\le C l^{-1}V,\qquad
  \|b\|_k\le C P l^{-2}V,\qquad
  \|r\|_k\le C P^2 l^{-3}V
\]
on the old patch, also for the first two differences
in \eqref{eq:directions}. The same linear decomposition
on an external unit direction uses $V\le1$.

\paragraph{The coefficient.}

By translation invariance $A_D(c)=c_\nabla\ell^2|c|^2$
on constants, including when forms based in $D$
extend past its boundary. Define $J_k$ by
\[
  \partial^2 S_D(0)[e_1,e_1]=K c_\nabla\ell^2 J_k .
\]
This gives the first bounds since $\|e_1\|_k=\sqrt K\ell$
and $c_\nabla$ is bounded below. All constant pairs
match by square symmetry. Inversion about $o$ sends
the constant bond field to its negative and the
gradient $b$ to itself. Hence the mixed constant and
linear pairing vanishes for both quadratic forms.
The unused pairs are bounded by $C_{P,\kappa} l^{-4} f_D V^2$,
since the first possible ones contain $c,r$ or $b,b$.
For the reference form this uses
$K A_D(f)\le C\|f\|_k^2$ from \eqref{eq:windowA}.

\paragraph{Derivatives and absolute summation.}

Write $S_D=\sum_a S_a$ and let $f_a$ be the corresponding
shares of $f_D$. Put $\mathcal U=T_{k+1}(Y)[\sqrt K w]$.
For local gradients $v_j$ and $0\le i\le4$,
\begin{equation}\label{eq:oldjets}
 |D^i S_a(w)[v_1,\ldots,v_i]|
  \le C_P f_a\,\e^{\mathcal U/4}\prod_{j=1}^i\|v_j\|_k .
\end{equation}
This is \eqref{eq:transout} by multilinearity. The
translation is fixed in the test directions and the
derivatives of the density ratio use the old patch.
There is no radial derivative after \eqref{eq:angjets}.
Odd Taylor terms vanish by evenness after the sum.
To implement this in a norm summing absolute histories,
for each constituent $S_a$ define $J_a$ by the same
directional formula and
$B_a=\partial^2(S_a-KJ_a A_D/2)(0)$.
Use for its remainder
\[
  S_a(w)-\operatorname{\sysr{Taylor}}_3 S_a(w)
   +\tfrac12\bigl[B_a(w,w)-B_a(c,c)-2B_a(c,b)\bigr] .
\]
Their sum is exactly the required remainder since the
discarded terms sum to zero. This implements the
cancellations before taking the absolute bounds.
For $i<4$ apply Taylor of degree $3-i$ to $D^i S_a$.
The error on $i$ new unit directions uses $D^4 S_a(tw)$
with $4-i$ additional arguments $w$, integrated with
weight $(1-t)^{3-i}/(3-i)!$. At $i=4$ use the derivative
directly. Thus the first difference costs
$C_P f_a l^{-4} V^{4-i}\e^{\mathcal U/4}$, also at $i=4$
with $V^0=1$.

For the quadratic difference, $B_a$ has old operator
norm at most $C_P f_a$ by \eqref{eq:oldjets} at zero
and \eqref{eq:windowA}. Polarize the two subtractions.
For two independent new unit directions $v,z$ the
surviving pairs are
\[
  (c_v,r_z),\ (r_v,c_z),\ (b_v,b_z),\
  (b_v,r_z),\ (r_v,b_z),\ (r_v,r_z).
\]
Their powers are respectively $4,4,4,5,5,6$.
Replacing either argument by $w$ adds a factor $V$
to its bound. Hence the cost through order $i\le2$
is $C_P f_a l^{-4}V^{2-i}$, and it vanishes above
order two. This includes differentiation of both
slots even when the undifferentiated value vanishes.

To justify the common exponential on the segment,
use the entire support of the receiving taper.
Indeed by isolation the patch free of curl includes
the entire $2\ell'+4$ collar used by $T_{k+1}$, since
the range of $Q$ is below $s\ell'/4$. Extend a primitive
$\psi$ by site values from this larger square. Then
$w+(t-1)\nabla\psi$ realizes the segment there without
changing the outside charges or the periods and replaces
the smooth quadratic by $t^2$ times itself.
By \eqref{eq:fieldbox}, $V^2\le C T_{k+1}[\sqrt K w]/\kappa$.
The unused quarter of this form in the exponent absorbs
$(1+V)^4$. This proves \eqref{eq:neal} through order
four with no fifth derivative.
\end{proof}

\needspace{7\baselineskip}

\subsection{Separated components}\label{loc:14.5}

An interaction may depend on two small regions separated by
many ranges of the covariance being integrated. Filling the
space between the regions at the first step would require a
spatial decay which the electronic estimate does not give.
We keep both regions until the scale at which they can be
treated together.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/14-ranges.pdf}
 \caption{Three separated pieces as the range of the covariance
increases. The bars indicate which pieces can first interact
through a finite-range contraction. A possible contraction does
not oblige us to select it.}\label{fig:ranges}
\end{figure}

Before writing the estimate for the second output, we
consider families whose separated dependence becomes local.
As Figure~\ref{fig:ranges} suggests, a charged insertion can
remain separated for many
steps. A fixed cost per endpoint at each step would
grow with the number of scales. We keep the original
endpoints and show how to sum the cost of the new
attachments, conditional on a bound for the ordinary
trajectory. For the second output this condition
concerns $b_1$ alone.

\paragraph{Propagation and conversion.}

Use the same assignments as for the ordinary gas,
including the empty sites. Group by proximity of the
assigned supports, then by the original links. Every
joint coefficient at the first output, including a
physical or permanent period coefficient, joins all
its representatives by one indivisible abstract link.
A family
is a connected component after the latter operation.
Its local variables are the proximity components only.
Every local component of a family contains an old
representative, called an endpoint below, since the
only connections across proximity components are
the old links. Include a one-component permanent
label with its endpoint even at zero charge.
A proximity component without any incoming marked
variable is ordinary.

Retain the projections \eqref{eq:wavechar} with
their original positions, the common angle and the
individual factors \eqref{eq:dressone} for delayed
links. In each integration the product of noise
characters stays inside the expectation. A small
isolated component can be rewritten as above, with
\eqref{eq:transchar} on the endpoints. All other
components keep their lists and both field forms with
\eqref{eq:carry}.

\paragraph{Separation at the receiving scale.}

Let $r_f$ bound the ranges in receiving units of
the shell covariance, field shifts, charge energy
and the kernels in \eqref{eq:transwave} and
\eqref{eq:transchar} after the common Haar shift.
Include fixed stencils and add the ranges of kernels
composed at this step. Their polynomial degrees give
a fixed bound independent of $s$ and $l$. Choose
$s>16(1+r_f)$ even and then $L$ sufficiently large.
Allow field readings in the closed $s/2$-block
neighbourhood of each component $X$, including both
ends of every bond. This contains the initial patches
of \eqref{eq:firstpatch}. Write $[X]$ for the union
of the blocks as sets of sites and $Y_X$ for the
assignment before grouping. Every old reading $x$
satisfies
\begin{equation}\label{eq:readseparation}
 \dist_\infty(x,[Y_X])\le(16s+4)\ell\le\ell'/4 .
\end{equation}
Indeed a small component needs at most fifteen
jumps of length $s$ to its assigned block and a
large one retains every parent. Add the old reading
radius and block diameter. The birth and endpoint
bound in Lemma~\ref{lem:twoscales} and the routing
square there also fit within $\ell'/4$ for large $L$.

Different local outputs have assigned sites at
distance at least $s\ell'+1$. Thus even their old
readings are separated by $(s-1/2)\ell'$. Cross
covariances, mixed shell energies and shifts from
the other list vanish. On a joint coefficient one
can consequently integrate the different arguments
successively. Within each output keep the joint
Gaussian. Old exclusion tests have range at most
$(s+O(1))\ell$ and cannot couple the outputs either.
The new convolutions stay within $(1+r_f)\ell'$
of the assignment. Hence the new readings fit again
in the allowed neighbourhood, with no change to the
number of occupied blocks.

Unless a permanent label is present, let $D(P)$ be
the maximum of the original link lengths in the
family, recalculated after mergers. When $D(P)>\ell'$
retain all the links. When $D(P)\le\ell'$ use
\eqref{eq:wavepath} on all of them at once. Each
individual dressing replaces $w'-\Phi$ by $w'$ there.
In the original common lift of each link, connect its
endpoints to one of them by paths of length at most
$C D(P)$ per unit charge. These paths can be chosen
inside that lift. Distinct links need not share one
choice of origin. Their representations have been
kept separately, with no transfer of endpoint charges
between sites. Each converted link now joins endpoints
within $s$ receiving blocks, hence the whole family
has one proximity component. Its new dependence on
the plaquette list is local by the polynomial
$(1-Q_{k+1})/\mathcal K$. The paths and the resulting
list readings are inside the permitted neighbourhood.
Even on a circuit the identity is applied to each link
with its own dressing. A long component with a circuit
cannot undergo a small local Taylor extraction while
that circuit survives, since its block count is at
least $c B/(s\ell')>16$. A converted output is type
$\mathrm n$, with no further extraction on this step.
Any family with a physical or explicit period label
remains marked to the end. In the physical calculation
the background period labels are retained at order zero.

\paragraph{Independent tests and physical restriction.}

Two horizontal strips at $q=0$ illustrate a domain
issue. Their horizontal circuits have the same integral
of $w_k$ by \eqref{eq:retained}. Varying just one
of these integrals is impossible in that field.
We specify the extension used for the norm before
taking any derivative of a joint coefficient.

Fix a common base field and the integer history.
For ordinary and delayed terms with the characters
and dressings stripped, the arguments in the norm
range independently over
\[
  (w_k+\nabla v_i+\symbf{\sigma}_i/B)\bigr|_{U_i},
       \qquad U_i=\text{the reading neighbourhood of }X_i .
\]
Use the actual argument in its own regulator. For
permanent or physical coefficients take the common
base at zero twist, use only $\nabla v_i$ and, for
the curvature, keep the single explicit polynomial
at fixed $\widetilde w_k$ below. On these products
a local operation refers only to the argument of
that component. The partition function always uses
the common restriction with the original two integer
periods.

At first entry the untagged domains lie in the short
lift. All added fields there are exact and give the
independent primitive shifts of Lemma~\ref{lem:firstwhite}.
For a long term the added gradients telescope even
on a circuit. The mixed translations in
\eqref{eq:fixedwhiteperiod} therefore need no change.
For the induction, at fixed noise the additive shifts in
\eqref{eq:wavesplit} and the first line of
\eqref{eq:transwave} are independent of these variations.
The compatible base is pulled back with its old lists.
By \eqref{eq:readseparation} each old neighbourhood
lies in just one receiving neighbourhood. Restrict its
new variation simultaneously to all children in it.
This lies in the old product domain. A new unit test
has old difference norm at most $1/l$, and the old
harmonic cost is at most one by restricting the same
representation. It vanishes on a lifted patch.
At a merger take the common restriction before the
single union estimate. On distinct receivers paste
the changed bond values on their disjoint reading
sets. Equations~\eqref{eq:wavegain} and
\eqref{eq:jointwave} apply to any such deterministic
bond vector. Their Gaussian square completions put
no condition on distant periods.

On a small neutral output the primitive and the
segment to zero exist by Lemma~\ref{lem:neutralwave},
with the other arguments fixed. Use the ratio in
\eqref{eq:transwave} on that local field. At conversion
use the prescribed paths in \eqref{eq:wavepath} with
the dressing cancelled against $-\Phi$. This defines
the coefficient on the enlarged domain even when the
whole receiver winds. The path identity with the
original character is needed only on the physical
restriction. The charge correction and
\eqref{eq:transchar} are independent of the variations.
These constructions use only the restricted bonds and
the specified history, hence agree on coincident
restrictions. They extend the estimates to the next
step without a Gaussian translation by a harmonic
field or any extra sum over periods.

For a joint coefficient keep an explicit sum of
decompositions in its variables. For a rewritten
neutral variable split into its value at zero and
its difference from that value. A constant is
independent of this local variable and uses neither a
field regulator nor a charge reserve for it. It keeps
the endpoint character and the occupied block.
A rewritten component of nonzero vortex charge has
only the second sector, with no evaluation at zero.
Keep an unreduced variable whole. Take the mixed
derivative norm of Section~\ref{loc:14.2} with the corresponding
regulators and multiply by the product of
\[
 u_i=\begin{cases}
  1 &\text{for a constant},\\
  H &\text{for the other rewritten sector},\\
  B_*^{|X_i|}&\text{for an unreduced component}.
 \end{cases}
\]
Sum these bounds over the sectors and the histories.
Write $z(P)$ for this sum and put
\[
 h_k(P)=(a_k^\sharp)^{t(P)}z(P)
              \prod_{a\ {\mathrm{endpoint}}} C_h'(1+|h_a|)^4 .
\]
This agrees with \eqref{eq:firstmarked} at entry,
with $t(P)$ the number of local components. Endpoint
factors run over all retained endpoints, including
those now in the same component. For delayed families
use the rooted sum $Z_k^m$ of $h_k(P)(D(P)/\ell_k)^3$
as in Section~\ref{loc:14.2}.

In the physical calculation fix the original site and
time labels. For each nonempty subset $I$ of them
let $\mathfrak h_k(I)$ sum the products of $h_k(P)$
over all positions and compatible lists of families
each bearing at least one such label and together
using $I$ exactly once. Use no diameter weight for
these families. For two labels this includes both one
and two families. In this calculation use the full
fourth powers also for unlabelled permanent families
at zero twist, with diameter $B$. For physical and
permanent variables in this calculation use $w_k-\Phi$
at zero twist with periodic gradient directions only,
including on winding components. No harmonic derivative
of a physical insertion is needed. The scalar contact
stays outside.

In the curvature calculation use for permanent
period families $\widetilde w_k=w_k-\Phi$ and
undressed characters. A derivative on the coefficient
at fixed $\widetilde w_k$ is called explicit. Give the
order $j=0,1,2$ its local norm through $4-j$ gradient
derivatives simultaneously per variable and weight it by
\begin{equation}\label{eq:periodradius}
 \frac{r_k^j}{j!},\qquad
 r_k=\frac{\rho_T B}{\sqrt K\ell_k},\qquad
                               0<\rho_T\le1 .
\end{equation}
Use the sum of these three norms, evaluating the
regulators at zero twist. In this class decompose a
neutral variable at $\widetilde w_k=0$ separately for
each order. This evaluation only splits a marked
coefficient. The ordinary vacuum is still evaluated
at $w_k=0$. Replace the endpoint factors by
$C_{\mathrm{per}}(1+|h_a|)^2$ for the permanent families
in the curvature calculation. Their diameter is $B$.
For either calculation let $z_k^m(x)$ and
$z_k^{\mathrm{per}}(x)$ sum the unlabelled delayed
and permanent weights at the same root $x$, including
their respective diameter factors. Use
\[
 Z_k=\sup_x\big(z_k^m(x)+z_k^{\mathrm{per}}(x)\big),
 \qquad Z_k^m=\sup_x z_k^m(x)\le Z_k .
\]
A root can lie in a delayed piece which later merges
with a period term. Count both classes together before
taking the supremum, also for a translated test square.
Adding separate suprema at each step could cost a
factor two for disjoint maximizing sets.

\needspace{7\baselineskip}

\subsection{The second integration step}\label{loc:14.6}\label{app:e3}

The output of the first integration contains local terms and
terms with separated components. During the second integration
one of the latter may become local. We keep its scale of origin
until the first scale at which this happens. This convention
prevents charging the same conversion at every later scale.

\paragraph{The ordinary part of the second output.}

For the unlabelled gas separate histories using only
ordinary objects at this step from those with an
incoming delayed link. Let $\mathcal P_{k+1}^{\mathrm{conv}}$
be the sum of the latter histories which become
ordinary. It has no part in the present extraction.
We now bound the entire first class, including
the terms with several inputs, for the measure
of Section~\ref{loc:14.3}.

\begin{proposition}\label{prop:ordinarynext}
Under the preceding local estimates and symmetries,
write $b_k=\|F_k\|+|\mu_k|$. For $b_k$ sufficiently
small the new Gaussian and charge sum use
\eqref{eq:retained} at $k+1$. The vacuum changes by
$\exp((N/\ell'^2)a_k^{\mathrm{vac}})$ and the ordinary terms
have the form \eqref{eq:firstordinary} with new indices,
where
\begin{align}
  a_k^{\mathrm{vac}}
       &=\frac{\mu_k\ell'^2}{2N}\sum_{p\ne0}E_k(p)
                              +l^2 S_D(0),\qquad
   \mu_{k+1}=\mu_k+\Lambda_k F_k ,                    \label{eq:nextvac}\\
  F_{k+1}
       &=\mathcal L_k F_k+\mathcal N_k(F_k,\mu_k)
                          +\mathcal P_{k+1}^{\mathrm{conv}},\nonumber\\
  \|\mathcal L_k\|&\le\tfrac12,\qquad
  \|\Lambda_k\|\le C_P,\qquad
  \|\mathcal N_k\|\le C_L b_k^2,\qquad
  |a_k^{\mathrm{vac}}|\le C_P l^2 b_k .                    \label{eq:ordnext}
\end{align}
The bounds on the linear maps use the symmetric
ordinary subspace. The nonlinear ordinary map is
analytic near the origin with a uniform radius for
the chosen $L$ and weights. This statement does not
bound the conversion term.
\end{proposition}
\begin{proof}
\emph{The singleton identity.}
The marginal on an old block $D$ is assigned to its
parent. For an isolated marginal apply
\eqref{eq:tracecell} with index $k$. The old block
has no charge, so averaging its quadratic leaves
its value on the new field plus the trace. Sum over
$D$ in the parent and use the exact additivity
$\sum_{D\subset D'} A_D=A_{D'}$. For the other
neutral small singletons sum \eqref{eq:neal} over
the same $l^2$ positions. All old centres, including
boundary ones, occur with their complete assignment
weights. This gives \eqref{eq:nextvac}. There are $l^2$
copies of $S_D(0)$ but only one increment $J_k$
multiplying $K A_{D'}/2$. At fixed $\mu_k$ the
trace in this formula is independent of $K$ since
the contraction carries $1/K$.
The constant is evaluated at $w=0$ on a rewritten
neutral patch. Using $w=\Phi$ there would add a
quadratic twist term to the vacuum. For instance
the extracted $K J_k A_D/2$ alone would add
$K J_k c_\nabla\phi^2/2$ after summing the torus.
For a charged singleton no such evaluation is used.

\paragraph{The norm of the linear map.}

A shape of $j$ old blocks containing a prescribed
block can be encoded by a doubled tree walk in at
most $(2s+1)^{4j}$ ways. For $j>16$ the total number
of parents is at most $4+8sj/l\le j/2$ by cutting
the walk into segments of span smaller than the new
side, with $L\ge128s$. Indeed take disjoint chunks of
$\lceil l/s\rceil$ consecutive vertices, allowing a
shorter last chunk. Each span is strictly smaller
than $l$, so at most four parents occur per chunk.
This gives
$4\lceil(2j-1)/\lceil l/s\rceil\rceil$.
The number of possible anchor blocks inside the
prescribed parent is $l^2$. For the small components
the shape count is polynomial in $P$. Thus
$f_D\le C_P\|F_k\|$ and the trace bound on $E_k$
proves the bounds on $a_k^{\mathrm{vac}},\Lambda_k$.

For a rewritten input, neutral subtraction gives
$l^{-4}$ per assigned old block by \eqref{eq:neal},
while a charged point uses \eqref{eq:isolatedenergy}
with the residual fraction of the exponent. For a
small unreduced input, rewriting removes at least one
factor $B_*$ from the weight, with the Taylor gain
in the neutral case only. A large input keeps both
forms and gains at least half the size weight in
the exponent. The determinant cost is exponential
in $j$ with uniform exponent. The product rule through
order four costs at most a fixed factor per input.
The total operator bound is consequently
\begin{equation}\label{eq:linconstant}
 C_P\Bigl[l^{-2}+l^{2-\pi K c_\nabla/4}
                  +(l^2+l^{-2})/B_*\Bigr]
      +l^2\sum_{j>16}(C_P/\sqrt{B_*})^j .
\end{equation}
For $Kc_\nabla\ge16/\pi$ take $L$ large and then
$B_*$ large compared with $C_P L^4+C_P^2$. This
makes \eqref{eq:linconstant} at most $1/2$ for all
$l\in[L,L^2]$. Here and below a fixed power of $P$
can be increased between estimates. All choices can
be made along the polynomial growth specified at
the parameter choices following \eqref{eq:periodrow}.

\paragraph{Several inputs and empty sites.}

The marginal as a raw object costs $C_\kappa|\mu_k|$.
Indeed $K A_D(w)\le C_r T_k(D)[\sqrt K w]/\kappa$
since its windows lie in the plateau for $\ell\gg R$.
Its derivatives are bounded by the same polynomial
absorption as at \eqref{eq:vacchange}. Retain a
multiple group as type $\mathrm n$, even when its
entire assigned support is one parent. Charge the
receiving weight $B_*^{|\cup S_i|}$ to the individual
assigned sets $S_i$. By \eqref{eq:jointwave} and the
shape count their raw sum rooted at a receiving block,
including $\e^{3|S_i|}$, is at most $C_L b_k$.
For a small object this uses one receiving block.
For a large object the sum costs at most
$l^2\sum_{j>16}(C_P/\sqrt{B_*})^j\|F_k\|$ after
increasing $C_P$ by a fixed factor.

Use \eqref{eq:distinctvac} with $a_D=a_k^{\mathrm{vac}}$
before grouping. Empty sites are disjoint from this
union and cost $O_L(b_k)$ each. The rooted tree
bound of Proposition~\ref{prop:entryone} gives
$O_L(b_k^2)$ for groups with at least two objects.
For the remaining singleton corrections use
$|\e^{-a|S|}-1|\le |a||S|\e^{|a||S|}$ within the
spare exponential. More explicitly write the raw
isolated neutral sum on $Y$ as $a+H_Y+R_Y$ with
$H_Y=K\mu_{k+1} A_Y/2$. Multiply by $\e^{-a}$,
add the unused site $\e^{-a}-1$ and remove $H_Y$.
The new remainder is exactly
\begin{equation}\label{eq:rawsingle}
 \e^{-a}R_Y+(\e^{-a}-1)H_Y+(1+a)\e^{-a}-1 .
\end{equation}
Keep each summand of $R_Y$ in its own type, including
multiple inputs on one block. The last two terms
cost $C_\kappa(|a||\mu_{k+1}|+|a|^2)$ in the smooth
norm, by the window estimate above and integration
of $-a\e^{-a}$ from zero. A charged singleton only
gets the multiplier. This proves the bound for
$\mathcal N_k$. The series of absolute estimates
continues to converge on a small complex ball of
activity variables. The operations used for the
linear part are linear there, and the remaining
power series starts in degree two.
\end{proof}

In particular the input at $k=1$ is the actual $F_1$
of Proposition~\ref{prop:entryone}, with its vortex
histories \eqref{eq:birthone}. The second vacuum is
$Z_{\mathrm{vac}}^{(1)}\exp((N/\ell_2^2)a_1^{\mathrm{vac}})$,
and $\mu_2=\mu_{\mathrm{w}}+\Lambda_1 F_1$. The residual
charge and wave kernels are those of
\eqref{eq:retained}--\eqref{eq:waveenergy} for the
new representatives at side $n\ell_2$. The remaining
estimate for the ordinary norm is
\[
  \|F_2\|\le \tfrac12\|F_1\|+C_L b_1^2+
                             \|\mathcal P_2^{\mathrm{conv}}\| .
\]
This displays explicitly where the delayed families
enter the second estimate, even in the absence of
physical letters.

\begin{proposition}\label{prop:allheads}
Fix $1/2<\theta<1$ and $L^{-1}\le\theta$. Suppose
$b_j\le b\theta^{j-1}$ for the steps used. Take
$Z_1\le e/\ell_1$, $Z_1^m\le e_m/\ell_1$.
For sufficiently small $b,e$, with the choices of
weights below, one has for each of those steps
\begin{align}
  Z_{k+1}&\le l^{-1}(1+C_L b_k)Z_k,\qquad
  Z_{k+1}^m\le l^{-1}(1+C_L b_k) Z_k^m,       \label{eq:allheads}\\
  \|\mathcal P_{k+1}^{\mathrm{conv}}\|
       &\le l^2(1+C_L b_k)Z_k^m,\qquad
                 \mathfrak h_{k+1}(I)\le\mathfrak h_k(I).
                                                       \label{eq:allconv}
\end{align}
In particular $Z_k\le 2e/\ell_k$. The same
nonincrease holds for the sum on the second physical
position restricted to descendants of a connected
contact. These conclusions require no estimate
on the decay of a pair correlation.
\end{proposition}
\begin{proof}
\emph{One local input alone.}
In calculating a local norm, hold every allowed
derivative in the other variables fixed. An isolated
constant in a rewritten neutral variable stays constant.
Here neutrality refers to the plaquettes. For arbitrary
endpoint sum its multiplier is exactly
$\exp(-\pairing{\sigma,\mathfrak f_k\sigma}/(2K))\le1$
by \eqref{eq:wavechar} and the common angle identity.
There is no charge to move and no change
of representative is needed. A nonconstant rewritten
neutral input gives a value at zero bounded by $C_P$
times its norm, and a difference bounded by $C_P/l$
times its norm. For the latter use one derivative along
the gradient segment of Lemma~\ref{lem:neutralwave}
and the unused smooth exponential. For positive
derivative orders use the old norm of a new direction,
at most $1/l$, directly. Thus the sum of the two new
weights costs at most $C_P/H+C_P/l$ relative to
the old one. A charged rewritten input has the gain
$C_P l^{-\pi K c_\nabla/4}$, here without a position
sum. A small unreduced input costs at most
$C_P(1+H)/B_*$ after rewriting. For a large input
of size $j>16$ the ratio is at most
$(C/\sqrt{B_*})^j$ by the parent bound and
\eqref{eq:jointwave}. Choose $H$, then $L$ and
$B_*$ large enough that the first three ratios are
at most one and the last leaves at least $\e^{-3j}$,
with an additional exponential available if needed.
All the strict inequalities for the nonconstant
sectors can be imposed with fixed slack. Applying
these estimates in the different variables is valid
in the mixed norm by successive linear operations.
In particular the value and difference decomposition
does not cost a new factor two per endpoint per step.

\paragraph{The permanent convention.}

At fixed $\widetilde w_{k+1}$ the split of
$\widetilde w_k$ and its translation by $2\pi Qs_X$
are independent of $\phi$. The phase change
\eqref{eq:transchar} is also independent of $\phi$.
The ratio \eqref{eq:transwave} uses
$w'=\widetilde w'+\Phi$. On the small square,
$r_{k+1}e_1/B$ is an exact direction of old norm
$\rho_T/l$. Hence its derivatives on the ratio
cost the derivative estimate of
Lemma~\ref{lem:translatedgain} with this extra factor
per slot. The Gaussian integration uses the same
determinant as at zero. For an incoming explicit order
$i$ and outgoing order $j\ge i$, the old derivatives
needed in a variable are at most
$(4-j)+(j-i)=4-i$. In subtracting a neutral value
the one derivative used on the segment is within
that bound since $4-j\ge2$. The radii satisfy
$r_{k+1}/r_k=1/l$ and division by factorials pays the
Leibniz coefficients. Equivalently apply the local
estimates to arrays indexed by explicit order and
sum the bounds on the outgoing orders for each fixed
incoming order. This multiplies only the nonconstant
or unreduced local costs by a fixed constant already
allowed above. On an isolated constant the array is
diagonal with ratio at most one. In several variables
use these bounds successively, retaining mixed orders
in all untouched variables.

When a delayed or ordinary input first joins a
permanent period term, decide this from the assigned
sets and links before evaluating the Gaussian integral.
Change its convention once to $w=\widetilde w+\Phi$
in all its arguments. More explicitly write the
incoming polynomial as $\sum_i\phi^i f_i$ with the
factorials included in $f_i$. Let $J$ be the arguments
still in true fields which now change convention.
With $e=e_1/B$ the new coefficient at order $j$ is
\[
  \sum_{i=0}^j\ 
  \sum_{\substack{\alpha\in\mathbb N_0^J\\|\alpha|=j-i}}
       \frac1{\alpha!}
       \biggl(\prod_{\nu\in J}\partial_{w_\nu,e}^{\alpha_\nu}\biggr)
              f_i\bigg|_{w=\widetilde w} .
\]
In this convention an old permanent coefficient has
$J$ empty and an entering untagged one has only $f_0$.
Multiply the resulting polynomials in the same variable.
At order two each unordered pair of distinct arguments
contributes once and a repeated derivative has factor
$1/2$. This includes cross terms between different
incoming families. No new cost is charged to an old
permanent constant.

Weighting by $r_{k+1}^j$ assigns $r_{k+1}e$ to each
new direction. On a lifted patch its old norm is
$\rho_T/l$. For a neighbourhood with a circuit of
nonzero winding the harmonic part costs at most
$\rho_T B/\ell'$. Indeed the entire neighbourhood
projects onto the circle in a winding coordinate,
while the closed $s/2$-block enlargement of one
occupied block projects onto at most $(s+1)\ell$
sites. Hence $j_X=|X|\ge B/((s+1)\ell)>16$.
The polynomial $C_s(1+j_X)^2$ is covered by the
extra exponential on large inputs, or in the large
ordinary sum below. This test includes a circuit
even if the actual read paths omit one of its bonds.

A previously rewritten neutral difference can acquire
a nonzero explicit derivative at $\widetilde w=0$.
Split into the value and difference again for that
variable. This costs at most three in the weighted
sum since $H\ge1$ and the regulator at the evaluation
point is one. An old constant is unchanged. For $t$
variables the splitting and distribution of two
derivatives thus cost at most $C^t(1+t)^2$ in
addition to the large-size factors above. Use the
incoming mixed derivatives, so no sequential
differentiation beyond order four is involved.

Finally put the old dressings of this delayed input
into its permanent coefficient. If $S=\sum_a|h_a|$
and $D$ is the maximum link length of this input,
the sum of their frequencies has absolute value at
most $C D S/B$ by neutrality on each original link.
Writing it as $\omega$, we have
\[
  1+r_{k+1}|\omega|+\tfrac12 r_{k+1}^2\omega^2
       \le C (D/\ell)^2\prod_a(1+|h_a|)^2 .
\]
The right side uses two of the three diameter powers
of this delayed input and the decrease of endpoint
powers from four to two. The change in constants
from $C_h'$ to $C_{\mathrm{per}}$ covers the other
one-time costs by taking their ratio sufficiently
large, since $t$ is at most the number of endpoints.
In a family with a permanent input the output diameter
$B$ is already supplied by that input. An ordinary
attachment, which has no old endpoint, pays its
convention change in its own object bound. A
permanent input never pays a second change.
For the physical calculation everything is at zero
twist, so no convention change or loss of endpoint
powers occurs.

\paragraph{Mergers and conversion.}

Use \eqref{eq:jointwave} once on a multiple local
component. It stays unreduced. The size of its union
costs at most the product of the individual receiving
size weights. Relative to the marked input weights,
before the factors $a_k^\sharp$, this costs at most
\[
 C_2^{v_{\mathrm{sm}}}\prod_{i:\,|X_i|>16}\e^{-3|X_i|}
\]
for its marked variables, with a factor $C_2$ per
small one, times the ordinary attachment weights.
Indeed a small one uses one receiving block, and
$C_2$ includes $B_*$, the product rule and integration
on at most 16 old blocks. A large one uses the half-size
bound. A constant variable has no incoming allowance
and can be included in the union bound. Choose
$a_{k+1}^\sharp\ge A_*\ge\max(2,C_2^2)$.
With $v\ge2$ marked variables the decrease in their
number releases $(a_{k+1}^\sharp)^{v-1}\ge C_2^v$.
With one marked variable and a merger the extra
$C_2$ can be assigned to one ordinary attachment in
that component. Distinct such components use distinct
ordinary objects. This includes mergers within one
joint input. The inequalities hold for each assigned
configuration with the actual fractional weights.

At conversion the final zone weight also becomes
available, paying a factor $B_*$ if an isolated
rewritten zone is made unreduced. The restored path
in \eqref{eq:wavepath} with its dressing has derivative
cost $C(1+\sum_a |h_a|)^4$ since the path lengths
per unit charge are at most $C\ell'$ and the new
unit directions have supremum at most
$1/(\sqrt K\ell')$. The correction in the list has
no field derivative. The released endpoint weights
pay this polynomial by
$1+\sum_a |h_a|\le\prod_a(1+|h_a|)$.
There is just one receiving component at conversion.

\paragraph{Counting the family at an arbitrary block.}

Assume inductively $Z_k\le 2e/\ell_k$. Put
\[
 a_k^\sharp=A_*\exp\biggl(\sum_{j\ge k}\alpha_j\biggr),
 \qquad \alpha_j=C_5(b+e)\theta^{j-1},
 \qquad z_m=l^2Z_k,\quad z_o=C_L b_k .
\]
Use the entry estimates with $a_1^\sharp=2A_*$
as an upper bound. The factor $l^2$ in $z_m$ is
sufficient since an assigned parent contains at least
one occupied old block of that input. There are exactly
$l^2$ such candidate blocks and all fractional choices
for each history sum to one. In particular no halo
factor multiplies $z_m$.

Use the ordinary raw bound in the proof of
Proposition~\ref{prop:ordinarynext}, including any
extra fixed factor for attachment, a possible change
of convention, and the empty sites. It gives the
row $z_o$ including $\e^{2|S|}$ for the assigned
support $S$. To check the dependence on the weights,
a small ordinary object uses one assigned block
and the additional merger cost $C_2$ only once.
For a large ordinary object the series is bounded by
\[
  C_2 l^2\sum_{j>16}(C_P/\sqrt{B_*})^j\|F_k\|
\]
with $C_P$ independent of $B_*$. This allows the
fixed polynomial from harmonic derivatives.
The vacuum rescaling contributes at most
$\exp(C_L b_k|S|)$ by \eqref{eq:nextvac}.
For a marked object write $j_{\mathrm{big}}$ for the sum
of its old sizes above 16. Its assigned union obeys
$|S|\le t+j_{\mathrm{big}}$. Apart from the diameter
comparison, the bounds above leave a factor at most
\[
  \exp(-\alpha_k t-3j_{\mathrm{big}}+C_L b_k|S|).
\]
Choose $C_5$ so large, and then $b+e$ so small, that
with $v=2D_s(z_m+z_o)$ one has
\[
 v+C_L b_k\le\min(\alpha_k,1),\qquad a_k^\sharp\le2A_* .
\]
This is possible since $l\le L^2$ and
$\ell_k^{-1}\le\theta^{k-1}$. The row $z_m$
thus includes $\e^{v|S|}$. In taking this bound
one can use the same numerical majorant for an input
in every possible merger. The changes of convention
and the size costs have been paid before the count.
There is no sum over binary choices to change a label.

Root a spanning tree at an object meeting the prescribed
receiving block. Its children have total weight bounded
by $\exp(D_s(z_m+z_o)|S|)$ by induction in the tree
height, as in Proposition~\ref{prop:entryone}. A marked
root thus costs at most $z_m$. If the root is ordinary
but the tree contains a marked input, distinguish a child
whose subtree contains a mark and sum its siblings by
the unrestricted exponential bound. For the sum $t_m$
of trees with a mark, the ordinary-root contribution
is at most $C_s z_o t_m$, using the spare
$\e^{|S|}$ for the factor $|S|$ from the attachment.
Hence $t_m\le z_m/(1-C_s z_o)$. This counts roots in
ordinary chains newly attached to a link as well as
roots at its endpoints.

For delayed inputs alone the surviving diameter comparison is
\[
 \biggl(\frac{\max_i D_i}{\ell'}\biggr)^3
       \le l^{-3}\prod_i(D_i/\ell)^3
\]
since all $D_i>\ell$. At conversion use the same
product without the $l^{-3}$, with left side one.
With a period input, use $(B/\ell')^3$ from one such
input with the factor $l^{-3}$, and the spare diameter
weights on delayed inputs for the change of convention
above. Consequently $l^{-3}t_m$ gives the first
bound of \eqref{eq:allheads}. Estimate the subseries
without any permanent ancestor by the same tree
calculation with $z_m=l^2 Z_k^m$ to obtain the
second bound there and the conversion bound.
This distinction is necessary. A long delayed link
can meet a permanent component far from a prescribed
root and supply the only block of the merged family
at that root. A count requiring a permanent ancestor
there would miss such a history. The induction closes
because
$\prod_{i\le k}(1+C_L b_i)\le\exp(C_L b/(1-\theta))\le2$
for small $b$.

\paragraph{The joint bound on a prescribed square.}

For the subseries with a delay and no permanent or
physical input keep $z_k^m(D)$ before the supremum.
Let $c_{k+1}(D')$ sum the incoming histories which
convert at this step and whose output meets $D'$.
Use their individual output norms of type $\mathrm n$
including $B_*^{|X|}$ after paying the endpoint factors,
with the assignment probabilities. Put
$g_k=(1-C_s z_o)^{-1}\le1+C_L b_k$. We have
\begin{equation}\label{eq:localconversion}
 l^3 z_{k+1}^m(D')+c_{k+1}(D')
 \le\sum_{D\subset D'} z_k^m(D)
              +(g_k-1)l^2 Z_k^m .
\end{equation}
Indeed a marked root meeting $D'$ has a child block
inside it before the assignment. The sum over its
possible assignments costs at most one for that event,
and the descendants have already been paid pointwise.
An ordinary root costs at most $C_s z_o g_k l^2 Z_k^m$
by the distinguished child estimate. At a fixed tree
and assignment the test $\max_i D_i>\ell'$ gives
exactly one output class. The two diameter comparisons
above thus use the same tree sum just once. At the
second step the input consists of the still delayed
families of the first output. At translation invariant
weights this gives
\[
 L_2^3 Z_2^m+\|\mathcal P_2^{\mathrm{conv}}\|
                  \le L_2^2 g_1 Z_1^m .
\]
Indeed the rooted rows are constant under translations
by receiving blocks. These translations preserve the
parent grids, path displacements, tie averages and
the vacuum on the occupied union. Moving a short lift
across a seam changes no displacement, and integer
gradient changes leave the characters unchanged.
The test directions translate with the lists.
Every nonempty support can be translated through the
root, and all conversions are unreduced, so the
rooted conversion sum dominates the ordinary norm.
The already converted inputs in $F_1$ undergo the
ordinary step of \eqref{eq:nextvac}.

More generally fix one square $D_n$ at level $n$.
At each $i\le n$ let $\langle\cdot\rangle_{i,D_n}$
average the rows over the level $i$ subdivision of this
square, with no supremum on its descendants. Then
\begin{align}
 \ell_n z_n^m(D_n)
 +\sum_{k=1}^{n-1}\frac{\ell_k}{L_{k+1}^2}
                  \langle c_{k+1}\rangle_{k+1,D_n}
 &\le \ell_1\langle z_1^m\rangle_{1,D_n}
       +\ell_1 Z_1^m\biggl(\prod_{k<n}g_k-1\biggr).
                                      \label{eq:boxconversion}
\end{align}
Multiply \eqref{eq:localconversion} by $\ell_k/l^2$
and average over the receiving squares inside $D_n$.
Every old square occurs exactly once. The leading
averages telescope, and $\ell_k Z_k^m\le
\ell_1 Z_1^m\prod_{i<k}g_i$ by taking a supremum
in the one-step estimate. Sum the remaining product
differences. This argument includes $n=1$. The sum
on the left can be large on a particular chain of
descendants without contradicting the average.

\paragraph{The labelled roots.}

Here use $z_m=l^2Z_k$ with the full unlabelled sum.
Fix an incoming compatible list for $I$ and its
assignments. All attached unlabelled objects lie in
components meeting that list. Collapse the prescribed
roots to one vertex for counting attachments only.
The cost is at most
\[
    \exp\biggl(D_s(z_m+z_o)\sum_{P\ {\mathrm{labelled}}}|S_P|\biggr).
\]
Use the full unlabelled diameter weights as upper
bounds. The labelled roots use none, since they
never convert. Their factors
$\exp(-\alpha_k t-3j_{\mathrm{big}}+C_L b_k|S_P|)$
pay the displayed exponential. The local estimates
apply with the endpoints still present, without
routing a nonneutral current. Sum over the assignments
with their probabilities. No position has to be
recovered from a prescribed output block, so there
is no $l^2$ here. The actual grouping decides whether
two labelled families merge. Conversely preimages
of separated output families can be combined since
their old exclusion tests have disjoint ranges.
Summing the incoming lists proves \eqref{eq:allconv}.
The distinct degree-two generator in the proof of
Proposition~\ref{prop:entryone} is preserved, so
nonnegative summation in the second position proves
the last assertion.
\end{proof}
\begin{corollary}\label{cor:secondout}
For the angular input of Section~\ref{loc:14.2} with the stated
smallness and the additional fixed choices of weights,
the first two interacting outputs at zero twist satisfy
\begin{align}
  \mu_1&=\mu_{\mathrm{w}},\qquad
  \|F_1\|\le C_L(e_o+|\mu_{\mathrm{w}}|^2)+e_m,\qquad
  Z_1^m\le e_m/\ell_1,\nonumber\\
  \mu_2&=\mu_1+\Lambda_1 F_1,\qquad
  Z_2^m\le (1+C_L b_1)e_m/\ell_2,\nonumber\\
  \|F_2\|&\le\tfrac12\|F_1\|+C_L b_1^2
                 +L_2^2(1+C_L b_1)e_m/\ell_1 .       \label{eq:secondout}
\end{align}
With \eqref{eq:sepentry} replace $e_m$ by $e_{\mathrm{sep}}$
in both delayed bounds and in the last summand of
the bound on $\|F_2\|$. The $\|F_1\|$ term retains
its original estimate.
The physical lists satisfy
$\mathfrak h_2(I)\le\mathfrak h_1(I)\le C_{U,T,L}$.
For every step covered by Proposition~\ref{prop:allheads}
the unweighted rooted norm of the permanent period
terms of order $j=0,1,2$ is at most
\begin{equation}\label{eq:perprop}
  2 j!\, e\,\ell_k^2 B^{-3}
     \biggl(\frac{\sqrt K\ell_k}{\rho_T B}\biggr)^j .
\end{equation}
Unweighted here removes the diameter factor and the
explicit derivative weight, retaining the local norms.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:entryone} is uniform with the
fixed extra weights used in Proposition~\ref{prop:allheads}.
For the zeroth order of a long group take
$\ell_1[C_L(e_o+|\mu_{\mathrm{w}}|^2)+e_m]$ small enough
for the initial $e$. This uses only polynomial costs
in the fixed ranges before increasing $u$. For the
positive orders take $\rho_T$ small after fixing
temperature by \eqref{eq:periodrow}. No factor
$\rho_T^{-1}$ enters the ordinary recursion.
The choices of $H$, $B_*$ and $A_*$ are polynomial
in $P,L$ since only up to 16 small blocks enter
a one-object local cost and any larger size pays
a fixed exponential per block. The ordinary row
constant, the necessary $C_5$ and the inverse small
radii may in turn be taken polynomial in these
weights. In particular $C_5$ only uses the ordinary
row, $D_s$ and $l\le L^2$, and the extra factors per
marked zone are estimated at $2A_*$ from the start.
This avoids any dependence of the choice of $R$
on the final temperature. Substitute \eqref{eq:allconv}
with $k=1$ in \eqref{eq:ordnext}. For
\eqref{eq:perprop} every permanent output has the
factor $(B/\ell_k)^3$ inside the joint row bounded
by $2e/\ell_k$. Remove it and the corresponding
$r_k^j/j!$ from \eqref{eq:periodradius}.
\end{proof}

The trace after these two operations has the vacuum
$Z_{\mathrm{vac}}^{(0)}\exp(N a_0^{\mathrm{vac}}/\ell_1^2+
N a_1^{\mathrm{vac}}/\ell_2^2)$ and the two integer period
sums in \eqref{eq:liftedwave}. Use $V_2$ with the
updated representatives, the Haar angle and the
real probability of covariance $Q_2\mathcal K^\dagger/K$.
The remaining gas has \eqref{eq:firstordinary} with
indices two, the surviving joint families and the
character and label rules above. At nonzero formal
twist keep the explicit terms through degree two.
The first output at $n\ell_1$ sites was the input to
this second one at $n\ell_2$ sites. The physical
identification of the independent stiffness variable
is still required.

\paragraph{Curvature across both integrations.}

Fix one second grouping before Taylor subtractions.
Let $s'$ sum the currents in \eqref{eq:transwave}
and $q$ denote the list before those changes.
At zero twist write $w'_2$ for the final field.
The argument of the first output is
\[
 w_1^0=w'_2+2\pi Q_2s'+\nabla\zeta_1+v_1(q).
\]
With $e=e_1/B$ the physical displacement is $\phi e$
at both levels. Write $\sum_{j=0}^2\phi^j P_j$ for
the product of the first outputs under this common
change, excluding the external dressings and the
density ratio. Use their explicit polynomials for
permanent terms and the simultaneous substitution
in Proposition~\ref{prop:allheads} for the others.
In particular $\widetilde w_1$ stays fixed on a
permanent term. Write $R$ for the product of the
ratios at zero twist and put
\[
 b=-2\pi K\pairing{s',Ae}+\ii\sum_\gamma\pairing{\gamma,e}.
\]
Here $A$ is the quadratic form, and the sum includes
each still external dressing once, also at conversion.
By \eqref{eq:transwave} and \eqref{eq:dressone} their
combined multiplier is $R\e^{\phi b}$. The noise law,
spent energy, stripped characters and
\eqref{eq:transchar} are unchanged. Thus the second
derivative inside this integral equals
\[
                  R(2P_2+2bP_1+b^2P_0).
\]
For a short bracket $P_0=0$ need not kill the middle
term. After conversion the corresponding frequency
is already in the true path field. At fixed volume
the strict Gaussian margins and the endpoint weights
justify the two derivatives. For the uniform recursion
keep the dressings outside until conversion, attachment
to a permanent term or the last integral. The vacuum
evaluations at zero true field have no twist derivative.
The harmonic factor of $V_2$ remains outside this
calculation.

For a direct sign check, in the lifted square for
any replacement, with plaquette origin $x$, one has
\[
  \pairing{s_X,Ae}=\frac{c_\nabla}{B}\sum_x(s_X)_1(x)
      =\frac{c_\nabla}{B}\sum_x(x_2-c_2)q_X(x),\qquad
  |\pairing{s_X,Ae}|^2\le c_\nabla^2 N_{\ell'}(s_X).
\]
Indeed use $\mathcal C=(-\nabla_2,\nabla_1)$ on the
square enlarged by one stencil and sum by parts.
The new charge at $c$ drops out. A positive horizontal
bond gives a dipole with moment one, even across a
seam where unrepaired coordinates would give $1-B$.
The bound uses the zero Fourier term and hence gains
$l^{-2}$ by \eqref{eq:twoNs}. Globally the unreduced
period vector $B^{-1}\sum_x\nu(x)$ decreases by
$B^{-1}\sum_xs'(x)$ since the integral routing differs
by a gradient. Thus the old minus new logarithmic
derivatives of the harmonic weights are
$-2\pi K\pairing{s',Ae}$ at first order and zero at
second order. A neutral replacement with empty
new list can still carry the first derivative.

\paragraph{Analyticity in the activity variables.}

At fixed real $K$ the ordinary and conversion maps
are analytic in the small trial variables used below.
Here is the justification for infinite history lists.
Assignments, compatibility and the splitting by evaluation
and subtraction are fixed. Test a norm by fixing each
required support or root, taking finitely many histories
and choosing a regulated derivative evaluation and a
unit phase separately on each. Include the indicated
weights. In a sum of norms make independent choices,
and in a maximum select one slot. The supremum of
these complex linear tests in modulus is the norm,
by approximation of the individual suprema.

On a closed finite polydisc inside the strict margins
let $g_a$ be the contributions to one such test,
keeping each neutral subtraction and the corresponding
symmetry sums intact. For fixed lists the operations
are multilinear with the Gaussian bounds already
proved or use entire scalar exponentials. Thus each
term is holomorphic, integrating on the fixed real
fields with the strict Gaussian margin. The tree
bounds give $\sum_a|g_a|\le C$ on this polydisc.
For any tail $A$ and $0<r_i<R_i$ the scalar Cauchy
formula with normalized angular measure gives
\begin{equation}\label{eq:testcauchy}
 \sum_{a\in A}\sup_{|z_i|\le r_i}|g_a(z)|
 \le\prod_i(1-r_i/R_i)^{-1}
    \int\sum_{a\in A}|g_a((R_i\e^{\ii t_i})_i)|\,\dd t .
\end{equation}
This tends to zero by domination as the tails decrease
to the empty set. Induct on the forward steps using
the same argument at each one. The unit ball of an
absolute sum space need not have uniformly small tails.

For an output of norm at most $C$ on a line disk of
radius $R$, every tested difference quotient at $z$
differs from its tested derivative by at most
$C|z|/(R(R-|z|))$. Comparing two quotients and taking
the norming supremum proves convergence in the complete
space, with derivative norm at most $C/R$. For completeness use the affine charts of primitives for
the given integer data and the tests of \eqref{eq:directions},
including every extendible gradient even outside the image of
the covariance. On compact subsets the regulator is bounded.
Integration along segments identifies the limits of the
derivatives of a Cauchy sequence with the derivatives of its
limit. Symmetries and restriction identities pass to this limit.
The norm estimate passes first to each finite sum of histories,
then to the full sum and finally to the suprema. For sums with
several field arguments the same compact chart argument
applies to each mixed derivative. Continuity on smaller
polydiscs now gives the vector Cauchy integrals, whose
coefficients are bounded by $C\prod_i R_i^{-d_i}$.
On a ball the homogeneous terms on lines are polynomials
by restriction to finite spans and polarization. The
geometric series of their norm bounds converges on
smaller balls. Only the single direction estimate is
needed for Lipschitz bounds, so no product of radius
losses over scales occurs.

In particular for $1/2<\theta<1$ and $L^{-1}<\theta$
the absolute estimates \eqref{eq:allheads}--\eqref{eq:allconv}
give on every slightly enlarged trial ball with the
required small geometric bounds
\begin{equation}\label{eq:histP}
  \sup_{1\le k<k_*}\theta^{-k}
          \|\mathcal P_{k+1}^{\mathrm{conv}}\|\le C_L e_m .
\end{equation}
This controls the dependence on the whole preceding
history, including all earlier ordinary terms.
For translation invariant trials keep the actual
lengths in \eqref{eq:boxconversion}. One has
\begin{equation}\label{eq:convlengthsum}
 \sum_{k<k_*}\theta^{-k}\|\mathcal P_{k+1}^{\mathrm{conv}}\|
 \le\sum_{k<k_*}\ell_k\|\mathcal P_{k+1}^{\mathrm{conv}}\|
 \le 2L^4 e_m .
\end{equation}
Indeed take $n=k_*$ there, use the translation
invariant sums of the individual output norms,
$\theta^{-k}\le\ell_k$, $L_{k+1}^2\le L^4$ and
$\prod g_k\le2$. Each nonempty converted support
is counted in the rooted sum after translation.
The first output includes its own immediate
conversions. On any line disk in these trials
the same estimate divided by the radius holds for the
derivative at the centre, by summing the norm bounds
under the scalar Cauchy integral as in \eqref{eq:testcauchy}.
For the microscopic input the right sides in
\eqref{eq:histP} and its invariant sum can use
$e_{\mathrm{sep}}$ throughout the same trial ball. Indeed
the supremum bound from \eqref{eq:localconversion}
and the sum from \eqref{eq:boxconversion} both start
with $\ell_1 Z_1^m$, and $\prod g_k$ is still
estimated using the original full rows. This also
gives the sharper Cauchy bound for trial variations
at fixed $K$ on that ball.

\needspace{7\baselineskip}

\subsection{The inductive estimates}\label{loc:14.7}

Use \eqref{eq:operation} on the output just obtained. Close
components see the same Gaussian and must be integrated jointly.
For a solitary small component of total vortex charge $\bar q$
we need two currents. Choose a real current $s_X$ by
Lemma~\ref{lem:twoscales} and route an integer current $r_X$
on a dual tree, both with curl $q_X-\bar q\delta_c$ in
the same contractible square. Their difference has zero
periods, so $r_X-s_X=\nabla g$ with $g$ zero outside a
slightly enlarged square. We must replace $\nu$ by $\nu-r_X$
to stay in the integer sum. In the retained Gaussian set
\[
  \varphi_{k+1}=\varphi'+2\pi Q\mathcal K^\dagger\nabla^*A s_X,
                  \qquad Q=Q_{k+1}.
\]
Since the transverse and harmonic projections kill $\nabla g$,
the old field and the density ratio in terms of the new field
$w'$ are
\[
 w_{k+1}=w'+2\pi Qs_X,\qquad
 \exp\{-2\pi K\langle s_X,Aw'\rangle
                  -2\pi^2 K\langle s_X,AQs_X\rangle\}.
\]
This follows by completing the square in the longitudinal part
and taking the difference of the two remaining energies as in
\eqref{eq:transwave}. Besides the finite range factor in
\eqref{eq:transchar}, an endpoint distribution $\sigma$ of
charge $h$ acquires
$\exp(-2\pi\ii(\langle\sigma,g\rangle-h\bar g))$.
The common angular integration cancels the mean contribution
in a neutral product. Both length estimates on the density
ratio are for the same real $s_X$. Larger groups retain their vortex lists and the
reserve \eqref{eq:carry}.

\begin{proposition}\label{prop:repeat}
For $b_k=|\mu_k|+\|F_k\|$ sufficiently small on a prefix
$b_k\le b\theta^{k-1}$, $\theta=3/4$, the invariant output obeys
\begin{align*}
 F_{k+1}&=\mathcal L_k F_k+\mathcal N_k(F_k,\mu_k)
                         +\mathcal P_{k+1}^{\mathrm{conv}},\\
 \|\mathcal L_k\|&\le\tfrac12,\qquad
 \|\mathcal N_k\|\le C_L b_k^2,\qquad |J_k|\le C_L\|F_k\|,\\
 \|\mathcal P_{k+1}^{\mathrm{conv}}\|&\le l^2(1+C_Lb_k)Z_k^m,\qquad
 Z_{k+1}\le l^{-1}(1+C_Lb_k)Z_k,\qquad
 \mathfrak h_{k+1}(I)\le\mathfrak h_k(I).
\end{align*}
The bound for $Z$ applies separately to $Z^m$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:jointwave} to the union of the incoming
supports. The taper in \eqref{eq:zoneguard} controls the
difference between the two reading scales. For a small isolated
component use Lemma~\ref{lem:translatedgain} and, at zero charge,
Lemma~\ref{lem:subtract}. The factor $l^2$ of
Proposition~\ref{prop:centres} leaves a gain $O(l^{-2})$ for
the latter. Large supports pay for the reduction of their
number of centres with their old size weight. Products of at
least two ordinary terms are bounded by the rooted tree sum
in Proposition~\ref{prop:ordinarynext}.

For a small component of a separated family with zero total
vortex charge, perform the preceding reduction before writing
the coefficient as its value at zero plus a difference. Even
two opposite vortices can give $\mathcal C w_k=2\pi Q_kq\ne0$
before reduction, in which case zero is inadmissible.
The difference gains a derivative in the new units. The constant
retains its character and its Gaussian multiplier
$\exp(-\langle\sigma,\mathfrak f_k\sigma\rangle/(2K))$.
It costs at most one at each isolated step. For a nonzero vortex
charge already concentrated at entry use the additional gain
$l^{-\pi K c_\nabla/4}$ of Lemma~\ref{lem:translatedgain}. The local
estimates and the common sum over all attached components are
proved in Proposition~\ref{prop:allheads}. In particular the
diameter used for a family is the largest of the original link
lengths. While it remains separated its cubic weight decreases
by $l^{-3}$, leaving $l^{-1}$ after the position sum. A conversion
requires all the lengths to be at most $\ell_{k+1}$ and no
permanent or physical label. It loses the diameter weight, so
only the position factor $l^2$ is available there. For prescribed
physical labels we sum assignments with their probabilities,
without a new position sum. These estimates with actual centres
are \eqref{eq:allheads} and \eqref{eq:allconv} as transferred by
Proposition~\ref{prop:allBstep}.
\end{proof}

After two integrations the invariant vacuum multiplier is
$\exp(N(a_0+a_1))$. Unequal cells add $\sum_x s_{1,x}$ to
the exponent, as explained below. The covariance is $Q_2\mathcal K^\dagger/K$,
the energy is $KV_2/2$ and $\mu_2=\mu_{\mathrm w}+J_1$. The
remainder is bounded by
\[
 \tfrac12\|F_1\|+C_L b_1^2+l^2(1+C_Lb_1)e_m/\ell_1 .
\]
The surviving labelled lists satisfy the same inequalities as
at entry. Thus the second integration uses the actual first
output, including the changes of density and both insertions.

\needspace{7\baselineskip}

\subsection{Propagation of the external sources}\label{loc:14.8}

There are two uses of the estimates on separated sets. For a
pair of sources we retain their two positions and their opposite
charges. As long as they remain separate, a constant coefficient
at either end still multiplies the character of that end.
The product of the two characters is neutral. It cannot be
replaced by one at distinct positions. We shall evaluate this
product in Section~\ref{loc:17}.

For the twist we want to sum over positions already at entry.
We give the estimate for the explicit derivatives at a fixed
value of the field left over from the first integration. The
remaining derivatives will act on the translated field and on
the period sum.

\paragraph{Separating one and two distant insertions.}

One intermediate estimate retains the dependence on
the angular row. On short groups only, hold $w_1$
fixed and remove the external dressing in
\eqref{eq:dressone}. Let $S_j$ be the rooted sum
as in \eqref{eq:periodrow} for the positive orders
of the projected product in direction $C_J$ in this
convention. Then
\[
 M S_1\le C_{L,K_+}D_T B^{-3},\qquad
 M^2 S_2\le C_{L,K_+}
          (D_T B^{-3}+D_T^2 B^{-6}) .
\]
Here $D_T$ includes \eqref{eq:testrow}. Indeed at
fixed true field the lifted multipliers do not
vary. After multiplication by $M^j$ a differentiated
angular factor costs at most $C d_{Y,j} B^{-3}$,
uniformly in the choice of strip. All its positions
are distant, but a single diameter pays just one
power of $B^{-3}$ even at order two. With the
diameter weight omitted on this group,
the component and white costs are those of
Proposition~\ref{prop:entryone}. For $D_T>0$ multiply
each differentiated factor, of either positive order,
by $c_{L,K_+} B^3/D_T$. The two additional rows now
fit the tree estimate there. Undo this multiplier
once for a single factor and twice for two distinct
ones. For $D_T=0$ both rows vanish. The estimates
apply before restoring the dressing or changing to
fixed $\widetilde w_1$. In that change a derivative
can also hit the first-order term, as in
\eqref{eq:fixedwhiteperiod}.

On a short group first project the whole product as
above. The explicit paths of the transported regular
electronic monomials now miss the section. Indeed
their original sites are retained, even for zero
arguments. Each coordinate displacement inside the
lift is strictly below half a period for large $B$,
also for sides $n,n+1$ with $n$ sufficiently large.
The shortest elbows stay within the square enlarged
by the endpoint cells.

Among the $j$ section derivatives let $d_1$ count the
hole letters of \eqref{eq:imageangular}, $d_2$ those
on constrained densities and $d_3$ all remaining low
letters. For the differentiated densities add their
image lengths $w$ from \eqref{eq:windratio}, zero
when $d_2=0$. Write $\nu=(d_1,d_2,d_3)$. For the corresponding
separate bounds in $S_j$ we have, with some $\zeta>0$,
\begin{equation}\label{eq:imagesection}
 M^j\sum_{|\nu|\le j,\,w\ge0}
   \e^{\zeta B(|\nu|+w)} S_{j;\nu,w}
                \le C_{U,T,L} B^{-3},\qquad j=1,2 .
\end{equation}
The sum runs over the nonnegative counts, with
$|\nu|=d_1+d_2+d_3$. Without
density derivatives restrict every position to
distance at least $aB$ from its support. This
bounds all strip choices at once. For a hole letter
$H_z\ge a'B$ even on a repeated bond. Use the
enlarged \eqref{eq:imageangular}, paying the cubic
moment once per differentiated factor and the
exponential per low letter. Each bond contraction
costs $C/M$.

On an affected density instead take the section
contraction before the modulus. Its estimate
\eqref{eq:windratio} is uniform on the chosen square
and $d_2\le2w$. Reserve part of the decay for
$M^2 B^3\exp(c_T B^{1/4})$, possible since
$\log(n)=O(1+\ell_T)$ and $B\ge C R_0$.
In \eqref{eq:jointmark} a mixed term uses the same
positive diagonal for the density polynomial. A
second letter on a hole argument stays constant
through both exterior integrations. A letter on a
kernel at fixed input retains its original position
sum. For an independent logarithm copy use the
same ratio in the fourth norm of the proof of
Lemma~\ref{lem:alignedmarks}. Its extra polynomial
cost is bounded by $C T^{-C}(1+B)^C$ by the
sixteenth moment there. Two first derivatives on
different copies multiply their bounds. No diameter
cost is required for a position already contracted.
All remaining angular allowances, powers and signed
groupings are unchanged. Apply the preceding tree
estimate with $2\zeta$ in place of $\zeta$ at each
root, taking $6\zeta$ smaller than the available
image rate. For a separate supremum at fixed $\nu,w$
retain just that term before taking the supremum.
At the final rate this costs at most
$(1-\e^{-\zeta B})^{-1}$ per triple by summing $w$.
There are at most ten triples. Summing out $d_2,d_3,w$
recovers the estimate weighted by $d_1$ alone.

The second-order power in \eqref{eq:periodrow} is sharp
for the row hypotheses alone. As a test of those
hypotheses take a singleton angular coefficient independent
of $n$ equal to
\[
 c_T B^{-3}M^{-2}
       \Biggl[\cos\biggl(\sum_{b\in\gamma}a_b\biggr)-1\Biggr]
\]
on a horizontal electronic circuit of length $M$ through
its centre. Use translates, averaging with the vertical
version for square symmetry. The circuit is invariant
under periodic gradients. The value and first derivative
vanish, and the $M^2$ Hessian entries with the diameter
weight in \eqref{eq:tworow} cost at most $C c_T$.
Under the uniform twist the second derivative of the
horizontal term is $-c_T B^{-3}M^{-2}$. Its isolated
history with no other selected factors at $\mu_{\mathrm{w}}=0$
has zero charge and passes through both Gaussian and
Haar averages unchanged. This test makes no assertion
about realization by the electronic Hamiltonian.

For example, weighting the explicit orders by
$r_1^j/j!$ with $r_1=\rho_T B/(\sqrt K\ell_1)$
and the period label by $(B/\ell_1)^3$ gives a
small row for sufficiently small $\rho_T>0$ at the
fixed temperature. This follows directly by using
$B/M\le1/n$ in \eqref{eq:periodrow} together with the small
zeroth order. This norm at entry does not include
the derivatives of $V_1$, of the ordinary fields
or of \eqref{eq:dressone}. The physical response still
requires them and the division by the recomposed trace.

\clearpage

\section{Renormalization of the stiffness}\label{loc:15}

The coefficient of a quadratic interaction in the gradient
is dimensionless in two dimensions. Consequently, even an
arbitrarily small bound repeated at every step would be of no
use in taking the thermodynamic limit. We shall choose the
coefficient of the Gaussian so that the residual quadratic
coefficient vanishes at the last scale. We must then show that
this choice has a limit as we add more scales.

\needspace{7\baselineskip}

\subsection{The running stiffness}\label{loc:15.1}

Set $\theta=3/4$ and $\epsilon_{\mathrm{in}}=e_o+e_m$, including
the additional small entries specified below for unequal widths.
On a prefix with $b_i\le b\theta^{i-1}$, the preceding estimates
give
\[
 Z_k\le\frac{e}{\ell_k}
      \exp\biggl(C_L\sum_{i<k}b_i\biggr)\le\frac{2e}{\ell_k}
\]
for $C_L b/(1-\theta)\le\log(2)$. The same estimate holds for
$Z_k^m$ with $e_m$. A useful stronger assertion in the invariant
calculation is
\[
 \sum_{k<k_*}\ell_k\|\mathcal P_{k+1}^{\mathrm{conv}}\|
                                                    \le C_L e_m .
\]
Indeed in \eqref{eq:boxconversion} one counts a family either
among the survivors or at its conversion. Summing this inequality
with the successive factors $1+C_Lb_i$ divided out gives
\eqref{eq:convlengthsum}. Applying the individual upper bound
at every scale would give a loss proportional to $k_*$.

We solve the finite-volume problem first. In the invariant
subsystem suppress the superscript zero. At fixed $K$ prescribe
a trial sequence $\mu$ and compute $F_j$ and $J_j=\Lambda_j F_j$
forwards, using $\mu_{\mathrm w}=\mu_1$. The physical equations
for this sequence are
\[
 \mu_{j+1}-\mu_j=J_j,\qquad
 \mu_{k_*}=0,\qquad \mu_1=1-2u_M/K .
\]
For the moment leave the last equation aside.

\needspace{7\baselineskip}

\subsection{The equation for the quadratic counterterm}\label{loc:15.2}\label{app:e4}

If $J_j$ were given numbers, solving backwards from
$\mu_{k_*}=0$ would simply give
$\mu_i=-\sum_{j=i}^{k_*-1}J_j$. But the $J_j$ are computed
forwards from the effective potentials and so depend on the
trial sequence. We first prove that substituting these computed
values in the backward sum is a contraction.

\begin{proposition}\label{prop:scalartrial}
At each trial $K$ in a sufficiently small fixed relative interval
about $2u_M$ the first two equations have a unique small solution.
On this solution
\[
  \sum_{j=1}^{k_*}\ell_j(|\mu_j|+\|F_j^0\|)
                                      \le C_L\epsilon_{\mathrm{in}} .
\]
\end{proposition}
\begin{proof}
Use $\|\mu\|_\theta=\max_j\theta^{1-j}|\mu_j|$ and set
\[
   (\mathcal T_K\mu)_i=-\sum_{j=i}^{k_*-1}J_j(\mu).
\]
On a complex ball of radius $r$ the forward bounds of
Propositions~\ref{prop:waveentry} and~\ref{prop:repeat} give
\[
 \sup_j\theta^{1-j}\|F_j^0\|\le C_L(\epsilon_{\mathrm{in}}+r^2).
\]
Indeed the linear factor in this norm is $1/(2\theta)=2/3$,
the nonlinear term is quadratic and the conversions obey
\eqref{eq:histP}. Choose $r$ small and then
$\epsilon_{\mathrm{in}}\le r^2$ small enough to preserve the
assumed prefix. Only an actually generated sequence of field
functions is used. Analyticity on this ball and the Cauchy
bound \eqref{eq:testcauchy} give a Lipschitz constant
$2C_L(\epsilon_{\mathrm{in}}+r^2)/r<1/2$ on the half ball
after enlarging $C_L$ for the geometric sum. Iteration from
zero gives a real fixed point of norm $O_L(\epsilon_{\mathrm{in}})$.
Consecutive differences recover the prescribed forward equation.
For the length sum apply \eqref{eq:lengthrow} with exponent one
and absorb its term proportional to the unknown sum using
\eqref{eq:convlengthsum}, as in Proposition~\ref{prop:stiffsolve}.
Only the invariant part enters this last assertion.
\end{proof}

\begin{proposition}\label{prop:trialroot}
There is a unique $K_M$ in this interval for which the third
equation holds. Moreover $|K_M-2u_M|\le C_Lu_M\epsilon_{\mathrm{in}}$.
\end{proposition}
\begin{proof}
For $v=\log(K)$ put
$f_M(v)=v+\log(1-\mu_1(\e^v))-\log(2u_M)$.
The preceding estimate gives opposite signs at the two ends of
the interval. To compare two values of $v$ keep the same unscaled
fields and differentiate at fixed trial sequence. One derivative
is needed for the change of argument. In the norm with three
derivatives the neutral gain still beats the position sum by
a factor of order $l^{-1}$. Lemma~\ref{lem:dotlocal} and
Proposition~\ref{prop:transverseK} give
$\|\partial_v\mathcal T_{\e^v}\mu\|_\theta\le C_L\epsilon_{\mathrm{in}}$
on the smaller trial ball containing the solutions, including
the change of the delayed coefficients. Absorb the difference
in the sequences by contraction. Thus the difference quotients
of $f_M$ lie above $1/2$ and $f_M$ is continuous. This proves
existence, uniqueness and the asserted displacement.
\end{proof}

The dependence here is on a parameter of the representation of
the integral. We hold the selected $K_M$ fixed when differentiating
the physical twist.

Write $\theta=3/4$ and $\epsilon_{\mathrm{in}}=e_o+e_m$,
with $e_o,e_m$ from Proposition~\ref{prop:entryone}.
In particular the origin $u$ in this calculation
is the one from Section~\ref{loc:9.2} with the true volume
coefficients. The temperature, the electronic stopping
scale and the integer $n$ are held fixed.

\begin{proposition}\label{prop:stiffsolve}
Under the preceding angular input and symmetries
there is a real choice $K=K_M$ of the reference
stiffness, with
\begin{align}
  |K_M-2u|&\le C_L u\epsilon_{\mathrm{in}},\qquad
  \mu_1=1-2u/K_M,\qquad \mu_{k_*}=0,\nonumber\\
\sum_{k=1}^{k_*}\ell_k\big(|\mu_k|+\|F_k\|\big)
    &\le C_L\epsilon_{\mathrm{in}}.                    \label{eq:coldhistory}
\end{align}
Thus the small ordinary history required for
Proposition~\ref{prop:allheads} is produced on the
given finite torus. Moreover at any trial $K$ in
the same small relative interval the scalar iteration
below, on a ball of radius $A_L\epsilon_{\mathrm{in}}$
in the weighted scalar norm, has Lipschitz constant
at most $C_L\epsilon_{\mathrm{in}}$ independently of the
number of scales.
\end{proposition}
\begin{proof}
\emph{A scalar fixed point.}
Keep $K$ in a small fixed relative interval about
$2u$, with $|1-2u/K|$ within the deletion margin.
Prescribe only a complex scalar sequence $\mu$ with
\[
  \|\mu\|_\theta=\max_{1\le j\le k_*}
                         \theta^{1-j}|\mu_j|\le r .
\]
Compute the actual coefficients forward from the
first integration with $\mu_{\mathrm{w}}=\mu_1$, using
the prescribed $\mu_j$ in the ordinary input at
step $j$. For this auxiliary calculation discard
the returned marginal and retain the generated
remainder, vacuum change and surviving links. The
discarded scalar equation will be imposed at the
fixed point. Thus every activity tested in the
proof has been generated by the local rules and
has the required symmetry. No extension of the
recursion to arbitrary independent field functions
is needed.

Put $f_j=\theta^{1-j}\|F_j\|$. Uniformly for these
trial sequences the entry and the forward estimates
give
\begin{align*}
 f_1&\le C_L(\epsilon_{\mathrm{in}}+r^2),\\
 f_{j+1}&\le \frac{f_j}{2\theta}
           + C_L\theta^{j-2}(f_j+r)^2+C_L e_m .
\end{align*}
The second estimate uses \eqref{eq:histP} for the
prefix already generated. To justify it by induction,
fix $A_L$ sufficiently large and take $r$ small with
$\epsilon_{\mathrm{in}}\le r^2$ and $2A_L r^2\le r$.
The bound $f_i\le A_L(\epsilon_{\mathrm{in}}+r^2)$
up to $j$ implies $b_i\le2r\theta^{i-1}$ there.
This suffices for Proposition~\ref{prop:allheads}
and \eqref{eq:histP}. Since $1/(2\theta)=2/3$,
$A_L$ can be chosen to absorb the remaining
$C_L(\epsilon_{\mathrm{in}}+r^2)$ at $j+1$.
At $\mu=0$ the same argument gives the sharper
bound $f_i\le A_L\epsilon_{\mathrm{in}}$ by absorbing
$C_L A_L^2\epsilon_{\mathrm{in}}^2$.
All the estimates with the permanent labels are
then available on any such generated prefix. Only
the delayed subsystem enters the ordinary recursion.
The functions $F_j(\mu)$ are analytic in the scalar
polydisc by the forward construction and the normal
convergence proved above.

Define a map on these scalars by
\[
   (\mathcal T_K\mu)_k
      =-\sum_{j=k}^{k_*-1}\Lambda_j F_j(\mu),
               \qquad (\mathcal T_K\mu)_{k_*}=0 .
\]
Its norm on the polydisc is at most
$C_L(\epsilon_{\mathrm{in}}+r^2)$ by summing
$\theta^{j-k}$. On the half polydisc the
one-variable Cauchy formula along any unit direction
in the scalar norm bounds its Lipschitz constant
by $2 C_L(\epsilon_{\mathrm{in}}+r^2)/r$. Take $r$
small first and the entries sufficiently small next.
Then the half polydisc maps to itself with contraction
constant below $1/2$. These choices use only inverse
powers of the polynomial constants of the preceding
estimates. Iterating from zero gives a unique fixed
sequence there, real for real $K$, with
$\|\mu\|_\theta\le 2\|\mathcal T_K(0)\|_\theta
\le C_L\epsilon_{\mathrm{in}}$. Inserting this smaller
radius in the forward inequalities gives
$\sup_j f_j\le C_L\epsilon_{\mathrm{in}}$ by the same
prefix induction. Subtracting consecutive equations
of the fixed point gives exactly \eqref{eq:nextvac}.
The scalar discarded during trial evaluation is
therefore the one used in the next actual integration.

\paragraph{Dependence on the trial prefix.}

Choose $A_L$ large enough in the prefix argument
and then $r$ small, so that the ball of radius
$A_L\epsilon_{\mathrm{in}}$ lies inside the half polydisc
for small entries and contains twice the geometric
bound on $\|\mathcal T_K(0)\|_\theta$. It is invariant, also
if the sum is stopped at any earlier upper index,
by the same geometric estimates. For each trial
there $b_j\le C_L\epsilon_{\mathrm{in}}\theta^{j-1}$.
Take a scalar direction $v$ with $\|v\|_\theta\le1$
and put $d_j=\theta^{1-j}\|\partial_v F_j\|$.
By \eqref{eq:firsttrial}, $d_1\le C_L\epsilon_{\mathrm{in}}$.
The conversion at step $j$ has directional derivative
at most $2C_L e_m\theta^j/r$ by \eqref{eq:histP}
on the original polydisc. This differentiates the
entire generated prefix. For the analytic remainder
in \eqref{eq:ordnext} a Cauchy circle of radius $b_j$
in any unit input direction gives derivative norm
at most $4C_L b_j$, also at zero by the double zero.
Consequently
\[
 d_{j+1}\le\frac{d_j}{2\theta}
       +\frac{4C_L b_j}{\theta}(d_j+1)+2C_L e_m/r .
\]
Taking the entries small with $r$ fixed bounds all
$d_j$ by $C_L\epsilon_{\mathrm{in}}$. In particular, for
two trials in this ball, with $J_j(\mu)=\Lambda_j F_j(\mu)$,
\begin{equation}\label{eq:prefixlip}
 |J_j(\mu)-J_j(\mu')|\le
  C_L\epsilon_{\mathrm{in}}\theta^{j-1}
       \max_{i\le j}\theta^{1-i}|\mu_i-\mu_i'| .
\end{equation}
Indeed subsequent inputs do not occur. Integrate along
the segment with subsequent coordinates set to zero.
Summing gives the asserted Lipschitz bound, and for
$p$ iterations from zero the error is at most
$A_L\epsilon_{\mathrm{in}}(C_L\epsilon_{\mathrm{in}})^p$.

\paragraph{Decay in cell lengths.}

We record the estimate before imposing the physical
relation on $K$. At a fixed scalar solution, also
when the backward sum stops at $J\le k_*-1$, write
$f_i^0=\|F_i\|$, $b_i^0=f_i^0+|\mu_i|$. The same
argument works in the forward calculation with
all trial scalars zero. Let $1\le q<2$. We use
$q=1$ here. For any specified $q$ choose $L$ a
sufficiently large power of $P$ and then $B_*$ a
sufficiently large power of $L$, as allowed in
Section~\ref{loc:14.6}. Then $\|\mathcal L_i\|\le l^{-q}/4$ for
$l=\ell_{i+1}/\ell_i$. Indeed the first two powers in
\eqref{eq:linconstant} are at most $l^{-2}$ for
$K c_\nabla\ge16/\pi$, and the terms involving $B_*$
can be made smaller than $l^{-2}$ for all $l\le L^2$.

Put $A_j=\sum_{i=j}^{k_*}\ell_i^q f_i^0$ and
$C_{\mathrm{sum}}=1+C_P/(1-L^{-q})$. The backward identity
gives
\[
 \sum_{i=j}^{k_*}\ell_i^q b_i^0
 \le A_j+C_P\sum_{a=j}^J f_a^0\sum_{i=j}^a\ell_i^q
 \le C_{\mathrm{sum}} A_j ,
\]
since $\ell_i/\ell_a\le L^{i-a}$. The second sum is
empty for $J<j$, including the forward calculation
at zero trial scalars. Multiply \eqref{eq:ordnext}
by $\ell_{i+1}^q$ and sum from $j$ through $k_*-1$.
This yields
\begin{align}
 A_j &\le \ell_j^q f_j^0+
 \Bigl(\tfrac14+C_L L^{2q} C_{\mathrm{sum}}
                  \sup_{a\ge j} b_a^0\Bigr) A_j
       +\sum_{i=j}^{k_*-1}\ell_{i+1}^q
          \|\mathcal P_{i+1}^{\mathrm{conv}}\| .       \label{eq:lengthrow}
\end{align}
The parenthesis is at most $1/2$ for small entries
by the geometric estimate already proved. At $q=1$
the last sum is at most $2L^6 e_m$ by
\eqref{eq:convlengthsum}. Together with
$\ell_1 f_1^0\le C_L\epsilon_{\mathrm{in}}$ this proves
\eqref{eq:coldhistory}, uniformly in $K$ and in the
depth $J$ of the backward sum. Only three diameter
moments were used. A separate estimate by $C_L e_m$
at each conversion scale would leave a factor $k_*$.
For $q>1$ the same comparison would require the
additional weight $\ell_i^{q-1}$ on conversions.
The first moment is sufficient here.

\paragraph{Returning to the physical law.}

For a fixed torus the scalar $\mu_1(K)$ at this
solution is continuous on the real interval. To
verify it, work with the unscaled field values in
finite iterates. All shell images are fixed as $K$
varies. At entry put the Gaussian density on the
sites read, or on its fixed image, using the white
translations for derivatives. With the actual lifted
field fixed the angular data are independent of $K$.
For the later shells the real density and the
translation ratio vary continuously, as do the
finite sums of derivatives used at zero. To justify
integration locally in $K$, use choice 1 of Section~\ref{loc:14.2}
with all four field derivatives. In \eqref{eq:supwave}
increasing $H$ by a factor $1+\xi$ increases the supremum by
at least that factor. Thus on a sufficiently small
relative interval the enlarged bounds at its centre
dominate the field growth of the original bounds,
with the reserve still strict. Equivalently in
Gaussian coordinates the positive quadratic gap
persists on a neighbourhood, so the integrals
on compact output patches are dominated by a
Gaussian with a fixed smaller gap. The charge
and history sums have the corresponding spare
weights. Truncation followed by dominated convergence
gives continuity of each finite scalar iterate.
The geometric convergence of the scalar iterates
is uniform in $K$ by the preceding estimates.

Finally $K(1-\mu_1(K))-2u$ has opposite signs
at $K=2u\pm C_L' u\epsilon_{\mathrm{in}}$ for a sufficiently
large fixed $C_L'$, since $|\mu_1(K)|\le C_L
\epsilon_{\mathrm{in}}$. Both endpoints are inside the
allowed interval for small entries. A zero gives
\eqref{eq:coldhistory} and imposes exactly the
physical condition of \eqref{eq:exactdebt}.
\end{proof}

\paragraph{One parameter derivative in the angular calculation.}

For a weak norm keep three field derivatives instead
of four, simultaneously in each variable, and
$(1+|h_a|)^3$ per endpoint instead of the fourth power.
Pass from choice 0 to choice 1 at the parameter choices following \eqref{eq:periodrow}.
The polynomial covariance majorants, lengths and weights
are common to all three choices. There is a strict allowance
between the original and the weak field bounds, since
\eqref{eq:supwave} shows
$\mathcal D((1+\xi)H,C)\ge(1+\xi)\mathcal D(H,C)$
for $\xi>0$ within the gap. A charge reserve scales
linearly with $c_{\mathrm{r}}$ by \eqref{eq:ancestry}.
These comparisons are made on the actual histories.
We denote the weak norm by a subscript $-$.

A dot denotes differentiation in $\log(K)$ at fixed unscaled
field and fixed trial sequence. In particular $u,A,Q_j$ and
the real domains are fixed. Only ordinary terms and delayed
families enter this calculation. No period derivative is taken.

\begin{lemma}\label{lem:dotlocal}
For an incoming parameter derivative use the weak
versions of the integration and rewriting estimates.
In particular the ordinary linear bound is still
at most $1/2$ with the weak norms, for large enough
$L,B_*$. For an undifferentiated input, differentiating
a single local operation explicitly costs at most
$C_L$ times the strong estimate before the Taylor gain,
in the weak output norm. A sum of local costs is
allowed over the participating components, with a
fixed polynomial in their total size in a merger.
For an endpoint character a single extra factor
$1+\sum_a |h_a|$ is allowed before reducing the
endpoint powers. At the first integration, uniformly
for the trial parameter in the small disk,
\begin{align}
  \|\dot F_1\|_-&\le C_L(e_o+|\mu_1|^2+e_m),\qquad
  Z_{1,-}^{m}(\dot{\ })\le C_L e_m/\ell_1 .         \label{eq:firstder}
\end{align}
The second sum is the delayed row of absolute
differentiated coefficients. Fixed enlargements of
the electronic prefactor of $e_m$ are understood,
with $T$ chosen last as before.
\end{lemma}
\begin{proof}
\emph{Transmission.}
With three derivatives, subtract the constant and
quadratic parts of a neutral singleton as in
Lemma~\ref{lem:neutralwave}. Taylor through degree
two now uses the third derivative for the remainder.
On $i<3$ external directions use degree $2-i$ and
for $i=3$ use the derivative directly. The linear
term vanishes after symmetry, and the same midpoint
decomposition handles constant pairs and their mixed
pairing with a linear field. For the individual
histories in Lemma~\ref{lem:neutralwave} keep also
the explicit negative cubic of the differentiated
history, bounded through order three by the same
three powers. In the quadratic subtraction
$\dot J_a=\partial^2\dot S_a(0)[e_1,e_1]/
(K c_\nabla\ell^2)-J_a$, so the derivative of
$KJ_a$ implements exactly the subtraction for
$\dot S_a$. Thus the loss after
summing positions is $C_P/l$ in place of
$C_P/l^2$. The remaining terms of \eqref{eq:linconstant}
keep their bounds, with the corresponding change
for a neutral unreduced term. Conversion uses three
derivatives of the path factor paid by the three
endpoint powers. The value subtraction on a marked
variable still gains $C_P/l$. This proves the
transmission estimate, also on the original symmetric
sum differentiated in $K$.

\paragraph{One explicit differentiation after entry.}

Realize $\zeta_k=K^{-1/2}\zeta_k^0$, $k\ge1$.
For the argument of the incoming coefficient the
extra direction is $-\nabla\zeta_k/2$.
The time-independent vortex translation, the fractional
placements and the linear assignments of Taylor
polynomials are fixed. Differentiating a field jet
through order three therefore requires at most the
fourth field derivative. On an old block the extra
direction has squared expected norm
\eqref{eq:directions} bounded by $C$, since
\[
  N^{-1}\sum_p\ell^{2+2j}\lambda(p)^j E_k(p)\le C_j,
       \quad 0\le j\le4 .
\]
Indeed $\Gamma_k\le C E_k I$ and the proof of
\eqref{eq:fieldbox} with a cutoff on a doubled
old box controls each supremum by two additional
differences of the noise. Applying the product rule
to the cutoff and taking expectations gives at most
$C\sum_{j=0}^4 N^{-1}\sum_p\ell^{2+2j}\lambda^j E_k$.
The bound on a union follows by summing the squares
over its covering blocks, allowing a polynomial in
$s+R$. An endpoint uses
\[
 K\mathbb E|\zeta_k(a)|^2=N^{-1}\sum_p\mathfrak f_k(p)
                              \le C(1+\log(l)).
\]
For this sum use successively $C\ell'^2$,
$C/\lambda$ and $C(\ell^2\lambda)^{-8}/\lambda$
below $1/\ell'$, between $1/\ell'$ and $1/\ell$
and above $1/\ell$ in momentum, including the
polynomial value at zero. Differentiating the
character costs at most the specified sum of
endpoint charges times these noise bounds.

The same estimates apply in a completed Gaussian
integral. In white coordinates $z$ the centred
covariance after completion has operator norm at most
$(1-\bar x)^{-1}$ for a fixed $\bar x<1$. Hence all
the preceding second moment bounds for centred
linear functions persist. If the maximizer of the
quadratic exponent including the Gaussian cost is
$z_*$, replacing the full cost by $\tau$ of it
increases the supremum by at least
$(1-\tau)\|z_*\|^2/2$, by evaluation at $z_*$.
For the calculation with $T_k$ alone use its
strict fraction in place of $\tau$. In particular
for any linear read $Jz$, relative to the original
determinant and enlarged supremum, the first absolute
moment costs at most
\[
  \|J\|_{\mathrm{HS}}\sup_{r\ge0}
   \big((1-\bar x)^{-1/2}+r\big)\e^{-(1-\tau)r^2/2}.
\]
Indeed use the covariance bound and
$\|Jz_*\|\le\|J\|_{\mathrm{HS}}\|z_*\|$. Take for $J$
the list of differences in the cutoff bound above
on all covering blocks, or the single endpoint
evaluation. In a merger allocate the three external
derivatives before varying the noise. Only one
incoming argument needs an extra derivative in
each summand. A neutral difference tested by a
segment uses a first derivative only in a variable
with no external test.

A derivative of the spent energy costs
$K\mathcal E_k/2$ and is covered by the unused
fraction in the charge estimates. In
\eqref{eq:isolatedenergy} one can keep the full
$l^{-\pi K c_\nabla/4}$ for $|q|\ge1$. Indeed the
cost times $\e^{-K\mathcal E_k/4}$ is bounded by
$C\e^{-3K\mathcal E_k/16}$ and the energy is at least
$(4\pi c_\nabla/3)q^2\log(l)$ for large $L$.
For the ratio $\e^d$ in \eqref{eq:transwave},
$\partial_{\log(K)}D^j\e^d=(d+j)D^j\e^d$ since the
exponent is affine in the field and proportional
to $K$. Its negative constant $-y$ costs at most
$1/\e$ with its own exponential. The linear part
costs at most $K M_T[w']/16+C K N_{\ell'}(s_X)/\kappa$.
Its polynomial fits the unused smooth and incoming
reserve by \eqref{eq:twoNs}, also when $s_X=0$.

For a fixed input in \eqref{eq:nextvac},
\[
 \dot a_k^{\mathrm{vac}}=l^2\dot S_D(0),\qquad
 \dot J_k+J_k=\frac{\partial^2\dot S_D(0)[e_1,e_1]}
                          {K c_\nabla\ell^2}.
\]
Indeed the isolated marginal trace is independent
of $K$ and the returned marginal is exact for every
$K$. With the preceding bounds \eqref{eq:oldjets}
holds for $\dot S_a$ through order three with a
fixed extra $C_L$ on these small zones. This gives
$|\dot J_k|+l^{-2}|\dot a_k^{\mathrm{vac}}|\le C_L f_D$.
The same symmetries apply to the differentiated sum,
so the weak cubic subtraction above applies. On large
components the polynomial in the participating sizes
fits the geometric series of Section~\ref{loc:14.6}.

\paragraph{Entry with measurable angular functions.}

At the first wave differentiate the Gaussian density
in unscaled noise coordinates, on the sites actually
read. On a fixed image of rank $a$ the logarithmic
derivative is $(a-\|z\|^2)/2$ for the standardized
coordinates. In Lemma~\ref{lem:firstwhite} retain
the two separate white fields and the remaining
Gaussian on its image. One may include all sites
of the selected $U_i$ for this density calculation.
Their total rank is bounded by $C_L\sum_i j_i$.
The first white averages are integrated exactly.
Differentiating their exponential costs a polynomial
in its argument absorbed by half the decay.
For the remaining reads write $x=K^{-1/2}Rz$ in
standard coordinates. The squared standardized norm is
$\|\Pi z\|^2$ with $\Pi=R^*(RR^*)^\dagger R$, by
singular value decomposition. Take the direct sum with
the used second white coordinates and put zero on
the restored first averages. Thus $a=\operatorname{\sysr{rank}}\Pi$
here excludes those averages. On the translation disks
of Lemma~\ref{lem:firstwhite} the density derivative at
fixed unscaled displacement inserts
\[
 \tfrac12\big[a-(\Pi z-h)^{\mathsf T}(\Pi z-h)\big]
\]
with $h$ the standardized shift in the second coordinates.
The transpose is bilinear even for complex $h$.

For clarity, let $C=(I-P^*HP)^{-1}$ in that lemma,
$B_0=(1-\kappa_0)^{-1}$ and $g=(1-\tau)/4$.
Relative to its bound after dropping the gain
$\exp(-g\|z_*\|^2)$, the cost of twice this insertion
in absolute value is at most
\[
 B_0\sqrt{2a}+B_0\min(a,\Tr X)+B_0
                       +4\|h\|^2+4/(\e g).
\]
Indeed under the completed positive Gaussian,
$y=\Pi(z-z_*)$ has covariance $S=\Pi C\Pi$ and
$\|S\|\le B_0$. The mean excess of $|y|^2$ over
$a$ is $\Tr\Pi(C-I)\Pi$, bounded by both $B_0a$
and $B_0\Tr X$ by diagonalizing $P^*HP$.
For comparison, inserting the sum
$a+\|\Pi z\|^2+\|h\|^2$ before this centring costs
at most $(1+B_0)a+\|h\|^2+1/(\e g)$, since the
projected second moment is $\Tr S+\|\Pi z_*\|^2$.
The variance of $|y|^2$ is $2\Tr S^2\le2a B_0^2$ by independent
real Gaussian squares. With $v=\Pi z_*-h$ the linear
and constant parts cost
$2\sqrt{B_0}\|v\|+\|v\|^2\le B_0+2\|v\|^2$.
Use $\|v\|^2\le2\|z_*\|^2+2\|h\|^2$ and maximize
against the gain. This keeps the original determinant
and costs only a square root of the read rank when
the trace and translation costs are bounded. For
$X=h=0$ the term linear in the rank has disappeared.
Choose the translation radii with the upper $K$ of a
small relative interval in the standardized bounds.
Cauchy estimates through order three still apply.

In \eqref{eq:exactdebt} only the explicit stiffness
insertion varies at fixed lifted field and fixed
$\mu_{\mathrm{w}}$, since the compensation and the
chord costs have coefficient $u$. Its linear term
differentiates to itself, and the differentiated
higher remainder is
$\mu_{\mathrm{w}}X_i(\exp(\mu_{\mathrm{w}}X_i)-1)$.
The original weighted estimates persist on reserving
a fraction of $\eps$. The trace \eqref{eq:scalarone}
has zero derivative. In particular no derivative
of a rough angular coefficient was taken and the
linear singleton cancellation persists. The extra
polynomials in size fit the spare exponential in
the first tree estimate. The powers of $K_+$ for
nontrivial charge sums occur only on electronic
terms, exactly as in Proposition~\ref{prop:entryone}.
In particular the density derivative and width
changes never join two components of a list. For
the delayed row use the same restricted class
\eqref{eq:splitangular} with a fixed enlargement of
$H_1$, paying the polynomial before undoing its
multiplier. Thus the second estimate of
\eqref{eq:firstder} holds also with $e_{\mathrm{sep}}$
for the microscopic input. This proves the bounds
and justifies the differentiations by domination.
\end{proof}

\paragraph{Uniform transversality with a fixed derivative weight.}

A bound on marked rows alone does not permit marking
a distinguished child without cost at an arbitrary
marked root. The number of available blocks at that
root is unbounded. Instead carry the value and one
derivative at once in the positive tree estimate.
The following estimate for the scalar trial calculation
keeps the same derivative weight at every level.

\begin{proposition}\label{prop:transverseK}
Let $\mu(K)$ be the small scalar fixed sequence of
Proposition~\ref{prop:stiffsolve}. For trial sequences
$\|\mu\|_\theta\le C_L\epsilon_{\mathrm{in}}$ held fixed
as $K$ varies, the generated delayed histories satisfy
\begin{equation}\label{eq:fixedweight}
 Z_{k,-}^m(\dot{\ })\le C_L e_m/\ell_k,\qquad
 \|\dot{\mathcal P}_{k+1}^{\mathrm{conv}}\|_-
                                  \le C_L e_m/\ell_k .
\end{equation}
For the microscopic input one can replace $e_m$
in both bounds by $e_{\mathrm{sep}}$ of \eqref{eq:sepentry}.
The derivative includes the dependence of the
ordinary attachments on $K$ at this trial sequence.
One has
\[
  \|\mu(K)-\mu(K')\|_\theta
                \le C_L\epsilon_{\mathrm{in}}|\log(K)-\log(K')| .
\]
In particular $K_M$ is unique on the small relative
interval used there, with the fixed representation
and prescribed block ratios.
\end{proposition}
\begin{proof}
\emph{The marginally bounded sector.}
Use the norm of the value plus $\rho$ times the
weak norm of its dot, with $0<\rho\le1$ fixed below,
distinct from the taper parameters and the radius
in \eqref{eq:periodradius}. Use the same decomposition
into histories and sectors at both orders. Algebraically
multiply jets with the product of two dots set to
zero. At order one all endpoint weights and field
bounds are weak. At order zero the stronger weights
dominate the weak ones.

The only isolated marked sector without a strict
contraction in the proof of Proposition~\ref{prop:allheads}
is a constant in a rewritten neutral variable. Its
character may contain several endpoints. For this
variable alone the exact integration multiplies by
$\exp(-x)$, where
\[
 x=\frac{\pairing{\sigma,\mathfrak f_k\sigma}}{2K}\ge0
\]
uses the entire local endpoint list. There is no
vortex translation. The noise characteristic is
independent of the other local integrations. Its
derivative is $x\exp(-x)$, whence the joint cost on
the incoming value is at most
$\exp(-x)(1+\rho x)\le1$. On an incoming dot the
cost is at most $\exp(-x)$. This also covers zero
frequency and a nonneutral local endpoint list.
Expanding the character in individual endpoint
bounds before integration would lose this estimate.

\paragraph{The other sectors.}

Choose the nonconstant singleton ratios of
Proposition~\ref{prop:allheads} below $1/2$ at both
orders, including the sum of the value and difference
sectors on a rewritten neutral output. This is possible
by the same order of choices. On the column from an
incoming value to the new dot, Lemma~\ref{lem:dotlocal}
costs $C_L\rho$ for a small component. Indeed the
polynomial in the endpoint charges is paid by
\[
       1+\sum_a |h_a|\le\prod_a(1+|h_a|),
\]
using just the one power released at order one.
For several components one can apply the two-order
bound successively, reserving the fourth powers on
the as yet undifferentiated endpoint lists until
the dot is taken. Equivalently assign the local
factor $1+\sum_{a\ {\mathrm{local}}}|h_a|$ only to the
operation producing the dot. It is dominated by
the released product on that list; all other
endpoint factors only decrease. The mixed bounds
in untouched variables are preserved. For a large
component the polynomial in its size fits the
extra geometric saving before $\e^{-3j}$, taking
$B_*$ larger as necessary. For a multiple component
the fixed polynomial in the participating sizes
costs at most a fixed factor per small object and
the spare exponential on the large ones. Use the
merger weights with these enlarged fixed factors.
Take $\rho$ inversely polynomially small so that
$C_L\rho\le1/2$ in the singleton estimate.
There is no decrease of $\rho$ with $k$.

\paragraph{Closing the two estimates together.}

Write $d_k=\|\dot F_k\|_-$ and
$\widehat b_k=b_k+\rho d_k$. The explicit derivative
of the vacuum exponent in \eqref{eq:nextvac} has
modulus at most $C_L(b_k+d_k)$ by the local bounds.
Thus the extra cost of the empty-site correction
on a footprint $S$ is included in
$\exp(C_L\widehat b_k |S|)$ by
$1+\rho|\dot a_k^{\mathrm{vac}}|\,|S|\le
\exp(\rho|\dot a_k^{\mathrm{vac}}|\,|S|)$.
The ordinary attachments, including empty sites,
have row at most $C_L\widehat b_k$ with the
same spare exponential. The isolated marginal
trace has no explicit derivative at fixed $\mu_k$.
For scalar majorants $a_i+\rho d_i$ the product
includes the sum over the differentiated child with
the weak estimate on that factor. Apply this before
identifying field variables. On a common variable
the Leibniz cost for $v$ participants is at most
$v^4$, included in the merger factors above. There
is no such cost on an isolated constant.

Suppose on an initial segment
$\widehat b_i\le b'\theta^{i-1}$ with $b'$ small.
Apply the proof of \eqref{eq:allheads} and
\eqref{eq:allconv} to the delayed subsystem alone
with $b'$ and the two-order norm in place of
the former bounds. The unused factor per zone now
pays $C_L\widehat b_i$ and the ordinary and delayed
child sums. Its initial value is again bounded by
$2A_*$ after taking $b'$ and $e_m$ small. The
singleton calculation, including the exact constant
sector, used no factor greater than one at either
order. Hence the mixed row is at most $C_L e_m/\ell_i$
by \eqref{eq:firstder}, and the converted output
has the same bound up to $l^2\le L^4$. In fact the
bound is linear in the initial delayed row with
its dot included. Every such tree contains a
delayed input and its ordinary descendants are
estimated with the original $\widehat b_i$. Thus
the improved entry gives $C_L e_{\mathrm{sep}}/\ell_i$
without reducing the ordinary trial ball. Dividing
by the fixed $\rho$ proves \eqref{eq:fixedweight}
on this segment.

For the ordinary calculation differentiate
\eqref{eq:ordnext}. Transmission costs at most
$1/2$ for the weak linear term. One derivative on
the input of a quadratic or higher term costs
$C_L b_i d_i$ by the multiple-object tree bound,
or by expanding the same positive series with one
distinguished ordinary insertion. For the latter
bound the power of the order from the choice is
summable on a smaller ball. Explicit derivatives
on the linear part cost $C_L\|F_i\|$, and on
the higher terms at most $C_L b_i^2$, by
Lemma~\ref{lem:dotlocal} and the differentiated
empty-site identity. In particular no isolated
term proportional to $\mu_i$ remains. Thus
\begin{equation}\label{eq:weakrec}
 d_{i+1}\le(1/2+C_L b_i)d_i+
       C_L(\|F_i\|+b_i^2+e_m/\ell_i).
\end{equation}
For the stated trial sequences the undifferentiated
prefix estimate gives $b_i\le C_L\epsilon_{\mathrm{in}}
\theta^{i-1}$. Starting from \eqref{eq:firstder},
choose the coefficient of $d_i$ below
$(1/2+\theta)/2<\theta$.
By induction $d_i\le C_L'\epsilon_{\mathrm{in}}\theta^{i-1}$,
since $L^{-1}<\theta$. Taking the entries small
compared with a fixed $b'$ proves the hypothesis
on $\widehat b_i$ at each successive step. One
can first perform this differentiation with finite
history sums truncated on full symmetry orbits,
with a common upper choice of $a_i^\sharp$ from
the larger row bound. The strict majorants with spare
size and degree weights give convergence of the
derivatives locally in $K$ at every finite volume.
In particular no derivative of a free, arbitrarily
chosen history is needed.

\paragraph{The scalar test.}

The derivative of the backward sum at fixed trial
$\mu$ now has norm at most $C_L\epsilon_{\mathrm{in}}$
by \eqref{eq:weakrec} and the explicit derivative
of $\Lambda_i$ in Lemma~\ref{lem:dotlocal}.
Apply this bound on the interval between $K,K'$
at trial input $\mu(K')$. The remaining difference
of the two fixed-point equations is bounded by
$\tfrac12\|\mu(K)-\mu(K')\|_\theta$ by the scalar
contraction. Absorbing it proves the assertion.
For real $v=\log(K)$, the difference quotient of
\[
             v+\log(1-\mu_1(\e^v))-\log(2u)
\]
is therefore at least $1/2$ for sufficiently small
entries. This proves transversality and uniqueness
without differentiating the physical twist response.
\end{proof}

\needspace{7\baselineskip}

\subsection{An arbitrary number of cells}\label{loc:15.3}\label{app:f2}

In Section~\ref{loc:14} a block served both to locate a
function of the field and to count where the function could
have come from. We now carry out the second operation without
a partition. The small parameter for a quadratic term is
sensitive even to a constant in this counting argument.

\paragraph{Local centres and the position sum.}

Fix one odd integer $l\in[L,L^2]$ and let
\[
  \ell_k=l^k,\qquad
  k_*=\max\{k:\ell_k\le B/l^3\},\qquad
         l^3\le B/\ell_{k_*}<l^4 .
\]
Take $B$ large enough for $k_*\ge2$ and all the
entry bounds. In \eqref{eq:wavepoly} integrality
of the ratio is used only between consecutive
\emph{polynomials}. Their positivity, range, traces
and charge identities never require $\ell_k$ to divide
$B$. In particular the Gaussian, Haar and period
normalizations in \eqref{eq:liftedwave} and
\eqref{eq:retained} are unchanged. For example for
any nonzero mean-zero test $f$, the variances
after the first two integrations, in units of $1/K$,
are
\[
 \pairing{f,Q_2\mathcal K^\dagger f}
 \quad\text{retained},\qquad
 \pairing{f,(1-Q_2)\mathcal K^\dagger f}
 \quad\text{integrated}.
\]
This test holds without any bound on the original
variance, even for the first nonzero Fourier mode
as $B$ tends to infinity. The difficulty with
arbitrary sides lies in the interacting estimates.
In particular assigning local coefficients to a
partition with some shorter intervals can destroy
translation invariance of the marginal extraction.

Use the cell lattice $\mathbb T_B=(\Z/B\Z)^2$ with
the maximum distance throughout. At scale $\ell$
keep a finite set $X$ of centres in this lattice.
Two centres of a local component can be joined in
it by jumps of length at most $s\ell$, with $s$
even as in Section~\ref{loc:14.2}. Distinct local components
are separated by more than $s\ell$. For readings,
tapers and $X^+$ use the union of the squares of
side $\ell$ centred on $X$, with the same collars
in cell units as in \eqref{eq:zoneguard}. For the
size weights use $|X|$, the number of centres,
even if their squares overlap. No local exclusion
is imposed between two members of the same output
component beyond the inherited tests in its
construction.

For a nonnegative weight $z(P)$ of an object with
centre set $X(P)$, possibly the union of several
local components, write
\begin{equation}\label{eq:movingrow}
  \mathfrak R_{\ell}(z)
     =\sup_{D:\,\mathrm{side}(D)=\ell}
               \sum_{P:\,X(P)\cap D\ne\varnothing}z(P).
\end{equation}
The test squares $D$ are all translates of a square
of consecutive cells. Count an object once per
test, with the sum over its histories as before.
Use this row for ordinary terms with the sum of
the two rows for types $\mathrm r,\mathrm n$ of
Section~\ref{loc:14.3}. Retain the weight $B_*^{|X|}$ on
$\mathrm n$. Use the same row for the unlabelled
families with all the weights of Section~\ref{loc:14.5}, including
the diameter and explicit derivative weights.
The physical lists with prescribed labels continue
to be summed over \emph{all} their positions.

\begin{lemma}\label{lem:centre}
The assignments below preserve locality, with
constants independent of the side. If $\ell'=l\ell$
and $z$ is held fixed, the row of the assigned
objects at $\ell'$ is at most
$l^2\mathfrak R_{\ell}(z)$, including all assignment
probabilities. The sum of $z$ over the whole torus
is at most $(B/\ell)^2\mathfrak R_{\ell}(z)$.
\end{lemma}
\begin{proof}
For $j=|X|\le16$ assign to a single member $x$ of
$X$, with probability $1/j$ each. For $j>16$ take
a maximal subset of $X$ of pairwise distances
strictly greater than $\ell'/8$. For definiteness
average over uniform orderings of $X$, retaining a
point exactly when it is sufficiently far from those
already retained. This is equivariant and determined
by the given component. It can be averaged separately
for every input. An omitted point is within $\ell'/8$
of a retained one. In the small case the displacement
is at most $15s\ell\le\ell'/8$ for large $L$.

A doubled tree walk of length at most $2s\ell(j-1)$
visits all $j$ centres. Between successive first visits
to retained centres it travels at least $\ell'/8$.
Thus for a large component the new set $Y$ satisfies
\[
       |Y|\le1+16s(j-1)/l\le j/2 .
\]
Adjacent old points have images at distance at most
$\ell'/4+s\ell$, so $Y$ is connected at the new
range. Group the assigned sets by proximity and then
by their links. The support at a merger is the union.
For separate output groups even the old exclusion
ranges, enlarged by twice the maximal displacement,
are less than the new separation.

Every assigned centre was already present. A test
square of side $\ell'$ splits into $l^2$ disjoint
squares of side $\ell$ within that square, also when
it crosses a seam. The event that the assigned set
hits the test square implies that the old set hits
at least one of these subsquares. This proves the
row bound after averaging. Finally each nonempty
set hits at least $\ell^2$ of the $B^2$ translated
test squares. Sum over the tests to prove the last
assertion.
\end{proof}

The coefficient one in front of $l^2$ in this lemma
is useful for a joint family with a constant local
variable. At fixed test square the sum of rooted
children of one centre costs at most
$D_s\mathfrak R_{\ell}(z)$ with $D_s=(2s+1)^2$,
by covering the square of radius $s\ell$ by that
many test squares. Thus the tree proof of
Proposition~\ref{prop:entryone} applies to
\eqref{eq:movingrow}. In summing root placements
one uses the test square, and in summing possible
attachments one uses $D_s|X|$. In particular the
factor $D_s$ never multiplies an isolated input.
All these statements hold without invariance of
the weights.

\paragraph{The scalar per centre.}

The marginal at $x$ is
\begin{equation}\label{eq:pointmarginal}
        Y_{k,x}=\tfrac K2\mu_k A_x(w_k).
\end{equation}
Here $A_x$ is the single cell form of
\eqref{eq:windowA} at \emph{every} scale.
It is translation covariant and square invariant
around $x$, with $A_x(c)=c_\nabla |c|^2$ on constant
bond fields. The sum over all $x$ gives the same
quadratic as before. The bound required of one
marginal in the field norm is now $C|\mu_k|/\ell^2$.
To see it take a smooth cutoff equal to one on the
window of $A_x$ and supported in the plateau of
$T_k(\{x\})$, with differences of order $i$ bounded
by $C_i\ell^{-i}$. At $k\ge1$ this is possible
since $\ell\ge L\gg R$. Applying the Fourier
supremum estimate in Lemma~\ref{lem:jointwave} with
$b=\ell$ to the product with the cutoff gives
\[
 K A_x(w)\le
   \frac{C_r}{\kappa\ell^2}T_k(\{x\})[\sqrt K w],
       \qquad K A_x(f)\le C_r/\ell^2
                         \quad(\|f\|_k\le1).
\]
Cauchy--Schwarz bounds the first derivative, the
second is constant, and higher derivatives vanish.
Absorbing the polynomial in the regulator gives
the stated bound. In particular a marginal
rescaling error can be charged as an unreduced
singleton with its smooth regulator.
Thus the row costs $C|\mu_k|$. At entry the raw
insertion is exactly the one in \eqref{eq:exactdebt}.

Let $S_x$ be the sum of small ordinary neutral
singleton contributions assigned to $x$ after
their shell and rewriting, excluding the marginal
and newly converted links. At step zero take
$S_x=0$ and use $\mu_{\mathrm{w}}$ in place of $\mu_k$.
At later steps define
\begin{equation}\label{eq:pointvac}
 \begin{split}
 J_k&=\partial^2 S_x(0)[e_1,e_1]/(Kc_\nabla),
             \qquad \mu_{k+1}=\mu_k+J_k ,\\
 a_k&=\frac{\mu_k}{2N}\sum_{p\ne0} E_k(p)+S_x(0),
       \qquad Z_{\mathrm{vac}}^{(k+1)}
                    =Z_{\mathrm{vac}}^{(k)}\exp(N a_k).
 \end{split}
\end{equation}
This convention gives $\mu_1=\mu_{\mathrm{w}}$. There
is no factor $\ell^2$ in the denominator of $J_k$.
The old and new anchor of this singleton are
identical. Translation covariance implies that
both scalars are independent of $x$. Reflection,
inversion and evenness hold in the complete orbit
at $x$ by Lemma~\ref{lem:neutralwave} and the equivariant assignments.
These symmetries apply on even tori as well since
reflections are about an actual lattice centre.
The trace term is exactly \eqref{eq:tracecell}.

Use \eqref{eq:distinctvac} with $a_x=a_k$ on the
$N$ possible centres. Only the occupied \emph{centres}
are excluded from $E$, even when their squares overlap.
Apply \eqref{eq:rawsingle} with $H_Y=Y_{k+1,x}$
and $a=a_k$. After also subtracting the unscaled
$R_Y$, the correction is
$(\e^{-a_k}-1)(Y_{k+1,x}+R_Y)+(1+a_k)\e^{-a_k}-1$.
Other singleton factors get the ordinary rescaling
on their sets. Empty factors
within proximity of another object are in multiple
groups. This implements the cancellation with all
old exclusions still present. No evaluation at a
nonzero twist has been made in extracting $a_k$.

\paragraph{Two integrations and the uniform estimates.}

\begin{proposition}\label{prop:allBstep}
Assume the angular and current estimates of
Propositions~\ref{prop:unmarked} and \ref{prop:angularmarks}
on this torus, with the symmetries and ranges used
in Sections~\ref{loc:14.2} and~\ref{loc:14.6}. In the norms \eqref{eq:movingrow}
the estimates \eqref{eq:firstrows}, \eqref{eq:sepentry}, \eqref{eq:periodrow},
\eqref{eq:ordnext}, \eqref{eq:allheads} and
\eqref{eq:allconv} hold with the same powers, with
$\ell'^2 a_k$ in place of $a_k^{\mathrm{vac}}$.
The derivative bounds \eqref{eq:fixedweight} hold
in the corresponding weak norms. Constants can
be chosen by the same order of choices as there.
\end{proposition}
\begin{proof}
\emph{The first gas.}
For each connected piece of an entering object use
the sites of that piece, retaining a maximal subset
separated by more than $\ell_1/8$ as above. Treat a
path by its actual sites. A factor based at a single
site with a fixed window uses only its centre, and
in particular the linear stiffness term keeps its
original site. Keep the angular endpoints of an
exclusion in their respective pieces. A connected
piece of $m'$ sites uses at most $1+16m'/\ell_1$
centres by the doubled walk proof. Enlargements of
radius $O(R)$ are inside the halo. A root meeting a
test square has $O(\ell_1^2)$ possible underlying sites.
All decompositions are performed on the original
products with their exclusions. The probabilities of
the choices are inserted before grouping and sum to
one, also for the empty configuration. In
Lemma~\ref{lem:firstwhite} choose $a_i$ among the
actual centres of $X_i$, with uniform probabilities.

The supports in \eqref{eq:incoming} are inside the
specified halo, and sites on one local path remain
in one component. The active forms cover only their
original sites in the determinant estimate. Thus
the small cost proportional to $|Y|$ in
Proposition~\ref{prop:entryone} is again bounded by
\[
      C\delta |Y|+C(1+\log(B_*))|Y|/\ell_1
\]
in the logarithm, apart from the same fixed costs
per connected piece. For \eqref{eq:firstpatch}
take the union of closed squares of radius $s\ell_1/2$
about centres of a component. They intersect along
each jump, are disjoint between components and
contain the actual readings. They have internal
diameter at most $Cs\ell_1 j_i$ and area at most
$Cs^2\ell_1^2 j_i$. This possible extra polynomial
in $s$ increases the constant in \eqref{eq:whitesum}
by a polynomial only. The two independent white
parts can still be translated and averaged there.
Independence of different local integrations uses
the actual noise arguments after telescoping along
the paths, as in \eqref{eq:firstordinary}. No
independence on the larger squares is required.

A path in the incidence graph can travel from an
actual site to its selected centre in at most
$\ell_1/8$ cells, apart from the fixed extra readings.
A simple path uses each centre and each incidence
at most once. Thus \eqref{eq:linklength} holds for
the diameter of the selected squares, including
the long case in torus distance. Use the same
short-lift criterion on these squares with the
actual readings. A separated short family has
diameter greater than $\ell_1$. For the period terms
the estimate at fixed $w_1-\Phi$ uses
\eqref{eq:splitperiod} on the original positions.
The conversion between $1/B$ and $1/M$ is exactly
$n/M=1/B$. On the first integral the bounds on the
two distinguished derivatives in Corollary~\ref{cor:firstperiod}
therefore still apply. The connected contact has
the same position sum since its distinguished root
uses the original physical coordinates.

Apply the tree bound following Lemma~\ref{lem:centre}
with the spare exponential in the selected size.
The empty centre row is $O(\ell_1^2|\mu_{\mathrm{w}}|)$.
The cancellation in \eqref{eq:pointvac} leaves only
a quadratic cost from isolated stiffness and empty
terms other than the new marginal. The undistinguished
row before this cancellation is bounded by
$C_L(e_o+|\mu_{\mathrm{w}}|)+C_{L,K_+}'T^{\kappa'}$.
The multiple-object cost starts at second order in
that bound. On a delayed family some angular object
must meet two separated components. Selected centres
come from the input and the displacements bounded
above keep their original sites at distance at least
$c_s\ell_1$ across the components. Thus the same
$\ell_1^{-3}$ is available in \eqref{eq:linklength}.
A prescribed test square allows at most $C\ell_1^2$
root sites and uses the same $D_s$. The subclass
argument of Proposition~\ref{prop:entryone} gives
$\ell_1 Z_1^m\le e_{\mathrm{sep}}$, with the fixed
enlargement for the weights of the centres.

\paragraph{The shell from $\ell$ to $\ell'$.}

For a single incoming component the distance from
each old centre to the assigned set is at most
$\ell'/8$. The old halos, tapers and stencils lie
in the receiving plateau. At a merger their unions
are used once, by disjointness between old components.
Consequently the comparisons with $M_T$ in
Lemma~\ref{lem:jointwave} are unchanged. In its
small case the old taper still covers area at most
$C\ell^2$ in the square of side $3\ell'$ about
the chosen centre. For a general component,
$|X^+|\le 9\ell^2 |X|$ suffices for the determinant.
No lower area estimate in terms of $|X|$ is used.
For \eqref{eq:readseparation} use closed squares
of radius $s\ell/2$ around the old centres. Each
point in them is within $\ell'/8+s\ell/2\le\ell'/4$
of an assigned centre by Lemma~\ref{lem:centre}.
Distinct outputs have centres more than $s\ell'$
apart, giving the same separation of old readings.
For a surviving endpoint or birth add the initial
cell margin to $\sum_{i\le k+1}\ell_i/8$, still
less than $\ell'/4$ for large $L$. At a rewriting
choose $c$ next to the retained old centre, with
symmetric ties. Distinct births at that scale come
from separate output components, so they are
separated by at least $(s-2)\ell'$ in cell units.
At scale zero they are distinct plaquettes. These
packing bounds give the overlap estimate for
$\Sigma$ and the birth count in
Lemma~\ref{lem:twoscales}. The ancestry identity
\eqref{eq:ancestry} still holds since the image of
a connected set is connected, and the changed
currents use the same local squares. Thus
\eqref{eq:transout} and the isolated charged gain
hold. Conversion at $D(P)\le\ell'$ again puts the
endpoints of each original link in one proximity
component. A winding component still requires
at least $cB/(s\ell')$ centres by the bound on
each jump. In particular its harmonic direction
is never treated as a local primitive by a small
extraction.

\paragraph{Translation and the linear estimate.}

For the small neutral input let $f_x$ sum the incoming
norms assigned to $x$ with their assignment probabilities
and the constants of Lemma~\ref{lem:translatedgain}.
The total assignment probability of an input
to points of any one test square is at most its
indicator of meeting that square. Hence
\[
     \sum_{x\in D} f_x\le C_P\|F_k\|,\qquad
     |J_k|\le C\ell^2 f_x,\qquad
     |S_x(0)|\le C f_x.
\]
For the middle bound apply two constant directions
of norm $\sqrt K\ell$. Averaging the last two bounds
over $D$ controls the common $J_k$ and $S_x(0)$,
without requiring their majorants to be constant.
The Taylor proof of
Lemma~\ref{lem:neutralwave} applies at $x$ with
$A_x$ in place of $A_D$. In its individual
subtractions use $J_a=\partial^2 S_a(0)[e_1,e_1]/
(Kc_\nabla)$ and $B_a=\partial^2(S_a-KJ_a A_x/2)(0)$.
The quadratic reference still costs $C f_x$ on
old unit directions after summation since $K A_x$
costs $C/\ell^2$. The full constant pair matches
and the mixed affine pair cancels by inversion.
The cubic subtraction per history gives
\[
  |\operatorname{\sysr{Rem}}_x|_{\mathrm r}
       \le C_{P,\kappa} l^{-4} f_x .
\]
This is a norm on one centre. For the receiving
row sum over the $l^2$ subsquares. Thus the linear
neutral bound is $C_P l^{-2}\|F_k\|$.
The trace estimate in \eqref{eq:tracecell} gives
$|a_k|\le C_P b_k/\ell^2$.

For all other linear terms apply Lemma~\ref{lem:centre}
directly. A large object releases at least half the
exponent of $B_*^{|X|}$. In place of counting shapes
we have already summed them in the incoming row.
The following bound on the linear operator results:
\[
 C_P\biggl(l^{-2}+l^{2-\pi K c_\nabla/4}
              +\frac{l^2+l^{-2}}{B_*}\biggr)
   +C l^2\sup_{j>16}(C_P/\sqrt{B_*})^j .
\]
It is at most $1/2$ by the choices following
\eqref{eq:linconstant}. All remaining ordinary
raw objects, including the empty alternatives,
have total row at most $C_L b_k$ with the spare
exponential in their receiving size. Indeed an
empty site costs $O(|a_k|)$ and a test square has
$\ell'^2$ sites. The union factor costs at most
$\exp(|a_k||S|)$. Its difference from one has
the additional factor $|a_k||S|$. Thus both the
multiple groups and the isolated corrections of
\eqref{eq:pointvac} cost at most $C_L b_k^2$.
This proves \eqref{eq:ordnext} in the new norms.

\paragraph{Joint inputs.}

The isolated point estimates of
Proposition~\ref{prop:allheads} depend only on the
local integration, on the displacement of the
endpoints and on the size gain just proved. For
large components keep the spare $\exp(-3|X|)$.
For a merger use the product of the assigned
weights, with $|S|\le t+j_{\mathrm{big}}$ for a family.
The common field product rule and the convention
change at a period attachment are as in Section~\ref{loc:14.6}.
Each labelled endpoint still carries its full
incoming weight until this change or its conversion.
In particular no power of $l$ or constant exceeding
one is paid on a single constant variable. Before
the receiving diameter comparison the marked row
is bounded by $z_m=l^2Z_k$ by
Lemma~\ref{lem:centre}, and the ordinary one by
$z_o=C_L b_k$. Apply the rooted tree bound at a
test square with $v=2D_s(z_m+z_o)$ and the same
$a_k^\sharp$. The row of trees containing a mark
is at most $z_m/(1-C_s z_o)$, including roots in
ordinary attachments. The factor $l^{-3}$ for
a surviving diameter gives \eqref{eq:allheads}.
For a conversion use $l^2 Z_k^m$ before the
tree sum, without that last gain. The resulting
row is the required ordinary row on the union of
the centres, including the receiving weight of
the unreduced component. In fact
\eqref{eq:localconversion} and \eqref{eq:boxconversion}
hold for every translated test square with its regular
subdivision. An assigned centre was an old centre,
so the same pointwise sum over subsquares applies.
Each averaging step uses only the chosen subdivision,
even when the side of the torus is not divisible by
$\ell'$. In the invariant subsystem the constant
conversion row dominates the ordinary norm by
\eqref{eq:movingrow}. With defects the same local
inequalities use the enlarged input costs proved
below for delayed families, without promoting a
subsquare average to a supremum.
For prescribed physical lists the attachments cost
$\exp(D_s(z_m+z_o)\sum_P |S_P|)$, paid by the
decrease of the zone weights. Summing assignments
costs one, with no row conversion. This gives
\eqref{eq:allconv}.

The parameter derivative uses the same local
derivative estimates of Lemma~\ref{lem:dotlocal}.
In the Taylor argument the differentiated $J_a$
has denominator $Kc_\nabla$ and the same cancellation
of $\ell^2$ against the reference bound. The
derivative of $a_k$ at fixed trial sequence is
bounded by $C_L(b_k+d_k)/\ell^2$, where $d_k$
is the weak derivative row. Thus its empty-site
row costs at most $C_L(b_k+d_k)$. In the proof of
Proposition~\ref{prop:transverseK} the factor
$\e^{-x}(1+\rho x)$ is unchanged, and the assignment
bound is still exactly $l^2$ for the scalar majorants
of the value plus the weighted derivative. This
gives \eqref{eq:weakrec} and \eqref{eq:fixedweight}
with unchanged powers of the lengths.
\end{proof}
For instance the first input in the second integral
is the gas of centres with $F_1$ and
$K\mu_{\mathrm{w}}A_x/2$ at a singleton. Its vacuum is
$Z_{\mathrm{vac}}^{(0)}\exp(N a_0)$,
$a_0=\mu_{\mathrm{w}}\sum_p E_0(p)/(2N)$.
The next output uses
\begin{align*}
   \mu_2&=\mu_{\mathrm{w}}+J_1,\qquad
   a_1=\frac{\mu_{\mathrm{w}}}{2N}\sum_p E_1(p)+S_x(0),\\
   \|F_2\|&\le\tfrac12\|F_1\|+C_L b_1^2
                            +l^2(1+C_L b_1)Z_1^m,\\
   Z_2&\le l^{-1}(1+C_L b_1)Z_1,\qquad
   \mathfrak h_2(I)\le\mathfrak h_1(I).
\end{align*}
In particular the vacuum of this output is
$Z_{\mathrm{vac}}^{(0)}\exp(N(a_0+a_1))$.
Use $V_2$ with the updated lists and periods and the
probability of covariance $K^{-1}Q_2\mathcal K^\dagger$.
The new marginal $K\mu_2 A_x/2$ is in the same gas
as $F_2$ and the remaining families. This is a
calculation at physical resolution $n l^2$ sites.
The bound at the next step is on precisely these data.

\needspace{7\baselineskip}

\subsection{The contribution of unequal cells}\label{loc:15.4}\label{app:f3}

For the rest of the volume problem write
\[
  M=nB+r_0,\qquad 0\le r_0<n,\quad B=\lfloor M/n\rfloor,
  \qquad b_i=ni+\lfloor i r_0/B\rfloor .
\]
Here $r_0$ is an integer remainder. For $B>n$ use the
same subdivision $[b_i,b_{i+1})$ in each coordinate,
extended by $b_{i+B}=b_i+M$. Write $\mathcal S$ for
the union of the rows and columns in the cell lattice
whose corresponding length is $n+1$. When $r_0=0$
use Section~\ref{loc:15.3}. For $r_0>0$ the distance between
successive parallel lines of $\mathcal S$ is at
least $\lfloor B/r_0\rfloor$. Indeed the long indices
are $\lceil j B/r_0\rceil-1$ modulo $B$. The example in
Figure~\ref{fig:rectangles} shows both exceptional lines in each direction.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/15-rectangles.pdf}
 \caption{For $M=47$ and $n=5$ the partition has two long intervals
in each direction. The shaded rows and columns form $\mathcal S$.
This illustrates the floor rule alone. The scale estimates
require a much larger $B$.}\label{fig:rectangles}
\end{figure}

\begin{proposition}\label{prop:unequal}
For the partition of Lemma~\ref{lem:cells}, decompose the
ordinary remainder into an invariant term $F_k^0$ and a term
supported with a weight near the exceptional lines $\mathcal S$.
Denote the latter norm by $\delta_k$. At the physical choice of
the scalar sequence in Section~\ref{loc:15.2},
\[
 |\mu_k|+\|F_k^0\|+\delta_k
 \le C_L\epsilon_{\mathrm{in}}\theta^{k-1},\qquad
 Z_k\le 2e/\ell_k,\quad Z_k^m\le2e_m/\ell_k .
\]
The bounds on the physical lists and the connected contact
persist. The construction of $\mu_k$ uses only the invariant
subsystem.
\end{proposition}
\begin{proof}
Choose an origin far from the exceptional lines. On the same
torus average the unmarked angular coefficient over placements
sending each of its sites to this origin and over the square
symmetries, as in \eqref{eq:originaverage}. Keep the difference
and the additional chords of \eqref{eq:linekin} in the integral.
Tag a product whenever one factor comes from a difference,
even if it has since become a constant. Thus dropping tagged
terms commutes with the recursion.

For an ordinary tagged support $X$ use the weight
$(1+\dist(X,\mathcal S)/\ell_k)^2$ and for a delayed family
use its diameter in place of $\ell_k$. The hypotheses at entry
are verified by Lemma~\ref{lem:rectkin}, Corollary~\ref{cor:linedensity},
Proposition~\ref{prop:rectentry} and Lemmas~\ref{lem:patchanalytic}
and~\ref{lem:patchreal}. In particular the real thresholds
are compared on the physical segment. A complex variation of
an unbounded fourth power need not be integrable. The extra
entries in Corollary~\ref{cor:lineangular} vanish with $T$ at
fixed compact interval of $m$.

At a tagged centre extract only the constant $s_{k,x}$.
The Hessian need not be isotropic. Its two field directions
give $l^{-2}$. The weighted position sum now costs $C_s l$
by Lemma~\ref{lem:linecount}, since a test square at the
receiving scale meets only a bounded number of exceptional
lines and the inverse square is summable transversely.
These gains give \eqref{eq:linerec}. Proposition~\ref{prop:lineflow}
closes the induction including the products and the converted
families, for the invariant sequence of Section~\ref{loc:15.2}.
\end{proof}

We prove the angular estimates used in this argument first.
We then verify the hypotheses on their input in the electronic
and radial integrals. The point of the distinction can be seen
without examining a single electronic kernel.
The complication is already present if a quadratic
term $\epsilon w_1^2$ is added on one row.
It is even but its Hessian on constant gradients
is not a scalar multiple of the identity. Subtracting
the same scalar everywhere leaves a term of degree
two. The factor $l^{-2}$ from its two directions
alone just balances the position cost $l^2$.

\needspace{7\baselineskip}
\subsubsection{The transverse position sum}

Use either $\nu=1/2$ or $\nu=2$ for the spatial weight
in this section, unrelated to the integer bond field.
Write $\beta_\nu=\min(\nu,1)$. The first choice needs
less localization at entry. The second will allow a
sum proportional to the length of the exceptional lines.
Keep the lengths $l^k$ and stop at the largest $k_*$
for which
\begin{equation}\label{eq:stopline}
     \ell_{k_*}\le B/(n l^3),\qquad
             n l^3\le B/\ell_{k_*}<n l^4 .
\end{equation}
This changes the last integration scale by a fixed
factor at fixed $U,T$. There are still arbitrarily
many steps as $M$ grows. Use $B$ large enough for
at least two steps. The number of terminal regions
may now depend on $n$, so their constants must
be kept out of the equations for the splitting.

For a nonempty set of centres $X$ and a length $d$
in cells define
\[
   W(X,d)=\bigl(1+\dist(X,\mathcal S)/d\bigr)^\nu ,
        \qquad W_k(X)=W(X,\ell_k).
\]
Call an ordinary or delayed history a defect if at
least one of its factors is from the inhomogeneous
difference specified below. In the ordinary row
multiply its weight by $W_k(X)$. In the delayed row
multiply by $W(X,D(P))$ in addition to
$(D(P)/\ell_k)^3$. Here $X$ is the union of the
actual centres. A weight at the diameter rather
than at the block scale allows a link to pass
over the line with no endpoint near the line.
Permanent and physical families need no such
weight. The superscript $0$ denotes the translation
invariant subsystem, with no defect among its
ancestors.

\begin{lemma}\label{lem:linecount}
For $k<k_*$ set $\ell=\ell_k$ and $\ell'=l\ell$.
For any test square $D'$ of side $\ell'$ with the
$l^2$ subsquares $D$ of side $\ell$,
\begin{equation}\label{eq:linecount}
 \sum_{D\subset D'}\sup_{\substack{x\in D,\ x\in X\\
                         \operatorname{\sysr{diam}}X\le15s\ell}}
       \frac{W(\{x\},\ell')}{W(X,\ell)}
\le C_s l^{2-\beta_\nu}.
\end{equation}
For an arbitrary assigned object and any one of
its defect ancestors at the preceding step, the
new weight is at most twice the old one. The
constant is one if the minimizing centre of that
ancestor is retained. The comparison includes
survival, merger and conversion of a delayed family.
\end{lemma}
\begin{proof}
Put $t_D=\dist(D,\mathcal S)$. On a subsquare the
ratio is at most
\[
 C_s\biggl(\frac{1+t_D/\ell'}{1+t_D/\ell}\biggr)^\nu
 \le C_s\big[l^{-\nu}+(1+t_D/\ell)^{-\nu}\big].
\]
The lower bound on the denominator uses
$\dist(x,\mathcal S)\le15s\ell+\dist(X,\mathcal S)$.
Subsquare distances greater than $\ell'$ contribute
at most $C_s l^{2-\nu}$. By \eqref{eq:stopline}
the $\ell'$ enlargement meets at most a fixed
number of lines, including across seams. For
each line at most $C l$ subsquares are in any
one distance interval $[a\ell,(a+1)\ell)$.
Thus the remaining sum costs at most
$C_s(l^{2-\nu}+l\sum_{a=0}^l(1+a)^{-\nu})$.
The sum over $a$ is at most $C\sqrt l$ for $\nu=1/2$
and at most two for $\nu=2$. This proves
\eqref{eq:linecount}. The power $l$ for $\nu=2$
cannot be removed. A line crossing $D'$ meets $l$
subsquares, each allowing $X=\{x\}$ on that line.

For the other assertion the denominator length
at output is at least the preceding one. For a
surviving delayed family this uses its maximum
link length, and at conversion all those lengths
are at most $\ell'$. In every case the new length
is at least $\ell'$. The union contains a point
within $\ell'/8$ of any old centre by
Lemma~\ref{lem:centre}. This gives a ratio at
most $(1+1/8)^\nu$ and proves the sharper assertion
when that point can be taken unchanged.
\end{proof}

\paragraph{A criterion at the first receiving scale.}

Use the gas of centres after the first wave, with
its full normalized identity including the two
physical letters and the twist through order two.
Assume the following data on that gas.
\begin{enumerate}
\item The reference form is \eqref{eq:fixedslope}
with $\Phi=\phi e_1/B$. There is a translation and
square invariant unmarked ordinary and delayed
subsystem satisfying the entry, parameter derivative
and finite-volume assumptions of Sections~\ref{loc:15.2} and~\ref{loc:15.3}.
The local limits at fixed trial parameters are the
same as for the equal cells. Use the same bulk
parameters, $u_M\to u_\infty$, and
$\mu_1=\mu_{\mathrm{w}}$ before the physical identification.
\item The remaining ordinary and delayed inputs
are defects, with identical support, regularity,
vortex and link conventions. The complete defect
coefficients are even under simultaneous sign
reversal of the fields and lists, pairing opposite
characters at fixed support and fixed external
compatibility tests. They need no spatial symmetry. Let
$\delta_1$ be the sum of their two ordinary rows
with the added weight above and use $Z_k^m$ for
the combined delayed row with that weight on
defects. Require
\[
     \delta_1\le C_L(e_o+|\mu_{\mathrm{w}}|^2)+e_m,\qquad
                         Z_1^m\le e_m/\ell_1 ,
\]
where the small entries can include additional
errors tending to zero with $T$ at fixed cold
compact interval. They must be small uniformly
in $B$. The physical condition on $K$ is still
$\mu_{\mathrm{w}}=1-2u_M/K$.
\item The combined row $Z_1$ including permanent
terms is at most $e/\ell_1$ with $e$ sufficiently
small as in Proposition~\ref{prop:allheads}.
Use its separate conventions for the physical and
curvature calculations. Assume the physical sums,
the contact and the scalar curvature bounds of
Lemmas~\ref{lem:alignedmarks} and~\ref{lem:constrainedmarks},
Proposition~\ref{prop:angularmarks} and
Sections~\ref{loc:12.5} and~\ref{loc:13}. The scalar and the untouched
periods refer to the true trace. In particular
all ordinary and delayed terms, including constants,
have no explicit twist other than \eqref{eq:dressone}.
Any additional explicit derivative, even on a
constant coefficient, carries a permanent label.
\end{enumerate}
All the small entry assumptions are on the
same expansion, before any normalization by
its terminal integral. The first item needs only
the subsystem that can enter the scalar equation.
No derivative in $K$ of a defect estimate will be
required.

\begin{proposition}\label{prop:lineflow}
Under these hypotheses the scalar equation can be
solved in the invariant subsystem alone. For that
choice the total ordinary size
$b_k=\|F_k^0\|+|\mu_k|+\delta_k$ satisfies
\[
 b_k\le C_L\epsilon_{\mathrm{in}}\theta^{k-1},\qquad
 Z_k\le2e/\ell_k,\qquad Z_k^m\le 2e_m/\ell_k
\]
with $\theta=3/4$, including the stated weights.
Here $\delta_k$ uses the same convention as
$\delta_1$ at each output, and $\epsilon_{\mathrm{in}}$
includes the extra small entries above. At fixed
$U,T$ the curvature has the form
\begin{equation}\label{eq:lineanswer}
  \Upsilon_M=\mathcal Y(c_\nabla K_M)
          +O_{U,T,L}(\theta^{k_*-1}+B^{-1}).
\end{equation}
The physical list and connected contact bounds persist.
\end{proposition}
\begin{proof}
\emph{Extraction at a defect.}
Tag a term at any product if any input is tagged.
Use formula \eqref{eq:pointvac} on the invariant
terms. For the small neutral ordinary defect
singletons, excluding conversions at the current
step, let $S_x^1$ be their sum after assigning to $x$,
integrating and rewriting. Extract just $s_x=S_x^1(0)$,
and multiply the vacuum by
$\exp(Na_k+\sum_x s_x)$ instead of $\exp(Na_k)$.
All extracted constants are at $w=0$ and have
no explicit twist dependence. Do not extract
any defect marginal. At fixed assignment and
neutral rewritten charge the full sum is even
in the field. Indeed sign reversal commutes with
the Gaussian convolution and takes the rewriting
for $q$ into that for $-q$. For converted neutral
links the path factors transform with both signs
reversed. The normalization terms have the same
symmetry. The sums over the assignment choices
preserve this pairing even without translations.
Thus $\partial S_x^1(0)=0$.

For a constituent $S_a^1$ use
\[
        S_a^1(w)-S_a^1(0)-\partial S_a^1(0)[w]
\]
on the curl-free patch. This gives the desired
sum of remainders. The construction of the
gradient segment and the spare exponential in
Lemma~\ref{lem:neutralwave} apply. Each of the two
directions in the integral Taylor bound has old
norm at most $C_P l^{-1} V$ for the field, or
$l^{-1}$ for an external unit direction. For the
first derivative use the first-order difference,
and from order two onwards use the derivatives
directly. Thus the remainder in type $\mathrm r$
costs $C_P l^{-2}$ times the old norm in each
history, through order four. A square-symmetric
Hessian was never used. After summing the assigned
centres in a test square of side $\ell'$,
\eqref{eq:linecount} gives $C_P l^{-\beta_\nu}\delta_k$.
Indeed in each subsquare the old weighted row
bounds the assigned sum by the assignment
probabilities. The same calculation without the
Taylor gain gives
\begin{equation}\label{eq:linevac}
  \sup_{D'}\sum_{x\in D'} W(\{x\},\ell')\,|s_x|
\le C_P l^{2-\beta_\nu}\delta_k .
\end{equation}
This is a row bound and does not require the
individual values $s_x$ to be of order $\ell^{-2}$.
For charged singletons and large sets use the
second assertion of Lemma~\ref{lem:linecount}
in the corresponding bound of
Proposition~\ref{prop:allBstep}. The fixed factor
two fits the strict gains there. Choose $L$ and
then $B_*$ so the complete linear operator on
defects has norm at most $1/2$. This uses only
polynomial increases in the fixed ranges.

\paragraph{The vacuum and the nonlinear terms.}

Use \eqref{eq:distinctvac} on centres with the local
exponents $c_x=a_k+s_x$. Write each occupied factor
$\e^{-c_x}$ and each added weight $\e^{-c_x}-1$
as its value for
$s_x=0$ plus the difference, giving the latter a
defect tag. Its cost after multiplying by
$W(\{x\},\ell')$ is at most
\[
  W(\{x\},\ell')\,|s_x|\exp(|a_k|+|s_x|).
\]
On a product the minimum distance on the union
allows use of this weight for a tag at $x$.
Equation~\eqref{eq:linevac} and
$\ell'^2 |a_k|\le C_L b_k$ give an empty-centre
row $C_L b_k$ and a total occupied multiplier
bounded by $\exp(C_L b_k|S|)$ in the absolute
sums including tags. In this last estimate each
occupied centre is counted once even at overlaps.

For the isolated scalar plus empty alternative
the result is $(1+c_x)\e^{-c_x}-1$. Its tagged
part is bounded by
$C(|a_k|+|s_x|)|s_x|$ by integrating the derivative
of $(1+c)\e^{-c}$. Thus its weighted row is
$O_L(b_k^2)$. The isolated field corrections
arising from the difference of the multiplier
from one are also quadratic. Indeed one factor
is bounded by $C_L b_k|S|\exp(C_L b_k|S|)$
with its possible tag paid, and the raw row is
$O_L(b_k)$ with the spare size exponent. For a
linear singleton remainder this argument can
be applied to the unsplit local sums since the
multiplier is identical on each assignment to
$x$. These bounds avoid any assertion that the
extensive change of vacuum itself is small.

Use the weighted ordinary rows for the tree
estimate on the multiple groups. When a tag is
inherited from an assigned object the possible
factor two of Lemma~\ref{lem:linecount} is paid
once per such input, within the fixed multiple
group bounds. No sum over choices of a witness
to a tag is required: the new weight is bounded
by the product of the old weights times the
individual assignment losses. For an empty
tagged centre the ratio is at most one. This
gives $C_L b_k^2$ for the multiple ordinary groups
and leaves the tag-free equations exactly those
of Section~\ref{loc:15.3}.

\paragraph{Delays and permanent terms.}

For a delayed family choose the old centre of
least distance to $\mathcal S$ in a deterministic
order for the estimate only. If its local component
was a single centre, assignment leaves it in the
union. On the other hand, if it can be lost, that
component is unreduced and has at least two centres.
Thus any factor two on a delayed input is covered
by doubling the small unreduced bound in
Proposition~\ref{prop:allheads}, or spending part
of the spare exponential on a large component.
In a multiple group use the enlarged merger
constant as before. In particular a product
of isolated constant variables loses no factor
at all, including if the delayed family is about
to convert. At conversion use the incoming
diameter on the defect weight before removing
the diameter factors. At a permanent or physical
attachment the defect weight can be discarded,
and the change of convention still has all three
ordinary diameter powers available beforehand.
Products tagged only by an occupied multiplier
use its bound above. This proves that the same
$z_m=l^2Z_k$, $z_o=C_L b_k$ and
$\exp(C_L b_k|S|)$ work in the joint tree
estimate. Consequently \eqref{eq:allheads} and
\eqref{eq:allconv} hold in these norms whenever
the assumed ordinary bounds hold on the prefix.

\paragraph{The two steps and the induction.}

The scalar calculation on the tag-free subsystem
uses the actual stopping index \eqref{eq:stopline}.
Its first two outputs are the ones following
Proposition~\ref{prop:allBstep} with $S_x^0$ used
in $J_1$ and $a_1$. The second vacuum additionally
contains $\exp(\sum_x S_x^1(0))$ at that step.
On the input just produced the defect row is
bounded by
\[
  \delta_2\le\tfrac12\delta_1+C_L b_1^2+
                        l^2(1+C_L b_1)Z_1^m .
\]
In general the same argument gives
\begin{equation}\label{eq:linerec}
  \delta_{k+1}\le\tfrac12\delta_k+C_L b_k^2+
                        l^2(1+C_L b_k)Z_k^m .
\end{equation}
Use the three choices of Section~\ref{loc:14.2} on the invariant
calculation. Indeed projecting the tagged algebra
onto its untagged terms commutes with every product,
including the expansion of the vacuum multipliers.
A tag erased by evaluating a constant would spoil
this property. Here $s_x$ stays tagged even in the
empty alternative. The input of the scalar map is
therefore exactly the invariant array, which may
itself depend on the physical side. The ordinary and differentiated estimates of
Section~\ref{loc:15.2} apply by
Proposition~\ref{prop:allBstep}. In particular the
conversion estimate before the Cauchy bound is
$C_L e_m/\ell_i$ also on the trial ball. The trace
per centre costs $C_L b_i^0/\ell_i^2$ and the derivative
at a varying trial adds at most
$C_L(|D\mu_i|+\|D F_i^0\|_-)/\ell_i^2$, cancelling
the area in the empty-site row up to $l^2$. Thus
Proposition~\ref{prop:transverseK} and its scalar sign and slope tests
hold without differentiating a defect.

Write $E=\epsilon_{\mathrm{in}}$ and
$b_i^0=\|F_i^0\|+|\mu_i|\le C_0 E\theta^{i-1}$.
Enlarge $C_0$ to include $\delta_1\le C_0 E$, using
$|\mu_{\mathrm{w}}|=O_L(E)$. On a prefix with
$\delta_i\le A E\theta^{i-1}$ use
$(C_0+A)E$ below the ordinary threshold and
$C_L(C_0+A)E/(1-\theta)\le\log(2)$ for the product
in \eqref{eq:allheads}, enlarging $C_L$ for the
zone decrements as well. This gives
$Z_i^m\le2e_m/\ell_i$ and $Z_i\le2e/\ell_i$
on the prefix with the original initial zone allowance.
In \eqref{eq:linerec}, divided by $E\theta^k$ for
$E>0$, the three terms cost at most
\[
  2A/3,\qquad C_L(C_0+A)^2 E/\theta,\qquad 4l/\theta
\]
since $e_m\le E$ and $l\theta>1$. Take
$A\ge\max(C_0,24l/\theta)$ and the middle bound
at most $A/6$. This closes the induction. Zero
entries give zero rows directly. All extra thresholds
have polynomially bounded reciprocals in the fixed
ranges, independently of $n,B$ and the line spacing.

The terminal integral is the one in
\eqref{eq:coldend} with the extra scalar
$\exp(\sum_{k=1}^{k_*-1}\sum_x s_{k,x})$
and the defect families included, where $s_{k,x}$
is the extracted $s_x$ at that step. This scalar
cancels from the normalized physical derivatives.
In the terminal area bound replace $l^8$ by $n^2l^8$
by \eqref{eq:stopline}. For the first total in
\eqref{eq:totalrows} use
\[
 \mathfrak U_*\le C_L n^2l^8
    (\|F_{k_*}^0\|+\delta_{k_*}+Z_{k_*}^m).
\]
The second total still costs at most $2C_L e/B$.
Both vanish by \eqref{eq:linerec} at fixed $U,T$.
Only the invariant ordinary norm has the invariant
length bound. In \eqref{eq:terminaly} the geometric
bound for the sum gives \eqref{eq:lineanswer}. The comparison of the invariant
splittings on different sides is proved in Section~\ref{loc:15.5}. Keeping the two prescribed
physical labels and the separate contact throughout
the attachment estimate proves the last assertion.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{The angular estimates needed at entry}

There is a useful way of formulating the remaining
hypothesis without comparing extensive quantities on
different electronic tori. For each of the two axes
choose an index midway in a largest gap between
exceptional indices. Let $o$ be the resulting cell.
Then $\dist(o,\mathcal S)\ge c B/n$ for large $B$,
and $\dist(i,\mathcal S)\le C\dist(o,\mathcal S)$
for every $i$. Use the same physical $M$ in the
following average, on zero-source, zero-connection
activities after restoring the white variables:
\begin{equation}\label{eq:originaverage}
 z^0(Y)=\frac{1}{8|Y|}\sum_{a\in Y}\sum_{R\in D_4}
                z_M\big(o+R(Y-a)\big),\qquad z^1=z_M-z^0 .
\end{equation}
All angular arguments and internal labels are
carried by the indicated map. Take a common label
space by assigning value zero to missing terms.
Only groupings preserving the physical supports
and with the indicated absolute rows are used.
The symmetries of $z^0$ are exact. Moreover the
majorant obtained by the same averaging satisfies
each invariant rooted row bound of $z_M$ with
constant one. Indeed for fixed $R$ and root $i$
an image $Z\ni o$ has exactly $|Z|$ preimages
with a distinguished $a$ and $i\in Y$: specify the
image of $i$ in $Z$ and solve for $a$. The factor
$1/|Z|$ cancels this multiplicity, even when the
unmarked shape has a nontrivial stabilizer.

For the comparison reserve the weight
\begin{equation}\label{eq:lineentry}
       W_Y=\biggl(1+\frac{\dist(Y,\mathcal S)}
                                  {1+\operatorname{\sysr{diam}}Y}\biggr)^\nu .
\end{equation}
This notation concerns the spatial cost only.
The angular exponential in \eqref{eq:angularcost}
is kept separately. We give sufficient conditions
in terms of the following local tests.
\begin{enumerate}
\item Use \eqref{eq:angjets}--\eqref{eq:tworow}
for the actual cells with reality and invariance
under conjugation separately at zero, at fixed
support and fixed compatibility tests after the
symmetry sums. Use the actual area of each cell in all
integrals. Take the unmarked bound
\eqref{eq:angularcost}--\eqref{eq:angularrow} as
well. Local coefficients on fixed sets around
$o$ must have the limits of Lemma~\ref{lem:localentry}
for the translated, equal-cell geometry. Only
unmarked coefficients need this comparison.
\item On sets with $\dist(Y,\mathcal S)>
C_0(1+\operatorname{\sysr{diam}}Y)$, require the unmarked
rows also for $W_Y z^1(Y)$ with the same angular
exponential and allowed smaller positive rates.
Here $C_0$ is fixed large enough for the image
sets in \eqref{eq:originaverage} to be well inside
ordinary regions. The classical small bound may
have an additional term tending to zero with $T$
on the fixed compact interval, and the electronic
powers of $T$ may be reduced by fixed factors.
\item The reference in \eqref{eq:angjets} uses
the equal-cell expression \eqref{eq:boxes} on
$\Omega_0$ plus the same transported chords on
paths inside $\Omega_0$ with extra coefficients
$\Delta t_\gamma$ aggregated on the same shortest
elbows as in \eqref{eq:boxes}. For some $c>0$ assume
\begin{equation}\label{eq:linekin}
 |\Delta t_\gamma|\le \epsilon_{\mathrm{g}}
   \exp[-c(|\gamma|+\dist(\gamma,\mathcal S))],
        \qquad \epsilon_{\mathrm{g}}=o_{U\downarrow0}(1).
\end{equation}
Take the cell transport paths on a flat connection
with the correct periods, and use the exact scalar
curvature and contact estimates as above.
\end{enumerate}

\begin{corollary}\label{cor:lineangular}
These three tests imply the hypotheses of
Proposition~\ref{prop:lineflow} with the stated
allowances on the small entries.
\end{corollary}
\begin{proof}
\emph{The bare increments.}
On the complement of the second test
$W_Y\le(1+C_0)^\nu$. Use the two absolute rows
there, by \eqref{eq:originaverage}. Thus the
weighted difference estimate holds on all sets.
In particular no fourth moment of the long
links is required for this step.

On each path with an extra chord expand the
exponential of
\[
        y_\gamma=-2u\Delta t_\gamma
                         (1-\cos l_\gamma(w))
\]
as one plus a tagged term. With $j=|\gamma|$
we have $|y_\gamma|\le j|\Delta t_\gamma| X_\gamma$
in the notation of Proposition~\ref{prop:entrydebt}.
Assign an extra share $q_j=c'\delta(1+j)^{-6}$
of $X_\gamma$, reducing the other fixed shares
if necessary. The incidence sum is bounded
by the count in Lemma~\ref{lem:fixedslope}.
For small $\epsilon_{\mathrm{g}}$ the cost of the
tagged term after the share is at most
$2j|\Delta t_\gamma|/(\e q_j)$. Its row with
\eqref{eq:lineentry} is $O_\delta(\epsilon_{\mathrm{g}})$
with spare path decay. This holds for unbounded
angles on the lift. The domain test on the whole
path is unchanged. For explicit period estimates
the first two derivatives of the exponent cost at
most $C u|\Delta t_\gamma|(j/B)^i$, $i=1,2$,
at fixed original angles, summable with the same
size reserves. The condition $n\mid M$ is absent
from this estimate.

\paragraph{Choice of connection.}

Choose the electronic centre coordinate $c_i=b_i+c_*$
with a fixed site offset in each nominal interval.
On every horizontal bond of the interval
$[c_i,c_{i+1})$ use the unit-twist potential
\[
                 A'_b=\frac{1}{B(c_{i+1}-c_i)}
\]
independent of the row and zero on vertical bonds.
It has unit horizontal period, differs from
$e_1/M$ by a periodic gradient and satisfies
$\|A'\|_\infty\le 2/M$. Thus the full trace is
unchanged and the cell connection is exactly
$\Phi=\phi e_1/B$. On every short group choose
the remote strip as in Corollary~\ref{cor:strip}.
There are still at least $cM$ eligible electronic
columns. The primitive of $A'-C_J$ takes the
values $i_1/B$ up to a common constant at the
lifted centres of the group. Both bond factors
in the second derivative comparison have the
same $O(M^{-1})$ bound as before. This proves
\eqref{eq:strip} with this primitive and gives
\eqref{eq:dressone} with no error from the widths.

\paragraph{First assignment.}

In a short unmarked group separate the full
difference in \eqref{eq:splitperiod} using the
actual activities. In the first product on its
right use $z_M=z^0+z^1$ at the rotated arguments,
tagging the second term of this sum. Keep all
explicit corrections, long groups and physical
insertions under the original respective estimates.
This order requires no connection derivative of
the averaged comparison activity. At zero twist
one can expand the same unlabelled short factors
in the physical calculation. The tag-free terms
have all the symmetries needed at the scalar
extraction, and retain the same small trial
disk because this averaging precedes the
appearance of $\mu_{\mathrm{w}}$.

For a delayed output of the first grouping set
$d'=D(P)$, and for an ordinary output take
$d'=\ell_1$. Each tagged input with support $Y$
has every site within $C\ell_1$ of a selected
centre of the output. Thus if $X$ denotes the
union of output centres,
\[
 W(X,d')\le C W_Y
        \biggl(1+\frac{1+\operatorname{\sysr{diam}}Y}{d'}\biggr)^\nu .
\]
For a delayed output the last factor is bounded
because the diameter was taken over the selected
squares. For an ordinary output with $b$ centres
its proximity graph gives
$\operatorname{\sysr{diam}}Y\le C(1+s)b\ell_1$.
Hence it costs only a polynomial in $b$, covered
by the spare size exponent. It suffices to use
this comparison once on a tagged product, and
the other weights are at least one. The tree
proof of Proposition~\ref{prop:allBstep} now
gives the first rows with the additional weights
and $\epsilon_{\mathrm{g}}$ in the small entries.
For a fixed finite set every term of
\eqref{eq:originaverage} is eventually inside
a regular patch about $o$, so the common limit
is the one in the first test by its symmetries.
This proves the assertion.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Kinetic energy on the physical rectangles}

Use the fine torus of side $M$ with spacing $h=1/n$
in cell units and the original $b_{\mathrm{cell}}=nq_G$.
The mesh area per site is $h^2$. No electronic
field is resampled. In each rectangle $C_i$ of the
subdivision use the same normalized averaging profile
on its nominal $n$ by $n$ sites as in Section~\ref{loc:9.4},
with the smooth interior corridor, extending by zero
to extra sites. Use the same nominal bump for $\Phi_c$.
The precision at each momentum is exactly
$P_0=M_0 I+c_\nabla B_\alpha$ from Section~\ref{loc:9.4}, since
this is a multiplier identity with the original
$q_G$ and the momentum of the actual torus.

Write $\omega_i=h^2\#C_i$, so
$1\le\omega_i\le(1+h)^2$. Formula \eqref{eq:massfree}
is unchanged with these actual operators and
$N=B^2$ polar coordinates: its proof uses only
$Q\Phi_c=I$ and positivity on the constrained
space. In \eqref{eq:fullvac}, \eqref{eq:markedvac}
and $\mathcal I_\sigma$
the two exponents involving $c_{\mathrm{vac}}$ now read
\[
 b_{\mathrm{cell}}^2 c_{\mathrm{vac}}\sum_i\omega_i
        =q_G^2 M^2 c_{\mathrm{vac}},\qquad
 -b_{\mathrm{cell}}^2 c_{\mathrm{vac}}\sum_{i\in\mathcal B}\omega_i .
\]
This follows by integrating the pointwise polynomial
identity of Section~\ref{loc:9.2}. In all other local potential
and kinetic contributions use the actual rectangles
and count each interface square with its original
allocation. In particular neither the number of polar
Jacobians nor the dimension of $P_x$ is $(M/n)^2$.
The radial inverse is still $QD_{\mathrm{rad}}^{-1}Q^*/2$
for the covariance, with the original real-component
convention. Both the bulk choice of temperature and
the true residual equation for $u_M$ precede this
subdivision.

\begin{lemma}\label{lem:rectkin}
With these choices Lemma~\ref{lem:localGaussian}
holds uniformly on the rectangles. Let
$K_\alpha^{\mathrm{a}}$ be the kinetic minimum for the
actual mesh, and $K_\alpha^{\mathrm{e}}$ that on $B^2$
equal cells of $n$ by $n$ sites with the same $h$
and $\alpha$. For a reduced $c>0$,
\begin{equation}\label{eq:kline}
 |(K_\alpha^{\mathrm{a}}-K_\alpha^{\mathrm{e}})_{ij}|
    \le C_\rho h\,
       \exp[-c(\dist(i,j)+\dist(i,\mathcal S))] .
\end{equation}
The kinetic test \eqref{eq:linekin} follows with
$\epsilon_{\mathrm{g}}=C_\rho h$. In the local
box comparison in Proposition~\ref{prop:outer}
one can keep the equal-cell boxes with an additional
relative loss $C_\rho h$.
\end{lemma}
\begin{proof}
\emph{Locality.}
The free Poincar\'e inequality on the rectangles
has a uniform constant since each side lies
between one and $1+h$ in the scaled units. The
norms of the profile and bump in the proof of
Lemma~\ref{lem:localGaussian} are unchanged.
The centre distances in cell steps are comparable
to physical distances in these units up to an
additive constant. In the conjugation argument
one smooths the distance on the actual fine torus
with physical side $Mh$ at unit scale. On each
rectangle the first two differences and relative
oscillation of the exponential weight satisfy the
same bounds as there. This gives the constrained
gap, exponential columns in the energy norm and
the radial estimates. The same proof with free
gradient and $\alpha=0$ works in a union forming
a rectangular box of cells.

\paragraph{A comparison map preserving the averages.}

Simply duplicating a site at the end of an interval
can cost order $\alpha/h$ per unit length in the
regulated energy: a field with unit slope has
second difference of size $1/h$ at the duplication.
Instead take a smooth $\tau$ with values in $[0,1]$,
zero up to the right corridor of the nominal
interval and one near and beyond its right end.
Use a transition strictly inside the part where
the averaging profile is zero, with margins fixed
by $\rho$. Extend $\tau$ constantly past each
endpoint and take $h$ so small at fixed $\rho$
that $\tau(0)=\tau(h)=0$ and
$\tau(1-2h)=\tau(1-h)=\tau(1)=1$.
For a source length $s_i$ and a target
length $t_i$, each $n$ or $n+1$, put
$\delta_i=t_i-s_i$, $\tau_k=\tau(kh)$ and in
local indices $0\le k<t_i$ use
\[
 (T v)_{i,k}=(1-\tau_k)v_{i,k}+
                              \tau_k v_{i,k-\delta_i}.
\]
An index outside the source interval occurs only
with zero coefficient and is omitted. Use the
tensor product on both axes. Denote the reverse
map obtained by exchanging source and target by $R$.
Thus $Q_t T=Q_s$ and $Q_s R=Q_t$. The row sums
are one and the one-dimensional column sums at $j$
are $1-\tau_j+\tau_{j+\delta_i}=1+O_\rho(h)$.
Jensen gives $\|T\|,\|R\|\le1+C_\rho h$. Moreover
$T-R^*$ has only the differences of shifted
coefficients $\tau_k-\tau_{k-\delta_i}$ in one
dimension. Thus its norm is $O_\rho(h)$, with
nonzero blocks only in the changed cells, also
after taking the tensor product. These statements
use the same mesh weights on both sides.

For $D=\nabla_h$ or $\sqrt\alpha\,\lambda_h$ set
$[D,T]=D_t T-T D_s$ using the componentwise map
on gradients. Within the transition write
$\Delta v_k=v_{k-\delta_i}-v_k$. In the forward
difference the extra term is
$(\partial_h^+\tau)_k\Delta v_{k+1}$. In the
centred difference $\partial_h^-\partial_h^+$
(the negative of the corresponding part of
$\lambda_h$) the extra terms are
\[
  (\partial_h^-\partial_h^+\tau)_k\Delta v_k
   +(\partial_h^+\tau)_k\partial_h^+\Delta v_k
   +(\partial_h^-\tau)_k\partial_h^-\Delta v_k .
\]
Across cell boundaries the shifted last sites
and unshifted first sites match the original
stencils exactly. Thus the first commutator
costs $C_\rho h$ times the local gradient norm.
The second costs $C_\rho h\sqrt\alpha$ times the
gradient and pure second difference norms. Indeed
$\Delta$ is zero or a signed first difference
times $h$. The factors along the other axis
are bounded local averages. On a fixed enlargement
of each changed cell the second bound is at most
$C_\rho h$ times the local $\|\cdot\|_\alpha$
norm. To see it insert a smooth cutoff equal to
one on the stencils, bound each second difference
of the product in $L^2$ by its Laplacian by Fourier
transformation, and use the product rule and
$\alpha\le1$. The estimates vanish outside a fixed
enlargement of $\mathcal S$ and hold also for $R$.

For a free box and the first differences alone
the same argument applies to the internal edges.
At the open ends the last nonexistent forward
edge may be given value zero, since there the
map matches endpoints exactly. Thus
$\|\nabla_t Tv\|_2\le(1+C_\rho h)\|\nabla_s v\|_2$.
On a torus summing the second difference estimate
globally also gives a relative comparison of
$B_\alpha$ with factor $1+C_\rho h$, since
$\|\nabla_h^2 v\|_2=\|\lambda_h v\|_2$ there.
The maps are trial maps for minima only.

\paragraph{The localized difference of the minima.}

Take source equal and target actual, and put
$v=E_s e_i$, $w=E_t e_j$ for their regulated
minimizing columns. Write $B_s,B_t$ for the
two kinetic bilinear forms. Orthogonality to
zero-average variations gives exactly
\[
 (K_\alpha^{\mathrm{a}}-K_\alpha^{\mathrm{e}})_{ji}
                     = B_t(w,Tv)-B_s(Rw,v).
\]
For each of the two operators $D$ the corresponding
difference is
\[
 \pairing{D_t w,(T-R^*)D_s v}
       +\pairing{D_t w,[D,T]v}-\pairing{[D,R]w,D_s v}.
\]
The bounds just proved and the exponential local
energies of the columns bound its modulus by
\[
   C_\rho h\sum_{a\in\mathcal S^+}
             \exp[-c(\dist(i,a)+\dist(j,a))],
\]
where $\mathcal S^+$ is a fixed enlargement.
Reserve one third of the exponent for the
separation of $i,j$, another for
$d_i=\dist(i,\mathcal S)$ and sum the remainder.
This gives \eqref{eq:kline} uniformly in $\alpha$.

Both matrices annihilate constants. Split
$-c_\nabla(K_\alpha^{\mathrm{a}}-K_\alpha^{\mathrm{e}})_{ij}$
for each unordered pair among the same shortest
elbows as in Lemma~\ref{lem:boxes}. Their lengths
are at most twice the maximum distance and
$\dist(\gamma,\mathcal S)\le d_i$. This gives
\eqref{eq:linekin}, including its sign. The full
sum is the actual minimum. Restrict the paths
to $\Omega_0$ when making the subtraction. The
extra coefficients fit the $C/r$ residual row
in Lemma~\ref{lem:boxes} for fixed $r$ and then
small $U$.

\paragraph{Winding paths on the actual mesh.}

Repeat the rectangular pattern every $B$ cells on the
plane. Estimate \eqref{eq:kline} holds there with
ordinary lattice distances and the periodic set of
changed cells. Indeed the same coercivity and truncated
exponential weights give the localized columns on
the cover. The bilinear comparison just proved uses
only those columns and local commutators. Its sum
over the infinite enlarged set converges by the
same exponential majorant. Thus for the plane
coefficients of \eqref{eq:windchord},
\[
 |J_x^{\mathrm{a}}(z)-J_x^{\mathrm{e}}(z)|\le
 C_\rho h\exp[-c(|z|_1+\dist(x,\mathcal S))].
\]
The character argument of \eqref{eq:windchord}
only uses translations by full periods. In the
derivative bound \eqref{eq:windrow} each path now
has length at most $(n+1)|z|_1$ and the same cell
footprint. Hence that estimate persists at reduced
$\sigma$, since $C_\rho h\le C/r$ for the chosen
parameters.

There is a sharper comparison at equal cell
transport. Use $\phi A'$ on the actual mesh as in
Corollary~\ref{cor:lineangular}, and $\phi e_1/(nB)$
on the equal mesh. At the same cell directions both
the lifted phases and the shortest phases then agree
between meshes, path by path. Thus for $j\ge0$,
\begin{equation}\label{eq:windmesh}
 \sup_{\phi,n_i}
  |\partial_\phi^j(\Delta^{\mathrm{a}}-\Delta^{\mathrm{e}})|
 \le C_\rho h|\mathcal S|\,j!(\sigma B)^{-j}\e^{-cB}.
\end{equation}
Indeed use the coefficient difference above, with
phase slope at most $|z|_1/B$ on either path. Sum
the exponential series as in \eqref{eq:windrow} and
use $\sum_x\e^{-c\dist(x,\mathcal S)}\le C|\mathcal S|$
on one period. Here $|\mathcal S|=2r_0B-r_0^2$.
This comparison concerns the full kinetic discrepancy
at fixed directions. In \eqref{eq:transportallocation}
it cancels on each mesh separately.

\paragraph{The local lower comparison.}

With one-dimensional normalized profile $\eta_s$
on the nominal sites, the horizontal derivative
weights for the edge of cells $i,i+1$ are
\[
     w_i(x)=h\sum_s\eta_s
          \one_{[b_i+s,b_{i+1}+s)}(x),\qquad
     \sum_i w_i(x)=1,\qquad
     h\sum_x w_i(x)=h(b_{i+1}-b_i)\le1+h .
\]
The translated intervals partition the fine edges
for every $s$. Telescoping the two averages and
applying weighted Cauchy--Schwarz gives precisely
the extra factor $1+h$ in the tent estimate,
also in the other coordinate. The transverse
density is unchanged. For a free box $Q$ the
two trial maps for the first differences give
\[
      |K^{Q,{\mathrm{a}}}(z)-K^{Q,{\mathrm{e}}}(z)|
             \le C_\rho h K^{Q,{\mathrm{e}}}(z).
\]
Thus one may test the actual boxes and then
replace them by equal boxes in the weighted
lower estimate. Indeed $r^{-2}\sum_Q\chi_Q K^{Q,{\mathrm{e}}}$
is itself a nonnegative part of that comparison,
whose remaining bond coefficients are nonnegative.
The extra relative cost is $C_\rho h$, including
the tent loss. This
proves the lemma.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Comparison of the restricted Gaussian laws}

Consider $Y$ in the second test above, put
$D=\dist(Y,\mathcal S)$ and fix $a\in Y$ and
$R\in D_4$ in \eqref{eq:originaverage}. Identify
the two fine tori by the fine lattice isometry
sending the nominal sites of $a$ to those of $o$
with linear part $R$. Pull the latter geometry
back to the former. The identifications preserve
the microscopic mesh and the period, also for
even $n$ since twice the coordinates of the
nominal centre have the same parity. The two
placements then agree on all cells through
$cD$ about $Y$, for a fixed sufficiently small
$c>0$ and sufficiently large $C_0$ in the test.
In fact no exceptional row or column occurs in
either such neighbourhood. Globally, corresponding
nominal coordinates in the two placements differ
by at most a fixed number of fine sites in each
coordinate. For the unreflected coordinate this
uses
\[
  b_{j+k}-b_j=nk+kr_0/B+\epsilon_{j,k},
                \qquad |\epsilon_{j,k}|<1 .
\]
The same bound for negative increments applies
after reflection about nominal centres. The formula
uses lifted coordinates and hence works at a seam.

Use the smooth corridor profile of Section~\ref{loc:9.4}
obtained by sampling a fixed smooth function
supported in the interior, normalized in the mesh
measure. Denote the two restrictions by $Q^{(0)}$
and $Q^{(1)}$, indexed on the common cell lattice.
The interpolation
\[
 Q(t)=(1-t)Q^{(0)}+tQ^{(1)},\qquad 0\le t\le1
\]
still has disjoint supports inside the first
rectangles for large $n$. The rows have integral
one. Their derivatives cost $C h$ in mesh $L^2$
by the mean value bound for the sampled profiles.
In this subsection a dot means differentiation
in $t$ only. The rows of $\dot Q$ vanish on the
common neighbourhood of $Y$. No interpolation of
the microscopic measure or of the discrete
classification of its sites has been made.

\begin{lemma}\label{lem:linegauss}
Let $G,E,K_{\mathrm{c}}$ be the constrained inverse,
minimizing extension and minimum for $B_\alpha$
or for $D_{\mathrm{rad}}$ at $Q(t)$, respectively.
The arguments of $G$ are fine sources, those
of $E$ and $K_{\mathrm{c}}$ are cell data. If $i\in Y$,
the derivatives of their blocks from a cell $j$
to $i$ satisfy
\begin{equation}\label{eq:linecols}
 \|\dot G_{ij}\|_{2\to i,+}
       +\|\dot E_{ij}\|_{i,+}
       +|(\dot K_{\mathrm{c}})_{ij}|
      \le C h\,\e^{-c(D+\dist(i,j))} .
\end{equation}
For $G$ the output norm uses the fixed enlarged
stencil of Lemma~\ref{lem:boundedcentre}. The subscript $ij$ on $E$
denotes the column at $j$ read on this stencil.
Let $V_U(t)$ be the real covariance of the
conditional fluctuation on $U\subset Y$ in the
original physical coordinates, with its fixed
null directions removed. Uniformly for $U,V\subset Y$,
\begin{equation}\label{eq:linetrace}
 \bigl\| V_U(t)^{-1/2}\dot V_{UV}(t)
                            V_V(t)^{-1/2}\bigr\|_1
                 \le C h\,\e^{-cD},
\end{equation}
where $\|\cdot\|_1$ is the trace norm and $V_{UV}$
is their cross covariance. The covariance of the
radial variables $x$ on $Y$ is independent of $t$.
\end{lemma}
\begin{proof}
\emph{The differentiated constraint.}
The arguments of Lemmas~\ref{lem:rectkin} and
\ref{lem:boundedcentre} apply uniformly in $t$,
using the first rectangles and bumps with
normalization at $Q(t)$. In the Fourier supremum
bound the side in cell units is now $M h$ with
measure $(Mh)^{-2}$ per mode. The same dyadic
sum is bounded uniformly. For $D_{\mathrm{rad}}$ divide
the equation by $c_\nabla$ and move the mass term
to the source $g$ in the proof of \eqref{eq:shiftlap}. The
local energy estimates for the constrained
solution already control it. Thus each column of
$G,E$ obeys the corresponding undifferentiated
bound in the strong norm, with exponential
decay in the source distance. The same estimates
hold for each adjoint when tested on local
$L^2$ sources.

Writing $B_0$ temporarily for the fixed fine
operator, the Euler equations give
\[
 Q E=I,\quad QG=0,\quad
 B_0 E=Q^* K_{\mathrm{c}},\qquad B_0 G=I-Q^*E^* .
\]
For the last equality test first on $\ker Q$,
then on the range of $E$. The finite-dimensional
saddle system is nonsingular by the constrained
gap and the right inverse of $Q$. Differentiate
and solve to obtain
\begin{align}
  \dot G&=-E\dot QG-G\dot Q^*E^*,\nonumber\\
  \dot E&=-E\dot QE+G\dot Q^*K_{\mathrm{c}},\qquad
  \dot K_{\mathrm{c}}=-K_{\mathrm{c}}\dot QE-E^*\dot Q^*K_{\mathrm{c}}.
                                                    \label{eq:lineres}
\end{align}
For example the mean of $\dot E$ is $-\dot QE$
and its constrained part solves the equation
with source $\dot Q^*K_{\mathrm{c}}$. Every term on
the right of \eqref{eq:lineres} passes through
a cell $p$ outside the common neighbourhood.
The two column bounds and $\|\dot Q_p\|_2\le Ch$
give $Ch\exp[-c(\dist(i,p)+\dist(p,j))]$ there.
Reserving a fraction of both distances and summing
over $p$ proves \eqref{eq:linecols}.

\paragraph{The norm of a restricted column.}

Suppress the common covariance factor. On one
real component the conditional covariance is
$G$ for $B_0=B_\alpha$ in this convention.
For any vector $v$ with zero averages on $U$,
the norm of its restriction after whitening on
$U$ is at most
\[
    C\Bigl\|(v,\nabla_hv,\sqrt\alpha\lambda_h v)
                                          _{U^+}\Bigr\|_2 .
\]
Indeed this norm is the minimum energy norm of
a global constrained extension. This follows by
factoring the restriction map through the square
root of the full covariance and taking the least
norm preimage. Use the trial extension $P_c\chi v$
with the cutoff of Proposition~\ref{prop:whiten}.
It agrees on $U$, since the constraint there
depends only on values within that cell. The
product rule and bump estimates give the bound.

One summand in $\dot G$ at $p$ is the outer
product of $E e_p$ and $G\dot Q_p^*$, up to sign,
and the other is its transpose. Both columns
have zero averages on $U$ and $V$. Their norms
after restriction and whitening are at most
$C\exp[-c\dist(p,Y)]$ and
$Ch\exp[-c\dist(p,Y)]$, respectively, by the
preceding bound and the weighted energy estimates.
The trace norm of a rank-one operator is the
product of the two vector norms. Summing these
products gives at most $C h |Y|\e^{-c'D}$.
Since $|Y|\le C(1+D)^2$, a rate reduction proves
\eqref{eq:linetrace}. This argument also applies
to a product of the two real components. The
radial covariance is the restriction of
$Q(t) D_{\mathrm{rad}}^{-1}Q(t)^*/2$. Both endpoint
rows are fixed, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:linedensity}
In the Gaussian expansions on the common set,
use a fixed subdivision into proximity components,
with the same component variables $z_{ij}$ as
in \eqref{eq:crossradius}. In coordinates whitened
separately in the initial component marginals,
the covariance difference of the two placements,
including these factors on its off-diagonal
blocks, has trace norm at most $C h\e^{-cD}$
at a sufficiently small fixed exponential rate
in the radii of $z_{ij}$. This includes the
diagonal changes of the marginals. The covariance
in this density can be interpolated affinely
between the two endpoints on a complex disk
$|w|\le \sqrt n\,\e^{c'D}$, with sufficiently
small $c'>0$, within the Gaussian margins of
Section~\ref{loc:10.3}. This conclusion concerns the density,
with no assertion of holomorphy of the integrand.
\end{corollary}
\begin{proof}
Apply \eqref{eq:linetrace} with $U=V$ to the log
of the variance of a fixed nonzero test on the
nondegenerate space. Its derivative has modulus
at most $C h\e^{-cD}$. Integration gives uniform
equivalence of the whitening norms throughout
the segment. Thus the same trace bound applies
with the fixed endpoint maps. Multiply each
off-diagonal block by its allowed $z_{ij}$.
There are at most $|Y|^2$ ordered pairs and the
largest factor is at most
$\exp(c_0\operatorname{\sysr{diam}}Y)$. Decrease $c_0$
and sum the trace norms before integrating in
$t$. After a rate reduction this proves the
first assertion.

The change on the complex disk now costs at most
$C n^{-1/2}\e^{-c''D}$ in trace norm. Its operator
and Hilbert--Schmidt norms are no larger. In the
formula for $V=D_0+J_0D_0^{-1}J_0$ of Section~\ref{loc:10.3}
the same operator estimate follows by the
resolvent identity, since $D_0$ is bounded below.
The logarithm of the density prefactor also
changes by $O(n^{-1/2}\e^{-c''D})$. Indeed write
it as $\tfrac12\log(\det V)-\tfrac12\log\bigl(|\det(D_0+\ii J_0)|\bigr)$.
Along the segment of covariances the inverses
are bounded and the resolvent identity bounds
the trace norm of the change of $V$ by the same
order. Integrate the trace of inverse times
derivative for each determinant. For the
exterior and the fixed core coordinates in
Lemma~\ref{lem:common} the restriction maps
from the initial product marginals have bounded
norm by the coisometry and bipartition argument
there. When there is a core, the set includes
its mandatory collar through $.45R_0$. Thus
$D\ge c R_0$ on the sets considered here, and
the added operator error fits the exponentially
small core allowance after reducing its rate.
In the absence of a core the small exterior
margin suffices. The aligned radial covariance
has no variation. These are precisely the
density bounds used in the two Gaussian
expansions. No dimension bound on a full cell
has entered the variation estimate.
\end{proof}

\paragraph{The distinction between the density and the activity.}

The second test before Corollary~\ref{cor:lineangular}
requires the comparison also on the integrand.
For example let $x,\xi$ be independent standard
real Gaussians. For any real $a\ne0$ the function
$\exp[-(\xi+(1+\ii a)x)^4]$ has infinite absolute
integral. In the strip
$|\xi+(1-a)x|\le1$ the real part of its fourth
power in the exponent before negation is
$-4a^4 x^4+O_a(1+|x|^3)$. This defeats the
Gaussian density. Thus applying holomorphic
continuation to an unrestricted real radial
translation would not justify the comparison.

One can quantify what remains for the localized
terms. Fix a root $i$, put $d_i=\dist(i,\mathcal S)$,
and consider only $Y\ni i$ in the second test.
Then $D\le d_i\le(1+1/C_0)D$. For fixed $R$
and offset $a-i$ in \eqref{eq:originaverage} the
two placements are common to this whole family.
There are at most $C(1+d_i)^2$ possible offsets.
Suppose the differences of a class of coefficients
are obtained by subtracting values at zero and
one of functions $f_Y(w)$ analytic on a neighbourhood
of $|w|\le R_i$, $R_i>1$, for these fixed placements.
Let $|f_Y|_{\mathrm{ang}}$ denote the supremum after
removing the exponential of \eqref{eq:angularcost}
and let $p_Y$ be the remaining weights of the
corresponding row in \eqref{eq:angularrow}.
Cauchy's formula, with the two kernels subtracted
before taking moduli, gives
\[
 \sum_Y p_Y |f_Y(1)-f_Y(0)|_{\mathrm{ang}}
 \le \frac{1}{R_i-1}\int_0^{2\pi}
          \sum_Y p_Y |f_Y(R_i\e^{\ii t})|_{\mathrm{ang}}
                                      \frac{\dd t}{2\pi}.
\]
It suffices to control the row at each common
point of the circle. For $R_i=\sqrt n\,\exp(b d_i)$
with $b>0$ small, the offset count and the weight
$W_Y\le(1+d_i)^\nu$ are absorbed by the exponential
in this estimate. In particular a bound independent
of the mesh at fixed $m$ gives a gain $O_m(n^{-1/2})$.
For a row with an electronic factor a real difference
estimate $T^{-C}\exp(-b d_i)$ at fixed placements
also suffices if its undifferentiated row already
costs $T^{\kappa'}$ with the same weights. Indeed
the lesser of the two bounds is at most
$C T^{\kappa'-(C+\kappa')\delta}\exp(-b\delta d_i)$
for $0<\delta<\kappa'/(2(C+\kappa'))$.
These reductions keep the third diameter moment.
They leave to be checked the uniform activity
bounds on the rectangular cells and the variation
of the actual localized integrands, including
the large-field restrictions and the subtraction
of the aligned terms.

\needspace{7\baselineskip}
\subsubsection{The angular integral on a rectangular partition}

\begin{proposition}\label{prop:rectentry}
Use the profiles and the electronic estimates of
Theorem~\ref{thm:staticlaw} and Section~\ref{loc:7.2} on the actual rectangles
for all sufficiently large $M$. Use the
fixed ranges preceding Lemma~\ref{lem:localentry} and
the choices following \eqref{eq:periodrow}.
The first and third tests
before Corollary~\ref{cor:lineangular} hold. In particular
the contact has the same physical normalization. The
absolute row for a difference of two placements with
the additional weight \eqref{eq:lineentry} is a separate
assertion.
\end{proposition}
\begin{proof}
\emph{The fine estimates.}
Theorem~\ref{thm:staticlaw} and Section~\ref{loc:7.2} apply directly since
$n+1\le 2n$. This gives the same restored denominator
and contact, including the zero extension on inactive
holes and the weight in \eqref{eq:markedstar} before
degree reduction. For the gain $K_f^{-a}$ keep the
fine displacement multiplied by $h$ as in Section~\ref{loc:10.6}.
A row integrated over the distinguished cell uses its
actual area. In the short tuple estimate the strip of
width $l\ge h$ along the sides in a fixed stencil has
area at most $Cl$, by counting strips in the two directions.
The leakage bounds already use the actual perimeter.
The normalized $L^q$ threshold uses $h^2/\omega_i$ per
site. Its comparison with the maximum and all its
differential bounds follow with the old constants enlarged
by fixed factors, since $(4n^2)^{1/q}$ is bounded.

Use the cutoff of Lemma~\ref{lem:hole} in the physical
mesh, now in units of $n$ sites. In \eqref{eq:lip}
the mass still costs exactly
one copy of $M_a$, and $Q_i\delta\xi=0$ still permits
subtraction of the value at the chosen centre in the
cross term. This preserves $1+C_m/R_0$ in that estimate
and the distance margin in Proposition~\ref{prop:onecore}.

In the Fourier sums for the constrained supremum, the
gradient trace of Lemma~\ref{lem:tilt} and the smoothing
comparison of Lemma~\ref{lem:localwick} use $(Mh)^{-2}$
per mode and spacing $2\pi/(Mh)$. A disk of radius $R\ge1$
has normalized count at most $C R^2$. The summable
bounds on the gradients of the multipliers in the
grid comparison are unchanged. The integrated gradient
trace is multiplied by the area of its domain. In a
single cell this costs $\omega_i\le4$. The mean correction
to the smoothing remains $Q_i S_r\xi$, since $Q_i\one=1$.
Thus all estimates for the integrated Wick powers use the
same plane variance. The gap, bumps and localized columns
of Lemma~\ref{lem:rectkin} give the two cutoff estimates
in Proposition~\ref{prop:whiten} on the actual fine mesh.
In the localized trace bound one sums the squared local
column norms over the actual target area. The annular
counts in cell distance are unchanged. The radial precision
has the bounds following \eqref{eq:massfree}, since Jensen
uses the normalized profile and the trial bumps have the
same support. Thus the proof of Lemma~\ref{lem:radialreturn}
also gives the same relative gap and trace per used centre.

\paragraph{Exact compensation.}

Keep the actual $E_\alpha,k_j,P_j$ in the stationary
equation and all Taylor subtractions. The constant
extension is still one. Differentiating at one gives
the massive extension on the real axis and the kinetic
extension on the imaginary axis, by $DN(1)$ as in
Section~\ref{loc:11.5}. The densities are stationary separately
at that point, including on an interface. The radial
quadratic returned there is exactly $k_j/2$ in normalized
displacements, and the sum of the angular Hessian
subtractions is the actual kinetic minimum. Hence the
unordered coefficient identity in the proof of
Proposition~\ref{prop:outer} uses $t_\gamma+\Delta t_\gamma$
in \eqref{eq:boxes}. Only the lower bound on the weighted
boxes and the tents requires the relative error $C_\rho h$
of Lemma~\ref{lem:rectkin}. The weighted residual path row
costs $C/r+C_\rho h$ by \eqref{eq:kline}. The same
telescoping along each path and the same count of pairs
through a bond therefore add at most $C_\rho h$ to the
loss on the good squares. Choose $T$ small after fixing
the corridor and the angular allowance. Neither comparison
produces a constant proportional to the length of the
exceptional lines. The exact factors in \eqref{eq:fullvac}
and \eqref{eq:markedvac} use the area correction above,
the actual determinants and the actual aligned logarithm.

\paragraph{Roots, derivatives and symmetry.}

In the proof of Proposition~\ref{prop:ordinarylog} a
decorated contribution anchored at $j$ and containing
$i$ has total length with multiplicity at least
$\dist(i,j)$. Reserve a fraction of its length exponential
and sum over $j$ with $\exp(-c\dist(i,j))$. This gives
the rooted estimate without translating any coefficient.
The same reasoning applies to decorations of an insertion
and to roots on covariance paths. For a nonlocal
electronic incidence one uses its original anchored
moment on the incident cells, moving the root by this
argument only on the local paths. The two integrations
and the covering sums of Proposition~\ref{prop:unmarked}
therefore give \eqref{eq:angularcost}--\eqref{eq:angularrow},
with the same order of the parameter choices.

Choose internal paths of length at most $C n$. Each
derivative of the framed Laplacian still has fixed
stencil range and is supported at cell distance $O(1)$
from its distinguished bond. In the proof of
Lemma~\ref{lem:constrainedmarks} the upper precision
bound at this mesh and the lower covariance bound on
each occupied restriction are independent of its shape.
The real dimension in that argument is at most
$8n^2$ per cell. Thus the same two insertions in the
normalized density and the same polynomial absorption
work on both new types of sides. For a transported tuple,
the number of possible differentiated occurrences is
bounded by $C n(1+k)(1+\operatorname{\sysr{diam}})$ with $k$
slots. This uses the same fifth moment at order two.
All position sums at a star use at most $C n^2(1+l)^2$
candidate sites in a disk of radius $l$. These checks
give \eqref{eq:tworow} by the distinguished-factor
argument of Proposition~\ref{prop:angularmarks}. Its
identity \eqref{eq:angjets} uses \eqref{eq:varvac}
with the fixed $Q$ of the actual rectangles. Apply
\eqref{eq:transportallocation} with the full reference
including \eqref{eq:linekin}, since the added residual
also matches the zero-connection entries pair by pair.
For each such chord take the paths through the chosen
centres along its cell elbows, with ties on the cell
lattice even when only one lift is shortest in sites.
The straight paths in \eqref{eq:bondtests} have
length at most $n+1$ and still stay within the two
endpoint cells. Thus \eqref{eq:testrow} uses $n+1$
in place of $n$. In Corollary~\ref{cor:firstperiod}
a bond of the cell lattice now contributes
$1/B=(n+r_0/B)/M\le(n+1)/M$.
The conversion in the derivative norm uses $B/M\le1/n$.
The periodic rotations establishing \eqref{eq:groupcov}
act at the chosen centres. In particular the scalar
terms are separately invariant as in
Lemma~\ref{lem:alignedmarks}. Their third-moment rows
give $O_T(M^{-3})$ for their curvatures by
\eqref{eq:weightedcuts} in site units. The change to $A'$ above is a
periodic gradient. The coefficient $B_{\emptyset,12}$
is taken before any local averaging, with the same
two physical letters and no change of units.

At zero connection restore the white sums at the
actual exterior slots and fixed stars. The two
identities for $c_{\alpha\beta}(f_h)$ in Section~\ref{loc:14.4}
use inversion in the electronic trace to obtain a
conjugation identity at the \emph{same} physical
arguments. Pair the exchanged signs while keeping
their supports and tests. The remaining real maps,
thresholds and Gaussian contractions commute with
conjugation. This proves reality and evenness at
fixed tests. No spatial reflection of the rectangular
partition is needed here.

\needspace{7\baselineskip}
\subsubsection{The local comparison near the reference cell}

At fixed $n$ its distance to $\mathcal S$ tends to
infinity. Use a basis of the constrained space in each
of the four possible rectangles, with the same basis
in every nominal square. The compressed kinetic matrix
has fixed range and a common compact positive spectral
interval at this mesh. Any fixed polynomial of it
restricted to a fixed patch about $o$ eventually sees
only nominal squares. Uniform polynomial approximation
of its inverse thus gives the same limit as on the
equal mesh. The massive inverse works directly on
fine sites, then with $Q,Q^*$ on the patch. This also
gives the extensions and the radial columns by the
formula with bumps in Lemma~\ref{lem:localGaussian}, applied to the
corresponding precision. The restored electronic
coefficients have the comparison of
Lemma~\ref{lem:localentry} on this patch by translation
on the physical torus before subdivision. In passing
to a fixed window one uses the two absolute rows just
proved, with the same amplitude margins as in that
lemma. Each additional chord on the patch tends to
zero by \eqref{eq:kline}. This proves the claimed
local convergence and completes the two tests.
\end{proof}

\paragraph{Comparison after the local subtractions.}

Use the same fine isometry as in Lemma~\ref{lem:linegauss}.
We give details of the choice of common labels. In
particular, assigning a shortest path by a fixed
lexicographic order in a fundamental domain could
move its support under a reflection or a translation
across a seam.

At finite catalogue size implement the orders of
Section~\ref{loc:11.6} by independent continuous uniform priorities
on the possible edges, witness pairs and tied choices,
using separate lists at different operations. Restrict
an order to the candidates of the group being formed.
For example in a connected coefficient of the exclusion
expansion order all possible internal edges of its
original list, and choose a witnessing pair on each
selected edge by the least priority among its witnesses.
Conditional on the priorities these are the fixed
orders in the proof there. A disjoint component changes
no internal candidate and the unselected edges between
components have factor one. The priorities used by two
disjoint final components have disjoint indices, since
each index retains its incident objects or sites.
Thus averaging preserves the product formula. Equivalently
one sums the internal choices with their probabilities.
All the absolute estimates were uniform in those choices.
Transport the priorities with the sites, using the
same priorities on exchanging signs. This gives
equivariant labels with total choice weight one.
The actual chord weights remain the prescribed averages.
Take the cutoffs used for the real translations by
symmetric smoothing of the indicated neighbourhoods
inside their buffers. On the common patch they agree
under the isometry. This follows by including the
mandatory buffers and using a smoothing radius smaller
than the buffers. Choose the interior bump of $\Phi_c$
invariant under $D_4$ about the nominal centre,
by sampling a fixed smooth function supported inside
the nominal square and positive on its central half,
then dividing by its $Q_i$ average. The average has a
uniform positive lower bound by the mass and height
of the profile for small $\rho$, including rounding.
This also identifies $P_c\chi_a$
on the patch, including in its transition region.
The same choices apply in the equal-cell comparison.

In the regular electronic series first collect the
actual physical Taylor coefficients at their signed
slots. The explicit local subtractions, the short
tuples and the full high contraction are separately
covariant on the physical lattice. The rest is the
difference from the restored coefficient. Its absolute
bound uses the good and failure estimates of
Proposition~\ref{prop:unmarked}, by the triangle
inequality after these subtractions. For stars use
$c_{P',\gamma}$ as in Proposition~\ref{prop:starrow}.
The isometry leaves the coefficients at corresponding
slots identical, including their dependence on the
physical hole data. The absence tests use precisely
those slots. The two placements concern the same $M$,
and no translated white synthesis grid is required.
Count a selected unprotected electronic threshold
complement among the electronic objects, even if it is
the only such object. Off the collar its gain from
the bound preceding \eqref{eq:manythreshold} is smaller than every prescribed power of
$T$. On the collar the extra incidence weights for
all such tests together cost at most
$\exp(C\kappa''\ell_T R_0^2 b_*)$, within the
$F^C b_*$ allowance in the exponent of the star
bound. A singleton test has diameter zero and one
local incidence.

For a fixed label write $F_Y(w,t)$ for the following
comparison of the localized coefficient. Its endpoints
$(0,0)$ and $(1,1)$ are the two actual placements.
The variable $t\in[0,1]$ is used in
\begin{itemize}
\item the arguments of the real saturations and
thresholds, including every partial sum used in a
finite difference, and the fields on the holes,
\item the three retained core factors whose exponents are
\[
 \tfrac12\sum_{J_a}k_j(\one_{K_a}x),\qquad
 -\sum_{J_a}\mathfrak E_j(g_a),\qquad
 -M_0\sum_{j\in B_a}\|\Phi^a\|_{2,j}^2 .
\]
\end{itemize}
In these reads interpolate the two \emph{shifts}
linearly, before applying the function or the square.
For $k_j$ this means the massive linear extension.
The fluctuation variables are the same real variables
in both placements. Keep the two radial tests, their
integer classes, the angular domains, the truncation
of $v$, the switched sites and all support cuts fixed
as functions of the real integration variables.

In the other factors use $w$. In each selected tree
replace a block $A$ of the extension, constrained
inverse or minimum by
$A^0+w(A^1-A^0)$ in the common coordinates. Include
the massive extension in this rule. Use the same
substitutions in retained short sums and in the
coefficients of the Taylor tails. All vertices of
these trees and the paths to their inputs are kept
in the support. Use bilinear extensions of the
real products, including kinetic squares. In each
occupied Gaussian density interpolate the covariance
as in Corollary~\ref{cor:linedensity}. Use this rule
also within the ordinary logarithms, keeping the
same parameters on both transposed cross blocks.
The radial density on the patch is fixed.

On a nonhole through $.20R_0$ the mass in $M_a$ is
obtained from \eqref{eq:localfour} in the bound only.
The actual factor there is the unsaturated potential.
These rules apply \emph{after} the following
cancellations in both real expansions. Cancel the
remote means on the core plateau and form \eqref{eq:changeh}.
Use the ordinary division at the same placement.
With $\hat x=\sqrt u\,\hat t$ the deterministic
subtraction away from the core uses the algebra
\begin{align*}
 &u\mathcal A_{\Omega_0}+\tfrac12\sum_j k_j(x)
               -u\sum_j(1-\chi_j)e_j(b)\\
 &\quad=u\mathcal A_\chi+\tfrac12\sum_j\chi_j k_j(x)
       +\tfrac12\sum_j(1-\chi_j)
                              [k_j(x)-k_j(\hat x)]\\
 &\qquad\quad-u\sum_j(1-\chi_j)
            [e_j(b)-a_j(n)-k_j(\hat t)/2] .
\end{align*}
Here one can define $\hat t$ also where $b=0$ by
$1+\hat t=0$. Use the actual reference in
$\mathcal A_\chi$ and the differences of allocations
in Proposition~\ref{prop:outer}. Cut out the core
squares as in Section~\ref{loc:11.6}. In the last line use the
subtracted trees, taking the radial and angular
Taylor parts of each modified tree at that same $w$.
Linear interpolation of two endpoint Taylor polynomials
would fail already for the product of two varying
links. For the allocation
differences use the two-column coefficients and the
coefficients of the individual bonds, boxes and
residual elbows. Terms of the equal-cell reference
are fixed. A deletion keeps its original path test.
Use $\ell_\tau(b^0)-\ell_\tau(\one)$ with the very
same tree and density on the two inputs. For
$T_\tau^+\cap S=\varnothing$ delete the zero
$\Delta_\tau$ before the comparison. For
$\dist(I_\tau,S)<R_\xi$ retain $-\ell_\tau(b^0)$
in \eqref{eq:division}. These
are identities at the two endpoints. The intermediate
blocks need not solve a stationary equation. Nor
does the construction interpolate a whole-volume
vacuum.

\begin{lemma}\label{lem:patchanalytic}
Fix a root $i$, an offset and an isometry as above,
and take the sets of the second test. For $b>0$
sufficiently small put $R_i=\sqrt n\,\exp(b d_i)$.
The coefficients $F_Y(w,0)$ are analytic on a
neighbourhood of $|w|\le R_i$. At each common $w$
there the absolute rows of \eqref{eq:angularrow},
with the angular factor \eqref{eq:angularcost}
removed, have the same bounds up to fixed constants
and reductions of positive rates. In particular
the weighted difference between $(1,0)$ and $(0,0)$,
after \eqref{eq:originaverage}, costs at most
$C_m n^{-1/2}$ in the classical row and
$C_m n^{-1/2} T^{\kappa'}$ in the electronic row,
with the reduced rates.
\end{lemma}
\begin{proof}
\emph{The real restrictions.}
Let $X_*$ be the largest $|x_p|$ used in a mean or
a returned square, zero for an empty list. Each
exceptional $p$ brings its entire ball, even for
a zero column. A ball of radius $l$ on the cell
torus contains a point at distance at least
$\min(\lfloor l\rfloor,\lfloor B/2\rfloor)$
from its centre. Since $\operatorname{\sysr{diam}}Y<D/C_0$,
the second alternative cannot bound the radius
of such a ball. Thus for the common multiplier $C_d$
of the exceptional radii,
\begin{equation}\label{eq:readrad}
        X_*\le C_m\exp[d_i/(C_0 C_d)] .
\end{equation}
All other inputs of those reads obey the ordinary
test. A factor $\varphi_p-1$ on a site used only
to fill a path may have arbitrarily large $|x_p|$.
Retain that factor on the real axis with its own
tail estimate. In \eqref{eq:shortordinary} use
the maximum only on the radial reads of the
individual factor with its own test. The private
sites for Lemma~\ref{lem:cover} still belong to
the full supports. Completing unused radii by zero
is used only in the common energy comparison.

\paragraph{Shift and column bounds.}

By \eqref{eq:linecols}, for $|w|\le 2R_i$, a
changed block from $p$ to $j$ has increment in
the indicated norm bounded by
\[
  C\epsilon_i\e^{-c'\dist(j,p)},\qquad
          \epsilon_i=n^{-1/2}\e^{-\sigma d_i},
\]
for some $\sigma>0$. This uses the comparison of
$D$ with $d_i$ and holds on the fixed stencils.
For the density disk with rate $c'$ in
Corollary~\ref{cor:linedensity} take
$b(1+1/C_0)<c'/2$ and $C_0>2\log(2)/c'$.
Then $2R_i\le\sqrt n\,\exp(c'D)$ on this family.
Reserve the reduced decay from the start in the
choice of the radial cut lengths. The tree
majorant of Lemma~\ref{lem:boundedcentre} still
applies, increasing the column envelopes by a
fixed factor before choosing $d$. A difference
of two tree products is the sum with one changed
link and the two products on either side of it.
The choice of this link and up to four input
derivatives costs a polynomial in the vertex
count, paid by a fraction of its exponential.
Consequently the increments of the bounded short
sum and the full short shift in local strong norm
are at most $C\epsilon_i$ and
$C_m\epsilon_i(1+X_*)$, respectively. Choose $C_0$
so that $2/(C_0 C_d)<\sigma/2$. Then
\[
       \epsilon_i(1+X_*)^2
             \le C_m n^{-1/2}\e^{-\sigma d_i/2}.
\]
At fixed cold compact interval the increment
uses at most $u^{-2}/4$ of the ball of Section~\ref{loc:10.6}
for large $n$. The omitted real tail at placement
zero uses at most another $u^{-2}/4$ by the choice
of radii. Use the remaining half for polarization.
The omitted columns on the disk retain the
$C_d u^{-k_0}$ row with path weights by the
integer class of their own source. Thus their
sum with the factor $2\e u^2$ per occurrence is
still geometric.

\paragraph{The returned forms.}

For a retained input list $S_j$ write $L_{jp}$
for the massive extension column at the kinetic
stencil and mass sites defining $k_j$, with the
square roots of the coefficients in that form.
Both its norm and the norm of its increment divided
by $\epsilon_i$ are at most $C\e^{-c'\dist(j,p)}$.
Polarization followed by weighted Cauchy--Schwarz
gives
\[
 |k_j(w;\one_{S_j}x)-k_j(0;\one_{S_j}x)|
   \le C\epsilon_i\sum_{p\in S_j}\e^{-c'\dist(j,p)} x_p^2 .
\]
Summed with the weights of the returned form this
adds a positive diagonal majorant of norm at most
$C\epsilon_i$ and trace at most
$C\epsilon_i|\operatorname{\sysr{supp}}\chi|$. Use the
original real $Q_S$ and its relative gap on the
product of the radial marginals. The extra form
fits that gap and its trace costs a small exponential
per used centre. Where a core occurs, the mandatory
collar gives $d_i\ge cR_0$, so the error on its
intervening region fits the fixed common tilt of
Lemma~\ref{lem:tilt}. The same estimate with
$1+X_*^2$ controls the scalar change of a retained
square at each mandatory site.

It remains to sum the omitted terms. In a product of two
columns both radial variables can be unbounded. We therefore
use \eqref{eq:tailordered} with two inputs, keeping the
factorial of the ordered list until both inputs have been
estimated. Fix an anchor $v$. With the notation of
\eqref{eq:tailordered}, put
\[
   B_v=C_\sigma\zeta^{-1}
           \sum_\tau \e^{2a l_\tau}b_{v\tau}.
\]
Take $a$ smaller than a fixed fraction of the available
column and tree rates, and $0<C_{\mathrm{path}}\sigma<a$.
The bound on each column holds throughout $|w|\le 2R_i$.
A stationary tree has bounded leaves and the summable vertex
weight of Lemma~\ref{lem:boundedcentre}. Thus even in a
product containing such a tree there are at most two
unbounded inputs. We distinguish the following contributions.

For a column of length at least $.004R_0$ reserve part of its
exponential before summing the other column. For a term of
\eqref{eq:changeh} use the path in $h_*$ giving
\eqref{eq:htail}. The same reserve is available for a tree
from the core to a nonzero input, since the suppressed inputs
remain zero throughout the interpolation. As in the first
case following \eqref{eq:tailmarked}, the weighted sum before
multiplication by $C_\sigma/\zeta$ is at most
$T^{-C_m}\e^{-cR_0}$. Take $\zeta=\exp(-cR_0/2)$.
This leaves an exponentially small row and the tilt of
Lemma~\ref{lem:tilt}, including the rank of the fine variables.

For the remaining pairs at $\theta_j\chi_j>0$ the truncation
of $k_j$ requires one column of length at least $R_b/4-O(1)$.
Sum at $v=j$. In $(1-\chi_j)[k_j(x)-k_j(\hat x)]$ use
\eqref{eq:tailanchor} and take as $v$ the input at which the
difference occurs. The plateau gives $\dist(v,j)\ge R_b-O(1)$.
Keeping both paths, sum first over the other input and then
over $j$. For example, with $c_1>0$ a reduced rate, the latter
sum is bounded by
\[
 C_d u\sum_{\dist(v,j)\ge R_b-O(1)}
       \e^{-c_1\dist(v,j)}\sum_p\e^{-c_1\dist(j,p)}
       \le C_d' u\e^{-c_2 R_b}.
\]
The same bound covers the first case. Both inputs are exterior
by the distance restrictions following \eqref{eq:tailmarked}.
With $\zeta=u^{-k_0}$ and the multiplier in $R_b=C_d\log(2+u)$
chosen so that $c_2 C_d>2k_0+1$, we have $B_v\le u^{-k_0}$
for large $u$. The exterior tilt is paid by \eqref{eq:radialtrace}.

In both sums the nonempty list costs $B_v/(1-B_v)$ after
extraction of $\exp(\zeta X_v)$. This is the first row of
\eqref{eq:tailmarked}. The column sum in the definition of
$X_v$ charges only the coordinates actually read. The empty
list costs one. On the outer strip of $A$ the linear source
may have a large coefficient. Here there is just one unbounded
input per term, so the series with $1/\sqrt{n!}$ applies with
$\zeta=s_{\mathrm{rad}}^2/(1+\ell_T)$, at cost at most
$C_m/\zeta$ in the logarithm per collar site.

\needspace{7\baselineskip}
\subsubsection{Energy and regular contributions on the common domain}

Use the full real completion at placement zero
for every upper estimate of the shifts. The bounds
of Lemma~\ref{lem:localwick} and \eqref{eq:localfour}
on the above balls apply to the unsaturated potential.
They also apply with the real bounded $f_b$ as
reference for its linear source. Indeed a variation
of the bounded $N(f_b)$ contributes a linear Gaussian
with coefficient bounded by $C_d\sqrt u\,u^{-2}$
on the local ball, paid by a fixed enlargement of
the exterior exponent or by the small collar tilt
in the bound following \eqref{eq:tailanchor}. For the kinetic squares
$|\Delta\mathfrak E_j|\le C_m\epsilon_i(1+X_*)^2$
on the increment to the short sum. The remaining
Taylor radius uses the loss for $J_j$ in Section~\ref{loc:11.6}.
At transition centres the compensating exponential
uses the same bounded-tree estimate. The change
of the coefficients in the short allocation
differences costs at most $C_m\epsilon_i$ per
mandatory centre, by the two column sums and
\eqref{eq:linecols} for the residual elbows.
Their longer terms keep their length decay. Thus
\eqref{eq:outer} is used only at the real completion,
with additional costs at most
$\exp(C_m n^{-1/2}|\mathcal Z|)$ in the zone bound
\eqref{eq:zonerow}. As in Section~\ref{loc:11.6}, unselected
long paths in that real comparison can be bounded
by their absolute row per mandatory site. The
short good paths and all their tests lie in the
enlargement. The area and class estimates following
\eqref{eq:zonerow} absorb the additional cost.

For the bounded ordinary logarithm use
Corollary~\ref{cor:linedensity} on each occupied
restriction and the same tree substitution on the
bounded ball. The bound on a cell of $H_i-1$ in
Proposition~\ref{prop:ordinarylog} uses the original
real marginal in the product estimate. The change
of the density is already included on the Cauchy
circles. The same applies to the log terms in
the division. A constant number of losses in the
exponent per tree vertex is avoided here: the
logarithm of the extra density prefactor on a
nonempty restriction is $O(n^{-1/2}\e^{-cD})$.
It can be paid per occupied site. The input Taylor
operations preserve \eqref{eq:shortordinary}
because they subtract the lower orders separately
and conjugation acts on both real components
without conjugating $w$. The estimates through
four derivatives just proved therefore give the
ordinary cover with the same small gain.

Finally the real electronic reads, including
their finite differences, and all three retained
core factors are those at placement zero. On
the Gaussian circles use the fixed common form
of Lemma~\ref{lem:starproduct} with a possible
increase of its exponentially small coefficient.
The changes in the restricted densities have
exactly this allowance by Corollary~\ref{cor:linedensity}.
The stars can therefore be summed by
Proposition~\ref{prop:starrow} in the original
core marginals. All other attachment, path and
exclusion sums now have the majorants of
Proposition~\ref{prop:unmarked}, with reduced
positive rates. These bounds on a larger disk
justify analyticity by truncation and integration
of the absolutely convergent groups. One can
first cut the real amplitudes and the catalogue,
then use the common Gaussian margins and the
summable tails on closed smaller disks. The
circle estimate following
Corollary~\ref{cor:linedensity} proves the last
assertion, with the offset sum performed only
after the rooted estimate.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{The electronic integral along a real segment}

\begin{lemma}\label{lem:patchreal}
Under the assumptions of Proposition~\ref{prop:rectentry}
the remaining difference $F_Y(1,1)-F_Y(1,0)$ satisfies
the second test before Corollary~\ref{cor:lineangular}.
It is zero on the classical terms. On the electronic
terms one may keep the full third moment at every
original incidence, reducing the positive rates in
\eqref{eq:angularrow}.
\end{lemma}
\begin{proof}
\emph{The differentiated row to be proved.}
Fix $i,a-i,R$ in the comparison. With $p_Y$ as in
the circle estimate, using the electronic row with
slightly reduced exponents, we will prove
\begin{equation}\label{eq:segmentrow}
 \sup_{0\le t\le1}\sum_{Y\ni i} p_Y
              |\partial_t F_Y(1,t)|_{\mathrm{ang}}
       \le C_m T^{-C}\e^{-b_1 d_i}
\end{equation}
on the sets of the second test, for some $b_1>0$.
Here and below the sum includes the labels of each
group, with the ordinary cover summed in its original
norm. The power loss is allowed once in this estimate.
In particular replacing the right side by an unspecified
$C_T$ times the exponential would require a bound on
the growth of $C_T$ before using the interpolation.

\paragraph{One change in a smooth read.}

All the analytic parts are now at placement one. Use
its full real completion in the estimates. The partial
shifts for the smooth reads are convex combinations
of the endpoint partial shifts with \emph{the same}
switching variables. A switch at $p$ multiplies the
already truncated $b_p$ and the linear data $v_p-b_p$
and $w_p$ wherever they occur in this read. This
keeps the class fixed and avoids differentiating
the radial truncation. Switching off only $x_p$
would leave the direction in the input. The
partial shifts obey the column and gradient
bounds in Lemma~\ref{lem:tilt}. For an output cell $j$
the difference of the two linear maps at input $p$
costs $C_m h\e^{-c(d_i+\dist(j,p))}$ in strong norm,
by \eqref{eq:linecols}. The corresponding bound for a
tree with a changed link keeps a reduced exponential
on its total length and on its vertex count.

Here is a verification also for a partial bounded
mean whose internal sums have not been exposed as
labels. Work on the common physical fine torus and
differentiate the bounded stationary tree along the
real $Q(s)$ of Lemma~\ref{lem:linegauss}, keeping its
input on the common switched cells and zero elsewhere.
Decompose every internal product using the fixed first
rectangles, at both endpoints. This is an identity
for an entire internal sum. If only its tail is
used here, write it as the entire sum minus the
short part, whose vertices lie in the included
balls and obey \eqref{eq:linecols} directly.
Each differentiated
link in \eqref{eq:lineres} contains a row of $\dot Q$
at a cell $p$ outside the common neighbourhood. The
undifferentiated path from the target to this link,
followed by the first part of the link to $p$, has
length at least $cD$. Reserve a fraction of this
decay. The remaining column sums and the choice of
the changed link are bounded by the same tree
majorant with a smaller vertex weight. The
nonlinearities are pointwise on the fine torus,
so no derivative of a boundary of a rectangle occurs.
Integrating in $s$ gives the extra
$C_m h\e^{-c'd_i}$ in the tree row. For any prescribed
switched leaves retain their paths to the target in
the remaining length. This argument also applies
after the projections in the collar, which agree
on the target stencil. Internal sites introduced
only in this bound are summed here.

For clarity, let $H(y)$ denote one smooth read with
its normalized arguments and $y_t$ the interpolated
partial input. The mixed derivative in a list $I$
of distinct switches is a sum over partitions $\pi$
of $I$ of
\[
 H^{(|\pi|)}(y_t)
                [\,\partial_J y_t:J\in\pi\,].
\]
The case $I=\varnothing$ includes the value. The
$t$ derivative either changes one of the bracketed
entries or adds $\dot y_t$ to the next differential.
In the first case all the original marked leaves
are retained. In the second the new argument need
not have a distinct input. The bound just proved and
\eqref{eq:readrad} give
\[
 \|\dot y_t\|_{j,+}
       \le C_m h\e^{-c'd_i}(1+X_*)
       \le C_m h\e^{-b_2 d_i}
\]
for the unnormalized shift with some $b_2>0$,
increasing $C_0$ if needed. This bound is uniform
in the real switches. The same estimate applies
at a constant read. For $k=|\pi|$ the loss
$(C(k+1))^{C(k+1)}P^{k+1}$ from the outer function
is absorbed as in Section~\ref{loc:10.6} by the total length
$c k^{3/2}-Ck$ to the original distinct sites,
leaving at most a fixed power of $P$ for the
distinguished argument. Indeed a fixed fraction
of that length bounds the supremum of
$(C(k+1))^{C(k+1)}\exp(-c' k^{3/2}+C'k)$,
and the $k$ old factors $P$ still accompany
$R_{\mathrm{el}}^{-1}$ per differentiation. The
opposite count for repeated linear sources and
the tilt $T^{\nu_r} x_p^2$ of Section~\ref{loc:10.6} are unchanged,
with $0<\nu_r<1/32$ independent of the spatial
exponent $\nu\in\{1/2,2\}$. In particular
$P T^{1/64-\nu_r/2}$ still tends to zero.
All occurrences of the same saturated argument
are switched together. The choice of an occurrence
uses the spare degree weight.

For a short exponential the real tuple estimate on
the common stencil still bounds the exponential
itself and the undistinguished derivatives. The
distinguished direction is controlled also in
gradient norm. Thus the differential bound after
the short tuple estimate applies with one more
direction, normalized by its strong norm. Even
dropping the short gain on that one read costs
at most a fixed inverse power of $T$, from the
bounded saturation, the anchored row and the
derivatives of the normalized profiles. A real
threshold derivative is supported on the transition
of the actual partial sum. Outside the collar the
point tail or deterministic exceedance estimate of
\eqref{eq:manythreshold} applies to that sum, by the same uniform
column bounds. Inside the collar the test can cost
a fixed constant in addition to the one derivative
loss. No estimate here differentiates the indicator
of a comparison event or an integer class.

\paragraph{Retaining a common real core.}

Use the restrictions $X_a$ of placement one.
Even on dropping the individual class tests from
upper bounds, retain on every star the indicator
\[
  \one_{\{\max_{p\in K_a}|x_p|
                   \le C_m\exp[d_i/(C_0 C_d)]\}} .
\]
This follows from \eqref{eq:readrad} since all
the inputs on $K_a$ are retained. The indicator
is independent of the exterior monomial and of
the angles, and factors over the stars. On
the core plateau put $g_{a,t}=(1-t)g_a^0+t g_a^1$,
$\Phi_t^a=g_{a,t}+\xi$. The only linear inputs
there are in $K_a$. By \eqref{eq:readrad} and
\eqref{eq:linecols} one has, on each core stencil,
\[
 \|g_{a,t}-g_a^1\|_{j,+}+\|\dot g_{a,t}\|_{j,+}
                    \le C_m h\e^{-b_2 d_i}.
\]
The same estimate holds for the linear massive
extension restricted to $K_a$. Their products
with the real means at either endpoint are at
most $C_m h\e^{-b_3d_i}$ for some $b_3>0$, using
the square of $1+X_*$ in the bound. The gradients
and the regulated second differences are included.
Consequently replacing the retained kinetic and
radial exponents in the majorant by those of
placement one costs at most this last amount
per centre. The actual hole mass has in addition
the cross product with $\xi$. By Cauchy--Schwarz
the sum of the changes of all three exponents
and the absolute values of their first derivatives
are bounded by
\[
   C_m h\e^{-b_3d_i}
       \sum_a\sum_{j\in K_a}(1+\|\xi\|_{2,j}^2).
\]
The nonhole potential is at placement one and
supplies the rest of $M_a$ by \eqref{eq:localfour}.
Thus the real reference exponent in the majorant
is exactly $R_a$ of placement one.

With a star, the ball through $.45R_0$ in $Y$
implies $d_i\ge cR_0$. Reserve half of $b_3$
for a differentiated occurrence. The positive
errors in the exponent then use a fixed coefficient
at most $C_m\e^{-c'R_0}$ on \emph{all} the core
sites, independent of the exterior monomial.
For the polynomial multiplying the exponential
one can use $v\le T^{-p}\exp(T^p v)$ for $v\ge0$
with $p$ a fixed large number. The added
$T^p$ tilt has norm $o(s)$ and trace at most
$C_m T^p n^2\sum_a |K_a|$ by the constrained gap,
hence fits the same common form. Indeed $n\le T^{-C}$
at this matching and $|K_a|\le C R_0^2 |B_a|$.
The scalar change costs at most $F^C b_*$
in the exponent. The form still splits over
stars by Lemma~\ref{lem:starproduct}.

\paragraph{The coefficient on the holes.}

Every lower and upper test through $N'_a$ imposed
at $\Phi_t^a$ implies its version at $\Phi_1^a$
relaxed by a quantity tending to zero. This uses
the supremum part of the last shift bound, also
on the support of a differentiated test. The
constant in the lower threshold can be decreased
by a fixed factor. Set $\eta=\Phi_t-\Phi_1$ on
the holes. Until the tests have been relaxed keep
the common core indicator. There
$\|\eta\|_\infty+\|\dot\eta\|_\infty\le
C_m h\e^{-b_2d_i}$ on both signs. For a high
coefficient $P_*$ it follows pointwise that
\[
 \biggl|\frac{\dd}{\dd t}P_*(\Phi_t)\biggr|
 \le \frac{C_m h\e^{-b_2d_i}}{R_{\mathrm{inc}}}\,
          \mathfrak H_{2R_{\mathrm{inc}}} P_*(\Phi_1).
\]
Indeed at order $k\ge1$ a derivative costs
$k\|\eta\|_\infty^{k-1}\|\dot\eta\|_\infty$.
Use $\|\eta\|_\infty\le R_{\mathrm{inc}}$ and $k\le2^k$.
The value itself costs the same series without
the prefactor. Now apply the strip estimate after
Proposition~\ref{prop:angles} at placement one,
with the relaxed real tests and its own $R_a$.
The direction has already been removed and the
strip is common to all exterior and hole indices.
This gives Proposition~\ref{prop:starrow} also for
the differentiated coefficient, with the displayed factor
and at a reduced positive rate. In particular
the cost $Q_T^{12}$ for the third moment and
the other powers of $Q_T$ in that proof are
paid from the star gain, just as at order zero.
They are not part of the polynomial prefactor
in \eqref{eq:segmentrow}. With no star the
restored exterior coefficients are fixed and
only the real local reads vary.

\paragraph{Summation.}

There is one distinguished occurrence. To sum
its possible positions, the number of short
centres and threshold cells is bounded by a
fixed multiple of the occupied size. The
numbers of slots, selected trees and star factors
are paid by the spare degree, vertex and star
weights. In a product of stars assign the
derivative to one part of the partition, using
the common forms just verified for all parts.
All unchanged real reads obey their unmarked
estimates uniformly in $t$. The ordinary covers
and the two Gaussian comparisons have the
original order of integration. Their constants
use the undisturbed data of placement one.
The marked factor retains its paths and original
incidences, even if its value vanishes at one
endpoint. In particular no new nonlocal edge
has to be summed and no power of a diameter
was used to locate the derivative. The rooted
sums of Proposition~\ref{prop:unmarked} with a
fraction of each spare exponential therefore
prove \eqref{eq:segmentrow}. Only the single
polynomial loss just described is incurred.
This argument on finite catalogues gives a
summable bound for the differentiated series
and justifies integration in $t$.

For the other bound on the same difference
use Proposition~\ref{prop:rectentry} and
Lemma~\ref{lem:patchanalytic} at $w=1$. At
fixed offset the second root is fixed as well.
Hence the row costs at most $C_m T^{\kappa'}$
with the same reduced weights. Interpolating
these two bounds as after Corollary~\ref{cor:linedensity}
leaves $C_m T^{\kappa'/2}\exp(-b_4d_i)$ for
some $b_4>0$. This absorbs both $W_Y$ and the
polynomial number of offsets. Purely classical
terms have no $t$ argument. The lemma follows.
\end{proof}

\needspace{7\baselineskip}

\subsection{Comparison of different volumes}\label{loc:15.5}\label{app:f4}

Take two squares of sides $M$ and $M'$ at the same $U,T$.
Even their numbers of Gaussian coordinates may differ. We shall
compare the coefficients read in matching neighbourhoods, first
with the neighbourhood fixed, then with its size increasing with
the smaller side. We start with the loss incurred in passing
from moments to connected coefficients.

Here is the estimate on logarithms we shall also use
for the comparison of tori. In commuting square-zero
letters take moment series $m,m'$ with constant one in
a commutative normed coefficient algebra with submultiplicative
norm and unit of norm one. Suppose on all nonempty sublists
$K$ of $S$ that
\[
 \|[m^{-1}]_K\|\le1,\qquad
 \|[m'-m]_K\|\le\e^{-z}.
\]
Multiplication by any common product of letter weights
is allowed before checking these hypotheses. For
$z\ge2$ and $N=|S|\le z/2$,
\begin{equation}\label{eq:shortlog}
 \|[\log(m')-\log(m)]_S\|\le 2^{N+1}\e^{-z}.
\end{equation}
Indeed $[m^{-1}(m'-m)]_K$ costs at most
$2^{|K|}\e^{-z}$ and vanishes on the empty list.
In the logarithm the $p$th power assigns each letter
to one of $p$ factors. The sum is bounded by
$2^N\sum_{p\ge1}p^{N-1}\e^{-pz}$, giving
\eqref{eq:shortlog} by $\log(p)\le p-1$.

\needspace{7\baselineskip}
\subsubsection{Truncation of the fluctuations in a fixed neighbourhood}

When comparing two volumes we shall truncate only the real
variables used by the coefficient under consideration. A cutoff
on the entire Gaussian field would give an error proportional
to the volume. We return here to the conditional variables
of Section~\ref{loc:9.7}.

\paragraph{Simultaneous truncation of the real integrals.}

We give a quantitative version for the angular rows
\eqref{eq:angularrow} and \eqref{eq:tworow}, including
the original incidence weights, under the assumptions
of \eqref{eq:resolvedfailure}. Use the positive majorants
of \eqref{eq:jointpowers} and \eqref{eq:jointmark}
after the signed groupings. In one term define
\begin{align*}
 \mathcal X&=\sum_{\mathcal C}\sum_{S\in\mathcal C}
                         \sum_{i\in E(S)}|X_{S,i}|^2,
 &\mathcal P&=\sum_a\sum_{i\in B_a}
                   \max_{y\in C_i}|\Phi^a_y|^2,\\
 \mathcal L&=\|x_{S_{\mathrm{rad}}}\|^2+\|\xi_{P_\xi}\|^2+
                 \sum_\nu\|\xi^{(\nu)}_{I_\nu}\|^2,
 & r_i&=\lceil\log(2+|x_i|)\rceil .
\end{align*}
Here $C_i$ is the fine cell, $\Phi^a$ the actual
field on a hole at zero connection, and the norms
use real Euclidean coordinates at the given mesh.
Each occurrence of a set in the overlap logarithm
has its own failed values. Each star occurs in one
block of the partition. Each independent fluctuation
integral of \eqref{eq:division} has its own index $\nu$,
also for repeats in an exponential series. In the
restored ordinary logarithm use this convention on
the subtracted coefficients themselves. Keep the
terms of \eqref{eq:shortordinary} together through
their subtraction and estimate their coefficients
before exponentiation.

With $A$ the collar through $.45R_0$, the same rows
allow the extra factor $\exp(\mathcal U)$ under the
absolute integrals, where
\begin{equation}\label{eq:fieldbudget}
 \mathcal U=\sigma_{\mathrm{w}}\mathcal X+
   \sigma_{\mathrm{h}}\mathcal P+\sigma_T\mathcal L+
   \sigma_{\mathrm{r}}\sum_{i\in A}\e^{2r_i}+
   \sigma_{\mathrm{d}}\sum_{i\in D_{\mathrm{exc}}\setminus A}\e^{2r_i}.
\end{equation}
One may take $\sigma_{\mathrm{w}}$ as in
\eqref{eq:resolvedfailure}, $\sigma_{\mathrm{h}}=c_m s/(1+\ell_T)$,
$\sigma_{\mathrm{r}}=c_m s_{\mathrm{rad}}^2/(1+\ell_T)$,
$\sigma_{\mathrm{d}}=c_{d,\delta}>0$ and $\sigma_T=T^{C_m}$,
reducing the first four constants and increasing
$C_m$ as needed. Use a common reduced core margin $s$.
All weights refer to estimates of coefficients at
orders zero through two. No derivative acts on a
truncation test.

\textit{Changing domains of the Gaussian integrals.}
Count a single class at each of the indicated radial
centres, partitioning its integral even when it needs
no variable ball. The support at a specified class
is fixed before the covariance restrictions. Since
$\e^{2r_i}\le2\e^2(4+x_i^2)$, outside $A$ a fraction
of the negative $c\delta d^2 x_i^2$ in
\eqref{eq:zonerow} pays the class weight. For
$|x_i|\ge\eta\sqrt u$ the area cost there plus $2r_i$
is $o(x_i^2)$ uniformly as $u$ increases. This leaves
both a gain $\exp(-c_{d,\eta,\delta}u)$ and
$\exp(-2r_i)$ at each such centre.
Inside $A$ take $\alpha=c_m' s_{\mathrm{rad}}^2/(1+\ell_T)$
and $2\e^2\sigma_{\mathrm{r}}\le\alpha/2$. Then
\[
 C_m(1+r_i^2)+2r_i+\sigma_{\mathrm{r}}\e^{2r_i}
 \le \alpha x_i^2+C_m'(1+\log^2(2/\alpha)).
\]
Indeed split $\log(2+|x_i|)$ at the scale
$\alpha^{-1/2}$ and use $\log^2(2+t)\le C_\epsilon+
\epsilon t^2$. The scalar cost is at most $F^C b_*$
since $|A|\le CR_0^2 b_*$. The diagonal fits
Lemma~\ref{lem:tilt} on $D$ and the spare radial
gap of \eqref{eq:radialtrace} on the exterior.
Use a common diagonal on $D$, independent of the
class. These inequalities are applied on the
original tests. The lower and upper tests on the
electronic fields remain in force.

For fixed centres $U_c=A\cup D_{\mathrm{exc}}$ let $V(r)$
be the union of their variable balls with the fixed
read enlargements. For a prescribed cell $z$,
\[
 \sum_{r_i\ge1,\ i\in U_c}
     \e^{-2\sum_i r_i}\one_{\{z\in V(r)\}}
 \le C_{d}(2+u)^C\sum_{i\in U_c}\e^{-c_d\dist(z,i)} .
\]
Choose one centre witnessing the hit and use one
$\e^{-r_i}$ for the distance since the radius is at
most $C_d(1+\log(2+u)+r_i)$. Each remaining series
costs at most $\sum_{r\ge1}\e^{-r}<1$. This argument
works also for a ball wrapping around the torus.
Sum over the witnessing centre with the original
rooted row, keeping a fraction of the distance rate
for diameter costs. The polynomial in $u$ fits the
exterior gain or the fixed collar budget.

\textit{The actual hole values.}
Use the angle disks of Proposition~\ref{prop:angles}
on the derivatives in \eqref{eq:holeslots}. Before
enlarging the disks
to strips, write $m_i=\max_{C_i}|\Phi^a|$ at the
original angles. At the real part of any point of
the disks this field changes by at most one.
Every admissible correction in Lemma~\ref{lem:hole}
then has size at least $m_i-1-F\ge m_i/2$ at a
maximizer, since $m_i\ge cR_{\mathrm{el}}$. The disjoint
cell energy bounds there give, at these new angles,
\[
 \mathcal P\le C_m(1+\ell_T)\sum_a\widetilde D_a^2 .
\]
Use the original estimates \eqref{eq:fixedholes}
and \eqref{eq:markedstar} with margin $2s$ in place
of $s$, choosing $s$ smaller at the outset. The
coefficient on the squared distances is now at most
$(1-4s)(1+C_m/R_0)+s\le1-2s$ for small $T$.
The strips are common to all the failed arguments.
Use \eqref{eq:resolvedfailure} with the original electronic
margin and the lattice bound proved there for each failure.
The extra Gaussian weights are inserted in that estimate
before the passage from disks to strips. Take the separate derivative suprema
following \eqref{eq:resolvedfailure} on the high
kernels, in place of the weighted white integrals.
Use the electronic $s$ in their envelope, before
reducing the core margin. Indeed the derivative
multi-index splits uniquely over occurrences, with
product factorial, and the strip majorant is positive.
Move the supremum inside that integral, apply the
lattice bound on each occurrence and sum at the
common strip arguments. For the shift of a white
derivative in hole variables, expand first at the
real strip point. The binomial weights majorizing
the shift are independent of all white arguments.
Thus the separate white supremum can be moved to
each Taylor coefficient at that real point before
using \eqref{eq:holealgebra}. This keeps the class
weights, whose diagonal uses no white argument.
The independent copies for repeated failures and
the single occurrence of each star are both essential.
The directions in \eqref{eq:holepaths} keep their
numerical position bounds. Thus the original core
gain survives with reduced constants. With no star
only the failed-value estimate is needed here.

\textit{The remaining real coordinates.}
For the two main Gaussian lists use the diagonal of
the proof of \eqref{eq:fixedjet} separately for the
polynomial factors and for $\mathcal L$. In the
second case only a bound on the covariance itself
is needed. In real coordinates its norm and its
trace per cell are at most $T^{-C_m'}$ by the gap
and the fixed mesh bounds, including the factor
$O(n^2)$ for the fine dimension. Thus the additional
relative norm and trace per cell can both be made
$o(s_{\mathrm{rad}}^2/(1+\ell_T))$. Include all of $D$ in the
common form of Lemma~\ref{lem:common} and only
occupied exterior cells in its other form. The
overlap may be paid twice. The direct sum comparison
of Lemma~\ref{lem:starproduct} leaves the same
single power on every core. The additional trace
fits $F^C b_*$ on $D$ and the fixed spare support
exponential outside. For a radial term allocated to
the returned form use the spare relative gap there.

For each auxiliary integral use the product of its
real component marginals with covariance $V$. Put the
continued density in $L^2$, the product of insertions
in $L^4$ and the extra exponential in $L^4$. On the
range of $V$ the logarithm of this last norm is
\[
 -\tfrac18\log\bigl(\det(I-8\sigma_T V)\bigr)
    \le 2\sigma_T\Tr V
    \le T^{-C_m'}\sigma_T |I_\nu|,
    \qquad 8\sigma_T\|V\|\le1/2 .
\]
This uses the reserved $L^4$ factor in the proof of
\eqref{eq:alignedrow}. The density polynomial was
already paid there, independently on each copy.
Take $\sigma_T$ small enough that the displayed cost
fits the spare exponential per occupied occurrence.
Both distance weights in \eqref{eq:alignedrow} survive
with reduced rates.
For the aligned subtraction use the same tree and
fluctuation variables in the two evaluations before
taking the modulus. The Taylor bound on the scalar
coefficient thus holds with the enlarged integral.
Summing its exponential series gives the cover
estimate at fixed union with the same radial
variables. In particular no tests on the full
unoccupied Gaussian field have been inserted.

All these estimates use the same signed factors
before the two attachment sums. At fixed factors
the weights are independent of the exclusion signs
and of the cross parameters on the two circles.
Thus the subsequent numerical length estimates
apply with the same reductions of the strict margins.
In particular removing terms with a failed modulus
above $R_{\mathrm{w}}$, a hole modulus above $R_{\mathrm{h}}$,
a real coordinate in $\mathcal L$ above $R_{\mathrm{g}}$
in absolute value or an indicated class at least $H$
costs at most the enlarged row bound times
\begin{equation}\label{eq:amplitudeprice}
 \epsilon_{\mathrm{a}}=\max\Bigl\{
 \e^{-\sigma_{\mathrm{w}}R_{\mathrm{w}}^2},
 \e^{-\sigma_{\mathrm{h}}R_{\mathrm{h}}^2},
 \e^{-\sigma_T R_{\mathrm{g}}^2},
 \e^{-\min(\sigma_{\mathrm{r}},\sigma_{\mathrm{d}})\e^{2H}}
 \Bigr\}.
\end{equation}
Indeed each sum in \eqref{eq:fieldbudget} dominates
its largest term. On the union of the excluded events
$\exp(\mathcal U)\ge1/\epsilon_{\mathrm{a}}$, irrespective
of how many tests fail. Omit unused tests and their
prices, with zero cost if there are none.
A test is applied to an entire grouped integrand.
In particular keep the two evaluations in a scalar
subtraction together before testing that copy.

\paragraph{The total order of the Gaussian expansions.}

For a list $R$ with proximity components $R_a$ and
cross powers $k$, define
\[
 N(R,k)=|R|+\sum_{a<b} k_{ab}(1+\dist(R_a,R_b)).
\]
In each factor of \eqref{eq:signedgas} take the lists
of \eqref{eq:jointpowers} and the independent activities
of the division logarithms $\Delta_\tau$. Call their
total cost $N_0$, summing over the factors,
\[
 N_0=\sum_{i\in D}\biggl[
 N(P_{\xi,i},k_i)+N(S_{{\mathrm{rad}},i},l_i)
       +\sum_{\nu\ {\mathrm{in}\ division\ at}\ i}N(I_\nu,k^\nu)\biggr].
\]
The two main lists count a common cell twice. The
radial list is the actual one after the first filling.
Let $N_s$ count by the same rule $N(I_\nu,k^\nu)$
the activity copies of the restored logarithms
$\ell_\tau(a;b^0)-A_\tau(a)$, including those inside
the ordinary scalar exponentials. A subtraction uses
one list, with the same powers on its two evaluations.
Each repetition in an exponential uses a new list.
Neither count includes the separate vacuum.

Resolve the coefficients into these orders, retaining
the original supports and connected sign sums. With
some $\sigma_{\mathrm{G}}>0$ independent of volume, the
angular rows through two insertions still hold with
the additional weight
\begin{equation}\label{eq:orderweight}
             \exp\{\sigma_{\mathrm{G}}(N_0+N_s)\}.
\end{equation}
This holds jointly with \eqref{eq:fieldbudget} and the
failure and distance weights there at reduced rates.
Thus discarding $N_0+N_s\ge J_{\mathrm{G}}$ costs at most
$\exp(-\sigma_{\mathrm{G}}J_{\mathrm{G}})$ times the enlarged row.
The same price applies to the total cross degree alone
or if only the lists in $N_0$ are tested.
\textit{The two main lists.}
Choose the original link estimates with half the
available Cauchy rates, including in \eqref{eq:radialrange}.
For each positive power $k$ at component distance
$r\ge1$ and rate $c_R$ take $8\sigma_{\mathrm{G}}\le c_R$.
Then
\[
  \e^{-c_R k r+\sigma_{\mathrm{G}}k(1+r)}
       \le \e^{-3c_R k r/4},\qquad
  \sum_{k\ge1}\e^{-3c_R k r/4}\le C\e^{-c_R r/2}.
\]
The constant is uniform when $c_R$ times the proximity
radius is bounded below. A zero power has cost one.
The marked circles in \eqref{eq:jointmark} give exactly
these exponents. In particular a mixed variation of
$z_{ab}C_{ab}(a)$ still has one $z_{ab}$. No covariance
index is shifted by a connection derivative. For surplus
pairs, summing the logarithm of the optional factors
costs at most
\[
 C|R|\sup_y\sum_{y':\,\dist(y,y')\ge R_{\mathrm{prox}}}
                                 \e^{-c_R\dist(y,y')/2},
\]
by assigning each component pair a closest pair of
cells. This fits the fixed fluctuation cost and the
small radial allowance by the choice of $C_*'$ in
\eqref{eq:radialrange}. The first attachment bound
\eqref{eq:beforeradii} still sets aside the radial
weights until the list is fixed. With this order of
operations the main cell counts sum to at most $2|Y|$
by disjointness before the final forest fillings.
Choose $2\sigma_{\mathrm{G}}$ within the spare support rate.
For fixed original factors the weight is independent
of the exclusion graph.

\textit{The independent lists.}
On one logarithm term $\sum_\nu N(I_\nu,k^\nu)$
is bounded by a constant times $l_\tau$, counting
each covariance path with its power. This convention
is allowed in \eqref{eq:alignedrow} by the preceding
geometric sum, also for the surplus pairs. Use the
remaining occurrence reserve after \eqref{eq:fieldbudget}.
The division terms still have the row at a meeting
cell proved after \eqref{eq:excessmarked}. In the
spatial sum retain their individual supports and use
this row at the actual attachment. Exponentiating at
fixed occupied set alone would lose the paths.

To include $N_s$, attach to each restored logarithm
term a formal label $h$ equal to its cost. Give both
evaluations the same label. Labels add, also for
nonintegral distances. At fixed arguments put
\[
 |F|_+=\sum_h\e^{\sigma_{\mathrm{G}}h}|F_h|.
\]
This norm is submultiplicative by convolution, also
with independent absolute integrations on the factors.
The bound \eqref{eq:shortordinary} holds for $|V_Z|_+$
with a reduced length rate. Indeed on a logarithm
tree the aligned value cancels at each power and
conjugation at zero connection removes the odd angular
part at that power. The real covariance at zero is
invariant under conjugation for each cross parameter.
One can average the two evaluations by changing the
fluctuation coordinates before taking the modulus,
preserving their squared norms. The first radial and
second angular estimates now follow from the input
derivatives in \eqref{eq:alignedrow}. The deterministic
terms are left at degree zero. Long trees and the trees
meeting $E_*$ in the proof of Proposition~\ref{prop:unmarked}
use the separate absolute rows on the two evaluations.

At fixed union the optional factors satisfy
$1+|\exp(-V_Z)-1|_+\le\exp(|V_Z|_+)$, and each required
factor keeps $|V_Z|_+$ in front of this exponential.
For a differentiated factor use the same product rule
as in the distinguished cover with each modulus replaced
by this norm. Consequently the stability proof pays
the exponential only once, including all optional
scalar orders. The radial variables and their Cauchy
powers are common at fixed union. This proves the
claim first on finite lists and then by exhaustion of
the positive majorants. Summing the labels recovers
the original coefficients.

\needspace{7\baselineskip}
\subsubsection{Matching the local electronic coefficients}

For this comparison let $U,T$ be fixed, as well as the bulk
prescription, the windows and the cell side $n$. Use the
full comparison of Proposition~\ref{prop:lift} for the
scalar kernels at every even degree, with the corresponding
bulk anchored moment of order six from
Estimate~\ref{est:sector}. See Appendix~\ref{loc:D.1} for
the comparison and \eqref{eq:scalar} for the sum over scales.
For $s=2$ the bulk zeroth
moment may cost $C/g$ at this stage. Absolute upper
bounds alone would leave room for a
coefficient of degree six alternating in sign on successive
volumes. The quadratic and quartic tests would miss it.

Use the same auxiliary ranges throughout this comparison.
In particular take $R_b=C\log(2+2m)$ and the exceptional
reading radii $C(\log(2+2m)+r_j)$ with a common constant
for $d_u$ in its small compact interval, and fix all
associated short path cuts. These choices dominate the
required lower bounds in Section~\ref{loc:10.6} and increase the area
costs there by at most a fixed factor since
$m/2\le u_M\le2m$. Thus the absorption by $x_j^2$ and
the bad-bond cost still applies. A radius rounded from
$u_M$ itself could change at an integer threshold even
as $u_M$ converges. Keep the same local assignment rules,
paths and symmetry weights throughout.

\begin{lemma}\label{lem:localentry}
Under these comparison assumptions and the hypotheses of
Theorem~\ref{thm:angular}, the local unmarked coefficients
needed for the first wave have common limits on fixed patches
of the nominal mesh. For unequal cells take the distance of
these patches from the exceptional lines tending to infinity.
More generally, convergence to the corresponding local data
holds if the subdivision stabilizes in each fixed neighbourhood
in lifted coordinates. The comparison of electronic coefficients
below requires only the identified sites and hole sets.
Here one removes the field-independent vacuum and sums the
auxiliary white labels. The assertion includes the values
and local field derivatives through order four after the
first smoothing, for fixed choices of initial block ratio
and trial parameters. The radial centre $u=u_M$ has a
common limit $u_\infty$.

More precisely, \eqref{eq:radialimages} applies before
any of the cell comparisons. The following quantitative comparison
precedes the low integrations. Constants here may depend
on all fixed microscopic data. On two sides put
$N=\min(M,M')$, $\delta_N A=A_M-A_{M'}$ and
\[
 \mathcal H=[\omega_{\mathcal A}]
    \log\biggl(\sum_{\mathcal A'}\omega_{\mathcal A'}Z_{\mathcal A'}\biggr)
\]
as in Proposition~\ref{prop:restore}. Let $K_\alpha$
be the square of maximum-norm radius $\alpha N$ in original sites
in a common lift. Take identical stars with collars
in $K_{1/64}$ and exterior monomials in $K_{1/32}$.
Use \eqref{eq:fixedholes}, put $b_*=\sum_{\mathcal A}|B_a|$
and write
\[
  \mathcal E_s=\exp\biggl((1-2s)\sum_{\mathcal A}D_{a,0}^2
                          +F^{C'} b_*\biggr).
\]
The constrained costs agree on the lift. Without stars
retain only monomials meeting one prescribed site in
$K_{1/64}$. With a common reduction of $s$ and of the
tree rate, using the hole variables of \eqref{eq:holealgebra},
\[
 \sum_\gamma' R_+^{|\gamma|}
   \e^{\tau(\mathcal A,\gamma)/Q_T}
\mathfrak H_{8R_{\mathrm{inc}}}(\delta_N\mathcal H)_\gamma
\le Q_T\mathcal E_s\exp(-N^{1/4}/Q_T).
\]
Here and in the high estimates below one may take
$Q_T=\exp[(1+\ell_T)^C]$ for $N\ge Q_T^8$ in sites,
on the prescribed compact cold interval. The prime
denotes the indicated restrictions. In particular
there is a common plane series $\mathcal H_\infty$
on local arguments.

The same comparison at zero connection holds for the
coefficient of one or two distinct source letters
in $\mathcal H$, using the ordered hypotheses of
Proposition~\ref{prop:marked}. Insert the same physical
bilinears on the two lifts with bounded offsets,
multiplicities and coefficients, prescribed times and
centres in $K_{1/64}$. Include the marks in $\tau$,
even at coincidence. They supply a root even without
stars, so allow all monomials in the exterior box,
including the constant. With two letters this compares
the connected coefficient, with its contact.
\end{lemma}
\begin{proof}
\emph{The regular coefficients.}
For the high coefficients write $C_T$ for positive
costs and $c_T$ for rates with
$C_T,c_T^{-1}\le\exp[(1+\ell_T)^C]$, as in
Corollary~\ref{cor:radialimages}. Fixed powers,
sums over $O(1+\ell_T)$ widths and even products of
that many such costs satisfy it with a larger $C$.
One can absorb $(1+N)^p$ for fixed $p$ by halving
an image rate at cost $C_p(1+c_T^{-1})^{4p}$, by
maximizing in $N^{1/4}$. A factor $\exp(C_T)$ need
not satisfy the convention. We keep such expenses in
the exponent per selected label until interpolation.

Use original sites and the common time circle. At
degree $j\ge2$ the kernel before rescaling satisfies
\[
  \|H_{j,M}-\mathcal P_M H_{j,\infty}\|_{\mathrm{TV},anch}
      \le C^j T^{2-j}(MT)^{-6}\exp(-M^{1/4}/Q_T)
\]
by \eqref{eq:jointimages}, with $\mathcal P_M$
periodizing the relative spatial coordinates.
On lists in $K_{3/8}$ every nontrivial image uses
a displacement at least $M/4$ in some coordinate.
Use the weighted bulk variation of
Proposition~\ref{prop:weighinput} on the event of any
such displacement before projection. It gives the same
exponential there with at most $C^j T^{2-j}$ times a
factor $C_T$, including the two-leg cost $C(1+n_{\mathrm{end}}-h)$.
The same comparison applies to $S_0$ on the full grid,
including its local shift.

For $c_{2,M},\lambda_{4,M},u_M$ use
Corollary~\ref{cor:radialimages} directly. In particular
the low subtraction is included before estimating
the images.

\paragraph{Matching the white coordinates.}

First compare $M=N$ and $M'=kM$ for any positive
integer $k$. Use fixed windows and, for $S=MT$,
$N_a=\lceil C_* Sa\rceil$ with $C_*$ above the
Fourier diameter constant. On the second side take
$N'_a=kN_a$. Indeed $Sa$ is bounded below by the
window and volume assumptions, so both counts have
the required size and exceed the index diameters.
The phases use identical centres $Ml/N_a$ in site
units on a central lift, and $kS/N'_a=S/N_a$.
All translated copies on the larger torus remain
independent. At zero connection the restored answer
is independent of the counts. Complete the orthonormal
rows of Sections~\ref{loc:5} and~\ref{loc:7} to a unitary on the standard complex
variables in each harmonic. Opposite Fourier phases
give the conjugate inputs before the common root on
the two signs. Unused directions integrate to one.
This argument applies before taking any ratio, also
with a fixed electronic insertion. It would fail
for the conditioned good law alone.

On inputs and outputs in $K_{3/8}$ the difference
of a synthesis entry is $O_T(\exp(-c_T N^{1/4}))$.
In fact \eqref{eq:jointimages} compares the sampled
quadratic symbol with its bulk value uniformly.
For the static complement use the gap after the
low subtraction, and for the other roots take the
taper outside before using the bounded derivative
on the common branch, as in Proposition~\ref{prop:weighinput}.
On the subtracted region the lower bound in
Lemma~\ref{lem:split} is at least a power of
$T$. Elsewhere $|H_Q|$ is bounded below by a power
of $T$. Indeed the static plateau has the shift
$\mu_T\asymp T$, the first nonstatic frequency has
a fixed gap by \eqref{eq:thermalcost}, and the taper
mixes the band value with $g^{-1}$. The derivative of
the chosen root with the taper outside thus costs at
most a power of $T^{-1}$, also between the two nearby
symbols, for sufficiently large $N$. Fourier inversion
and the normalization $S/N_a$ have this same allowance.
The restricted bulk multiplier
of Proposition~\ref{prop:weighinput}
gives the periodized column. Round the centre to a
nearest site only for this estimate, keeping the
identical fractional phase on the interior chart.
The weighted inverse series in that proposition
pays all images travelling at least $N/4-O(1)$.
The filter uses just periodization. Summing a row
or column in this box costs at most $C_T(1+N)^2$,
absorbed by reducing $c_T$. The bound is independent
of $k$. In the following comparisons write
$E_N=\exp(-c_T N^{1/4})$, reducing the positive
constant finitely many times.

\paragraph{Small insertions.}

Take any subset of the prescribed stars and any
$E$ of failed columns with centres in $K_{1/8}$,
matched by their window and index. Use the subset
in $b_*$, put $e=|E|$ and consider
\[
 J_M(f,\phi,X)=
 \frac{\nu\big[\mathcal W\big(
       \tau_f(f+\sum_{a\in\mathcal A}\one_{B_a}\phi)
        +H_{I\setminus E}u+H_E X\big)\big]}{G(f)} .
\]
Here $u$ denotes the good variables and $f$ vanishes
on all holes, including inactive ones. Write $Z$ for
the independent signs of the individual hole values
and $X$. For $\max_j |Z_j|\le1$,
\[
 \|\log(J_M)\|_\bullet\le C_T(b_*+e),\qquad
 \|\delta_N\log(J)\|_\bullet\le C_T(b_*+e)E_N .
\]
Indeed in the ordinary logarithms only terms using
a prescribed slot or a deleted good coordinate remain.
Root at one such occurrence, using the integrated
column. There are at most $C_T(b_*+e)$ choices.
With all radii fixed as in Lemma~\ref{lem:good}, the
descendant row is bounded by $\Delta_+$ with a fixed
enlargement. Terms without good coordinates use
just one vertex. The connected sums admit a weight
on the distance from the root to every visited
position, including internal scalar slots and packet
centres. To bound the maximum distance use one tree
per scalar vertex and the synthesis segments, joining
at common good coordinates. The sum of their costs
dominates the fourth root of that maximum by
subadditivity. Proposition~\ref{prop:weighinput}
allows the weight at a small positive rate. For the
packet sums interpolate their positive bounds between
zero and the available rate so that the ordinary
upper bounds increase at most twofold. This only
changes a fixed base per slot.

Leaving $K_{1/4}$ through any input label costs
$C_T E_N$ per root by the path from the prescribed
occurrence. Inside, the laws, equality tests on
white indices and overlap coefficients agree.
For a vertex with such labels, discard internal
positions outside $K_{3/8}$ by the same path estimate.
Telescope the tensor and its incident segments inside,
using the column sum at the incoming label and row
sums at the other slots. At degree $s\ge4$ the scalar
tensor change costs $C_T E_N C^s T^{2-s}$ in anchored
variation by \eqref{eq:weightedscalar} and the bulk
image bound above. At degree two allow $C_T E_N$.
A changed segment costs $C_T E_N$ in either sum.
All unchanged slots keep the ordinary allowances
of Lemma~\ref{lem:good}. Thus after extracting
$C_T E_N$ the same degree series converges. Indeed
one lost column or row allowance costs at most a
fixed power of $1/T$ once, and the $s+1$ choices fit
a fixed enlargement of the radii. The changed vertex
divided by $E_N$ at half the rate therefore fits
the small descendant row $\Delta_+$ for
$N\ge Q_T^8$ after enlargement. Indeed one can
allow $\Delta_+\ge T^{3/4}$, and it suffices to
dominate $\log(C_T/\Delta_+)$ by $c_T N^{1/4}/2$.
Use the sum of the two absolute bounds elsewhere
and the spare activity multiplier to pay the choice
of vertex. A changed root itself costs at most $C_T$
after extraction. This proves both estimates and
the corresponding ones per specified exterior site
for $\log\bigl(G(f)\bigr)-\log\bigl(G(0)\bigr)$.

\paragraph{One ordered test on one or two prescribed sites.}

Let $D$ be a nonempty sublist of the physical letters.
At a small commuting field take the coefficient of
their product in the electronic numerator divided by
the unmarked numerator, denoted by $I_{D,M}$.
This is a moment. Use a single test vertex for the
entire ordered product throughout the normalized maps of
Lemma~\ref{lem:transport}. Keep every contraction
between them, including the prescribed order of two
operators at the same time. In the spatial weight
allow free travel between the prescribed centres only.
Write $\mathcal P_M$ for projection of all remaining
sites modulo $M$, with time unchanged. With
$r_*=C P T^{3/2}R_+$ in microscopic units, allowing
fixed enlargements before choosing $T$, we claim
\[
 \sum_{s\ge0} r_*^s
 \|(I_{D,M})_s-\mathcal P_M(I_{D,\infty})_s\|_{\mathrm{TV}}
        \le C_T\exp(-c_T M^{1/4}).
\]
Here $s$ counts commuting slots before synthesis.
The bulk series itself has bounded weighted variation
at this radius. No distance decay between the two
centres is used in this assertion.

At the ultraviolet step use distinct occurrences as
in \eqref{eq:orderedcontact} until the ordered contractions are made.
Grouping the prescribed occurrences as one vertex is
a rule for connectivity. The ordered minor still reads
the original list, including any intervening ordinary
occurrences. In a disconnected component disjoint
from the test the number of fields, including residual
ones, is even. Factoring it out has positive permutation
sign for whole vertices and its original internal order.
It cancels against the denominator. At order $q\ge1$
there are $q$ tree lines and at most $2q+2|D|$ survivors.
With any fixed required slot base the bound is
\[
 C(C'|U|)^q(q+1)^{q-1}/q!\le C(C''|U|)^q
\]
by Proposition~\ref{prop:uv}, also with its six
moments on the integrated displacements. Each test
offset has bounded cost and neither centre is integrated.
At $q=0$ retain the entire ordered test and its possible
contractions. In particular a pair and its adjoint can
have a scalar term. On lifts of small extent the local
jump agrees at every tie. The smooth remainder has the
image bound there by the time supremum in that lemma.
Use the common jump expansion following
\eqref{eq:minorsegment} on this ordered list.
The extra polynomial in $1+q$ fits the same geometric
sum with enlarged fixed base.

For the ordinary children anchor the output at the
incoming slot. Use the periodized bulk representative
plus the difference on the whole sector test.
Before the pairing cut the unmarked argument of
\eqref{eq:openimages} applies without the added
quartic. After the cut use both rows at $A=r_*$
and $u=0$. The error in the child norm is at most
$C_{H_1}v^2 e_j\rho_M$ even with a spatial weight.
For the unchanged factors this fits the strict child
allowance of Lemma~\ref{lem:transport} for small $U$.
The sum of the errors over all widths costs at most
$C_{H_1}v^2 S^{-6}\rho_M$.

To compare one normalized map first transport the
incoming error of unweighted norm $D_t$. By linearity
and the contraction its output costs at most $D_t$. On the projected bulk input
telescope one child, tree line or minor. The ordinary
determinant for quadratic absorption cancels. The
weighted bulk norm propagates by the same tree estimate
since all paths to the test are covered by the incoming
weight and the child and joining lengths. For the image
comparison lift the tree from the prescribed positions.
If its total paid length at exponent $1/4$ exceeds
$(M/10)^{1/4}$ spend half the rate to extract the error.
Otherwise each position is within $M/10$ of some
prescribed centre. The centres differ by at most
$N/32$ in maximum norm. Thus every chord spans less
than $M/3$ even across the two parts of the test
for large $M$. The same argument applies at the
ultraviolet step. It uses no inverse weight for the
separation of the two centres.

On short lifts use \eqref{eq:minorsegment} for the
images and the common density after
\eqref{eq:gridshellsupport} for the grid change.
The point estimate in the proof of \eqref{eq:jointimages}
keeps both slot powers. The total cost in a list of
$k$ supplied slots is at most $C(1+k)^{3/2}$ times
the relative error, including the linear number of
choices of a child or joining line. Use
fixed base enlargements on children and the strict
root multiplier $q+C/L'+2x'/L'<1$ of
Lemma~\ref{lem:transport} with its small ordinary
ratio $x'$. This also absorbs the choices on an
unbounded test degree. A scalar input passes unchanged.
Thus
\[
  D_{t/4}\le D_t+C_T\exp(-c_T M^{1/4}).
\]
A common rate suffices because the incoming error
is used without a weight. The last width has the
same estimate with no survivors. Summing over
$O(1+\ell_T)$ widths proves the claim.

\paragraph{A common test at arbitrary complex arguments.}

Allow $D$ also to be empty. Write $J_{D,M}$ for
$J_M$ with the ordered letters of $D$ in the numerator,
so $J_{\varnothing,M}=J_M$. Put
\[
  Y_*=\tau_f f+H_Iu,\qquad
  z=\tau_f\sum_a\one_{B_a}\phi+H_E X,\qquad
  v=z-H_Eu,\qquad Q_M=z^+S_0z^- .
\]
For arbitrary finite radii $R_j\ge0$ on the two
signs of the entries $Z_j$ use the sum of absolute
Taylor coefficients with these radii and the exterior
norm, denoted by $\|\cdot\|_{\bullet,R}$. Set
$A=e+|D|+\sum_j R_j$. We prove
\begin{equation}\label{eq:entirepatch}
 \|\e^{-Q_M}J_{D,M}\|_{\bullet,R}\le \exp(C_T A),
 \qquad
 \|\delta_N(\e^{-Q}J_D)\|_{\bullet,R}
             \le E_N\exp(C_T A) .
\end{equation}
The comparison of the entire series costs only
linear growth in the radii after removing the
known quadratic.

Normalize the fermions at $Y_*$ and the good
average at $G(f)$. Write $I_D^h$ for the ordered
test transported up to the cut, with $I_\varnothing^h=1$.
It is independent of the pair argument there. By
\eqref{eq:Zpair} the test in the normalized good average
is exactly
\[
 \exp\!\bigl((Y_*+v)^+S_0(Y_*+v)^-
                 -Y_*^+S_0Y_*^- -Q_M\bigr)
 \mathcal T^M_{[h,n_{\mathrm{end}})}
       \big(I_D^h\exp(v^+b+\bar b v^-)\big).
\]
Here the final output is scalar in the fermions.
The two factors use the same dummy coordinates.
No division at the shifted argument is involved.

Identify all selected sites, failed centres and
physical roots just for the spatial estimate.
The column sum of $v$ integrated in microscopic
units costs $C_T(e+\sum_j R_j)$, also with a path
from each selected input. The rows on $Y_*$ and
$H_Eu$ are bounded at the enlarged good radius.
In the scalar exponent each remaining term contains
one $z$ or $H_Eu$ and at most one $z$. Use its
integrated column and the two absolute sums of
$S_0$ to obtain cost $C_T A$ with paths.
The bare pair exponent has the same integrated
bound in the slot norm by the masked form estimate
in Proposition~\ref{prop:weighinput}, allowing
$C_T$ for summing the two sectors. The pre-cut
test costs $C_T$ for $D\ne\varnothing$ by the
ordered proof above stopped at $h$.
Use the product bound before antisymmetrization
and sum both Taylor factorials. Apply the normalized
maps to the product as one insertion. Finally
Lemma~\ref{lem:good} costs $\exp(Ck)$ for a monomial
on $k$ good coordinates, paid by the fixed enlargement
of their radii. This proves the first bound of
\eqref{eq:entirepatch} and absolute convergence at
every choice of radii.

\paragraph{Which changes retain the gain from the cut?}
On each torus first change only the electronic
children and lines in this test, leaving the good
law, synthesis and scalar exponent fixed. The
insertion is even, including the product of two
physical letters. By \eqref{eq:segmentprice} at unit
weights the change after the good average costs
\begin{equation}\label{eq:patcharray}
 Cg\,2^{-(n_{\mathrm{end}}-1-h)} S^{-6}\rho_M\exp(C_T A).
\end{equation}
Here $d_{n_{\mathrm{end}}-1}\asymp T$. Changing
$S_0$ to its periodized bulk representative in
the scalar exponent costs at most
$C_T A S^{-6}\rho_M\exp(C_T A)$ by
\eqref{eq:weightedscalar} and \eqref{eq:jointimages},
including the shift at zero frequency. This uses
the difference of the exponents once in the
exponential series. For nonempty $D$ also replace
$I_D^h$ by its projected bulk value. Its error is
$C_T E_N$ in integrated norm by the same pre-cut
comparison, so multiplication and contraction cost
at most $E_N\exp(C_T A)$ after enlargement. These
replacements leave the full spatial estimates
available on the remaining terms.

It remains to compare the two series made with
periodized electronic inputs. In each nonconstant
term every position has a path to the selected set.
For the insertion this follows from its initial
factors and the joining lines. In the normalized good
average each further monomial has an overlap path
to the test. An insertion equal to one gives exactly one
on both grids. If any position leaves $K_{1/4}$,
follow its path to the first selected input in
$K_{1/8}$. This costs at least $c N^{1/4}$ even with
the free jumps among roots. Spending half the rate
gives the second bound of \eqref{eq:entirepatch}
on these terms separately. For good descendants it
suffices to test the visible labels, since their
internal positions were treated above.

Inside this box match the ordered lists of positions,
sectors and good labels before integration. For any
periodized relative kernel a nonprincipal image has
one displacement of at least $M/2$ in some coordinate,
up to bounded rounding. Use this event before projecting
the bulk variation, spending part of its tree weight
once regardless of degree. For $I_D^h$ measure from
the prescribed sites, stopping before a free jump.
For residual minors use \eqref{eq:minorsegment} against
the common lifted matrix. The entry estimate used for
\eqref{eq:jointimages} extends to this box since
$|x+M\nu|_\infty\ge M|\nu|_\infty/2$ for $\nu\ne0$
and $|x|_\infty\le M/2$. Only the position lists
have been restricted. No inverse is taken with a
truncated covariance.

Telescope the remaining factors. A synthesis change
uses the matched row or column bound. A change in a
good descendant uses the estimate for small insertions.
A changed slot in an ordinary child is summed at the
enlarged degree base. Choices of contracted slots
fit the same reserves as in the ordered test above.
At degree $l$ in either initial exponential the
choice of one factor costs $l/l!$. Summing gives
at most $C_T A\exp(C_T A)$ times the image gain.
All fixed $C_T$ losses and the sum over widths
fit a reduced rate for $N\ge Q_T^8$. This proves
\eqref{eq:entirepatch}.

\paragraph{Differences of connected coefficients.}

To restore the quadratic use
\[
 \|Q_M\|_{\bullet,R}\le C_T\sum_j R_j^2,\qquad
 \|\delta_N Q\|_{\bullet,R}\le C_T E_N\sum_j R_j^2 .
\]
Indeed truncate the two columns and the intervening
kernel to $K_{3/8}$. A discarded path from the
selected inputs costs $C_T E_N$ in both absolute
matrix sums by the segment weights. Telescope inside
and use both sums to bound the quadratic form.

For physical data take radii $|\phi_z|+8R_{\mathrm{inc}}$
on both hole signs and $|X_i|+1$ on both white signs.
With $r$ physical letters put
\[
 w(S)=b_*+T\sum_a D_{a,0}^2+e+T\sum_i |X_i|^2+r .
\]
Then $A+\sum_j R_j^2\le C_T w(S)$ by the cell
estimate in Lemma~\ref{lem:spatial} and
$n^2(1+R_{\mathrm{inc}}^2)\le C_T$.
The binomial formula at these radii already pays
$\mathfrak H_{8R_{\mathrm{inc}}}$ and the white increment
circles in \eqref{eq:resolvedfailure}. Thus the
moment difference before integration costs at most
$\exp(-d_T N^{1/4}+C_T w(S))$ for some $d_T^{-1}\le C_T$
on every nonempty sublist. The empty difference
vanishes.

The same estimate holds for the cumulant difference,
with an enlarged $C_T$. To avoid a factorial loss
let $m,m'$ be the two moment series in square-zero
letters, including the prescribed marks, with constant
one. In particular with just two marks the coefficient
of $\log(m)$ is $m_{12}-m_1m_2$. A displacement
between their centres is charged in the weak bound
of Proposition~\ref{prop:marked} on this connected
coefficient. The free jump used on the product test
has served only for the unweighted difference.
Keep every inactive
hole at zero and the same white values and increments
on all sublists. Restriction to the common exterior
box sets all other variables to zero and thus commutes
with products. The coefficient on $S$ of
$m^{-1}=\exp(-\log(m))$ costs at most $\exp(C_T w(S))$.
Indeed the weak spatial bound at fixed white values
proved after \eqref{eq:resolvedfailure} retains a
tree on the labels by doubled traversal. Each unordered
partition occurs once in the exponential, since its
parts are disjoint and nonempty. Choose a minimizing
tree in each part and orient it toward its least label
in a fixed order. The components recover the partition,
including singletons. Dropping the forest restriction,
sum over a parent or no parent per vertex, at cost
$\prod_i(1+C_T w_i)$ by density, where $w_i=w(\{i\})$.
Indeed at any one site of the child, sum the edge
weight over all sites of possible parents using
disjointness of star sets and the packet density.
The number of child sites costs at most $C_T w_i$.
The product fits $\exp(C_T w(S))$. Multiply the
letters by $\exp(-C_T w_i)$ with a common enlarged
constant. Apply \eqref{eq:shortlog} with $z=d_T N^{1/4}$
when $2|S|\le z$, absorbing $2^{|S|+1}$ on undoing
the weights. Otherwise $2w(S)>z$ and the separate
weak bounds suffice after increasing $C_T$. Thus the
number of partitions produces no logarithmic loss
in the comparison length.

Interpolate this difference with the sum of the two
sharp pointwise cumulant bounds preceding the lattice
sum in \eqref{eq:resolvedfailure}. The two tree costs
are comparable since matched positions lie in
$K_{1/8}$ and any rounding to cells changes a distance
in cell units by at most a constant. Each edge costs
at least one. Use H\"older on the same exterior
and hole monomials. Apply the common star normalization
and the factors $\rho_{\mathrm{el}}$ of Proposition~\ref{prop:marked}
before interpolation. A fraction $\alpha_T>0$ of
the rough bound costs at most
\[
\tfrac s4\sum_a D_{a,0}^2+\tfrac18 F^{C'} b_*
                  +\tfrac s4\sum_i|X_i|^2+e+r
\]
in the exponent, including the loss of that fraction
of the sharp reserves. Indeed take
$\alpha_T=c s/(1+C_T+F^{C'}+L_T)$ with $C_T$ the
rough coefficient in the exponent enlarged to include
the fixed polynomial losses, and $c$ small. Thus
$\alpha_T\le1/2$ and $\alpha_T^{-1}$ still has the
stated temperature bound. The circles and lattice sum
after \eqref{eq:resolvedfailure} still have a Gaussian
margin, since the loss $s/4$ fits the explicit spare
quarter there. Their cost $\exp(P_2+C/s)$ is absorbed
per failure by the Gaussian tail. The point count
in the inverse forest has gained at most two labels.
We obtain the rows of \eqref{eq:failuregas} and their
marked versions with the extra factor
$\exp(-\alpha_T d_T N^{1/4})$, reducing the spare
exponents and the tree rate by fixed factors. In the
marked row one can use $L_T/2$ in place of $L_T$
in the cardinality estimate, keeping the same temporary
mark factors.

\paragraph{Removing the auxiliary restrictions.}

In the logarithms of Proposition~\ref{prop:restore}
telescope the products on common lists, with one
changed set. Its choice costs at most the sum of
the set sizes, covered by the spare exponential.
For either orientation of each unchanged factor
the same rooted majorant works after reducing the
rate by a fixed factor. Anchor at a prescribed mark,
a star or, without either, a specified exterior occurrence.
Undo at most two factors $\rho_{\mathrm{el}}$ at controlled cost
by Proposition~\ref{prop:marked}. The unmarked constant
vacuum is omitted. In particular a scalar carrying both
physical letters is retained.
For the high logarithm itself keep all failures
with centres in $K_{1/8}$. From a discarded label
follow a path to the first visible site, mark or star.
This path travels at least $cN$ in sites before
any free passage through a star. Converting to cells
costs at most a factor $C(n+1)^{1/4}$ in the inverse
rate. Thus the loss is $C_T\exp(-c_T N^{1/4})$ after
normalization by Propositions~\ref{prop:restore}
and~\ref{prop:marked}. The regular unmarked logarithm
uses the exterior estimate above. Reserve part of
the common tree rate also for the visible arguments
by doubled traversal. Equivalently interpolate the
unweighted difference with the separate weighted
bounds by Cauchy--Schwarz on the same monomials.
This proves the assertion at zero connection on
multiples, uniformly in the multiplier $k$.

For arbitrary sides compare each to their common
multiple $MM'$. On this side the two grids give
the same restored coefficients. Match identical
hole sets including the imposed zeros of the
exterior argument. Only the original sites of these
sets matter in the high integral. One may repeat
the cell partition of either smaller torus on its
multiple to apply the bounds, since the prescribed
patch is unchanged. For unequal cells use the
geometric bounds of Proposition~\ref{prop:rectentry}
on the high inputs alone. These use only the cell
diameters, areas and density, independently of the
wave calculation. Thus the triangle inequality gives
the stated rate for every pair. On a common finite
box the joint weighted absolute series norm is complete.
Passing along multiples and then exhausting the
monomials gives a consistent local plane limit with the
same estimate. It is holomorphic inside the increment
disks by absolute convergence.
Further zeros simply remove the corresponding exterior
terms. No extensive constant is compared.

\needspace{7\baselineskip}
\subsubsection{The low field and the first convolution}

From here on constants may again depend freely on
the fixed microscopic data. Each cell has fixed
finite dimension. In a fixed orthonormal frame of
its zero-average subspace,
the compressed kinetic inverse converges on patches
by uniform polynomial approximation to the reciprocal
on its common positive spectral interval at this mesh.
A fixed polynomial has finite range. This proves local
convergence of the extensions and kinetic coefficients
in Lemma~\ref{lem:localGaussian}. The massive radial
inverse follows by the same approximation after cutting
the exponentially small tails of its matrix in operator
norm, using $u_M\to u_\infty$. The bounds are uniform
on the small compact interval of radial centres.

\paragraph{A common amplitude cutoff.}

In \eqref{eq:amplitudeprice} use $R_{\mathrm{g}}=H$
for the occupied radial and fluctuation coordinates
and each auxiliary copy. The unmarked row loses at
most $C_{U,T,m}\exp(-\sigma_T H^2)$ without a volume
factor. Use the same estimate separately on the
subtracted scalar coefficients of the restored
ordinary logarithm before exponentiation. The white
variables of the high integral were treated separately.
By \eqref{eq:orderweight} the total order tail costs
$C_{U,T,m}\exp(-\sigma_{\mathrm{G}}J_{\mathrm{G}})$ even before
restricting the footprint. This includes the logarithm
copies inside the subtracted scalar terms. On a fixed
footprint the sum of absolute arguments in
\eqref{eq:division} is bounded.
The remaining input trees have spare degree weights,
the shift expansions a geometric tail, and distinct
inputs in a finite difference have bounded count there.
After the amplitude cut the scalar exponential series
converge uniformly on this patch. At fixed lengths
the lifted paths and incidence tests stabilize.
With the same integer cutoffs throughout the interval
of radial centres the remaining marginal densities
then converge in the fixed frames. Use common smooth
threshold profiles. The radial endpoint and the class
boundaries $r_j=\lceil\log(2+|x_j|)\rceil$ have zero
Gaussian measure. The minimizers and thresholds used
only in bounds are absent from the coefficients.
The estimates above and the third moment for
electronic links allow removal of all these cuts.
The remaining short quadratic has the comparison
\eqref{eq:deleted}.

\paragraph{The first convolution at fixed angular arguments.}

Fix a retained list at zero connection, including
the vortex integers and the charges $h_i$ in
\eqref{eq:firstprojection}. Keep the averaging sets
$V_i$ of that formula. For integration take a set $V$
containing their union and both ends of all bonds
of the actual form $H$ in \eqref{eq:incoming}. The
extra stencils are within $O(R)$ of the assigned
sites, so they fit the separated patches for this step.
The covariance of $\zeta_*|_V$ is
\[
 C_M=K^{-1}(\mathfrak f_0)_{V,V}
     -\sum_i v_i\one_{V_i}\one_{V_i}^{\mathsf T}
          \ \ge\ (c/K)I_V .
\]
The lower bound uses the second white field. The
polynomial \eqref{eq:wavepoly}, with its value at
zero and the common $C_A$, has convergent entries
at fixed range by Lemma~\ref{lem:fixedslope}.
Thus both $C_M$ and its inverse converge.

On each lifted patch the field $w_1+v_0(q)$ has
curl $2\pi q$ by \eqref{eq:wavesplit}. Choose a
fixed reference $t^\circ$ of this curl by routing
the plaquette integers to the boundary of an enclosing
square. Retain all enclosed charges needed for path
integrals. Equivalently on a patch with holes match
also the prescribed periods around its holes.
Write $w_1+v_0(q)=t^\circ+\nabla g$, normalizing
$g(a_i)=0$ on each component. The primitive uses
finite path sums. Denote by $F^\circ_{h,M}(y)$ the
Haar coefficient of \eqref{eq:firstprojection}
evaluated at bonds $t^\circ+\nabla y$ and their
relative angles modulo $2\pi$. Once the character
and vortex energy are removed the integral is
\begin{equation}\label{eq:fixedarguments}
 \e^{-\sum_i v_i h_i^2/2}
 \int_{\mathbb R^V} p_{C_M}(y-g)
    \exp\biggl(\ii\sum_i h_i y(a_i)\biggr)
                   F^\circ_{h,M}(y)\,\dd y ,
\end{equation}
where $p_C$ is the centred Gaussian density.
Indeed take $y=g+\zeta_*|_V$. Only endpoint values
enter the path differences. The phase at each
representative is unchanged by the normalization.
For fixed $y$ all lifted tests now have fixed
arguments. The fixed-angle comparison above applies
inside the Haar integrals, including the convergence
of finite stencil coefficients.

To bound the integral write $\zeta_*=Pz$ in full
standard normal coordinates and let $P_V$ be its
restriction in the output. For given $y$ use the
extension $Pz_y$, where
$z_y=P_V^*C_M^{-1}y$. It agrees on $V$ and has
$\|z_y\|^2=y^{\mathsf T}C_M^{-1}y$. Removal of the
independent averages only decreases the covariance
of the scaled gradient, so
$K\nabla PP^*\nabla^*\le\Gamma_0\le A^{-1}$.
Since $H\le(1-\eta)A$, we obtain
\[
 H[\sqrt K\,\nabla y]\le
              (1-\eta)y^{\mathsf T}C_M^{-1}y .
\]
Here only the bonds of $H$ are used. Extension by
zero need not give this inequality by the same
argument. The reference bonds and the translation
of the density add at most $C(1+|y|)$ in the
exponent for $g$ on a compact set. Every prescribed
exact derivative acts on the density alone, adding
a polynomial bounded uniformly there. The strict
gap leaves an integrable bound $C\exp(-c'|y|^2)$
on this patch. Apply dominated convergence to the
supremum of the differences on the compact set,
using uniform convergence there of the density
derivatives at fixed $y$. This proves local uniform
convergence through the stated orders without a
continuity assumption on the initial angular tests.

\paragraph{Removing the charge cutoff.}

For boundedly many projections with $|V_i|\le J$,
the weighted contribution with some $|h_i|>H_0$
is at most
\begin{equation}\label{eq:headcut}
 C_{\mathrm{patch}}\exp[-c H_0^2/(4KJ)] .
\end{equation}
Use half the exponent in \eqref{eq:whitesum} on
the first offending component and sum the remaining
Gaussian series with the polynomial weights.
This also covers any fixed additional powers at
conversion. Vortex integers instead obey
\eqref{eq:curls}. Together with the spare size
weights in Proposition~\ref{prop:entryone} and
the internal tails just proved at fixed footprint
this removes the remaining cuts.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{A neighbourhood growing with the smaller side}

The splitting parameter is determined by the translation invariant
part of the calculation. On a partition with exceptional lines
this means precisely the average in \eqref{eq:originaverage}.
The difference from that average remains in the physical
integral. There are two separate questions. How accurately do
the coefficients agree when the subdivisions agree near the
observations? How far from a centre can the calculation of a
quadratic coefficient at that centre read?

\begin{lemma}\label{lem:patches}
At fixed $U,T$ the invariant angular coefficients satisfy
\eqref{eq:angularrate} below for $D=N^{1/2}$, where
$N=\min(M,M')$ is now a length in electronic sites.
\end{lemma}
\begin{proof}
Identify the two roots by translation on the lifts. Suppose the subdivisions agree in a
square of radius $R$ in cells about the roots, with
$1\ll R\le\min(B,B')/8$. Identify each site by its
offset from the lower left corner of its rectangle.
The common patch can meet long rows, long columns
or both. Set $D_R=a_T R$, $H=R^{1/8}$ and write
$E_R=\exp(-c_T R^{1/4})$, reducing $c_T>0$ finitely
many times. Choose $a_T>0$ sufficiently small below.
For lifted supports of diameter at most $D_R$ all
fixed enlargements fit inside the middle quarter of
the square and inside $K_{1/64}$ in original sites.
Use the assignments following
Proposition~\ref{prop:rectentry}, matching the actual
Taylor slots after the white sums. Keep the angular
supremum after removing \eqref{eq:angularcost} with
the larger $u$ on good bonds and the smaller on
bad bonds. Changing to either endpoint costs at
most $\exp(C_T E_R|Y|)$ by \eqref{eq:radialimages}.
We will show
\begin{equation}\label{eq:rectanglepatch}
 \sum_{\substack{Y\ni i\\\operatorname{\sysr{diam}}Y\le D_R}}
  \e^{\kappa'_*|Y|} H_1^{t_Y}(1+\operatorname{\sysr{diam}}Y)^3
  \|z_M(Y)-z_{M'}(Y)\|_{\mathrm{ang}}\le C_T E_R .
\end{equation}
Here $i$ is the identified root. The constants are
independent of its position, the widths in the
patch and the two remainders at fixed $n$.
The sum includes the internal labels of
Proposition~\ref{prop:entryone}, with its $H_1$
and a reduced size exponent $\kappa'_*>0$.
Take differences before suprema. All exposed paths,
read sets, collars and occupied Gaussian sites belong
to the support with its prescribed enlargements.
The local priorities and proximity tests agree, as
do the angular domains of \eqref{eq:bondtests}.
A radius depending on a class uses the same class
on the two sides. If its whole ball is required in
the support, a ball extending beyond the patch cannot
occur in this sum. Internal sums not exposed in the
support will be compared separately.

For the invariant input take $D=N^{1/2}$,
$\Delta z=z^0_M-z^0_{M'}$, using $z$ itself on
equal cells. We retain the exponential estimate
\begin{equation}\label{eq:angularrate}
 \sup_i\sum_{\substack{Y\ni i\\ \operatorname{\sysr{diam}}Y\le D}}
   \e^{\kappa'_* |Y|} H_1^{t_Y}
(1+\operatorname{\sysr{diam}}Y)^3\|\Delta z(Y)\|_{\mathrm{ang}}
       \le C_T\exp(-c_T N^{1/4}).
\end{equation}
Indeed take $R=c_n N$ small enough to have nominal
squares throughout both patches at $o$, with arbitrary
origins for equal cells. Then $D\le D_R$ for large
$N$. Apply \eqref{eq:rectanglepatch} before averaging,
pairing each offset and rotation. The preimage count
of \eqref{eq:originaverage} cancels the multiplicity
and the equal-cell average leaves the input unchanged.

\paragraph{The electronic arrays.}

Use the weighted high comparison of
Lemma~\ref{lem:localentry} on the patch at fixed
arguments, including the unit increments
$\Delta'$ of \eqref{eq:fixedholes}. It gives
$C_T\exp(-c_T N^{1/4})$ times the common hole
allowance on the entire series, before the submean
integral and the shape sum in Proposition~\ref{prop:starrow}.
With no stars use the regular nonconstant series
rooted at a prescribed slot.
The synthesis origin may be placed at the common fine
root on either torus by the restored identity. The
comparison through a common multiple in that lemma
keeps actual hole sites and their collars. In particular
one need not extend the subdivision of one torus
by that of the other outside the matched box.

We check also the separate tuples used for the short
exponentials. The residual static quadratic, the
filtered quartic and its full high contraction have
anchored differences $O_T(E_R)$ on the patch.
Indeed compare through a common multiple as in
Lemma~\ref{lem:localentry}, using matched grids for
each pair. A discarded segment leaving $K_{1/4}$
costs $C_T\exp(-c_T N^{1/4})$ by the vertex and
segment weights, with one prescribed external
occurrence in $K_{1/32}$.
In the remaining product telescope one scalar kernel,
filter or high column, using the two sums there.
For the contraction use the product of the two
syntheses summed over the same white coordinate,
with no truncation of its variance, hence independent
of the counts on the common multiple. Both absolute
sums are bounded at this mesh. Any further mass
adjustments cost $O_T(E_R)$ by \eqref{eq:radialimages}.
Each tuple has boundedly many segments. Inside the common window, summing over the
endpoint and white indices of a changed segment costs
at most a fixed power of $N$ times its uniform
exponential error, independently of the common
multiple. The remaining factors use their absolute
rows. This argument also
covers free relative positions in a collapsed
diagonal subtraction. For the cubic diameter weight
take the geometric mean of the exponential error
and the two separate sixth-moment bounds, still
giving $O_T(E_R)$. Thus one may take the difference
of the regular remainder
after the very same subtractions, retaining its
exterior degree margin. On a short stencil a changed
tuple in the exponent costs $C_T E_R$ at bounded
saturation, with the corresponding differential bounds
of Section~\ref{loc:10.6}. Keep the two differences of the original
quartic for every unchanged short estimate.

\paragraph{The Gaussian arrays and the real domains.}

Apply \eqref{eq:amplitudeprice} with cutoff $H$ to
the occupied radial variables and each real fluctuation
copy, using the same cutoff on both evaluations of
a subtraction. One may cut the Euclidean norm per
cell instead, by the same squared-norm majorant in
\eqref{eq:fieldbudget}, with a fixed change of rate.
This preserves rotations and conjugation. The total
cost is $C_T\exp(-c_T H^2)$ including all copies
inside scalar exponentials. No cutoff on the
unoccupied Gaussian field is permitted here.

On this patch all kinetic, radial and extension
blocks used in \eqref{eq:jointpowers} and the local
exponents have differences bounded by
\[
 C_T E_R\e^{-c_T\dist(i,j)} .
\]
For clarity, freeze the bulk mass parameters first.
In the cell frames of Proposition~\ref{prop:rectentry}
each finite-range positive matrix to invert has
spectrum in $[a_*,b_T]\subset(0,\infty)$ with
$a_*$ fixed before choosing $a_T$. Use
$b_T^{-1}\sum_{p\ge0}(I-A/b_T)^p$ for its inverse.
Terms up to $c_T R$ agree for endpoints in the
middle half by finite range. In fact the two
polynomials use identical cell frames, site counts,
$Q$ and interface squares, including those on extra
sites. The remaining geometric sums cost $C_T\e^{-c_T R}$.
Combining this with the individual off-diagonal
bounds preserves a fraction of both rates.
This applies to the constrained kinetic and
massive inverses, and to the ambient massive inverse
for the radial covariance. For the extensions and
minima use the bump formulas of Lemma~\ref{lem:localGaussian}
with the corresponding local precision. Changing
$\lambda_4,u,D_u$ costs $C_T E_R$ by the mass
comparison and differentiation of the plane integral.
The resolvent identity between equal-geometry inverses
keeps exponential decay by convolution. This proves
the block estimate, also on the local difference
stencils. The kinetic chords use the same estimate
on their endpoints, including the allocation terms
of \eqref{eq:transportallocation}.

On a fixed list use a real parameter $t\in[0,1]$.
Interpolate the regular and exceptional electronic
arrays at fixed arguments, and the elementary blocks
and scalar parameters in the already localized formulas.
Apply the conventions before Lemma~\ref{lem:patchanalytic},
with real products throughout and with the current
parameters in every subtraction. In particular use
the same $u(t)$ in both evaluations of an ordinary
tree. Use $d^2=b_{\mathrm{cell}}^2 u(t)$ and the corresponding
Wick coefficients. The endpoints are the two original
calculations. Only the localized formulas are needed
between them.

Keep the real radial coordinates $x$ fixed.
The classes $r_i$ and all the integer
radii fixed before Lemma~\ref{lem:localentry} then
have no variation. Use the same smooth ordinary radial
profile in $x/\sqrt u$. On a reached exceptional
site extend the product of its domain indicator and
Jacobian by $(1+x/\sqrt u)_+$. The unused ordinary
complement is still $\varphi_i-1$ on the full line.
No moving boundary mass is produced. Indeed the
positive part and the truncation at $3/2$ are
Lipschitz, with almost everywhere derivatives bounded
by $C_T E_R(1+|x|)$ along the segment. Where the
positive part and its derivative vanish discard the
term. Elsewhere $x\ge-\sqrt{u(t)}$ at every such
site. Use this same real $u(t)$ for the comparison
of energies on the first geometry, with its exact
massive minimum at the interpolated parameters.
The estimates on the low fields in Sections~\ref{loc:9}--\ref{loc:12} are
uniform on this small compact interval. They use
the algebra of the Wick polynomial, the parameter
bounds and the reference minimum, independently of
the microscopic equation determining $u$. In particular
the lower endpoint in the radial return estimate is
respected. The electronic coefficients are already
separate arrays. Their mass subtractions were formed
before interpolation.

\paragraph{Bounds along the segment.}

We give details of stability since a bound exponential
in the area of the comparison patch would not suffice.
Put $\varepsilon_R=C_T E_R(1+H)^8$ with an adjustable
fixed constant.
\begin{enumerate}
\item On either family of occupied Gaussian circles
use the linear interpolation of the actual restricted
covariances, including in every logarithm copy. The
difference from the real reference just described,
continued with the same cross parameters, and the
derivative of the interpolated covariance have operator
norm at most $C_T E_R$ in its fixed whitened frame.
Indeed the absolute block sums retain exponential
decay after paying the circle radii. For the mass
variation use the weighted resolvent estimate with
the original column rates reduced by a fixed fraction.
For the boundary part alone the circle radii
cost at most $\exp(C_T D_R)$ on each block,
since both occupied sites are in the small patch.
Take $a_T$ so small that this uses at most half
the rate in $\exp(-c_T R)$, before taking the
weaker bound $E_R$. Whitening costs $C_T$,
uniformly on restrictions. Invert on the same branch
as in Lemma~\ref{lem:constrainedmarks}. On $p$ occupied
cells the trace and the quadratic insertion in the
density cost at most $C_T E_R p(1+H^2)$, since the
dimension is at most $C_T p$. Integration along the
straight segment from the reference covariance gives
a multiplier at most $\exp(\varepsilon_R p)$, and
differentiation of the actual interpolant adds at most
$\varepsilon_R p$. These are bounds before extracting
the powers. There is no cost involving the number of
unused cells. The sum of the $p$'s is bounded by
$N_0+N_s$ of \eqref{eq:orderweight}.
\item For a bounded stationary tree telescope its
links and coefficients. One change costs $C_T E_R$
with the old link decay at a reduced rate. A change
in a bounded input costs $C_T E_R(1+H)$.
The choice of a link or leaf is paid by the vertex
reserve, also with four further formal input derivatives.
For an unexposed internal sum on a switched face
compare the two complete tree sums, setting all other
inputs to zero. A tree leaving the common region of
matching rectangles of radius $R/2$ has a path
of length at least $R/4$. Spend a fraction of its length
weight and sum the remaining tree. For a tree inside
use the block comparison there, taking the common
region smaller initially to leave a buffer. For the
unexpanded base of a smooth read one can therefore
interpolate the two complete partial means directly.
For a selected vector compare its exposed tree with
the same marked leaves. A tail given by a complete
sum minus a short sum obeys the corresponding estimate
by subtraction. No path used just in this estimate
changes an absence test.

The retained linear means and the massive columns
have the same variation bound in the stencil norms,
using $|x|\le H$. An omitted column keeps its decay
from the missed ball, also after extracting the
factor $C_T E_R$, by choosing the ball constant
for the reduced rate. Keep the original $u^{-2}$
shift disks with fixed spare fractions as in
Lemma~\ref{lem:patchanalytic}. In an actual retained
kinetic, mass or Wick exponent the error from the
reference and the absolute first variation cost at
most $\varepsilon_R$ per centre by \eqref{eq:localjet},
including on these disks. This follows also directly
by differentiating the polynomial of degree at most
four on the cutoff. Thus the real completion, radial
gap and angular allowance are those of the reference,
with a factor at most $\exp(C\varepsilon_R)$ per
retained centre. In the tails the anchor of \eqref{eq:tailanchor}
remains available under variation. Indeed on the physical
domain outside $I$ we have
\[
  x_j-\hat x_j=\bigl(x_j-\sqrt{u(t)}/2\bigr)_+ .
\]
Its derivative can contribute almost everywhere only on the radial
exception. In $I$ we have $\hat x_j=-\sqrt{u(t)}$ and the site
already belongs to $A$. Thus one can sum the ordered lists
with one changed factor by the second row of \eqref{eq:tailmarked}.
Use \eqref{eq:excessdifference} on the same two arguments so
that the zero-column term still cancels. The geometric sums in
\eqref{eq:excessmarked} pay the choice of column.
\item On a bounded shift ball a change in $H_i-1$
costs at most $\varepsilon_R$ times the reference
exponential in modulus, by integrating the polynomial
variation above. Its single-cell norm thus costs
$C\varepsilon_R$ by Lemma~\ref{lem:localwick}.
For the unchanged part keep the small norm of
$H_i-1$ itself. This distinction prevents a fixed
factor per ordinary vertex. Cauchy expansion on the
same ball gives the original degree weights.
Consequently the proof of \eqref{eq:alignedrow} works
with $\epsilon_d+O(\varepsilon_R)$ on these inputs
and a single differentiated factor costing
$C_T\varepsilon_R$ with the reduced length weights.
If the derivative hits a density use the first item.
For the division logarithm both terms retain the
same powers and the actual hit test. In the restored
logarithm the subtraction at alignment is made at
each $t$, and the cell cutoff preserves the conjugation
cancellation. Thus \eqref{eq:shortordinary} still
applies on the ordinary domains. For a derivative
use the distinguished cover following
\eqref{eq:excessmarked}, allowing loss of the small
factor at that support alone. This includes the
ordinary Jacobian, since $1+x/\sqrt u$ is bounded
away from zero there. A derivative on a radial
partition factor is supported in its transition,
where the same ordinary or exceptional estimate
applies. At an exceptional Jacobian use its absolute
derivative without division.
\item For a smooth read the differentiated switch
formula retains the original distinct sites. A
change of one vector keeps its marked leaves.
A change of the base costs one more differential
and $C_T E_R(1+H)$ in strong norm. The two
distance counts in \eqref{eq:switchcost} and the
proof of \eqref{eq:markedread} absorb the placements,
also on a repeated saturated slot. In a short
exponential use the tuple comparison above if its
coefficient changes. Every other short factor retains
its original gain. The two endpoint short exponents
at any common real arguments obey the same gradient
bound, so their convex combination does too. The
tests on a partial mean use that very mean for
\eqref{eq:manythreshold}. The linear and bounded
column estimates there hold uniformly for the
interpolated means.

On a hole only the restricted extension of $w$ on
$K_a$ and the real fluctuation remain, by the
plateau cancellation. The difference of the mean
from the reference and its derivative are bounded
by $C_T E_R(1+H)$ also in the small complex
angle disks. The protected tests imply the reference
tests with a relaxation tending to zero. Use a quarter
of the simultaneous increment allowance for the
change, a quarter for the normalized derivative
direction and the rest for the angle integral, as in
Lemma~\ref{lem:patchreal}. The cutoff on $K_a$ is
independent of $\gamma$ and common to that star.
For a change of the coefficient at fixed field
use the electronic difference estimate above inside
this same integral. Thus Proposition~\ref{prop:starrow}
gives a single extra factor $C_T\exp(-c_T N^{1/4})$
for this change. The other parts of a star partition
keep their integrated bounds, by the product of the
reference tilts. The supremum over angles never
precedes the common submean estimate on the series.
\end{enumerate}

These estimates use the fixed labels even at zeros
of their factors. In particular the unvaried
electronic arrays along the segment obey the original
absolute estimates by convexity on their common
arguments, keeping the small residual after subtraction.
All reference bounds just used admit the fixed
reductions of rates at the initial choice of parameters.
The extra factors $\exp(C\varepsilon_R p)$ fit the
size and order reserves for large $R$ at fixed mesh.
The number of possible differentiated centres is
paid by the size weight, and the number of terms in
a tree, ordered list or scalar exponential by its
degree reserve or the differentiated exponential
series. For a changed star block use its own rooted
row before attaching it. More explicitly, give the
one distinguished factor the inverse of its gain
in $R$ and an additional fixed small constant
depending on $T$ so its row again fits the attachment
thresholds. The two sums in \eqref{eq:jointmark}
and the signed grouping \eqref{eq:signedgas} then
apply, with no free root to sum. A polynomial in
the total occupied size still fits the spare
exponential. Integrating the first variation and
restoring the amplitude tails therefore costs
\[
 C_T\big(E_R(1+H)^8+\e^{-c_T H^2}
                   +\e^{-c_T N^{1/4}}\big)\le C_T\e^{-c_T' R^{1/4}}.
\]
Indeed a single varied factor incurs at most
$\varepsilon_R$ or the electronic comparison cost,
and the unvaried factors use the enlarged rows.
This proves \eqref{eq:rectanglepatch} and hence
\eqref{eq:angularrate}. Only absolute
continuity in $t$ was used at the radial truncations.
\end{proof}

\needspace{7\baselineskip}
\subsubsection{Dependence on the first scales}

\begin{proposition}\label{prop:prefix}
Use a common ratio $l$, trial $K$ and trial sequence in the
half ball $\|\mu\|_\theta\le r/2$ in the proof of
Proposition~\ref{prop:stiffsolve}. Put
\[
 J=\max\{j:\ell_{j+1}\le N^{1/4}\},\qquad
 P=\lfloor N^{1/16}\rfloor .
\]
For $N$ sufficiently large and $1\le j\le J$,
\begin{equation}\label{eq:prefixrate}
 |J_j^{M}-J_j^{M'}|+\ell_{j+1}^2|a_j^{M}-a_j^{M'}|
                       \le C_T\theta^{j-1}\e^{-c_T P}.
\end{equation}
\end{proposition}
\begin{proof}
The letter $a_j$ refers to the scalar per centre. The two
terminal indices exceed $J$ at fixed mesh. We compare only
the invariant calculation. We count the number of cells in
an entering angular coefficient. We do not need an exponential
moment of the diameter of that coefficient.

\paragraph{Matching the local data by degree.}

Use one complex variable $v$ on both tori. On side
$M$ alone replace each of the following data $a$ by
\begin{equation}\label{eq:matchdegree}
 a_{M'}+v^{h}(a_M-a_{M'}),\qquad h=P+1 .
\end{equation}
Use the invariant angular coefficients of diameter
at most $D$, the scalar $u$ in the bare exponent
\eqref{eq:exactdebt} and the path coefficients through
length $D$, including the short image correction.
For each small angular label match the shortest
displacements from a site, with all translates
and symmetry images. Leave larger labels unchanged.
Use the equal-cell reference of side $B$ also when
$r_0>0$ by Corollary~\ref{cor:lineangular}. Extra
chords are tagged and absent from the invariant
calculation. The matrix $A$, $\Delta_R$, boxes and
deletion rule are common. Keep $\mu_{\mathrm{w}}$ independent
of the change of $u$.

On both sides count each selected occurrence once.
\begin{itemize}
\item Multiply each entering angular factor by $v^{|Y|}$.
Keep the deletion exponential, the internal tests
and the plaquette assignments with their owners.
\item Multiply each selected path correction of
length $j'$ by $v^{1+j'}$, including the long
chords and the path terms of $I_{B,R}$. Give
each other selected edge or box
correction, including the $\Delta_R$ terms,
and each selected $g-1$ a factor $v$.
\item Replace every prescribed trial scalar $\mu_k$
by $v\mu_k$, including $\mu_{\mathrm{w}}=\mu_1$. Compute
all vacuum increments, empty alternatives and
subtractions from these modified inputs. In particular
there is no additional factor on propagation of an
old component or on a conversion.
\end{itemize}
At $v=1$ these are the two original calculations.
Below degree $h$ the small data coincide. We check
a common disk $|v|\le1+\epsilon_T<3/2$. In particular
$\|v\mu\|_\theta\le3r/4$, so the trials stay inside the
original forward ball.
Use the spare size exponent in the angular row and part of
the path decay. A changed angular coefficient costs at most
$2(1+\epsilon_T)^h C_T\exp(-c_T N^{1/4})$ in the reduced
row by \eqref{eq:angularrate}. Its cubic diameter weight
and the factors $H_1^{t_Y}$ are still available. Each such
row is arbitrarily small for large $N$.
For paths the image differences
are $O_T(\exp(-c_T N))$ by Lemma~\ref{lem:fixedslope}
since $D=o(B),o(B')$. They remain negligible even
after the degree weights and an exponential in length.

The coefficient of the bare exponent can now be complex.
By \eqref{eq:radialimages} its change from $u_M$ is
$O_T(\exp(-c_T' N^{1/4}))$ on the disk. In the proof
of Proposition~\ref{prop:entrydebt} keep the common
real angular allowance and $u_M$ in the positive
quadratic budgets. Use the still positive real part of the new
coefficient multiplying $A_{\mathrm{del}}-D_{\mathrm{extra}}$ and its modulus in $|\e^y-1|\le |y|\e^{|y|}$
on the selected corrections. All changes fit the strict
margin in \eqref{eq:incoming}. The stiffness insertion
uses $v\mu_{\mathrm{w}}$ throughout. The isolated linear stiffness and
empty-site terms still cancel to first order in
the remainder by \eqref{eq:rawsingle}. The same
holds at the first integration by \eqref{eq:vacchange}.
Multiplying the two singleton alternatives by
independent weights could destroy this cancellation.

On this disk the uniform bounds are
\[
 |J_j(v)|+\ell_{j+1}^2|a_j(v)|\le C_T\theta^{j-1},
 \qquad 1\le j\le J .
\]
Use Proposition~\ref{prop:allBstep} in the forward
induction of Proposition~\ref{prop:stiffsolve}.
Its estimate of the marked row is applied only to
the generated delays. The changes above use the
strict margins before its first tree estimate.
At the next step the unchanged linear norm is at
most $1/2$, the ordinary nonlinear bound is quadratic
and the conversion costs $C_L e_m/\ell_1$ there,
then $C_L e_m/\ell_j$ from step $j$.
This gives the induction in $\theta$. The vacuum
bound uses the trace and the assigned singleton
row with its factor $\ell_j^{-2}$. The linear
symmetries used for Taylor cancellations persist
on the disk. The absolute rows give normal
convergence in its interior.

\paragraph{Agreement of the low degrees.}
Fix a coefficient of degree $p\le P$. Every selected input has
positive degree. An angular factor needs at most $C_L |Y|$
initial centres and its occupied sites. A path needs at most
$C_L$ times its length plus one. The bad bonds and plaquettes
already have owners. A term from an empty site has positive
degree since its scalar vanishes at $v=0$. Hence a group of
degree $p$ has at most $C_L p$ centres. Even when $Y$ has
widely separated pieces, their number is included in this count.

At the next step each input assignment is a subset
of its previous centres. Proximity mergers take
unions. The only additional centres arise from
new marginal or empty inputs, each of positive
degree. A coefficient of a vacuum multiplier with
positive degree uses the sum of the degrees of its
scalar factors. Its constant term on an occupied
set is one. In \eqref{eq:rawsingle} the singleton
uses its own centre also for the subtracted terms.
In particular a constant evaluation $S_x(0)$ or
a Hessian at $x$ uses old inputs assigned to that
very $x$. These facts propagate both absence of
degree zero and the bound $C_L p$ on the number
of centres by addition of degrees. For a delayed
family count all its centres together. Before
conversion a proximity component alone need not
contain the whole family.

Here is an explicit bound on the region needed
for the scalar calculation. At any one level of
a history of degree $p$ there are at most $p$
positive-degree inputs, counting also the branches
used to compute scalar multipliers. Their total
number of centres is at most $C_L p$ by the same
addition rule. Within an old component every
centre is within $\ell_{k+1}/8$ of its assignment.
For an entry group consisting of one local component, its centres
are joined by proximity, so their diameter is bounded by
$C_L p\ell_1$. If there are several components, the link keeps
the diameter of the entire assigned group on its original lift.
The local readings are within $C_L\ell_1$ of its centres.
A permanent link never enters $J_j$ or $a_j$. For a delayed
link to enter either coefficient it must have converted by
step $j$. Conversion requires \emph{every} original length
to be at most the receiving length. Consequently the centres
of every initial angular factor contributing to this scalar
are within $C_L p\ell_{j+1}$ of each other. In particular
this excludes a distant singleton joined to a nearby one by
a coefficient with just two arguments. Counting arguments
alone without the conversion condition would fail for that
example.

Connect each scalar factor in a vacuum exponential at the centre
where it is used, writing $|S|a_k=\sum_{x\in S}a_k$.
The inequalities just proved, the displacement bound for the
assignments and \eqref{eq:readseparation} give a connected
set of readings back to the test centre. Even allowing
$C_L p^2$ joins per level, their radius is at most
\[
 C_L p^2\sum_{k\le j+1}\ell_k
       \le C'_L p^2\ell_{j+1}\le C'_L N^{3/8}=o(D).
\]
Here one can connect each of the at most $C_Lp$ initial
centres in a group directly to a representative at the cost
just bounded. At subsequent levels proximity jumps cost at
most $s\ell_{k+1}$ and the original links are already included.
All angular labels on this branch thus fit the matching test.
The same reasoning applies to a scalar used in an empty
alternative, since it is calculated at that same site.

In particular all tests fit in the short chart of both tori for large $N$. The range
of the last covariance fits as well. Thus all lift
decisions agree. Permanent inputs never enter a scalar
branch. The finite-range polynomials
\eqref{eq:wavepoly} coincide on this lift and
$B^{-2}\sum_{p'\ne0} E_k(p')$ is exactly the same
on both sides by \eqref{eq:tracecell}, since their
ranges fit and $E_k(0)=0$.

The relative angular projections now have the
same arguments on both sides, as in
\eqref{eq:fixedarguments}. The local covariance
restrictions, including singular ones at later
steps, give identical laws. The current used in
a rewriting is determined on its finite square.
Keep the local phase of \eqref{eq:transchar} and
use only the common Haar translation for its
mean, as in \eqref{eq:transwave}.
There is no global neutrality restriction on a
partial list. This proves equality coefficientwise,
with the same assignments and symmetry averages.
Unbounded endpoint charges cause no additional
cut here since the local integrals agree for
each charge and the charge sums converge absolutely.
The coefficients through degree $P$ coincide. Cauchy's formula
on $|v|=1+\epsilon_T/2$ bounds each tail at one by
$C_T\theta^{j-1}(1+\epsilon_T/2)^{-P}$ as asserted.
\end{proof}

\begin{corollary}\label{cor:bulkK}
There is a common $K_\infty$ such that
$|\log(K_M/K_\infty)|\le C_{U,T,l} M^{-b}$ for some $b>0$
and all sufficiently large integer sides.
\end{corollary}
\begin{proof}
At fixed $K$ stop the backward sum at $J$ and set all later
trial coordinates to zero. This map on the first $J$ scalars
has contraction constant at most $1/2$ in the $\theta$ norm.
The forward computation to $j$ uses only that prefix.
By \eqref{eq:prefixrate} the two stopped maps differ there by
$C_T\e^{-c_T P}\sum_{a\ge0}\theta^a$. Their fixed points
differ by at most twice this quantity.

To compare with either full solution use $\theta'=7/8$.
The argument of Proposition~\ref{prop:stiffsolve} applies to
this norm as well. Choose the smallness constants for both
weights at the outset. The full fixed point projected to the
first $J$ coordinates has a residual bounded by
\[
 C_L\epsilon_{\mathrm{in}}\max_{k\le J}
       (\theta')^{1-k}\sum_{j>J}\theta^{j-1}
       \le C_L'\epsilon_{\mathrm{in}}(\theta/\theta')^J .
\]
Indeed only the later summands are missing. Both projected and
stopped solutions lie in the contraction ball for $\theta'$.
Thus their first coordinates differ by at most twice this bound.
Use the lower difference quotient $1/2$ of
Proposition~\ref{prop:transverseK} in a common interval about
$2u_\infty$, including the change in $\log(u)$ from
\eqref{eq:radialimages}. We obtain
\[
 |\log(K_M)-\log(K_{M'})|
 \le C_T(\e^{-c_T P}+(\theta/\theta')^J+ \e^{-c_T N^{1/4}}).
\]
Since $J\ge(\log(N))/(4\log(l))-2$, the Cauchy criterion gives
the claim with
\[
 b=\frac{\log(\theta'/\theta)}{4\log(l)}.
\]
\end{proof}

\needspace{7\baselineskip}

\subsection{Convergence of the multiscale expansion}\label{loc:15.6}

Two volumes chosen independently need not have common divisors
or identical partitions near a specified origin. What matters
for the scalar equation is the invariant input. An origin in
the middle of a largest gap between exceptional lines has a
neighbourhood of radius at least $cB/n$ containing only nominal
cells. This radius goes to infinity at fixed $U,T$.

\begin{lemma}\label{lem:depth}
At fixed trial parameters the invariant scalar coefficients have
common limits at every fixed depth. The corresponding stiffnesses
satisfy $|\log(K_M/K_\infty)|\le C_{U,T,l} M^{-b}$ with
$b=\log(7/6)/(4\log(l))>0$.
\end{lemma}
\begin{proof}
Let $N'=\min(M,M')$. Compare the two computations through
$\ell_{J+1}\le (N')^{1/4}$, taking $J$ maximal.
Lemma~\ref{lem:patches} first compares the integrated data
on matching rectangles. Proposition~\ref{prop:prefix} counts
the initial cells and path lengths in a contribution to a
scalar. A distant component can enter this scalar only after
its whole link has converted. Through degree
$\lfloor(N')^{1/16}\rfloor$ the readings are therefore within
$O_L((N')^{3/8})$ of the centre. This is the reason a local
comparison suffices. The resulting bound \eqref{eq:prefixrate}
gives convergence at fixed depth. The tail of the backward
sum is small in the weaker norm of weight $7/8$. Comparing
the two fixed points in that norm and then using the slope
of $f_M$ gives the stated power by Corollary~\ref{cor:bulkK}.
\end{proof}

\paragraph{The last integration.}

We write the estimates first for equal cells. For unequal
cells we include the additional scalar
$\exp(\sum_{k=1}^{k_*-1}\sum_x s_{k,x})$, the defect families and
the area bound $n^2l^8$ in place of $l^8$ as in
Section~\ref{loc:15.4}.

Put $\ell_*=\ell_{k_*}$, $D_M=c_\nabla K_M$. Equations
\eqref{eq:liftedwave}, \eqref{eq:wavesplit} and
\eqref{eq:pointvac} give, at the selected $K_M$,
\begin{align}
 Z_M(a;t)&=Z_{\mathrm{vac},*}(a;t)
 \sum_{\sum q=0}\sum_{p\in\Z^2}\e^{-K_M V_{k_*}/2}
 \int\frac{\dd\alpha}{2\pi}\mathbb E_{\varphi_*}\mathcal P_*,
                                                   \label{eq:coldend}\\
 Z_{\mathrm{vac},*}&=Z_{\mathrm{vac}}^{(0)}
            \exp\biggl(N\sum_{j<k_*}a_j\biggr),\qquad
 \operatorname{\sysr{Cov}}\varphi_* = K_M^{-1}Q_{k_*}\mathcal K^\dagger .
 \nonumber
\end{align}
Here the sum starts at $j=0$. The compatible products in
$\mathcal P_*$ have no remaining quadratic marginal. We prove
the estimates on their integral including both derivatives.
Use the centre assignments throughout. In the following local
estimates a block denotes the square of a centre, with size
counted by the number of centres and the total sum estimated
by Lemma~\ref{lem:centre}.

\emph{The last Gaussian.}
Put $K=K_M$. We first work at any $1\le k\le k_*$
with the vacuum extracted up to that scale. For a
compatible product, add its regulators on the union
$X$ of occupied components. The resulting quadratic
$H$ is bounded by $D_k(X^+)+T_k(X)$, omitting unused
parts for constants and reduced components. With
$G=Q_k A^{-1}$ and
$\Gamma=\nabla Q_k\mathcal K^\dagger\nabla^*$ one has
\[
\Gamma\le G,\qquad
       G^{1/2} H G^{1/2}\le (\kappa_0+C\kappa)I
                                    =\rho I,\qquad \rho<1 ,
\]
by \eqref{eq:Diterate} and the multiplier bound on
the smooth form. The longitudinal Gaussian in scaled
units has covariance $\Gamma$. Write
$W_t=\sqrt K(Q_kP_T+P_H)U_\nu$. On each mode with
$Q_k>0$ the change of coordinates $v\mapsto G^{-1/2}v$
takes $\Gamma$ to the orthogonal projection
$A^{1/2}P_L A^{-1/2}$ and $W_t$ to its orthogonal
complement. The squared length of the latter vector,
summed over the modes, is $K V_k$ by \eqref{eq:waveenergy}
and $Q_k(0)=1$. Both inputs vanish on the omitted modes.
Thus for $v\in\operatorname{\sysr{ran}}\Gamma$,
\[
 \|W_t+v\|_{G^\dagger}^2=K V_k+\|v\|_{\Gamma^\dagger}^2 .
\]
Indeed the inverse covariance norm on the image is
preserved by an invertible change of coordinates, as
is seen by writing $v=\Gamma x$ and using $\pairing{x,\Gamma x}$.

Set $C_H=\Gamma^{1/2}H\Gamma^{1/2}$ and
$h=\Gamma^{1/2}H W_t$. With $g$ standard real Gaussian,
$0\le C_H\le\rho I$ and completion of the square gives
\begin{align}
 &\mathbb E_g\exp\{(H[W_t+\Gamma^{1/2}g]-K V_k)/2\}
                                                      \nonumber\\
 &\quad=\det(I-C_H)^{-1/2}
 \exp\{(H[W_t]+\pairing{h,(I-C_H)^{-1}h}-K V_k)/2\}
                                                      \nonumber\\
 &\quad\le\det(I-C_H)^{-1/2}\exp(-(1-\rho)K V_k/2).
                                             \label{eq:finalgap}
\end{align}
In fact the first two terms in the exponent's numerator
are the supremum of $H[W_t+v]-\|v\|_{\Gamma^\dagger}^2$
on the image of $\Gamma$, hence at most $\rho K V_k$.
For the determinant retain the actual covariance. By
$-\log(1-x)\le x/(1-\rho)$ on $[0,\rho]$,
\[
 \log\Bigl(\det(I-C_H)^{-1/2}\Bigr)
 \le\frac{\Tr(\Gamma H)}{2(1-\rho)}\le C\sum_i |X_i|.
\]
For the last bound apply \eqref{eq:Diterate} and use
$\Tr(\Gamma A_i)=N^{-1}\sum_{p\ne0}Q_k(p)\le C/\ell_k^2$.
The taper terms have the same bound per cell by the
four moment sums of Lemma~\ref{lem:jointwave}. Each
enlarged support has at most $C\ell_k^2 |X_i|$ cells.

\paragraph{Periods and derivatives.}

The energy $V_k$ has a nonnegative transverse part
and the harmonic part
$c_\nabla|2\pi(p+\omega(q))+\phi e_1|^2$.
The sum of its harmonic exponential with the margin
in \eqref{eq:finalgap} is uniformly bounded in the
shift for $K\ge1$. Indeed reduce the shift to one
unit square and compare the tails with a Gaussian
on integer rings. For derivatives of the original
energy through order two use half the remaining
margin to absorb the polynomial in
$\sqrt K(2\pi(p+\omega(q))+\phi e_1)$, paying
$C K^{j/2}$ at order $j$. Ordinary field derivatives
use the direction $e_1/B$ of norm at most $\sqrt K$,
including the harmonic coordinate. The frequency of
each remaining dressed link is bounded by $C\sum|h_a|$
since its original lift has side at most $B/3$.
The endpoint weights pay the two derivatives.
Permanent terms use \eqref{eq:perprop} at fixed
$\widetilde w_k$, since $\widetilde w_k$ does not
vary in this differentiation. Their order-$j$ costs
can include $\rho_T^{-j}$.

\paragraph{From a row to the full integral.}

At zero physical sources let $\mathfrak A_{k,j}^+$
be the absolute sum over nonempty compatible products
of the $j$th twist derivatives at zero, including the
energy inside the derivative and excluding the vacuum.
Take moduli after the local subtractions and before the
remaining integrations and history and period sums.
For $n_k=(B/\ell_k)^2$ and $b_k=|\mu_k|+\|F_k\|$ put
\begin{equation}\label{eq:totalrows}
 \mathfrak U_k=C_L n_k(b_k+Z_k^m),\qquad
 \mathfrak P_k=C_L n_k(\ell_k/B)^3\sup_x z_k^{\mathrm{per}}(x)
                   \le 2C_L e/B .
\end{equation}
The second estimate uses $Z_k\le 2e/\ell_k$.
Removing the diameter weight before summation cancels
the scale dependence of this total bound. For $0\le j\le2$,
\begin{align}
 K^{-j/2}\mathfrak A_{k,j}^+
 &\le C\Bigl[\e^{\mathfrak U_k}-1+
       \rho_T^{-j}\e^{\mathfrak U_k}(\e^{\mathfrak P_k}-1)\Bigr]
                                                       \nonumber\\
 &\le C\rho_T^{-j}
       \bigl(\exp\{C_L n_k(b_k+Z_k)\}-1\bigr).
                                    \label{eq:absoluteearly}
\end{align}
The two terms on the first line bound the products
without and with a permanent family, respectively.

To prove this, pay $\exp(C|X_i|)$ per component
from \eqref{eq:finalgap}. For unreduced components
choose $B_*$ large enough within the polynomial
choices to pay this cost and the ordinary shape
count from a block. Each rewritten component uses a
single block. Ordinary singletons cost a fixed factor,
including the marginal by the raw estimate of Section~\ref{loc:14.6}.
For joint families take $A_*$ in $a_k^\sharp$ large
enough to pay the factor per component and the
$C(1+t)^2$ choices for two derivatives in $t$ variables.
The latter cost is bounded by $C_1^t$ for $t\ge1$.
Use the endpoint weights for the dressings and
$j!r_k^{-j}\le 2(\sqrt K/\rho_T)^j$ for explicit
slots by \eqref{eq:periodradius}. Thus $\rho_T^{-1}$
occurs only with permanent families. Each product
has a single shifted period sum. Its vortex list has
already been counted in its factors.

After integrating on the compatible union one can
drop exclusions in the numerical sums. For each unlabelled
object sum over the $B^2$ translates of the test square
and divide by $\ell_k^2$ as in Lemma~\ref{lem:centre}.
This gives the factor $n_k=(B/\ell_k)^2$ even when it
is not an integer. For $r$ ordinary or delayed objects and
$s$ permanent ones the unordered sum has divisor
$r!s!$. Absorb the remaining product rule factor
$(1+r+s)^2\le4^{r+s}$ in $C_L$. Summing first with
$s=0,r\ge1$ and then with $s\ge1,r\ge0$ gives
\eqref{eq:absoluteearly}.

At $k=0$ finiteness follows instead from
\eqref{eq:incoming}, the differentiated estimates of
Corollary~\ref{cor:firstperiod} at fixed angles and
the same completion with $Q_0=1$, $H\le(1-\eta)A$.
The possible curls are finite at fixed volume and
the image and path series with two derivatives converge.
Split first for finite sets of histories. Normalized
convolution preserves the integral of the absolute
value on the summed field. Project only after the
first white averages and use \eqref{eq:whitesum}.
The routing changes are translations with positive
density ratio at zero and bijective reindexings of
periods. Their derivative bounds and the separate
bounds on the Taylor terms allow removal of finite
truncations by absolute summation at each fixed step.
No absolute angular Fourier series is needed at entry.

\paragraph{Nonempty products and normalization.}

The empty gas has $q=0$ and gives exactly
\[
  \Theta_D(\phi)=\sum_{p\in\Z^2}
              \exp(-D|2\pi p+\phi e_1|^2/2),\qquad D=D_M .
\]
Write $\mathfrak U_*,\mathfrak P_*$ for \eqref{eq:totalrows}
at $k_*$. Here $\mu_{k_*}=0$, $n_{k_*}\le l^8$
and $Z_{k_*}^m\le 2e_m/\ell_*$. Thus both totals tend
to zero on the fixed-parameter tail. By \eqref{eq:absoluteearly}
and $\e^x-1\le \e x$ for $0\le x\le1$, at $t=0$,
\begin{align}
 Z_M/Z_{{\mathrm{vac}},*}&=\Theta_{D_M}+y,\nonumber\\
 K^{-j/2}|y^{(j)}(0)|&\le C(\mathfrak U_*+\rho_T^{-j}\mathfrak P_*)
 \le C_L(\|F_{k_*}\|+e_m/\ell_*)+C_{U,T,L}B^{-1},
 \qquad 0\le j\le2 .                              \label{eq:terminaly}
\end{align}
At zero write $\Theta=\Theta_{D_M}(0)$ and $J=\Theta+y(0)$.
Then $\Theta\ge1$ and $|J|\ge1/2$ on a sufficiently large
tail. By reflection $\Theta_{D_M}'(0)=0$ and direct
differentiation gives $\Theta_{D_M}''(0)=-\Theta\mathcal Y(D_M)$.
Since $K$ and the extracted $a_j$ are fixed
in the twist derivative, one has exactly
\begin{equation}\label{eq:curvidentity}
 \Upsilon_M-\mathcal Y(D_M)
 =-(\log(\mathcal V_M))''(0)
 -\frac{y''(0)+\mathcal Y(D_M)y(0)}{J}
 +\biggl(\frac{y'(0)}{J}\biggr)^2 .
\end{equation}
Here $\mathcal V_M$ is evaluated along the uniform
pair connection. Its curvature costs $C_T M^{-3}$
by Lemma~\ref{lem:alignedmarks}. Since
$|\mathcal Y(D_M)|\le C K$ by the period estimate,
the other terms together cost at most
$C K(\mathfrak U_*+\rho_T^{-2}\mathfrak P_*)$.

\paragraph{Prescribed physical letters.}

At zero twist use the physical weights of
Proposition~\ref{prop:allheads} throughout, including
in \eqref{eq:totalrows}. Write $\mathcal I(I)$ for
the terminal coefficient using the labels $I$ exactly
once after vacuum removal. Write $\mathcal L(I)$ for
its part with no separate unlabelled factor. Retain
global neutrality and the full shifted period sum in
both. With $d_*=\mathfrak U_*+\mathfrak P_*$ one has
\begin{align}
 |\mathcal L(I)|&\le C\mathfrak h_{k_*}(I),&
 |\mathcal I(I)-\mathcal L(I)|
   &\le C\mathfrak h_{k_*}(I)(\e^{d_*}-1),\nonumber\\
 \biggl|\frac{\mathcal I(I)}{J}-\frac{\mathcal L(I)}{\Theta}\biggr|
   &\le C d_*\,\mathfrak h_{k_*}(I).
                                             \label{eq:labelratio}
\end{align}
Indeed fix a compatible labelled list in the proof
of \eqref{eq:absoluteearly} with $j=0$. The component
costs are paid by its own weights. The sum over its
positions is already in $\mathfrak h_{k_*}(I)$, so only
the additional objects use the two exponential series.
Dropping the neutrality test in the numerical bound
allows even lists requiring a compensating unlabelled
charge. Such lists give zero in $\mathcal L(I)$.
The last inequality follows by subtraction using
$|J-\Theta|\le C d_*$ and $|J|\ge1/2$.

Global rotation kills the two linear integrals.
The mixed logarithmic coefficient is therefore
$B_{\emptyset,12}+\mathcal I(\{1,2\})/J$, including
both the one-family and the two-family lists. The
first line of \eqref{eq:labelratio} bounds absolute
grouped sums as well. Apply \eqref{eq:allconv} with
the separate contact generator to sum the connected
row in the second position, adding the scalar contact
once outside this quotient.

\needspace{7\baselineskip}

\subsection{The infrared effective theory}\label{loc:15.7}

We collect the outcome of the integrations in a form in which
the two differentiations of the electronic trace can be taken.
At fixed temperature the last range is comparable with the side.
The periods are still summed, including in the term with no
remaining interaction.

\begin{theorem}\label{thm:infrared}
For the temperature and parameters of Theorem~\ref{thm:angular}
with the above choices of ranges and smallness, and for every
sufficiently large integer $M$, put $\ell_*=\ell_{k_*}$.
The electronic partition function, including either of the
two specified differentiations, is
\begin{align*}
 Z_M(a;t)&=Z_{\mathrm{vac},*}(a;t)
 \sum_{\sum q=0}\sum_{p\in\Z^2}\e^{-K_M V_{k_*}/2}
 \int_0^{2\pi}\frac{\dd\alpha}{2\pi}
                       \mathbb E_{\varphi_*}\mathcal P_*,\\
 Z_{\mathrm{vac},*}&=Z_{\mathrm{vac}}^{(0)}
   \exp\biggl(N\sum_{k=0}^{k_*-1}a_k+
                 \sum_{k=1}^{k_*-1}\sum_x s_{k,x}\biggr),\qquad
 \operatorname{\sysr{Cov}}\varphi_* = K_M^{-1} Q_{k_*}\mathcal K^\dagger .
\end{align*}
Here $N=B^2$, $s_{k,x}=0$ on equal cells and the initial
factor is \eqref{eq:vacwave}. The compatible products
$\mathcal P_*$ have zero residual invariant marginal. Their
ordinary remainders are summable in the scale index uniformly
in $M$, and the physical lists and the connected contact have
the bounds of Proposition~\ref{prop:unequal}. With the pair
sources set to zero,
\[
 \frac{Z_M}{Z_{\mathrm{vac},*}}=\Theta_{c_\nabla K_M}(\phi)+y_M(\phi),
 \qquad
 \Theta_D(\phi)=\sum_{p\in\Z^2}\e^{-D|2\pi p+\phi e_1|^2/2},
\]
where $|y_M^{(j)}(0)|\le C_{U,T,l}(\theta^{k_*-1}+B^{-1})$
for $0\le j\le2$. The normalized trace at zero twist is
bounded away from zero. The limit $K_\infty$ is positive.
\end{theorem}
\begin{proof}
The scalar equations identify the first quadratic with the
one in \eqref{eq:Pzero}. Iterate \eqref{eq:operation} with
the vacuum identity of Section~\ref{loc:14.4} and the extra constants
of Proposition~\ref{prop:unequal}. The last marginal vanishes
by construction. The scale sum follows from the geometric
bounds. At the last integration \eqref{eq:finalgap} controls
the Gaussian determinant and leaves a positive fraction of the
shifted period energy. Passing to the total in \eqref{eq:totalrows}
costs $(B/\ell_*)^2\le n^2l^8$. This factor is bounded only
at fixed microscopic parameters. The empty product gives
$\Theta$ and \eqref{eq:absoluteearly} bounds all other products
and their derivatives, giving \eqref{eq:terminaly} with the
changes of \eqref{eq:linerec}. At zero $\Theta\ge1$, so for
large $M$ the quotient is at least $1/2$ in modulus.
For physical letters use \eqref{eq:labelratio}, adding the
scalar contact from \eqref{eq:vacwave} once. Finally
$K_M=2u_M(1+O_L(\epsilon_{\mathrm{in}}))$ and
$u_\infty$ is close to $m$ by Proposition~\ref{prop:origin}.
Lemma~\ref{lem:depth} gives the positive common limit.
\end{proof}

\begin{corollary}\label{cor:exponenterror}
Replacing $K_M$ by $K_\infty$ in the Gaussian power of
Section~\ref{loc:13.1} produces a relative error $O_{U,T,l}(M^{-b/2})$
uniformly through distances of order $M$.
\end{corollary}
\begin{proof}
The logarithm of the ratio is bounded by
$C_{U,T,l} M^{-b}\log(2+M)=O_{U,T,l}(M^{-b/2})$.
Exponentiate this bound.
\end{proof}

Two different uses of the terminal integral remain. The
curvature requires the sum over the harmonic periods, even
in the empty product. The pair correlation requires the
coefficient carried by each of two separated charged
insertions, including its sign. A bound on their absolute
row alone does not determine this coefficient.

\clearpage

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Part V — Superconductivity}
{\centering\Large\bfseries Part V — Superconductivity\par}
\medskip

\section{The helicity modulus}\label{loc:16}\label{sec:curvature}

The parameter $K_M$ was chosen in Section~\ref{loc:15} by requiring that the
last Gaussian integral have no residual invariant quadratic
interaction. How can we measure it in the electronic system?
Recall the experiment of Section~\ref{sec:helicity}. We impose a
boundary angle and measure the variation of the free energy.
There are two reasons for going back to the original boundary
condition. A pair sees twice the angle seen by an electron.
Furthermore, the phase can accommodate the imposed angle by
winding around the torus. This second effect persists however
large we take the square.

\needspace{7\baselineskip}

\subsection{The current-current correlation function}\label{loc:16.1}

Recall the connections of Section~\ref{loc:8.2}. In pair units
$A$ distributes a unit angle uniformly among the $M$ horizontal
steps and $c_u$ puts it all on the step out of column $u$.
Both have horizontal period one. We use
$c_u,c_v$ to estimate local contributions. For the last Gaussian
we shall distribute the angle uniformly between successive
cell centres, which requires a change of gauge on unequal cells.

Write $J_b,D_b$ for the first and second derivatives of the
hopping on bond $b$ with respect to the electron angle at zero.
By the ordered differentiation giving \eqref{eq:current},
\[
 -\partial_{a_b}\partial_{a_c}\log\bigl(Z_M(a)\bigr)\big|_{a=0}
  =\frac{\beta}{4}\biggl(\delta_{bc}\av{D_b}
        -\int_0^\beta\av{J_b(\tau)J_c}^{\mathrm c}\,\dd\tau\biggr).
\]
Summing over a pair of sections gives $\Upsilon_M$ by
\eqref{eq:cuts}. Averaging both sections independently gives
\eqref{eq:current}. If the sections are disjoint the first term
is absent. On coincident sections its presence is essential to
the equality of the two answers.

This freedom is useful for the scalar $\mathcal V_M$ in
\eqref{eq:vacwave}. Its logarithmic Hessian has a third moment
in lattice units by Lemma~\ref{lem:alignedmarks}. If we bounded
the two derivatives in the uniform gauge directly, we would pay
$M^{-2}$ per root and have $M^2$ roots. Instead, in
\eqref{eq:weightedcuts} choose weight one for sections separated
by at least $M/4$ and zero otherwise. The denominator is of order
$M^2$ and every term uses two bonds at distance at least $M/4$.
Consequently
\[
 \bigl|\partial_\phi^2\log\bigl(\mathcal V_M(\phi A)\bigr)
                  \big|_{\phi=0}\bigr|\le C_T M^{-3}.
\]
The separate gauge invariance needed here includes the constrained
determinant \eqref{eq:varvac}. This determinant depends on the cell
partition. The estimate holds on the physical bonds for each
admissible partition, by Lemma~\ref{lem:alignedmarks} and
Proposition~\ref{prop:rectentry}.

\needspace{7\baselineskip}

\subsection{The effect of a boundary twist}\label{loc:16.2}

Between consecutive horizontal cell centres the connection
$\phi A$ gives the angle $\phi(c_{i+1}-c_i)/M$. For equal cells
this is $\phi/B$. On rectangles the spacing can be $n$ or $n+1$.
We use $\phi A'$ of Section~\ref{loc:15.4} instead. Each horizontal
bond from $c_i$ up to $c_{i+1}$ carries $A'_b=1/[B(c_{i+1}-c_i)]$,
so the total angle is again $\phi/B$. The difference $A'-A$ is
a periodic gradient. On equal cells $A'=A$.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/16-sections.pdf}
 \caption{On the left, the sections in $J$ are far from the
projection of $X$. On the right the abscissae are cell indices. There the primitive of $A'-C_J$
on a lift of $X$ increases by $1/B$ between consecutive
horizontal centres, even when their microscopic spacings differ.}\label{fig:sections}
\end{figure}

For a short group choose a set $J$ of at least $cM$ sections at
distance at least $cB$ from the horizontal projection of its
enclosing square (Figure~\ref{fig:sections}). Put $C_J=|J|^{-1}\sum_{u\in J}c_u$ and
$d\lambda=A'-C_J$. The bond increments are $O(M^{-1})$.
On a common lift the primitive at a centre of horizontal cell
index $i$ is $i/B$ up to an additive constant. By
\eqref{eq:groupcov} this gradient rotates the angular arguments.
There is an error because an electronic derivative assigned to
a local potential can be far from its support. Corollary~\ref{cor:strip}
bounds its $j$-th derivative in the rooted sum by
$C_T M^{-j}B^{-3}$, $j=1,2$. On a long support the diameter
itself supplies the third power. For a product we use the common
rotation in \eqref{eq:splitperiod}. In particular the second
derivative includes the two orders of the first derivatives
on distinct factors.

What becomes of the angle after the rotation? For a charge at
each of two centres the difference of the two primitives gives
the phase along the connecting path, as in \eqref{eq:dressone}.
Adding one horizontal circuit would change it by $\phi$.
This explains the use of a common lift for a short path, and the
retention of the period on a path which cannot be so lifted.
The same distinction occurs on merging vortices. The integer
current $r_X$ changes the representative. The real current $s_X$
translates the Gaussian, and their difference is a gradient on
the patch. Hence the factor in \eqref{eq:transwave} and the
character in \eqref{eq:transchar} transform the local integrand
without dropping a period. A change of global representative
merely reindexes the common sum over $p\in\Z^2$. These are
identities through both derivatives, prior to taking absolute
values. In particular a period cannot be chosen independently
on each of the groups formed during the integration.

\needspace{7\baselineskip}

\subsection{Integration of the last scale}\label{loc:16.3}

Put $D_M=c_\nabla K_M$. In the absence of all remaining activities
the integral of the last normalized Gaussian and that of the
common angle are one. There remains the sum
\[
 \Theta_{D_M}(\phi)=\sum_{p\in\Z^2}
          \exp\bigl(-D_M|2\pi p+\phi e_1|^2/2\bigr).
\]
Write $y_M$ for the contribution of the other products in
Theorem~\ref{thm:infrared}. At zero angle
$J_M=\Theta_{D_M}(0)+y_M(0)$ has modulus at least $1/2$ for
large $M$. All the extracted constants after \eqref{eq:vacwave}
are held fixed in this differentiation, in particular the
solution of the scalar equation is the one at zero angle.
Thus the curvature is the sum of the scalar contribution above
and the curvature of $-\log(\Theta_{D_M}+y_M)$.

\needspace{7\baselineskip}

\subsection{The contribution of the winding numbers}\label{loc:16.4}

Consider the probability on $\Z^2$ proportional to
$\exp(-2\pi^2D_M|p|^2)$ and denote expectation in it by
$\mathbb E_{\mathrm w}$. The summand relative to its value at zero
is $\exp(-2\pi D_M p_1\phi-D_M\phi^2/2)$. The differentiated sums
converge normally on bounded real intervals. By symmetry
$\Theta'_{D_M}(0)=0$ and
\[
 -\frac{\Theta''_{D_M}(0)}{\Theta_{D_M}(0)}
 = D_M-4\pi^2 D_M^2\,\mathbb E_{\mathrm w}(p_1^2)
 = \Y(D_M).
\]
Subtracting
$\Y(D_M)$ from the latter curvature leaves
\[
 -\frac{y_M''(0)+\Y(D_M)y_M(0)}{J_M}
                       +\frac{y_M'(0)^2}{J_M^2}.
\]
This is the quotient calculation of \eqref{eq:curvidentity}.
Using the three estimates of Theorem~\ref{thm:infrared} we
obtain \eqref{eq:lineanswer} on all sufficiently large squares.
The correction $\Y(D_M)-D_M$ would be lost if we set $p=0$
before differentiating.

\needspace{7\baselineskip}

\subsection{The thermodynamic limit}\label{loc:16.5}

The comparison of two sides has to be made at the \emph{same}
temperature. The invariant part of the scalar equation is
determined from a neighbourhood far from the additional rows and
columns. The other part is estimated with its distance from
those lines, as in Proposition~\ref{prop:unequal}. This is why
the convergence of the scalar solution and the smallness of the
remaining integral are two separate estimates.

In fact let $\lambda=\log(4/3)/\log(l)$ and let
$b=\log(7/6)/(4\log(l))$ as in Lemma~\ref{lem:depth}. Since
$\ell_*=l^{k_*}$ and $B/\ell_*\le nl^4$, the error
$(3/4)^{k_*-1}+B^{-1}$ is $O_{U,T}(M^{-\lambda})$.
Here $M=nB+r_0$, $0\le r_0<n$, and $n$ stays fixed in the
limit. By Lemma~\ref{lem:depth}, $K_M$ has the same limit
$K_\infty$ for every sequence of sides. Hence
\begin{equation}\label{eq:measured}
 \Upsilon_M=\Y(D_M)+O_{U,T}(M^{-\lambda})
           =\Y(D_\infty)+O_{U,T}(M^{-b}),\qquad
 D_\infty=c_\nabla K_\infty .
\end{equation}
We have used $0<b<\lambda<1$ and the bounded derivative of
$\Y$ on the interval in question.

\needspace{7\baselineskip}

\subsection{Positivity of the helicity modulus}\label{loc:16.6}

To complete the proof of Theorem~\ref{thm:main}(i), write
\[
 \frac{\Y(D_M)}{2m}=
 \frac{\Y(D_M)}{D_M}\,c_\nabla
              \frac{K_M}{2u_M}\frac{u_M}{m}.
\]
We recall the order of the choices. Fix the local parameters
and choose the ranges large, with $l$ a fixed power of the
shorter ranges. By Proposition~\ref{prop:trialroot} the error
in $K_M/(2u_M)$ is bounded by $C_L\epsilon_{\mathrm{in}}$.
The part $C_L\exp(-c'R)$ can be made arbitrarily small at this
stage, since the loss is polynomial. Increase the lower end
of the interval of $m$ to control $C_L/\sqrt{u_M}$ and the
winding correction in \eqref{eq:Y}. On each such compact
interval take $U$ sufficiently small. The electronic part of
the error then tends to zero, $c_\nabla=(\Lambda^2+1)/
(\Lambda^2-1)$ tends to one and $u_M/m$ tends to one by
Proposition~\ref{prop:origin}, on a sufficiently large tail
of sides. Thus the product differs from one by less than
$\epsilon/2$. Now take $M$ large enough for \eqref{eq:measured}
to give \eqref{eq:relative}.

In particular $\Upsilon_\infty=\Y(D_\infty)>0$. Increasing
the lower end of the interval if necessary, $\Y'>1/2$ throughout
a neighbourhood of the values used here. The mean value theorem
therefore gives
\begin{equation}\label{eq:inverseerror}
 \widehat D_M=\Y^{-1}(\Upsilon_M)
             =D_M+O_{U,T}(M^{-\lambda})
             =D_\infty+O_{U,T}(M^{-b}).
\end{equation}

\clearpage

\section{The pair correlation function}\label{loc:17}\label{sec:paircorr}

Consider again the two electrons annihilated by $P_x$. We know
from Section~\ref{loc:2} that the form factor of this pair has a nonzero
projection on the attractive mode. We also know how to compute
the correlation of two angular characters in a Gaussian field.
Between these two calculations we have integrated the electrons,
the non-static modes of the pair field, the radial fluctuations
and part of the angular field. We must find what is left of
$P_x$ after these integrations. In particular, even if the
leading term is a multiple of an angular character, we must show
that the multiplier has survived.

We shall also need the rate in \eqref{eq:inverseerror}, since
an error in the decay exponent is multiplied by the logarithm
of the distance.

We shall first derive a formula valid even if this coefficient
vanishes. This part of the argument takes place at fixed $U,T$.
To prove strict positivity we shall then need a different estimate,
in units of the size of the electronic insertion. In this section
$C_T$ may depend on all the fixed parameters but is uniform in
the side, the two positions and their times.

\needspace{7\baselineskip}

\subsection{The electronic pair operators}\label{loc:17.1}

Insert $1+t_1 P_x(\tau)$ and $1+t_2P_y^\dagger$ in the ordered
trace, with commuting $t_i^2=0$. Preserve the orders at the
endpoints specified in \eqref{eq:singlet}. Since the first
derivatives vanish, the coefficient of $t_1t_2$ in the logarithm
is $G_M(x,y;\tau)$. Here the times are prescribed. The static
derivative of \eqref{eq:source} will enter only after averaging
over time.

In the notation of \eqref{eq:angjets} decompose the integral
coefficient $I_{12}$ into the part $I_{12}^{=}$ in which both
derivatives act on the same angular activity and the part
$I_{12}^{\ne}$ in which they act on two distinct activities.
Then
\begin{equation}\label{eq:physseparate}
 \begin{split}
 G_M(x,y;\tau)&=S_M(x,y)+C_M(x,y;\tau),\\
 S_M&=I_{12}^{\ne}/I_0,\qquad
 C_M=B_{\emptyset,12}+I_{12}^{=}/I_0 .
 \end{split}
\end{equation}
This is the product rule with the signs of \eqref{eq:physicalmarks}.
In particular the scalar contact occurs once. The second term
of $C_M$ can itself contain a product of two first derivatives
which have already been grouped together.

Why is $S_M$ independent of time? In computing either first
derivative at fixed static field, translate all electronic times
by the same amount $s$. In a harmonic of frequency $2\pi lT$
this change is absorbed by rotating its complex amplitude by
the opposite phase $\exp(-2\pi\ii lTs)$ and its conjugate by
the inverse phase. The Gaussian measure is invariant and the
two fermionic signs at a crossing cancel for the pair. This
argument applies to the ordered numerator with each set of
static holes, before division and also at a zero of that
numerator. After summing the white labels it gives the same
identity at fixed low field. All subsequent operations involve
only spatial variables. The two separate coefficients can
therefore be computed at any two times. A single coefficient
with both insertions would allow only a simultaneous translation.

Let $i(x)$ denote the cell of $x$ and $r=d_B(i(x),i(y))$ the
shortest graph distance in cells. We claim that
\begin{equation}\label{eq:shortcontact}
 |C_M(x,y;\tau)|\le C_T(1+r)^{-1},\qquad
 \sup_{x,\tau}\sum_y|C_M(x,y;\tau)|\le C_T .
\end{equation}
For the scalar use Corollary~\ref{cor:localangles}. For a nonempty
support $Y$ fix a root $z\in Y$. The diameter in \eqref{eq:tworow}
is at least $\max\{r,d_B(z,i(x))\}$ in cell coordinates, up to
a bounded change of units. At fixed $x,y$ the root sum costs
\[
 C_T\sum_z(1+\max\{r,d_B(z,i(x))\})^{-3}
 \le C_T'(1+r)^{-1}.
\]
For the second assertion sum the second position \emph{inside}
\eqref{eq:tworow} and spend the diameter on $d_B(z,i(x))$ alone.
The first bound by itself would not imply summability. Both
bounds pass to the integral divided by $I_0$. Indeed the first
step of Proposition~\ref{prop:entryone} is linear in this single
distinguished input, \eqref{eq:allconv} is nonincreasing on its
positive list, and \eqref{eq:labelratio} bounds the normalized
last integral. This also proves that the difference between
$G_M$ and its time average is $O_T((1+r)^{-1})$.

\needspace{7\baselineskip}

\subsection{Renormalization of a single insertion}\label{loc:17.2}\label{app:e5}

It is useful to specify the units of the insertion at both ends
of the construction. At the electronic end the uniform source is
\[
 L_f=\frac18\int_0^\beta\sum_xP_x(t)\,\dd t,\qquad f=\fd .
\]
Thus the average per site and per unit time inserts
$8L_f/(\beta M^2)$. In Section~\ref{loc:8.6} we follow the
coefficient of this source through the electronic integrations.
A return to two fermionic arguments gives a new pair form
$Y_i^f$. The test of Proposition~\ref{prop:uniformreturn} gives
$Y_{h_{\mathrm e}}^f/(h_{\mathrm e}g)=\alpha_f F_0+O_f(U^{3/2})$
in the radial and angular norm of \eqref{eq:probesign}.
Here $F_0$ is the form at zero transfer and $g$ the strength
of the attractive component at the cut. For now we keep the
whole insertion, including the terms with more than two
arguments.

At the angular end, each term carrying one insertion has electric
charge $\varepsilon=1$ or $-1$ according to the operator. Even a
term with no vorticity can carry this charge. Consider the simple
case of a single factor $\exp(\ii\varepsilon\theta_i)$. Integration
of the first Gaussian multiplies it by
$\exp(-[\mathfrak f_0]_0/(2K_M))$, where the subscript denotes
a diagonal matrix element. At the next integration its coefficient
is multiplied by $\exp(-[\mathfrak f_1]_0/(2K_M))$. In both
calculations the character of the remaining field is kept.
Integrating the common angle at this point would give zero.

For a general insertion we use the same normalization. Write
$A^\varepsilon_{j,M}(x)$ for the sum of the constant parts of
the rewritten coefficients with one component and zero plaquette
charge, omitting only the character of the remaining field.
The precise phase convention is given before
\eqref{eq:probeinput}. Put
\[
 g_j=\sum_{a<j,\ a\ge0}[\mathfrak f_a]_0,\qquad
 a^\varepsilon_{j,M}(x)=\e^{g_j/(2K_M)}A^\varepsilon_{j,M}(x),
 \qquad \eta_M=(2\pi D_M)^{-1}.
\]
The two Gaussian multipliers just calculated are removed by
this normalization. For the other terms Lemma~\ref{lem:collapse}
controls both the diameter and the weight outside the constant
part. In particular, for the $q_*$ of Section~\ref{loc:17.2} we
can take $\eta_M\le\eta_+<q_*/2$ by increasing the lower end
of the interval of $m$ after fixing the ranges. By
Lemma~\ref{lem:singlerun}, uniformly for $j\le v\le k_*$,
\[
 |a^\varepsilon_{j,M}(x)|\le C_T,\qquad
 |a^\varepsilon_{v,M}(x)-a^\varepsilon_{j,M}(x)|
          \le C_T\ell_j^{-q_*+\eta_M/2}.
\]
The bound is summable in $j$. It allows a fixed number of
integrations to determine the coefficient to any prescribed
accuracy at fixed temperature.

Let us explain the rôle of the character in this estimate.
The phase of the physical insertion is carried by this character. We shall
first show that, up to a summable error, the coefficient multiplying
this character becomes independent of the field. The character
itself must be kept until the two insertions meet. In particular
the constant part of a coefficient with electric charge one is
quite different from a vacuum term.

\subsubsection{The diameter of a family}

Use $d_B$ for graph distance on the cell torus. Here and below
$C_T$ may depend on all the fixed parameters, including
the ranges and the temperature, but is independent of the positions,
times and side. We work with the lists of Proposition~\ref{prop:allheads}
at zero twist.

Write $X(P)$ for the union of the current centres,
$E(P)$ for the list of original electric endpoints
including those of charge zero, and $N(P)$ for the
length of this list with multiplicities. Include the
cell of each physical anchor in $I(P)$. For a family
carrying a physical letter put
\[
  d(P)=\operatorname{\sysr{diam}}_{d_B}
            (X(P)\cup E(P)\cup I(P)).
\]
Endpoints in a union mean their positions. In a product
of two separate families this definition measures each
one separately. In particular it charges their separation
as soon as they join, even if they still have two
independent local field variables. Let $h_j(P)$ be
the positive weight in Section~\ref{loc:14.5}, including the assignment
probabilities and summing decompositions after taking
the norms. We can retain the history in this notation.

\begin{lemma}\label{lem:spread}
For any nonempty set $I$ of the two prescribed letters
the physical lists at scale $j$ obey
\begin{equation}\label{eq:spread}
  \sum_{\mathcal L:I}
     \prod_{P\in\mathcal L}h_j(P)
     \Biggl(1+\sum_{P\in\mathcal L}
       \biggl[|X(P)|+N(P)+\frac{d(P)}{\ell_j}\biggr]\Biggr)^{1/2}
       \le C_T .
\end{equation}
For $j<k_*$ the part of the next list sum in
\eqref{eq:allconv} with at least one new unlabelled
object attached to a labelled family costs at most
$C_T\theta^{j-1}$, $\theta=3/4$. The same bound holds
for replacing the occupied vacuum multipliers by one
on the lists with no such attachment. These last two
estimates use the original list weights.
\end{lemma}
\begin{proof}
\emph{The first sum at fixed anchors.}
Fix either physical anchor, say $x$, of an angular coefficient
and retain the power $p=1/2$ of its diameter including the anchors.
Summing \eqref{eq:tworow} over a root $z$ of its support costs
\[
  C_T\sum_z (1+d_B(z,i(x)))^{p-3}\le C_T' .
\]
This also holds for a single coefficient containing both letters.
For distinct coefficients use their respective roots. This use
of the third moment is the reason for taking a smaller power in
\eqref{eq:spread}. No summation in the first position is needed.

At the first wave include the anchors in the path
proof of \eqref{eq:linklength}. Within a distinguished
angular coefficient join the anchors and all its pieces
by one incidence with its available moment of order $p$.
A simple path traverses that incidence at most once.
For two initially distinct coefficients use each
moment at most once, even if their assigned supports
join. The remaining factors are the other support
moments and the size polynomial of \eqref{eq:linklength}.
This also bounds the diameter on the torus in the long
case. The estimates following that equation and the
first centre assignment of Proposition~\ref{prop:allBstep}
thus allow a fixed factor
$(1+d(P)/\ell_1)^p$ on each first physical family.
There is no sum over translations of a filled-in set.

\emph{A weight paid once.}
Retain this factor on every descendant, multiplying
the factors if two such families join. Whenever an
unlabelled delayed or permanent family $Q$ first enters
a labelled family in step $a$ to $a+1$, also retain
\[
                     (D(Q)/\ell_a)^p .
\]
Use $B$ for a permanent family. Include every such input
in the group, also those connected to the labelled
root through other inputs in this step. Let $J$ be the
product of these factors and the initial ones. An
ordinary input has no such factor. Links converted
before attachment are already part of local ordinary
coefficients.

For some fixed $0<\epsilon<1/2$ the sum of
\[
       J\prod_{P\in\mathcal L} h_j(P)
          \exp\{\epsilon(|X(P)|+N(P))\}
\]
is bounded by $C_T$. Here are the details of the
reserve. First estimate the surviving unlabelled
families with the same extra exponential, in their
own row with its original diameter weights. At entry
use the spare size exponential and increase $C_h'$
by a fixed factor in \eqref{eq:whitesum} and
\eqref{eq:firstmarked}. At later steps the endpoint
counts add until conversion. The receiving centres
are a subset of the union of the old marked centres
and the assigned ordinary sets $S_o$. Thus the only
additional expense at that step is
$\prod_o\exp(\epsilon|S_o|)$ on ordinary attachments.
It fits the $\exp(2|S_o|)$ reserve in the proof of
Proposition~\ref{prop:allheads}, leaving the exponential
for the ordinary root count, taking $v<1/2$ in
that proof. No fixed extra cost is
paid on an isolated constant. Use the same proof at
zero twist, taking the constants in the smallness tests
with this reserve from the beginning. On conversion
discard the extra weight. The ordinary rows used here
are the original ones. The comparison for defective
inputs in Proposition~\ref{prop:lineflow} is unchanged.

For the physical lists this calculation bounds each
unlabelled row at attachment by the same $l^2 Z_a$
with the enlarged weights. In fact the diameter
factor is available in full on this occasion by
\eqref{eq:allconv} and the zero-twist convention.
There is no resulting diameter to pay at the output
of a physical family. The old $J$ simply multiplies
both sides of the estimate conditional on the old
list. Thus the bound at scale one passes to scale
two, with the factors for the new inputs included,
and then to every subsequent scale without a repeated
loss. This proves the claimed reserve.

\emph{Reading the diameter and the next attachment.}
Make a graph on the centres and endpoints of the list,
with the physical anchors added. In each local component
join the centres by their proximity edges and join each
endpoint to a centre. These edges have length at most
$C_s\ell_j$ by Lemma~\ref{lem:centre} and the geometric
sum of the assignment displacements. Add each original
link, including the anchors in the first physical links.
The graph on each family is connected. Indeed it is so
at entry, a connected local set has connected image,
and later mergers unite local components by proximity.
Every surviving original link brought by an unlabelled
family has length at most a fixed multiple of its $D$
at attachment.
Each edge thus costs at most $C_s\ell_j J^{1/p}$,
since all factors in $J$ are at least one.
The number of edges on a simple path is at most
$2+\sum_P(|X(P)|+N(P))$. The extra exponential
absorbs any fixed power of the path length in edges and proves \eqref{eq:spread}.

In the labelled tree bound of Section~\ref{loc:14.6} the part with
an attachment to the list costs, before the decrease
of its zone weights, at most
\[
       \exp\{D_s(z_m+z_o)b'\}-1,\qquad
       b'=\sum_{P\in\mathcal L}|S_P| .
\]
This follows by excluding the empty forest in the
exponential series. Use $\e^v-1\le v\e^v$ for $v\ge0$.
The exponential is paid as before, $b'\le\sum_P|X(P)|$
is summable by the exponential reserve, and
$z_m+z_o\le C_L(\ell_j^{-1}+\theta^{j-1})$.
For the vacuum multiplier the cost of the difference
is at most $C_L b_j b'\exp(C_L b_j b')$ by
\eqref{eq:pointvac} and \eqref{eq:linevac}.
This gives the other asserted error. All restrictions
can be made before the assignment averages, with their
probabilities still summing to one.
\end{proof}

\subsubsection{The coefficient before the final angular integration}

For a physical insertion of electric charge $\varepsilon=\pm1$
at $x$, keep the terms with just one local component, already
rewritten and with zero plaquette charge. Take the constant
part in its gradient argument. We denote the sum of these
coefficients over centres and endpoints by
$A_{j,M}^{\varepsilon}(x)$. In taking this sum omit the character
but keep the two local terms in \eqref{eq:transchar}, i.e.,
\[
   \exp\Biggl(-2\pi\ii\biggl[
     \pairing{A\nabla\frac{1-Q}{\mathcal K}\sigma,s_X}
                              +\pairing{\sigma,g}\biggr]\Biggr)
\]
with $g$ zero outside the patch. Remove $-h\bar g$
by the \emph{common} translation of $\alpha$ before
assigning the local factors, and use the same convention
on returning to the canonical representative. An integer
change $g\mapsto g+\one_z$ in a patch then has no effect.
Keeping the mean on the originating family alone would
instead multiply its coefficient by $\exp(2\pi\ii h/N)$.
This is a linear projection of the one-letter list
before the last integration. Its unconditional mean would vanish.
Use the vacuum convention of Sections~\ref{loc:14}
and~\ref{loc:15.4},
including the constants at defects. The insertion time drops out
as explained in Section~\ref{sec:paircorr}.

For definiteness put $q_{\mathrm i}=1/4$. Choose
\[
 0<q_*<\min\{1/4,\log(4/3)/(3\log(l))\}.
\]
We have
\begin{equation}\label{eq:probeinput}
 b_j+Z_j\le C_T\ell_j^{-q_*},\qquad
 C_P/l+C_P l^{-\pi K_M c_\nabla/4}\le l^{-q_{\mathrm{i}}}
\end{equation}
uniformly in the side and number of steps. The
second bound is for an isolated variable in
Proposition~\ref{prop:allheads}. Indeed $b_j+Z_j\le
C_T(3/4)^{j-1}$ by Proposition~\ref{prop:unequal}, including the terms on the
exceptional lines. For the second inequality choose $l$ a
sufficiently large fixed power of the shorter ranges in the
isolated estimates, then take the lower end of the interval of
$m$ large. In particular the power of $l$ in the charged gain
can be taken larger than four.

\begin{lemma}\label{lem:collapse}
For a single physical letter and $R\ge0$,
\begin{align}
 \sum_{P:\,d(P)\ge R} h_j(P)&\le C_T(1+R)^{-q_*},\nonumber\\
 \sum_{P\ {\mathrm{outside\ the\ constant\ sector}}} h_j(P)
                             &\le C_T\ell_j^{-q_*}.
                                       \label{eq:probemoment}
\end{align}
The first bound implies a bounded moment of every
order $p_*<q_*$ in cells, by summation on dyadic annuli.
For $r=d_B(i(x),i(y))>C_s'\ell_j$ with a sufficiently large
geometric constant, the total weight of the two-letter lists
already joined by $j$ is at most
\begin{equation}\label{eq:farjoined}
                 C_T(1+r)^{-q_*}.
\end{equation}
\end{lemma}
\begin{proof}
Divide the histories at the last step at which any unlabelled
object entered a physical family. To estimate the class indexed
by $a$ take at first \emph{all} lists $\mathcal D_a$ immediately
after such an attachment on the step $a-1$ to $a$. Include the
whole first list at $a=1$. By Cauchy--Schwarz,
\begin{align}
 \sum_{\mathcal D_a}\biggl(\prod_P h_a(P)\biggr)
  \biggl(1+\max_P\frac{d(P)}{\ell_a}\biggr)^{1/4}
 &\le C_T\theta^{(a-2)/2}
 \le C_T'\ell_a^{-q_*}. \label{eq:lastattachment}
\end{align}
Indeed one factor uses the unrestricted half moment in
\eqref{eq:spread}, the other the mass of the attachment.
After the last attachment the centres can only be lost,
the endpoints and anchors are fixed. For one letter a diameter
at least $t$ at $j$ therefore requires a diameter at least $t$
at $a$. For two letters already joined at $a$ the required
diameter is $r$. If they join later, two centres must come
within $C_s\ell_j$ of each other. Each was already present
at $a$, so one family there has diameter at least $r/4$
when $r>2C_s\ell_j$. The conditional estimate \eqref{eq:allconv}
pays for all such descendants, including their occupied vacuum.
For $t\ge1$ this gives in both applications, up to constants,
\[
 \sum_{a\le j}\ell_a^{-q_*}
        \min\{1,(\ell_a/t)^{1/4}\}\le C_l t^{-q_*},
\]
by splitting at $\ell_a=t$. This proves the diameter estimates.

For the bound outside the constant sector start
with one such last attachment and a family $P$ at $a$.
Let $b\ge a$ be the first index with $\ell_b\ge16d(P)$,
extending the length sequence for this definition only.
Then $\ell_b\le C_l(\ell_a+d(P))$. By $b+3$, if reached,
there is one rewritten variable. Indeed at the next
grouping all remaining centres are in one proximity
component. Its next assigned subset has one member
even under the large-set rule of Lemma~\ref{lem:centre}.
One more step rewrites a singleton if necessary.

Without attachments the zero-plaquette constant cannot
feed its complement. For a rewritten neutral remainder
only the difference term, of cost $C_P/l$, feeds that
complement. The nonzero plaquette sector has the other
gain in \eqref{eq:probeinput}. Zone and assignment
factors cost at most one, and on this single centre
the product of occupied factors is bounded by
$\exp(C_L\sum_i b_i)$ by \eqref{eq:linevac} and
\eqref{eq:pointvac}. The exceptional output at $j$
therefore costs at most
\[
 C_T h_a(P)\min\{1,((\ell_a+d(P))/\ell_j)^{q_{\mathrm{i}}}\}.
\]
For $j\le b+3$ this follows directly from
\eqref{eq:allconv} with a constant depending on $l$.
For later $j$ use $l^{-q_{\mathrm{i}}(j-b-3)}$.
Equation~\eqref{eq:lastattachment} absorbs
$(1+d(P)/\ell_a)^{q_{\mathrm{i}}}$ with a uniform constant.
The total is thus bounded by
\[
 C_T\ell_j^{-q_{\mathrm{i}}}
      \sum_{a\le j}\ell_a^{q_{\mathrm{i}}-q_*}
         \le C_T'\ell_j^{-q_*}.
\]
This is where equal exponents would leave a factor $j$.
\end{proof}

For a translation invariant operator write $[F]_z$
for its convolution kernel at displacement $z$.
In particular $[\mathfrak f_j]_0$ is a diagonal
entry, distinct from the multiplier at zero.
Define
\begin{equation}\label{eq:singlevar}
 g_j=\sum_{a=0}^{j-1}[\mathfrak f_a]_0,\qquad
 \eta_M=\frac1{2\pi c_\nabla K_M},\qquad
 a_{j,M}^{\varepsilon}(x)=
    \e^{g_j/(2K_M)} A_{j,M}^{\varepsilon}(x).
\end{equation}
The notation $a_{j,M}^{\varepsilon}$ is local to
the probe and does not denote a vacuum correction.

\begin{lemma}\label{lem:singlerun}
One has $g_j=(2\pi c_\nabla)^{-1}\log(\ell_j)+O_L(1)$.
Take $\eta_M\le\eta_+<q_*/2$ on the cold interval.
Put $\rho=l^{-q_*}$, $\rho_1=l^{-q_*+\eta_+/2}$ and
$\kappa_{0,M}=q_*-\eta_M/2$. Then for $1\le j\le u\le k_*$
\begin{equation}\label{eq:singlerun}
 |a_{j,M}^\varepsilon(x)|\le C_T,\qquad
 |a_{u,M}^\varepsilon(x)-a_{j,M}^\varepsilon(x)|
      \le C_T\ell_j^{-\kappa_{0,M}}\le C_T\rho_1^j .
\end{equation}
\end{lemma}
\begin{proof}
For $p\ne0$ the sum of the multipliers is
$(1-Q_j)/\mathcal K$. The zero mode contributes
$(\ell_j^2-1)/(3 C_A B^2)$ to the diagonal.
At $|p|\le\ell_j^{-1}$ the quotient is bounded
by $C\ell_j^2$ by \eqref{eq:wavepoly}. On the
remaining modes $Q_j\le C(\ell_j|p|)^{-16}$.
The two errors in replacing the sum by that of
$1/\mathcal K$ above $\ell_j^{-1}$ are bounded by
constants by annular summation. Near zero replace
$1/\mathcal K$ by $1/(c_\nabla |p|^2)$ with integrable
error $O_L(1/|p|)$. The mesh comparison in
\eqref{eq:isolatedenergy} gives the claimed logarithm,
including when $\ell_j$ is a fixed fraction of $B$.

Write $K=K_M$. For the single constant of
Lemma~\ref{lem:collapse} an isolated step acts on
the coefficient, apart from the occupied vacuum
factor, by multiplication by
$\exp[-\pairing{\sigma,\mathfrak f_j\sigma}/(2K)]$.
Here $\sigma=\sum h_u\delta_u$ has sum $\varepsilon$.
This uses the entire polynomial covariance, with the
common mean absorbed into the Haar variable. There
is no current translation on a singleton with empty
plaquette list. The centre remains occupied. By
$\mathfrak f_j\le Q_j/\mathcal K$ off the zero mode,
\[
 \mathbb E|\zeta_j(u)-\zeta_j(v)|^2
       \le \frac{C}{K\ell_j^2}d_B(u,v)^2 .
\]
Indeed use the squared Fourier difference and
$B^{-2}\sum_p Q_j(p)\le C/\ell_j^2$.
Consequently the mean absolute difference of the
noise character from that at $\varepsilon\delta_{i(x)}$
is bounded by
\[
\min\{2,C d(P)\ell_j^{-1}\textstyle\sum_u |h_u|\}
 \le C\min\{1,d(P)/\ell_j\}(1+\textstyle\sum_u|h_u|).
\]
In the sum of absolute constant coefficients the
endpoint factors of $h_j(P)$ pay the last parenthesis.
Integrate the tail in \eqref{eq:probemoment} to get
\begin{equation}\label{eq:truncatedprobe}
 \sum_P h_j(P)\min\{1,d(P)/\ell_j\}
 \le \frac{C_T}{\ell_j}\int_0^{\ell_j}(1+t)^{-q_*}\dd t
 \le C_T'\rho^j ,
\end{equation}
since $q_*<1$. No moment at the limiting power is used.
Attachments and the change of vacuum cost
$C_T\ell_j^{-q_*}$. The other inputs, including their
contributions to the new constant, cost $C_T\rho^j$
by Lemma~\ref{lem:collapse} and \eqref{eq:allconv}.
Therefore
\begin{equation}\label{eq:singleupdate}
 A_{j+1,M}^\varepsilon(x)
  =\exp(-[\mathfrak f_j]_0/(2K))A_{j,M}^\varepsilon(x)
      +O_T(\rho^j),
\end{equation}
where the bound is uniform in $x$. Iterating once,
the multiplier is the exponential with
$[\mathfrak f_j+\mathfrak f_{j+1}]_0$ and the error
is at most $C_T(\rho^j+\rho^{j+1})$. This second
calculation uses the new coefficients and the
new vacuum from the first one.
Multiplication by $\exp(g_{j+1}/(2K))$ costs at
most $C_L\ell_{j+1}^{\eta_M/2}$. The normalized errors
are thus bounded by $C_T\ell_j^{-\kappa_{0,M}}$.
Their majorants sum from $j$ onwards with ratio
$l^{-\kappa_{0,M}}\le\rho_1<1$, uniformly in $M$.
The bound on $\eta_+$ follows from Proposition~\ref{prop:trialroot} and the lower bound on $u_M$
after fixing $l$. The first coefficient is bounded by
Proposition~\ref{prop:entryone}, which proves the other assertion.
\end{proof}

\needspace{7\baselineskip}

\subsection{The two-point function}\label{loc:17.3}

To compare two sites we shall need the Gaussian potential of
Lemma~\ref{lem:spinwave} at a displacement which need not be an
integer in cell units. Extend its Fourier sum to real $z$,
using $[-\pi,\pi]^2$ with half weights at the two copies of
each Nyquist coordinate. For a displacement $h$ in sites define
\begin{equation}\label{eq:shapefull}
 \mathcal F_M(h)=\e^{-V_B(Bh/M)/K_M}H_{D_M}(h/M).
\end{equation}
The argument of $H$ is the displacement divided by the side.
In particular $\mathcal F_M(0)=1$. In Lemma~\ref{lem:cells}
we chose the boundaries $ni+\lfloor i r_0/B\rfloor$.
Each differs by less than one site from $Mi/B$. It follows,
coordinate by coordinate on the covering lattice, that
\begin{equation}\label{eq:cellpos}
 i(x)-i(y)=B(x-y)/M+O(1)\pmod{B},\qquad
 1+r\asymp 1+d_M(x,y)/n .
\end{equation}
In the second comparison we used equivalence of the graph and
Euclidean norms in two dimensions.

Denote the two final coefficients by $a_M(x)$ for $P_x$ and
$b_M(y)$ for $P_y^\dagger$. They correspond to the two opposite
values of $\varepsilon$. No relation between them is needed.
The following is the factorization proved in
Section~\ref{loc:17.4}. Put $\delta=q_*-\eta_+>0$.
\begin{proposition}\label{prop:twophysical}
Uniformly in the positions and times,
\begin{equation}\label{eq:twoamplitudes}
 \frac{G_M(x,y;\tau)}{\mathcal F_M(x-y)}
      =a_M(x)b_M(y)+O_T((1+r)^{-\delta}) .
\end{equation}
The same formula holds for the time average.
\end{proposition}

\needspace{7\baselineskip}

\subsection{The contribution of the angular fluctuations}\label{loc:17.4}

Let us explain the choice of the scale in this result. Stop
at $\ell_j$ a small fixed fraction of $r$. A connection already
made by this step costs $O_T(r^{-q_*})$ by \eqref{eq:farjoined}.
After this step new interactions with unmarked terms cost the
same amount, summed over all later scales. The two characters
must still be integrated together. Their remaining Gaussian
variance divided by two is $(V_B(i(x)-i(y))-g_j)/K_M$ when
their endpoints have been replaced by their respective anchors.
The factor $\exp(g_j/K_M)$ is precisely the product of the
two single-insertion normalizations in \eqref{eq:singlevar}. The common period sum gives $H_{D_M}$.
The error estimates proved below are absolute
before division by $\mathcal F_M$, which costs at most
$C_T(1+r)^{\eta_M}$ by Appendix~\ref{loc:D.3}. This explains
the subtraction in the definition of $\delta$.

\subsubsection{Two separated insertions}

We now prove \eqref{eq:twoamplitudes}. Let $S_M$ denote the
terms with two distinct angular coefficients in
\eqref{eq:physseparate}. At the initial step we allow these
coefficients to belong to the same group. By linearity one can
restrict the positive estimates to this part throughout.

\emph{The last part of the expansion.}
Fix $1\le j<k_*$. In computing $S_M$ from the
physical lists at $j$, the following operation makes
an absolute error at most $C_T\ell_j^{-q_*}$.
On subsequent steps omit all new unlabelled attachments
to the prescribed lists and replace their occupied
vacuum multipliers by one. Keep any merger of the
physical families with one another. At the terminal
scale keep only the labelled list, and divide by
$\Theta_{c_\nabla K_M}(0)$.

Indeed one step is a linear map on the sum of incoming
\emph{lists}, including both ways of partitioning two
letters. Unlabelled coefficients in this map are those
of the original trajectory. The restricted map without
attachments or rescaling still has bound one in the
list norms. In the proof of \eqref{eq:allconv} its tree
has no children outside the prescribed list, and the
upper bound on rescaling was at least one.
Telescope at the first changed step, with the original
maps before it. Lemma~\ref{lem:spread} with \eqref{eq:probeinput} bounds each
difference on the incoming lists, and the restricted
maps after it do not increase that bound. The sum is
geometric. For the last integral, \eqref{eq:probeinput}
and $B/\ell_*\le nl^4$ give
$\mathfrak U_*+\mathfrak P_*\le C_T\ell_*^{-q_*}$
at zero twist. Apply the second line of
\eqref{eq:labelratio} to the resulting lists.
This pays simultaneously for the omitted terminal
factors and the change in denominator. All vacuum
factors extracted before scale $j$ cancel exactly.

\emph{The two histories at the cut.}
For large $r$ take the largest $j$ with $\ell_j\le c_* r$.
Choose $c_*>0$ fixed sufficiently small for
\eqref{eq:farjoined}, all separation tests below and
$c_*<1/(2nl^4)$. Since $r\le B$, the stopping rules of Section~\ref{loc:14.1} and
\eqref{eq:stopline} give $j<k_*$ and $\ell_j\asymp_T r$. A joined list
at $j$ costs at most $C_T r^{-q_*}$ by
\eqref{eq:farjoined}. On the remaining lists, the terms with either family
outside the single constant sector or with
$d(P)>\ell_j$ cost $C_T\rho^j$ by \eqref{eq:probemoment}
and the product bound for two separate families.
The two retained families are automatically compatible.
Conversely every pair from those two single sums is
present. Indeed all readings and old exclusions of
the two preimages are separated by the argument of
Lemma~\ref{lem:centre} at each step. The two letters
are distinct, so the two orderings cancel the factorial
if the sum is written with ordered factors. The local
phases use the common angle convention above.

On these terms the restricted evolution is evaluated
exactly by the retained Gaussian and the two periods
at $j$. There is no plaquette charge. The gradient
coefficients are constant. On regrouping, the
integrand still consists of the same endpoint
characters and the scalar coefficients, with no
translation of the zero list. In particular, after
a merger the next noise expectation is that of the
\emph{product} of the characters. This is just the
successive evaluation of \eqref{eq:wavesplit}. The
probabilities for every new assignment sum to one.
The period sum is also common to the two factors.

In this evaluation replace the charge list of each
factor by its unit charge at the anchor cell.
The retained Gaussian difference between sites $u,v$
has variance bounded by
$C d_B(u,v)^2/(K_M\ell_j^2)$, as in the proof of
Lemma~\ref{lem:singlerun}, now with $Q_j/\mathcal K$.
For a period $p$ use shortest displacements and
integrality. The phase error per family is bounded by
$2\pi |p|d(P)\sum_u|h_u|/B$. The normalized first
absolute period moment is bounded. Since $\ell_j\le B$,
the same minimum with two as in the proof of
Lemma~\ref{lem:singlerun} and the endpoint weights give
a summed error $C_T\ell_j^{-q_*}$ by \eqref{eq:truncatedprobe}.
No replacement has been made in the operation at intermediate scales.

\emph{Recovering the spent variance.}
Put $z=i(x)-i(y)$ and $K=K_M$. Restore the two
unrestricted constant sums at cost $C_T\rho^j$,
since the normalized expectation of the unit characters
has modulus at most one. By the pure Gaussian calculation
the resulting expression is exactly
\[
  A_{j,M}^\varepsilon(x)A_{j,M}^{-\varepsilon}(y)
       \exp\{-(V_B(z)-g_j)/K\}\,H_{c_\nabla K}(z/B).
\]
The two factors in \eqref{eq:singlevar} account for
$\exp(g_j/K)$ exactly. Replacing the normalized
coefficients by $a_M(x),b_M(y)$ costs $O_T(\ell_j^{-\kappa_{0,M}})$
relative to the full kernel, by \eqref{eq:singlerun}.
To check the variance in this calculation, recall that the kernel
$\sum_{a<j}\mathfrak f_a$ vanishes between the two cells
by finite range and our choice of $c_*$. Its diagonal includes
the constant mode. Thus its contribution to half the variance
of the difference at unit stiffness is precisely $g_j$.
By \eqref{eq:cellpos} and Appendix~\ref{loc:D.3}, replacing $z$
by $B(x-y)/M$ in both factors of the kernel makes a relative
error $O_T((1+r)^{-1})$. Before dividing by the kernel the
errors, including the two-letter contact of \eqref{eq:physseparate},
are $O_T((1+r)^{-q_*})$. Division costs at most
$C_T(1+r)^{\eta_M}$. Since $\kappa_{0,M}\ge q_*-\eta_M$,
this gives the stated estimate for large $r$. For bounded $r$
use \eqref{eq:labelratio} and \eqref{eq:singlerun} directly.

\needspace{7\baselineskip}

\subsection{The spatial mean and the thermodynamic limit}\label{loc:17.5}

\paragraph{A fixed offset in a cell.}

There is one more application of the comparison of two sides.
We use the original allocation of the angular coefficients.
A different allocation for estimating the sign will be described
in Section~\ref{loc:17.6}.

\begin{lemma}\label{lem:offset}
Fix $U,T$ and a depth $j$. For any fixed offset $o$ among the
$n^2$ sites of a nominal cell, the numbers
$a^\varepsilon_{j,M}(x)$ of \eqref{eq:singlevar} have a common
limit $a^\varepsilon_j(o)$ as $M$ and the distance of the cell
from the exceptional lines tend to infinity. On equal cells
the second condition is void.
\end{lemma}
\begin{proof}
First compare a fixed neighbourhood in the two lifts. In the
ordered estimate of Lemma~\ref{lem:localentry} take the physical
letter to be \eqref{eq:singlet} or its adjoint. Its four offsets
are identical on the two lifts, even when they cross an edge of
the central cell. The two fields have the same sign, so there is
no contraction between them. The estimate for the high integral
with the white labels summed therefore applies at the prescribed
site, for each fixed list of stars, also when the list is empty.
With neither a star nor an exterior argument the coefficient
vanishes by charge.

We explain why this comparison passes to an angular activity.
Keep the same radial variables and completion as in the proof
of \eqref{eq:rectanglepatch}. Compare on the real segment there.
At common arguments the difference of the marked coefficient
inside the submean integral is bounded by the marked estimate
of Lemma~\ref{lem:localentry}. If an argument changes, use
\eqref{eq:markedstar} with the allowance of \eqref{eq:holeslots}.
For the choice of an exterior occurrence use one radius between
$R_+$ and $R_+/2$, summing the possible choices before restricting
the derivatives. If an ordinary factor varies, the two distinguished
factors in \eqref{eq:jointmark} are the physical factor and this
variation, rescaled to its attachment bound after extracting
the small difference. On a common electronic object the mixed
estimate following \eqref{eq:markedstar} pays for the two choices.
The tails of the field amplitudes are bounded by the same
common form as in \eqref{eq:rectanglepatch}, since it was chosen
for two letters. The position itself adds no exclusion.
This proves convergence for each prescribed root in a fixed
neighbourhood. For supports of bounded diameter including the
anchor there are only finitely many possible roots. The remaining
tail is uniformly small by the half moment in the proof of
Lemma~\ref{lem:spread}.

Fix the first assignments, charges and paths. In
\eqref{eq:fixedarguments} the density converges by the
equal-cell covariance comparison. The extra chords converge
by \eqref{eq:rectanglepatch} applied to the kinetic coefficients,
subtracting the common nominal coefficient. The uniform
quadratic gap in that integral still dominates its derivatives
through order four. Thus smoothing gives the same local limit
for the physical coefficient.

For clarity, consider how a fixed-depth history could leave
the neighbourhood. Bound first its numbers of inputs, centres
and endpoints, and the lengths of its initial local paths.
At each of the finitely many steps the exponential reserves of
the tree estimates and Lemma~\ref{lem:spread} make the omitted
sums uniformly small. The endpoint charge sums have the Gaussian
bound of the first projection. In going backwards each centre
has a predecessor within the assignment radius, and every
discarded centre of that input lies within the covering radius
of Lemma~\ref{lem:centre}. Ordinary attachments are made at
a neighbouring set. With the preceding cutoffs, local travel
through these steps is bounded in terms of $\sum_{a\le j}\ell_a$.
A delayed input with original length $D(Q)>D$ entering at step $a$
costs $O_T((\ell_a/D)^3)$ in the unlabelled row before attachment,
and a permanent input costs $O_T((\ell_a/B)^3)$ at zero twist.
For an initial physical link use instead \eqref{eq:spread}.
The same argument applies to the terms in an occupied vacuum
anchored at a centre. We can thus restrict the computation,
up to an arbitrarily small error, to a fixed patch. Here the
terms supported by the exceptional lines tend to zero by
\eqref{eq:lineentry} and the weighted estimates of
Proposition~\ref{prop:lineflow}.

Finally the scalar coordinates at fixed depth converge by
Lemma~\ref{lem:depth}. Equivalently, truncate the backward
equation in the weaker $\theta'$ norm as in
Corollary~\ref{cor:bulkK}, first at fixed $K$, and then
use the uniform difference estimate in $\log(K)$ of
Proposition~\ref{prop:transverseK}. The fixed-range covariances
and the normalization in \eqref{eq:singlevar} converge as well.
After truncation take the same noise with $K=1$ on the lifted
support at each subsequent step and multiply it by $K_M^{-1/2}$.
This coupling works also for a singular restriction of the
covariance. The first smoothed coefficients and their derivatives
converge on compact sets by the density argument above. At each
following integration the margin in \eqref{eq:jointwave} controls
the complement of a compact set uniformly, and dominated
convergence applies on that set. Here assignment rules,
roundings and symmetry weights are fixed in the two lifts, and
the common angle absorbs the mean in \eqref{eq:transchar} before
the local phase is compared. Removing the cutoffs proves the
assertion.
\end{proof}

There is an apparent difficulty with \eqref{eq:twoamplitudes}.
The left hand side is invariant under translation by one
\emph{site}. The computation of the two factors on the right
uses a partition into cells and can depend on the offset inside
each cell. Moreover some cells have an extra row or column.
We show how to eliminate the two dependences with a spatial
average.

Write $\overline a_M=M^{-2}\sum_x a_M(x)$ and similarly for
$b_M$. First, both averages have limits on the full sequence
of sides. Indeed at a fixed depth $j$, discard the cells at
distance less than $\sqrt B$ from the exceptional lines. Since
there are fewer than $n$ such lines in either direction and
every cell has at most $(n+1)^2$ sites, the fraction discarded
is $O_n(B^{-1/2})$. Elsewhere each of the $n^2$ offsets occurs
once per cell. For each offset the convergence of
Lemma~\ref{lem:offset} is uniform on the remaining cells. If it
were not, a sequence violating uniformity would itself satisfy
the hypotheses of that lemma. By \eqref{eq:singlerun} we may
first take $M\to\infty$ at fixed $j$, then let $j\to\infty$.
More explicitly, for the charge of $P_x$,
\[
 \limsup_{M\to\infty}
 \biggl|\overline a_M-\frac1{n^2}\sum_o a^\varepsilon_j(o)\biggr|
       \le C_T\ell_j^{-q_*+\eta_+/2}.
\]
Thus the Cauchy criterion applies. The same proof applies to
the other charge.

Now let
\begin{equation}\label{eq:meanresponse}
 Q_M(h)=\frac{T\int_0^\beta G_M(h,0;t)\,\dd t}{\mathcal F_M(h)},
 \qquad \mathcal A_M=\frac1{M^2}\sum_h Q_M(h).
\end{equation}
We average the quotient with equal weights, including at the
origin. By translation invariance $Q_M(x-y)$ has the same mean
if we fix either $x$ or $y$ and sum over the other site. Since
the mean of $(1+r)^{-\delta}$ is $O_T(B^{-\delta})$ by counting
cell annuli, \eqref{eq:twoamplitudes} gives the three estimates
\begin{align}
 \mathcal A_M&=\overline a_M\,\overline b_M+O_T(B^{-\delta}),
                  \label{eq:meanproduct}\\
 a_M(x)\overline b_M&=\mathcal A_M+O_T(B^{-\delta}),\qquad
 \overline a_M b_M(y)=\mathcal A_M+O_T(B^{-\delta}).
                  \label{eq:meanpoint}
\end{align}
In particular $\mathcal A_M$ has a common limit
$\mathcal A_\infty$. It is real since conjugating the ordered
trace and using cyclicity gives
$\overline{G_M(h,0;t)}=G_M(-h,0;t)$, while $\mathcal F_M$ is
real and even. Here the bar over $G_M$ denotes complex conjugation.

If the limit is nonzero, both averages in \eqref{eq:meanproduct}
are bounded away from zero since they are bounded above in
modulus. Then \eqref{eq:meanpoint} removes the offsets uniformly,
even on the discarded cells. A proof of this nonvanishing is
indispensable. For instance, on an even side the product
$(-1)^{x_1}(-1)^{y_1}$ is translation invariant although either
factor has zero mean.

\needspace{7\baselineskip}

\subsection{Positivity of the amplitude}\label{loc:17.6}

We can now restrict the calculation of the sign to $M=nB$.
For this calculation the advantage of a uniform source is
substantial. If we added the moduli of all the contributions
from the electronic integrations, we would lose the projection
on the attractive mode.

\paragraph{The coefficient at fixed pair field.}
In Section~\ref{loc:8.6} the insertion at the cut is split into
its projection on the pair mode and the difference from this
projection. The difference is estimated after subtraction on
the same momentum grid. By \eqref{eq:alphagrid} and
Theorem~\ref{thm:signedmixed} the linear response to the
constant pair field, in units of $8h_{\mathrm e}$, is
\[
 \alpha_M=\alpha_f(1-gr_M)+g R_{\mathrm{mix},M},
 \quad |R_{\mathrm{mix},M}|\le C_f,\qquad
 |\alpha_f|^2\longrightarrow
       A_{\mathrm d}(\mu):=w_0|(u_*,\fd)_0|^2>0 .
\]
The limit is as $U\downarrow0$, and the last inequality follows
from Corollary~\ref{cor:overlap}. For the adjoint insertion
the coefficient is conjugated. Only the product is independent
of the orientation of the eigenfunction.

The change to the low field supplies the additional factor
$T^{3/2}/\sqrt c$. Put $A_{\mathrm{el}}=8h_{\mathrm e}T^{3/2}/\sqrt c$.
First take the coefficient with no active stars and with the
prescribed zeros in the holes. After the high integration its
spacetime average in these units is $\alpha_M$ times the flat
mean of the low field plus the error of \eqref{eq:fullprobe}.
This uses the regular integral of Proposition~\ref{prop:regularsignal}
and the estimate \eqref{eq:onefail} on failed white coordinates.
For the terms with active stars one uses \eqref{eq:onestar}
of Proposition~\ref{prop:exceptionalsignal} separately. Keeping the exact
linear coefficient matters because an error of order $g$ times
the allowed field radius need not be small.

\subsubsection{The mean of one insertion on equal cells}

Use the allocation of \eqref{eq:splitmean}. Write
$a'{}_{j,M}^\varepsilon$ for the resulting normalized
coefficients in \eqref{eq:singlevar}, restoring $A_{\mathrm{el}}$
for each letter after \eqref{eq:splitmean}. This convention leaves
the physical observable and the zero-source trajectory
unchanged. Proposition~\ref{prop:lowletter} gives
\eqref{eq:tworow} at fixed temperature also for this
allocation. Consequently the preceding proof applies verbatim,
with $a',b'$ in the factorization. To obtain a lower bound,
however, we need constants uniform as the temperature decreases.
We shall use the sum with its signs before applying the estimates.

In the unrestricted single sum the original anchor
remains only an estimation label. Thus, for the first
term of \eqref{eq:splitmean}, the monomial collection
used in \eqref{eq:lowletter} commutes with the projection.
For the second, the cell determines the term and its
paths. There is no sum of moduli over the original
microscopic anchors in this calculation.

\begin{lemma}\label{lem:survival}
Under the hypotheses of Proposition~\ref{prop:lowletter},
use a bar for the spatial mean. On equal cells
put $s_{j,M}^\varepsilon=\overline{a'}{}_{j,M}^\varepsilon/
(A_{\mathrm{el}}\sqrt u)$. For $2\le j\le v\le k_*$,
\begin{align}
 |s_{j,M}^\varepsilon-\alpha_M^\varepsilon|
   &\le e_M:= C_L(u^{-1/2}+\e^{-c'R}) + C_{L,m,K_+}P T^{\kappa_2},
                                               \label{eq:survival}\\
 |s_{v,M}^\varepsilon-s_{j,M}^\varepsilon|
   &\le e_M\ell_j^{-q_{\mathrm{i}}+\eta_M/2}.        \label{eq:signedscale}
\end{align}
Here $\kappa_2>0$, $q_{\mathrm{i}}$ is fixed in \eqref{eq:probeinput}
and the two estimates use common enlarged constants.
The first constant includes the fixed local parameters
and grows at most polynomially in the wave ranges.
\end{lemma}
\begin{proof}
\emph{The first integration.}
Write $\epsilon$ for $u^{-1/2}+\exp(-c'R)$ plus a
term $C_{L,m,K_+}PT^{\kappa_2}$ with the exponent
reduced to include all electronic rows below.
Use the centre assignments of Lemma~\ref{lem:centre} and
$K=K_M$ from \eqref{eq:coldhistory}. For one charge
take the uniform average over the $M^2$ sites and
divide by $A_{\mathrm{el}}\sqrt u$ before estimating any
coefficient. Write $\mathcal L_j$ for this signed
one-letter list at level $j$ and $N=B^2$ for the
number of cells.

Define $\mathcal P_j$ to be the sum of isolated
singletons at their original sites $i$, with empty
plaquette list, endpoint $\varepsilon$ at $i$, and
coefficient
\[
        \frac{\alpha_M^\varepsilon}{N}
                  \exp[-g_j/(2K)] .
\]
At step one the variable is unreduced. At later steps
take its rewritten constant part. Indeed, with no
other object present the endpoint and the only centre
coincide. There is no local translating current and
the normalized Gaussian expectation of the noise
character is $\exp(-[\mathfrak f_0]_0/(2K))$.
As in \eqref{eq:singleupdate} this uses the full
covariance, including the constant Gaussian mode
absorbed by the common angle. At the second step
the singleton is assigned to itself and its rewrite
has no nonconstant part. It acquires precisely
$\exp(-[\mathfrak f_1]_0/(2K))$. These statements
omit the occupied vacuum multipliers, which we charge
to the error. In particular at the first output the
projection defined above is still empty.

For an error list at level one use the positive sum
defined above with the additional factor
\[
       \exp\{\epsilon'(|X|+N(P))\}
       (1+\operatorname{\sysr{diam}}(X\cup E)/\ell_1)^3
\]
on each family $P$, where $X$ denotes its centres and
$E$ its actual endpoints. Use a fixed small
$\epsilon'>0$. We claim that $\mathcal L_1-\mathcal P_1$
costs $C_L\epsilon$ with this weight.
For the remainder of \eqref{eq:lowletter}, the sum
over initial supports is at most the rooted row
times $N$, cancelling its $1/N$. The path estimate
\eqref{eq:linklength} keeps the cube. For one local
component the only Fourier charge is the prescribed
one, so there is no growing Fourier sum in $K_+$.
If more components occur, charge each to a piece of
a disconnected angular object incident on it, using
the piece weights of the marked and electronic rows.
This is exactly the component count of
Proposition~\ref{prop:entryone}. The spare exponential
is available as in Lemma~\ref{lem:spread}.

For the free singleton terms the whole input weight
summed over $i$ is $O(1)$ by \eqref{eq:signedmixed}.
If another object occurs in their group, exclude the
empty forest in the tree estimate for the first gas.
The additional factor is at most $\exp(C_L b)-1$,
where $b$ is the unlabelled row before cancellation
of isolated stiffness and empty sites. By
\eqref{eq:incoming}, \eqref{eq:firstrows} and
\eqref{eq:coldhistory} this row is at most
$C_L\epsilon$. The same diameter and spare weights
are allowed. For the unaccompanied singleton,
\eqref{eq:pointvac} gives $|a_0|\le|\mu_{\mathrm{w}}|/2$
on one centre, hence $|\exp(-a_0)-1|\le C_L\epsilon$.
This proves the claim without estimating an absolute
value at a prescribed fine position.

\emph{The last interaction of the letter.}
With the zero-letter trajectory fixed, let $\mathcal T_k$
advance a single physical list one step. It is linear
in that list. Let $\mathcal T_k^0$ retain only terms
without attachments and set the occupied vacuum
multiplier to one. Write
$\mathcal U_{j,a}=\mathcal T_{j-1}^0\cdots\mathcal T_a^0$,
with $\mathcal U_{a,a}=1$. The singleton calculation
gives $\mathcal T_k^0\mathcal P_k=\mathcal P_{k+1}$.
Hence
\begin{equation}\label{eq:forced}
 \begin{split}
 \mathcal D_1&=\mathcal L_1-\mathcal P_1,\qquad
 \mathcal D_{k+1}=(\mathcal T_k-\mathcal T_k^0)\mathcal L_k,\\
 \mathcal L_j-\mathcal P_j&=\sum_{a=1}^j\mathcal U_{j,a}\mathcal D_a .
 \end{split}
\end{equation}
Indeed the first two differences after entry are
$\mathcal T_1^0\mathcal D_1+\mathcal D_2$ and
$\mathcal T_2^0(\mathcal T_1^0\mathcal D_1+\mathcal D_2)+\mathcal D_3$.
Here $\mathcal D_3$ acts through the full input
$\mathcal L_2=\mathcal T_1\mathcal L_1$. Thus every
earlier interaction is included when the last one
is specified.

\emph{The cost at its scale.}
Put $d(P)=\operatorname{\sysr{diam}}(X(P)\cup E(P))$,
without the original physical anchor. Use $h_a(P)$
of Section~\ref{loc:14.5} on the indicated coefficients, retaining
their decompositions. On the equal cells $\ell_a=l^a$.
We claim that for $1\le a\le k_*$,
\begin{equation}\label{eq:letterdefect}
 \sum_{P\ {\mathrm{in}}\ \mathcal D_a}
 h_a(P)(1+d(P)/\ell_a)^3
       \le C_L\epsilon/\ell_a .
\end{equation}
At entry absorb $\ell_1=l$ into $C_L$. For the later
steps use the equal-cell estimate \eqref{eq:coldhistory}
of Section~\ref{loc:15.2} and \eqref{eq:allheads} in the moving rows,
\[
 \sum_{k=1}^{k_*}\ell_k b_k+\sup_{1\le k\le k_*}\ell_k Z_k
       \le C_L\epsilon .
\]
Indeed \eqref{eq:firstrows} includes the long row at
zero twist and $|\mu_{\mathrm{w}}|\le C_L\epsilon$ by
\eqref{eq:coldhistory}, so $e=C_L\epsilon$ is admissible
in \eqref{eq:allheads}. The permanent inputs use the
physical weights with no explicit derivatives.

We need the size reserve of Lemma~\ref{lem:spread}
with a constant uniform in the cold parameters.
Start the full $\mathcal L_1$ with the weight above,
including the free singletons, at cost $C_L$.
Carry its initial diameter factor along each history,
multiplying by $(D(Q)/\ell_k)^3$ for each delayed or
permanent input $Q$ first attached at step $k$, with
$D(Q)=B$ for a permanent input. Write $J$ for this
product including the initial factor. As in that lemma,
\[
 \sum_{P\ {\mathrm{in}}\ \mathcal L_k}
        J h_k(P)\exp\{\epsilon'(|X(P)|+N(P))\}\le C_L .
\]
Indeed the new diameter factors are already in $Z_k$
and there is no diameter weight at the physical output
of \eqref{eq:allconv}. Endpoint counts add, and the
new centres are a subset of the old marked centres
and the assigned ordinary sets $S_o$. Thus the extra
exponential only charges $\exp(\epsilon'|S_o|)$ on
each ordinary input, within the $\exp(2|S_o|)$ reserve
of Proposition~\ref{prop:allheads}. This argument
applies first to the surviving unlabelled rows and
then conditionally on the incoming physical history.
The latter estimate has norm at most one with no sum
over translations of the letter.

For $\mathcal D_{k+1}$ restrict this last step.
If $S$ is the receiving set of the incoming letter,
the forest with at least one attachment costs at most
\[
 \exp\{D_s(z_m+z_o)|S|\}-1,\qquad
 z_m\le l^2 Z_k,\quad z_o\le C_L b_k ,
\]
before the zone decrease. On the empty forest
the difference of the vacuum multiplier from one
costs at most $C_L b_k |S|\exp(C_L b_k |S|)$ by
\eqref{eq:pointvac} and the trace bound
$|a_k|\le C_P b_k/\ell_k^2$ in
Proposition~\ref{prop:allBstep}. Use
$\e^v-1\le v\e^v$ for $v\ge0$. The zone decrease
pays the exponentials as in \eqref{eq:allconv}.
The remaining factor is at most
$C_L(b_k+Z_k)|X_{\mathrm{in}}|\le C_L\epsilon |X_{\mathrm{in}}|/\ell_k$
since $|S|\le |X_{\mathrm{in}}|$. Spend half the incoming
size reserve on $|X_{\mathrm{in}}|$. The other half
suffices at the output since the path argument of
Lemma~\ref{lem:spread} gives
\[
 (1+d(P)/\ell_{k+1})^3
        \le C_L J(1+|X(P)|+N(P))^3 .
\]
This reads the retained weight once. Absorb the
single factor $\ell_{k+1}/\ell_k=l$ in $C_L$ to get
\eqref{eq:letterdefect}.

\emph{Propagation after the last interaction.}
Let $\pi_j$ sum the single rewritten zero-plaquette
constant sector defined above, before the factor
$\exp(g_j/(2K))$ in \eqref{eq:singlevar}. For one
family at $a$ put $\beta_k(P)=\pi_k\mathcal U_{k,a}P$,
$d=d(P)$ and $\lambda_k=\exp(-[\mathfrak f_k]_0/(2K))$.
For $a\le k<k_*$,
\[
 |\beta_{k+1}(P)-\lambda_k\beta_k(P)|
 \le C_L h_a(P)(1+d/\ell_a)^{q_{\mathrm{i}}}l^{-q_{\mathrm{i}}(k-a)} .
\]
To see this, the isolated steps have norm at most one,
the centres decrease by inclusion and the endpoints
stay fixed. Take the first $b\ge a$ with $\ell_b\ge16d$,
extending the length sequence only for this definition.
By $b+3$, if reached, one rewritten variable remains
by the grouping argument of Lemma~\ref{lem:collapse}.
After that the constant cannot feed its complement
and \eqref{eq:probeinput} contracts the complement
by $l^{-q_{\mathrm{i}}}$ per step. Since
$\ell_b\le C_l(\ell_a+d)$, its contribution to the
next projection, also for $k\le b+3$, is bounded by
\[
 C_L h_a(P)\min\{1,((\ell_a+d)/\ell_k)^{q_{\mathrm{i}}}\}.
\]
There are no occupied multipliers in this calculation.
On the constant sector the endpoint charges sum to
$\varepsilon$. Compare the noise character to charge
$\varepsilon$ at any one endpoint. The latter has
expectation $\lambda_k$ and the mean absolute
difference is at most
$C\min(1,d/\ell_k)(1+\sum_u|h_u|)$ by the variance
estimate preceding \eqref{eq:singleupdate}. The endpoint
weights pay the parenthesis. Since $q_{\mathrm{i}}<1$ this
gives the claimed bound, also for coincident endpoints.

Put $B_j=\pi_j(\mathcal L_j-\mathcal P_j)$. For
$1\le j<k_*$ apply $\pi_{j+1}$ to \eqref{eq:forced}
and subtract $\lambda_j B_j$. The new input costs
$\sum_{P\ {\mathrm{in}}\ \mathcal D_{j+1}} h_{j+1}(P)$.
For every earlier input the preceding difference
bound uses only $q_{\mathrm{i}}<1$ of the three diameter
powers in \eqref{eq:letterdefect}. Thus
\begin{align*}
 |B_{j+1}-\lambda_j B_j|
 &\le C_L\epsilon\biggl(\ell_{j+1}^{-1}+
    \sum_{a=1}^j\ell_a^{-1}l^{-q_{\mathrm{i}}(j-a)}\biggr)\\
 &\le C_L'\epsilon\,\ell_j^{-q_{\mathrm{i}}},
\end{align*}
since $\sum_{a\ge1}\ell_a^{q_{\mathrm{i}}-1}=1/(l^{1-q_{\mathrm{i}}}-1)$.
Only the error is propagated by this estimate.
Indeed $\pi_1$ kills both unreduced lists, so $B_1=0$,
whereas for $j\ge2$,
\[
  \e^{g_j/(2K)}\pi_j\mathcal P_j=\alpha_M^\varepsilon,
  \qquad
  \e^{g_j/(2K)}B_j=s_{j,M}^\varepsilon-\alpha_M^\varepsilon .
\]

By $\e^{g_{j+1}/(2K)}\lambda_j=\e^{g_j/(2K)}$,
the normalized increment is bounded by
\[
 \Bigl|\e^{g_{j+1}/(2K)}B_{j+1}-\e^{g_j/(2K)}B_j\Bigr|
 \le C_L\epsilon\,\ell_{j+1}^{\eta_M/2}\ell_j^{-q_{\mathrm{i}}} .
\]
Here Lemma~\ref{lem:singlerun} gives the diagonal estimate.
After fixing the ranges raise the lower end of the
cold interval so that the exponential of its bounded
error divided by $2K$ is at most two. The remaining
factor $l^{\eta_M/2}$ is polynomial in the ranges.
Since $\eta_M\le\eta_+<q_*/2$ and $q_*<q_{\mathrm{i}}$,
the ratio of successive majorants is at most
$l^{-q_{\mathrm{i}}+\eta_+/2}\le l^{-3q_{\mathrm{i}}/4}<1$.
Sum from step one for \eqref{eq:survival}, and from
step $j\ge2$ for \eqref{eq:signedscale}. In particular
no fixed-temperature bound on a prescribed physical
letter enters this sum.
\end{proof}

\paragraph{The mean after the angular integrations.}
The prescribed cell average and the flat average are different.
In \eqref{eq:splitmean} we subtract and add the flat mean in
the cell of each insertion before extending the coefficients
outside the support of the tests. The two first derivatives
are split separately. All four products and the mixed derivative
of the logarithm are retained. The resulting allocation gives
the very same $Q_M$ and the same $\mathcal F_M$. Denote its two
final coefficients by $a'_M,b'_M$, in the original units.
Proposition~\ref{prop:lowletter} supplies the fixed-temperature
row for this allocation. Thus averaging its factorization gives
\[
 \mathcal A_M=\overline{a'_M}\,\overline{b'_M}
                           +O_T(B^{-\delta}).
\]
There is no need to identify the two allocations of a single
insertion at any particular step.

To estimate these last two means divide each by
$A_{\mathrm{el}}\sqrt{u_M}$. The factor $\sqrt{u_M}$ is the
radius in the angular representation. The free insertion in
cell $i$ is now $\alpha_M^\varepsilon n_i^\varepsilon/B^2$
with $\alpha_M^\varepsilon$ equal to $\alpha_M$ or its
conjugate. The sum over the cells cancels $B^{-2}$.
Lemma~\ref{lem:survival}, applied at $j=k_*$, bounds the error
in each normalized mean by
\[
 e_M=C_L(u_M^{-1/2}+\e^{-c'R})
                    +C_{L,m,K_+}PT^{\kappa_2}.
\]
After the first two Gaussian integrations the normalization
in \eqref{eq:singlevar} cancels the factor
$\exp(-g_2/(2K_M))$ of the free insertion. The errors are grouped according to the
last interaction with an unmarked term. Their sum is bounded
in the units of the insertion, uniformly in the number of steps.

\begin{proposition}\label{prop:positivepair}
With the choices of Theorem~\ref{thm:main}, $\mathcal A_\infty>0$.
\end{proposition}
\begin{proof}
On the equal-cell subsequence we have proved
\begin{equation}\label{eq:signresponse}
 \biggl|\frac{\mathcal A_M}{A_{\mathrm{el}}^2m}
              -\frac{u_M}{m}|\alpha_M|^2\biggr|
 \le\frac{u_M}{m}(2|\alpha_M|e_M+e_M^2)
      +\frac{C_T B^{-\delta}}{A_{\mathrm{el}}^2m}.
\end{equation}
The last term vanishes as $M\to\infty$ at fixed $U,T$.
The bound would give no such conclusion in a simultaneous
limit with $T$ tending to zero. The first term can be made
smaller than $A_{\mathrm d}(\mu)/4$ in the same order of
choices as in Section~\ref{loc:16.6}. First choose the ranges, then the
lower end of the interval of $m$, finally $U_0$ on this compact
interval. Here $P T^{\kappa_2}\to0$ and $g\to0$. By
Proposition~\ref{prop:origin} and \eqref{eq:signedmixed},
$u_M|\alpha_M|^2/m$ is then within $A_{\mathrm d}(\mu)/4$
of $A_{\mathrm d}(\mu)$ on a tail. Taking the real part and
using the common limit from \eqref{eq:meanproduct} proves
$\mathcal A_\infty\ge A_{\mathrm{el}}^2m A_{\mathrm d}(\mu)/2>0$.
\end{proof}

\needspace{7\baselineskip}

\subsection{Algebraic decay of the pair correlation}\label{loc:17.7}

The sign estimate on equal cells and the common limit in
Section~\ref{loc:17.5} bound both finite-volume means away from
zero for all sufficiently large integer sides. We retain their
actual values in order to keep the error estimate in
\eqref{eq:meanpoint}.

We may now divide in \eqref{eq:meanpoint}. Subtracting
\eqref{eq:meanproduct} from both equalities shows that the
individual factors differ from their means by $O_T(B^{-\delta})$.
Thus for all sufficiently large integer sides,
\begin{equation}\label{eq:scalarpair}
 G_M(h,0;\tau)=\mathcal A_M\mathcal F_M(h)
                 \bigl[1+O_T((1+|h|)^{-\delta})\bigr] .
\end{equation}
We returned to site units by \eqref{eq:cellpos}. The factor
$n$ in the error is allowed at fixed $U,T$. The formula is
uniform in time and holds also for the time average.

Let $C_{\mathrm{tor}}$ be the constant of Appendix~\ref{loc:D.3}
and put $L_M=B^{-\eta_M}\exp(-C_{\mathrm{tor}}/K_M)$.
Combining Lemma~\ref{lem:shape} with \eqref{eq:shapefull},
we obtain for every nonzero displacement $h$
\begin{equation}\label{eq:toruspair}
 G_M(h,0;\tau)=\mathcal A_M L_M\Phi_{D_M}(h/M)
          \bigl[1+O_T((1+|h|)^{-\delta})\bigr] .
\end{equation}
Indeed, for $B|h|/M\ge1$ the error in the potential is
$O(M/(B|h|))$. For the remaining nonzero displacements $|h|$
is bounded at fixed $T$, and the right hand scale
$L_M\Phi_{D_M}(h/M)$ is bounded above and below by positive
constants by \eqref{eq:origin}.

For
$|h|\to\infty$ with $|h|/M\to0$, use \eqref{eq:origin} again.
Since $M/B\to n$ and
$|\eta_M-\eta_\infty|\log(M)=O_T(M^{-b}\log(M))=o(1)$,
we obtain \eqref{eq:plane} with
\begin{equation}\label{eq:planeconstant}
 A=\mathcal A_\infty n^{\eta_\infty}
       \exp(-C_{\mathrm{tor}}/K_\infty+g_0/D_\infty)>0.
\end{equation}
This proves Theorem~\ref{thm:main}(ii).

\clearpage

\section{The superconducting regime}\label{loc:18}\label{sec:conclusions}

We return to the question raised in the Introduction. The repulsion
acts on two electrons at the same site. The pair we have followed
consists of electrons on diagonally adjacent sites, with opposite
signs for the two diagonals. In this channel the matrix element
of the repulsion vanishes to first order. The first nontrivial
contribution comes from the response of the other electrons.
Section~\ref{loc:2} determines its sign and selects the attractive mode.
We can now distinguish the consequences of this attraction from
those of the collective fluctuations at much larger distances.

\needspace{7\baselineskip}

\subsection{The finite-volume correlation profile}\label{loc:18.1}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.94\linewidth]{Figures/17-profile.pdf}
 \caption{Two sequences of displacements on a square torus. In
the first the short-distance singularity of the torus Green
function determines the asymptotics. In the second its value at
the limiting displacement $v$ is needed.}\label{fig:profile}
\end{figure}

In the periodic Gibbs state $\av{P_x}=0$ exactly. The two
regimes of separation are shown in Figure~\ref{fig:profile}. Our result
concerns what happens if a pair is created on the diagonal bonds through the origin
and annihilated on those through $h$. By \eqref{eq:plane} and
\eqref{eq:planeconstant}, for $1\ll |h|\ll M$,
\[
 |h|^{\eta_\infty}\av{P_h(\tau)P_0^\dagger}\longrightarrow A>0.
\]
Both inequalities on the distance are essential here. The first
allows us to neglect the short distance terms, including the
dependence on the insertion times. The second allows us to
ignore the shape of the square. At distances comparable with
$M$ we must keep the whole function $\Phi_{D_M}$. For example,
if $h/M\to v\ne0$ on the unit torus, \eqref{eq:toruspair} gives
\[
 M^{\eta_\infty}G_M(h,0;\tau)\ \longrightarrow\
 \mathcal A_\infty n^{\eta_\infty}
       \exp(-C_{\mathrm{tor}}/K_\infty)\Phi_{D_\infty}(v).
\]
Indeed the error in the exponent multiplied by $\log(M)$ tends
to zero, and the Green function is continuous off the origin.
We shall eliminate the common amplitude using the susceptibility.

Since $\eta_\infty>0$, the correlation itself tends to zero.
Since $\eta_\infty<1$, even its sum over an annulus with radii
$R$ and $2R$, with $R\to\infty$ and $R/M\to0$, grows as
$R^{2-\eta_\infty}$ up to constant factors. Indeed the estimate
is uniform on the annulus and the number of sites is of order
$R^2$. The full time-integrated response satisfies
\[
 \chi_{\fd,M}\longrightarrow\infty,\qquad
 \frac{\chi_{\fd,M}}{M^2}\longrightarrow0 .
\]
This coexistence of decay and a divergent response is the
quasi-long-range order of the electronic pairs. A computation
of the covariance of the auxiliary field alone would have left
open the value, and even the nonvanishing, of $A$.

\needspace{7\baselineskip}

\subsection{Divergence of the pair susceptibility}\label{loc:18.2}

The definition of $\mathcal A_M$ in \eqref{eq:meanresponse}
was convenient for averaging over translations. The susceptibility
uses a different average. In fact \eqref{eq:normalization} reads
\begin{equation}\label{eq:weightedresponse}
 64T\chi_{\fd,M}=\sum_h\mathcal F_M(h)Q_M(h).
\end{equation}
Only now, after \eqref{eq:scalarpair}, can we replace $Q_M(h)$ in
this weighted sum by the same scalar, with a small relative error
in the sum.

Sum the time average in \eqref{eq:toruspair} on the
punctured grid. By \eqref{eq:sitesum} the main sum divided by
$M^2$ is $I_{D_M}+O(M^{-1})$ after removing $\mathcal A_M L_M$.
The corresponding error sum is $O_T(M^{-\delta})$ since
$\delta+\eta_M<2$. The omitted origin costs $O_T(1)$ in
\eqref{eq:weightedresponse}, hence $O_T(M^{-2+\eta_M})$ in
these units. It follows that
\begin{equation}\label{eq:chifinite}
 64T\chi_{\fd,M}=\mathcal A_M L_M M^2 I_{D_M}
                           \bigl[1+O_T(M^{-\delta})\bigr].
\end{equation}
Taking the limit at fixed parameters gives Theorem~\ref{thm:main}(iii)
with
\begin{equation}\label{eq:chiconstant}
 C_\chi=\frac{\mathcal A_\infty}{64T}\,
 n^{\eta_\infty}\e^{-C_{\mathrm{tor}}/K_\infty} I_{D_\infty}>0 .
\end{equation}
The factor $1/T$ appears because the susceptibility integrates
over time whereas $Q_M$ uses a time average.

\needspace{7\baselineskip}

\subsection{The relation between stiffness and decay exponent}\label{loc:18.3}

The same coefficient $D_\infty$ enters the cost of a long
wavelength phase variation and the variance of a phase difference.
In the first calculation one sums over all compatible windings.
In the second the logarithmic variance comes from the nonconstant
modes. This accounts for the two functions of $D_\infty$,
\[
 \Upsilon_\infty=\Y(D_\infty),\qquad
 \eta_\infty=(2\pi D_\infty)^{-1}.
\]
Thus one can determine the decay exponent from a measurement
of the limiting curvature of the free energy in units of temperature.
One inverts $\Y$ on its increasing large-stiffness interval. Although exponentially small for large
$m$, the winding correction is independent of the side in the
limit. Replacing $D_\infty$ by $\Upsilon_\infty$ would give
a different exponent.

\needspace{7\baselineskip}

\subsection{The relation between the two amplitudes}\label{loc:18.4}

The comparison can be made without estimating the electronic
coefficient a second time. In particular it is insensitive to
a common nonzero rescaling of $P_x$ and $B_{\fd}$ preserving
\eqref{eq:normalization}.
\begin{proof}[Proof of Corollary~\ref{cor:amplitudes}]
Divide \eqref{eq:chiconstant} by \eqref{eq:planeconstant}. The
factors $\mathcal A_\infty$, $n^{\eta_\infty}$ and
$\exp(-C_{\mathrm{tor}}/K_\infty)$ cancel, giving
\[
  \frac{64T C_\chi}{A}=\e^{-g_0/D_\infty} I_{D_\infty}.
\]
The factor $64$ comes from the four diagonal pairs in
\eqref{eq:normalization}. The same cancellation can be seen
directly in the normalized profile proved in the next subsection.
Indeed, taking $|h|\to\infty$ with $|h|/M\to0$ in
\eqref{eq:observable} with $D_\infty$, and multiplying by
$(|h|/M)^{\eta_\infty}$, gives $A/(64TC_\chi)$ on the left by
\eqref{eq:plane} and \eqref{eq:susc}, and
$\e^{g_0/D_\infty}/I_{D_\infty}$ on the right by \eqref{eq:origin}.
\end{proof}

\needspace{7\baselineskip}

\subsection{Completion of the proof of the main theorems}\label{loc:18.5}

Divide \eqref{eq:toruspair} by \eqref{eq:chifinite}. Both
$\mathcal A_M$ and $L_M$ cancel on the same square. In
particular, no estimate on the rate of convergence of
$\mathcal A_M$ is necessary. We have obtained \eqref{eq:observable}
with $D_M$ in place of $\widehat D_M$.

By Appendix~\ref{loc:D.3},
\[
 \biggl|\partial_D\log\biggl(\frac{\Phi_D(h/M)}{I_D}\biggr)\biggr|
                     \le C_T(1+\log(M)),\qquad h\ne0 .
\]
Apply \eqref{eq:inverseerror} to change $D_M$ into either
$\widehat D_M$ or $D_\infty$. The relative cost is
$O_T(M^{-b/2})$. Since $|h|\le M$, we can take
$\gamma=\min\{\delta,b/2\}$ in Theorem~\ref{thm:profile}.
The argument works equally for an individual time and for
the time average.

For $h/M\to v\ne0$ the normalized correlation therefore tends
to $\Phi_{D_\infty}(v)/I_{D_\infty}$. For $1\ll|h|\ll M$ one
recovers the plane power. The first limit uses the integral
over the square, the second the finite part $g_0$ at the origin.

We specify how the choices in the proof can be made simultaneously.
Fix $\mu$ in \eqref{eq:mu} and the accuracy in \eqref{eq:relative}.
In Section~\ref{loc:16.6} and Proposition~\ref{prop:positivepair} take the
ranges large enough for both errors. Fix $q_*$ as in
Section~\ref{loc:17.2}. The lower bound on $m$ can now be chosen
to give both the required accuracy and $\eta_+<q_*/2$. Take
a compact interval above this lower bound. On this interval
$a=-m+\log(m)/(2\pi)$ stays bounded. Theorem~\ref{thm:temps}
selects a single bulk solution for each $m$ once $U$ is
sufficiently small. By \eqref{eq:window} and
Lemma~\ref{lem:initial},
\[
 U^2\log(1/T)=U^2 X_U\log(4)+O(U^2)
            =\frac{1}{\rho_0|\lambda_*|}+O(U).
\]
In particular we can satisfy the small-temperature requirements
of both estimates by decreasing the common upper bound on $U$.
The number of infrared integrations is unrestricted by this
choice. At fixed $U,T$ take the largest of the lower bounds on
$M$ for the electronic estimates, the construction of the cells,
the terminal integral and the two responses. This proves the
assertions of Section~\ref{sec:main} for the same Gibbs state
on every sufficiently large integer square.

The precision in \eqref{eq:spacing} matters here. Two distinct
fixed $a$'s give temperatures differing by order $T^2$, with the
lower temperature at the larger $m$ since $a$ decreases with $m$.
The leading exponential alone does not distinguish our negative
targets from the positive ones in Section~\ref{sec:strategy}.

\needspace{7\baselineskip}

\subsection{Conclusions and open problems}\label{loc:18.6}

At these temperatures the limiting curvature of the free energy
is strictly positive and determines the exponent of the
quasi-long-range order of the electronic pairs. This is
superconductivity in the equilibrium sense of Section~\ref{sec:main}.
Distances are measured in lattice spacings.

Theorem~\ref{thm:temps} locates a unique zero of the bulk mass
in the window \eqref{eq:window} fixed by the early electronic
flow. Whether this zero is a thermodynamic transition, whether
there is a unique transition and what happens as $T\downarrow0$
at fixed $U>0$ remain open here. The proof uses derivatives of
equilibrium traces. It gives no zero-frequency transport limit
and in particular does not establish vanishing electrical
resistivity.

\clearpage

\appendix
\setcounter{section}{0}
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\theHsection}{app.\Alph{section}}

\addtocontents{toc}{\protect\needspace{5\baselineskip}}
\phantomsection
\addcontentsline{toc}{chapter}{Appendices}
{\centering\Large\bfseries Appendices\par}
\medskip

\section{Spectral estimates}\label{loc:A}\label{app:spec}

\needspace{7\baselineskip}

\subsection{The static kernel on the free curve}\label{loc:A.1}

We prove the estimates used in Theorem~\ref{thm:gap} and
Corollary~\ref{cor:overlap}. We keep the flat angular variables of
\eqref{eq:weightmode} and put $d=(\cos\varphi,\sin\varphi)$.
The important point in expanding \eqref{eq:level} is to keep the
angles fixed as we vary the chemical potential.

\paragraph{The analytic tail.}
Replace $\mu$ by $z$, $|z|\le R<1$, and put
\[
 V_i=\sqrt{(1-c_i^2z/2)(1-d_i^2z/2)}-zc_i d_i/2,\qquad
 H_i=1-V_i .
\]
For $0\le z<1$, $V_i$ is the cosine of half the transfer in coordinate $i$. All coefficients of $H_i$ are nonnegative.
Indeed its first derivative at zero is $(c_i+d_i)^2/4$, and with
$a=c_i^2/2$, $b=d_i^2/2$ its second derivative is
$(a-b)^2[(1-az)(1-bz)]^{-3/2}/4$. Taking $s=1/2$ in
\eqref{eq:level} at $z=R$ gives $\sum H_i(R)\le R$ by $e\ge0$.
In particular $\Re V_i>0$. With $\sigma=4s(1-s)$,
$r_i=\sqrt{1-\sigma+\sigma V_i^2}$ is analytic on the principal branch.
The inequality $|r_i|^2\ge\sigma |V_i|^2-(1-\sigma)$ gives
$\Re r_i\ge\sqrt\sigma\Re V_i$, hence
$|1+r_i|^2\ge\sigma|1+V_i|^2$. Rationalizing $1-r_i$ yields
$|1-r_i|\le |1-V_i|$. Thus with $\alpha=n_i^2$ and $j\ne i$,
\[
 |1-r_i+\alpha e/2|
 \le(1-\alpha/2)H_i(R)+(\alpha/2)H_j(R)+\alpha R/2\le R .
\]
The two inverse square roots in \eqref{eq:level} each have argument
of modulus less than $\pi/4$. Their averaged product has positive
real part and constant term one. The $n$th Fourier coefficient of its
real part on the circle of radius $R$ has modulus at most its mean
one. For $n>0$ this coefficient is half the $n$th Taylor coefficient
times $R^n$. Letting $R$ increase to one proves the pointwise bound
two at every positive order. In particular the polynomial $P$ of
degree 20 satisfies
\[
 \|\mathcal K-P\|_\infty\le 2\mu^{21}/(1-\mu)
       <0.001\delta\mu^2t^{19}.
\]

\needspace{7\baselineskip}

\subsection{Certification of the gap}\label{loc:A.2}

We give the finite sums for reproducing the bounds. All finite decimals
in this appendix denote rationals. Work in total degree at most 20 in
$z,X,Y$ and write $E=z+\sqrt{1-X}+\sqrt{1-Y}-2$. Form
\[
 B=\sum_{j+k\le20}
 \frac{\binom{2j}j^2\binom{2k}k^2 E^{j+k}}
 {32^{j+k}\binom{j+k}j(1-X)^{(2j+1)/4}(1-Y)^{(2k+1)/4}} .
\]
Indeed the angular mean of $n_1^{2j}n_2^{2k}$ equals
$\binom{2j}j\binom{2k}k/(4^{j+k}\binom{j+k}j)$ by integration in polar
coordinates of the Gaussian moments. The remaining factors follow
by expanding the two square roots in $e$. Multiply each coefficient
of $z^a X^b Y^c$ by $4^l/[(2l+1)\binom{2l}l]$, $l=b+c$, the integral
of $\sigma^l$. Substitute for $X,Y$ respectively the following
polynomial series with $i=1,2$,
\[
 z(c_i^2+d_i^2)/2-z^2c_i^2d_i^2/2+
 zc_i d_i\sqrt{1-zc_i^2/2}\sqrt{1-zd_i^2/2}.
\]
This is $1-V_i^2$. At degree $n$ the angular degree is at most $2n$.
In particular all truncations above leave orders through 20 unchanged.

\paragraph{Rational sums.}
Let $A_{nab}$ be the coefficients of $z^n\e^{\ii(a\theta-b\varphi)}$
in the result. For clarity the following recursion specifies the
arithmetic independently of any polynomial package.
\begin{enumerate}
\item In a factor $(1-X)^{-p}$ start at $u_0=1$ and use
$u_{j+1}=u_j(p+j)/(j+1)$. Collect the coefficients of each $E^l$
in $B$. Going from $l=20$ down to zero, multiply the accumulated
polynomial by $E$, add the coefficient at $l$, and discard degrees
above $20-l$.
\item After the integration in $s$, use Horner's rule first in $Y$
and then in $X$. For the first coordinate, a term $z^n c_1^h d_1^k$
adds $2^{-h-k}\binom hi\binom kj$ at $(n,h-2i,2j-k)$ for
$0\le i\le h$, $0\le j\le k$. For the second coordinate multiply
each such entry by $(-1)^{(a-b)/2}$. Products add the three indices.
Keep $0\le n\le20$. This gives 6181 nonzero entries.
\end{enumerate}
Reflection, a quarter turn and interchange of the two arguments give $A_{nab}=A_{n,-a,-b}=A_{nba}$,
real, and $a=b\bmod4$ on the support. Write
$T_{ab}=\sum_n A_{nab}\mu^n$,
$R_{ab}=\sum_{n=2}^{20}|A_{nab}|x^{n-2}$ and
$H=\{a:3\le |a|\le40\}$. Summing the above recursion gives
\[
\begin{array}{c|r}
 \text{sum or maximum}&\text{upper bound in units of }\delta\\ \hline
 \sum_{b\in H} R_{0b},\quad\sum_{b\in H} R_{2b}&4602,\quad10.5\\
 R_{1,-3},\quad\sum_{b\in H\setminus\{-3\}}R_{1b}&5355,\quad84\\
 \max_{a\in H,\ a\ {\mathrm{even}}}\sum_{b\in H}R_{ab}&18.4\\
 \sum_{b\in H,\ b\ne3}R_{3b}&13.3\\
 \max_{a\ {\mathrm{odd}},\,5\le|a|\le40}\sum_{5\le|b|\le40}R_{ab}&0.13
\end{array}
\]
The high block apart from the two diagonals at $\pm3$ starts at
degree four. For every $0\le n\le20$, $A_{nii}\ge0$ for $i=0,1,3$,
$A_{n,2,-2}\ge|A_{n,2,2}|$. In particular $T_{00}\ge1$,
$T_{11}\ge\mu/24+\mu^2/32$. The coefficients of $T_{2,-2}-T_{22}$
at degrees two through five are at least $1/640,0.002,0.0018,0.0015$.
This proves the first inequality of \eqref{eq:twoforms}, since
$b_*(x)/27<88$ and $0.001t^{19}\le\mu^2/90$.

\paragraph{Eliminating the low modes.}
On $q^\perp$ divide the polynomial by $\mu^2$. In class zero modulo
four, completing the square at the constant costs at most
$\mu^2(4602\delta)^2$. In class two the remaining low cosine has
nonnegative diagonal and its row to the high cosines costs
$10.5\delta t^2$ by adding opposite entries. Thus the loss in either
even class is bounded by $30\delta t^2$ including the high block.

For class one set $D_j=T_{jj}/\mu^2$, $S=T_{1,-3}/\mu^2$.
To check the only cancellation needed in the odd block form
$P_1=\mu D_1(D_3/\mu+76\delta/x)-S^2$. Explicitly its coefficient
$p_k$ is the sum over $i+j=k$, $i,j\ge0$, of
\[
 A_{i+1,1,1}(A_{j+3,3,3}+\mathbf1_{j=0}76\delta/x)
                   -A_{i+2,1,-3}A_{j+2,1,-3}
\]
with missing coefficients zero. The same rational sums give
$p_0+\sum_{k=1}^{36}\min(p_k,0)x^k>108\cdot10^{-9}$.
Consequently $S^2/D_1\le D_3+76\delta t$. Since $D_1\ge170000\delta$,
completion at mode 1 bounds the loss on mode $-3$ and the remaining
modes by $\delta t$ times the matrix
\[
 \begin{pmatrix}76&16\\16&0.18\end{pmatrix}\le80\,\mathrm{Id}.
\]
Indeed $13.3+5355\cdot84/170000<16$ and
$0.13+84^2/170000<0.18$. Reflection gives the other odd class.
Restoring the analytic tail proves \eqref{eq:twoforms}.

\needspace{7\baselineskip}

\subsection{The physical form factor}\label{loc:A.3}

In the sine basis put $I=\{6,10,\ldots,38\}$ and
$B_{nji}=A_{n,j,i}-A_{n,j,-i}$. Directly from the same recurrence,
\begin{align*}
 x^2|B_{4,6,2}|&<2.564\delta,\qquad
 \sum_{j\in I,n\ge4}|B_{nj2}|x^{n-2}<5.29\delta,\\
 \sum_{j\in I,i\in I\cup\{2\},n\ge4}(j/2)|B_{nji}|x^{n-2}
       &<16.1\delta .
\end{align*}
After removing $\delta\mu^2t^2$ a convex majorant for the first
column, including the analytic tail, is
\[
 \delta^{-1}\sum_{j\in I,\,4\le n\le20}|B_{nj2}|x^{n-2}t^{n-4}
      +0.001t^{17}.
\]
Its chord is bounded by
$2.564+2.727t\le0.00227 b_*(xt)$, by the derivative and the value
at one. The high sine block costs at most $19\delta\mu^2$ by the even
row estimate. Finally $q_j/q$ extends across the axes with modulus
at most $j/2$ by the geometric series. At each higher order $n$
the output on a flat unit vector in $B_2$ has norm at most two and at most
$n$ sine components with $j/2\le n$. Cauchy--Schwarz bounds the
remaining quotient by $2\sum_{n\ge21}n^{3/2}\mu^n
<0.1\delta\mu^2t^2$ uniformly, as successive terms have ratio below
$0.33$. This proves the continuous extension and the bound used in
Corollary~\ref{cor:overlap}.

\clearpage

\section{Fermionic integration}\label{loc:B}\label{app:B}

There are two reasons for keeping the positions in the fermionic
expansion. The first is that a large vertex can be used on a much
smaller set of momenta than the one on which it was constructed.
The second is that an external field may be small only after
integration in one of its arguments. The first issue occurs already
in the proof of Theorem~\ref{thm:cut}. The second will be essential
in Section~\ref{loc:7.6}.

\needspace{7\baselineskip}

\subsection{Ordered expectations}\label{loc:B.1}\label{app:b1}

\paragraph{Absolute series.}
We use the order of the fields and the tree formula of
Proposition~\ref{prop:uv}. As in the text, $\pairing{\cdot}$ denotes
a pairing with the measure specified at its use, while $\av{\cdot}$
denotes the electronic expectation. Expand each commuting argument
in a power series. In the
absolute sum $\|\cdot\|_\bullet$ multiply its coefficient of index
$\gamma$ by $R^\gamma$ before summing. We use the same convention
for variations, Hilbert norms and trace norms. A product therefore
keeps all assignments of occurrences, also at coinciding indices.

\paragraph{Position and input marginals.}
For a positive measure on a list of positions call the
marginal at a slot bounded by $B$ if it is dominated by
$B$ times the reference measure there. Use spacetime
measure for a field, also counting its sector, and
counting measure for a discrete input. Take the positive
sum of the coefficient variations with their radii before
forming this marginal. A contact between slots is allowed.

To calculate it at a fermion slot $a$ of a translation
invariant kernel, put $x_a=0$ and use the relative measure
$\dd K_\omega(x,y)$ with $s$ commuting slots at offsets
$y_\lambda$. The absolute measure after substitution is
dominated, before dropping any positions, by
\[
  \dd z\,\dd|K_\omega|(x,y)
          \prod_{\lambda=1}^s A_\lambda(z+y_\lambda).
\]
Here $z$ is the position at $a$, $A_\lambda$ the sum of
the absolute input series at its argument, including any
synthesis paths, and time translation signs have modulus
one. One can include a tree weight by adjoining the input
paths to a tree of the old positions and including its
weight in $|K_\omega|$. If $A_\lambda\le A$, write
$R_{\omega,a;\gamma}(z)$ for the contributions at Taylor
index $\gamma$ to the density of this marginal at $z$.
For a specified sector $\alpha$,
\begin{equation}\label{eq:fixedslotrow}
 \sum_{\omega:\omega_a=\alpha}
   \sup_z\sum_\gamma R_{\omega,a;\gamma}(z)
 \le A^s\sum_{\omega:\omega_a=\alpha}\int\dd|K_\omega|.
\end{equation}
This holds termwise by Tonelli, using the displayed
representative. For a scalar omit the sector sum and fix any
commuting slot as origin. Changing the origin subtracts the same
offset from every position and preserves relative tree
lengths. The order matters even for the unit contact
$R_i(z)=\one_{\{\mathbf z=i\}}$ on the lattice. Its sum
is one whereas the separate suprema sum to $M^2$.

For an input $i$ at one specified occurrence $\lambda$,
use the corresponding part $A_{\lambda,i}$ in that
factor. The entire mass at this index, per sector list,
is at most
\begin{equation}\label{eq:fixedslotcolumn}
   A^{s-1}\|A_{\lambda,i}\|_1\int\dd|K_\omega| .
\end{equation}
Indeed integrate $z$ last at fixed offsets, with all
other inputs bounded. The column uses exactly the measure
of $z$. This also works for a scalar anchored at a
commuting slot. For incidence anywhere sum over the
$s$ choices, including repetitions. More generally if
two marginals of the same absolute measure $\Gamma$ cost
$B_1,B_2$, Cauchy--Schwarz gives
\begin{equation}\label{eq:slotpair}
 \int |f(x_1)g(x_2)|\,\dd\Gamma
   \le \sqrt{B_1B_2}\,\|f\|_2\|g\|_2
\end{equation}
in the respective reference measures. This needs no
relative density between the tested variables.

\begin{lemma}\label{lem:transport}
At width $t$ let the children be the ordered monomials of a
nonscalar even exponent $J'$. Suppose that for degree $p$
the absolute measure summed over terms and sectors
has every slot marginal bounded by
$\epsilon_p t^{e(p,1)}$, where
\[
 e(p,1)=5/2-3p/4,\qquad \sum_p H_1^p\epsilon_p\le\epsilon_1'.
\]
Here the sum includes the slot types. As in the ordered
fermionic expansion, the Wick expectation is diagonal in the
conserved charge, with the creation and annihilation slots
ordered for the determinant. A tree line with its
incident label fixed costs at most $P_0/t$ in integrated
variation, with bounded partner multiplicity, and the Gram
bound per determinant slot is $C t^{3/4}$. Assume dyadic
refinement with two descendants, assigning each partition
only at contraction or final evaluation. For an insertion $I$
with its centre integrated set
\[
 |I|_{t,L',\bullet}=\sum_p(L't^{3/4})^p
     \sum_{\symbf{\omega}}\sum_\alpha R^\alpha
      \|I_{p,\symbf{\omega},\alpha}\|_{\mathrm{TV}}.
\]
Then the normalized insertion
$\mathbb E_C(I\exp J')/\mathbb E_C\exp J'$ with residual
fermionic argument has norm at width $t/4$ at most
$|I|_{t,L',\bullet}$. The final step may keep width $t$ with
any fixed output base $L_f$. Choose $L'$ first, then $H_1$
large and $P_0\epsilon_1'$ small.
\end{lemma}
\begin{proof}
Introduce a square-zero variable multiplying $I$ in the
exponent and differentiate the logarithm. Only connected
terms containing the insertion remain. To see the tree formula,
give each line joining different vertices an independent
uniform rank. Accept lines in decreasing order when they join
two components. Given the accepted tree and its ranks, each
other line must have rank below the minimum on its tree path.
Integrating the other ranks gives the product of those minima.
The matrix of path minima with diagonal one is an integral
of component indicator Gram matrices over the rank threshold.
Tensor the original Gram vectors with these unit vectors.
Thus the remaining signed Wick sum has its original determinant
bound. This construction is made before taking absolute values.

Root the tree at $I$. Fix the parent slots and sum
from the leaves. At the entering slot of each child sum
its coefficients first, then integrate its marginal
against the entering line in the matching sector. With
the two slot units removed the line costs $P_0t^{-5/2}$.
Restoring all the child's units returns $t^{5/2}$ times
its degree allowance. The bound is uniform before
integrating the parent. This argument also bounds an
arbitrary sublist of the positive product expansion,
by dropping restrictions on the output indices.
For $k\ge1$ labelled children in total
and tree degrees $a$ at the root and $a_j$ elsewhere, the
number of trees times the bijections to already chosen slots,
divided by $k!$, is
\[
 \frac{(k-1)!}{(a-1)!\prod_j(a_j-1)!}
 \frac{a!\prod_j a_j!}{k!}=\frac ak\prod_j a_j.
\]
Indeed the deletion code of a labelled tree lists each vertex
its degree minus one times. Since $\sum_j a_j=2k-a$, the
product and the number of possible degree lists cost at most
a fixed exponential in $k$. Nonroot slot choices, determinant
constants and output weights fit $H_1^p$ after increasing $H_1$.
At the root a surviving slot costs $q=2\cdot4^{-3/4}=1/\sqrt2$
or $L_f/L'$ at the last step. A determinant slot costs $C/L'$.
Writing $x=C'P_0\epsilon_1'\le1/2$, the cost for root degree
$p$ is bounded by
\[
 (q+C/L')^p+
 \sum_{a=1}^p\binom pa(L')^{-a}(q+C/L')^{p-a}
          \sum_{k\ge a}x^k
 \le (q+C/L'+2x/L')^p\le1 .
\]
This includes the scalar root. Each normalized child estimate
uses the coefficient norm before integration. For a vacuum
choose an ordinary root, integrate its origin for the spacetime
volume $\mathcal V$ and sum its first sector for $Ct^{-1/2}$.
Its field units and row cost $t^{5/2}\epsilon_1'$ up to a
constant. The resulting bound is
\[
   C\mathcal V t^2\epsilon_1'
       \sum_{k\ge1}(C'P_0\epsilon_1')^{k-1}.
\]
It holds also on a slightly enlarged disk of activity
multipliers. Exponentiating the logarithmic series identifies
the denominator by continuation from zero, so the quotient
calculation is justified. The Gram power in the hypotheses
is essential. At $J'=0$ even a two-slot insertion of unit
mass costs only $(L')^2t^{3/2}$ at entry, and its scalar
contraction must fit this bound.
\end{proof}

\needspace{7\baselineskip}

\subsection{Line estimates on the fixed curve}\label{loc:B.2}

\paragraph{After the choice of a fixed curve.}
We use the output at $J$ as a new initial condition. Recall
the allowances $v_j$, including the two inputs at $h$, specified
before Lemma~\ref{lem:valcut} in Section~\ref{loc:3.6}. The line
still uses its own denominator. It is the chart in which the line
is tested that is kept fixed.
\begin{lemma}\label{lem:buildline}
Work in the fixed window of \eqref{eq:window}, with
$U^2X_U\to t_*>0$. Take the ordinary input through
$J$ of Proposition~\ref{prop:moveframe}, including
the pre-$J$ quartic tests. Write $\Theta_0=C_A U^{-2}$
for a common bound on the earlier $H'_i$, the Hessian
of $D_{J-1}$ and $d_J^{z-2}\sup|\partial^z n_J|$
for $0\le z\le2$. In the fixed frame use its uniform
geometry, $Z=1+O(U)$ and
\[
  \|D_{J-1}/d_J\|_{d_J,6}\le C,\qquad
  \|n_J\|_{d_J,6}\le CUd_J .
\]
On a prefix starting at $J$ assume the provisional
quartic tests above at each input to be integrated.

Then the line at $j$ and the next quadratic are
determined with
\begin{align}
  \|c_j\|_{d_j,6}+d_j\|s_j\|_{d_j,6}&\le C,\quad
      \int_{\mathrm{sector}}|s_j|\dd p\le C d_j^{3/2},\nonumber\\
  \|n_{j+1}\|_{d_j,6}&\le C_A v_j d_j,\qquad
  \max_{0\le z\le2}d_j^{z-2}\sup|\partial^z n_{j+1}|
           \le\mathcal H',\label{eq:fixedline}\\
  \sup|\partial^z(D_j-D_{J-1})|&\le C_A U^{-2}d_J^{2-z}
                              \qquad(z=0,1).\nonumber
\end{align}
Use enlarged tests at the next input for the quadratic.
With the clock bound on the quartic,
$\mathcal H'\le C_A(1+n_{\mathrm{end}})^{C_A}$. The preliminary
test with $\sqrt U$ alone allows an additional
factor $\exp(C_A/\sqrt U)$ in $\mathcal H'$.
The localized reciprocal on the shell costs $C/d_j$
with an interior margin. On the fixed tube the affine
denominator at $J$ approximates $D_j$ to
$C_A U^{-2}d_J^2$. The new lines meet the hypotheses
of Lemma~\ref{lem:valcut} for the next step.
\end{lemma}
\begin{proof}
Use \eqref{eq:sj} and \eqref{eq:rec}, with the change in the
quartic at $h$ only when continuing past the cut. In particular
the next quadratic is absorbed only after the current line has
been integrated. All estimates in this paragraph are in the bulk.
\paragraph{Bounds fixed before constructing the line.}
At any last tested label $f\ge J$ we need
$M_J\le C_A U^{-2}$ in \eqref{eq:valarray}, uniformly
in $f$. Here the lines after the change of frame
through $f$ need only have the absolute masses,
annular supports in the fixed frame and shell exclusion.
This is a
statement about tests of the old quartics. To prove
it, in Lemma~\ref{lem:movearray} above extend the
range of closing labels in $X_i,Y_i$ to $i\le t\le f$
for $i\le J$, keeping the actual old $H'_i$.
The increments in the first two inequalities of
\eqref{eq:movebounds} have labels $j<J$. The later
measure is used only in $L_t^\circ$. It has absolute
mass $C d_t$ per angle and displacement $C d_t$,
on a common earlier test by nesting. Its two positions
are within $C d_s$ of the earlier curve at every
width $d_s$ used in the two-angle estimate. A bridge
at the closing momentum still requires $d_s\asymp d_t$
by annular exclusion, since the drift to the fixed
frame is $o(d_s)$ at small widths by
\eqref{eq:movedrift}. On the finitely many broad
widths the same exclusion uses small $U$. In the
zero-transfer term the two lines tested by
\eqref{eq:phsquare} both precede $J$. Thus neither
a derivative nor a signed estimate of a future line
enters. Sum the first two inequalities as there, now
with the known $H'_i\le C_A U^{-2}$, to get
\[
 \widehat M_i\le C_A U^{-2}
   +C_A\sum_{j<i}(U^2+U\epsilon_j)\widehat M_j
       \qquad(i\le J).
\]
Here $U^3\sum_{j<J}H'_j=O_A(U^{-1})$. The product
is bounded since $U^2J=O(1)$ and
$\sum_{j<J}\epsilon_j=O(1)$. This proves the claimed
initial bound. The earlier construction uses the
local inversion argument below independently of
this extension of the tests.

Use deterministic upper bounds $M_J=H'_J=C_A U^{-2}$
(enlarging the latter to include the absorption at
$J$), \eqref{eq:valarray} for $M_{j+1}$ and
\[
  W_j^*=C_A[M_j+v_jH'_j+v_j^2(1+j)],\qquad
  H'_{j+1}=H'_j+C_*' W_j^* .
\]
Use $C v_h$ for the possible jump, even before its
coefficient is known. The fixed multiplier $C_*'$
pays for differentiating a profile twice.
For $P_j^*=1+n_{\mathrm{end}}+H'_j+M_j/v_j$ the monotonicity of
$v_j$ gives
\[
 W_j^*\le C_A v_j P_j^*,\qquad
 P_{j+1}^*\le(1+C_Av_j)P_j^*+C\one_{\{j+1=h\}} .
\]
In particular the contribution of $H'_j$ to the
centered recurrence is multiplied by $v_j^2$
before division by $v_{j+1}$. On the clock bound
$\sum_{j=J}^{n_{\mathrm{end}}-1}v_j=O(1+|\log(U)|)$ by comparison
with the harmonic integral up to $h$ and
$n_{\mathrm{end}}-h=O(U^{-1/2})$. Thus $P_j^*$ is polynomial in
$1+n_{\mathrm{end}}$ since $P_J^*=O_A(U^{-3})$. With only the
preliminary bound the sum is $O(U^{-1/2})$. Take
$\mathcal H'$ to dominate all these allowances
on the chosen test. In both cases
$v_J P_J^*=O_A(U^{-2})$ and
$v_{j+1}/v_j\le1+C\sqrt U$ for $j\ge J$. Consequently
\begin{equation}\label{eq:latewidth}
 W_j^*\le C_A U^{-2}\exp(C_A\sqrt U(j-J)),\qquad
 \sum_{j=J}^{n_{\mathrm{end}}-1}d_j^a W_j^*\le C_A U^{-2}d_J^a
 \quad(a=1,2).
\end{equation}
The geometric ratio is at most $4^{-a}\exp(C_A\sqrt U)$.
All bounds have been chosen independently of $f$.

\paragraph{Signed integration on one ray.}
The profile $c_j$ is available on entering step $j$.
The product rule gives, for $0\le z\le2$,
\[
 \sup|\partial^z(c_j n_j)|\le C d_j^{2-z}
 \begin{cases}
    \Theta_0,&j=J,\\
    W_{j-1}^*,&j>J .
 \end{cases}
\]
Use the enlarged test at a nonzero translate for
differences crossing the mask. Elsewhere the product
vanishes. Thus $H'_j$ covers the Hessian of $D_j$,
and \eqref{eq:latewidth} proves the last bound of
\eqref{eq:fixedline}. On a fixed ray use the affine
denominator $L_*$ of $D_{J-1}$ at the radial zero
of its real part at $\pi T$, with frequency term
$-\ii Z\omega$. Taylor expansion about the two central
frequencies gives error $C\Theta_0 d_J^2$ on the
enlarged input tube. The accumulated error for
$D_{j-1},D_j$ there is $O_A(U^{-2}d_J^2)=o(T)$
since $d_J/T\le\exp(C/U)$ and $\ell_T\asymp U^{-2}$.
Hence the frequency margin gives
$|\Im D_j|\ge|\omega|/2$ on the tube. The profiles are
both one deep inside. Outside the initial tube $c_J$
vanishes by the old geometry. Wherever $c_j=0$,
$D_j=D_{j-1}$ and $|D_{j-1}|\ge e_0d_j/4=e_0d_{j+1}$,
so $c_{j+1}=0$. Hence the line is supported on the annulus
of width comparable to $d_j$ in the fixed frame,
also at the last label by the frequency gap. The
condition $e_0d_{N+1}<\pi T/2\le e_0d_N$ gives
$c_{n_{\mathrm{end}}}=0$ at $n_{\mathrm{end}}=N+1$.
The absolute mass per angle is at most $C d_j$.

Using this same value error on every narrower annulus
would cost $U^{-2}(d_J/d_j)^2$ in signed mass units.
Instead let $\rho_j$ solve $\Re D_j(\pi T,\rho_j)=0$
on this ray near the input zero. The displacement is
$O_A(U^{-2}d_J^2)$ by the preceding value and gradient
bounds and radial transversality. Put
\[
 L_j=\partial_\rho\Re D_j(\pi T,\rho_j)(\rho-\rho_j)
           -\ii Z_j\omega,\qquad
 Z_j=-\Im D_j(\pi T,\rho_j)/(\pi T).
\]
Both slopes are positive with uniform margins by
the input bounds and the comparison with $L_*$.
On $|\rho-\rho_j|+|\omega|\le C d_j$,
\[
  |D_j-L_j|+|D_{j-1}-L_j|\le C H'_j d_j^2 .
\]
Indeed inversion and conjugation give equality
for $D_j$ at the two central frequencies at $\rho_j$.
The imaginary radial derivative there costs
$C T H'_j$ by the mixed difference. Telescope first
frequency differences from the central interval and
use Taylor's formula in radius. Add $c_j n_j$ for
the other denominator. Both actual and affine shells
fit the stated tube and $H'_j\sqrt{d_j}=o(1)$.
Thus one can replace $s_j$ by
$[H(|L_j|/d_j)-H(4|L_j|/d_j)]/L_j$ at cost
$C H'_j$ pointwise on the union of the shells.
With constant polar Jacobian $\rho_j$ the latter
integrates to zero by reversing $\rho-\rho_j$ and
$\omega$ simultaneously, even with just one frequency
pair. Restoring the Jacobian costs $C d_j^2$.
The error on measure $O(d_j^2)$ therefore gives
\begin{equation}\label{eq:raymass}
 \biggl|T\sum_\omega\int s_j(\rho,\omega)\rho\dd\rho\biggr|
       \le C H'_j d_j^2\le C d_j^{3/2}.
\end{equation}
Only this integral uses $\rho_j$. The projections
in $L_t^\circ$, the profiles and the angular tests
are unchanged.

\paragraph{Localized inversion.}
We verify the remaining line bounds before using
\eqref{eq:valarray} on the new line. For $J\le l\le j$ put
$b=d_l$. The increment of the denominator is
\[
             D_l-D_{l-1}=c_l n_l .
\]
By the product bound above and the six-moment estimate on the
preceding output (the entry estimate if $l=J$),
\[
   \sup |c_l n_l|\le C\mathcal H'b^2,\qquad
   \|c_l n_l\|_{b,6}\le C_A\sqrt U\, b .
\]
The supremum is on the full support of $c_l$. For the second
bound localize on a $b,b,\sqrt b$ chart. Indeed for $l>J$ the
input norm costs $C_A v_{l-1}d_{l-1}$, with $d_{l-1}=4b$
and $v_{l-1}\le C\sqrt U$. The profile on this chart is
already available when we form the product. In the $t=d_j$
chart, orders $a=1,2$ of $c_l n_l/t$ scaled by $t$
and enhanced by at most one tangent factor $t^{-1/2}$
cost at most $C\mathcal H' b^{2-a}t^{a-3/2}$ by
the product estimate above. The sums are bounded by
$C\mathcal H'd_J/\sqrt t$ and
$C(1+n_{\mathrm{end}})\mathcal H'\sqrt t$, respectively, both
$o(1)$. The value costs $C_A U^{-2}d_J^2/t$. For the
entry $D_{J-1}/t$ the corresponding orders are
bounded. Indeed its tangential derivative before
division by $t$ is $O(\sqrt t+\Theta_0 t)$ by
following the curve and using conjugation at
the first frequencies. Scaled second derivatives
with at most one tangent cost $C\Theta_0\sqrt t$.

For clarity these low derivatives control localized
unweighted variation. In the dual rescaled coordinates
$X$ for time and normal position, $Y$ for the tangent,
apply Cauchy--Schwarz with squared weight
$(1+|X|^2)(1+|X|^2+Y^2)$. The reciprocal integrates
in $Y$ to $C(1+|X|^2)^{-3/2}$. The rotated lattice
sum is bounded by comparison on unit cells with
the Jacobian $t^{-5/2}$, canceled by the support
volume in Parseval. A divided time difference
controls shortest time by the sine bound.
Thus on its own chart each $c_l n_l$ has unweighted
variation at most $C_A\mathcal H' b^{3/2}$, using
the value, the two derivative estimates with one
tangent allowed, and the scaled derivatives of
the local mask. Restriction to a finer chart costs
a constant. For the normalized sum the unweighted
contribution is $O_A(\mathcal H'd_J^{3/2}/T)=o(1)$. The
pure sixth power of distance before the final
localization costs
$C_A\sqrt U\sum_{l=J}^j(t/d_l)^5\le C'_A\sqrt U$.
These two bounds suffice by the product inequality.
For the old denominator the term with all derivatives
on the final mask uses the unweighted estimate on
a larger chart. For $a\ge1$ derivatives falling on
the old symbol the entry norm gives the factor
$(t/d_J)^{a-1}$ by nesting.

The same low derivative argument bounds all fixed
outer derivatives of smooth compositions in unweighted
variation. For the six moments use the product rule
through order six on their inputs. Repeated frequency
differences use the integral of each outer derivative
along the segment between the two arguments. This
gives products of differences times outer derivatives
at convex combinations of finitely many translates,
still with the same low derivative bounds. For
inversion continue $1/z$ smoothly across a disk
strictly inside the excluded region before composing.
This gives a uniform localized allowance for the
scaled reciprocal and profiles, including the next
profile since $d_{j+1}=d_j/4$. Fix it from the old
part with unit slack in the inner norms, then take
$U$ small for the new part to fit. This closes the
profile induction without a seventh derivative.
The line has the stated integrated norm, pointwise
bound and masses by support. Now
Estimate~\ref{est:sector} at $p=2,F=1$ gives the
raw norm for $n_{j+1}$ with $v=v_j$. Recompute the
centered tests through $f=j$ using the initial bound
proved above. Lemma~\ref{lem:valcut} gives the
quadratic bound with $W_j^*$, closing the induction.
In particular $n_{J+1}$ is used with the newly
computed $c_{J+1}$ for the next absorption.
\end{proof}

\needspace{7\baselineskip}

\subsection{External arguments}\label{loc:B.3}\label{app:b4}

We give the version needed for the physical insertions in
\eqref{eq:physicalmarks}. All sources enter at the first step.
The covariance is independent of them. In particular neither
differentiation of a running denominator nor an estimate on a
derivative of a spectral projection is involved.

\paragraph{The sign at a contact.}
Give each occurrence its own odd generator, order the complete
list before doing a contraction, and use the induced order on
each sublist. For a pair $\psi_i^-\psi_j^+$ the operator which
deletes it is $C_{ij}\partial_j^+\partial_i^-$ with left
derivatives. The even operators for disjoint pairs commute.
Exponentiating their sum therefore gives every partial pairing
once, with its deletion sign. Evaluation on the physical
fields commutes with the remaining Wick integrations by
multilinearity. At coincident times the two orders still use
opposite boundary values.
For example
at a tie in one free mode of energy $\xi$ write
$u=(1+\exp(\beta\xi))^{-1}$. In the order $+,-,+,-$
the direct and nested pairings give $u^2+u(1-u)=u$.
The mixed coefficient in the logarithm is $u-u^2$.
The second pairing uses opposite boundary values.
Subtracting a continuous low line on each pair and
then summing its two possible assignments gives back
these same numbers by multilinearity.

Let $A_i,A_{12}$ be the source coefficients in the exponent
with a minus sign as in \eqref{eq:cutlaw}, before integration.
The moment inputs are $-A_i$ and $A_1A_2-A_{12}$, including
the scalar component. With $X_j^I$ the coefficients in the
logarithm of the normalized insertion, denote the one-step
normalized expectation by $\Pi_j$. Direct expansion gives
\[
 X_{j+1}^i=\Pi_j X_j^i,\qquad
 X_{j+1}^{12}=\Pi_j X_j^{12}+\mathcal K_j(X_j^1,X_j^2),
 \qquad
 \mathcal K_j(X,Y)=\Pi_j(XY)-(\Pi_j X)(\Pi_j Y).
\]
Thus only the second term joins the two trees. At the cut put
$B_I=X_h^I$. The mixed moment there is $B_{12}+B_1B_2$,
and the two factors in the product are transported as a single
insertion once the auxiliary field is introduced.

\paragraph{Summation to the cut.}
Use the norm of Lemma~\ref{lem:transport} with the source centres
fixed, summing all remaining fermion positions. Keep the tree
weight of Section~\ref{loc:7.2}, including the centre of each
local source. Write $\ell_T=\log(1/T)$ and allow
$Q_T=\exp[(1+\ell_T)^C]$ per prescribed source.
Use the ordered time jump with the
remaining sublist and the regular Gram bound as in
Proposition~\ref{prop:uv}. With $r=1,2$ activated terminal
groups of bounded initial degree and $q$ ordinary
quartics the tree rooted at a group has $q+r-1$
lines and leaves at most $2q+C r$ fields. Use an
integrated line for every ordinary child and a point
bound for entry into the other prescribed group.
At a fixed slot base the extra series is bounded by
$Q_T^{C r}(C' U)^q(q+r)^{q+r-2}/q!$ at order $q$,
with the singleton tree counted once. This is summable
by the factorial bound. No inverse power of $T$ per
ordinary surviving field enters.

Take $D_i=X_j^i$ in the following count.
\paragraph{Summing the possible joins.}
For compatible placements of the singleton tensors
and their products let $a_j^I$ be the integrated norm of $X_j^I$ at the input, with the preceding convention. Include a tensor carrying both letters directly in
$X^{12}$, without a singleton for either end. Use the
same positive sums and spatial weights for all lists.
Denote by $b_{j,i}$ the part of the norm of $D_i$ with
positive active degree. Take $q_0<1$ above the two slot factors estimated below, by first
choosing $L'$ large and then $\epsilon_1'$ small. We have
\begin{equation}\label{eq:activejoin}
 a_{j+1}^i\le a_j^i-(1-q_0)b_{j,i},\qquad
 a_{j+1}^{12}\le a_j^{12}+C b_{j,1}b_{j,2}.
\end{equation}
Indeed the one-insertion multiplier at active degree
$p$ is at most $q_0^p$ by Lemma~\ref{lem:transport}.
For the join the disconnected product has already
cancelled. Root at the first insertion. With $k$
ordinary children use the one-sector estimate on each
from Estimate~\ref{est:sector} and
Proposition~\ref{prop:weighinput}. Just one edge
enters the second insertion, possibly from an ordinary
vertex. At fixed $x$, frequency inversion bounds its time supremum by
$Ct\int |s_{j,\theta}(x,\tau)|\dd\tau\le
C\exp(-\lambda |x|^{1/4})$, since only $O(t/T)$ frequencies
occur. Interpolate this estimate with exponent $(1+\ell_T)^{-1}$
against the point bound $Ct^{3/2}$ from the sector mass.
Since $t\gtrsim T$, this gives $Ct^{3/2}$ at the common rate
$\lambda/(1+\ell_T)$. It pays the missing slot
powers before either endpoint is summed. The active
degree at both insertions must be positive. At tree
degree $d$ the slot sum at either is bounded by
$d!(2\cdot4^{-3/4}+(1+C)/L')^p\le d!$, using one
ordered minor. The deletion code on $k+2$ vertices
sums the degree factorials for at most $C^{k+1}k!$,
cancelled up to the exponential by the ordinary Taylor
factorial. Thus the series in the ordinary row is
geometric. These bounds retain all pending positions.

Since $0\le b_{j,i}\le a_j^i$, multiplying the two
singleton bounds gives
\[
 (1-q_0^2)b_{j,1}b_{j,2}
 \le a_j^1a_j^2-a_{j+1}^1a_{j+1}^2 .
\]
Consequently for every prefix ending at $l\le h$,
\begin{equation}\label{eq:joinprefix}
 a_l^{12}+a_l^1a_l^2
 \le a_0^{12}+\max\{1,C/(1-q_0^2)\}\,a_0^1a_0^2 .
\end{equation}
This holds also with $a_l^{12}$ summed separately
over the initial contact and the joining stages.
Start with the two ultraviolet bounds separately.
At each $j\ge0$ only the new group costs $C b_{j,1}b_{j,2}$,
and every older group passes through a one-insertion
map. The initial weights and the sum over
placements cost at most an enlarged $Q_T$ by the local support
of the sources and the ordered ultraviolet bound.
We also keep the orders of this absolutely convergent expansion
to recover spatial decay after the large-field estimate.
\paragraph{Orders before the pairing integral.}
One can retain three counts on the insertions.
Let $q$ count ordinary ultraviolet quartics in the marked
components, excluding the sources. Let
$n$ sum the orders $a$ of ordinary children attached to
marked trees at $0\le j<h$ in \eqref{eq:sector}.
Count each child at its use, with the current quartic of
order one and no further count on its descendants.
Let $m$ sum the active degrees before each such step, counting both inputs to a
join. The integration at the cut
carries no further counts. In the bounds above on $B_I$
use the sum of the separate coefficient norms
\begin{equation}\label{eq:releaseorders}
 \sum_{m,q,n\ge0}\e^{\eta m}(c_1/U)^q(c_1/v)^n
          \|B_{I;m,q,n}\|,\qquad v=C_0\sqrt U .
\end{equation}
Here take $0<\eta<(\log(2))/2$ fixed before the choice
of slot bases and choose $c_1>0$ small after them,
then $U$ small. The bound includes the spatial weight
of Proposition~\ref{prop:weighinput} at a common reduced
rate. The two powers of the small parameters apply to
different vertices.

Indeed put a variable on each of the three counts.
In the ultraviolet logarithm expand in the ordinary
quartics, taking only connected components with a
marked input. The weighted series is bounded by the
one above with $C'U$ replaced by $C'c_1$. It converges
for small $c_1$ by $q!\ge(q/\e)^q$ for $q\ge1$.
At a later step multiply the ordinary representatives
of order $a$ by the same formal monomial in numerator
and denominator of $\Pi_j$. Keep all propagators,
subtractions and the original ordinary recursion fixed.
Multiply a marked input of active degree $p$ by the
monomial of degree $p$ in the first variable. Thus
the disconnected product cancels at each triple of
counts, since on disconnected lists all counts add.
This use of the auxiliary denominator is the connected
tree identity of Lemma~\ref{lem:transport} on the
given representatives.

By $p\le4a$ on ordinary children, \eqref{eq:sector}
with the spatial estimates gives a weighted ordinary
row at most $\epsilon_*=\sum_{a\ge1}(C_{H_1}c_1)^a$
after extracting the width power. In the singleton and
join estimates use respectively
\[
  \e^\eta(1/\sqrt2+C/L'+2C'P_0\epsilon_*/L'),
  \qquad \e^\eta(1/\sqrt2+(1+C)/L')
\]
as slot bases, taking the final ratio $L_f/L'$
at most $1/\sqrt2$. Both are below a common $q_*<1$
by taking $L'$ large, then $H_1$ large and $c_1$ small.
The preceding telescoping inequality
therefore applies with $q_*$ in place of $q_0$ in
the absolute coefficient norm. There is no cost at
$p=0$, even across an arbitrarily long string of
inactive steps.

Thus each term at the cut has either one tree containing both
centres or two separate rooted trees. The absolute sums with
fixed centres are bounded in both cases. Summability in the
second centre requires a connection between the two trees.
We shall establish it in Section~\ref{loc:8.1} after the
integration of the complementary field.

\needspace{7\baselineskip}

\subsection{Complementary minors}\label{loc:B.4}

\begin{proof}[Proof of Proposition~\ref{prop:wick}]
In dimension $n$ the complementary identification of exterior
powers identifies $C_j(A)$ up to transpose and unitary maps
with $\bigwedge^{n-j}A$. A rank-one derivative in direction
$uv^*$ of the latter is exterior multiplication by $u$
times $\bigwedge^{n-j-1}A$ times contraction by $v$.
This follows by expanding the alternating product in its
slots. Both outer maps have norm bounded by the length of
their vector. Iterate and use singular value expansions of
the directions. Taylor's formula then gives
\[
 \|d_c C_j(I+B_0+E)\|\le W b_0^j\exp(b_0\|E\|_1).
\]
For $B=U_1\Sigma V_1^*$ use $W_c=\min(\Sigma,I)^{1/2}$
as in Section~\ref{loc:7.3} and put $P_c=(I+B)^{-1}$
where the inverse exists.
Let $A_s,H_s$ project on singular values in $(0,1)$ and
$[1,\infty)$ and $D_s=A_s\sqrt\Sigma$. One has
$P_c-I=U_1W_c Y W_c V_1^*$ with
\[
 Y=-A_s-H_sU_1^*V_1H_s+
     (D_sV_1^*-H_sU_1^*)P_c(U_1D_s-V_1H_s).
\]
The small-small block follows from $P_c-I=-B+BP_cB$,
the mixed blocks from $-BP_c=-P_cB$, and the large-large
block from $P_c-I$ itself. Zero singular directions give zero
on the corresponding side. The displayed $Y$ factors through
$I\oplus P_c$ with outside maps of bounded norm. The $j$th
exterior power of that direct sum has norm at most the maximum
of $\|\bigwedge^l P_c\|$ over $0\le l\le j$. Thus
\[
 \|d_c\det(I+B)\bigwedge^j Y\|\le W(Cb_0)^j\exp(b_0\|E\|_1).
\]
Use this bound once between the exterior row of
$SU_1W_c$ and the exterior column of $W_cV_1^*H$
in \eqref{eq:borderwick}, including $d_c$. Their
norms cost at most the products of the individual
row and column lengths by the Gram inequality.
The integrated slot bounds apply with the same numerical
frame to every coefficient and
$\Tr W_c^2\le\|B_0\|_1+\|E\|_1$. Only the exponential
factorial of the vertices is left. Summation gives
\[
 \|\mathfrak W(B_0+E)\|_\bullet\le
 W E_{\mathrm{ins}}\exp\big(g_0\|B_0\|_1+(b_0+g_0)\|E\|_1\big).
\]
At a singular matrix take a limit from invertible
ones in \eqref{eq:borderwick} and use Fatou's inequality
for the absolute coefficient integrals and sums.
No singular vector is differentiated.

For $k$ trace-norm unit directions extract $z_1\cdots z_k$
at $E=\sum z_i E_i$ on circles of radius $(b_0+g_0)^{-1}$.
Cauchy's integral in the coefficient norm costs
$[\e(b_0+g_0)]^k$ times the bound at zero.
Here $\|E\|_1$ can reach $k/(b_0+g_0)$, so a hypothesis
restricted to the unit ball would not justify this step.
The two integrated slots work for every $E$ by unitarity
and $0\le W_c\le I$. Insert the coefficients of $\Delta$
in the mixed derivatives and sum with $1/k!$.
\end{proof}

\clearpage

\section{Gaussian integration}\label{loc:C}

In the comparison of exceptional regions two operations change
a Gaussian integral. A positive quadratic error reduces its
precision, whereas the separation into regions replaces a joint
covariance by its diagonal blocks. We give the estimates for
these operations on the actual ranges of the covariances.

\needspace{7\baselineskip}

\subsection{Common Gaussian domination}\label{loc:C.1}

\begin{proof}[Proof of Lemma~\ref{lem:common}]
Condition only on $X=x$. In the $Y$ marginal the conditional
mean is $V_{YX}V_{XX}^{-1}x=Lx+O(\eta)|x|$ and the centred
covariance is bounded by $V_{YY}$. In the $Z$ marginal the
mean $a$ satisfies $|a|\le C\eta|x|$ and the covariance is
$I+B=V_{ZZ}-V_{ZX}V_{XX}^{-1}V_{XZ}$. Thus
\[
 \|B\|\le b+C\eta^2,\qquad
 \|B\|_{\mathrm{HS}}^2\le 2H_\gamma+C\eta^4\dim X.
\]
Write $q=p/(p-1)$. Apply H\"older in the conditional
probability with exponents $4q$ for each of the two
quadratic exponentials and $r$ for $g_\gamma$, where
$1/r=1-1/(2q)$. In particular $1<r<p$.

For the first exponential split $(x,Y)$ into $Jx$, the
error in regression and the centred conditional noise.
Bound the squared norm after applying $A_\circ^{1/2}$ by
three times the sum of the three squares. The noise costs
at most $\exp(C_p\Tr A_\circ)$ by diagonalizing its real
Gaussian quadratic, since $p$ is fixed and $\|A_\circ\|=o(1)$.
The deterministic exponent is bounded by
$C_p(\pairing{x,J^* A_\circ Jx}+\eta^2|x|^2)$. The corresponding
cost for the second exponential is
$\exp[C_p(\Tr A_\gamma+\eta^2|x|^2)]$.

For the $L^r$ estimate compare the conditional $Z$ law
to standard Gaussian. Its density $g$ satisfies, for
$l=p/(p-r)=2q-1$ and $l\|B\|\le1/4$,
\begin{equation}\label{eq:realcost}
 \log\bigl(\|g\|_l\bigr)\le C l(\|B\|_{\mathrm{HS}}^2+|a|^2).
\end{equation}
Indeed the contribution of an eigenvalue $t$ of $B$
and the corresponding mean coordinate $a_j$ is
\[
 -\frac{l-1}{2l}\log(1+t)
 -\frac{1}{2l}\log(1-(l-1)t)
 +\frac{(l-1)a_j^2}{2(1-(l-1)t)}
\]
by completing the square. The linear logarithmic terms
cancel. The quadratic coefficient at zero mean is
$(l-1)/4$, and summing the remaining series gives
the stated bound. Thus the loss for $H_\gamma$ in
\eqref{eq:common} is at most $Cq$, independently of
dimension. Take $b$ small and then $T$ small to meet
the norm test. H\"older against $|g_\gamma|^r$ gives
the claimed cost.
Finally the density of $X$ relative to $\gamma_0$ is at
most $\exp(C\eta(\dim X+|x|^2))$ by the eigenvalue bounds.
This proves \eqref{eq:common}. In particular
$\|A_*\|=o(s)$ and $\Tr A_*\le C_p(H_\circ+\eta\dim X)$.
Only the exponentially small term pays the full dimension.
\end{proof}

\needspace{7\baselineskip}

\subsection{Restricted covariances}\label{loc:C.2}

\begin{proof}[Proof of Proposition~\ref{prop:whiten}]
For $x$ the upper bound on $P_x$ gives a uniform bound
on every inverse marginal square root by compression of
$P_x^{-1}\ge C^{-1}I$. Apply the entry estimate of
Lemma~\ref{lem:localGaussian} between these maps.
For $\xi$ the inverse marginal square roots may grow
with the mesh. We first remove them from the estimate.

Suppress the common scalar $1/(2c_\nabla)$ in the
covariance, which cancels on whitening. Put
$\mathcal H=(\ell^2,\|\cdot\|_\alpha)$ with the mesh
area convention and
$\mathcal J v=(v,\nabla_h v,\sqrt\alpha\,\lambda_h v)$.
For a whitened restriction test $l$ on $U$, extend its
functional by restriction to all constrained fields. Put
$w=G_\alpha l$. Its energy $\pairing{w,B_\alpha w}$ is the
variance of the functional. Choose a smooth cutoff $\chi$
equal to one on the cells of $U$, vanishing outside a
fixed enlargement with bounded first two differences.
One can convolve the indicator of an enlarged set at a
fixed smaller length before sampling. For $Qv=0$,
\[
 l(v)=l(P_c\chi v)=\pairing{w,B_\alpha P_c\chi v}.
\]
Indeed $P_c\chi v$ is constrained and agrees on every
cell in $U$. The product rules and the bump bounds of
Lemma~\ref{lem:localGaussian} bound this functional by
$C\sqrt{\pairing{w,B_\alpha w}}\|(\mathcal J v)_{U^+}\|$, where $U^+$
is a fixed enlargement including the stencils. Represent
it on the range of this last restriction by its Riesz
vector, extended by zero on the orthogonal complement.
This is a linear map of norm at most $C$ from the entire
whitened test space, regardless of the shape or number
of components of $U$. Consequently it suffices to bound
the cell blocks of
\[
        \mathcal J G_\alpha \mathcal J^*
       =(\mathcal J P_c)\mathcal L_\alpha^{-1}(\mathcal J P_c)^* .
\]

\paragraph{One cutoff.}

Write $L=\mathcal L_\alpha$ and $R=L^{-1}$ from
$\mathcal H^*$ to $\mathcal H$. For a smooth cutoff
$\chi$ on a box of bounded side with bounded first two
differences, the commutator $[L,\chi]$ is bounded in
Schatten class four from $\mathcal H$ to $\mathcal H^*$,
uniformly in the mesh. To prove this, localize to a
slightly larger periodic box of fixed side by multiplication
with a smooth cutoff equal to one on the needed stencils.
This multiplication followed by zero extension is bounded
in $\mathcal H$ by the product rules. On the box the
embedding into the norm
$\|v\|_2^2+\alpha\|\nabla_h v\|_2^2$ under a square root
has singular values
\[
 \biggl(\frac{1+\alpha\lambda}{1+\lambda+\alpha\lambda^2}
                                                     \biggr)^{1/2}
 \le C(1+\lambda)^{-1/2}.
\]
Their fourth powers sum uniformly since the Laplacian
eigenvalue for a shortest Fourier index $j$ is at least
$c|j|^2$ and $\sum_{\Z^2}(1+|j|^2)^{-2}<\infty$.

In the gradient form of $[\lambda_h,\chi]$ the terms
with both gradients on the arguments cancel. Each
remaining product has one undifferentiated argument
on a translated site and one gradient, times a bounded
first difference of $\chi$. In the fourth-order form use
\[
 [\lambda_h^2,\chi]=\lambda_h[\lambda_h,\chi]
                                      +[\lambda_h,\chi]\lambda_h .
\]
One argument carries $\sqrt\alpha\,\lambda_h$. The other
carries $\sqrt\alpha[\lambda_h,\chi]$, bounded into
$\ell^2$ by the weaker local norm just estimated, since
the two opposite first differences on a constant input
combine into a second difference. Each product thus uses
one Schatten-four map and one bounded map. For $L$ one
must include $P_c^*[B_\alpha,\chi]P_c$ and the terms
where the commutator hits $P_c,P_c^*$ or $Q^*Q$.
The latter have bounded rank, since each affected cell
contributes at most two vectors and only boundedly many
cells are met. Their norms between the indicated spaces
are bounded by the bump and cutoff estimates. The same
proof bounds the commutator using only the local energy
on a fixed enlargement of its support on the input side.

\paragraph{Two separated cuts.}

Write $T_i=(\mathcal J P_c)_i$. For distant $i,j$ take two nested
cutoffs $\chi_1,\chi_2$ around $i$, the first equal to one
on the full support of $T_i$, the second equal to one
on both sides of the stencil of $[L,\chi_1]$. Both vanish
on the support of $T_j$, and their supports have bounded
side. Since $\chi R-R\chi=R[L,\chi]R$,
\[
 T_i R T_j^*
   =T_i R[L,\chi_1]R[L,\chi_2]R T_j^* .
\]
The rightmost $R T_j^*$ maps into the local energy
near the second cutoff at cost $C\e^{-c\dist(i,j)}$.
Indeed conjugate $L$ as in Lemma~\ref{lem:localGaussian},
using the distance from $j$. The source is bounded in
the weighted dual norm because its stencil is fixed.
Insert a third fixed cutoff on the right of $[L,\chi_2]$,
equal to one on its full stencil. The product rule bounds
the norm of the resulting localized $R T_j^*$ in $\mathcal H$
by this same exponential. The one-cut estimate therefore bounds
$[L,\chi_2] R T_j^*$ in Schatten class four with that
exponential. The other commutator has bounded fourth
norm. The product is Hilbert--Schmidt by Cauchy--Schwarz
on the two positive squares, with the same decay.
All cutoffs used here fit once the required minimum
separation is increased by a fixed number of cells.

Two more nested cutoffs give, also on the plane,
\begin{equation}\label{eq:cuttrace}
 \|T_i R T_j^*\|_{\mathrm{tr}}\le C\e^{-c\dist(i,j)}
           \qquad(\dist(i,j)\ge C_0)
\end{equation}
in trace norm. Indeed insert two further commutators
by the same identity, with the exponential on the
last one. The two successive pairs, including the
intervening bounded inverses, are Hilbert--Schmidt.
Their product has trace norm bounded by the product
of these norms by testing against a contraction and
using trace Cauchy--Schwarz. On the plane truncate
the smoothed weight at increasing heights with
uniformly bounded first and second differences of
its logarithm. All four commutators are local and
the last energy estimate passes to the limit.

The endpoint maps factor through direct sums over $U^+,V^+$.
Summing the squared Hilbert--Schmidt norms of the intervening
cell blocks proves the second bound. Schur summation on the
same blocks proves the first. For many separated components
the enlarged sets of different components are disjoint.
Place $z_{ij}$ on the intervening cell blocks before the
endpoint maps. Its growth consumes only part of the decay
since the distance of the two components is at most the
distance of the cells plus a fixed constant. Summing the
remaining exponential over cells at separation at least
$R_s-O(1)$ proves \eqref{eq:crossradius}. On a subrestriction
use its own endpoint map on the smaller support. This
retains the actual distance from that support even if the
original component extends much farther.
\end{proof}

\clearpage

\section{Fourier analysis on the torus}\label{loc:D}

The torus enters the argument at three different resolutions.
An electronic path can wind already in the fermion expansion.
The radial subtraction involves the diagonal of a massive
covariance on the rescaled lattice. Finally the phase difference
involves a massless Green function on the cell lattice. We keep
the units of each calculation separate.

\needspace{7\baselineskip}

\subsection{Periodization of the fermionic expansion}\label{loc:D.1}\label{app:f1}

There are two different uses of locality. A loss of six powers of
the side in shell units suffices for the bulk subtraction. To join
distant exceptional sets at fixed $U,T$ we also need spatial decay
of the individual kernels. We establish the first estimate without
a spatial exponential. Only then shall we introduce such a weight.

\paragraph{The first nonzero image.}

For a width $d_j$ set $e_j=(Md_j)^{-6}$ and write $\delta_M$
for the grid value minus restriction of the bulk value. Use
the bulk masks also on the grid, updating the denominators there.
The terminal pair mask and form are the same in both calculations.

\begin{proposition}\label{prop:lift}
Use the ordinary bulk terminals and lines of
Estimate~\ref{est:sector} at $\lambda=0$ and their
restrictions to the electronic grid. Use the same
geometry, conserving tests and masks, allowing zero
contributions on the grid. In particular use the product
\[
 \prod_\lambda(1+b_\lambda\operatorname{\sysr{diam}}X_\lambda)^6
 \prod_e(1+b_e|z_e|)^6
\]
on the actual terminal lists $X_\lambda$ and tree
displacements $z_e$ before integration, as proved there.
Let $v=C_0\sqrt U$. In addition suppose the following.
\begin{enumerate}
\item On the bulk shell of width $t$ the localized
reciprocal has variation $C/t$ with a fixed interior
margin. Use the ordinary profile bounds, the bulk
lower bound $cT$ inside the retained cutoff and
the ordered ultraviolet prescription in
Proposition~\ref{prop:uv}.
\item Use the common bare pair of Estimate~\ref{est:sector}
on the residual interval, with $v\asymp g$.
\end{enumerate}
Then the order and return bounds needed for the
comparison follow from that estimate. They also hold
with any fixed enlargement of the order bases on
decreasing $U_0$.
Suppose $d_{n_{\mathrm{end}}-1}\asymp T$ and $S=MT\gtrsim T^{-1/2}$.
The latter will follow from $S_G\ge1$ by \eqref{eq:qG} and the bulk
bounds of Proposition~\ref{prop:bc}. The estimates are \eqref{eq:grid}, with $K_s=H_{0,s;n_{\mathrm{end}}}$
at $s\ge4$ and $K_2=-\Pi_M$ on the grid.
Here $s_j$ denotes the numerical fermionic line and $s\ge2$ in
the last estimate is even. In that norm fix one commuting
spacetime slot, periodize the bulk kernel in all relative
spatial positions and take the variation of the difference
in the remaining spacetime slots, with all transfer masks
retained. In particular
$|b_M-b|+|r_M-r|\le CS^{-6}$.
\end{proposition}
\begin{proof}
Use the common bulk support tests even for lists which
admit no conserving grid assignment. For such a list
the restricted contraction is zero on its grid test by
the support argument of Estimate~\ref{est:sector}.
Start with restricted bulk terminals and periodized tree
lines. For a chord with both sector masks the bulk bound is
$Ct^{3/2}(1+t|\mathbf x|)^{-6}$ at its width $t\ge d_j$.
Indeed the moment bound controls its multiplier and
pure sixth spatial derivatives by $C/t$ and $C/t^7$.
Integrate over the sector of measure at most $Ct^{5/2}$
and use the largest spatial coordinate.
Lift relative positions along the tree, using the original
measures before projecting the output. If the sum of terminal
diameters and tree lengths exceeds $M/3$, its indicator
costs $3^6 e_j$ against the sixth moment. Indeed one plus
the scaled sum is bounded by the product of one plus each
scaled length. On the complement any chord displacement
has length at most $M/3$ in the lift. The sum of its nonzero
images is at most
\[
 Ct^{3/2}\sum_{\nu\in\Z^2\setminus\{0\}}
       (1+tM|\nu|/2)^{-6}\le C't^{3/2} e_j .
\]
The grid sector volume bound persists since $Mt\ge cS\gg1$,
and coincident local contacts are unchanged on these lifts.
\paragraph{Changing a whole minor.}
Freeze the positions, masks and forest parameters.
Let $D_0,D_1$ be two matrices of size $n\ge1$ with
Gram vectors of squared norm at most $m_0$ on both
sides, possibly in different spaces. For the sector
lines take $m_0=Ct^{3/2}$ by splitting the absolute
Fourier density between the two vectors and including
the respective end masks, spin and forest vectors.
Put $\epsilon=\max_{ij}|(D_1-D_0)_{ij}|/m_0$. Then
\begin{equation}\label{eq:minorsegment}
 |\det D_1-\det D_0|
 \le m_0^n\min\{2,n^2\epsilon,\e n^{3/2}\epsilon\}.
\end{equation}
The empty minor has zero difference. Along
$D_\lambda=(1-\lambda)D_0+\lambda D_1$ use the
orthogonal sum of the endpoint vectors multiplied
on both sides by $\sqrt{1-\lambda},\sqrt\lambda$.
This preserves the bound on squared norms. The endpoint
estimate gives the first term. Differentiating the
determinant as a polynomial and bounding every
cofactor by $m_0^{n-1}$ gives the second.

For the third, write $\Delta=D_1-D_0$ as a Gram
matrix using its rows against coordinate vectors,
with conjugations according to the scalar product.
The product of the two maximum norms is at most
$m_0\sqrt n\,\epsilon$. Balance them by reciprocal
rescaling. A second orthogonal sum, now with the
factor $\sqrt{|z|}$ on both sides and the phase of
$z$ on one, gives
\[
 |\det(D_\lambda+z\Delta)|
 \le m_0^n(1+|z|\sqrt n\,\epsilon)^n .
\]
For $\epsilon>0$ take the Cauchy estimate for the
linear coefficient on $|z|=1/(n^{3/2}\epsilon)$
and integrate in $\lambda$. This works at singular
matrices as well. The power is optimal for entry
control alone. For the unitary Fourier matrix $F_n$
take $D_0=F_n$, $D_1=(1-h)F_n$, $0<h<1$.
With $m_0=1$ the error per entry is $h/\sqrt n$
and the modulus of the determinant difference is
$1-(1-h)^n$, with derivative $n$ at zero.

At unit width on the short lifts the spatially
local jump of Proposition~\ref{prop:uv} is
identical, including the order at equal times.
Expand both determinants on the same complementary
sublists for this jump. Each jump minor costs at
most one by the ordered trace estimate. Apply
\eqref{eq:minorsegment} to the smooth remainder
of size $b$ with its common Gram bound $C\ge1$
and entry error divided by $C$. Bounding $b$ by
$n$ in the polynomial leaves exactly the original
sum $\sum_b\binom nb^2 C^b\le(1+\sqrt C)^{2n}$.
No absolute Fourier estimate on the jump is used.

Telescope the product of whole minors. Relative to
the product of the ordinary bounds the image error
costs at most $C e_j\sum_i n_i^{3/2}$, where $n_i$
are the sizes. At order $a$ outside stopped returns,
$\sum_i n_i\le 2a+s$ since at most $4a+2s$ slots
were supplied. The resulting polynomial is paid
once, independently of the waiting time of each slot.

\paragraph{From the initial vertices to the running lines.}
A connected term on $q$ bare
quartics uses at least $q-1$ contractions, leaving at most
$2q+2$ external legs. For $2l\ge6$ the difference is bounded
by $M^{-6}\sum_{q\ge l-1}(CU)^q\le M^{-6}(C'U)^{l-1}$
using the ultraviolet tree and determinant bounds. The
one-vertex bare quartic is identical on restriction.
Thus the quadratic and quartic errors start at $q=1$
and $q=2$, giving $CUM^{-6}$ and $CU^2M^{-6}$.
An estimate of the external diameter alone would fail on a
path returning to its origin after a long excursion.

Use provisional constants $A_1,A_2$ in the first two bounds
for the quartic and quadratic. Since
$\sum_{l\le j}d_l e_l\le d_j e_j/(1-4^{-5})$,
the relative perturbation of a localized denominator is
$O(A_2 v e_j)$ on the shell. Inside the retained cutoff
the absolute change is $O(A_2 v T S^{-6})=o(T)$, so
the denominator remains nonzero there as well. The
profiles are unchanged on both sides of the cut.
To see the support in the inversion, let $N_j=c_j-c_{j+1}$,
let $A$ be the incident mask or product of two masks, and let
$R_j$ extend $D_j^{-1}$ on the shell test containing the support
of $AN_j$. Write $E$ for the grid extension of $\delta_M D_j$
there. On the right below restrict all bulk factors to the grid.
Then on the whole grid
\begin{equation}\label{eq:gridshellsupport}
 A\delta_M s_j=-A N_j R_j^2 E
                   \sum_{k\ge0}(-R_j E)^k .
\end{equation}
Indeed division is needed only where the prefactor is active,
and $\|R_j E\|_{\mathcal W}\le C A_2 v e_j<1/2$.
Since $AN_j$ has bounded variation in the inverse transform,
the difference has variation $C A_2 v e_j/d_j$ and absolute
sector mass $C A_2 v e_j d_j^{3/2}$ by the sector volume.

On this single grid the minor cost improves further.
Use the larger of the two absolute line multipliers
pointwise as a common density. With either end mask
its mass against the squared mask is at most the sum
of the endpoint costs, hence at most $m_0=C d_j^{3/2}$.
The two matrices now have the same row and column
vectors, with a multiplication operator $P_i$ between
them given by the corresponding multiplier divided by
the density, set to zero on its zero set. Both are
contractions. By \eqref{eq:gridshellsupport} the ratio
of the new line to the old one is $(1+R_j E)^{-1}$
on the active support. Hence
\[
 |\det D_1-\det D_0|
 \le m_0^n\min\{2,n\|P_1-P_0\|\},\qquad
 \|P_1-P_0\|\le C A_2 v e_j .
\]
Indeed the determinant pairs the two exterior products
through the restriction of $P_i^{\otimes n}$ to
antisymmetric tensors. Telescope the tensor powers
before restriction and use the product of the vector
norms on both sides. The choice $P_0=I$, $P_1=(1-h)I$
on orthonormal slots gives the linear power at first
order. This argument requires the common representation
only for the change of denominator.

Telescope terminal and line replacements. Relative to the majorant
of a quartic of size $C v$ the change costs $C A_1 v e_j$,
including on earlier wider tests. Consequently the order
sum for the increment error is bounded by
\[
 C d_j^{2-p/2} e_j[1+C'(A_1+A_2)v]
             \sum_{k\ge p/2}(C''v)^k .
\]
For $p=4$ the identity carry sums with
$\sum_{l<j}e_l\le e_j/(4^6-1)$. For $p=2$ the previous
quadratic has been absorbed, and $d_j e_j$ grows by $4^5$
at each step. Fix large $A_1,A_2$ and then small $v$.
The new quartic added at the cut agrees exactly. This closes
the comparison without changing the bulk parameters.

For the maximum error $Z_i'$ of one-mark returns use
the maps $B_{ijq}$ in Estimate~\ref{est:sector}.
The term with the input error uses the grid map in
unweighted variation. On the bulk input first telescope
the map coefficients, then compare the tree of restricted
bulk arguments with the restriction of its integral.
The first cost is relative $C^a e_j$ at ordinary order
$a$, since no input is later than $j$. For the second,
the bulk pair terminal has its sixth moment at $d_q\ge d_j$.
The lift pays the path weight once, leaving the same
sector tests and refinement powers. The bare terminal
has zero error. Thus
\[
 Z_i'\le Cv\sum_{h_{\mathrm{e}}\le q\le j<i}
        u_*^{j-q}(Z_q'+e_j)\le A v e_i.
\]
Indeed the bound for smaller indices gives coefficient
$C(1+Av)/[(1-u_*)(4^6-1)]$ in units of $v e_i$,
also for the maximum over shorter prefixes. Fix $A$
larger than twice its value at $v=0$, then take $v$
small. On this interval $v\asymp g$.
Keep one commuting position as the root of each scalar
term, without evaluating any other commuting field.
For the lift with restricted inputs, projection to the
relative output positions is the same map on the lifted
tree and its torus image, reducing the bulk differences
modulo $M$. A nontrivial image on a chord changes its
entry but leaves this projection unchanged. Thus the
long-path estimate and \eqref{eq:minorsegment} apply
also against any test of the remaining positions bounded by one.
Equivalently, take the total variation before the
pushforward to those positions. For a replaced input
use its relative variation with the entering slot fixed.
This proves an error $C^s d_j^{2-s}e_j$ in anchored variation
per scalar increment. Summation gives
$C^s d_{n_{\mathrm{end}}-1}^{2-s}e_{n_{\mathrm{end}}-1}/(1-4^{-s-4})$.
In particular at $s=2$ integration of the relative
time against a phase gives a spatial inverse variation
error $C S^{-6}$ at each frequency. There is no scale
count in this error. Subtracting the value at zero
adds at most another $C S^{-6}$ at the origin.
In the action per spacetime volume the coefficient of
$|z|^4$ at constant field $z$ is $b_M/(2T^2)$, so its
error is multiplied by $2T^2$ to recover that of $b_M$.

For the high line and its vacuum multiplier use
Proposition~\ref{prop:uv}. In the remaining finite algebra the
ordinary absorption gives a factor
$\det(1+c_j^M n_j^M/D_{j-1}^M)$ including both spins
and normalized covariance
$c_j^M/D_j^M=s_j^M+c_{j+1}^M/D_j^M$, by the diagonal
one-mode identity. Keep all numerical lines and
quartics fixed. Multiply the latter by $z'$ and the
initial higher terminals of degree $2l$ by $(z')^{l-1}$.
Propagate only higher outputs between these terminals.
Take the lower outputs and the vacuum for evaluation
at each step. The ordinary order sums converge on
$|z'|<2$ after decreasing $U_0$, the vacuum carrying
one finite spacetime volume. At each step the
exponential of the connected sum agrees with the
Wick integral near zero and hence on that disk.
At $z'=1$ induction restores the actual higher terms
and the nonvanishing ordinary scalar at each step.
The marked coefficients are thus derivatives near
zero field. This argument requires no analyticity
of the numerical cutoffs in the physical coupling.
\end{proof}

To restore the six moments on any of the input differences
at width $d_j$, multiply the unweighted estimate by
$(1+C d_j(M+\beta))^6\le C'(Md_j)^6$, since $MT\gg1$.
Do this on the line, ordinary terminal and one-mark differences
at their own widths. The same holds for the reciprocal
when its bulk bound has six moments, using the same
geometric series before multiplication by the cutoff
difference. Use the regularized reciprocal on the enlarged
annulus in Lemma~\ref{lem:buildline} and
Proposition~\ref{prop:moveframe}.
Repeat the marked expansion with the restored moments.
Restoring moments only on the final scalar error
would lose the extra $g$ on the interacting cycles.

\needspace{7\baselineskip}

\subsection{The volume correction to the radial origin}\label{loc:D.2}

\paragraph{The volume correction to the radial origin.}

The filter term in \eqref{eq:filter} persists on
the plane. To isolate the finite-side correction use
the homogeneous fourth degree part $A_4$ of the Taylor
polynomial of $A(k)=\mathcal M(0,Tk)-r$ at zero. Put
\[
 F(p)=\frac{A_4(p)}{(1+|p|^2)^2},\qquad
 \mathfrak D_s F=\sum_{v\in\Z^2\setminus\{0\}}
   \frac{\int_{\R^2}\e^{\ii s v\cdot p}
                       \partial_i^6 F(p)\dd[p]}
        {(-\ii s v_i)^6},\qquad |v_i|=|v|_\infty .
\]
Break ties by the first index. This defines the
nonzero images without integrating $F$ itself at
infinity.

\begin{corollary}\label{cor:radialimages}
Under the hypotheses of Theorem~\ref{thm:staticlaw} and
Propositions~\ref{prop:lift} and~\ref{prop:weighinput}, before
subdivision into cells, put
\[
 c_{2,\infty}=a+\frac1{\Lambda^2-1}
       -\int\frac{B_\infty(0,\varepsilon_G p)}b
                       \tau_f(p)^2 L_{\mathrm{low}}(p)\dd[p].
\]
There is a unique $u_\infty$ near $m$ with
$c_{2,\infty}+u_\infty+2D_L(u_\infty)=0$.
With $d_\infty=1+2D_L'(u_\infty)$ and $S_G\ge1$,
\begin{align}
 c_{2,M}-c_{2,\infty}
   &=-\frac{2bT}{c^3}\mathfrak D_{S_G}F
                          +O_m(T^2 S_G^{-6}),\nonumber\\
 u_M-u_\infty
   &=\frac{2bT}{c^3 d_\infty}\mathfrak D_{S_G}F
                          +O_m(T^2 S_G^{-6}).
                         \label{eq:radialprofile}
\end{align}
Here $|\mathfrak D_s F|\le C s^{-6}\e^{-c_0 s}$ for
$s\ge1$. With an enlarged $Q_T$ of the same class as
in \eqref{eq:jointimages} one also has
\begin{equation}\label{eq:radialimages}
 |c_{2,M}-c_{2,\infty}|+|\lambda_{4,M}-1/2|
       +|u_M-u_\infty|
 \le C_m T S_G^{-6}\exp(-M^{1/4}/Q_T).
\end{equation}
The plane coefficients retain \eqref{eq:filter}
and \eqref{eq:radialshift} with the same errors.
\end{corollary}
\begin{proof}
\emph{A single quadrature.}
Use $\eps=\varepsilon_G$, $\xi=q_G p$ and
\[
 H_{M,l}^*(\xi)=g^{-1}-\Pi_M(2\pi lT,\xi)
                             +\one_{l=0}(\mu_T-r_M).
\]
On the support of the contracted numerator the
taper is one. Thus extending the shift to the whole
zone makes no change in this contraction. Joining
the two parts of the sum preceding
Proposition~\ref{prop:filter} gives exactly
\[
 c_{2,M}=\frac cb\frac{r_M}T+\frac1{\Lambda^2-1}
       +S_G^{-2}\sum_{p,l}\frac{B_M(l,\eps p)}b
       \biggl(\frac{\mu_T}{H_{M,l}^*(q_Gp)}
                    -\one_{l=0}\tau_f(p)^2 L_{\mathrm{low}}(p)\biggr).
\]
Indeed $\mu_T/S_G^2=c/S^2$. Both signs of the
nonstatic frequencies occur. At the bulk values the
integral of the first fraction with its numerator
is $(c/b)I$ by $k=\eps p$. This gives the stated
$c_{2,\infty}$ by \eqref{eq:targets}.

The substitution of bulk symbols on the grid costs
$O(T^2 S_G^{-6})$. In fact the errors on $B_M$ and
$H^*_{M,l}$ are $O(S^{-6})=O(T^3 S_G^{-6})$ by the
degree two and four bounds in \eqref{eq:grid} and \eqref{eq:jointimages}.
On the static disk $|k|\le1$ both denominators are
bounded below by $c_0 T(1+|p|^2)$ by \eqref{eq:thermalcost}
and the shift. The denominator error thus costs
$C T^2 S_G^{-6}(1+|p|^2)^{-2}$ per unit grid measure.
The numerator error costs at most $CS^{-6}$ times
a logarithm after summation. Elsewhere the denominators
on the support have a constant lower bound and the
total grid measure including frequencies is at most
$P/T$ by the band size. The low subtraction vanishes
there. Finally use \eqref{eq:finite} for $r_M/T$.

\paragraph{The term seen by the grid.}

Call the summed bulk integrand in $p$ above $G(p)$,
extended by zero outside the momentum zone. It vanishes
near its boundary. We claim, for either coordinate,
\begin{equation}\label{eq:radialmoment}
 \int_{\R^2}\Biggl|\partial_i^6
      \biggl(G+\frac{2\eps^4}{\mu_T}F\biggr)\Biggr|\dd[p]
                       \le C T^2 .
\end{equation}
We use the uniform bounds on the first six derivatives
in $k$ proved in \eqref{eq:scalar} and the positive moment
estimate following it. On the
nonstatic terms and on the static part $|k|\ge1$
the sixth derivative of the quotient in $p$ costs
$C\mu_T\eps^6$ on a set of total measure $P/T$.
The resulting $PT^3$ suffices.

On the static disk write
\[
 N=B_\infty(0,\eps p)/b,\quad H=1+A(\eps p)/\mu_T,
 \quad R=(1+|p|^2)^{-1},\quad R_\sigma=(1+\sigma)^{-1}.
\]
On dyadic annuli $|p|\asymp J$ use the supremum of
derivatives through order six in $p/J$, with $J=1$
also on the central disk. A bound $D$ in this norm
costs $C D J^{-4}$ in the sixth derivative integral.
For $J$ from order $K_f$ up to $1/\eps$, $N/H$
costs $C J^{-2}$ in that norm, since $H\gtrsim J^2$
and all its scaled derivatives cost $C J^2$ by
evenness and the moment bounds. On the transition
of $\tau_f$ the subtracted part costs at most the
same. The outer integral therefore costs $C K_f^{-6}$.
The term $T F$ beyond $K_f$ costs $C T K_f^{-4}$
including the tail to infinity. Both fit $CT^2$.

Inside $K_f$ the exact static expression is
\[
 N(H^{-1}-R)+N(R-R_\sigma)+\frac{N}{\Lambda^2+\sigma}.
\]
The middle term costs $Cq_G^2$ in each scaled norm
by the sine expansion. For the last term take a
single disk of scale $\Lambda$ and then dyadic annuli.
On the disk the scaled norm is at most $C\Lambda^{-2}$ by
$\eps\Lambda\le1$ and the lattice bounds on $\sigma$.
On subsequent annuli it is $C J^{-2}$. The resulting
integral costs $C(q_G^2+\Lambda^{-6})\le CT^2$ for
these two terms together.

For the first term put $E=H-R^{-1}$,
$E_4=\eps^4 A_4(p)/\mu_T$. In the same scaled norms,
\[
 N-2=O(TJ^2),\quad E_4=O(TJ^4),\quad
 E-E_4=O(T^2 J^6).
\]
Indeed $\mu_T=c\eps^2$. Apply Taylor's formula to
each derivative through order five using evenness of
$A$ and the sixth moment. At order six use the moment
directly. The exact identity
$H^{-1}-R=-R^2E+R^2 E^2/H$ now gives
$N(H^{-1}-R)+2R^2 E_4=O(T^2 J^2)$, since both
reciprocals cost $C J^{-2}$. Summing $CT^2 J^{-2}$
over dyadic scales proves \eqref{eq:radialmoment}.

Poisson summation on the grid $2\pi\Z^2/S_G$ for
$G$ is justified by six integrations by parts.
Using \eqref{eq:radialmoment} in each nonzero image
costs $CT^2 S_G^{-6}\sum_{v\ne0}|v|_\infty^{-6}$.
This proves the first formula in \eqref{eq:radialprofile}
since $\eps^4/\mu_T=bT/c^3$. For the estimate on
$\mathfrak D_s F$ shift $p_i$ by
$\ii\operatorname{\sysr{sgn}}(v_i)/2$. Throughout this strip
the denominator before squaring has real part at least
$3/4+|{\mathrm{Re}}\,p|^2$ and the sixth derivative decays
as $(1+|{\mathrm{Re}}\,p|)^{-6}$. The shift therefore gains
$\exp(-s|v_i|/2)$.

\paragraph{The common image rate.}

We also estimate the same quadrature in electronic
momentum. For an enlarged $Q_T$ the bulk $B_\infty$
and $H^*_{\infty,l}$ have Fourier norms at most $Q_T$
with weight $\exp(|x|^{1/4}/Q_T)$, by
Proposition~\ref{prop:weighinput}. The displacement
of the contracted legs is bounded in fourth-root
distance by the spatial tree. The filter has this
bound by its Gevrey estimate. The two lattice resolvent
denominators $1+\sigma,\Lambda^2+\sigma$ have it
directly by finite range. All three denominators have
modulus at least $c_0 T$ on the whole electronic zone,
using \eqref{eq:thermalcost} and $g^{-1}$ off the mask.

For any such denominator let $D$ denote convolution
by its Fourier coefficients. Its inverse has
$\ell^2$ operator norm at most $C/T$. Conjugate by
$W(x)=\exp(t\min(|x|^{1/4},L))$. Subadditivity
bounds the change of the operator in norm by
\[
 \sum_z |D(0,z)|(\e^{t|z|^{1/4}}-1)
            \le t Q_T^2,\qquad 0<t\le1/Q_T,
\]
by convexity. Choose $t$ with $t^{-1}\le C Q_T^2/T$
so the inverse norm at most doubles. Apply to the
unit mass at zero and let $L$ increase. Cauchy--Schwarz
with half the weight gives an absolute Fourier row
at cost $C T^{-1}(1+t^{-4})$. Products preserve the
bound with an enlarged $Q_T$. Returning to electronic
momentum costs $q_G^{-2}$ in the measure. Summing
over harmonics and retaining only nonzero Fourier
indices in $M\Z^2$ therefore costs
$Q_T\exp(-M^{1/4}/Q_T)$. The grid substitutions have
the same gain by \eqref{eq:jointimages}.

\paragraph{The radial equation.}

Passing to the limit in \eqref{eq:filter} gives
the stated plane expansion. The same slope argument
as in \eqref{eq:radialshift} gives the unique local
root and $d_\infty\ge1/2$ for small $U$. Since
$|\lambda_{4,M}-1/2|\le C T^3 S_G^{-6}$, the change
it produces in the equation costs
$O_m(T^3(1+\ell_T) S_G^{-6})$. Thus
$|u_M-u_\infty|\le C_m T S_G^{-6}$. Linearizing
at $u_\infty$ gives the second formula of
\eqref{eq:radialprofile}, since the second derivative
of $D_L$ is uniformly bounded there by integration
of $C_m(1+|p|^2)^{-3}$. The same slope argument
transfers the common image rate to $u_M$.

Finally combine the two bounds. For $X=M^{1/4}\le Q_T^2$
a rate $1/Q_T^2$ costs at most a factor $\e$ in the
algebraic estimate. For $X>Q_T^2$ half the exponential
$\exp(-X/Q_T)$ absorbs $Q_T T^{-1} S_G^6$ since
$S_G\le X^4$ and $Q_T$ can be taken larger than $T^{-1}$.
Enlarging $Q_T$ proves \eqref{eq:radialimages}.
\end{proof}

\needspace{7\baselineskip}

\subsection{The square Green function}\label{loc:D.3}\label{app:f5}

The diagonal contribution to the variance in Section~\ref{loc:17} depends
on the symbol of the cell Laplacian. Its dependence on the
displacement, at a fixed fraction of the side, has a simpler
form. Write $r$ for the distance of $v\in\T^2$ from zero.

\begin{lemma}\label{lem:shape}
For $Br\ge1$ there is a constant $C_{\mathrm{tor}}$ independent
of $B,v$ such that
\begin{equation}\label{eq:finitepotential}
 V_B(Bv)=\frac{\log(B)}{2\pi c_\nabla}+C_{\mathrm{tor}}
       -\frac{g_\square(v)}{c_\nabla}+O_L((Br)^{-1}).
\end{equation}
For $Br\le1$ the potential is bounded.
\end{lemma}
\begin{proof}
The last assertion follows directly from $1-\cos t\le t^2/2$
and \eqref{eq:fixedslope}. For the first take the square partial
sums of $4\pi^2g_\square$, whose nonzero Fourier coefficients
are $1/|j|^2$ and whose constant coefficient is zero.
Indeed, on a square annulus $J<|j|_\infty\le J'\le2J$,
the sum of the absolute first differences of
$|j|^{-2}$ restricted to the annulus and extended
by zero is $O(J^{-1})$ in each coordinate. There are
$O(J^2)$ interior terms of size $O(J^{-3})$ and
$O(J)$ boundary terms of size $O(J^{-2})$. Sum by
parts in a coordinate with $|v_i|\ge r/\sqrt2$.
The tail of the square series costs $O((Jr)^{-1})$
by dyadic summation. This proves convergence and
controls the oscillating part of the singular term
$1/(c_\nabla |p|^2)$ at $p=2\pi j/B$.
The Nyquist half weights change the sum by $O(B^{-1})$.

For its constant part compare each $|j|^{-2}$
with the integral over the unit square centred at
$j\ne0$. The error is $O(|j|^{-3})$, with total
tail $O(B^{-1})$. The integral between the two
concentric squares of sides one and $2\lfloor B/2\rfloor+1$
is $2\pi\log(B)+O(B^{-1})$ by integration on rays.
Finally
\[
  R(p)=\mathcal K(p)^{-1}-(c_\nabla |p|^2)^{-1}
\]
is bounded with $|\nabla R(p)|\le C_L/|p|$, by the
even Taylor expansion of the fixed finite-range symbol.
Its normalized absolute first differences, including
the outer faces, sum to $O_L(B^{-1})$ by annuli.
Thus its mesh mean differs from its integral by
$O_L(B^{-1})$ by the same gradient estimate on the
mesh cells, with the origin cell costing $O_L(B^{-2})$.
Its oscillating mean is $O_L((Br)^{-1})$ by summation
by parts. This proves \eqref{eq:finitepotential},
where $C_{\mathrm{tor}}$ includes the integral of $R$
and the sum of the cell errors with coefficient
$(4\pi^2 c_\nabla)^{-1}$.
To justify the Fourier identification, the square sums converge
in $L^2$ since $\sum_{j\ne0}|j|^{-4}<\infty$. The tail estimate
just proved gives locally uniform convergence away from zero,
so there the limit agrees pointwise with the continuous
representative of the Green function.
\end{proof}

In particular $V_B(z)=(2\pi c_\nabla)^{-1}\log(1+|z|)+O_L(1)$
in shortest representatives. Moving $z$ by a bounded amount
changes the potential by $O_L((1+|z|)^{-1})$, with the constant
allowed to depend on that bound. Indeed use \eqref{eq:green}
and $|\nabla g_\square(v)|\le C/r$ when $|z|$ is large and
boundedness otherwise. The winding factor is smooth and bounded
below on the interval used here.

For later use put $\eta=1/(2\pi D)$. On any compact interval
of the large values of $D$ in Section~\ref{loc:1} we have, uniformly,
\[
 \Phi_D(v)\asymp r^{-\eta},\qquad
 |\nabla\Phi_D(v)|\le C r^{-1-\eta},\qquad
 |\partial_D\log(\Phi_D(v))|\le C(1+|\log(r)|).
\]
These estimates follow by differentiating \eqref{eq:profile}
and its absolutely convergent harmonic sums. They also give
a bounded derivative of $I_D$ by integration. On the site grid,
\begin{equation}\label{eq:sitesum}
 M^{-2}\sum_{h\ne0}\Phi_D(h/M)=I_D+O(M^{-1}).
\end{equation}
Indeed the central square and its neighbours cost
$O(M^{\eta-2})$, omitting the central sample. On each other
square the mean error is at most $C M^{-1}r^{-1-\eta}$.
Its sum with the area weights is $O(M^{-1})$ since $\eta<1$.
With an additional factor $(1+|h|)^{-\delta}$ the normalized
sum is $O(M^{-\delta})$ for $0<\delta<2-\eta$, by summing
$O(k)$ sites at distances in $[k,k+1)$.

\begingroup
\hypersetup{urlcolor=BeauBlue}
\renewcommand{\bibsection}{\clearpage\section*{References}%
  \addcontentsline{toc}{section}{References}}

\endgroup

\end{document}